\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[sort,nocompress]{cite}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry}
\usepackage{enumitem}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={A Proof of the Galois--McKay Conjecture},
  pdfsubject={Character correspondences and the inductive Galois--McKay condition},
  pdfauthor={Shengmin Zhang},pdfkeywords={McKay--Navarro conjecture, finite simple groups, ordinary characters, Galois action},
  pdfdisplaydoctitle=true,bookmarksnumbered=true}
\let\gmNumericCite\cite
\newcommand\gmCiteName[2]{\expandafter\def\csname gmCiteName@#1\endcsname{#2}}
\newcommand\gmCiteNumber[2]{%
  \if\relax\detokenize{#1}\relax\gmNumericCite{#2}\else\gmNumericCite[#1]{#2}\fi}
\DeclareRobustCommand{\citeby}[2][]{%
  \csname gmCiteName@#2\endcsname\ \gmCiteNumber{#1}{#2}}
\DeclareRobustCommand{\citebyparen}[2][]{(\citeby[#1]{#2})}
\DeclareRobustCommand{\citebyresult}[2][]{the result of \citeby[#1]{#2}}
\gmCiteName{AW}{An--Wilson}
\gmCiteName{ArikiKoike1994}{Ariki--Koike}
\gmCiteName{AtiyahMacdonald}{Atiyah--Macdonald}
\gmCiteName{Atlas}{Conway et al.}
\gmCiteName{BDR}{Bonnaf\'e et al.}
\gmCiteName{Luebeck23}{L\"ubeck}
\gmCiteName{BonnafeQuasi}{Bonnaf\'e}
\gmCiteName{BGKGenII}{Breuer et al.}
\gmCiteName{BensonRepI}{Benson}
\gmCiteName{BN}{Brunat--Nath}
\gmCiteName{BNLittlewood}{Brunat--Nath}
\gmCiteName{BNspin}{Brunat--Nath}
\gmCiteName{MilneGT}{Milne}
\gmCiteName{PrasadVemuriHeisenberg}{Prasad and Vemuri}
\gmCiteName{BabaiPalfySaxl}{Babai et al.}
\gmCiteName{CS}{Cabanes--Sp\"ath}
\gmCiteName{CabanesSpathTypeA}{Cabanes--Sp\"ath}
\gmCiteName{CT}{Breuer}
\gmCiteName{ThiemHeckeThesis}{Thiem}
\gmCiteName{CabanesSpathTypeC}{Cabanes--Sp\"ath}
\gmCiteName{Clifford1937}{Clifford}
\gmCiteName{CurtisReinerMRT}{Curtis--Reiner}
\gmCiteName{FarrellBlockThesis}{Farrell}
\gmCiteName{SinSorciExtraspecial}{Sin--Sorci}
\gmCiteName{ConradGauss}{Conrad}
\gmCiteName{DVVunitary}{Dudas et al.}
\gmCiteName{ExcAMDual}{Arote--Mishra}
\gmCiteName{ExcAMJordan}{Arote--Mishra}
\gmCiteName{ExcBMMackey}{Bonnaf\'e--Michel}
\gmCiteName{ExcBRJordan}{Bonnaf\'e--Rouquier}
\gmCiteName{ExcCarter}{Carter}
\gmCiteName{ExcCravenCyclic}{Craven}
\gmCiteName{ExcCuspAut}{Malle}
\gmCiteName{ExcDLTrace}{Deligne--Lusztig}
\gmCiteName{DigneMichel1991}{Digne--Michel}
\gmCiteName{ExcDM}{Digne--Michel}
\gmCiteName{ExcDMComponents}{Digne--Michel}
\gmCiteName{ExcDadeCyclic}{Dade}
\gmCiteName{EtingofRep}{Etingof et al.}
\gmCiteName{MalleNavarroHall}{Malle--Navarro}
\gmCiteName{ExcEqualHeights}{Malle--Navarro}
\gmCiteName{ExcGeckHetz}{Geck--Hetz}
\gmCiteName{ExcKoca}{Koca et al.}
\gmCiteName{ExcStekol}{Stekolshchik}
\gmCiteName{ExcGeck}{Geck}
\gmCiteName{ExcGenericBlocks}{Brou\'e et al.}
\gmCiteName{BrouePermutation}{Brou\'e}
\gmCiteName{GreenTransfer}{Green}
\gmCiteName{ExcJohSmall}{Johansson}
\gmCiteName{ExcKaw}{Kawanaka}
\gmCiteName{ExcLusCells}{Lusztig}
\gmCiteName{ExcLusParameters}{Lusztig}
\gmCiteName{ExcSpathExceptional}{Sp\"ath}
\gmCiteName{ExcSpringer}{Springer}
\gmCiteName{EnguehardMichel}{Enguehard--Michel}
\gmCiteName{ADLToral}{An et al.}
\gmCiteName{F4GS}{Gal't--Staroletov}
\gmCiteName{FeitMS}{Zhang}
\gmCiteName{ClassicalGeometry}{Taylor}
\gmCiteName{SpAnEaton}{An--Eaton}
\gmCiteName{SpCravenRouquier}{Craven--Rouquier}
\gmCiteName{SpDanzKulshammer}{Danz--K\"ulshammer}
\gmCiteName{SpMullerSchaps}{M\"uller--Schaps}
\gmCiteName{FunarPitsch}{Funar--Pitsch}
\gmCiteName{GomezTabernerSporadic}{G\'omez-Taberner}
\gmCiteName{GLS3}{Gorenstein et al.}
\gmCiteName{GeckMalle}{Geck--Malle}
\gmCiteName{GramainOlsson}{Gramain--Olsson}
\gmCiteName{BGOHooks}{Bessenrodt--Gramain--Olsson}
\gmCiteName{GiannelliVolpato}{Giannelli--Volpato}
\gmCiteName{GranvilleBinomial}{Granville}
\gmCiteName{Green}{Green}
\gmCiteName{GurevichHadani}{Gurevich--Hadani}
\gmCiteName{IMN07}{Isaacs et al.}
\gmCiteName{ImaiT}{Imai--Tsushima}
\gmCiteName{CoulterArtinSchreier}{Coulter}
\gmCiteName{ItoTakeuchiTsushimaCurves}{Ito--Takeuchi--Tsushima}
\gmCiteName{VdGeerVdVlugtCodes}{van der Geer--van der Vlugt}
\gmCiteName{IsaacsCT}{Isaacs}
\gmCiteName{IsaacsFGT}{Isaacs}
\gmCiteName{JamesKerber}{James--Kerber}
\gmCiteName{Joh}{Johansson}
\gmCiteName{JohThesis}{Johansson}
\gmCiteName{JohDefining}{Johansson}
\gmCiteName{KLcyclic}{Kessar--Linckelmann}
\gmCiteName{LawsonMichelsohn}{Lawson--Michelsohn}
\gmCiteName{NVGraded}{N\u{a}st\u{a}sescu--Van Oystaeyen}
\gmCiteName{LangFF}{Lang}
\gmCiteName{BourbakiAlgebraI}{Bourbaki}
\gmCiteName{LidlNiederreiterFiniteFields}{Lidl--Niederreiter}
\gmCiteName{IrelandRosen}{Ireland--Rosen}
\gmCiteName{LinCuspidal}{Deriziotis--Gotsis}
\gmCiteName{LinTrace}{Bayer-Fluckiger--Lenstra}
\gmCiteName{LusztigYun}{Lusztig--Yun}
\gmCiteName{MalleTesterman}{Malle--Testerman}
\gmCiteName{MarkingGH}{Gurevich--Howe}
\gmCiteName{MarkingVinroot}{Vinroot}
\gmCiteName{McK72}{McKay}
\gmCiteName{MilneClifford}{Milne}
\gmCiteName{NSV}{Navarro et al.}
\gmCiteName{NTRationalClasses}{Navarro--Tiep}
\gmCiteName{Nav}{Navarro}
\gmCiteName{RSF}{Ruhstorfer--Schaeffer Fry}
\gmCiteName{RSFtwo}{Ruhstorfer--Schaeffer Fry}
\gmCiteName{RSFlieTwo}{Ruhstorfer--Schaeffer Fry}
\gmCiteName{RSST}{Ruhstorfer et al.}
\gmCiteName{CSDescentBE}{Cabanes and Sp\"ath}
\gmCiteName{BGClassicalTori}{Buturlakin and Grechkoseeva}
\gmCiteName{VasilievSylowAU}{A. S. Vasil'ev}
\gmCiteName{WeirSylow}{A. J. Weir}
\gmCiteName{NgoSpinorNorm}{N. V. Dinh}
\gmCiteName{FKSSpinNorm}{Fintzen et al.}
\gmCiteName{RuDef}{Ruhstorfer}
\gmCiteName{SF}{Schaeffer Fry}
\gmCiteName{SFSporadicTalk}{Schaeffer Fry}
\gmCiteName{SerreLinear}{Serre}
\gmCiteName{SFV}{Schaeffer Fry--Vinroot}
\gmCiteName{SVJordan}{Srinivasan--Vinroot}
\gmCiteName{SpBreuerMF}{Breuer}
\gmCiteName{SpFi22AO}{An--O'Brien}
\gmCiteName{SpFi24ACOU}{An et al.}
\gmCiteName{SpGautamFi24}{Gautam}
\gmCiteName{SpHimstedt}{Himstedt}
\gmCiteName{SpKotlica}{Kotlica}
\gmCiteName{SpLassueurMazza}{Lassueur--Mazza}
\gmCiteName{SpMFER}{Breuer--H\"ohler--M\"uller}
\gmCiteName{SpMcKWales}{McKay--Wales}
\gmCiteName{SpRoberts}{Roberts}
\gmCiteName{SpaethDII}{Sp\"ath}
\gmCiteName{SpaethRegularTori}{Sp\"ath}
\gmCiteName{SpinBK}{Bonnaf\'e--Kessar}
\gmCiteName{SpinCabanesLocal}{Cabanes}
\gmCiteName{SpinDLM}{Digne et al.}
\gmCiteName{SpinDM}{Deriziotis--Michler}
\gmCiteName{SpinDuMa}{Dudas--Malle}
\gmCiteName{SpinGS}{Galt--Staroletov}
\gmCiteName{SpinJLS}{Juteau et al.}
\gmCiteName{SpinKS}{Koshitani--Sp\"ath}
\gmCiteName{SpinLMT}{Larsen et al.}
\gmCiteName{SpinLZ}{Liu--Zhang}
\gmCiteName{MalleSemisimpleSubnormalisers}{Malle}
\gmCiteName{SpinMa}{Malle}
\gmCiteName{SpringerLAG}{Springer}
\gmCiteName{SpinPan}{Pan}
\gmCiteName{StanleyDiffPosets}{Stanley}
\gmCiteName{SpinReal}{Schaeffer Fry--Vinroot}
\gmCiteName{SpinRossi}{Rossi}
\gmCiteName{SpinRuhDerived}{Ruhstorfer}
\gmCiteName{SpinRuhQuasi}{Ruhstorfer}
\gmCiteName{SpinSFT}{Schaeffer Fry--Taylor}
\gmCiteName{SpinSFTV}{Schaeffer Fry et al.}
\gmCiteName{VarshavskyTrace}{Varshavsky}
\gmCiteName{SpinVG}{Vdovin--Gal't}
\gmCiteName{SpinWall}{Wall}
\gmCiteName{StairShoji}{Shoji}
\gmCiteName{StanleyEC2}{Stanley}
\gmCiteName{SympCotner}{Cotner}
\gmCiteName{SympGlauberman}{Glauberman}
\gmCiteName{SympLustStevensDepthZero}{Lust--Stevens}
\gmCiteName{SympPengWang}{Peng--Wang}
\gmCiteName{SympSrinivasanQuadratic}{Srinivasan}
\gmCiteName{SympWangGGP}{Wang}
\gmCiteName{SympWangLusztig}{Wang}
\gmCiteName{SympWangRational}{Wang}
\gmCiteName{ShephardTodd}{Shephard--Todd}
\gmCiteName{TV}{Thiem--Vinroot}
\gmCiteName{Tapp}{Tapp}
\gmCiteName{Taylor}{Taylor}
\gmCiteName{TaylorSymp}{Taylor}
\gmCiteName{Tur}{Turull}
\gmCiteName{TurAbove}{Turull}
\gmCiteName{TurBrauerClifford}{Turull}
\setlist[itemize]{topsep=2pt,itemsep=1pt,parsep=0pt,partopsep=0pt}
\newcommand*\setmathdisplayspacing{%
  \setlength{\abovedisplayskip}{4pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayskip}{4pt plus 1pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{0pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}%
}
\ifnum\pdfstrcmp{\fmtversion}{2021-06-01}<0
  \let\manuscriptnormalsize\normalsize
  \renewcommand*\normalsize{\manuscriptnormalsize\setmathdisplayspacing}
  \let\manuscriptcontents\tableofcontents
  \renewcommand*\tableofcontents{{\linespread{0.94}\selectfont\manuscriptcontents}}
\else
  \AddToHook{cmd/normalsize/after}{\setmathdisplayspacing}
  \AddToHook{cmd/tableofcontents/before}{\begingroup\linespread{0.94}\selectfont}
  \AddToHook{cmd/tableofcontents/after}{\endgroup}
\fi
\newtheoremstyle{compactplain}{3pt}{3pt}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}}
\newtheoremstyle{compactdefinition}{3pt}{3pt}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}}
\newtheoremstyle{compactconjecture}{3pt}{3pt}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\textnormal{ (#3)}}}
\newcommand{\HH}{\mathcal H_p}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Syl}{\operatorname{Syl}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathrm N}
\newcommand{\Cen}{\mathrm C}
\newcommand{\Z}{\mathrm Z}
\newcommand{\imn}{\mathrm{iMN}}
\theoremstyle{compactplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{compactconjecture}\newtheorem{target}[theorem]{Conjecture}
\newtheorem{gmreduction}[theorem]{Theorem}
\theoremstyle{compactdefinition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{compactplain}\newtheorem{sectionresult}[theorem]{Theorem}
\makeatletter
\renewenvironment{proof}[1][\proofname]{\par
  \let\cite\gmNumericCite\let\citeby\gmNumericCite\let\citebyparen\gmNumericCite%
  \pushQED{\qed}%
  \normalfont\topsep6\p@\@plus6\p@\relax
  \trivlist
  \item[\hskip\labelsep\bfseries\upshape #1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\@endpefalse
}
\newcommand*{\sectionanchor}[1]{\phantomsection\begingroup\protected@edef\@currentlabel{\p@section\thesection}\label{#1}\endgroup}
\newcommand*{\subsectionanchor}[1]{%
  \phantomsection
  \begingroup
    \protected@edef\@currentlabel{\p@subsection\thesubsection}%
    \label{#1}%
  \endgroup
}
\makeatother
\title{\bfseries\boldmath A Proof of the Galois--McKay Conjecture}
\author{Shengmin Zhang\\[3pt]
\small School of Mathematical Sciences, Peking University, Beijing 100871, China\\
\small\href{mailto:zhangshengmin26@stu.pku.edu.cn}{{\it zhangshengmin26@stu.pku.edu.cn}}}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\begin{NoHyper}
\footnotetext{\textit{MSC.}
20C15, 20C33.\par
\textit{Keywords.} McKay--Navarro conjecture, finite simple groups,
ordinary characters, Galois action.}
\end{NoHyper}
\endgroup
\begin{abstract}
We prove the Galois--McKay conjecture \cite[Conjecture~A]{Nav}.
More precisely, for a nonabelian finite simple group \(S\) and a prime \(p\),
denote by \(\imn(S,p)\) the inductive Galois--McKay condition, and by
\(\HH\) the subgroup of \(\Gal(\Q^{\rm ab}/\Q)\) consisting of the automorphisms
\(\sigma\) for which some \(f\in\mathbb Z\) satisfies
\(\sigma(\zeta)=\zeta^{p^f}\) for every root of unity \(\zeta\) of order prime to \(p\).
We verify \(\imn(S,p)\) for every nonabelian finite simple group \(S\)
with \(p\mid |S|\).
By the reduction theorem of Navarro, Sp\"ath and Vallejo~\cite{NSV},
it follows that for every finite group \(G\), every prime \(p\), and every
\(P\in\Syl_p(G)\), there is an \(\HH\)-equivariant bijection between
\(\Irr_{p'}(G)\) and \(\Irr_{p'}(\N_G(P))\).
\end{abstract}
\tableofcontents

\section{Introduction}
Local--global questions in character theory relate the irreducible characters of a finite group to those of its local subgroups. Let \(P\) be a Sylow \(p\)-subgroup of a finite group \(G\), and let \(M=\N_G(P)\) be the normalizer of \(P\) in \(G\). A basic question is whether \(G\) and \(M\) have the same number of irreducible characters of degree prime to \(p\). McKay~\cite{McK72} observed that certain finite simple groups have the same number of odd-degree irreducible characters as the normalizers of their Sylow \(2\)-subgroups. The McKay conjecture extends this observation to every finite group \(G\) and every prime \(p\). In the notation \(\Irr_{p'}(X)\) for the irreducible characters of \(X\) of degree prime to \(p\), the conjecture states that \(\lvert\Irr_{p'}(G)\rvert=\lvert\Irr_{p'}(M)\rvert\). Isaacs, Malle and Navarro~\cite{IMN07} reduced the conjecture to conditions on finite simple groups, and Cabanes and Sp\"ath~\cite{CS} completed its proof.

Navarro~\cite{Nav} asks how much of the arithmetic of the characters of \(G\) can also be read from \(M\). If \(n=|G|\), the character values lie in \(\mathbb Q_n=\mathbb Q(\zeta_n)\). A Galois automorphism \(\sigma\) acts by \(\chi^\sigma(g)=\sigma(\chi(g))\) and leaves the degree \(\chi(1)\) fixed. Thus, it acts on both \(\Irr_{p'}(G)\) and \(\Irr_{p'}(M)\). On roots of unity of order prime to \(p\), the Frobenius at \(p\) acts by \(\zeta\mapsto\zeta^p\). Navarro considers Galois automorphisms that act on all such roots by the same power of this Frobenius.

\begin{target}[{Galois--McKay conjecture, {\rm Navarro~\cite[Conjecture~A]{Nav}}}]\label{conj:navarro}
Let \(G\) be a finite group of order \(n\), let \(p\) be a prime, and let \(P\) be a Sylow \(p\)-subgroup of \(G\). Put \(M=\N_G(P)\) and \(\mathbb Q_n=\mathbb Q(\zeta_n)\), where \(\zeta_n\) is a primitive \(n\)-th root of unity. Suppose that \(\sigma\in\Gal(\mathbb Q_n/\mathbb Q)\) and that one integer \(e\geq 0\) satisfies \(\sigma(\zeta)=\zeta^{p^e}\) for every root of unity \(\zeta\in\mathbb Q_n\) of order prime to \(p\). For \(X\in\{G,M\}\), let \(\Irr_{p'}(X)^\sigma\) be the set of irreducible characters \(\chi\) of \(X\) with \(p\nmid\chi(1)\) and \(\sigma(\chi(x))=\chi(x)\) for all \(x\in X\). Then \(\lvert\Irr_{p'}(G)^\sigma\rvert=\lvert\Irr_{p'}(M)^\sigma\rvert\).
\end{target}

Let \(\HH\) be the subgroup of \(\Gal(\mathbb Q^{\mathrm{ab}}/\mathbb Q)\) whose elements act on all roots of unity of order prime to \(p\) by a single integral power of the Frobenius. Navarro~\cite[p.~1139]{Nav} also asks whether one bijection is equivariant for the whole action of \(\HH\). If \(\Omega\) is such a bijection, it maps the \(\sigma\)-fixed characters of \(G\) onto those of \(M\) in the two \(p'\)-degree sets. Moreover, \(\operatorname{Stab}_{\HH}(\chi)=\operatorname{Stab}_{\HH}(\Omega(\chi))\). By the local description of \(\HH\) in Navarro, Sp\"ath and Vallejo~\cite[\S1]{NSV}, the values of \(\chi\) and those of \(\Omega(\chi)\) generate the same field over \(\mathbb Q_p\).

Navarro, Sp\"ath and Vallejo~\cite{NSV} reduce the problem for \(G\) to the inductive Galois--McKay condition \(\imn(S,p)\) for the nonabelian simple sections \(S\) of \(G\) with \(p\mid |S|\). The condition combines equivariance with a relation between character triples. Definition~\ref{def:inductive} states the condition. The reduction is restated as Theorem~\ref{thm:reduction}.

Brunat and Nath~\cite{BN} construct the \(\HH\)-equivariant bijection for \(A_n\) at odd primes. Brunat and Nath~\cite[Corollary~5.3]{BNspin} obtain a spin correspondence for \(2.A_n\) equivariant under the subgroup fixing all roots of unity of order prime to \(p\). Ruhstorfer~\cite{RuDef} and Johansson~\cite{JohDefining} establish the inductive condition for groups of Lie type at the characteristic of the field. Johansson~\cite{Joh} also treats the Suzuki and Ree groups. Ruhstorfer and Schaeffer Fry~\cite{RSFtwo} complete the inductive condition at \(p=2\).

Together with these results, the verifications below establish \(\imn(S,p)\) for every finite nonabelian simple group \(S\) and every prime \(p\mid |S|\). Theorem~\ref{thm:reduction} then yields the following conclusion.

\begin{sectionresult}\label{thm:introduction}
Let \(G\) be a finite group, let \(p\) be a prime, and let \(P\in\Syl_p(G)\). There is an \(\HH\)-equivariant bijection \(\Omega:\Irr_{p'}(G)\longrightarrow\Irr_{p'}(\N_G(P))\). In particular, {\rm Conjecture~\ref{conj:navarro}} holds for \((G,p)\).
\end{sectionresult}

\section{Preliminaries}\label{sec:prelim}\label{sec:reduction}
\sectionanchor{sec:restriction}\sectionanchor{red:coefficient-fields}\sectionanchor{sec:inner}
Let \(S\) be a finite simple group, with \([S,S]=S\ne1\), and fix a prime \(p\mid |S|\).
Let \(X\) be the universal cover of \(S\). Choose \(R\in\Syl_p(X)\) and put
\(\Gamma=\Aut(X)_R\). Given \(\chi\in\Irr(X)\), we write
\(\Gamma_{\chi^{\HH}}\) for the stabilizer of \(\chi^{\HH}\) in
\(\Gamma\), and \(\Gamma_\chi\) for the stabilizer of \(\chi\).
For \(N\lhd G\) and a \(G\)-invariant \(\theta\in\Irr(N)\),
the Brauer--Clifford group for \((G,N,\theta)\) is defined in \citeby{TurBrauerClifford}.
We recall \(\imn(S,p)\) from
\citeby[Definition~3.1]{NSV}.
\begin{definition}\label{def:inductive}\label{eq:triple}
The condition \(\imn(S,p)\) holds if there is a \(\Gamma\)-stable subgroup \(\N_X(R)\leq M<X\) and a
\(\Gamma\times\HH\)-equivariant bijection
\(\Omega:\Irr_{p'}(X)\longrightarrow\Irr_{p'}(M)\) such that, for
\(\psi=\Omega(\chi)\) and \(D=\Gamma_{\chi^{\HH}}\),
\((X\rtimes D,X,\chi)_{\HH}\ \succeq_c\ (M\rtimes D,M,\psi)_{\HH}.\)
\end{definition}

\begin{gmreduction}[{Reduction theorem, {\rm Navarro, Sp\"ath and Vallejo~\cite{NSV}}}]\label{thm:reduction}
Let \(G\) be a finite group, \(p\) a prime, and \(P\in\Syl_p(G)\).
Assume that \(\imn(S,p)\) holds for each nonabelian simple section \(S\cong U/V\) of \(G\) with \(p\mid |S|\), where \(V\lhd U\le G\).
Then, there is an \(\HH\)-equivariant bijection
\(\Omega:\Irr_{p'}(G)\longrightarrow\Irr_{p'}(\N_G(P))\).
\end{gmreduction}

In \citeby[Definition~1.5(iii)--(iv)]{NSV}, take associated projective models \(\mathcal P,\mathcal P'\) on \(I=X\rtimes\Gamma_\chi\) and \(I'=M\rtimes\Gamma_\chi\).
Their factor sets satisfy \(\alpha|_{I'\times I'}=\alpha'\), and at \(z\in\Cen_{X\rtimes D}(X)\) the scalar \(\lambda_z\) is common.
Thus, \(\mathcal P(z)=\lambda_z I_{V_\chi}\) and \(\mathcal P'(z)=\lambda_z I_{V_\psi}\), for the respective spaces \(V_\chi,V_\psi\).
For (iv), put \(B=M\rtimes D\).
Under \(\mathrm{(i)--(iii)}\), \citeby[Lemma~1.8]{NSV} reduces the test
\(\mu_{a,\sigma}|_{I'}=\mu'_{a,\sigma}\) to representatives of \((B\times\HH)_\chi/I'\).

Put \(Z_p=\Z(X)_p\), \(N=\N_X(R)\) and \(\overline X=X/Z_p\).
By \citeby[proof of Lemma~5.1]{JohDefining}, inflation from \(\overline X\) and \(\N_{\overline X}(R/Z_p)=N/Z_p\) gives the \(p'\)-degree characters of \(X\) and \(N\), respectively.

\begin{lemma}[Field scalar roots]\label{red:field-root-normalization}
Let \(q=r^f\) for a prime \(r\), let \(p\ne r\) be odd, and put \(d=\operatorname{ord}_p(q)\).
For \(m\mid d\), define \(f_m=\prod_{t\mid m}t^{v_t(f)}\), where \(t\) runs over the prime divisors of \(m\), and let \(\mu_k\) denote the group of \(k\)-th roots of unity.
Then \(mf_m\mid p-1\), and every \(a\in\mu_m\) has an \(f\)-th root in \(\mu_{mf_m}\) fixed by \(\mathcal H_p\).
\end{lemma}
\begin{proof}
Set \(e=\operatorname{ord}_p(r)\), so \(d=e/\gcd(e,f)\).
For each prime \(t\mid m\), the inequality \(v_t(d)>0\) gives \(v_t(e)=v_t(d)+v_t(f)\ge v_t(m)+v_t(f)\).
Hence \(mf_m\mid e\mid p-1\).
Since \(\gcd(mf_m,f)=f_m\), the \(f\)-th power map on \(\mu_{mf_m}\) has image \(\mu_m\).
Finally, \(\mathcal H_p\) fixes \(\mu_{p-1}\), which contains \(\mu_{mf_m}\).
\end{proof}

\begin{lemma}[Dyadic coefficient cocycles]\label{red:dyadic-coefficient-cocycle}
Let \(\ell\) be an odd prime and \(C\le\overline{\langle\ell\rangle}\le\mathbb Z_2^\times\)
be closed, where \(\mathbb Z_2\) is the ring of \(2\)-adic integers.
Every continuous normalized semilinear \(2\)-cocycle
\(\kappa:C^2\to\mu_{2^\infty}=\bigcup_{a\ge0}\mu_{2^a}\), with the cyclotomic action and discrete
coefficients, has a finite-image continuous cochain \(c\) with
\(\partial c=\kappa\), \(c(1)=1\).
The finite quotient recording \(c\) may require a larger cyclotomic conductor.
\end{lemma}
\begin{proof}
The closure of \(\langle\ell\rangle\) is an infinite procyclic pro-\(2\) group,
so \(C=1\) or \(C\cong\mathbb Z_2\).
In the latter case, continuity and compactness make \(\kappa\) and its action
factor through \(C_{2^m}\) on \(\mu_{2^a}\).
In \(E=\mu_{2^a}\times_\kappa C_{2^m}\), a lift \(x\) of a generator \(\bar g\) satisfies
\(x^{2^{m+a}}=1\).
Thus, mapping a generator \(g\) of \(C_{2^{m+a}}\) to \(x\) splits the pulled-back
extension. Writing \(x^i=(b_i,\bar g^i)\) in the cocycle model gives
\(c(g^i)=b_i^{-1}\) on this quotient, with \(\partial c=\kappa\).
This quotient of \(C\) is recorded by sufficiently many roots of \(2\)-power order.
The case \(C=1\) is immediate.
\end{proof}

\sectionanchor{sec:det}\sectionanchor{sec:virtualbridge}\sectionanchor{red:mixed-sylow}

Let \(A,B\) be groups with normal subgroups \(X,L\), and fix
surjective homomorphisms \(\pi_A:A\to J\) and \(\pi_B:B\to J\)
with kernels \(X\) and \(L\), respectively. The fibre product
\(D=A\mathbin{\times_J}B\) consists of the pairs \((a,b)\)
satisfying \(\pi_A(a)=\pi_B(b)\). Thus, we put
\(D=A\mathbin{\times_J}B,\; K=X\times L\lhd D\).
The map \((a,b)\mapsto\pi_A(a)=\pi_B(b)\) has kernel \(K\)
and induces \(D/K\cong J\).
Suppose \(\chi\in\Irr(X)\) is \(A\)-invariant and
\(\beta\in\Irr(L)\) is \(B\)-invariant.
A simultaneous transport \(h=(a,b,\sigma)\) has
\(a\in\Aut(A)\), \(b\in\Aut(B)\), and a coefficient automorphism
\(\sigma\). Given \(j_h\in\Aut(J)\), we require
\(\pi_A\circ a=j_h\circ\pi_A\) and
\(\pi_B\circ b=j_h\circ\pi_B\).
The group action on \(D\) is
\((u,v)\mapsto(a(u),b(v))\).
Together, these actions define \(h\) on \(\Irr(D)\).
Throughout, \(\chi^h=\chi\) and \(\beta^h=\beta\). Write \(\vartheta=\chi\boxtimes\beta^\vee\), where \(\boxtimes\)
is the external tensor product.

\begin{proposition}\label{exc:bridge}
Let \(\Xi\) be a virtual character of \(D\) for which
\(\langle\Xi|_K,\vartheta\rangle_K=1.\)
Then, \(\vartheta\) has an ordinary extension \(V\) to \(D\), fixed
by each transport \(h\) with \(\Xi^h=\Xi\).
If \(K\le D_1\le D\), the construction with \(\Xi|_{D_1}\) gives \(V|_{D_1}\).
If \(c\in\Cen_D(K)\) acts by a common scalar \(\lambda\) on the two parts of \(\Xi\), then \(V(c)=\lambda I\).
In particular, if \(\Xi\) is inflated from \(D/C_0\), where \(C_0\lhd D\)
centralizes \(K\), then \(C_0\) acts trivially on \(V\).
If \(\langle\Xi|_K,\vartheta\rangle_K=-1\), the conclusion holds for
\(-\Xi\).
\end{proposition}

\begin{proof}
Let \(H_\pm\) afford the parts \(\Xi_\pm\) of \(\Xi=\Xi_+-\Xi_-\).
Choose a model \((U,\rho)\) of \(\vartheta\) and an associated projective representation \(T\) with factor set \(f\) on \(J\).
By \citeby[proof of Lemma~3.15, Step~3]{FeitMS}, on \(E_\pm=\operatorname{Hom}_K(U,H_\pm)\) put \(S_{\pm,d}(h)=H_\pm(d)hT_d^{-1}\).
Since \(m_\pm=\dim E_\pm\) satisfy \(m_+-m_-=1\), \(\eta(d)=\det(S_{+,d})/\det(S_{-,d})\) satisfies \(\delta\eta=f^{-1}\).
\phantomsection\label{exc:virtualdet}
Thus, the extension is \(V(d)=\eta(d)T_d\).
The common summands cancel in \(\eta\) by the same argument.
\(T_d\mapsto cT_d\) multiplies \(\eta(d)\) by \(c^{-1}\).
Hence, \([V]\) depends only on \(\Xi,\vartheta\).
For \(d\in D_1\), the restrictions \(H_\pm|_{D_1}\) give the same operators on \(E_\pm\).
Consequently, the construction for \(\Xi|_{D_1}\) gives \(V|_{D_1}\).
Given \(h\), the equations for \(E_\pm\) give
\(\operatorname{Hom}_K(U^h,H_\pm^h)\).
The operator \(S_{\pm,d}^h\) at \(d^h\) has determinant \(\sigma(\det S_{\pm,d})\), where \(\sigma\) is the coefficient part of \(h\).
If \(\Xi^h=\Xi\), \(\Xi_+^h=\Xi_+\) and \(\Xi_-^h=\Xi_-\).
Consequently, the extension \(V\) satisfies \(V^h\cong V\).
Given \(c\in\Cen_D(K)\) acting by \(\lambda\) on \(H_\pm\), take \(T_c=1\).
By \citeby[proof of Lemma~3.15, Step~5]{FeitMS}, the quotient at \(c\) is \(\lambda^{m_+-m_-}=\lambda\).
Thus, \(V(c)=\lambda I\).
If \(\Xi\) is inflated from \(D/C_0\), then \(\Xi_\pm\) are inflated from \(D/C_0\).
Hence, each \(c\in C_0\) gives \(\lambda=1\).
\end{proof}

\begin{corollary}[Transport with a common quotient twist]\label{red:twisted-extraction}
In the setting of {\rm Proposition~\ref{exc:bridge}}, let \(V_\Xi\) be the extension obtained by its determinant construction.
Suppose a simultaneous transport \(h\) fixes \(\vartheta\) and satisfies \(\Xi^h=\lambda_h\Xi\), where \(\lambda_h\) is a linear character of \(D/K\), inflated to \(D\).
Then \(V_\Xi^h\cong\lambda_h V_\Xi\).
If \(\Xi\) is an ordinary character, \(V_\Xi\) is its unique constituent lying over \(\vartheta\).
\end{corollary}
\begin{proof}
The determinant construction commutes with transport, so \(V_\Xi^h\cong V_{\Xi^h}\).
Tensoring \(H_\pm\) by \(\lambda_h\) multiplies \(S_{\pm,d}\) by \(\lambda_h(d)\).
Since \(m_+-m_-=1\), the quotient of determinants is multiplied by \(\lambda_h(d)\), proving the identity.
For ordinary \(\Xi\), its \(\vartheta\)-isotypic subspace has multiplicity one and affords this extension.
\end{proof}

\begin{corollary}\label{exc:projective}
Let \(\Xi\) satisfy the hypotheses of {\rm Proposition \ref{exc:bridge}}. Let
\(Q\) be an associated model of \(B\) for \(\beta\), with normalized
factor \(c\) inflated from \(J\). Then, \(A\) has a projective model
\(\mathcal P\) for \(\chi\) with the same factor \(c\). Given a
simultaneous transport \(h\) with \(\Xi^h=\Xi\), we have that the twist functions
\(\mu_h^{\mathcal P},\mu_h^Q\) agree on \(J\).
If \(\Xi\) is inflated from \(D/C_0\) as in
{\rm Proposition~\ref{exc:bridge}}, then for \((a,b)\in C_0\),
\(\mathcal P(a)=\lambda I\) and \(Q(b)=\lambda I\) for a scalar \(\lambda\).
\end{corollary}

\begin{proof}
Let \(U_\beta\) be the space of \(Q\), and take
\(H=(V\otimes U_\beta)^L\), with \(l\in L\) acting by
\(V(1,l)\otimes Q(l)\). As an \(X\)-module, \(H\) has character \(\chi\), since
\((U_{\beta}^\vee\otimes U_\beta)^L\) is the scalar endomorphism
space of \(U_\beta\).
Given \(a\in A\), choose \(b\in B\) with \(\pi_A(a)=\pi_B(b)\).
The operator \(V(a,b)\otimes Q(b)\) stabilizes \(H\).
Thus, we put \(\mathcal P(a)=(V(a,b)\otimes Q(b))|_H\).
The operator \(\mathcal P(a)\) is independent of \(b\).
Indeed, another lift is \(bl\) for \(l\in L\).
Thus, the extra factor \(V(1,l)\otimes Q(l)\) is trivial on \(H\).
The normalized factor \(c\) of \(Q\) is inflated
from \(J\), so \(c(b,l)=c(l,b)=1\).
Given \(\pi_A(a_i)=\pi_B(b_i)=j_i\), the product lift of
\(a_1a_2\) is \(b_1b_2\). Hence,
\(\mathcal P(a_1)\mathcal P(a_2)=c(j_1,j_2)\mathcal P(a_1a_2)\)
by the product laws for \(V,Q\). Since \(c\) is normalized on \(J\),
\(\mathcal P\) is associated to \(\chi\).

Let \(h\) be a simultaneous transport with \(\Xi^h=\Xi\). Write
\(V^h,Q^h,H^h\) for the corresponding \(h\)-twists. Then,
\(H^h\cong (V^h\otimes U_\beta^h)^L\).
By Proposition~\ref{exc:bridge}, we obtain an intertwiner \(S:V^h\to V\).
By \citeby[Lemma~1.4]{NSV}, we find an intertwiner
\(R:U_\beta^h\to U_\beta\) and a unique normalized function
\(\mu_h:B\to\overline{\mathbb Q}^{\,\times}\), constant on
\(L\)-cosets, with
\(RQ^h(b)R^{-1}=\mu_h(b)Q(b),\;\mu_h(1)=1\).
In particular, \(\mu_h(l)=1\) for \(l\in L\).
Thus, \(W=(S\otimes R)|_{(V^h\otimes U_\beta^h)^L}\) is an isomorphism onto \(H\).
For \(\pi_A(a)=\pi_B(b)\), the tensor product equations give
\(W\mathcal P^h(a)W^{-1}=\mu_h(b)\mathcal P(a)\) on \(H\).
By \citeby[Lemma~1.4]{NSV}, the correcting function for \(\mathcal P\) is \(\mu_h^A(a)=\mu_h(b)\).
Thus, the functions coincide on \(A/X\cong J\cong B/L\) as in \citeby[Definition~1.5(iv)]{NSV}.
Given a diagonal pair \((a,b)\in C_0\), the operator \(V(a,b)\)
is the identity. When \(b\) centralizes \(L\), Schur's lemma
makes \(Q(b)\) scalar. Thus, write \(Q(b)=\lambda_b I\).
Then, \(\mathcal P(a)=\lambda_b I_H\). Thus, \(\mathcal P(a)\) and
\(Q(b)\) have the same scalar \citebyparen[Definition~1.5(iii)]{NSV}.
\end{proof}

\begin{lemma}[Transfer to the natural triples]\label{red:natural-triple-transport}
Let \(X\lhd A=XH\), put \(M=X\cap H\), and choose \(P\in\Syl_p(X)\) with \(\N_X(P)\le M\).
Let \(\kappa:A\to\Aut(X)\) be conjugation, and put \(\Gamma=\kappa(A)_P\).
Suppose \(\chi\in\Irr(X)\), \(\psi\in\Irr(M)\) have equal mixed stabilizers in \(H\times\HH\), and
\((A_{\chi^{\HH}},X,\chi)_{\HH}\succeq_c(H_{\psi^{\HH}},M,\psi)_{\HH}\).
Then, for \(D=\Gamma_{\chi^{\HH}}=\Gamma_{\psi^{\HH}}\),
\((X\rtimes D,X,\chi)_{\HH}\succeq_c(M\rtimes D,M,\psi)_{\HH}\).
In particular, \(\kappa(A)=\Aut(X)\) gives the natural triples in {\rm Definition~\ref{def:inductive}}.
\end{lemma}
\begin{proof}
Since \(P\in\Syl_p(M)\) and \(M\lhd H\), Frattini gives \(H=M\N_H(P)\), hence \(A=X\N_H(P)\).
If \(x h\in\N_A(P)\), with \(h\in\N_H(P)\), then \(x\in\N_X(P)\le M\).
Thus, \(\N_A(P)=\N_H(P)\), so \(\Gamma\) normalizes \(M\).
The equal mixed stabilizers give \(H_{\psi^{\HH}}=H\cap A_{\chi^{\HH}}\) and the two definitions of \(D\) agree.
Applying Frattini to these orbit stabilizers yields
\(\kappa(A_{\chi^{\HH}})=\operatorname{Inn}(X)D\) and
\(\kappa(H_{\psi^{\HH}})=\operatorname{Int}_X(M)D\).

The conjugation maps of \(G=X\rtimes D\) and \(K=M\rtimes D\) have exactly these images.
If \((x,a)\in\Cen_G(X)\), then \(a=\operatorname{Int}(x^{-1})\in D\), so \(x\in\N_X(P)\le M\).
Hence, \(\Cen_G(X)\le K\), and \citeby[Theorem~2.9]{NSV} transfers the given comparison to \(G,K\).
\end{proof}

\begin{lemma}[A common central quotient]\label{red:common-central-section}
Let \(Z\le Z(E)\), let \(Z\le E_0\le E\), and put \(A=E/Z\), \(A_0=E_0/Z\).
Let \(D,D_0\) be ordinary representations of \(E,E_0\), respectively,
with the same scalar character \(\omega\) on \(Z\).
Choose a section \(s:A\to E\), with \(s(1)=1\).
The models \(P=D\circ s\) and \(P_0=D_0\circ s|_{A_0}\) have the same
factor set on \(A_0\).
Suppose that \(b\in\Aut(E)\) preserves \(Z,E_0\), and that a coefficient
automorphism \(\sigma\) gives equivalences
\(\sigma D\circ b\sim\kappa D\) and
\(\sigma D_0\circ b\sim\kappa|_{E_0}D_0\), for one linear character \(\kappa\) of \(E\).
Then their descended correcting functions agree on \(A_0\).
Any common centralizing lift in \(Z\) has scalar \(\omega\) in both models.
\end{lemma}
\begin{proof}
For \(a,c\in A\), put \(z(a,c)=s(a)s(c)s(ac)^{-1}\in Z\).
Multiplication in either ordinary model gives the factor
\(\alpha(a,c)=\omega(z(a,c))\), restricted to \(A_0\) for \(P_0\).
Here \(s(A_0)\subseteq E_0\), since \(E_0\) contains \(Z\).
Write \(\bar b\) for the induced automorphism of \(A\) and set
\(d_b(a)=b(s(a))s(\bar b(a))^{-1}\in Z\).
The stated equivalences give the function
\(\mu_{b,\sigma}(a)=\kappa(s(a))/\sigma(\omega(d_b(a)))\)
for both descended models.
Finally, evaluation at a common lift \(z\in Z\) gives \(\omega(z)I\).
These identities persist under pullback to the same acting group.
\end{proof}

Let \(N\lhd D\) be finite, \(J=D/N\), and let
\(\vartheta\in\Irr(N)\) be \(D\)-invariant. A mixed automorphism
\((a,\sigma)\) acts on \(\xi\) by
\(x\mapsto\sigma(\xi(a^{-1}x))\).
We fix a group \(\mathcal A\) of mixed automorphisms \(h=(a,\sigma)\)
with \(a(N)=N\) and \(\vartheta^h=\vartheta\).
Put \(F=\Q(\zeta_{|D|})\), and take the finite image of
\(\mathcal A\) on \(D,F\). For \(U\le D\) and
\(\xi\in\Irr(U)\), we have that all values of \(\xi\) lie in \(F\).
Adjoin the inner automorphisms \(\operatorname{Int}(d)\), for
\(d\in D\), with trivial coefficient part \(1\).
\(\operatorname{Int}(d)\) fixes \(\vartheta\) and every \(\xi\in\Irr(D)\).
Below, \(\mathcal A\) is this finite group.

\begin{lemma}
\label{red:multiplicity-ideal}
The integers
\(\bigl\langle\Xi|_N,\vartheta\bigr\rangle_N,\;
             \Xi\in(\mathbb Z\Irr(D))^{\mathcal A}\)
form an ideal \(d\mathbb Z\), where \(d>0\) divides \(|J|\).
The conditions on \(d,\vartheta\) are equivalent.
In \textup{(1)}, the character \(\vartheta\) has an \(\mathcal A\)-invariant
ordinary extension to \(D\). In \textup{(2)}, \(d=1\).
Finally, in \textup{(3)}, for every prime \(r\mid |J|\), some
\(\Xi\in(\mathbb Z\Irr(D))^{\mathcal A}\) satisfies
\(r\nmid\langle\Xi|_N,\vartheta\rangle_N\).
\end{lemma}
\begin{proof}
Put \(\mathcal V=(\mathbb Z\Irr(D))^{\mathcal A}\) and
\(m:\Xi\mapsto\langle\Xi|_N,\vartheta\rangle_N\).
Then, \(m:\mathcal V\to\mathbb Z\) is additive.
Thus, \(m(\mathcal V)=d\mathbb Z\) is an ideal of \(\mathbb Z\).
Put \(\Xi_0=\operatorname{Ind}_N^D\vartheta\). By
\citeby[proof of Theorem~6.2]{IsaacsCT} and \(D\)-invariance of
\(\vartheta\), we have \(\Xi_0|_N=|J|\vartheta\). Given \(h\in\mathcal A\), \((\operatorname{Ind}_N^D\vartheta)^h=\operatorname{Ind}_N^D(\vartheta^h)\)
and \(\vartheta^h=\vartheta\).
Thus, \(\Xi_0\in\mathcal V\) and \(m(\Xi_0)=|J|\).
Consequently, \(d>0\) and \(d\mid |J|\).
An \(\mathcal A\)-invariant extension \(\widehat\vartheta\) to
\(D\) satisfies \(m(\widehat\vartheta)=1\), so \(d=1\).
If \(d=1\), some \(\Xi\in\mathcal V\) has \(m(\Xi)=1\), so (3) holds.
Conversely, (3) gives \(r\nmid d\) for every \(r\mid|J|\).
Since \(d\mid|J|\), we have \(d=1\). Thus, some \(\Xi\in\mathcal V\)
satisfies \(m(\Xi)=1\). Proposition~\ref{exc:bridge} with
\((A,X,B,L,\beta)=(D,N,J,1,1)\) gives an extension of
\(\vartheta\). Each element of \(\mathcal A\) acts on the quotient
\(J=D/N\), so the extension is \(\mathcal A\)-invariant.
\end{proof}

\sectionanchor{red:cyclic-block}
\begin{proposition}[A cyclic Sylow comparison]\label{exc:e7-cyclic}
\leavevmode\hypertarget{work-E7T198}{}
Let \(X\) be a finite perfect group, \(\ell\) an odd prime, and
\(P\in\Syl_\ell(X)\) nontrivial and cyclic. Let \(P[\ell]\)
be its subgroup of order \(\ell\). Suppose
\(\N_X(P[\ell])=\N_X(P)=M\), or equivalently that \(P\)
is the unique Sylow \(\ell\)-subgroup of \(\Cen_X(P[\ell])\).
There is an \(\Aut(X)_P\times\mathcal H_\ell\)-equivariant bijection \(\Omega:\Irr_{\ell'}(X)\to\Irr_{\ell'}(M)\) with {\rm \hyperref[eq:triple]{the \(\succeq_c\) relation}} at \((\chi,\Omega(\chi))\).
For each \(\chi\in\Irr_{\ell'}(X)\) some \(\varepsilon_\chi\in\{1,-1\}\) gives \(\chi(m)=\varepsilon_\chi\Omega(\chi)(m)\) at all \(\ell\)-singular \(m\in M\).
\end{proposition}
\begin{proof}
Put \(Z_1=P[\ell]\), \(C_1=\Cen_X(Z_1)\). Frattini's argument gives \(\N_X(Z_1)=C_1M\), so the normalizer hypothesis is equivalent to \(P\lhd C_1\) \citebyparen[Lemma~1.13]{IsaacsFGT}. Transfer to \(P\) sends a central \(z\in P\) to \(z^{[X:P]}\); perfectness therefore gives \(P\cap\Z(X)=1\). Since \(O_\ell(X)\) is cyclic, its automorphism group is abelian; hence it is central and trivial. Fusion control and transfer give \([P,M]=P\cap X'=P\) \citebyparen[Lemma~5.12 and Theorem~5.20]{IsaacsFGT}.

Let \(\Delta=\Aut(X)_P\), \(K=(X\times M)/\operatorname{diag}\Z(X)\), and let \(A\) act on \(X\) by translations and \(\Delta\). The epimorphism \(\pi:(X\times M)\rtimes\Delta\to A\) sends \((x,m;d)\) to \(t\mapsto x\,d(t)m^{-1}\). A translation fixing \(1\) has \(x=m\) and acts by \(\operatorname{inn}(m)\). Thus its kernel is \(\operatorname{diag}\Z(X)\), \(A=K\Delta\), and \(A/K\cong\Delta/\operatorname{Inn}_X(M)\).

Let \(\mathcal B\) be the full-defect blocks of \(X\), with correspondents \(c_b\) in \(M\). Cyclic-defect characters have height zero \citebyparen{ExcDadeCyclic}, so these blocks exhaust the two \(\ell'\)-degree sets. For each pair, \cite[Theorem~1.10 and \S7]{KLcyclic} supplies Rouquier's complex \(C_b^\bullet\), with modules \(U_b,V_b\) over the minimal coefficient ring \(\mathcal O_b\) and root \(r_b\) chosen below. Its split Euler character is \(\Theta_b=\sum_{\chi\in\Irr(b)}\varepsilon_b(\chi)\chi\boxtimes\Omega_b(\chi)^\vee\), where \(\varepsilon_b(\chi)=\pm1\) and \(\Omega_b\) is a bijection \citebyparen[Lemma~2.1]{KLcyclic}. Descent to \(\mathcal O_b\) makes \(\Omega_b\) equivariant under \((\mathcal H_\ell)_b\) by \cite[Theorem~1.6 and Corollary~1.11]{KLcyclic}. Put \(\Theta=\sum_b\Theta_b\).

Fix \(K\le A_0\le A\) with \(\ell\nmid|A_0/K|\), and put \(k_0=\F_\ell\). Choose a finite extension \(k/k_0\) splitting all groups and endomorphism-division fields used below, simultaneously for the finitely many \(A_0\). Use \(b,c_b\) also for their reductions in \(kX,kM\), and put \(A_b=kXb\), \(B_b=kMc_b\). The idempotent \(e=\sum_b e_b\) on \(kX\), with \(e_b(y)=byc_b\), commutes with \(K\) by centrality of the block idempotents. Since \(c_b=\operatorname{Br}_{Z_1}(b)\) by \cite[proof of Theorem~1.10]{KLcyclic}, Brauer correspondence commutes with \(\Delta\) and residue Frobenius \(F_\ell\). Thus \(e\) commutes with \(A_0,F_\ell\), and its image descends to a summand \(Y\) of the permutation module \(k_0X\), with \(k\otimes_{k_0}Y=e(kX)\).

The cited construction, using \(O_\ell(X)=1\) and \(M=\N_X(Z_1)\), gives the unique nonprojective summand class \([U_b]\) in \(bkXc_b\), with vertex \(\Delta P=\{(p,p):p\in P\}\). Green correspondence gives multiplicity \(1\) in \((kXb)|_{X\times M}\), hence in \(e(kX)\) \citebyparen{GreenTransfer}. The central \(\ell'\)-subgroup \(Z_\Delta=\operatorname{diag}\Z(X)\) acts trivially. Thus \(e_Z=|Z_\Delta|^{-1}\sum_{z\in Z_\Delta}z\) identifies \(k[X\times M]e_Z\) with \(kK\), preserving multiplicities and projective covers. For \(h\in\Delta\cup\{F_\ell\}\), Brauer correspondence and uniqueness give \({}^hU_b\cong U_{h(b)}\); the quotient identification is also \(h\)-equivariant.

For a \(k_0A_0\)-module \(Y_0\), put \(E=\operatorname{End}_{k_0K}(Y_0)\), \(S=E/J(E)\), and \(H=A_0/K\). Averaging gives a surjection \(E^H\to S^H\) with nilpotent kernel. Since \(k_0\) is finite and \(k\) splits the division fields, \(k\otimes S\) is the split semisimple quotient of \(k\otimes E\). An \(H,F_\ell\)-stable collection of its whole matrix factors therefore descends to an idempotent of \(S^H\), which lifts in \(E^H\). Conjugacy of lifts by \(1+J(E)\) preserves the chosen \(K\)-multiplicities \citebyparen[Proposition~9.1.1]{EtingofRep}. Applying this to \(Y\) selects an \(A_0\)-summand \(U\) with split restriction \(\bigoplus_bU_b\).

Choose a projective cover \(T\to U\) over \(k_0A_0\). For \(J_K=J(k_0K)\), the ideal \(J_Kk_0A_0\) is nilpotent, and the quotient is strongly \(H\)-graded with semisimple identity component \(k_0K/J_K\). Since \(\ell\nmid|H|\), \cite[Corollary~3.5.3]{NVGraded} gives \(J(k_0A_0)=J_Kk_0A_0\). Thus restriction to \(K\) preserves projective covers; separability preserves them on extension to \(k\).

For \((b,c_b)\), label the simple \(A_b\)-modules by \(I_b\). The construction in \cite[\S7, proof of Theorem~1.10]{KLcyclic} gives
\(T_b=\bigoplus_{i\in I_b}A_be_{\rho(i)}\otimes_k f_{\delta(i)}B_b\) and
\(V_b=\bigoplus_{i\in I_{b,1}}A_be_{\rho(i)}\otimes_k f_{\delta(i)}B_b\),
where \(\rho\) permutes \(I_b\) and \(\delta\) bijects it with the labels of \(B_b\). Distinct simple tops make these summands multiplicity-free; distinct block pairs have distinct central idempotents. Thus \(I_{b,1}\) selects whole factors of the split semisimple endomorphism quotient for \(T\).

Choose the root \(r_b\) of \(\mathcal T_b\) at its exceptional vertex, if present. Otherwise the tree has \(\ell-1\) edges \citebyparen[proof of Lemma~7.2]{KLcyclic}. Use its centre when this is a vertex; for a central edge, use the endpoint in the component with fewer vertices after removing that edge. The total number of vertices is odd, namely \(\ell\), so this choice is invariant. Hence \(h(r_b)=r_{h(b)}\). The subset \(I_{b,1}\) is determined by distances from \(r_b\) and the functors \(U_b^\vee\otimes_{A_b}-\), \(U_b\otimes_{B_b}-\). Their transport under \(h\in\Delta\cup\{F_\ell\}\) gives \(h(I_{b,1})=I_{h(b),1}\) and \({}^hV_b\cong V_{h(b)}\).

Apply the invariant-idempotent argument to \(T\) and these factors. It selects a projective \(k_0A_0\)-summand \(V\) with split restriction \(\bigoplus_bV_b\). Both \(U,V\) are \(\ell\)-permutation modules, since \(U\mid k_0X\) and \(V\) is projective. Let \(\widehat U_{A_0},\widehat V_{A_0}\) be their unique lifts over \(\mathbb Z_\ell\). In a common splitting system \((\mathbb F,\mathcal O',k')\), with \(k'\supseteq k\), write \(\widehat U_b,\widehat V_b\) for the lifted terms of \(C_b^\bullet\). Uniqueness identifies the \(K\)-restrictions with their sums. Their difference therefore restricts to \(\Theta\). Transport and uniqueness also give \(\Theta^\Delta=\Theta\), hence equivariance of \(\Omega_b\) across block orbits. The lifted virtual character is \(\mathbb Q_\ell\)-valued, so \cite[Lemma~3.3(b)]{KLcyclic} makes it \(\mathcal H_\ell\)-fixed. This supplies an invariant lift of \(\Theta\) for every \(\ell'\)-subgroup \(A_0/K\), and proves \(\Theta^{\mathcal H_\ell}=\Theta\).

If \(A_1/K\) is an \(\ell\)-group, every constituent \(\vartheta\) of \(\Theta\) has \(\ell'\)-degree and determinant of \(\ell'\)-order: its determinant is trivial on \(X\) by perfectness and on \(P\) by \([P,M]=P\). Corollary~8.16 of \cite{IsaacsCT} gives its unique extension \(\widetilde\vartheta\) of determinantal \(\ell'\)-order to \((A_1)_\vartheta\). Induce these extensions over the \(A_1\)-orbits, with the signs in \(\Theta\). The resulting \(\Xi_1\) restricts to \(\Theta\); uniqueness makes it independent of representatives and \(\mathcal H_\ell\)-fixed.

Put \(J=A/K\). For each prime \(v\mid|J|\), choose \(J_v\in\Syl_v(J)\) and its preimage \(A_v\). The preceding constructions give an \(\mathcal H_\ell\)-fixed lift \(\Xi_v\) of \(\Theta\) there. Thus \(\Phi_v=\operatorname{Ind}_{A_v}^A\Xi_v\) is fixed and \(\Phi_v|_K=[J:J_v]\Theta\). For a matched \(\vartheta=\chi\boxtimes\psi^\vee\), let \(A_\vartheta=\operatorname{Stab}_A(\vartheta)\) and \(\varepsilon_\chi=\pm1\) be its coefficient. For every \(v\mid|A_\vartheta/K|\), the virtual character \(\varepsilon_\chi\Phi_v|_{A_\vartheta}\) has multiplicity \([J:J_v]\), prime to \(v\), at \(\vartheta\). It is fixed by all joint transports from \(\Delta\times\mathcal H_\ell\): group parts act by inner conjugation in \(A\), and coefficient parts fix \(\Phi_v\). Lemma~\ref{red:multiplicity-ideal} therefore gives an invariant ordinary extension \(V_\vartheta\) to \(A_\vartheta\); when \(A_\vartheta=K\), use \(\vartheta\).

Equivariance gives equal full mixed stabilizers of \(\chi,\psi\). Put \(I=\Delta_\chi=\Delta_\psi\). Pull back \(V_\vartheta\) along \(\pi\) on \(B_I=(X\times M)\rtimes I\). Its restriction is \(\chi\boxtimes\psi^\vee\), and its character is fixed by every diagonal joint stabilizer. Its kernel contains \(\ker(\pi|_{B_I})=\{(x,x;\operatorname{Int}(x^{-1})):x\in M\}\), precisely the diagonal image of the centralizer in \(X\rtimes\Delta_{\chi^{\mathcal H_\ell}}\). Proposition~\ref{prop:diag-triple} gives \(\succeq_c\), including common centralizer scalars and mixed functions. Also \(M<X\), since \(O_\ell(X)=1\) and \(P\ne1\).

For the value comparison, put \(W_b=bkX(1-c_b)\). Vertices of \(kX=\operatorname{Ind}_{\Delta M}^{X\times M}1\) are conjugate into \(\Delta P\), so every nontrivial vertex contains a conjugate of \(\Delta Z_1\). But \(W_b(\Delta Z_1)=c_bk\Cen_X(Z_1)(1-c_b)=0\), by \(\operatorname{Br}_{Z_1}(b)=c_b\). Thus \(W_b\) is projective \citebyparen[Theorem~3.2]{BrouePermutation}. Since \(bkXc_b\) has only \(U_b\) and projective summands, \(kXb\cong U_b\oplus Q_{b,k}\) with \(Q_{b,k}\) projective. Uniqueness of permutation lifts gives \((\mathcal O'Xb)|_{X\times M}\cong\widehat U_b\oplus Q_b\). Hence \(\Theta_b-\Pi_b=-\operatorname{char}(Q_b)-\operatorname{char}(\widehat V_b)\) is virtual projective, where \(\Pi_b\) is the regular block-bimodule character. The difference vanishes at \((x,m)\) when \(m\) is \(\ell\)-singular \citebyparen[Theorem~36]{SerreLinear}. Comparing the \(\chi\)-coefficients in \(\Pi_b=\sum_{\chi\in\Irr(b)}\chi\boxtimes(\chi|_M)^\vee\) and \(\Theta_b\) gives
\phantomsection\label{red:cyclic-singular-values}
\(\chi(m)=\varepsilon_b(\chi)\Omega_b(\chi)(m)\).\qedhere
\end{proof}

\begin{corollary}
\label{red:simple-cyclic-normalizer}
Let \(S\) be nonabelian finite simple and \(p\) odd. Let
\(1\ne Q\in\Syl_p(S)\) be cyclic. Suppose
\(\N_S(Q[p])=\N_S(Q),\)
where \(Q[p]\) is the subgroup of order \(p\).
Then, \(\imn(S,p)\) holds on the universal cover \(X\), with the
Sylow normalizer \(\N_X(P)\) for \(P\in\Syl_p(X)\). In particular,
\(\imn(S,p)\) holds when \(|Q|=p\), for arbitrary \(\Out(S)\).
\end{corollary}
\begin{proof}
Put \(X_0=X/\Z(X)_p\) and let \(\pi_0:X_0\to S\) be the covering map.
Write \(C=\ker\pi_0\) of \(p'\)-order and take \(P_0\in\Syl_p(X_0)\) above \(Q\).
By \citeby[Theorems~3.8 and~3.12]{IsaacsFGT}, \(\pi_0^{-1}(Q)=C\times P_0\) and \(\pi_0^{-1}(Q[p])=C\times P_0[p]\).
Since both \(p\)-factors are characteristic, \(\N_{X_0}(P_0)=\N_{X_0}(P_0[p])\) by the hypothesis on \(Q\).
Proposition~\ref{exc:e7-cyclic} gives the comparison on \(X_0,\N_{X_0}(P_0)\), and \citeby[Lemma~5.1]{JohDefining} gives it on \(X,\N_X(P)\).
At \(|Q|=p\), the hypothesis holds since \(Q[p]=Q\).
\end{proof}
\begin{lemma}\label{red:toral-cyclic-centralizer}
Let \(\mathbf G\) be connected reductive with Frobenius \(F\),
and let \(\ell\) be odd and nondefining. Suppose
\(P\in\Syl_\ell(\mathbf G^F)\) is cyclic and nontrivial, and
\(P\le\mathbf T\) for an \(F\)-stable maximal torus \(\mathbf T\).
For a generator \(x\) of \(P[\ell]\), we let
\(W_x\le W(\mathbf G,\mathbf T)\) be the stabilizer of \(x\). If \(\ell\nmid |W_x|\), 
\(C_{\mathbf G}(x)=C_{\mathbf G}(P),\;
 N_{\mathbf G^F}(P[\ell])=N_{\mathbf G^F}(P)\).
In particular, we let \(\mathbf G\) be semisimple with Weyl group
\(W\) and fundamental degrees \(m_1,\ldots,m_n\). For split
\(F\), we put \(u=q\). For \(F\) twisted by opposition, we put
\(u=-q\). Suppose \(\ell\nmid q|W|\) and
\(d=\operatorname{ord}_\ell(u)>1\) divides exactly one degree
\(m_i\), counted with multiplicity. Then, every
\(P\in\Syl_\ell(\mathbf G^F)\) is cyclic. Given \(P\), both conclusions above hold.
\end{lemma}
\begin{proof}
Write \(|P|=\ell^a\), and write \(\mathbf T[\ell^a]\) additively. Since \(x\in\mathbf T^F\), its
Weyl stabilizer \(W_x\) is \(F\)-stable. Choose an integer \(c\)
with \(c|W_x|\equiv1\bmod\ell^a\). The operator \(e=c\sum_{w\in W_x}w\) is an
\(F\)-equivariant idempotent, and \(W_x\) fixes
\(e(\mathbf T[\ell^a])\). The group \(\mathbf T^F\) is abelian and contains the Sylow
\(\ell\)-subgroup \(P\). Thus, \(\mathbf T[\ell^a]^F=P\), and
\(e(P)\subseteq P\). \(e(x)=x\). Since \(P\) is cyclic,
every endomorphism \(f:P\to P\) with \(f(x)=x\) is invertible.
Thus, the idempotent \(e|_P\) is \(\operatorname{id}_P\), and
\(w(t)=t\) for \(w\in W_x\) and \(t\in P\).
Let \(\alpha\) be a root of \(\mathbf G\) relative to
\(\mathbf T\) with \(\alpha(x)=1\). Its reflection \(s_\alpha\)
lies in \(W_x\), so the reflection formula gives, for \(t\in P\),
\(\alpha^\vee(\alpha(t))=1\). The kernel of \(\alpha^\vee\) has exponent dividing \(2\), since
\(\langle\alpha,\alpha^\vee\rangle=2\). Thus, \(\alpha(t)=1\),
as \(\alpha(t)\) has \(\ell\)-power order and \(\ell\) is odd.
By \citeby[Theorem~14.2]{MalleTesterman}, we obtain \(C_{\mathbf G}(x)^\circ\)
from \(\mathbf T\) and the root groups \(U_\alpha\) with \(\alpha(x)=1\).
Consequently, \(C_{\mathbf G}(x)^\circ\le C_{\mathbf G}(P)\).
\citeby[Theorem~14.2(b)]{MalleTesterman} gives \(C_{\mathbf G}(x)\)
from \(C_{\mathbf G}(x)^\circ\) and representatives of \(W_x\) in \(N_{\mathbf G}(\mathbf T)\).
Since \(W_x\) fixes \(P\) pointwise, \(C_{\mathbf G}(x)=C_{\mathbf G}(P)\).
Thus, \(P\) is central and Sylow in \(C_{\mathbf G^F}(P[\ell])\).
Since \(P\) is characteristic there, its normalizer contains \(N_{\mathbf G^F}(P[\ell])\).
Conversely, \(P[\ell]\) is characteristic in \(P\), so \(N_{\mathbf G^F}(P[\ell])=N_{\mathbf G^F}(P)\).

Write \(e=\operatorname{ord}_\ell(q)\). By \citeby[Corollary~24.6]{MalleTesterman},
the nondefining factors are \(q^{m_i}-1\) for split \(F\)
and \(q^{m_i}-(-1)^{m_i}\) under opposition. Indeed, in degree
\(m_i\), opposition acts on invariants by \((-1)^{m_i}\) since it acts as \(-w_0\).
Each factor is proportional to \(u^{m_i}-1\).
The factor \(\Phi_d(u)\) is proportional to \(\Phi_e(q)\) since \(u=\pm q\) and
\(\ell\) is odd. Thus, \(\Phi_e\) has multiplicity \(1\) in the generic order.
Since \(\ell\nmid 2|W|\), \citeby[Theorem~25.14]{MalleTesterman} gives cyclic \(P\) in a Sylow \(e\)-torus \(\mathbf S\). For simple simply connected \(\mathbf G\), \citeby[Proposition~2.2 and its proof]{MalleSemisimpleSubnormalisers} gives \(C_{\mathbf G}(x)=C_{\mathbf G}(P)=C_{\mathbf G}(\mathbf S)\) and \(N_{\mathbf G^F}(P[\ell])=N_{\mathbf G^F}(P)=N_{\mathbf G^F}(\mathbf S)\). In general, take an \(F\)-stable maximal torus \(\mathbf T\) of \(C_{\mathbf G}(\mathbf S)\) by \citeby[Corollaries~8.13(a) and~21.12]{MalleTesterman}. Then \(\mathbf S\le\mathbf T\), so the first part applies since \(\ell\nmid|W_x|\).
\end{proof}


\begin{lemma}
\label{red:prescribed-pairs}
Suppose \(X\) is finite, \(R\in\Syl_p(X)\),
\(\Gamma\leq\Aut(X)_R\), and \(\N_X(R)\leq M<X\) is
\(\Gamma\)-stable. Given \(X,M,\Gamma\), take {\rm \hyperref[eq:triple]{the \(\succeq_c\) relation}} and \(\HH\).
Let \(F:\mathcal X\longrightarrow\mathcal Y\) be a
\(\Gamma\times\HH\)-equivariant bijection between stable subsets of
\(\Irr(X)\) and \(\Irr(M)\), satisfying {\rm \hyperref[eq:triple]{the \(\succeq_c\) relation}} at
every pair. Also, let \(f:\mathcal X_0\longrightarrow\mathcal Y_0\)
be another such bijection on \(\Gamma\times\HH\)-stable subsets
\(\mathcal X_0\subseteq\mathcal X\) and
\(\mathcal Y_0\subseteq\mathcal Y\). Then, \(f\) extends to an
equivariant bijection \(\mathcal X\longrightarrow\mathcal Y\)
satisfying {\rm \hyperref[eq:triple]{the \(\succeq_c\) relation}} at every pair.
\end{lemma}

\begin{proof}
On \(\mathcal X_0\), take \(f\). From \(x_0\notin\mathcal X_0\), set \(y_0=F(x_0)\).
If \(y_j\in\mathcal Y_0\), put \(x_{j+1}=f^{-1}(y_j)\) and \(y_{j+1}=F(x_{j+1})\).
The partial map \(f^{-1}F\) is injective with image in \(\mathcal X_0\), so the path from \(x_0\) cannot repeat.
It ends at \(y_r\in\mathcal Y\setminus\mathcal Y_0\).
From \(y\notin\mathcal Y_0\), the inverse path alternates \(F^{-1},f\) and ends in \(\mathcal X\setminus\mathcal X_0\) by injectivity of \(fF^{-1}\).
Thus, the endpoint bijection is \(\Gamma\times\HH\)-equivariant by equivariance of \(F,f\).

Along the path, \(B\le\Gamma\times\HH\) is the common stabilizer.
Set \(I=\{\gamma:(\gamma,1)\in B\}\), \(D=\operatorname{pr}_\Gamma B\), and \(C=\Cen_{X\rtimes D}(X)\).
Thus, \(C\le M\rtimes I\), and the models are on \(X\rtimes I,M\rtimes I\).
At a shared vertex \(\eta\), \citeby[Remark~1.3]{NSV} gives \(\mathcal P_2\sim u\mathcal P_1\), with \(u\) on \(I\) and \(u(1)=1\).
By \citeby[Corollary~1.2]{NSV}, both matrices at \(i\in I\) have finite order, so \(u(i)\) does too.
Extend \(u\) by inflation to \(X\rtimes I\).
By \citeby[Lemma~1.6]{NSV}, scale the later pair \((\mathcal Q,\mathcal Q')\) by \(u^{-1}\) within \(\succeq_c\).
Align both bases at \(\eta\).
Thus, the factors on \(I\), scalars on \(C\) and twists on \(B\) coincide along the path.
Thus, \((x_0,y_r)\) satisfies \(\succeq_c\). Together with \(f\) on \(\mathcal X_0\), this gives the comparison.
\end{proof}
\sectionanchor{sec:idx}
Given \(X\lhd Y\) with \(|Y:X|=2\), we let \(X\) be perfect with nonabelian simple quotient \(X/\Z(X)\).
Suppose that conjugation induces
\(Y/\Z(X)\simeq\Aut(X)\). The kernel of \(Y\to\Aut(X)\) is
\(\Cen_Y(X)\), so \(\Cen_Y(X)=\Z(X)\). Put \(Z=\Z(X)\).
The automorphisms induced by \(Y\) can act nontrivially on \(Z\).
Fix an odd prime \(p\mid|X/Z|\), and let \(R\in\Syl_p(X)\). Since \(|Y:X|=2\), we deduce that the subgroup
\(R\) also belongs to \(\Syl_p(Y)\). Put \(B=\N_Y(R)\).
By the Frattini argument \citebyparen[Lemma~1.13]{IsaacsFGT},
\(Y=XB\), so \(B\setminus X\ne\varnothing\).
Put \(\Gamma=\Aut(X)_R=B/Z\).
Let \(B\le U\le Y\), and put \(M=X\cap U\). Assume \(M<X\).
Since \(B\) meets both \(X\)-cosets, we deduce that \(U/M\cong Y/X\cong C_2\).
Thus, \(M\lhd U\) and \(|U:M|=2\). \(B\)
normalizes \(M\), and \(B\cap X=\N_X(R)\) lies in \(M\).
Consequently, \(M\) is \(\Gamma\)-stable and contains
\(\N_X(R)\).

Write \(\varepsilon\) for the nontrivial linear character of
\(Y/X\), inflated to \(Y\), and for its restriction to \(U\).
Choose \(b\in B\setminus X\), and let \(c\) denote the action
of conjugation by \(b\) on \(\Irr(X)\) and \(\Irr(M)\).
Any other choice lies in \(b(B\cap X)\), where
\(B\cap X=\N_X(R)\subseteq M\). Thus, \(c\) is independent of \(b\), and \(c^2\) fixes \(\Irr(X)\) and \(\Irr(M)\). Given \(\sigma\in\HH\) and
\(\theta\in\Irr(X)\cup\Irr(M)\), \(({}^c\theta)^\sigma={}^c(\theta^\sigma)\). For
\(\eta\in\Irr(Y)\cup\Irr(U)\), \((\varepsilon\eta)^\sigma=\varepsilon\eta^\sigma\).
Set \(\mathcal E_Y=\{\eta\in\Irr_{p'}(Y):\varepsilon\eta\ne\eta\}\)
and \(\mathcal E_U=\{\eta'\in\Irr_{p'}(U):\varepsilon\eta'\ne\eta'\}\).
Next, we put \(\mathcal D_X=\{\chi\in\Irr_{p'}(X):{}^c\chi\ne\chi\}\)
and \(\mathcal D_M=\{\psi\in\Irr_{p'}(M):{}^c\psi\ne\psi\}\).
Thus, multiplication by \(\varepsilon\) acts freely on
\(\mathcal E_Y\) and \(\mathcal E_U\), while \(c\) acts
freely on \(\mathcal D_X\) and \(\mathcal D_M\). Given \(\eta\in\mathcal E_Y\), we put \(\chi=\eta|_X\). Then, \(\chi\)
is irreducible with central character \(\lambda\) on \(Z\). Call
\(\lambda\) the central character of \(\eta\) on \(Z\), even when
\(Z\) is not central in \(Y\). Follow the analogous convention on
\(\mathcal E_U\). Similarly, for \(\chi\in\mathcal D_X\), take its central
character \(\lambda_\chi\). Under \(c\), \(\lambda_\chi\) may change.

\begin{proposition}\label{pr:index-two}
Let \(f_E:\mathcal E_Y\to\mathcal E_U\) and
\(f_D:\mathcal D_X\to\mathcal D_M\) be bijections. Suppose that \(f_E,f_D\) are \(\HH\)-equivariant. Also, suppose that
\(f_E(\varepsilon\eta)=\varepsilon f_E(\eta)\) for
\(\eta\in\mathcal E_Y\), and \(f_D({}^c\chi)={}^c f_D(\chi)\)
for \(\chi\in\mathcal D_X\). Suppose that \(\eta\) and
\(f_E(\eta)\) have the same central character on \(Z\), as do
\(\chi\) and \(f_D(\chi)\). Then, \(f_E,f_D\) induce a
\(\Gamma\times\HH\)-equivariant bijection
\(F:\Irr_{p'}(X)\to\Irr_{p'}(M)\) satisfying {\rm \hyperref[eq:triple]{the \(\succeq_c\) relation}}.
For orbit unions \(\mathcal O_E,\mathcal O_D\), the same holds with
\(f_E,f_D\) defined only on \(\mathcal O_E,\mathcal O_D\), respectively.
\end{proposition}
\begin{proof}
By \citeby[Theorem~4.3]{GomezTabernerSporadic}, restriction to \(X\) gives \(\chi\) or \(\chi+{}^c\chi\), and similarly on \(M\). By \citeby[Corollaries~6.17 and~11.22]{IsaacsCT}, a fixed \(\chi\) has extensions \(\eta,\varepsilon\eta\). By \citeby[Theorem~6.11]{IsaacsCT}, a moving \(\chi\) gives \(\eta(1)=2\chi(1)\). Since \(p\ne2\), the degrees have equal \(p\)-parts. Thus, on \(X,M\) the fixed parents correspond to \(\mathcal E_Y/\langle\varepsilon\rangle,\mathcal E_U/\langle\varepsilon\rangle\), respectively. The other parents form \(\mathcal D_X,\mathcal D_M\).
The map \(f_E\) induces a bijection
\(\overline f_E:\mathcal E_Y/\langle\varepsilon\rangle
\to\mathcal E_U/\langle\varepsilon\rangle\). Together with \(f_D\), the map \(\overline f_E\) gives the base
bijection \(F\). Since \(B\cap X\) acts by inner automorphisms,
\(B\cap X\) fixes \(\Irr(X)\) and \(\Irr(M)\). The other \(B\)-coset acts by \(c\). Thus, \(F\) is
\(\Gamma\times\HH\)-equivariant. For \(\chi\in\Irr_{p'}(X)\) and \(\psi=F(\chi)\), equivariance gives
\((\Gamma\times\HH)_\chi=(\Gamma\times\HH)_\psi\).
Thus, the projection to \(\Gamma\) is \(D=\Gamma_{\chi^{\HH}}=\Gamma_{\psi^{\HH}}\).

Put \(B_D=\{b\in B:bZ\in D\}\). Thus,
\(Y_D:=Y_{\chi^{\HH}}=XB_D\) and \(U_D:=U_{\psi^{\HH}}=MB_D\).
\(Y_D=XU_D\), \(X\cap U_D=M\) and \(\Cen_{Y_D}(X)=Z\le U_D\).
By the common mixed stabilizer on \(\Gamma\), the stabilizers in
\(U_D\times\HH\) of \(\chi,\psi\) agree.
If \(\chi\) is \(Y\)-invariant, choose the matched extensions
\(\widetilde\chi,\widetilde\psi=f_E(\widetilde\chi)\) on \(Y,U\).
Both factors are \(1\) and the scalars on \(Z\) agree.
Given \(\sigma\in\HH\) with \(\chi^\sigma=\chi\), \(f_E\)-equivariance gives
\(\widetilde\chi^\sigma=\varepsilon^e\widetilde\chi\) and
\(\widetilde\psi^\sigma=\varepsilon^e\widetilde\psi\) for the same \(e\in\{0,1\}\).
Since each group part \(u\in U_D\) acts by inner automorphisms on
\(Y,U\), the common twist is \(\varepsilon^e\).

Otherwise, the ordinary inertia groups are \(X,M\).
Thus, the models share scalars at \(Z\), with ordinary quotients
\(X/X=M/M=1\). By \citeby[Lemma~1.4]{NSV},
both comparison functions are \(1\), including at stabilizer elements in
\((U_D\setminus M)\times\HH\).
Thus, \citeby[Definition~1.5]{NSV} gives \(\succeq_c\) on
\(Y_D,U_D\) in both cases.
Since \(U=M\N_Y(R)\), the equal mixed stabilizers on \(\Gamma\) give equal mixed stabilizers on \(U\).
\phantomsection\label{eq:idx-mult}
Apply Lemma~\ref{red:natural-triple-transport} with \(A=Y\), \(H=U\), \(P=R\); conjugation by \(Y\) induces \(\Aut(X)\).
\end{proof}

Let \(A\) be a finite Galois image of \(\HH\), acting on a set
\(\mathcal V\). Let \(c\) be a free involution on \(\mathcal V\),
with \(a(cv)=c(av)\) for \(a\in A\) and \(v\in\mathcal V\). If
\(P\subseteq\mathcal V\) is a \(c\)-orbit, we let \(A_P\) be its
setwise stabilizer. Choosing \(v\in P\) defines a homomorphism
\(e_P:A_P\to\mathbf Z/2,\;
             a v=c^{e_P(a)}v\).
The map \(e_P\) is independent of the choice of \(v\in P\), since
\(a(cv)=c(av)\) for \(a\in A_P\). For \(a,b\in A_P\),
the identity \(abv=c^{e_P(a)+e_P(b)}v\) shows that \(e_P\) is
a homomorphism. \(v\) has stabilizer
\(\{(a,c^{e_P(a)}):a\in A_P\}\) in \(A\times\langle c\rangle\).

\begin{lemma}\label{lem:idx-orbit}
Let \(\mathcal O,\mathcal O'\) be transitive \(A\)-orbits of pairs.
Write \(\mathcal V_{\mathcal O},\mathcal V_{\mathcal O'}\) for their
point sets. Then, an \(A\times\langle c\rangle\)-equivariant bijection
\(\mathcal V_{\mathcal O}\to\mathcal V_{\mathcal O'}\) exists exactly when some
\(P\in\mathcal O\) and \(P'\in\mathcal O'\) satisfy
\(A_P=A_{P'}\) and \(e_P=e_{P'}\). Suppose that the label maps \(\lambda,\lambda'\) are
\(A\times\langle c\rangle\)-equivariant.
For \(v\in P,w\in P'\), it suffices to match
\(\lambda(v),\lambda(cv)\) with \(\lambda'(w),\lambda'(cw)\).
\end{lemma}
\begin{proof}
Since \(A\) is transitive on pairs, \(D=A\times\langle c\rangle\)
is transitive on \(\mathcal V_{\mathcal O},\mathcal V_{\mathcal O'}\). By \citeby[Proposition~4.7]{MilneGT}, \(\mathcal V_{\mathcal O}\cong D/D_v\) and \(\mathcal V_{\mathcal O'}\cong D/D_w\) for \(v\in P,w\in P'\). Thus, an equivariant
bijection taking \(v\) to \(w\) exists precisely when \(D_v=D_w\).
These stabilizers are the graphs of \(e_P,e_{P'}\), with projections
\(A_P,A_{P'}\). An equivariant label match at \(v,w\)
extends to their \(D\)-orbits.
\end{proof}

\hypertarget{work-FieldPowerRestriction}{}
Let \(J\) be finite, let \(\phi\in\Aut(J)\) have order \(d\),
and let \(\widehat R\) afford an ordinary extension
\(\widehat\chi\) of \(\chi\in\Irr(J)\) to
\(J\rtimes\langle\phi\rangle\). If a coefficient operation
\(\sigma\) fixes \(\chi\), we write
\(\widehat\chi^\sigma=\widehat\chi\,\tau_\sigma\), with
\(\tau_\sigma\) inflated from \(\langle\phi\rangle\).
With \(b=h\phi^a\) and \(h\in J\), we put \(J_b=\langle J,b\rangle\). Since \(\tau_\sigma\) is inflated
from \(\langle\phi\rangle\), we deduce that its value at \(b\) is
\(\tau_\sigma(b)=\tau_\sigma(\phi)^a\).
Consequently, an \(\HH\)-fixed extension remains fixed on
\(J_b\). If \(am\equiv0\bmod d\), \(b^m\in J\), and
the matrices of \(\widehat R\) satisfy
\(\widehat R(b)^m
    =R\bigl(h\,\phi^a(h)\cdots\phi^{(m-1)a}(h)\bigr),
 \; R=\widehat R|_J\).
The formula for \(\widehat R(b)^m\) follows from multiplication in
\(J\rtimes\langle\phi\rangle\).
For \(\alpha:K\to J_b\), compose \(\widehat\chi,\widehat R\) with
\(\alpha\). The first identity holds on \(K\). If \(k\in K\) maps to
\(b\), \((\widehat R\circ\alpha)(k)^m=\widehat R(b)^m\).
If \(J\) is adjoint and \(\chi\) is unipotent, \citebyresult[Theorem~7.5]{RSST} gives \(\widehat\chi\) for the prime-field map \(\phi=F_r\).
\begin{lemma}
\label{red:triples-above-normal}
Let \(X\lhd U=XV\), put \(M=X\cap V\), and let
\(X\le N\lhd U\) and \(N'=N\cap V\). Let
\(\mathcal X\subseteq\Irr(X)\) and \(\mathcal Y\subseteq\Irr(M)\)
be \(V\times\HH\)-stable. Suppose a \(V\times\HH\)-equivariant
bijection \(f:\mathcal X\to\mathcal Y\) satisfies, for
\(\chi\in\mathcal X\) and \(\psi=f(\chi)\), the comparison
\((U_{\chi^{\HH}},X,\chi)_{\HH}\succeq_c
 (V_{\psi^{\HH}},M,\psi)_{\HH}\). Then, a
\(V\times\HH\)-equivariant bijection
\(F:\Irr(N\mid\mathcal X)\to\Irr(N'\mid\mathcal Y)\) satisfies,
for \(\Theta\in\Irr(N\mid\mathcal X)\) and \(\Theta'=F(\Theta)\),
\((U_{\Theta^{\HH}},N,\Theta)_{\HH}\succeq_c
 (V_{\Theta'^{\HH}},N',\Theta')_{\HH}\). The map \(F\) commutes with tensoring by linear quotient
characters: for \(\lambda\in\Irr(N/X)\) with \(\lambda(1)=1\),
put \(\lambda'(n')=\lambda(n'X)\) on \(N'\). Then,
\(F(\Theta\lambda)=F(\Theta)\lambda'\).
If
\(\chi\in\Irr(X)\) is a constituent of \(\Theta|_X\), we put
\(\psi=f(\chi)\). Then, \(\Theta(1)/\chi(1)=\Theta'(1)/\psi(1)\),
and \(\Theta(z)/\Theta(1)=\Theta'(z)/\Theta'(1)\) for \(z\in\Z(N)\).
\end{lemma}
\begin{proof}
Choose associated models \(P,P'\) on each \(V\times\HH\)-orbit and transport them by \cite[Lemmas~2.2--2.3]{NSV}. Since \(N=XN'\), \cite[Lemma~1.9 and Corollary~1.11]{NSV} give the equivariant map \(F\). For \(\Theta\) above \(\chi\), put \(\psi=f(\chi)\), \(I=N_\chi\) and \(I'=I\cap V\). Their Clifford correspondents have models \(P\otimes\tau,P'\otimes\tau\) with the same projective label on \(I/X=I'/M\). The equal indices \([N:I]=[N':I']\) give the degree ratio. A quotient twist tensors \(\tau\) by the same linear character, giving the asserted tensor compatibility. If \(z\in Z(N)\), then \(z\in C_U(X)\le V\), and the two normalized values are \(\omega(z)\tau(zX)/\tau(1)\), where \(P(z)=\omega(z)I\), \(P'(z)=\omega(z)I\). Induction preserves this equality.

Choose an associated model \(T\) of \(\Theta\) on \(U_\Theta\), with finite-order factor \(\alpha\) inflated from \(U_\Theta/N\), by \cite[Corollary~1.2]{NSV}. Put \(J=U_\Theta\cap U_\chi\), \(J'=J\cap V\). Clifford conjugacy gives \(U_\Theta=NJ\), \(V_{\Theta'}=N'J'\). On the \(\chi\)-isotypic space, Schur's lemma writes \(T(j)=P(j)\otimes W(jX)\); the factor of \(W\) is \(\alpha/\alpha_P\), and \(W|_{I/X}=\tau\). On the \(\alpha\)-cover of \(V_{\Theta'}\), induce the ordinary lift of \(P'\otimes W\) from the preimage of \(J'\). The central kernel acts by its defining scalar, so this gives a projective model \(T'\) with factor \(\alpha\) \cite[Corollary~11.10]{IsaacsCT}. Cosets can be represented in \(N'\), where \(\alpha\) is trivial. Thus \(T'|_{N'}\) affords \(\Theta'\) by Clifford induction.

For a mixed stabilizer element \(a\), choose \(n'\in N'\) so that \(b=(n',1)a\) fixes \(\chi,\psi\). Lemma~1.7 of \cite{NSV} makes this inner correction immaterial to the quotient functions. Restrict an intertwiner for \(T^b\) to the \(\chi\)-isotypic space. Its tensor factors give \(W^b\sim(\mu_b^T/\mu_b^P)W\). Since \(\mu_b^{P'}=\mu_b^P\) on \(J'\), the model \(P'\otimes W\) has function \(\mu_b^T\). Induction gives the same function for \(T'\): changes of coset representatives lie in \(N'\), and \(\alpha\) is inflated from \(U_\Theta/N\), so add no factor.

If \(z\in C_U(N)\), then \(z\in J'\). Its scalar on \(T\) is that of \(P(z)\otimes W(zX)\), hence also of \(P'(z)\otimes W(zX)\). It commutes with the \(N'\)-coset representatives, so every induced summand has the same scalar. Finally, equivariance gives \(U_{\Theta^{\HH}}=NV_{\Theta'^{\HH}}\) and equal mixed stabilizers, while \(C_U(N)\le C_U(X)\le V\). Therefore \(T,T'\) satisfy \cite[Definition~1.5]{NSV}.\qedhere
\end{proof}
\begin{lemma}[Field transport in Lusztig induction]
\label{red:torus-field-extension}
Let \(\mathbf G\) be connected reductive, let \(F_0\) be a Frobenius endomorphism, and let \(\gamma\) be an algebraic automorphism of order \(h\) commuting with \(F_0\).
Put \(F=\gamma^{-1}F_0^n\) for \(n\ge1\).
Let \(\mathbf L\) be an \(F_0\)- and \(\gamma\)-stable Levi of a \(\gamma\)-stable parabolic \(\mathbf L\mathbf U\).
Let \(A\) be a finite group of algebraic automorphisms preserving \(\mathbf L,\mathbf U\) and commuting with \(F_0,\gamma\).
Put \(G=\mathbf G^F\), \(L=\mathbf L^F\) and \(J=C_{nh}\times A\), with the cyclic generator acting by \(F_0\).
On \(\mathbf G^n\), set \(\tau(x_0,\ldots,x_{n-1})=(x_1,\ldots,x_{n-1},\gamma(x_0))\) and \(\mathcal F=\tau^{-1}\operatorname{diag}(F_0)\).
Assume Lusztig induction for \((\mathbf G^n,\mathbf L^n,\mathcal F)\) is independent of the unipotent radical.
Then every virtual character \(\widehat\lambda\) of \(L\rtimes J\) determines a virtual character \(\Xi_{\widehat\lambda}\) of \(G\rtimes J\) with
\(\Xi_{\widehat\lambda}|_G=R_{\mathbf L}^{\mathbf G}(\widehat\lambda|_L)\).
For coefficient automorphisms \(\sigma\) and linear characters \(\nu\) of \(J\), inflated to both groups,
\(\Xi_{\widehat\lambda}^{\sigma}=\Xi_{\widehat\lambda^\sigma}\) and \(\Xi_{\widehat\lambda\nu}=\Xi_{\widehat\lambda}\nu\).

If \(\mathbf L=\mathbf T\) is a maximal torus, radical independence is automatic.
For \(\theta\in\Irr(T)^J\), take \(\widehat\theta(t,j)=\theta(t)\); then \(\Xi_{\widehat\theta}\) has values in \(\Q(\theta)\).
If \(\chi\in\Irr(G)^J\) has coefficient \(\pm1\) in \(R_{\mathbf T}^{\mathbf G}(\theta)\), it has an extension to \(G\rtimes J\) with values in \(\Q(\chi,\theta)\).
\end{lemma}
\begin{proof}
The map \(g\mapsto\widehat g=(g,F_0(g),\ldots,F_0^{n-1}(g))\) identifies \(G,L\) with the \(\mathcal F\)-fixed points of \(\mathbf G^n,\mathbf L^n\), and \(\tau\widehat g=\widehat{F_0(g)}\), with \(\tau^{nh}=1\).
Thus, \(\tau\) and the diagonal action of \(A\) act on \(Y_{\mathbf U^n}\), together with left \(G\)-translation and inverse right \(L\)-translation.
The alternating cohomology character \(\Theta\) on \((G\times L)\rtimes J\) is integral by \citeby[Proposition~3.3]{ExcDLTrace}.
Tensor with \(\widehat\lambda\) and take diagonal \(L\)-invariants.
The averaging projector gives
\(\Xi_{\widehat\lambda}(g,j)=|L|^{-1}\sum_{k\in L}\Theta((g,k),j)\widehat\lambda(k,j)\).
Integrality of \(\Theta\) gives coefficient equivariance; tensoring by \(\nu\) gives the quotient-twist identity.

By radical independence, restriction to \(G\times L\) may be computed with \(\prod_{i=0}^{n-1}F_0^i(\mathbf U)\).
Projection to position \(0\) identifies its variety with \(Y_{\mathbf U}^F\), with inverse \(x\mathbf U\mapsto(F_0^i(x)F_0^i(\mathbf U))_{i=0}^{n-1}\), by \citeby[proof of Lemma~4.19, Step~3]{FeitMS}.
This proves the restriction identity.
For a torus, \citeby[Corollary~4.3]{ExcDLTrace} gives radical independence, and \(\widehat\theta\) has values in \(\Q(\theta)\).
Proposition~\ref{exc:bridge}, applied to \(\pm\Xi_{\widehat\theta}\) with second base group \(1\), gives the stated ordinary extension.
\end{proof}
\begin{lemma}[Normalized extensions over a cyclic quotient]
\label{red:cyclic-coprime-extension}
Let \(N\lhd Y\), with \(H=Y/N\) cyclic of order \(n\), and let \(\Xi\) be a virtual character of \(Y\).
Suppose that \(\chi\in\Irr(N)\) is \(Y\)-invariant and \(m=\langle\Xi|_N,\chi\rangle_N\) is prime to \(n\).
Choose \(a\in\Z\) with \(am\equiv1\pmod n\).
For any extension \(L\) of \(\chi\), the extension
\(L_\Xi=L\prod_{\delta\in\Irr(H)}\delta^{a\langle\Xi,L\delta\rangle_Y}\)
is independent of \(L\), natural under isomorphisms of \(Y,N\) and coefficient automorphisms, and satisfies
\(L_{\Xi\delta_0}=L_\Xi\delta_0\) for \(\delta_0\in\Irr(H)\).
In particular, every coefficient group fixing \(\Xi,\chi\) fixes \(L_\Xi\).
\end{lemma}
\begin{proof}
An extension exists by \cite[Corollary~11.22]{IsaacsCT}, and
\(\Irr(Y\mid\chi)=\{L\delta:\delta\in\Irr(H)\}\) by \cite[Corollary~6.17]{IsaacsCT}.
Thus, \(\sum_\delta\langle\Xi,L\delta\rangle_Y=m\).
Replacing \(L\) by \(L\delta_1\) changes the product by \(\delta_1^{-am}=\delta_1^{-1}\), proving independence.
Replacing \(\Xi\) by \(\Xi\delta_0\) changes it by \(\delta_0^{am}=\delta_0\).
Isomorphisms and coefficient automorphisms permute the linear characters and preserve these multiplicities, giving naturality.
For \(n=1\), the formula is \(L_\Xi=\chi\).
\end{proof}

\begin{corollary}
\label{red:dl-field-eigenvalue}
Let \(J=\mathbf J^F\) be a finite reductive group. Let \(B\) be a
Frobenius endomorphism with \(BF=FB\), \(B(X(w))=X(w)\), and
\(B^n=F^b\), where \(n>1\) is a prime power. Also, let \(C_n\) act on \(J\) by \(B\).
Let \(r\) be the field characteristic, and \(\ell\ne r\).
In \(\Irr(J)^{C_n}\), we fix \(\rho\) with values in \(\Q_\ell\). Suppose that \(m=\langle R_w,\rho\rangle\) satisfies \(\gcd(m,n)=1\),
and every eigenvalue
\(\mu\) of \((F^b)^*\) at \(\rho\) on
\(H_c^i(X(w),\overline{\Q}_\ell)\), in every degree \(i\), lies in
\((\Q_\ell^\times)^n\).
Then, \(\rho\) has a \(\Q_\ell\)-valued extension to \(J\rtimes C_n\).
\end{corollary}
\begin{proof}
Since \(\rho^B=\rho\), the central idempotent \(e_\rho\in\Q_\ell J\) is \(B\)-invariant. On \(e_\rho H_c^i(X(w),\Q_\ell)\), apply the filtration in \citeby[proof of Proposition~9.11, Step~2]{FeitMS} at \(\mu\). Since \(\mu\in\Q_\ell\), each kernel \(\ker(((F^b)^*-\mu)^k)\) is defined over \(\Q_\ell\). On a graded piece \(V\), the generator of \(C_n\) acts by \(t(B^*)^{-1}|_V\) with \(t^n=\mu\), \(t\in\Q_\ell\). The alternating character \(\Xi\) takes values in \(\Q_\ell\) and restricts to \(m\rho\). Thus, Lemma~\ref{red:cyclic-coprime-extension} gives a \(\Q_\ell\)-valued extension.
\end{proof}

\section{Linear and unitary groups}\label{sec:typeA}
Let \(S\) be nonabelian simple of type \(\mathrm{PSL}_n(q)\)
or \(\mathrm{PSU}_n(q)\), with universal cover \(X\).
If \(n=2\), \(\mathrm{PSU}_2(q)\cong\mathrm{PSL}_2(q)\), and
\citeby[Theorem~C]{Tapp} gives \(\imn(S,\ell)\) for every \(\ell\mid|S|\).
At \(\ell\mid q\), apply \citeby[Theorem~1.3]{RuDef} and \citeby[Theorem~1.1]{JohDefining}.

\begin{theorem}\label{lin:allprimeassembly}
Let \(S\) be a nonabelian simple group equal to \(\mathrm{PSL}_n(q)\) or \(\mathrm{PSU}_n(q)\), where \(n\ge2\) and \(q\) is a prime power. Then \(\imn(S,p)\) holds for every prime \(p\mid |S|\).
\end{theorem}
\subsection{Determinants and Jordan blocks}
Let \(\widetilde X=\operatorname{GL}_n(q)\) or
\(\operatorname{GU}_n(q)\). In the unitary case, \(g\in\widetilde X\)
satisfies \((g^{(q)})^{\mathsf T}g=I_n\) in an orthonormal basis.
Next, put \(X=\ker(\det)\) and \(C=\widetilde X/X\). Then, \(C\) is cyclic of order \(q-1\)
or \(q+1\), respectively. By \citeby[Lemma~2.4 and Theorem~3.1]{SFV}, the restriction \(\widetilde\chi|_X\) determines the \(\Irr(C)\)-orbit of \(\widetilde\chi\).
Thus, \(\sigma\) fixes \(\widetilde\chi|_X\) exactly when \(\widetilde\chi^\sigma\in\Irr(C)\widetilde\chi\).
By \citeby[Proposition~2.5]{SFV}, each constituent has stabilizer \(D=\bigcap_{\alpha\widetilde\chi=\widetilde\chi}\ker\alpha\) in \(C\), with \([C:D]\mid\gcd(n,|C|)\).
Next, we fix \(K\lhd L\) with abelian \(C=L/K\), and choose \(\widetilde\chi\in\Irr(L)\).
Put \(T=\{\alpha\in\Irr(C):\alpha\widetilde\chi=\widetilde\chi\}\).
\phantomsection\label{lem:detfiber}
By \citeby[Lemma~5.2 and Problem~5.3]{IsaacsCT},
\(\langle\widetilde\chi|_K,\widetilde\chi|_K\rangle_K=|T|\).
Suppose now that \(C\) is cyclic. By
\citeby[Corollary~11.22]{IsaacsCT}, each constituent \(\theta\) of
\(\widetilde\chi|_K\) extends to \(I_L(\theta)\). Then, by
\citeby[Theorem~6.11 and Corollary~6.17]{IsaacsCT},
\(\widetilde\chi|_K\) is multiplicity-free, and \(\Irr(L\mid\theta)\)
is one \(\Irr(C)\)-orbit. Thus, \(\widetilde\chi(1)=|T|\theta(1)\).
In particular, \(p\nmid\theta(1)\) exactly when
\(\widetilde\chi(1)_p=|T|_p\), with \(b_p\) the \(p\)-part of \(b\).
This includes \((L,K)=(\widetilde M,\widetilde M\cap X)\) with cyclic \(L/K\).
Write \(\mu:L\to C\) for the quotient map.
If \(C^2\le\mu(\Z(L))\), the self-twist group \(T\) is trivial on \(C^2\).
Indeed, for any \(\delta\in T\) and \(z\in\Z(L)\),
\(\widetilde\chi(z)\ne0\) gives \(\delta(\mu(z))=1\).
Hence, \(|T|\mid |C:C^2|\).

Put \(q=r^f\) with \(r\) prime, \(\epsilon=1\) in the linear case
and \(\epsilon=-1\) in the unitary case. For odd \(p\ne r\), put \(Q=\epsilon q\) and \(d=\operatorname{ord}_p(Q)\). Then, write \(a=v_p(Q^d-1)\) and \(n=dw+n_0\) with \(0\le n_0<d\).
Label \(\rho\in\Irr(\widetilde X)\) by \(Q\)-orbits of eigenvalues
of lengths \(e_i\), with partitions \(\lambda_i\) and
\(n=\sum_i e_i|\lambda_i|\). The degree formula is
\citeby[Theorem~14]{Green} for \(\epsilon=1\) and
\citeby[Theorem~5.1]{TV} for \(\epsilon=-1\).
Thus, \(v_p(\rho(1))\) comes from numerator factors
\(Q^j-1\) for \(1\le j\le n\) and denominator factors
\(Q^{e_i h}-1\) for \(h\in\operatorname{Hook}(\lambda_i)\).
Next, put \(g_i=(e_i,d)\), \(m_i=d/g_i\) and \(b_i=e_i/g_i\).
Let \(\kappa_i=\operatorname{core}_{m_i}(\lambda_i)\) and let
\(\lambda_{ij}\) be the \(m_i\)-quotient partitions of \(\lambda_i\), with
\(w_i=\sum_j|\lambda_{ij}|\). The multiset of hook lengths is
\(\operatorname{Hook}(\lambda)\).
\begin{lemma}\label{lem:signed-hook}
An ambient character \(\rho\) has \(p'\)-degree precisely when
\(w=\sum_i w_i,\; v_p(w!)=\sum_{i,j}\ \sum_{h\in\operatorname{Hook}(\lambda_{ij})} v_p(h).\)
In that case \(e_i\mid d\) whenever \(w_i>0\), and
\(\sum_i e_i|\kappa_i|=n_0.\)
\end{lemma}
\begin{proof}
By \citeby[Proposition~7.2]{SpinMa}, for the Jordan label \((s,u)\) the factors are
\([\widetilde X^*:C_{\widetilde X^*}(s)]\) and \(u(1)\) at \(p\).
The numerator contributes \(aw+v_p(w!)\), since \(v_p(Q^{dk}-1)=a+v_p(k)\). The denominator
contributes only at \(m_i\mid h\), with valuation
\(a+v_p(b_i)+v_p(h/m_i)\). By
\citeby[Theorem~4.7, equal-residue hooks]{BGOHooks},
the multiset of \(h/m_i\) consists of the hooks of
\(\lambda_{ij}\) over all \(j\).
Thus,
\[
 v_p(\rho(1))=a\Bigl(w-\sum_iw_i\Bigr)+v_p(w!)
 -\sum_i w_i v_p(b_i)
 -\sum_{i,j}\ \sum_{h\in\operatorname{Hook}(\lambda_{ij})}v_p(h).
\]
By \(n=d\sum_i b_iw_i+\sum_i e_i|\kappa_i|\), we have \(w\ge\sum_i b_iw_i\ge\sum_iw_i\).
Write \(H=\prod_i(C_{b_i}\wr\mathfrak S_{w_i})\le\mathfrak S_w\) on disjoint sets of sizes \(b_iw_i\).
By \citeby[Theorem~2.3.21]{JamesKerber}, the last two subtractions from \(v_p(w!)\)
leave \(v_p([\mathfrak S_w:H]\prod_i D_i)\),
where \(D_i=\binom{w_i}{(|\lambda_{ij}|)_j}\prod_j f^{\lambda_{ij}}\).
This valuation is nonnegative. Thus, \(v_p(\rho(1))=0\) gives
\(w=\sum_iw_i\), whence
\(b_i=1\) if \(w_i>0\) and \(\sum_i e_i|\kappa_i|=n_0\).
Under \(w=\sum_iw_i\), the valuation is zero exactly when
\(v_p(w!)=\sum_{i,j}\sum_{h\in\operatorname{Hook}(\lambda_{ij})}v_p(h)\).
\end{proof}
If \(d>1\), \(p\nmid |C|\). By \hyperref[lem:detfiber]{the cyclic-quotient formulas}, every \(p'\)-degree character of \(X\) lies under a \(p'\)-degree character of \(\widetilde X\). Similarly, the local quotient \(\widetilde M/(\widetilde M\cap X)\) has the same property. The cores \(\kappa_i\) in Lemma~\ref{lem:signed-hook} have total rank \(n_0\). Conversely, a label of rank \(n_0\) consists of such cores, since \(e_i|\kappa_i|<d\) implies \(|\kappa_i|<m_i\). If \(d=1\), we have that a constituent of \(\rho|_X\) may have degree prime to
\(p\) even when \(p\mid\rho(1)\).

Let \(L,\widetilde M\) be finite groups with finite abelian quotients \(L/X\cong C\cong\widetilde M/M\).
Thus, the quotient maps \(\det\) give the fibre product \(T=L\times_C\widetilde M\).
Let \(\rho,\tau\) be irreducible representations on \(V,W\) over \(\Q^{\rm ab}\).
As in \citeby[\S3.2 and proof of Lemma~3.16]{FeitMS}, the action on \(\operatorname{Hom}(W,V)\)
is \(\pi(x,y)F=\rho(x)F\tau(y)^{-1}\) for \((x,y)\in T\).
Suppose \(\rho,\tau\) have the same self-twist group \(B\le\widehat C\).
Let \(E=\Q^{\rm ab}\), or take a finite Galois subfield \(E\)
that contains the matrices and quotient-character values and splits \(X,M\).
The ordinary actions on \(L,\widetilde M\) coincide on \(C\).
Write \(J\) for the stabilizer of the pair \((\rho,\tau)\) under
\(\widehat C\)-twists and simultaneous operations \((a,\sigma)\).
Thus, the projection \(j\mapsto(a,\sigma)\) has kernel \(B\).
For \(j\in J\), denote the ordinary operation by \(g\mapsto{}^jg\),
the coefficient operation by \(\sigma_j\), and the twist by \(\delta_j\).
Choose invertible \(\sigma_j\)-semilinear operators \(P_j,Q_j\)
with \(P_j\rho(x)P_j^{-1}=\delta_j(\det({}^jx))^{-1}\rho({}^jx)\)
and the same identity for \(Q_j,\tau,y\).
By Schur's lemma, write \(P_jP_k=\alpha_V(j,k)P_{jk}\) and
\(Q_jQ_k=\alpha_W(j,k)Q_{jk}\).

\begin{lemma}\label{lem:fiber-transport}
Suppose \(\alpha_V=\alpha_W\) on \(J\times J\). Then, we find a
bijection \(\Omega:\Irr(X\mid\rho)\to\Irr(M\mid\tau)\). The determinant translations and \(J/B\) act equivariantly through \(\Omega\). \(\sum_{\chi\in\Irr(X\mid\rho)}\chi\otimes\Omega(\chi)^\vee\) is
the character of an irreducible \(T\)-representation restricted to
\(X\times M\), with compatible semilinear action of \(J/B\).
\end{lemma}
\begin{proof}
Normalize \(P_1=Q_1=1\). For \(b\in B\), the operators
\(P_b\) have distinct conjugation characters under \(L\), so are
linearly independent. The abelian-quotient inner-product identity in
\hyperref[lem:detfiber]{the restriction formulas} gives
\(\dim_E\operatorname{End}_{EX}(V)=|B|\).
Thus \(P_b\mapsto Q_b\) identifies both full commutants with the
same split twisted group algebra \(\mathcal C_0=E^{\alpha|_B}[B]\).
Common quotient conjugations multiply corresponding basis elements
by the same character; the common factors give identical semilinear
conjugations under \(J\). Their covariance twists are also equal.
Lemma~\ref{red:common-endomorphism} therefore pairs the primitive
central idempotents, with matching constituent multiplicities, on
\(H=\operatorname{Hom}_{\mathcal C_0}(W,V)
=\operatorname{Hom}_E(W,V)^B\).
The maps \(U_j(F)=P_jFQ_j^{-1}\) satisfy \(U_jU_k=U_{jk}\)
and are trivial for \(j\in B\), giving the semilinear \(J/B\)-action.
Each paired external tensor constituent occurs once in \(H\).
Since \(T\to L\) is onto, Clifford transitivity on the constituents
of \(\rho|_X\) makes \(H\) irreducible for \(T\), by
\cite[Theorem~6.11]{IsaacsCT}. The common conjugation actions give
equivariance under the quotient translations and \(J/B\).
\end{proof}

For \(c:J\to E^\times\), put \((\partial c)(j,k)=c(j)\sigma_j(c(k))/c(jk)\).
If \(\alpha_V/\alpha_W=\partial c\), then \(P'_j=c(j)^{-1}P_j\) has factors
\(\alpha_W\). Suppose \(z\in J\) acts by conjugation by
\(a_0\in\widetilde M\le L\), with \(\delta_z=1\) and \(\sigma_z=1\).
Assume \(P_z=\rho(a_0)\), \(Q_z=\tau(a_0)\),
\(P_{jz}=P_j\rho(a_0)\) and \(Q_{jz}=Q_j\tau(a_0)\).
If \(c(z)=1\) and \(c(jz)=c(j)\), then \(P'_z=\rho(a_0)\) and
\(P'_{jz}=P'_j\rho(a_0)\). Thus, \(U'_z=\pi(a_0,a_0)\) and
\(\pi(a_0^{-1},a_0^{-1})U'_z=1\) on the new \(H\).
For an inner power \(z=\phi^d\), impose the same conditions on \(c\).

Assume \(\alpha_V=\alpha_W\). For \(\nu\in\Irr(B)\), write
\(H_\nu\) for the subspace where \(U_b\) acts as \(\nu(b)\) for all \(b\in B\).
Then, \(U_j(H_\nu)=H_{\nu^j}\), with
\(\nu^j(b)=\sigma_j(\nu(j^{-1}bj))\).
If \(c\) is a semilinear \(1\)-cocycle, \(U'_j=c(j)^{-1}U_j\)
again gives an action of \(J\). Since \(B\) acts trivially on \(E\),
\(c|_B\in\Irr(B)\) and the new fixed space is \(H_{c|_B}\).
If \(B=\langle b\rangle\) is cyclic, let \(V_\lambda,W_\lambda\)
be the eigenspaces of \(P_b,Q_b\). Then \(H_\nu\) pairs
\(V_\lambda\) with \(W_{\lambda/\nu(b)}\), since
\(P_bF=\nu(b)FQ_b\).
Thus, \(c|_B\) determines \(\Omega\).
Transport of both models by \(j\) gives \(\Omega^j(\chi^j)=\Omega(\chi)^j\).

\begin{proposition}\label{prop:diag-triple}
Let \(X,M,R,\Gamma\) be as in {\rm Section~\ref{sec:prelim}}. Suppose
\(\chi,\psi\) have equal full mixed stabilizers. Put
\(I=\Gamma_\chi=\Gamma_\psi\), \(D=\Gamma_{\chi^{\HH}}\), and
\(K=(X\times M)\rtimes I\), with \(I\) acting simultaneously on both
coordinates. Suppose \(\chi\otimes\psi^\vee\) has an ordinary extension
\(\Theta\) to \(K\). Assume \((\operatorname{tr}\Theta)^b=\operatorname{tr}\Theta\) for each \(b\) in the diagonal mixed stabilizer in \((M\rtimes D)\times\HH\).
We suppose each \(c=(x,a)\in\Cen_{X\rtimes D}(X)\) satisfies
\(\Theta(x,x,a)=1\). Then, {\rm \hyperref[eq:triple]{the \(\succeq_c\) relation}} holds.
\end{proposition}
\begin{proof}
Put \(G=X\rtimes D\) and \(H=M\rtimes D\). Thus,
\(K=(X\rtimes I)\times_I(M\rtimes I)\).
If \((x,a)\in\Cen_G(X)\), then \(a=\operatorname{Int}(x^{-1})\).
Since \(a\) fixes \(R\), \(x\in\N_X(R)\le M\). \(a\in I\) since it is inner on \(X\).
Thus, the diagonal image \(C_0\) of \(\Cen_G(X)\) lies in \(K\).
Since \(C_0\) centralizes \(X\times M\) and is \(I\)-stable, \(C_0\lhd K\).
By hypothesis, \(\Xi=\operatorname{tr}\Theta\) is inflated from \(K/C_0\), and
\(\Xi|_{X\times M}=\chi\boxtimes\psi^\vee\).
By \citeby[Corollary~1.2]{NSV}, choose an associated model \(Q\) of \(M\rtimes I\)
for \(\psi\) with root-of-unity factors \(c(j,k)\). Since \(\Xi^b=\Xi\) at each diagonal mixed return \(b\),
Corollary~\ref{exc:projective} gives an associated model \(\mathcal P\) of \(X\rtimes I\).
Thus, \(\mathcal P,Q\) have the same factors on \(I\) and the same correcting functions \(\mu_b\).
\(\mathcal P(x,a)\) and \(Q(x,a)\) have equal scalars at \((x,a)\in\Cen_G(X)\), by the same corollary.
Since \(G=XH\), \(X\cap H=M\), and the mixed stabilizers coincide,
\citeby[Definition~1.5]{NSV} gives \(\succeq_c\).
\end{proof}

\begin{lemma}[Comparison over a common endomorphism algebra]
\label{red:common-endomorphism}
Let \(N_i\lhd A_i\) be finite groups, with quotient maps \(\pi_i:A_i\to J\),
and let \(R_i:A_i\to\operatorname{GL}_K(V_i)\) be projective
representations over a common splitting field \(K\) of characteristic
zero, with the same normalized factor set
\(\alpha(\pi_i(x),\pi_i(y))\). Their restrictions to \(N_i\) are ordinary.
Suppose a split semisimple algebra \(C\) has identifications
\(\iota_i:C\xrightarrow{\sim}\operatorname{End}_{KN_i}(V_i)\).
Assume conjugation by \(R_i(a_i)\) induces the same automorphism
of \(C\) whenever \(\pi_1(a_1)=\pi_2(a_2)\).
For each simultaneous mixed transport \(h=(a_1,a_2,\sigma)\)
inducing the same automorphism on \(J\), assume
\(\sigma\)-semilinear maps \(T_{i,h}\) induce the same action on \(C\) and satisfy
\(T_{i,h}R_i(x)T_{i,h}^{-1}
 =\nu_h(\pi_i(x))R_i(a_i(x))\), with the same \(\nu_h\).
Then primitive central idempotents of \(C\) pair the restriction
constituents of \(R_1,R_2\), with equal ordinary and mixed stabilizers.
For each paired constituent, its external tensor product with the dual
partner extends to the corresponding inertia in \(A_1\times_J A_2\),
with character fixed by its mixed stabilizer.
If a pair \((x_1,x_2)\) acts on the two isotypic spaces by
\(\iota_1(c),\iota_2(c)\) for the same \(c\in C\), it acts trivially
on this extension. Multiplying both \(R_i(x)\) by the same scalar
\(b(\pi_i(x))\), with \(b(1)=1\), leaves the extension unchanged.
\end{lemma}
\begin{proof}
Put \(H=\operatorname{Hom}_C(V_2,V_1)\), where the two \(C\)-actions
are \(\iota_2,\iota_1\). For \((x_1,x_2)\in A_1\times_J A_2\), set
\(\Pi(x_1,x_2)f=R_1(x_1)fR_2(x_2)^{-1}\).
The common conjugation action preserves \(H\). The two factors
\(\alpha(j,k)\) cancel in \(\Pi(x)\Pi(y)\), so \(\Pi\) is ordinary
even when the \(R_i\) are projective.
For a primitive central idempotent \(e\in C\), write
\(eV_i=W_{i,e}\otimes E_e\), where \(E_e\) is the simple
\(eC\)-module. Since \(eC=\operatorname{End}_{KN_i}(eV_i)\),
\(W_{i,e}\) is irreducible for \(N_i\), and
\(H_e=\operatorname{Hom}_C(eV_2,eV_1)
 \simeq W_{1,e}\otimes W_{2,e}^{\vee}\).
Thus \(\Pi|_{H_e}\) is the required extension on the inertia of \(e\).
Distinct \(e\) give distinct restriction constituents on each side,
so their stabilizers coincide under this pairing.

The map \(f\mapsto T_{1,h}fT_{2,h}^{-1}\) preserves \(H\) and
carries \(H_e\) to the space indexed by the transported idempotent.
The two factors \(\nu_h\) cancel in its intertwining equation for
\(\Pi\). Consequently the extension character is fixed at each mixed
stabilizer. Finally, \(\iota_1(c)f=f\iota_2(c)\) for \(f\in H_e\),
which proves the assertion about the kernel. Corollary~\ref{exc:projective}
therefore gives equal projective factors and mixed correcting functions;
the last assertion supplies equal centralizer scalars whenever its
hypothesis holds on the centralizing pairs. A common rescaling of the
\(R_i\) cancels in \(\Pi\). It also replaces both \(\nu_h(j)\) by
\(\sigma(b(j))b(a_J(j))^{-1}\nu_h(j)\), where \(a_J\) is the action
induced by \(h\) on \(J\), so the mixed comparison is unchanged.
\end{proof}

\begin{proposition}[Comparison of cyclic-quotient parents]
\label{red:parent-model-comparison}
Let \(X\lhd L=\widetilde X\), let \(C=L/X\) be cyclic, and let \(\widetilde M\le L\) map onto \(C\). Put
\(M=X\cap\widetilde M\). Suppose that \(A=L\Lambda=XH\),
\(H=\widetilde M\Lambda\), and \(X\cap H=M\). \(\Lambda\) consists of lifts that normalize \(\widetilde M\), and
\(\Lambda\cap\widetilde M\ne1\) is permitted. Assume the conjugation action of \(A\) on \(X\) has kernel
\(\Z(L)\leq\widetilde M\).
Let \(\rho:L\to\operatorname{GL}(V)\) and \(\tau:\widetilde M\to\operatorname{GL}(W)\) be irreducible models over \(\Q^{\rm ab}\), with common self-twist group \(B\le\Irr(C)\).
Suppose that the parent models \(\rho,\tau,P_j,Q_j\) satisfy all the hypotheses of {\rm Lemma~\ref{lem:fiber-transport}}, including \(\alpha_V=\alpha_W\). Assume that they are normalized and
give \(F\mapsto\rho(k)F\tau(k)^{-1}\)
on \(H_{\rm lin}=\operatorname{Hom}(W,V)^B\), for every
\(k\in\Lambda\cap\widetilde M\). Assume also that \(\rho,\tau\) have
the same central character on \(\Z(L)\).
Then the bijection on restriction constituents from {\rm Lemma~\ref{lem:fiber-transport}} gives
\((A_{\chi^{\HH}},X,\chi)_{\HH}\succeq_c(H_{\psi^{\HH}},M,\psi)_{\HH}\)
for the full mixed stabilizers. Transport along parent orbits is equivariant.
If \(R\in\Syl_p(X)\), \(N_X(R)\le M<X\), and \(A\) induces \(\Aut(X)\),
it also gives the natural triples of {\rm Definition~\ref{def:inductive}}.
\end{proposition}
\begin{proof}
Let \(\Lambda_0\leq\Lambda\) stabilize the common \(\Irr(C)\)-twist orbit of \((\rho,\tau)\). Two restoring twists for \(H_{\rm lin}\) differ by an element of \(B\),
so both act identically on \(H_{\rm lin}\). The map \(T\rtimes\Lambda_0\to A\times_{A/X}H\)
acts by \(((g,m),u)\mapsto (gu,mu)\). Its kernel consists of
\(((k^{-1},k^{-1}),k)\), with \(k\in\Lambda_0\cap\widetilde M\).
Thus, the kernel acts trivially on \(H_{\rm lin}\) by the inner-operator hypothesis.

For \((a,h)\in A_\chi\times_{A/X}H_\psi\), write \(h=mu\) with \(m\in\widetilde M\), \(u\in\Lambda\).
Since \(ah^{-1}\in X\), we have \(a=gu\) for \(g=(ah^{-1})m\), and \((g,m)\in T\).
Since \((\chi,\psi)^{(a,h)}=(\chi,\psi)\), \hyperref[lem:detfiber]{the cyclic-quotient formulas}
gives \(u\in\Lambda_0\). Thus, the corresponding \(H_{\rm lin}\)-summand
\(U\) affords an ordinary extension \(\Theta_F\) of
\(\chi\otimes\psi^\vee\) to \(A_\chi\times_{A/X}H_\psi\). Given \(b\) in the mixed stabilizer, we have that the \(\sigma_b\)-semilinear action on \(H_{\rm lin}\) stabilizes
\(U\) and intertwines \(\Theta_F^b\) with \(\Theta_F\). Thus, \(\Theta_F\)
has a \(b\)-invariant character.
Given \(z\in\Z(L)\), the common central character \(\omega\) gives
\(\rho(z)=\omega(z)1_V\) and \(\tau(z)=\omega(z)1_W\). Thus,
we find \(\Theta_F(z,z)=1\).

Put \(F=A_\chi\times_{A/X}H_\psi\). Since \(C_A(X)=\Z(L)\), the preceding diagonal-kernel calculation and Corollary~\ref{exc:projective} give
\((A_{\chi^{\HH}},X,\chi)_{\HH}\succeq_c(H_{\psi^{\HH}},M,\psi)_{\HH}\).
The mixed stabilizers agree by Lemma~\ref{lem:fiber-transport}.
Under the additional Sylow and automorphism hypotheses, apply
Lemma~\ref{red:natural-triple-transport} with \(P=R\) to obtain the natural triples.
Given a parent orbit \(\mathcal O\), fix \(\Omega\) on one parent \((\rho,\tau)\),
and transport its normalized models by \(j\).
By Lemma~\ref{lem:fiber-transport}, \(\Omega\) is \(J\)-equivariant.
Thus, on \((\rho,\tau)^j\) the pairing is independent of \(j\).
\end{proof}
\begingroup
\setlength{\emergencystretch}{3em}


\subsectionanchor{lin:evengl}
For \(q=2^f\), put \(G_e=\mathrm{GL}_e(q)\), and let
\(U_e\le G_e\) be upper unitriangular. Let \(J_e\) be the permutation matrix for \(i\mapsto e+1-i\). Define \(\gamma_e(g)=J_e g^{-T}J_e^{-1}\) and
\(\phi_e(g)=(g_{ij}^2)_{ij}\). With \(K=\Q^{\mathrm{ab}}\), we choose \(v=\sqrt q\). For \(\sigma\in\Gal(K/\Q)\), we put
\(\epsilon_\sigma=\sigma(v)/v\in\{1,-1\}\).
Define \(\xi_e(u)=(-1)^{\operatorname{Tr}_{\F_q/\F_2}
                            (\sum_{i=1}^{e-1}u_{i,i+1})}\).
Given \(u\in U_e\), \((u^{-1})_{i,i+1}=-u_{i,i+1}\) for \(1\le i<e\).
Thus, \((\gamma_e(u))_{i,i+1}=u_{e-i,e-i+1}\), since \(q\) is even.
\(\operatorname{Tr}_{\F_q/\F_2}(t^2)=\operatorname{Tr}_{\F_q/\F_2}(t)\).
Hence, we find \(\xi_e\gamma_e=\xi_e\phi_e=\xi_e\).

The Gelfand--Graev module \(W_e=\operatorname{Ind}_{U_e}^{G_e}\xi_e\)
contains each cuspidal \(\rho\) with multiplicity one
\citebyparen{ExcDM} and \citebyparen{LinCuspidal}. Let \(W_{e,\rho}\) be its \(\rho\)-isotypic
component. For \(f\in W_e\), we define \((D_a f)(g)=f(a^{-1}(g))\) for \(a\in\{\gamma_e,\phi_e\}\),
and define \((U_\sigma f)(g)=\sigma(f(g))\). Given a linear character
\(\delta\) of \(\F_q^\times\), we put
\((C_\delta f)(g)=\delta(\det g)f(g)\). For right translation \(R(x)\),
we have \(R(x)C_\delta=\delta(\det x)C_\delta R(x)\). Therefore,
we find \(C_\delta W_{e,\rho}=W_{e,\rho(\delta\circ\det)}\). The operators
\(D_a,U_\sigma,C_\delta\) satisfy the semidirect-product relations on \(W_e\). \(D_aW_{e,\rho}=W_{e,a\cdot\rho}\), where
\((a\cdot\rho)(g)=\rho(a^{-1}(g))\), and
\(U_\sigma W_{e,\rho}=W_{e,\rho^\sigma}\).

Fix a Harish--Chandra label \((\rho_j,\nu_j)_j\), with distinct
\(\rho_j\in\Irr(G_{e_j})\). Put \(m_j=|\nu_j|\) and
\(N_j=e_jm_j\), so \(\sum_jN_j=n\). Order the \(\rho_j\) with the \(m_j\) occurrences of each \(\rho_j\) consecutive. Let \(I\) be Harish--Chandra
induction of \(\bigotimes_j W_{e_j,\rho_j}^{\otimes m_j}\).
Let \(a\) stabilize \((\rho_j,\nu_j)_j\) under the operations on \(I\). Write \(\gamma_a\in\{0,1\}\) for its
graph exponent, and \(\sigma_a\) for its coefficient component.
Let \(F_a\) act before sorting. If \(\gamma_a=1\),
we have that the graph map \(\gamma_n\) puts both the blocks and the \(m_j\) occurrences of each \(\rho_j\) in opposite order. There \(\delta\) acts by \(f(g)\mapsto \delta(\det g)C_\delta f(g)\), where \(C_\delta=\bigotimes_j C_{\delta,j}^{\otimes m_j}\). Consequently, the relation for
\(R(x)C_\delta\) gives parabolic covariance and \(F_aF_b=F_{ab}\).

\begin{lemma}\label{lin:hcsort}
For an ordering \(o\) of the \(\rho_j\)-groups, we write \(I_o\) for its induced module. For \(o\to o'\), there is a
normalized isomorphism \(J_{o',o}:I_o\to I_{o'}\). These maps satisfy
\(J_{o'',o'}J_{o',o}=J_{o'',o}\). On
\(\operatorname{End}_{G_n}(I_o)\), conjugation by \(J_{o',o}\) acts by \(T_s\mapsto T_{s'}\), where
\(s'=wsw^{-1}\) and \(w\) acts by \(o\mapsto o'\). On each \(\rho_j\)-block the ordering is increasing under \(w\).
\end{lemma}
\begin{proof}
First, transpose neighboring factors of ranks \(u,w\), with distinct
cuspidal labels \(\rho,\tau\). In \(\mathrm{GL}_{u+w}(q)\), let \(P=LV\) and
\(P^-=LV^-\) be opposite parabolics. For induced functions \(f\), we put
\((A_-f)(g)=\sum_{y\in V^-}f(yg)\) and
\((A_+f)(g)=\sum_{x\in V}f(xg)\). Then, \(A_-\) maps the \(P\)-space
to the \(P^-\)-space, and \(A_+\) maps back. Indeed, \(L\) normalizes
both \(V,V^-\), so \(A_-,A_+\) are \(L\)-equivariant. Mackey theory gives \(A_+A_-=c1\) and \(A_-A_+=c'1\). Indeed, the transposition \(t\) can intertwine the labels only if \(u=w\)
and \(\rho=\tau\). For \(b\) in the source module, we choose \(f\) supported on \(P\) with
\(f(1)=b\). Given \(x\in V\) and \(y\in V^-\), the condition \(yx\in P\)
gives \(y=1\). Thus, \((A_+A_-f)(1)=q^{uw}b\). Similarly,
\(A_-A_+\) has scalar \(q^{uw}\). Hence, the normalized maps
\(v^{-uw}A_-\) and \(v^{-uw}A_+\) are inverse. By tensor permutation, the \(P^-\)-space is isomorphic to \(I_{o'}\).

On adjacent factors of ranks \(u,w,z\), write \(n_{ij}(X)\) for the block transvection. Then,
\(n_{12}(X)n_{23}(Y)n_{13}(Z)=n_{13}(Z+XY)n_{23}(Y)n_{12}(X)\).
Thus, both braid words parametrize \(\mathcal R\). Their
tensor permutations \(\pi_{\mathrm{left}},\pi_{\mathrm{right}}\) agree.
Both normalization exponents are \(uw+uz+wz\). Hence,
\(J_{\mathrm{left}}=J_{\mathrm{right}}\). Operators at disjoint positions satisfy \(J_iJ_j=J_jJ_i\). Induction in stages carries them to \(I\). A shuffle of whole \(\rho_j\)-groups crosses only
distinct labels. Consequently, \(J_{o'',o'}J_{o',o}=J_{o'',o}\).

Let \(s\) transpose neighboring factors of \(\rho_j\). Choose \(w_0'\) increasing on their positions, and put \(s'=w_0's(w_0')^{-1}\).
Both words in \(w_0's=s'w_0'\) are reduced. Their common radical is \(V_{w_0's}\). Hence, the shuffle
\(J_{w_0'}=J_{o',o}\) carries the \(s\)-supported line \(\ell_s\) to
\(\ell_{s'}\). In the type \(A\) algebra, the normalized generator
\(T_s\in\ell_s\) satisfies \(T_s^2=(q^{e_j}-1)T_s+q^{e_j}\).
The cuspidal Harish--Chandra series of \(\mathrm{GL}\) has label
\(q^{e_j}\). Equivalently, the Green degree ratio is \(q^{e_j}\), with larger degree at label \((1,1)\) \citebyparen{Green}. The supported operator \(T_s\) has \(\operatorname{tr}T_s=0\), since every
diagonal \(P\)-coset block of \(T_s\) is zero. Normalize its \((1,1)\)-eigenvalue
to \(-1\), and the displayed relation follows.
If \(cT_s\) satisfies the relation, \(c^2=1\) and \(c^2=c\). Thus, \(c=1\), so \(T_{s'}\) is unique on
\(\ell_{s'}\). The raw operations stabilize \(\ell_{s'}\), while \(q^{e_j}\in\Q\). A permutation matrix \(P\) has
\(\det P=1\), since \(q\) is even. Therefore, \(T_{s'}\) remains
normalized under \(\gamma_n,\phi_n,\delta,\sigma\).
\end{proof}

Given the transformed ordering \(ao\), we let \(w_a:ao\to o\) be the stable shuffle of the \(\rho_j\)-groups.
By the choice of \(w_a\), its restriction to each \(\rho_j\)-group is increasing. Put \(L_\chi(a)=\ell(w_a)\). A crossing of groups \(i,j\) contributes
\(N_iN_j\). Choose \(J_w\) from Lemma~\ref{lin:hcsort}. For \(\nu\vdash m\), put
\(K(\nu)=\binom m2+\sum_{(i,j)\in\nu}(j-i),\qquad H_\chi=\sum_j e_j K(\nu_j).\)
\begin{proposition}\label{lin:evenfactor}
Let \(\chi\) have label \((\rho_j,\nu_j)_j\), and let
\(\mathcal S_\chi\) be its joint stabilizer. Given \(a,b\in\mathcal S_\chi\), choose intertwiners with semilinear factor
\(\alpha_\chi(a,b)=\epsilon_{\sigma_a}^{\,k_\chi(b)},\; k_\chi(b)=L_\chi(b)+\gamma_bH_\chi\pmod2.\)
In particular, we put \(E_\chi=\langle\phi_n,\gamma_n\rangle_\chi\). Then, \(\chi\) extends to \(\mathrm{GL}_n(q)\rtimes E_\chi\).
\end{proposition}
\begin{proof}
On \(I\), we put \(D_a=J_{w_a}F_a\). Under \(a\), the coefficient
\(v^{-\ell(w_b)}\) in \(J_{w_b}\) acquires the sign
\(\epsilon_{\sigma_a}^{L_\chi(b)}\). The unnormalized intertwining maps are \(a\)-equivariant. For the longest permutation \(w_0\), we have \(\ell(w_0w_bw_0)=\ell(w_b)\). By Lemma~\ref{lin:hcsort}, \(D_aD_b=\epsilon_{\sigma_a}^{L_\chi(b)}D_{ab}\).
Given any \(\rho_j\), we let \(S_j\) be a rational Specht module for \(\mathcal H_j\), the
Hecke algebra of \(\mathfrak S_{m_j}\) with deformation value \(q^{e_j}\). Let \(w_j^*\) be its longest permutation. Then,
\(C_j=v^{-e_jK(\nu_j)}T_{w_j^*}\) conjugates \(T_i\) to \(T_{m_j-i}\).
With \(Q=q^{e_j}\), the quadratic relation is \((T_i-Q)(T_i+1)=0\).
By \citeby[proof of Lemma~4.4, (4.2)]{FeitMS},
\(T_{w_j^*}^2=Q^{K(\nu_j)}I\) on \(S_j\). Thus, \(C_j^2=I\).

Put \(S=\bigotimes_j S_j\). Given \(a\in\mathcal S_\chi\), we define
\(C_a\) by permuting factors, applying \(\sigma_a\) in the rational
bases, and with \(C_j\) on each factor if \(\gamma_a=1\). The Hecke
matrices in \(C_j\) are rational. Hence,
\(C_aC_b=\epsilon_{\sigma_a}^{\gamma_bH_\chi}C_{ab}\).
By Lemma~\ref{lin:hcsort}, \(D_a\) and \(C_a\) induce the same
action \(\beta_a\) on \(\mathcal A=\bigotimes_j\mathcal H_j\). Thus,
\(D_ax=\beta_a(x)D_a\) and \(C_ax=\beta_a(x)C_a\) for \(x\in\mathcal A\).
Therefore, \(U_a:u\mapsto D_auC_a^{-1}\) acts
on \(\operatorname{Hom}_{\mathcal A}(S,I)\). The factor of \(U_aU_b\)
is the quotient of those for \(D_aD_b\) and \(C_aC_b\). Since both factors are signs, \(U_aU_b=\alpha_\chi(a,b)U_{ab}\).
The parity of \(L_\chi\) is additive. Indeed, \((-1)^{L_\chi(a)}=\operatorname{sgn}(w_a)\), and \(\operatorname{sgn}(w_0w_aw_0)=\operatorname{sgn}(w_a)\). \(H_\chi\) is invariant under label permutations. Therefore,
\(k_\chi\) is additive modulo two. If \(\sigma_a=1\), 
\(\alpha_\chi(a,b)=1\), giving the extension to
\(\mathrm{GL}_n(q)\rtimes E_\chi\).
\end{proof}

\subsectionanchor{lin:evencore}
With \(\ell\) odd, we put \(d=\operatorname{ord}_\ell(q)\).
With \(n=Ad+r\) and \(0\leq r<d\), we put \(a_0=v_\ell(q^d-1)\). The label \(\rho_j\) of Section~\ref{lin:evengl} has Frobenius orbit
\(\mathcal O(\theta_j)\), where
\(\theta_j\) is regular on \(\F_{q^{e_j}}^\times\) and
\(|\mathcal O(\theta_j)|=e_j\). Put
\(g_j=(d,e_j),\; D_j=d/g_j,\; b_j=e_j/g_j\).
Fix an abacus convention for \(D_j\). Let \(\kappa_j\) be the
\(D_j\)-core of \(\nu_j\), and let \((\mu_{j,k})_{0\le k<D_j}\) be
its quotient. Put \(w_j=\sum_k|\mu_{j,k}|\).
\phantomsection\label{lin:evendegree}
In Lemma~\ref{lem:signed-hook}, set \((Q,p,w,n_0,m_j,a)=(q,\ell,A,r,D_j,a_0)\).
Thus, \(\chi\) has \(\ell'\)-degree only if \(e_j\mid d\) for
\(w_j>0\) and \(\sum_j e_j|\kappa_j|=r\).

Decompose \(\F_q^n\) into \(A\) blocks of dimension \(d\),
each isomorphic with \(\F_{q^d}\), and a residual space of
dimension \(r\). Put \(T_d=\F_{q^d}^\times\), \(N_1=T_d\rtimes\langle r_0\rangle\), \(\widetilde M=G_r\times(N_1\wr\mathfrak S_A)\) and \(r_0(t)=t^q\).
Put \(G_0=1\) and \(\widetilde G=G_n\). Then, \(\widetilde M\) is
the Sylow \(\Phi_d\)-torus normalizer in \(\widetilde G\). It contains
\(\N_{\widetilde G}(P)\), for some \(P\in\Syl_\ell(\widetilde G)\), and may be larger. If \(w_j>0\), \(e_j\mid d\). With \(\theta=\theta_j\circ\mathrm N_{\F_{q^d}/\F_{q^{e_j}}}\), we put \(m=d/e_j\). Choose \(\zeta_m=\zeta_d^{e_j}\). The inertia group of
\(\theta\) in \(N_1\) is \(T_d\rtimes\langle r_0^{e_j}\rangle\).
Thus, its \(m\) extensions \(\widehat\theta_k\) satisfy
\(\widehat\theta_k(r_0^{e_j})=\zeta_m^k\), for \(0\le k<m\). Set
\(V_{\theta,k}=\operatorname{Ind}_{T_d\rtimes\langle r_0^{e_j}\rangle}^{N_1}\widehat\theta_k\).
Hence, Clifford theory gives \(\Irr(N_1\mid\theta)=\{V_{\theta,k}:0\le k<m\}\).
Conversely, we let \(\eta\in\Irr(T_d)\) have orbit length \(e\).
Then, \(e\mid d\), and \(\eta(t^{q^e-1})=1\) for \(t\in T_d\). Write \(N_e=\mathrm N_{\F_{q^d}/\F_{q^e}}\). Thus,
\(\ker(N_e)=\{t^{q^e-1}:t\in T_d\}\leq\ker(\eta).\)
Since \(N_e\) is onto, we find a unique \(\eta_0\in\Irr(\F_{q^e}^\times)\) with \(\eta=\eta_0\circ N_e\).

\begin{proposition}\label{lin:evenbase}
There is a bijection \(\widetilde\Omega:
\Irr_{\ell'}(\widetilde G)\to\Irr_{\ell'}(\widetilde M)\).
Next, the residual label of \(\widetilde\Omega(\chi)\) is \(\chi_0\in\Irr(G_r)\) from the cores \((\kappa_j)\). The partition at \(V_{\theta,k}\) is \(\mu_{j,k}\). \(\widetilde\Omega\) matches central characters. If \(\lambda\in\Irr(\F_q^\times)\), \(\widetilde\Omega\) is equivariant for the twist \(\lambda\circ\det\). It is also equivariant for \(\mathcal H_\ell\) and the lifts \(u,c_T\) below.
The factors \(\alpha_\chi,\alpha_{\chi_0}\) from {\rm Proposition~\ref{lin:evenfactor}} agree on \(\mathcal S_\chi\).
\end{proposition}
\begin{proof}
The one-block character \(V_{\theta,k}\) has degree \(e_j\mid d\).
Since \(d\mid\ell-1\), its degree is prime to \(\ell\). By \citeby[\S4.3 and Theorem~2.3.21]{JamesKerber},
\(v_{\rm bulk}=v_\ell(A!)-\sum_{j,k,c\in\mu_{j,k}}v_\ell(h(c))\).
\(|G_r|\) is prime to \(\ell\),
since \(r<d\).
Conversely, each residual partition is a \(D_j\)-core. Indeed, a
\(D_j\)-hook would require \(e_jD_j=db_j\ge d\) dimensions. Combine the bulk quotients \(\mu_{j,k}\) with the residual cores
\(\kappa_j\). Set \(\kappa_j=\varnothing\) for absent \(\rho_j\). The inverse map \(\mathrm{cq}^{-1}\) gives a unique label
\((\rho_j,\nu_j)_j\). Thus, \(v_\ell(\chi(1))=v_\ell(\widetilde\Omega(\chi)(1))\),
and \(\widetilde\Omega\) is bijective on \(\Irr_{\ell'}(\widetilde G)\).
By Proposition~\ref{lin:evenfactor}, the operations act on \(\rho_j\) and leave the partition \(\nu_j\) fixed. Locally they act on \(\theta\).
\(\mathcal H_\ell\) fixes \(\zeta_d\), since \(d\mid\ell-1\).
The graph lift has \(c_T(t)=t^{-1}\) for \(t\in T_d\) and \(c_T(r_0)=r_0\).
A determinant twist by \(\lambda\) restricts to
\(\lambda\circ\mathrm N_{\F_{q^d}/\F_q}\). It has value one on
\(r_0\) and the block permutation matrices, since \(q\) is even.
Thus, the twist fixes \(k\). The Specht modules \(\mathrm{Sp}^{\mu_{j,k}}\) are rational, so
\(\widetilde\Omega\) is equivariant under these operations. Given \(z\in\F_q^\times\), the local label has value
\(\theta_j(z)^{d/e_j}\). \(|\nu_j|-|\kappa_j|=(d/e_j)w_j\). Hence, the central
characters agree on \(z\).

Take \(\kappa_j=\varnothing\) for absent cores. The shuffles
\(w_a,w_a^0\) have the same label permutation. If \(d\) is even, 
\(N_j-e_j|\kappa_j|=dw_j\) for each active label. Consequently,
\(L_\chi\equiv L_{\chi_0}\pmod2\). For partitions \(\mu\subset\lambda\) with \(|\lambda|=s\), suppose that \(\lambda/\mu\) is a rim hook of length \(D\), with contents
\(c,c+1,\ldots,c+D-1\). Thus, the change in \(K\) is
\(\binom{s}{2}-\binom{s-D}{2}+Dc+\binom D2
        =D(s+c-1)\). For active labels, \(e_jD_j=d\). Thus, if
\(d\) is even, \(H_\chi\equiv H_{\chi_0}\pmod2\).
If \(d\) is odd, \(\mathcal H_\ell\) fixes \(\sqrt q\)
by \citeby[Lemma~2.3(d)]{RSST}. Thus, \(\epsilon_\sigma=1\)
for \(\sigma\in\mathcal H_\ell\). In either parity, Proposition~\ref{lin:evenfactor}
gives \(\alpha_\chi=\alpha_{\chi_0}\) on \(\mathcal S_\chi\).
\end{proof}

\begin{lemma}\label{lin:evenlift}
On the bulk character spaces \(\mathcal V\), the field and graph lifts
\(u,c_T\), coefficient action in \(\mathcal H_\ell\), and twists by
\(\lambda\circ\det\) admit factor \(1\). \(u^f=r_0\) on each block of \(\mathcal V\).
\end{lemma}
\begin{proof}
Define \(u(t)=t^2\) and \(c(t)=t^{-1}\) on \(T_d\). Put
\(A_1=T_d\rtimes(C_{fd}\times C_2)\), with generators \(u,c\), and
put \(r_0=u^f\). For \(0\le k<d\), we choose
\(\eta_k\in\mu_{\ell-1}\) with \(\eta_k^f=\zeta_d^k\). Such
\(\eta_k\) exists. Indeed, \(q=2^f\in\F_\ell^\times\) has order
\(d\). Thus, the image of the \(f\)-power map on \(\F_\ell^\times\)
contains the subgroup of order \(d\). The same holds in \(\mu_{\ell-1}\), a cyclic group. Hence, \(\eta_k^{fd}=1\).

Let \(\xi_k\in\Irr(\langle u,c\rangle)\) satisfy
\(\xi_k(u)=\eta_k\) and \(\xi_k(c)=1\). Put
\(W_k=\operatorname{Ind}_{\langle u,c\rangle}^{A_1}\xi_k\).
We find one \(N_1\)-\(\langle u,c\rangle\) double coset. Thus,
\(W_k|_{N_1}=\operatorname{Ind}_{\langle r_0\rangle}^{N_1}(r_0\mapsto\zeta_d^k)\).
If \(e=e_j\), the restriction \(V_{\theta,j}|_{\langle r_0\rangle}\)
is induced from \(r_0^e\mapsto\zeta_{d/e}^j\). By \citeby[Lemma~5.2]{IsaacsCT},
\(\langle W_k|_{N_1},V_{\theta,j}\rangle_{N_1}=1\) precisely when
\(k\equiv j\pmod{d/e}\), and is zero otherwise. Choose \(k=j\), with
\(0\le j<d/e\), throughout each orbit. The matrices of \(W_k\) in
the \(T_d\)-indexed basis are monomial over \(\Q(\eta_k)\), which
\(\mathcal H_\ell\) fixes.

For a determinant twist \(\lambda\circ\det\), the basis action is
multiplication by \(\lambda\circ\mathrm N_{\F_{q^d}/\F_q}\). Write
\(\mathrm N=\mathrm N_{\F_{q^d}/\F_q}\). Given \(t\in T_d\), we have
\(\mathrm N(u(t))=\mathrm N(t)^2\) and
\(\mathrm N(c(t))=\mathrm N(t)^{-1}\). \((\lambda\circ\mathrm N)(1)=1\). Hence, \(u,c,\mathcal H_\ell\) compose ordinarily
on the \(W_k\)-family. Its isotypic components \(W_k[V_{\theta,j}]\)
inherit this composition. \(u^f=r_0\) on \(W_k\). For
\(\mathcal V\), tensor permutations and rational Specht factors
\(\mathrm{Sp}^{\mu}\) satisfy these relations. On \(N_1\wr\mathfrak S_A\), induction gives the same relations. Thus,
\(\mathcal V\) inherits them.
\end{proof}

Choose a trace-orthonormal \(\F_q\)-basis
\(\mathcal B\) of \(\F_{q^d}\). The pairing
\(B(x,y)=\operatorname{Tr}_{\F_{q^d}/\F_q}(xy)\) is nondegenerate.
\(B(x,x)=\operatorname{Tr}(x)^2\), and \(\operatorname{Tr}\)
is onto. Thus, \(B\) is nonalternating. Since \(\F_q\) is perfect,
\(B\) is equivalent to \(I_d\). In \(\mathcal B\), we have that the
multiplication matrix \(m_t\) satisfies \(m_t^T=m_t\) for \(t\in T_d\),
and \(r_0\) is orthogonal. Write \(u=g\phi\), where \(\phi\) squares
matrix entries. The identity
\(\operatorname{Tr}(x^2y^2)=\operatorname{Tr}(xy)^2\) gives
\(g^Tg=1\), so \(\det g=1\). On each bulk block \(u^f=r_0\).
Similarly, on the residual block, take \(\phi\).

With \(B_0=\operatorname{diag}(I_{Ad},J_r)\), we set \(c_T=\operatorname{Int}(B_0^{-1})(-T)\), where \((-T)\) is inverse
transpose. Then, \(c_T(t)=t^{-1}\) for \(t\in T_d\), while \(c_T\)
fixes \(r_0\) and block permutations. \(c_T\) satisfies \(c_T\,u=u\,c_T\). Relative to \(\gamma_n\), the inner correction is \(B_0^{-1}J_n\), a permutation matrix over \(\F_2\).
Thus, \(\det(B_0^{-1}J_n)=1\), so \(\lambda(\det(B_0^{-1}J_n))=1\).
The inner corrections for \(u,c_T\) are multiplicative on each
base representation \(\rho\). In particular, \(u^f=r_{\rm all}\),
where \(r_{\rm all}=\operatorname{diag}(\underbrace{r_0,\ldots,r_0}_{A},I_r)\).


\subsection{Linear mixed comparison}
\label{lin:odd-d-shuffle}
With \(q=p^f\), we let \(p,\ell\) be distinct odd primes. Take \(d,A,r,e_i,\nu_i,\kappa_i,w_i\) from Section~\ref{lin:evencore}.
By Lemma~\ref{lem:signed-hook}, \(\chi(1)\) has the \hyperref[lin:evendegree]{linear valuation}. With \(N_i=e_i|\nu_i|\), we write \(R_i=e_i|\kappa_i|\).
For an \(\ell'\)-degree parent, these satisfy \(N_i-R_i=dw_i\),
since \(w_i>0\) implies \(e_i\mid d\). For a determinant character
\(\delta\) let \(t_\delta\in\F_2\) be defined by
\(\delta(-1)=(-1)^{t_\delta}\). For a cuspidal label \(\rho_i\),
we put \(s_i=\omega_{\rho_i}(-I_{e_i})\) and write \(s_i=(-1)^{b_i}\).

\begin{lemma}\label{lin:odd-cusp}
Let \(\rho\) be cuspidal of odd rank \(e\). The \(\rho\)-isotypic Gelfand--Graev space \(V_\rho\) admits simultaneous transports for field automorphisms \(\varphi\), the graph automorphism \(\gamma\), determinant characters \(\delta\), and coefficient automorphisms \(\sigma\). The transports for \((\varphi,\gamma,\delta,\sigma)\) satisfy their semidirect-product law.
For arbitrary rank \(e\), a multiplicity-one irreducible Gelfand--Graev summand
admits field, determinant and coefficient transports with their semidirect-product law
if each determinant character is trivial on \(\F_p^\times\), where \(p\) is the field characteristic.
\end{lemma}
\begin{proof}
Given \(U_e\), the source character is
\(\xi(u)=\zeta_p^{\operatorname{Tr}_{\F_q/\F_p}
(\sum u_{i,i+1})}\). Next, for \(a\in\F_p^\times\), we put
\(t(a)=\operatorname{diag}(a^{(e-1)/2},\allowbreak a^{(e-3)/2},
                    \allowbreak\ldots,\allowbreak a^{-(e-1)/2})\).
Adjacent diagonal entries of \(t(a)\) have ratio \(a\), and
\(\det t(a)=1\). \(\gamma:g\mapsto J_eg^{-T}J_e^{-1}\) gives \(\gamma(t(a))=t(a)\) and \(\gamma(B_e)=B_e\) for the upper triangular subgroup \(B_e\).
Given a coefficient automorphism \(\sigma\) with
\(\sigma(\zeta_p)=\zeta_p^{a_\sigma}\), we define operators on
functions by \((S_\sigma h)(g)=\sigma\bigl(h(t(a_\sigma)^{-1}g)\bigr)\)
and \((Ch)(g)=h(t(-1)^{-1}\gamma(g))\).
The two changes to \(\xi\) cancel in each formula. Thus, \(S_\sigma\) and \(C\) stabilize the model. The maps \(a\mapsto t(a)\) and
\(\sigma\mapsto a_\sigma\) are homomorphisms. Therefore,
\(S_\sigma S_\tau=S_{\sigma\tau}\). Since
\(\gamma(t(a))=t(a)\), one also has \(C^2=1\) and
\(CS_\sigma=S_\sigma C\). The matrices \(t(a)\) are fixed by
entrywise \(p\)-power.
Multiplication by \(\delta(\det g)\) contributes
no scalar at \(t(a)\), and the multiplier \(\delta(\det g)\) has the given transform under \(\varphi,\gamma,\sigma\). By \citeby[p.~76]{LinCuspidal}, \(V_\rho\) has multiplicity \(1\). Thus, each transport maps \(V_\rho\) to its target summand.

For the arbitrary-rank assertion, use
\(t_0(a)=\operatorname{diag}(a^{e-1},a^{e-2},\ldots,1)\) and
\((S_{0,\sigma}h)(g)=\sigma(h(t_0(a_\sigma)^{-1}g))\),
with field operator \((\Phi h)(g)=h(g^{(p^{-1})})\).
The same source and composition calculations apply without the graph operator.
The only determinant correction is \(\delta(\det t_0(a))=1\), since
\(\det t_0(a)\in\F_p^\times\). Restriction to the multiplicity-one summands gives the transports.
\end{proof}

Suppose that \(d\) is odd. By Proposition~\ref{lin:evenbase}, for \(d\), tensor the Specht factor at
\((\theta_i,k)\) with \(\operatorname{sgn}^{b_i}\). At \(r_0^{e_i}\), keep the value \(\zeta_{d/e_i}^{\,k}\) on the inertia group \(I\) of the character. The determinant
of \(r_0\) is \((-1)^{d-1}=1\), while a permutation \(\pi\) of the \(d\)-dimensional blocks has determinant \(\operatorname{sgn}(\pi)\). Every active \(e_i\) is odd,
so the twist by \(\delta\) changes \(b_i\) by \(t_\delta\).
The sign \((-1)^{t_\delta}\) occurs on the complement under \(\delta\). Hence, the partition index \(\nu\) satisfies \(\nu^\delta=\nu\). The modification indexed by \(b_i\) has the original scalar values at \(zI\). Given any Specht character \(\xi\), \((\xi\operatorname{sgn}^{b_i})(1)=\xi(1)\). Given \(a\in\{\varphi,\gamma,\sigma\}\), \(\theta_i^a(-1)=\theta_i(-1)\), so \(b_i^a=b_i\). Next, \(\mathcal S\) admits Harish--Chandra transport. At even \(d\), see Section~\ref{lin:even-period}. The ranks \(e\) of cuspidal factors are arbitrary. If \(2\mid e\), take the transports of Lemma~\ref{lin:even-d-raw} for \(e\). The source space \(V\) has the same scalar factors.

\begin{lemma}[Transport on repeated cuspidal factors]
\label{lin:odd-hc-transport}
With \(G=\operatorname{GL}_n(q)\), we let \(L\leq G\) be an ordered Levi subgroup. Let \(V=\bigotimes_i V_i\) be an ordered tensor of modules \(V_i\), cuspidal for the factors of \(L\), grouped by label. Next, we write \(I=R_L^G(V)\) and choose \(v=\sqrt q\). Let \(a\) be a composition of determinant twists \(\delta\), field operations \(\varphi\), graph operations \(\gamma\), and coefficient operations \(\sigma\). For a repeated label \(\rho\), let \(T\in\operatorname{End}_G(I)\) be a normalized generator for \(\rho\). Under \(a\), the normalized generator is \(T_a\) on \(I_a\). In particular, on \(m\) identical labels, \(\gamma\) acts by \(i\mapsto m+1-i\) on positions. Let a stable shuffle \(w\) permute groups of labels. The transposition \(J_w\) under \(a\) has scalar \(\left(\delta_a(-1)\,\frac{\sigma_a(v)}{v}\right)^{L(w)}\) relative to \(J_{w,a}\) for the transported order. \(L(w)\) counts inversions of \(w\), weighted by block dimensions.
\end{lemma}
\begin{proof}
Write \(P=LU\) and realize \(I\) on functions with
\(f(lug)=\lambda(l)f(g)\), where \(\lambda\) affords \(V\).
Source maps act on values; field and graph maps change the argument,
and the graph reverses the Levi coordinates. Coefficients act on values.
For a determinant twist use
\(f(g)\mapsto\delta(\det g)C_\delta f(g)\), where
\(\lambda(l)C_\delta=\delta(\det l)C_\delta\lambda(l)\).
This identity verifies left covariance.
The compensating source diagonals preserve \(P\)-coset supports,
so the raw transports have precisely the product \(\beta(a,b)\)
of the cuspidal factors, which need not be trivial.

For two adjacent copies of a cuspidal module of rank \(e\),
the kernel line on their transposition double coset is spanned at
its representative by the tensor flip, by Schur's lemma.
Induction in stages gives the same line in the full list.
Every raw transport preserves this line, with the reversed positions
\(j,j+1\mapsto m-j,m-j+1\) under the graph.
Its normalized generator satisfies
\((T-q^e)(T+1)=0\) \citebyparen[(4.3)]{FeitMS},
with parameter \(q^e\) by \citeby[Theorem~14]{Green}.
On this line the normalization is unique: if \(cT\) satisfies
this relation, comparison gives \(c^2=c=1\).
Since the transported pair has the same rational parameter,
\(F_aTF_a^{-1}=T_a\), including for determinant twists.

For distinct adjacent labels of ranks \(u,w_1\), take the
opposite-radical crossing from Lemma~\ref{lin:hcsort}, with
inverse block-permutation representative for the reverse crossing.
The proof there gives raw composite \(q^{uw_1}I\), normalization
\(v^{-uw_1}\), the braid and inverse relations, and
\(J_wT_sJ_w^{-1}=T_{wsw^{-1}}\) for stable shuffles.
Those calculations use only block transvections and radical cardinalities,
so hold over \(\F_q\) also when \(q\) is odd.
For covariance, radical translations have determinant \(1\),
while the crossing representative has determinant \((-1)^{uw_1}\).
Thus a determinant twist contributes \(\delta_a(-1)^{uw_1}\),
and the normalization contributes
\((\sigma_a(v)/v)^{uw_1}\).
The flip satisfies
\(\tau_{ij}(C_i\otimes C_j)=(C_j\otimes C_i)\tau_{ij}\).
Field and graph maps permute the radical coordinates, and the
permutation representative satisfies \(w_{\rm mat}^{-T}=w_{\rm mat}\),
so they add no scalar. Multiplying over the crossings gives
\((\delta_a(-1)\sigma_a(v)/v)^{L(w)}\).
\end{proof}

On the ordered induction \(I\), we let \(F_a\) be the raw transport and put \(D_a=J_{w_a}F_a\). The shuffle \(w_a\) regroups the labels. For \(a,b\), the raw cuspidal factors have product \(\beta(a,b)\), with multiplicities. The partition \(\nu_i\) gives a Specht representation \(S_{\nu_i}\) of the Hecke algebra \(\mathcal H_i\) with deformation value \(q^{e_i}\), defined over \(\Q\). The graph operator on \(S_{\nu_i}\) is \(B_i=v^{-e_i K(\nu_i)}T_{w_0}\), where \(K(\nu_i)\) is defined in Proposition~\ref{lin:evenfactor} for \(\nu_i\). By \citeby[proof of Lemma~4.4, (4.2)]{FeitMS}, \(B_i^2=1\). Let \(\mathcal V=\bigotimes_i S_{\nu_i}\). Rational factor permutations and \(B_i\) give the intertwiner \(C_a\) on \(\mathcal V\). The intertwining space \(\mathcal W\) admits the map \(h\mapsto D_a h C_a^{-1}\). Given any normalized generator \(T\), Lemma~\ref{lin:odd-hc-transport} proves that the map on \(\mathcal W\) is well defined. For \(a,b\) in the joint stabilizer \(J\), the scalar is \phantomsection\label{lin:odd-hc-factor}
\(\beta(a,b)
 \bigl(\delta_a(-1)\epsilon_{\sigma_a}\bigr)^{L(w_b)}
 \epsilon_{\sigma_a}^{\,\gamma_b\sum_i e_iK(\nu_i)}\), where
\(\epsilon_\sigma=\sigma(v)/v\).
Indeed, the stable shuffles for \(a,b\) compose to that for \(ab\). The rational Specht matrices for \(S_{\nu_i}\) are fixed by \(\sigma\). Thus, the coefficient effect concerns \(B_i\)'s normalization. We fix \(w_{\rm mat}\) in block order. For \(\gamma,\varphi\), inner corrections enter the factors on \(\widetilde M\).

\begin{proposition}\label{lin:odd-d-parity}
With \(d\) odd, we let \((\chi,\psi)\) be an \(\ell'\)-degree pair with local labels \((\theta_i,k)\). Let \(J\) be the full joint stabilizer of \((\chi,\psi)\). Given \(a,b\in J\), the torus lifts and transports \(\mathcal T\) from {\rm Lemma~\ref{lin:odd-hc-transport}} satisfy
\(\alpha_{\rm glob}(a,b)=\alpha_{\rm loc}(a,b).\)
\end{proposition}
\begin{proof}
By Lemma~\ref{lin:odd-hc-transport}, the crossing scalar is
\(\delta_a(-1)\epsilon_{\sigma_a}\), and the normalized internal
generators are transported unchanged. Since \(d\) is odd,
\(\epsilon_\sigma=\sigma(\sqrt q)/\sqrt q=1\) for \(\sigma\in\mathcal H_\ell\)
\citebyparen[Lemma~2.3(d)]{RSST}.
The active ranks \(e_i\) are odd, so Lemma~\ref{lin:odd-cusp}
gives their transports. For each inactive label use identical source
models and operators on both sides. Their possibly nontrivial
cuspidal factors therefore give the common \(\beta(a,b)\).

For \(b\in J\), let \(\pi_b\) permute its labels, and let \(\gamma_b\) be its graph exponent. Next, for \(\pi_b\), we choose weights \(N_i,R_i\) in the total shuffle lengths \(L_N(b),L_R(b)\). Both include the graph part \(\gamma_b\) on the label groups. Let \(L_w(b)\) be the local block length modulo \(2\), with weights \(w_i\). On each torus, \(\gamma\) fixes the block order. Since \(k\) is fixed, order by colour, \(k\). On the source subgroup \(L\), the corrected Specht sign for \(\pi\) accounts for \(\det\pi\), for each internal block permutation \(\pi\). Different orders of \(L\) admit a permutation isomorphism \(P_w\). The calculation at \(w^{-1}g\) gives
\(\alpha_{\rm glob}(a,b)=\beta(a,b)(-1)^{t_{\delta_a}L_N(b)}\)
and \(\alpha_{\rm loc}(a,b)=\beta(a,b)(-1)^{t_{\delta_a}
                                      (L_R(b)+L_w(b))}\).
The local field lift \(u\) on one block satisfies \(u^f=r_0\), by Lemma~\ref{lin:evenlift} with \(u(t)=t^p\). A suitable root exists because \(p^f\bmod\ell\) is an \(f\)-th power of order \(d\), and \(\det r_0=1\). If \(2\nmid d\), choose a trace-self-dual basis \((\beta_j)\) of \(\F_{q^d}/\F_q\) \citebyparen[Theorem 5.6]{LinTrace}. Its Moore matrix \(M_0=(\beta_j^{q^i})_{0\le i<d,\,1\le j\le d}\) satisfies \(M_0^TM_0=1\), so \(\det M_0=\pm1\). Write \(u=g\phi\). Then, \(M_0g=M_0^{(p)}\) and \(\det g=1\). Let \(c=\operatorname{Int}(B^{-1})(-T)\), where \(B=\operatorname{diag}(I_{Ad},J_r)\). The graph \(\gamma\) fixes the Borel, and \(B^{-1}J_n\) gives the inner correction, with determinant \((-1)^{C_0}\), where \(C_0=\binom n2+\binom r2\). Since \(g\) is orthogonal and \(u=\phi\) on the residual factor, \(cu=uc\). Thus, replacing the graph lift by \(c\) changes the factor by \((-1)^{t_{\delta_a}\gamma_b C_0}\).

It remains to show that \(L_N(b)+L_R(b)+L_w(b)+\gamma_b C_0\) is even when \(t_{\delta_a}=1\). Given \(X\in\{N,R,w\}\), we let \(\mathcal I_X=\{i:X_i\text{ is odd}\}\). Then, the weighted sign for \(\pi_b\) is the ordinary sign on \(\mathcal I_X\). Each \(\mathcal I_X\) is \(\pi_b\)-stable. Since \(N_i=R_i+dw_i\) and \(d\) is odd, \(\mathcal I_N=\mathcal I_R\mathbin{\triangle}\mathcal I_w\). Write \(\varepsilon_X=\operatorname{sgn}(\pi_b|_{\mathcal I_X})\). Thus, \(\varepsilon_N\varepsilon_R\varepsilon_w=1\). In the opposite order, the sums \(\sum_{i<j}N_iN_j\) and \(\sum_{i<j}R_iR_j\) cancel against their contributions to \(C_0\). The remaining parity is \(\gamma_b\sum_i h_i\), where \(h_i=\binom{N_i}{2}+\binom{R_i}{2}\pmod2\). In particular, for inactive \(i\), \(h_i=0\). When \(t_{\delta_a}=1\), every active rank \(e_i\) is odd, while other operations fix \(s_i\). Thus, \(s_{\pi_a(i)}=-s_i\) for active \(i\). Each active \(\pi_a\)-orbit has even length, and \(h_i\) is constant on that orbit. Hence, \(\sum_i h_i\equiv0\pmod2\). Therefore, \(\alpha_{\rm glob}(a,b)=\alpha_{\rm loc}(a,b)\) for all \(a,b\in J\).
\end{proof}

\subsectionanchor{lin:even-d-matrices}
Now, assume that \(p\) and \(\ell\) are odd and \(d\) is even. Put \(K_0=\F_{q^d}\). The trace form on \(K_0\) is
\(b_0(x,y)=\operatorname{Tr}_{K_0/\F_q}(xy).\)
Next, for a basis of \(K_0\), we write \(B\) for the Gram matrix of \(b_0\).
Since \(b_0\) is nondegenerate, \(\det B\ne0\).
The square class of \(\det B\) in \(\F_q^\times\) enters Lemma~\ref{lin:even-d-lifts}.

\begin{lemma}\label{lin:even-d-lifts}
Let \(T_d\) be the multiplication torus of \(K_0\). On \(K_0\), we choose semilinear lifts \(u,c_*\), and \(v_0=u^f\) is a linear element of \(\N_{\operatorname{GL}_d(q)}(T_d)\). Given \(t\in T_d\), one has \(utu^{-1}=t^p\) and \(c_*(t)=t^{-1}\). \(c_*u=uc_*\), \(c_*^2=1\), and \(v_0^d=-I\). The linear part \(g_u\) of \(u\) and \(v_0\) satisfy \(\det g_u=\det v_0=1\). Take graph maps \(c_{\rm Bor},c_{\rm loc}\). \(c_{\rm Bor}\) fixes the Borel, and \(c_{\rm loc}\) is the local graph on \(A\) bulk blocks and the residual space \(V_{\rm res}\). Then, the inner correction \(h\) from \(c_{\rm Bor}\) to \(c_{\rm loc}\) satisfies \(\det h=(-1)^{(d/2)A}\).
\end{lemma}
\begin{proof}
Choose an \(\F_q\)-basis of \(K_0\), with Moore matrix \(M_0\). Next, we write \(D=\det M_0\) and \(B=M_0^TM_0\). Then, \(B\) is the Gram matrix of \(b_0\). The \(q\)-power permutes the rows of \(M_0\) in a \(d\)-cycle. Hence, \(D^q=-D\) and \(D^2=\det B\). For \(u_0(x)=x^p=g\phi(x)\) in these coordinates, \(M_0g=M_0^{(p)}\) and \(g^TBg=B^{(p)}\). \(\det g=D^{p-1}\). In particular, \(r_0=u_0^f\) satisfies \(\det r_0=-1\). The graph \(c_0=\operatorname{Int}(B^{-1})(-T)\) satisfies \(c_0(t)=t^{-1}\) for \(t\in T_d\). \(c_0(r_0)=r_0\) and \(c_0u_0=u_0c_0\).

Let \(L=(q^d-1)/(q-1)\). In \(\F_{q^{2d}}^\times\), we choose \(z\) with \(z^{q^d}=-z\) and \(z^L=D^{-1}\). Indeed, a nonzero trace-zero element \(z_0\) satisfies \((z_0^L)^{q-1}=-1\), as does \(D^{-1}\). Thus, \(z_0^LD\in\F_q^\times\). By \citeby[Theorem~2.28(ii)]{LidlNiederreiterFiniteFields}, choose \(z=z_0t\) with \(t\in K_0^\times\) of norm \((z_0^LD)^{-1}\). Consequently, \(b=z^2,\ x=z^{p-1},\ y=z^{q-1}\) lie in \(K_0\). Given \(\xi\in K_0\), take the multiplication map \(m_\xi:k\mapsto\xi k\). Put \(u=xu_0\), \(v_0=yr_0\), and \(c_*=\operatorname{Int}(b^{-1})c_0\). Then, \(u^j=z^{p^j-1}u_0^j\), \(u^f=v_0\), and \(u^{fd}=-I\). The linear determinant of \(u\) is \(\operatorname{Norm}(x)D^{p-1}=D^{1-p}D^{p-1}=1\). Thus, \(\det v_0=1\). Inversion on \(T_d\) gives \(c_*^2=1\). Since \(b^{p-1}=x^2\), \(b^{-1}x^{-1}u_0b=xu_0\). Hence, \(c_*u=uc_*\). Relative to the standard graph \(-T\), the inner representative is \(b^{-1}B^{-1}J_d\). Since \(\operatorname{Norm}(b^{-1})=D^2\), \(\operatorname{Norm}(b^{-1})\det(B^{-1})=1\). On the residual block \(V_{\rm res}\), take the Borel graph \(c_{\rm Bor}\). Thus, the full representative \(h\) has \(\det h=(-1)^{\binom n2+\binom r2}=(-1)^{(d/2)A}\).
\end{proof}

\begin{lemma}\label{lin:even-d-root}
Let \(e\mid d\), \(m=d/e\), and let \(\theta_e\) be a regular character of \(\F_{q^e}^\times\). Put \(s=\theta_e(-1)=(-1)^b\) and \(\theta=\theta_e\circ\operatorname{Norm}_{K_0/\F_{q^e}}\). If \(0\le j<m\), we choose an extension \(\widehat\theta_j\) of \(\theta\) to \(T_d\langle v_0^e\rangle\). The value \(\lambda=\widehat\theta_j(v_0^e)\) is \(\zeta_m^j\) for odd \(e\), and \(s\zeta_m^j\) for even \(e\). There are roots \(\eta,\kappa\) with \(\eta^f=\kappa,\ \kappa^e=\lambda\). The component indexed by \(\eta,\kappa\) has multiplicity \(1\) in the field-lift model. Given \(\sigma\in\mathcal H_\ell\), \(\sigma(\eta)=\eta\) when \(e\) is odd. If \(2\mid e\), \(\sigma(\eta)/\eta=(\sigma(\sqrt p)/\sqrt p)^{mb}\).
\end{lemma}
\begin{proof}
First, take \(r_0\). Let \(\lambda_0\) be the inertia value at \(r_0^e\). Then, \(\lambda_0=s\zeta_m^j\) for odd \(e\), and \(\lambda_0=\zeta_m^j\) for even \(e\). When \(e\) is odd, \(m\) is even. A determinant twist \(\delta\) has value \(\delta(-1)^e\) at \(r_0^e\), while the cuspidal twist acts by \(s\mapsto s\delta(-1)^e\). Hence, \(\zeta_m^{j^\delta}=\zeta_m^j\), so \(j^\delta=j\pmod m\). At \(v_0^e\), we multiply \(\lambda_0\) by \(\theta(z^{q^e-1})=s\). Indeed, \(\operatorname{Norm}_{K_0/\F_{q^e}}(z^{q^e-1})=z^{q^d-1}=-1\). Thus, \(\lambda^m=s^m=\theta(-1)\), as in Lemma~\ref{lin:even-d-lifts} for \(v_0\). Given a block permutation \(P_\pi\), \(\det P_\pi=(\operatorname{sgn}\pi)^d=1\), since \(d\) is even. Thus, ordinary Specht labels \(\nu_i\) suffice.

Choose compatible roots \(\zeta_d,\zeta_{2d}\). If \(e\) is odd or \(s=1\), set \(\kappa=\zeta_d^j\). If \(e\) is even and \(s=-1\), we set \(\kappa=\zeta_{2d}^{\,2j+m}\). Then, \(\kappa^e=\lambda\). Write \(h=\operatorname{ord}_\ell(p)\), so \(d=h/(h,f)\). Let \(\kappa_\pi\) be the \(\pi\)-part of \(\kappa\) for an odd prime \(\pi\). By Lemma~\ref{lin:evenlift}, we choose \(\eta_\pi\) with \(\eta_\pi^f=\kappa_\pi\) and \(|\eta_\pi|\) dividing the odd part of \(\ell-1\). For the \(2\)-part put \(a=v_2(h),\,t=v_2(f),\,b_0=v_2(\ell-1)\). Since \(d\) is even, \(t<a\le b_0\) and \(v_2(d)=a-t\). If \(e\) is odd or \(s=1\), an \(f\)-th root \(\eta\) of \(\kappa\) exists in \(\mu_{\ell-1}\). Otherwise, if \(m\) is even, \(v_2(|\kappa|)\le a-t\), and a root \(\eta\) has \(2\)-part dividing \(2^{b_0}\). If \(m\) is odd, the \(2\)-part of \(|\kappa|\) is \(2^{1+a-t}\). Choose \(\eta\) with \(2\)-part of order \(2^{1+a}\). By Section~\ref{sec:prelim}, the sign on this \(2\)-part is \(\sigma(\sqrt p)/\sqrt p\). Thus, for even \(e\) and \(\sigma\in\mathcal H_\ell\), \(\sigma(\eta)/\eta=(\sigma(\sqrt p)/\sqrt p)^{mb}\).

In the external model, we put \(Y=\langle T_d,u,c_*\rangle\) and \(E=\langle u,c_*\rangle\). Then, \(E\cap T_d=\langle-I\rangle\). Define \(\xi\in\Irr(E)\) by \(\xi(u)=\eta\) and \(\xi(c_*)=1\). In particular, at \(u^{fd}\), \(\xi(u^{fd})=\lambda^m=\theta(-1)\). Put \(H=T_d\langle v_0\rangle\). By \citeby[Problem~5.2]{IsaacsCT}, \(\operatorname{Res}_H^Y\operatorname{Ind}_E^Y\xi=\operatorname{Ind}_{\langle v_0\rangle}^H(\xi|_{\langle v_0\rangle})\), with \(\xi(v_0)=\kappa\). Let \(\psi_j\) be the local irreducible above \(\theta\). The eigenvalues of \(v_0\) on \(\psi_j\) are the distinct \(e\)-th roots \(\kappa\zeta_e^r\), where \(0\le r<e\). Hence, the component indexed by \(\kappa\) has multiplicity \(1\).
\end{proof}

\begin{lemma}\label{lin:even-d-raw}
Let \(\rho\) be cuspidal of rank \(e=2r_1\), with central character \(\omega\). Put \(t(a)=\operatorname{diag}(a^{r_1},\allowbreak a^{r_1-1},\allowbreak\ldots,\allowbreak a^{1-r_1})\). On the Gelfand--Graev space \(V_\rho\), for \(\sigma(\zeta_p)=\zeta_p^{a_\sigma}\), define \(S_\sigma h(g)=\sigma(h(t(a_\sigma)^{-1}g))\) and \(Ch(g)=h(t(-1)^{-1}\gamma(g))\). Define also \(D_\delta h(g)=\delta(\det g)h(g)\). Let \(\varphi(g)=g^{(p)}\) and \(\Phi h(g)=h(\varphi^{-1}(g))\). For the starting label \(\rho\), \(C^2=\omega(-1)\) and \(S_\sigma C=\omega(a_\sigma)^\sigma C S_\sigma\). \(S_\sigma D_\delta=(\delta^\sigma(a_\sigma))^{-r_1}D_{\delta^\sigma}S_\sigma\) and \(C D_\delta=\delta(-1)^{r_1}D_{\delta^{-1}}C\). \(\Phi S_\sigma=S_\sigma\Phi\), \(\Phi C=C\Phi\), and \(S_\sigma S_\tau=S_{\sigma\tau}\).
\end{lemma}
\begin{proof}
Let \(\xi\) be the source character of \(U_e\). If \(1\le i<e\), \(t(a)_{ii}/t(a)_{i+1,i+1}=a\). Thus, the substitutions for \(S_\sigma,C\) compensate the change in \(\xi\), as in Lemma~\ref{lin:odd-cusp}. \(\det t(a)=a^{r_1}\) and \(\gamma(t(a))=a^{-1}t(a)\). Thus, \(t(-1)^{-1}\gamma(t(-1)^{-1})=-I\), and \(C^2=\omega(-1)\). The arguments in \(S_\sigma C\) and \(CS_\sigma\) differ by central multiplication by \(a_\sigma I_e\) before \(\sigma\). Hence, the scalar for \(S_\sigma C\) is \(\omega(a_\sigma)^\sigma\). The factor in \(S_\sigma D_\delta\) is \((\delta^\sigma(a_\sigma))^{-r_1}\). The factor in \(CD_\delta\) is \(\delta(-1)^{r_1}\), since \(\det\gamma(g)=\det(g)^{-1}\) and \(\det t(a_\sigma)=a_\sigma^{r_1}\). Given \(a,b\in\F_p^\times\), \(t(ab)=t(a)t(b)\) and \(\varphi(t(a))=t(a)\). Thus, \(\Phi S_\sigma=S_\sigma\Phi\), \(\Phi C=C\Phi\), and \(S_\sigma S_\tau=S_{\sigma\tau}\).
\end{proof}


\subsectionanchor{lin:even-period}

Let \(p\ne\ell\) be odd primes, \(q=p^f\), and \(d=\operatorname{ord}_\ell(q)\) even. Choose the field lift \(u\) and graph lift \(\gamma_*\) from Lemma~\ref{lin:even-d-lifts}. Next, on \(T_d\), we put \(v=u^f\) for each torus block. Then, \(v^d=-I_d\), and the linear part \(g_u\) of \(u\) satisfies \(\det g_u=1\). \(\gamma_*(v)=v\) and \(\gamma_*(t)=t^{-1}\) for \(t\in T_d\). Let \(\mathcal B\) index the torus blocks, with \(v_j\) on block \(j\). Thus, put \(v_{\rm all}=\prod_{j\in\mathcal B}v_j\), acting trivially on the residual space \(V_{\rm res}\).

Fix a Harish--Chandra label \(\Lambda\) with cuspidal labels \(\rho_i\). On \(\Lambda\), we write \(e_i\) for the rank of \(\rho_i\) and \(\nu_i\) for its partition. Write \(\nu_i^0\) for its residual partition and \(w_i\) for its total quotient weight. Call \(i\) active if \(w_i>0\). If \(i\) is active, \(e_i\mid d\), and \(\nu_i^0\) is the \(m_i\)-core of \(\nu_i\), where \(m_i=d/e_i\) and \(|\nu_i|-|\nu_i^0|=m_iw_i\). Next, let \((\chi,\psi)\) be the pair with label \(\Lambda\) on global and local sides. For \(i\) inactive, the same partition \(\nu_i\) and cuspidal intertwiners occur for \(\chi\) and \(\psi\). Put \(A=\sum_iw_i\). Let \(J\) be the stabilizer of \(\Lambda\) under determinant twists \(\delta\), field \(\varphi\), graph \(\gamma\) and \(\mathcal H_\ell\). Keep the external cyclic field group \(C_{2fd}\) while checking \(u^f=v_{\rm all}\) after normalization.

Choose a cyclotomic field \(\mathbb K\) with compatible primitive roots, and enlarge \(\mathbb K\) if necessary. With \(m_0=\operatorname{ord}_p(\ell)\), we choose \(s_0\in\F_{p^2}\) with \(s_0^2=\ell\bmod p\). Adjoin \(\mu_{\ell^{2m_0}-1}\) to \(\mathbb K\). Given \(\sigma\in\mathcal H_\ell\), we write \(\sigma(\zeta)=\zeta^{\ell^{k_\sigma}}\) for \(\zeta\in\mu_{\ell^{2m_0}-1}\), where \(k_\sigma\) is defined modulo \(2m_0\). Next, we set \(s_\sigma=s_0^{k_\sigma}\) and \(\sigma(\zeta_p)=\zeta_p^{a_\sigma}\). Since \(s_0^{2m_0}=1\) and \(p\mid\ell^{2m_0}-1\), \(s_{\sigma\tau}=s_\sigma s_\tau\) and \(s_\sigma^2=a_\sigma\). Choose \(i_0\in\F_{p^2}\) and \(\mathrm i\in\mathbb C\) with \(i_0^2=\mathrm i^2=-1\).

Given an active label \(\rho\) of even rank \(e=2r\), let \(\theta\in\Irr(\F_{q^e}^{\times})\) be the regular character for \(\rho\). Write \(\theta(-1)=(-1)^b\) with \(b\in\{0,1\}\). Next, for \(a\in\F_p^\times\), put \(t_r(a)=\operatorname{diag}(a^r,a^{r-1},\ldots,a^{1-r})\). Let \(F_{\sigma,\mathrm{near}},F_{\gamma,\mathrm{near}}\) be the operators of Lemma~\ref{lin:even-d-raw} with \(t_r(a)\). On the space with starting label \(\theta\), define \(\Sigma_\sigma(\theta)=\sigma\bigl(\theta(s_\sigma)\bigr)F_{\sigma,\mathrm{near}}\) and \(\Gamma(\theta)=\mathrm i^{\,b}\theta(i_0)F_{\gamma,\mathrm{near}}\). The scalars \(\theta(s_\sigma),\theta(i_0)\) have arguments in \(\F_{p^2}\subseteq\F_{q^e}\), even when \(s_\sigma\) or \(i_0\) lies outside \(\F_q\). The argument matrices for \(F_{\sigma,\mathrm{near}},F_{\gamma,\mathrm{near}}\) lie over \(\F_q\). Next, for the field automorphism \(\varphi\), put \((\Phi h)(g)=h(\varphi^{-1}(g))\). Next, for \(\delta\), put \((C_\delta h)(g)=\delta(\det g)h(g)\).
We compute the sign exponents in \(\F_2\). Thus, we put
\(P=(p-1)/2,\qquad L=(\ell-1)/2,\qquad F=f\) and \((-1)^R=\bigl(\tfrac p\ell\bigr),\qquad (-1)^S=\bigl(\tfrac\ell p\bigr)\).
Thus, \(S=R+PL\). In sign exponents \(k_\sigma\) denotes reduction
modulo two. Write \(\delta(-1)=(-1)^{t_\delta}\).

\begin{lemma}\label{lin:even-period-operators}
Given an even-rank cuspidal label \(\rho\), the normalized operators satisfy \(\Sigma_\sigma\Phi=(-1)^{bSk_\sigma}\Phi\Sigma_\sigma\) and \(\Sigma_\sigma\Gamma=(-1)^{bLk_\sigma}\Gamma\Sigma_\sigma\). \(\Gamma\Phi=(-1)^{bP}\Phi\Gamma\) and \(\Sigma_\sigma C_\delta=(-1)^{rFSk_\sigma t_\delta} C_{\delta^\sigma}\Sigma_\sigma\). Finally, \(\Gamma C_\delta=(-1)^{rFPt_\delta} C_{\delta^{-1}}\Gamma\). Given a composite \(AB\), we have that the operator \(A\) acts at the label \(B(\theta)\). \(\Sigma_\sigma\Sigma_\tau=\Sigma_{\sigma\tau}\) and \(\Gamma^2=1\). Given \(h,g\), \((\Phi C_\delta h)(g)=\delta(\det(\varphi^{-1}(g)))(\Phi h)(g)\), and \(C_\delta C_\varepsilon=C_{\delta\varepsilon}\).
\end{lemma}

\begin{proof}
Indeed, the field signs satisfy \(s_\sigma^p/s_\sigma=(-1)^{Sk_\sigma}\), \(i_0^p/i_0=(-1)^P\), and \(\sigma(\mathrm i)/\mathrm i=(-1)^{Lk_\sigma}\). Let \(\operatorname N=\operatorname{Norm}_{\F_{q^e}/\F_q}\). Pairing the \(q\)-conjugates at positions \(2j,2j+1\) gives that \(\operatorname N(s_\sigma)=a_\sigma^r(-1)^{rFSk_\sigma}\) and \(\operatorname N(i_0)=(-1)^{r(1+FP)}\). Since \(e=2r\), \(\operatorname N(-1)=1\). Thus, the twist \(\theta(\delta\circ\operatorname N)\) has the same value as \(\theta\) at \(-1\). The norm factors and Lemma~\ref{lin:even-d-raw} give \(\delta^\sigma(\operatorname N(s_\sigma))\delta^\sigma(a_\sigma)^{-r}=(-1)^{rFSk_\sigma t_\delta}\) and \(\delta(\operatorname N(i_0))\delta(-1)^r=(-1)^{rFPt_\delta}\). For \(\Sigma_\sigma\Gamma\), the inverted label contributes \(\sigma(\theta(s_\sigma)^{-2})\). Since \(s_\sigma^2=a_\sigma\), \(\sigma(\theta(s_\sigma)^{-2})\sigma(\theta(a_\sigma))=1\). Thus, we obtain the remaining factor \(\sigma(\mathrm i)^b/\mathrm i^b\). In \(\Gamma^2\), \(\theta(i_0)\theta(i_0^{-1})=1\), and \(\mathrm i^{2b}=\theta(-1)\) cancels the raw square. Finally, let \(c_\tau=\tau(\theta(s_\tau))\). The coefficient action on \(c_\tau\) and \(s_{\sigma\tau}=s_\sigma s_\tau\) imply \(\Sigma_\sigma\Sigma_\tau=\Sigma_{\sigma\tau}\).
\end{proof}

Given \(a\in J\), we write \(T_a=C_{\delta_a}\Phi^{h_a}\Gamma^{\gamma_a}\Sigma_{\sigma_a}\) in normal order. Next, take \(h_a\) modulo \(2fd\), and put \(k_a=k_{\sigma_a}\bmod2\) and \(t_a=t_{\delta_a}\). The exponents satisfy \((h_{ab},\gamma_{ab},k_{ab},t_{ab})\equiv(h_a,\gamma_a,k_a,t_a)+(h_b,\gamma_b,k_b,t_b)\pmod2\). For a determinant character \(\delta\), \(\delta^\varphi(-1)=\delta^{-1}(-1)=\delta^\sigma(-1)=\delta(-1)\). Choose a regular representative \(\theta_i\) for each active even-rank label \(i\). Let \(\pi_a\) be the permutation of labels under \(a\), and define \(j_i(a)\in\mathbb Z/e_i\mathbb Z\) by \(\theta_i^a=\theta_{\pi_a(i)}^{\,q^{-j_i(a)}}\). In particular, the exponent \(q^{-1}\) denotes the inverse \(q\)-Frobenius on arguments. Given a label \(\theta\), \((\theta^{q^{-1}})^a=(\theta^a)^{q^{-1}}\). Thus, for \(ab\), with \(b\) followed by \(a\), \(j_i(ab)=j_i(b)+j_{\pi_b(i)}(a)\pmod {e_i}\). Let \(I_+=\{i:w_i>0,\ 2\mid e_i\}\). Next, in \(\F_2\), we put \(B=\sum_{i\in I_+}b_im_iw_i\) and \(E=\frac d2\sum_{i\in I_+}w_i\). Set \(Q_a=\sum_{i\in I_+}b_im_iw_ij_i(a)\) and \(X_a=Bh_a+FQ_a\). Finally, \(K_a=X_a+EFt_a\). Given \(i\in I_+\), the label action fixes \((b_i,m_i,w_i)\), and \(e_i\) is even. Hence, \(Q_a,X_a,K_a\) are additive on \(J\). For active \(i\) with odd \(e_i\), the determinant-one operators \(U_a\) in the Gelfand--Graev model satisfy \(U_aU_b=U_{ab}\).

If \(I=R_L^G(V)\), let \(\mathcal V_\nu\) be a multiplicity space for \(I\). Next, Lemma~\ref{lin:odd-hc-transport} gives the transports on \(\mathcal V_\nu\). By the \hyperref[lin:odd-hc-factor]{factor for \(a,b\)}, a distinct-colour shuffle \(w\) has determinant sign \(\delta(-1)^{\ell(w)}\) and coefficient sign \((\sigma(\sqrt q)/\sqrt q)^{\ell(w)}\). Given a partition \(\nu\), the Specht operator at \(w_0\) is \(q^{-eK(\nu)/2}T_{w_0}\), where \(K(\nu)=\binom{|\nu|}{2}+\sum_{(i,j)\in\nu}(j-i)\). The weighted length \(\ell(w)\) counts matrix coordinates. Given \(w\), the averaging \(A_w\) is as in Lemma~\ref{lin:hcsort}. By \citeby[proof of Lemma~4.4, (4.2)]{FeitMS}, \(T_{w_0}^2=q^{eK(\nu)}I\) on \(S_\nu\). Given any normalized generator \(T_i\), the sorted maps satisfy \(J_wT_i=T_i'J_w\). Thus, the Specht formula holds on \(S_\nu\).

Each crossing \((i,j)\) contributes \(e_i|\nu_i|\,e_j|\nu_j|\) to \(\ell(w)\). Replacing \(\nu_i\) by \(\nu_i^0\) changes the block size by \(dw_i\), which is even. Let \(\ell_G(w),\ell_M(w)\) denote global and local lengths. Thus, \(\ell_G(w)\equiv\ell_M(w)\pmod2\). \(e_i(K(\nu_i)-K(\nu_i^0))\equiv0\pmod2\). If \(2\nmid e_i\), the rim hooks in \(\nu_i\to\nu_i^0\) have length \(m_i\). Since \(m_i\) is even, the consecutive contents change \(K\) by an even integer. If \(2\mid e_i\), we have that the factor \(e_i\) is even. Hence, square-root signs \(\epsilon_i,\epsilon_i^0\) satisfy \(\epsilon_i=\epsilon_i^0\). For a permutation \(\pi\) of local \(d\)-blocks, \(\det P_\pi=(\operatorname{sgn}\pi)^d=1\).

\begin{lemma}\label{lin:even-period-factors}
Given \(a,b\in J\), the common residual scalar is \(\beta_{\rm res}\). Let \(f_{\rm glob}(a,b)\) be the global cuspidal factor. Put \(c_{\rm glob}(a,b)=f_{\rm glob}(a,b)/\beta_{\rm res}\). The local factor \(f_{\rm loc}(a,b)\) for torus and wreath parts gives \(c_{\rm loc}(a,b)=f_{\rm loc}(a,b)/\beta_{\rm res}\). For the graph lift \(\gamma_*\), \(c_{\rm glob}(a,b)=(-1)^{G(a,b)}\) and \(c_{\rm loc}(a,b)=(-1)^{H(a,b)}\), where \(G(a,b)=(Sk_a+P\gamma_a)K_b+BLk_a\gamma_b+Et_a\gamma_b\) and \(H(a,b)=Rk_aX_b\).
\end{lemma}
\begin{proof}
First, for \(a,b\in J\), order the operators on \(V_{\rho_i}\), with each representative \(\theta_i\) fixed. The multiplicity difference is \(m_iw_i\). Thus, we raise each sign to \(m_iw_i\) by \textup{Lemma~\ref{lin:even-period-operators}}. The product exponent is \(B(Sk_ah_b+Lk_a\gamma_b+P\gamma_ah_b)+EFt_b(Sk_a+P\gamma_a)\). Indeed, \(r_i m_i=d/2\) for \(e_i=2r_i\). Replacing \(\theta\) by \(\theta^{q^{-j}}\) changes \(\Sigma_\sigma,\Gamma\) by \((-1)^{bFS k_\sigma j},(-1)^{bFPj}\), respectively, from scalar evaluations on \(\F_{p^2}\). Both models have the operators \(\Phi,C_\delta\). Restoring the representative after \(T_b\) and before \(T_a\) adds \(FQ_b(Sk_a+P\gamma_a)\).

The inner correction \(h\) for \(\gamma_*\) has \(\det h=(-1)^{dA/2}\) by Lemma~\ref{lin:even-d-lifts}. Thus, \((dA/2)t_a\gamma_b\) comes from the lift change. If \(t_a=1\), the determinant twist acts by \(s_i=\omega_{\rho_i}(-I_{e_i})\mapsto -s_i\) for each active odd-rank label \(i\). The other label operations fix \(s_i\). Thus, each active odd-rank label \(i\) lies in an even \(\pi_a\)-cycle with constant \(w_i\). Let \(I_-=\{i:w_i>0,\ 2\nmid e_i\}\). Then, \(\sum_{i\in I_-}w_i\equiv0\pmod2\), and \((dA/2)t_a=Et_a\) in \(\F_2\), including when \(I_-\ne\varnothing\). The linear part \(g_u\) of each field lift satisfies \(\det g_u=1\). Consequently, the exponent is \(G(a,b)\).

Fix an active even-rank label \(i\) and an index \(0\le j<m=d/e\). With \(T=\F_{q^d}^\times\), we put \(\vartheta=\theta\circ\operatorname{N}_{\F_{q^d}/\F_{q^e}}\). Next, choose a Fourier basis \(\mathbf e_0,\ldots,\mathbf e_{e-1}\), indexed modulo \(e\). Given \(t\in T\), \(R_\vartheta(t)\mathbf e_l=\vartheta(t^{q^{-l}})\mathbf e_l\), \(P_e\mathbf e_l=\mathbf e_{l+1}\), and \(R_\vartheta(v)=\kappa P_e\). Choose compatible roots \(\zeta_d,\zeta_{2d}\). If \(b_i=0\), we put \(\kappa=\zeta_d^j\). If \(b_i=1\), we put \(\kappa=\zeta_{2d}^{\,2j+m}\). Thus, \(\kappa^e=(-1)^{b_i}\zeta_m^j\). By Lemma~\ref{lin:even-d-root}, \(\eta\in\mu_{2(\ell-1)}\) with \(\eta^f=\kappa\), \(\sigma(\eta)/\eta=(-1)^{Rk_\sigma mb_i}\), and \(\sigma(\kappa)/\kappa=(-1)^{FRk_\sigma mb_i}\). The choices of \(\kappa,\eta\) depend only on \(e,j,b_i\) and are stable under label permutations \(\pi_a\).

For the field transport to \(\vartheta^{p^{-1}}\), set \(U=\eta I\). Let \(\vartheta_\delta=\vartheta(\delta\circ\operatorname N_{\F_{q^d}/\F_q})\). Similarly, take \(I_e\) for the graph action with target \(\vartheta^{-1}\) and the determinant action with target \(\vartheta_\delta\). For coefficient transport \(\sigma\), we choose \(J_\sigma\sigma\), where \(J_\sigma\mathbf e_l=(\sigma(\kappa)/\kappa)^l\mathbf e_l\). Put \(r_\sigma=\sigma(\kappa)/\kappa\). Then, \(r_\sigma^e=1\), \(r_\sigma^2=1\), and \(J_\sigma P_e=r_\sigma P_eJ_\sigma\). Given \(t\in T\), \(J_\sigma\sigma(R_\vartheta(t))J_\sigma^{-1}=R_{\vartheta^\sigma}(t)\), and the same relation holds at \(v\). Since \(r_\sigma\in\{\pm1\}\) and \(r_{\sigma\tau}=r_\sigma r_\tau\), \(J_\sigma\sigma(J_\tau)=J_{\sigma\tau}\). The operator taking \(\vartheta^{q^{-j_i(b)}}\) to \(\vartheta\) is \(P_e^{j_i(b)}\). Put \(j_b=j_i(b)\). Then, \(\sigma(U)U^{-1}=(\sigma(\eta)/\eta)I\) and \(J_\sigma P_e^{j_b}=r_\sigma^{j_b}P_e^{j_b}J_\sigma\). On \(I_+\), the local signs have exponent \(\sum_{i\in I_+}Rk_a b_i m_iw_i(h_b+Fj_i(b))=Rk_a(Bh_b+FQ_b)=H(a,b)\). Given an active odd-rank label \(i\), \(\sigma(\eta)=\eta\), and wreath and Specht matrices are \(\Q\)-valued, with scalar \(1\). Indeed, after \(f\) applications of \(U\), the label is \(\vartheta^{q^{-1}}\). The correction by \(P_e\) gives \(\eta^fP_e=R_\vartheta(v)\). \(R_\vartheta(v)^d=\vartheta(-1)I=(-1)^{mb_i}I\) and \(\eta^{2fd}=1\).
\end{proof}

\begin{proposition}\label{lin:even-period-cochain}
Next, adjoin \(\mu_{\ell^4-1}\) to the coefficient field \(\mathbb K\). Given \(a\in J\), we let \(k_{4,a}\in\mathbb Z/4\mathbb Z\) satisfy \(\sigma_a(\zeta)=\zeta^{\ell^{k_{4,a}}}\) for \(\zeta\in\mu_{\ell^4-1}\). For \(a\), we put \(c(a)=(-1)^{P\gamma_aK_a}\,\mathrm i^{\,B\gamma_a}(-1)^{BL\binom{k_{4,a}}2}\) for the transports of {\rm Lemma~\ref{lin:odd-hc-transport}}. Then, \(\alpha_{\rm global}/\alpha_{\rm local}=\partial c\) on \(J\), where \((\partial c)(a,b)=c(a)\sigma_a(c(b))/c(ab)\). In particular, for \(a\) a pure determinant self-twist, \(c(a)=1\). For \(z=u^f\) and \(a\in J\), \(c(az)=c(a)\).
\end{proposition}
\begin{proof}
Next, put \(Z=\prod_{i\in I_+}\theta_i(i_0)^{m_iw_i}\). Then, \(Z^2=(-1)^B\). Given \(a\in J\), put \(Z_a=\prod_{i\in I_+}\theta_i^a(i_0)^{m_iw_i}\). Field, graph and coefficient actions contribute \((-1)^{B(Ph_a+\gamma_a+Lk_a)}\), and the determinant twist contributes \((-1)^{E(1+FP)t_a}\). Thus, \(Z_a/Z=(-1)^{B(Ph_a+\gamma_a+Lk_a)+E(1+FP)t_a}\). The label permutation fixes \(Z\), and the representative shifts contribute \(FPQ_a\). Hence, \(Z_a/Z=(-1)^{FPQ_a}\). The two expressions for \(Z_a/Z\) give \(PK_a=B(\gamma_a+Lk_a)+Et_a\).

By Lemma~\ref{lin:even-period-factors}, \(\alpha_{\rm global}(a,b)/\alpha_{\rm local}(a,b)=(-1)^{G(a,b)+H(a,b)}\). Substitute \(S=R+PL\),
\(X_b=K_b+EFt_b\), so \(PK_x=B(\gamma_x+Lk_x)+Et_x\) for \(x=a,b\). The sum is
\[
  P(\gamma_aK_b+K_a\gamma_b)+B\gamma_a\gamma_b
       +BLk_a\gamma_b+BLk_ak_b+E(L+FR)k_at_b .
\]
If \(4\mid d\), \(E=0\), so \(E(L+FR)=0\). Suppose that \(v_2(d)=1\). If \(\ell\equiv3\pmod4\), the even order of \(p^f\bmod\ell\) gives \(2\nmid f\) and \((p/\ell)=-1\). Thus, \(L=F=R=1\), and \(L+FR=0\). If \(\ell\equiv1\pmod4\), \(L=0\). If \(R=0\), \(L+FR=0\). If \(R=1\), \(v_2(\operatorname{ord}_\ell(p))=v_2(\ell-1)\ge2\). Since \(d=\operatorname{ord}_\ell(p^f)\) and \(v_2(d)=1\), \(f\) is even. Hence, \(F=0\) and \(L+FR=0\). In every case, \(E(L+FR)=0\).

Write \(c_1(a)=(-1)^{P\gamma_aK_a}\), \(c_2(a)=\mathrm i^{B\gamma_a}\), and \(c_3(a)=(-1)^{BL\binom{k_{4,a}}2}\). Then, \((\partial c_1)(a,b)=(-1)^{P(\gamma_aK_b+K_a\gamma_b)}\). Since \(\sigma_a(\mathrm i)=(-1)^{Lk_a}\mathrm i\), \((\partial c_2)(a,b)=(-1)^{B\gamma_a\gamma_b+BLk_a\gamma_b}\). For integers \(x,y\), \(\binom{x+y}{2}=\binom{x}{2}+\binom{y}{2}+xy\), and \(\binom{x+4}{2}\equiv\binom{x}{2}\pmod2\). Hence, \((\partial c_3)(a,b)=(-1)^{BLk_ak_b}\). Therefore, \((\partial c)(a,b)=(-1)^{G(a,b)+H(a,b)}=\alpha_{\rm global}(a,b)/\alpha_{\rm local}(a,b)\).
Given a pure determinant self-twist \(a\), \(\gamma_a=k_{4,a}=0\), so \(c(a)=1\). Put \(z=u^f\). Then, \(h_z=f,\allowbreak\; \gamma_z=k_{4,z}=t_z=0,\allowbreak\; \pi_z=1\), and \(j_i(z)=1\pmod {e_i}\). Hence, \(Q_z=B\) and \(K_z=Bf+FB=0\). Given \(a\in J\), \(K_{az}=K_a\), \(\gamma_{az}=\gamma_a\), and \(k_{4,az}=k_{4,a}\). Thus, \(c(z)=1\) and \(c(az)=c(a)\). Let \(\operatorname{res}_{\mathbb K}:\mathcal H_\ell\to\operatorname{Gal}(\mathbb K/\Q)\) be defined by \(\operatorname{res}_{\mathbb K}(\sigma)=\sigma|_{\mathbb K}\). The actions on coefficients factor through \(\operatorname{res}_{\mathbb K}\). Therefore, \((\partial c)(a,b)=\alpha_{\rm global}(a,b)/\alpha_{\rm local}(a,b)\) holds for the full group \(\mathcal H_\ell\).

Let \(\rho,\tau\) be representations on \(V,W\), respectively. Put \(z=u^f\) and \(v_{\rm all}=u^f\). Next, on each bulk block, choose \(v_0\) from Lemma~\ref{lin:even-d-lifts}. On \(V_{\rm res}\), take the identity. If \(\phi(x)=x^{(p)}\), the raw field operator \(\Phi\) on the global source space satisfies \((\Phi h)(x)=h(\phi^{-1}(x))\). Thus, \(\Phi^f=1\), including after sorting labels \((\rho_i)\). For pure field operations \(a,b\), the \hyperref[lin:odd-hc-factor]{composition factor} is \(1\), and the identity shuffle is \(1\). With \(u=g\phi\), \(g\phi(g)\cdots\phi^{f-1}(g)=v_{\rm all}\). Hence, \(P_z=\rho(v_{\rm all})\). Locally, \(f\) field steps act by \(\vartheta\mapsto\vartheta^{q^{-1}}\). Thus, on the Fourier block \(W_i\), the operator is \(\eta^fP_e=R_\vartheta(v)\), the matrix of \(v_0\). If \(2\nmid e\), Lemma~\ref{lin:even-d-root} takes the induced model \(W_i\) for the corresponding power of \(v_0\). Thus, the tensor of local blocks \(W_i\) and the residual field power yields \(Q_z=\tau(v_{\rm all})\).

Replace \(P_a\) by \(c(a)^{-1}P_a\).
Proposition~\ref{lin:even-period-cochain} leaves self-twist operators
and the displayed \(P_z,Q_z\) unchanged, since
\(c|_B=1\), \(c(z)=1\) and \(c(az)=c(a)\).
For \(\Lambda=\langle u,\gamma_*\rangle\), Lemma~\ref{lin:even-d-lifts}
gives \([u,\gamma_*]=1\), \(\gamma_*^2=1\), and images of orders
\(f,2\) modulo \(\widetilde M\). Thus
\(\Lambda\cap\widetilde M=\langle z\rangle\).
The equalities \(P_z=\rho(v_{\rm all})\), \(Q_z=\tau(v_{\rm all})\)
verify the inner-operator hypothesis of Proposition~\ref{red:parent-model-comparison}
on this whole intersection, retaining
\(v_{\rm all}^d=\operatorname{diag}(-I_{Ad},I_r)\) also for \(r>0\).
\end{proof}



\subsectionanchor{lin:assembly}
Put \(X=\mathrm{SL}_n(q)\). For a fixed prime \(\ell\), we choose one Sylow \(\Phi_d\)-torus \(\widetilde T\le\mathrm{GL}_n(q)\) for all \(\chi\in\Irr(X)\). If \(d=1\), the torus and its normalizer are
\(\widetilde T=(\F_q^\times)^n,\qquad \N_{\mathrm{GL}_n(q)}(\widetilde T)=(\F_q^\times)^n\rtimes S_n.\)
For general \(n,q\), we write \(X=\ker(\det:\mathrm{GL}_n(q)\to\F_q^\times)\). However, a character \(\chi\in\Irr_{\ell'}(X)\) may have no parent in \(\Irr_{\ell'}(\mathrm{GL}_n(q))\).

\begin{lemma}\label{lin:splitparents}
Let \(n\ge3\), let \(\ell\) be odd with \(\ell\mid q-1\), and let \(X=\mathrm{SL}_n(q)\). Next, we put
\(\widetilde M=\N_{\mathrm{GL}_n(q)}((\F_q^\times)^n)\) and \(M=X\cap\widetilde M\).
 For the full set \(\mathcal P_{\rm spl}\) of split principal-series parents in \(\Irr(\mathrm{GL}_n(q))\), we put \(\mathcal P_{\rm mon}=\Irr(\widetilde M)\). Accordingly, for \(\Irr_{\ell'}(X)\) and \(\Irr_{\ell'}(M)\), it suffices to match \(\mathcal P_{\rm spl}\) with \(\mathcal P_{\rm mon}\) and take the matched constituents of \(\ell'\)-degree.
\end{lemma}
\begin{proof}
By \citeby[Notation~6.2 and Theorem~6.1]{CabanesSpathTypeA},
every parent over \(\Irr_{\ell'}(X)\) has \(s\) in the split diagonal
torus, since \(\ell\mid q-1\). Thus, \(\mathcal P_{\rm spl}\) covers
\(\Irr_{\ell'}(X)\) even when \(\ell\mid\widetilde\chi(1)\).
By \citeby[\S4.3]{JamesKerber}, \(\mathcal P_{\rm mon}\) has the
same partition labels \((\nu_\lambda)_{\lambda\in\Irr(\F_q^\times)}\).
In our correspondence \(\widetilde\Omega_{\rm spl}\), the factor at
\(\lambda\) is \(\operatorname{Sp}^{\nu_\lambda}\otimes\operatorname{sgn}^{b_\lambda}\)
with \(\lambda(-1)=(-1)^{b_\lambda}\), as in Section~\ref{lin:odd-d-shuffle}.
For \(\widetilde\psi=\widetilde\Omega_{\rm spl}(\widetilde\chi)\),
the \hyperref[lin:evendegree]{linear valuation formula} and
\citeby[\S4.3 and Theorem~2.3.21]{JamesKerber} give
\(v_\ell(\widetilde\chi(1))=v_\ell(\widetilde\psi(1))\).

By \citeby[Theorem~6.1]{CabanesSpathTypeA}, \(\widetilde\Omega_{\rm spl}\)
is determinant equivariant. Given \(\delta\in\Irr(\F_q^\times)\),
put \(\Delta_\delta=\delta\circ\det\).
On \(\widetilde M\), \(\Delta_\delta\) changes \(\lambda\) to \(\lambda\delta\)
and adds \(\operatorname{sgn}^{b_\delta}\), since
\(\det P_\pi=\operatorname{sgn}(\pi)\). Write \(B_\chi,B_\psi\) for the self-twist groups.
Thus, \(b_{\lambda\delta}\equiv b_\lambda+b_\delta\pmod2\) gives \(B_\chi=B_\psi\).
By \hyperref[lem:detfiber]{the cyclic-quotient formulas}, \(t=|B_\chi|\)
gives constituent degrees \(\widetilde\chi(1)/t,\widetilde\psi(1)/t\).
Hence, the \(\ell'\)-degree cuts agree.
\end{proof}

\begin{proposition}\label{lin:genericfamilies}
Let \(S=\mathrm{PSL}_n(q)\) be simple with \(n\ge3\). Assume that
\(X=\mathrm{SL}_n(q)\) is its universal cover, that \(\ell\) is an
odd nondefining prime dividing \(|S|\), and that the Sylow
\(\Phi_d\)-torus normalizer \(M<X\) contains \(\N_X(P)\) for a
Sylow \(\ell\)-subgroup \(P\). Then, the correspondence on \(X,M\)
satisfies the inductive comparison at \(\ell\).
\end{proposition}
\begin{proof}
Let \(\Omega_0\) be the bijection of \citeby[Theorem~D]{RSST} and
put \(\mathcal U=\Irr_{\ell'}(X)\cap\operatorname{UCh}(X)\).
Thus, \(\Omega_0\) gives the inductive comparison on \(\mathcal U\)
with local set \(\Omega_0(\mathcal U)\). If \(d>1\), \citeby[Proposition~6.3 and Theorem~6.1]{CabanesSpathTypeA}
give restriction coverage by \(\ell'\)-degree parents, since
\(\ell\nmid(q-1)\). In the labels \((\kappa_j,\mu_{j,k})\) of
Lemma~\ref{lem:signed-hook}, put \(\widetilde\psi=\widetilde\Omega(\widetilde\chi)\).
If \(q\) is even, Proposition~\ref{lin:evenbase} gives \(\widetilde\Omega\).
If \(q\) is odd, Section~\ref{lin:odd-d-shuffle} gives \(\widetilde\Omega\).
The two labels give the same \(\widetilde\psi(1)\) and central character.
If \(d=1\), Lemma~\ref{lin:splitparents} gives all parents.
Then, \(r=0\) and each occupied orbit has length \(1\).
The \(1\)-core is empty and the \(1\)-quotient is \(\nu_i\).

When \(q\) is even, \(\alpha_{\rm glob}=\alpha_{\rm loc}\) by Proposition~\ref{lin:evenbase}, and
Lemma~\ref{lin:evenlift} gives \(u^f=r_0\) on each bulk block.
When \(d=1\), \(\mathcal H_\ell\) fixes \(\sqrt q\) by \citeby[Lemma~2.3(d)]{RSST}.
Moreover, Proposition~\ref{lin:evenfactor} gives factor \(1\)
for every split parent \(\widetilde\chi\). If \(q,d\) are odd, by Proposition~\ref{lin:odd-d-parity}, \(\alpha_{\rm glob}=\alpha_{\rm loc}\). At \(d=1\), the argument covers every split parent \(\widetilde\chi\). Indeed, \(R_i=0\), \(N_i=w_i\),
the cuspidal operators for \(i\) have rank \(1\). The sign-cycle calculation follows \(i\)-label action. Each torus block has \(u^f=r_{\rm all}\).

If \(q,d\) are odd, we let \(B\leq\Irr(\F_q^\times)\) be the self-twist group of \(\widetilde\chi,\widetilde\psi\). Next, put \(H_1=\operatorname{Hom}(V_\tau,V_\rho)^B\),
as in Lemma~\ref{lem:fiber-transport}. Choose \(c_T\) from Proposition~\ref{lin:odd-d-parity}. \(c_T\) is the symmetric graph lift. Hence, \(c_T^2=1\) and
\(c_Tu=uc_T\). Modulo \(\widetilde M\), the
image of \(u\) is the field generator of order \(f\). \(c_T\) gives the graph generator of order \(2\). Thus, \(\langle u,c_T\rangle\cap\widetilde M
=\langle u^f\rangle=\langle r_{\rm all}\rangle\), and
\(\det(r_{\rm all})=1\). Globally \(u=g\phi\), where
\(\phi^f=1\) on the matrix group and \(\det(g)=1\). Hence,
\(r_{\rm all}=g\phi(g)\cdots\phi^{f-1}(g)\). On each occupied torus block, \(u^f\) acts by
rotation. On \(G_r\), \(u^f\) acts trivially. Consequently, \(U_{u^f}\)
on \(H_1\) acts by \(F\mapsto \rho(r_{\rm all})F\tau(r_{\rm all})^{-1}\). The operators
\(U_j\) compose on \(H_1\), and the action of \(r_{\rm all}^{-1}\)
on both sides cancels \(U_{u^f}\). Given a central scalar \(z\),
the matched central characters give \(\rho(z)=\tau(z)\) as scalars.
Thus, the diagonal scalar \((z,z)\) acts trivially on \(H_1\).
If \(q\) is odd and \(d\) is even, take the
\hyperref[lin:odd-hc-factor]{factor} for \(a,b\in J\) on each
noncuspidal constituent \(\chi\) in its Harish--Chandra series. Given \(\chi\), the mixed factors satisfy \(\alpha_{\rm global}/\alpha_{\rm local}=\partial c\) by Proposition~\ref{lin:even-period-cochain}. \(c(a)=1\) for every pure determinant self-twist \(a\), and
\(c(au^f)=c(a)\). Thus, after normalization by \(c\), self-twist operators stay fixed and \(u^f=v_{\rm all}\) still holds.

In each case, \(\det(\widetilde M)=\F_q^\times\), so
\(\widetilde G=X\widetilde M\), with \(M=X\cap\widetilde M\).
Let \(\Lambda\) be the group of the chosen field and graph lifts, and put
\(A=\widetilde G\Lambda\), \(H=\widetilde M\Lambda\).
These lifts normalize \(\widetilde M\), induce the field and graph generators,
and have their actual powers in \(\widetilde M\), as verified above.
Together with the diagonal automorphisms from \(\widetilde G\), they give
\(A=XH\), \(X\cap H=M\), and an action of \(A\) onto \(\Aut(X)\)
with kernel \(\Z(\widetilde G)\leq\widetilde M\).
Since \(M\lhd H\) and \(P\in\Syl_\ell(M)\), the Frattini argument
\citebyparen[Lemma~1.13]{IsaacsFGT} gives \(H=M\N_H(P)\).
Thus, \(\N_H(P)\) maps onto \(\Out(X)\) and contains \(\N_X(P)\);
its image is \(\Gamma=\Aut(X)_P\), so \(\Gamma\) preserves \(M\).

The matched central characters agree on \(\Z(\widetilde G)\).
On \(\operatorname{Hom}(W,V)^B\), every element of
\(\Lambda\cap\widetilde M\) acts by its actual inner operators, and every
\((z,z)\), \(z\in\Z(\widetilde G)\), acts trivially.
The common mixed factors and field-power calculations above therefore
verify the hypotheses of Proposition~\ref{red:parent-model-comparison}.
Together with Lemma~\ref{lem:fiber-transport}, it gives the equivariant
bijection on restriction constituents and the full \(\succeq_c\) comparison,
including \(\mu_b|_{H_0}=\mu'_b\) for each mixed stabilizer element \(b\).
\end{proof}


\subsection{Unitary centralizers}
\label{subsec:unitary-heisenberg}

With \(q=p^f\) and \(p\) odd, we put \(G=\mathrm{GU}_n(q)\).
Similarly, we consider \(G=\mathrm{GL}_n(q)\). The Frobenius \(F\) gives \(G\) and the rational structure on
\(\mathfrak g=\mathfrak{gl}_n(\overline{\F}_p)\). Fix a nonzero
\(J\in\mathfrak g^F\) with \(J\) nilpotent. Next, we let \(\lambda\) be the
rational Jordan grading of \(J\) as in \citeby[Proposition~5.9, Step~1]{FeitMS}.
A string of length \(k\) has weights
\(k-1,k-3,\ldots,1-k\), in the order of the \(J\)-action. A matrix in \(\mathfrak g(i)\)
raises weights by \(i\), so \(J\in\mathfrak g(-2)^F\). Thus, we put
\(U_i=\bigl\{u\in G:u-1\in{\textstyle\bigoplus_{j\ge i}}\mathfrak g(j)
       \bigr\}\;(i\ge1),\; U=U_1\).
Fix a primitive \(p\)-th root of unity \(\zeta_p\), and set
\(K=\Q(\zeta_p)\). For \(X\in\mathfrak g(2)^F\) put
\(L_J(X)=\operatorname{Tr}_{\F_q/\F_p}\bigl(\operatorname{tr}(JX)\bigr)\).
In the unitary case, \(J\) and \(X\) are skew Hermitian. Hence,
\(\operatorname{tr}(JX)^q=\operatorname{tr}(XJ)=\operatorname{tr}(JX)\),
so the field trace in \(L_J\) is defined. Given \(u\in U\), we write \(c(u)_i\) for the degree-\(i\) component of
\(c(u)=2(u-1)(u+1)^{-1}\). Next, we define
\(\theta(u)=\zeta_p^{\,L_J(c(u)_2)}\) for \(u\in U_2\),
\(W=\mathfrak g(1)^F\), and \(\beta(X,Y)=L_J([X,Y])\).

\begin{lemma}\label{lem:unitary-heisenberg-quotient}
The form \(\beta\) is symplectic on \(W\) over \(\F_p\). The map
\(\kappa(u)=(c(u)_1,L_J(c(u)_2))\) induces an isomorphism
\(U/\ker\theta\simeq H(W)=W\times\F_p\), where
\((X,z)(Y,t)=\bigl(X+Y,z+t+\tfrac12\beta(X,Y)\bigr)\).
\(\kappa\) induces a map from \(U_2/\ker\theta\) onto
\(\Z(H(W))\).
If \(\dim_{\F_p}W=2N\),
the unique irreducible character \(\eta\) of \(U\) lying over \(\theta\)
has degree \(p^N\), with Schr\"odinger model over \(K\).
\end{lemma}

\begin{proof}
By \citeby[Proposition~5.9, Step~2]{FeitMS}, \(\operatorname{ad}(J)\colon\mathfrak g(1)\to\mathfrak g(-1)\) is injective. By trace duality, \(\beta_q(X,Y)=\operatorname{tr}(J[X,Y])\) is nondegenerate on \(W\). Thus, its field trace \(\beta\) is nondegenerate over \(\F_p\).
Modulo \(\bigoplus_{i\ge3}\mathfrak g(i)\), the Cayley transform satisfies
\(c(uv)\equiv c(u)+c(v)+\tfrac12[c(u),c(v)]\). Indeed,
\(c(1+A)\equiv A-\tfrac12A^2\) modulo \(\bigoplus_{i\ge3}\mathfrak g(i)\). Thus,
\(\kappa:U\to H(W)\) is a homomorphism and \(\theta\) is linear.
Given \(X_i\in\mathfrak g(i)^F\), \(i=1,2\), we set \(X=X_1+X_2\) and \(u=(2+X)(2-X)^{-1}\). Thus, \(c(u)_1=X_1\) and \(c(u)_2=X_2\). Since \(J\ne0\),
the trace pairing between \(\mathfrak g(-2)\) and \(\mathfrak g(2)\)
gives \(L_J(\mathfrak g(2)^F)=\F_p\). Hence, \(\kappa\) is
surjective and \(\ker\kappa=\ker\theta\).

The commutator form of \(H(W)\) is \(\beta\), so
\(\Z(H(W))=\{(0,z):z\in\F_p\}\). The group \(H(W)\) has order
\(p^{2N+1}\) and exponent \(p\), since \((X,z)^j=(jX,jz)\). By the Stone--von Neumann theorem, \(H(W)\) has a unique irreducible representation \(\pi\) with central character \(z\mapsto\zeta_p^z\). For example, with a Lagrangian decomposition \(W=L\oplus L^\vee\), fix \(L\simeq\F_p^N\) and \(V=K^{\F_p^N}\) for \(\pi\). Its translation operators \((T_af)(x)=f(x+a)\) and multiplication operators \((M_\xi f)(x)=\zeta_p^{\xi(x)}f(x)\) have \(a\in\F_p^N\) and linear \(\xi:\F_p^N\to\F_p\) \citebyparen[\S\S1--2]{GurevichHadani}. Thus, inflation gives
\(\eta\). If \(N=0\), we have \(H(W)\simeq C_{p}\), and \(\eta\) is linear.
\end{proof}

Let \(h:G\to G'\) be conjugation or a field map. \(h(\mathfrak g(i))=\mathfrak g'(i)\) in each degree. On \(\mathfrak g^F\), the induced map \(h\) is \(\F_p\)-linear. \(c(h(u))=h(c(u))\), and \(h\) acts
separately on \(c(u)_1,c(u)_2\). Suppose that
\(h(\ker\theta)=\ker\theta'\) for the character \(\theta'\) on the target model. On \(H(W)\), the induced map has the form
\((X,z)\longmapsto(gX,mz)\), where \(g:W\to W'\),
\(\beta'(gX,gY)=m\beta(X,Y)\) and \(m\in\F_p^\times\). Thus,
the central coordinate \(mz\) depends only on \(z\). A coefficient
automorphism \(\sigma\in\Gal(K/\Q)\) matches the central character
precisely when \(\sigma(\zeta_p)=\zeta_p^m\). For example, we let \(T\) be unitary with \(T\mathfrak g(i)T^{-1}=\mathfrak g(i)\) and \(TJT^{-1}=mJ\). Then, \(\operatorname{Ad}(T^{-1})\) has multiplier
\(m\), since \(\operatorname{tr}(JT^{-1}XT)=m\operatorname{tr}(JX)\).
Thus, on \(\Z(H(W))\), \(\sigma(\zeta_p^z)=\zeta_p^{mz}\) for \(z\in\F_p\).

\begin{proposition}\label{prop:unitary-parity-normalization}
Suppose that \(\Gamma\) acts on \(H(W)\) by
\(\varphi_a(X,z)=(g_aX,m_a z)\) and on \(K\) by \(\sigma_a\), with
\(\sigma_a(\zeta_p)=\zeta_p^{m_a}\) for every \(a\in\Gamma\). Assume
that \(\Gamma\) is finite. On \(V\), the Schr\"odinger model, put
\((Pv)(x)=v(-x)\) and \(V_\pm=\ker(P\mp1)\). Then, unique
\(\sigma_a\)-semilinear intertwiners \(\Omega_a\) have equal linear
part determinants on \(V_+\) and \(V_-\). \(\Omega_a\pi(h)\Omega_a^{-1}=\pi(\varphi_a(h))\) and
\(\Omega_a\Omega_b=\Omega_{ab}\). For distinct models \(V,V'\), we fix rational bases of \(V_\pm,V'_\pm\). Then, composable normalized maps \(\Omega,\Omega'\) have normalized composition \(\Omega'\Omega\).
\end{proposition}

\begin{proof}
Use the Schr\"odinger model of
Lemma~\ref{lem:unitary-heisenberg-quotient}, with delta basis \((e_x)\).
The parity operator \(P\) implements \(\iota(X,z)=(-X,z)\)
and has trace \(1\). Choose rational parity bases
\(e_0,e_x+e_{-x}\) and \(e_x-e_{-x}\), one \(x\) from each
nonzero pair. Thus \(\dim V_+-\dim V_-=1\), including \(N=0\).
The representations \(\sigma_a(\pi)\) and \(\pi\circ\varphi_a\)
have the same central character. Stone--von Neumann and the
one-dimensional intertwining equations over \(K\) give an invertible
\(A_a=M_a\sigma_a\), unique up to \(K^\times\).
Since \(\varphi_a\iota=\iota\varphi_a\), Schur's lemma and
\(\operatorname{tr}(P)=1\) give \(A_aPA_a^{-1}=P\).
For any such map \(A=M\sigma\), define
\(d(A)=\det(M|_{V_+})/\det(M|_{V_-})\), with determinant \(1\)
on a zero space. Then
\(d(tA)=t\,d(A)\) and
\(d(BA)=d(B)\sigma_B(d(A))\).
Consequently \(\Omega_a=d(A_a)^{-1}A_a\) is the unique
intertwiner with \(d(\Omega_a)=1\), and uniqueness gives
\(\Omega_a\Omega_b=\Omega_{ab}\).
Equivalently, if \(A_aA_b=\alpha(a,b)A_{ab}\), then
\(\alpha(a,b)=d(A_a)\sigma_a(d(A_b))/d(A_{ab})\).
For different models use the chosen rational parity bases in domain
and codomain; the same determinant identity proves normalized
composition. The linear parity argument is in \cite[p.~36]{FunarPitsch}.
\end{proof}

\begin{lemma}\label{lem:unitary-heisenberg-swap}
Let \(W=W_1\perp W_2\), with Schr\"odinger models \(V_1,V_2\).
If normalized transports \(\Omega_1,\Omega_2\) have coefficient automorphism \(\sigma\), the normalized transport on \(V_1\otimes_K V_2\) is \(\Omega_1\otimes\Omega_2\). For a
permutation \(s\) of identical factors of dimension \(D=p^N\), the
normalized operator is \(\operatorname{sgn}(s)^{(D-1)/2}\tau_s\),
where \(\tau_s\) permutes tensor factors.
\end{lemma}

\begin{proof}
Next, \(P_1\otimes P_2\) is the parity operator on \(V_1\otimes_K V_2\).
Its \(+1\)-eigenspace is
\((V_{1,+}\otimes V_{2,+})\oplus(V_{1,-}\otimes V_{2,-})\), and its
\(-1\)-eigenspace is
\((V_{1,+}\otimes V_{2,-})\oplus(V_{1,-}\otimes V_{2,+})\). Put \(\Delta_i=\dim V_{i,+}-\dim V_{i,-}=1\). In the tensor bases,
\(d(A_1\otimes A_2)=d(A_1)^{\Delta_2}d(A_2)^{\Delta_1}
                   =d(A_1)d(A_2)\). Hence, normalized \(A_1,A_2\)
give a normalized \(A_1\otimes A_2\).
Let \(\tau\) flip two factors of dimension \(D\), and put
\(a=(D+1)/2\) and \(b=(D-1)/2\). For the \(+1\)-eigenspace of
\(P_1\otimes P_2\), we have that the determinant of \(\tau\) is
\((-1)^{\binom a2+\binom b2}\). However, on the \(-1\)-eigenspace, \(\tau\)
exchanges the mixed summands, with determinant \((-1)^{ab}\). Hence,
\(d(\tau)=(-1)^{\binom D2}=(-1)^{(D-1)/2}\). Given an adjacent transposition \(s\), tensor \(\tau\) with \(1\) on remaining factors. Next, choose \(s_i\) as adjacent transpositions, with \(s=s_1\cdots s_k\). Thus, multiplication gives the operator for \(s\).
\end{proof}

\begin{proposition}\label{prop:unitary-heisenberg-line}
Let \(C=\Cen_G(J,\lambda)\). Thus, each \(c\in C\) satisfies \(c\mathfrak g(i)c^{-1}=\mathfrak g(i)\) and \(cJc^{-1}=J\). The parity normalization
extends \(\eta\) to a character \(\widehat\eta\) of
\(UC=U\rtimes C\). Let \(J\) have Jordan type \(\nu\). Suppose that \(\rho\in\Irr(G)\) has wave-front class of type \(\nu\). Then, \(C\) acts on the line
\(\mathcal L_\rho=\operatorname{Hom}_U(V_\eta,V_\rho)\), with linear
character \(\kappa_\rho(c)=\frac1{|U|}\sum_{u\in U}
                    \rho(cu)\,\overline{\widehat\eta(cu)}\)
for \(c\in C\). In particular, \(\kappa_\rho(z)=\rho(z)/\rho(1)\)
for \(z\in\Z(G)\), and \(\kappa_{\rho\delta}=\kappa_\rho\,\delta|_C\)
for every determinant character \(\delta\) of \(G\).
\end{proposition}

\begin{proof}
The graded centralizer \(C\) fixes \(\theta\), acts symplectically
on \(W\), and has \(C\cap U=1\), since \(C\) preserves weights
while \(U-1\) raises them. Proposition~\ref{prop:unitary-parity-normalization}
therefore extends \(\pi\) to \(UC\) by
\(\widehat\pi(uc)=\pi(\kappa(u))\Omega_c\), affording \(\widehat\eta\).
The character \(\operatorname{Ind}_U^G\eta\) is \(\Gamma_J\)
by \cite[Proposition~5.9, Step~3]{FeitMS}.
Connected centre and adjoint type \(A\) give
\(\langle\Gamma_J,\rho\rangle_G=1\) by
\cite[Lemma~6.3(ii) and Corollary~15.7]{Taylor}, for both
\(\mathrm{GL}_n,\mathrm{GU}_n\) as in \cite[proof of Theorem~5.8]{RSST}.
Frobenius reciprocity thus gives \(\dim\mathcal L_\rho=1\).
For a model \(R_\rho\), the action is
\(T\mapsto R_\rho(c)T\widehat\pi(c)^{-1}\) on
\(\mathcal L_\rho=(V_\rho\otimes V_{\widehat\eta}^{\vee})^U\).
Taking its trace with the averaging projector
\(|U|^{-1}\sum_uR_\rho(u)\otimes\widehat\pi^\vee(u)\)
gives the stated formula, without dividing by \(\widehat\eta(c)\).
For \(z\in Z(G)\), its action on \(H(W)\) is trivial, hence
\(\Omega_z=1\). A determinant character is trivial on \(U\).
These two facts give the central-scalar and twisting identities.
\end{proof}

Choose a cyclotomic splitting field \(E\supseteq K\) for the
characters. Let \(\varphi:G\to G'\) be graded, and let \(\sigma\in\Gal(E/\Q)\) be a compensating coefficient
automorphism. If \(\rho'(\varphi(g))=\sigma(\rho(g))\), the Hom
action gives \(\kappa_{\rho'}(\varphi(c))=\sigma(\kappa_\rho(c))\).
The normalized operators have coefficient action \(\sigma|_K\). When \(J=0\), \(U=1\), and the multiplicity-one condition
is \(\rho(1)=1\). Thus, \(V_\rho\) is scalar. Ungraded conjugation can add \(t(X)\), with linear \(t:W\to\F_p\), to the central coordinate of \(H(W)\), and its induced map \(\varphi\) may fail
\(\varphi\iota=\iota\varphi\). Thus, normalization is for graded \(\varphi\). The Sylow-normalizer comparison requires \(\kappa_\rho\) on the inner elements \(x\in C\) in products of chosen lifts.


Let \(q=p^f\) be odd and \(\rho\in\Irr(\mathrm{GU}_n(q))\). At \(s\), we write \(\lambda_s\) for the Jordan partition of \(\rho\). The partitions satisfy \(\lambda_s=\lambda_{s^{-q}}\). The wave-front partition \(d\) has parts \(d_r=\sum_s(\lambda_s')_r\).
For strings of length \(k\), put \(m_k=\#\{r:d_r=k\}\). Next, fix the
graded Jordan model \((J,\lambda,U,\eta)\) of
Section~\ref{subsec:unitary-heisenberg}, and extend \(\eta\) to
\(\widehat\eta\) on \(UC\) by Proposition~\ref{prop:unitary-heisenberg-line}. Given \(c\in C\), each grade is stable and \(cJ=Jc\). On the string
multiplicity spaces, \(C=\prod_{k:m_k>0}\mathrm U_{m_k}(q)\). The
character \(\kappa_\rho\) gives the action of \(C\) on the line
\(\operatorname{Hom}_U(\widehat\eta,\rho)\). Next, we let \(\nu\) be the
quadratic character of \(\mu_{q+1}\), and put
\(M_k=\sum_{l\geq1,\,l\not\equiv k\pmod 2}m_l\min(k,l)\). Given \(\mathrm{GU}_{d_r}(q)\), we let \(R_r\) be a regular character, with multiplicities \((\lambda_s')_r\) and column labels for eigenvalues \(s\). Write \(\beta_{\rho,r}\) for the central character of \(R_r\).

\begin{lemma}\label{lem:unitary-column-removal}
Given any \(s\), we choose a partition \(\mu_s\subseteq\lambda_s\) with vertical strip \(\lambda_s/\mu_s\) of size \(e_s\).
Suppose \(\sum_s e_s=d_r\) and \(\sum_s\mu_s'\) dominates the
partition obtained from \(d\) by deleting its \(r\)-th part.
Then, we find \(e_s=(\lambda_s')_r\). Given \(\lambda_s\), shorten each row of length \(\ge r\) by one. The new partition is \(\mu_s\). If \(d_r=d_t\),
\(\beta_{\rho,r}=\beta_{\rho,t}.\)
\end{lemma}
\begin{proof}
Given any column \(a\), we put
\(b_a=\sum_s((\lambda_s')_a-(\mu_s')_a)\). Then, \(b_a\ge0\) and
\(\sum_a b_a=\sum_s e_s=d_r\). Let \(d^{(r)}\) be \(d\) with its
\(r\)-th part deleted. If \(j<r\), the first \(j\) parts of
\(d^{(r)}\) have sum \(\sum_{a\le j}d_a\). By the hypothesis on
\(\sum_s\mu_s'\), \(\sum_{a\le j}(d_a-b_a)\ge\sum_{a\le j}d_a\).
Hence, whenever \(a<r\), \(b_a=0\). Thus, shortened rows have length \(\ge r\). Exactly \(\sum_s(\lambda_s')_r=d_r\) rows have
length at least \(r\). Each row of \(\lambda_s\) loses at most one box. Since \(\sum_s e_s=d_r\), every row of length \(\ge r\) loses one box. By Pieri, \(\mu_s\) occurs with multiplicity \(1\).
Suppose that \(r<t\) and \(d_r=d_t\). Each difference
\((\lambda_s')_r-(\lambda_s')_t\) is nonnegative, and their sum is
\(d_r-d_t=0\). Hence, \((\lambda_s')_r=(\lambda_s')_t\) for every
\(s\). Thus, the regular characters \(R_r,R_t\) have the same central character, so \(\beta_{\rho,r}=\beta_{\rho,t}\).
\end{proof}

\begin{proposition}\label{prop:unitary-centralizer-line}
Given \(c=(c_k)_k\in C\), we choose \(r(k)\) with \(d_{r(k)}=k\) for \(m_k>0\). Then,
we find \(\kappa_\rho(c)=\prod_{\substack{k\\m_k>0}}
 \bigl(\beta_{\rho,r(k)}\nu^{M_k}\bigr)(\det c_k)\).
\end{proposition}
\begin{proof}
Fix \(r\) and put \(k=d_r\). Then, for \(1\ne x\in\mu_{q+1}\), we let \(V_r\) be one string of length \(k\). Let \(h_r(x)\) act by \(x\) on \(V_r\) and by \(1\) on \(V_r^\perp\). Then,
\(\Cen_G(h_r(x))=L=\mathrm{GU}_k(q)\times\mathrm{GU}_{n-k}(q)\).
Let \(\alpha\) be the trace on the \(\theta\)-isotypic space of
\(V_\rho\) for \(U_2\). Thus, the isotypic projector gives
\(\alpha(h_r(x))=\frac1{|U_2|}\sum_{y\in U_2}
             \theta(y^{-1})\,\rho(h_r(x)y)\). The order of
\(h_r(x)\) is prime to \(p\). By \citeby[(5.18)]{FeitMS}, average instead over \(\Cen_{U_2}(h_r(x))\). The generalized Gelfand--Graev pairing for \(L\) also has prefactor \(d_L=q^{\dim_{\F_q}\mathfrak g_1(L)/2}\).

For the uniform torus formula of \(\rho\), group rational embeddings into \(L\) by \(e_s\). Next, assign \(e_s\) entries of label \(s\) to \(\mathrm{GU}_k(q)\). By \citeby[Lemma 5.7]{FeitMS}, at \(e_s\), the relative Weyl-group order \(w_s\) contributes \(w_s^{-1}\). On \(\mathrm{GU}_k(q)\), the regular pairing has labels \((1^{e_s})\). Consequently, Pieri's rule for \(\operatorname{Sp}^{\lambda_s}\) requires a vertical strip \(\lambda_s/\mu_s\). Then, let \(d^{(r)}\) be
\(d\) with \(d_r\) deleted. On \(\mathrm{GU}_{n-k}(q)\), the
wave-front criterion requires \(\sum_s\mu_s'\) to dominate
\(d^{(r)}\). By \textup{Lemma~\ref{lem:unitary-column-removal}}, \(e_s=(\lambda_s')_r\). By \citeby[Corollary 15.7]{Taylor}, both pairings have multiplicity \(1\). On the rational Pieri line \(\mathcal P\), Frobenius acts by \(\epsilon_{\rm P}\in\{\pm1\}\). Given any factor of \(L\), take the longest Weyl element \(w_0\). Changing the unitary reference by \(w_0\) gives a sign \(\epsilon_{\rm U}\in\{\pm1\}\) in the uniform characters \citebyparen[\S5]{FeitMS}. Thus, both \(\epsilon_{\rm P},\epsilon_{\rm U}\) are independent of \(x\ne1\). Indeed, the labels \(e_s\), centralizer \(L\), and Frobenius operators remain fixed. Hence, \(e_{\rho,r}\in\{\pm1\}\) may be chosen with
\(\alpha(h_r(x))=e_{\rho,r}\,d_L\,\beta_{\rho,r}(x)\).

For strings of lengths \(k,l\), the degree-one maps number \(\min(k,l)\) per direction if \(k\not\equiv l\pmod2\), and \(0\) otherwise. Thus, the moving part for \(h_r(x)\)
comes from an \(M_k\)-dimensional Hermitian space over \(\F_{q^2}\).
On a Hermitian line \(\mathcal D\), the unitary Heisenberg extension \(W_0\) has
torus character \(\operatorname{Reg}_{\mu_{q+1}}-1\)
\citebyparen[Lemma 2.2]{ImaiT}. \(W_0(-1)=-P\), where \(P\) is
the parity operator. Let \(W_{0,+},W_{0,-}\) be its parity
eigenspaces, and write \(q+1=2m\). The odd character indices
\(1,3,\ldots,2m-1\) occur on \(W_{0,+}\), and nonzero even indices on \(W_{0,-}\). The respective sums are \(m^2\) and \(m(m-1)\),
so the determinant quotient is \(\nu\). Thus, the normalization for \(\widehat\eta\) gives \(W_0\otimes\nu\). Given \(x\ne1\),
the normalized model on \(\mathcal D\) has trace \(-\nu(x)\). By Lemma~\ref{lem:unitary-heisenberg-swap}, the normalized tensor product
of the \(M_k\) lines and the fixed factor of degree \(d_L\) gives
\(\operatorname{tr}\widehat\eta(h_r(x))
                  =d_L(-1)^{M_k}\nu(x)^{M_k}\).

On the \(\theta\)-isotypic space,
\(\alpha=\kappa_\rho\,\operatorname{tr}\widehat\eta\). The linear
characters of \(\mathrm U_{m_k}(q)\) factor through determinant for
odd \(q\), including \((m_k,q)=(2,3)\)
\citebyparen[proof of Proposition 2.5]{ImaiT}. The determinant of \(h_r(x)\)
on the multiplicity space is \(x\). Next, we define the character
\(\xi_k(x)=\kappa_\rho(h_r(x))/(\beta_{\rho,r}(x)\nu(x)^{M_k})\)
of \(\mu_{q+1}\). Since \(\nu^2=1\), the two trace formulas give
\(\xi_k(x)=e_{\rho,r}(-1)^{M_k}\) for every \(x\ne1\). Choose a
generator \(t\) of \(\mu_{q+1}\). Since \(q+1\ge4\), both \(t\)
and \(t^2\) are nonidentity, so \(\xi_k(t)=\xi_k(t^2)=\xi_k(t)^2\).
Thus, \(\xi_k(t)=1\) and \(\xi_k=1\). In particular, for each \(k\), we have that the factor
of \(\kappa_\rho\) is \(\beta_{\rho,r(k)}\nu^{M_k}\).
\end{proof}


\subsectionanchor{subsec:unitary-field-lifts}

Let \(q=p^f\) be odd and \(G=\mathrm{GU}_n(q)\). Write
\(X^{(p)}=(x_{ij}^p)\) for a matrix \(X=(x_{ij})\), and put
\(X^*=X^{(q)T}\). Next, we choose \(J,\lambda,C,m_k,d_r,\beta_{\rho,r},\nu\)
from Proposition~\ref{prop:unitary-centralizer-line}. For
\(x\in\mu_{q+1}\), we let \(c_x\) act as \(x\) on even Jordan strings and as \(1\) on odd Jordan strings. With \(E=\tfrac12\sum_{k\ {\rm even}} k m_k\), we put \(D=\sum_{k\ {\rm even},\,l\ {\rm odd}}m_km_l\min(k,l)\) and \(K_\rho=\nu^D\prod_{r:\,d_r\ {\rm even}}\beta_{\rho,r}\). Then,
we find \(D=\frac12\dim_{\F_q}\mathfrak g(1)^F\). Given any even \(k\),
\(c_x\) has determinant \(x^{m_k}\) on the multiplicity space for
\(k\). Thus, by Proposition~\ref{prop:unitary-centralizer-line}, we obtain \(\kappa_\rho(c_x)=K_\rho(x)\) and \(\det(c_x)=x^{2E}\). \(K_{\rho\delta}=K_\rho\,\delta^{\,2E}\), where
\(\delta\in\Irr(\mu_{q+1})\) is inflated by determinant in
\(\rho\delta\).

\begin{lemma}\label{lem:unitary-jordan-field-lift}
Let \(\phi_p\) act by entrywise \(p\)-th power. The lift \(u_J=g\phi_p\) exists with \(g\in\mathrm{SU}_n(q)\) and stabilizes the
graded model \((J,\lambda)\). In Jordan coordinates,
\(u_J^{2f}=c_{-1}\).
\end{lemma}
\begin{proof}
In \(\F_{q^2}^\times\), we choose \(h\) with \(h^q=-h\). Next, for a length \(k\) Jordan string, we let \(H_k\) be antidiagonal with
\((i,k+1-i)\)-entry \((-1)^{i-1}h_k\), where \(h_k=1\) for odd
\(k\) and \(h_k=h\) for even \(k\). Then, \(H_k^*=H_k\) and
\(\det H_k=h_k^k\). On each string, \(J\) has entries \(1\) immediately above the
diagonal and \(0\) elsewhere. The weights of \(\lambda\) on
the string are \(1-k,3-k,\ldots,k-1\). Thus, \(J\) has degree
\(-2\), \(J^TH_k+H_kJ=0\), and opposite weights pair. Put \(H=\bigoplus_k H_k\).

Choose \(z\) with \(z^{q+1}=h\). Then, \(z^{q^2}=-z\), so
\(z\in\F_{q^4}\) and \(c=z^{p-1}\in\F_{q^2}\). \(\operatorname N_{\F_{q^2}/\F_q}(c)=h^{p-1}\). Let \(C_0\) act as
\(c\) on even strings and as \(1\) on odd strings. Thus, the map
\(C_0\phi_p\) fixes \(J\) and stabilizes each grade, and
\(C_0^*HC_0=H^{(p)}\). On an even string, \((C_0\phi_p)^{2f}\) acts as
\(z^{p^{2f}-1}=-1\). Thus,
\((C_0\phi_p)^{2f}=c_{-1}\) and \(\det(c_{-1})=1\). \(\operatorname{Ad}(c_{-1})=-1\) on \(\mathfrak g(1)^F\), since
maps of degree \(1\) join strings of lengths \(k,l\) with opposite parity.
Choose \(B_0\) with \(B_0^*B_0=H\). Now, \(z^{2E}\in\F_{q^2}\)
has norm \(h^{2E}=\det H\), so
\(z^{2E}/\det B_0\in\mu_{q+1}\). In \(\mathrm{GU}_n(q)\), choose \(v\)
with \(\det v=z^{2E}/\det B_0\), and put \(B=vB_0\). Then,
\(B^*B=H\) and \(\det B=z^{2E}\). In standard coordinates, we put
\(g=BC_0(B^{(p)})^{-1}\). Then, \(g\) is unitary and
\(\det g=z^{2E}c^{2E}z^{-2pE}=1\). Therefore,
\(u_J^{2f}=Bc_{-1}B^{-1}\).
\end{proof}

Now, fix an odd prime \(\ell\ne p\), and put \(d=\operatorname{ord}_\ell(-q)\).
On a block \(V\) of dimension \(d\), we write \(T_d\) for the cyclic torus with
\(|T_d|=q^d-(-1)^d.\)
Thus, \(\ell\mid |T_d|\). By \citeby[Notation~5.2 and proof of Proposition~5.5]{CabanesSpathTypeA}, the relative Weyl group on \(V\) is \(C_d\), and the signed cycle has \(d\)-th power \((-1)^{d-1}I\). In Proposition~\ref{prop:unitary-torus-field-lifts}, the lift \(v\) has this power and satisfies \(uv=vu\).

\begin{proposition}\label{prop:unitary-torus-field-lifts}
On this block, there are lifts \(u,v\) with \(uv=vu\),
\(ut u^{-1}=t^p\) and \(vt v^{-1}=t^{-q}\) for \(t\in T_d\),
and \(u^{2f}=v^2\). \(v^d=1\) when \(d\) is odd and
\(v^d=-I\) when \(d\) is even.
In standard Hermitian coordinates, \(v\in\mathrm{SU}_d(q)\) and the
linear part of \(u\) lies in \(\mathrm{SU}_d(q)\). For odd \(d\)
one also has \(v=u^{f(d+1)}\). For even \(d\) one has \(u^{fd}=-I\).
\end{proposition}
\begin{proof}
Suppose that \(d\) is odd. Put \(K=\F_{q^{2d}}\) over \(\F_{q^2}\),
with Hermitian form \(\operatorname{Tr}_{K/\F_{q^2}}(xy^{q^d})\).
Let \(T_d=\mu_{q^d+1}\) act by multiplication, and put \(u(x)=x^p\)
and \(v(x)=x^{q^{d+1}}\). Then, \(v\) is \(\F_{q^2}\)-linear, \(vtv^{-1}=t^{-q}\), and \(v\) has order \(d\).
On \(K\), composition gives \(uv=vu\), \(u^{2f}=v^2\), and \(v=u^{f(d+1)}\).
In an orthonormal basis \((\beta_j)\), put
\(M=(\beta_j^{q^{2i}})_{0\le i<d,\,1\le j\le d}\) and \(D_M=\det M\).
The \(q^2\)-power cycles the rows of \(M\), with sign \(1\) since \(d\) is odd.
Thus, \(v\) has determinant \(1\) and \(D_M^{q^2}=D_M\).
Let \(P\) shift the rows of \(M^{(q)}\) by \((d-1)/2\), giving rows \((\beta_j^{q^{2i+d}})_j\).
The Gram matrix is \(M^{\mathsf T}P M^{(q)}=I\), so \(D_M^{q+1}=1\).
A unitary basis change \(S\) with \(\det S=D_M^{-1}\) gives \(D_M=1\).
Thus, the linear part of \(u\) has determinant \(\det(M^{-1}M^{(p)})=1\).

For even \(d=2a\), we set \(K=\F_{q^d}\) and \(K\oplus K\) over
\(\F_{q^2}\), with nondegenerate Hermitian form
\(\bigl\langle(x,y),(x',y')\bigr\rangle
   =\operatorname{Tr}_{K/\F_{q^2}}
             \bigl(x(y')^{q^{d-1}}+y(x')^q\bigr)\).
Next, we define \(T_t(x,y)=(tx,t^{-q}y)\) for \(t\in K^\times\),
\(r_0(x,y)=(y,x^{q^2})\) and \(u_0(x,y)=(x^p,y^p)\).
\(r_0\) is an isometry of determinant \(-1\), with
\(r_0^d=1\), \(r_0T_tr_0^{-1}=T_{t^{-q}}\), and
\(u_0^{2f}=r_0^2\). \(u_0r_0=r_0u_0\).
By \citeby[Ch.~III, \S9.4, Proposition~6]{BourbakiAlgebraI}, \(\det T_t=\operatorname{N}_{K/\F_{q^2}}(t)^{1-q}\).

Choose an \(\F_{q^2}\)-basis \(\mathcal B\) of \(K\), with Moore
determinant \(D_M\). Then, \(D_M^{q^2}=(-1)^{a-1}D_M\), so
\(D_M^2\in\F_{q^2}\). In the doubled basis \(\mathcal B\oplus\mathcal B\), the Gram block
\(G_{12}\) has determinant \(D_M D_M^{q^{d-1}}\), where
\(D_M^{q^{d-1}}=(-1)^{a-1}D_M^q\). The other block is \(G_{12}^*\).
Thus, the Gram determinant is
\(-\operatorname{N}_{\F_{q^2}/\F_q}(D_M^2)\). Choose \(t_0\in\F_{q^2}^\times\) of norm \(-1\), and choose a
standard-coordinate isometry \(B\) with \(\det B=D_M^2t_0\). Thus, the
linear part of \(u_0\) has determinant \(t_0^{1-p}\) in the basis
given by \(B\). Indeed, each Moore matrix contributes \(D_M^{p-1}\).

Choose \(w\) with \(w^{1-q}=t_0\). Then, \(w^{q^2}=-w\). Put
\(L=(q^d-1)/(q^2-1)\) and choose \(z_0\ne0\) in \(\F_{q^{2d}}\) with \(z_0^{q^d}=-z_0\).
Thus, \((z_0^L)^{q^2-1}=-1=w^{q^2-1}\), so \(w/z_0^L\in\F_{q^2}^\times\).
By \citeby[Theorem~2.28(ii)]{LidlNiederreiterFiniteFields}, choose \(t\in K^\times\) of norm \(w/z_0^L\).
Then, \(z=z_0t\) has \(z^{q^d}=-z\) and \(z^L=w\). With \(c=z^{p-1}\), we put \(a_0=z^{-(q+1)}\) and \(u=T_cu_0\) and \(v=T_{a_0}r_0\). Both
\(c,a_0\) belong to \(K\). \(\det T_c=t_0^{p-1}\) and
\(\det T_{a_0}=w^{q^2-1}=-1\). Thus, the linear part of \(u\) has
determinant \(1\), and \(\det v=1\). From \(a_0^{p-1}=c^{-(q+1)}\), \(uv=vu\). The powers satisfy \(u^{2f}=T_{z^{q^2-1}}r_0^2=v^2\).
Thus, \(v^d=u^{fd}=T_{z^{q^d-1}}=-I\).
\end{proof}

Given \(e\mid d\), we put \(m=d/e\). On \(T_e\), the signed norm and
determinant are \(N_{d/e}(t)=t^{\,\frac{(-q)^d-1}{(-q)^e-1}}\)
and \(\det_e(y)=y^{\,\frac{1-(-q)^e}{q+1}}\). The map
\(N_{d/e}:T_d\to T_e\) is surjective, and
\(\det_e\circ N_{d/e}=\det_d\). The exponent of \(N_{d/e}\) is
negative when \(d\) is even and \(e\) is odd.
Let \(\theta=\theta_e\circ N_{d/e}\), where the \((-q)\)-orbit of
\(\theta_e\in\Irr(T_e)\) has length \(e\). Next, we put \(s=\theta_e(-1)\),
and choose compatible primitive roots \(\zeta_m,\zeta_d,\zeta_{2d}\).
If \(0\le j<m\), assign \(\zeta_m^j\) to power \(e\) of the complement. Also, include \(s\) when \(d\) is even and \(e\) is odd.
If \(d\) is even and \(e\) is odd, a determinant twist \(\delta\) changes
\(s\) by \(\delta(-1)\), in accordance with \(\det(r_0^e)\). For even
\(d\), the torus part \(z^{(-q)^e-1}\) of \(v^e\) has signed norm
\(z^{q^d-1}=-1\). Thus, on the chosen \(\theta\)-weight line, the
operator \(v^e\) has eigenvalue \(\lambda_j=s\zeta_m^j\) when
\(d,e\) are even, and \(\lambda_j=\zeta_m^j\) otherwise. Since
\(m\mid\ell-1\), we have that the group \(\mathcal H_\ell\) fixes the indices
\(j\). Choose the \(e\)-th root \(\kappa=\zeta_d^j\), except when
\(e\) is even and \(s=-1\). In that case, take
\(\kappa=\zeta_{2d}^{\,2j+m}\).

Next, write \(\eta_{\rm loc}\) for the scalar attached to \(u\), and write \(\eta\) for the Heisenberg character. Next, put \(K_0=\langle u,v\rangle\),
with \(\tau(u)=\eta_{\rm loc}\) and
\(\tau(v)=\kappa\). If \(2\mid d\), choose
\(\eta_{\rm loc}^{2f}=\kappa^2\). Then,
\(K_0\cap T_d=\langle-I\rangle\), and
Proposition~\ref{prop:unitary-torus-field-lifts} gives a character
\(\tau\) of \(K_0\) with \(\tau(-I)=\kappa^d=\theta(-1)\).
If \(2\nmid d\), we choose \(\eta_{\rm loc}^f=\kappa\). Then,
\(\kappa^d=1\), so \(\eta_{\rm loc}^{f(d+1)}=\kappa\). Hence,
\(\tau(v)=\tau(u)^{f(d+1)}\), as \(v=u^{f(d+1)}\). \(\operatorname{ord}_\ell(q)=2d\), and the order formula for
\(p^f\bmod\ell\) permits \(\eta_{\rm loc}\in\mu_{\ell-1}\).

In either case, \(\operatorname{Ind}_{K_0}^{T_dK_0}\tau\) restricts
to \(\operatorname{Ind}_{\langle v\rangle}^{T_d\langle v\rangle}
(\tau|_{\langle v\rangle})\). The irreducible \(W_{\theta,j}\) of \(T_d\langle v\rangle\) has weight \(\theta\) and the chosen inertia value. Thus, \(W_{\theta,j}\)
occurs with multiplicity \(1\). Indeed, the \(e\) eigenvalues of \(v\) on
\(W_{\theta,j}\) are the distinct \(e\)-th roots of \(\lambda_j\).
If \(2\mid e\), restriction to \(\langle v^2\rangle\) merges
pairs of those roots. Thus, \(v\in K_0\) is necessary for the construction of \(W_{\theta,j}\) with multiplicity one.

\subsectionanchor{subsec:unitary-mixed-field}

Let \(\mathcal D\) be the determinant-twist group and \(\Phi\) the
field automorphism group. Next, let \(\mathcal O\subseteq\Irr(G)\) be a
joint orbit of \(\mathcal D,\Phi,\mathcal H_\ell\). On \(\mathcal O\),
the wave-front partition \(\mathbf d\) is fixed. Thus, choose the model
\((J,\lambda,U,\eta)\) on \(\mathcal O\), with field lift \(u_J\). In Jordan coordinates, we let \(a_\sigma\in\F_p^\times\)
be determined by
\(\sigma(\zeta_p)=\zeta_p^{a_\sigma}\) for
\(\sigma\in\mathcal H_\ell\). Choose \(b_0\in\F_{q^2}^\times\)
of norm \((\ell\bmod p)^{-1}\) and put \(m_0=|b_0|\). Let \(\mathbb K\) be a finite cyclotomic field containing
\(\mu_{\ell^{m_0}-1}\). The \(\ell\)-power exponent \(k_\sigma\)
is well defined modulo \(m_0\). Thus, \(b_\sigma=b_0^{k_\sigma}\) depends multiplicatively
on \(\sigma\) and has norm \(a_\sigma^{-1}\), since
\(\operatorname{ord}_p(\ell)\mid m_0\).

On a string of length \(k\), we put
\(T_\sigma|_k=\operatorname{diag}(a_\sigma^{(k-1)/2},\ldots,a_\sigma^{-(k-1)/2})\)
for odd \(k\) and \(T_\sigma|_k=b_\sigma\operatorname{diag}(a_\sigma^{k/2},\ldots,a_\sigma^{1-k/2})\)
for even \(k\).
Write \(t_i=(T_\sigma|_k)_{ii}\). The exponents in \(T_\sigma|_k\)
descend by \(1\), and \(t_i t_{k+1-i}^{\,q}=1\). Thus,
\(T_\sigma\) is unitary. \(T_\sigma c=cT_\sigma\) for
\(c\in C\), and \(T_\sigma\) stabilizes each grade. The matrices
satisfy \(T_\sigma JT_\sigma^{-1}=a_\sigma J\),
\(T_\sigma T_\tau=T_{\sigma\tau}\),
\(w_\sigma=a_\sigma b_\sigma^2=b_\sigma^{\,1-q}\in\mu_{q+1}\), and
\(\det T_\sigma=w_\sigma^E\). Next, conjugate \(T_\sigma,c_x,J,C\) by \(B\) from
Lemma~\ref{lem:unitary-jordan-field-lift}. Keep the symbols
\(T_\sigma,c_x,J,C\) in standard coordinates, with field operator
\(u_J\).

Set \(I=\operatorname{Ind}_U^G\eta\) on functions \(f\) satisfying
\(f(xg)=\pi(x)f(g)\) for \(x\in U\). Let \(R\) act by right
translations. Let \(\Omega_\sigma\) be the normalized
\(\sigma\)-semilinear Heisenberg intertwiner for
\(\operatorname{Ad}(T_\sigma^{-1})\), with central multiplier
\(a_\sigma\). Take the linear normalized intertwiners
\(\Omega_{u_J},\Omega_c\) for \(u_J\) and \(c\in C\). Next, we define
\((I_\sigma f)(g)=\Omega_\sigma f(T_\sigma g),\allowbreak\; (A_{u_J}f)(g)=\Omega_{u_J}f(u_J^{-1}(g)),\allowbreak\; (C_\delta f)(g)=\delta(\det g)f(g)\), and
\((B_cf)(g)=\Omega_c f(c^{-1}g)\). The expression \(u_J(g)\)
denotes conjugation on \(G\). Thus, the intertwiners satisfy left \(U\)-equivariance. Given \(g\in G\), \(I_\sigma R(g)=R(g)I_\sigma\).
\(I_\sigma\) maps \(V_\rho\) to \(V_{\rho^\sigma}\), and
\(I_\sigma I_\tau=I_{\sigma\tau}\) by
Proposition~\ref{prop:unitary-parity-normalization}. For determinant
characters \(\delta,\epsilon\), \(C_\delta C_\epsilon=C_{\delta\epsilon}\).
On the unique summand \(V_\rho\) of \(I\), we have that the operator \(B_c\) has
scalar \(\kappa_\rho(c)^{-1}\). Indeed, the map into \(I\) is \(v\mapsto[g\mapsto T R_\rho(g)v]\), with
\(T\in\operatorname{Hom}_U(V_\rho,V_\eta)\), the dual multiplicity
line. Then, \(\Omega_c T R_\rho(c)^{-1}=\kappa_\rho(c)^{-1}T\).
Equivalently, \(B_c=A_cR(c)^{-1}\), where \(A_c\) represents inner
conjugation by \(c\).

\begin{proposition}\label{prop:unitary-mixed-field}
\phantomsection\label{eq:unitary-ug1}
\phantomsection\label{eq:unitary-ug2}
\phantomsection\label{eq:unitary-ug3}
Given \(h\in\mathbb Z\), the induced operators satisfy
\(A_{u_J}^{h} I_\sigma A_{u_J}^{-h}=B_{c_{b_\sigma^{p^h-1}}}^{-1} I_\sigma\), \(I_\sigma C_\delta=\delta^\sigma(w_\sigma^E)\,C_{\delta^\sigma} I_\sigma\), and \(A_{u_J}^{2f}=B_{c_{-1}}R(c_{-1})\).
When \(h<0\), \(b^{p^h-1}\) means \(b^{p^h}/b\), by inverse
Frobenius on \(\F_{q^2}\). Also,
\(A_{u_J}C_\delta=C_{\delta^{u_J}}A_{u_J}\), where
\(\delta^{u_J}(x)=\delta(x^{p^{-1}})\). Whenever \((\delta,u_J^h,\sigma)\) jointly stabilizes \(\rho\),
\phantomsection\label{eq:unitary-ug4}
\(K_\rho=K_\rho^{\,u_J^h\sigma}\,\delta^{2E}\).
\end{proposition}
\begin{proof}
In Jordan coordinates, let \(c_J I\) be the scalar part of \(u_J\)
on each even string. Then, \((c_J I)T_\sigma=T_\sigma(c_J I)\), and
\(a_\sigma\in\F_p\). Thus,
\(u_J^h(T_\sigma)=c_{b_\sigma^{p^h-1}}T_\sigma\), with
\(\operatorname N_{\F_{q^2}/\F_q}(b_\sigma^{p^h-1})=1\). Substitute \(u_J^h(T_\sigma)\) in the arguments of \(f\). The
normalized intertwiners give
\(A_{u_J}^{h}I_\sigma A_{u_J}^{-h}=B_{c_{b_\sigma^{p^h-1}}}^{-1}I_\sigma\),
see \hyperref[eq:unitary-ug1]{field conjugation}. On
\(V_\rho\), the operator \(I_\sigma\) acts before
\(B_{c_{b_\sigma^{p^h-1}}}^{-1}\). Thus, the latter operator acts on
\(V_{\rho^\sigma}\) by the scalar
\(K_{\rho^\sigma}(b_\sigma^{p^h-1})\).
The formula \(\det T_\sigma=w_\sigma^E\) gives
\hyperref[eq:unitary-ug2]{the determinant twist relation}. For
\(g\in G\), \(\det(u_J(g))=(\det g)^p\). Thus,
\(A_{u_J}C_\delta=C_{\delta^{u_J}}A_{u_J}\), with
\(\delta^{u_J}(x)=\delta(x^{p^{-1}})\). By
Lemma~\ref{lem:unitary-jordan-field-lift},
\(A_{u_J}^{2f}=A_{c_{-1}}\), giving
\hyperref[eq:unitary-ug3]{the field power relation} on \(V_\rho\).
\(A_{u_J}^{2f}=K_\rho(-1)^{-1}R(c_{-1})\), so
\(A_{u_J}^{4f}=1\).
Given \(c\in C\), \(T_\sigma c=cT_\sigma\), and
\(u_J(c_x)=c_{x^p}\). Thus, the line action gives \(K_{\rho^\sigma}=K_\rho^\sigma\) and
\(K_{\rho^{u_J}}(x)=K_\rho(x^{p^{-1}})\). The determinant twist \(\delta\) and the formulas for
\(K_{\rho^\sigma},K_{\rho^{u_J}}\) give
\hyperref[eq:unitary-ug4]{the condition on \(K_\rho\)}.
\end{proof}

Suppose that \(d\) is even. Put \(b=1\) when \(e\) is even and
\(s=-1\), and put \(b=0\) otherwise. With \(L=\ell-1\), we write \(h_0=\operatorname{ord}_\ell(p)\).
Next, we put \(F_2=v_2(f)\) and \(H_2=v_2(h_0)\). Set \(L_2=v_2(L)\)
and \((-1)^R=(\frac p\ell)\).
Let \(k_\sigma\) be the parity of the \(\ell\)-power exponent on
\(\mathbb K_2\), a finite cyclotomic field containing
\(\mu_{\ell^2-1}\).
The odd parts of \(d\) and \(\operatorname{ord}_\ell(q)=h_0/\gcd(h_0,f)\)
agree. Thus, the odd-order part \(\kappa_{\rm odd}\) has an
\(f\)-th root in \(\mu_{L_{\rm odd}}\), where \(L_{\rm odd}\) is
the odd part of \(L\).
Suppose that \(4\mid d\). Then, \(\operatorname{ord}_\ell(q)=d\) and
\(v_2(d)=H_2-F_2\ge2\). Choose \(\eta_{\rm loc}^f=\kappa\) with
minimal \(2\)-part. If \(mb\) is even, the order of \(\eta_{\rm loc}\)
divides \(L\). If \(mb\) is odd, the \(2\)-part of \(\eta_{\rm loc}\)
has order \(2^{H_2+1}\). The \(2\)-part gives a \(\sigma\)-sign exactly when \(H_2=L_2\),
or equivalently when \(R=1\). Hence,
\(\eta_{\rm loc}\in\mu_{2L}\),
\(\sigma(\eta_{\rm loc})/\eta_{\rm loc}=(-1)^{Rk_\sigma mb}\), and
\(r_\sigma:=\sigma(\kappa)/\kappa=(-1)^{fRk_\sigma mb}\).

Suppose that \(d\equiv2\pmod4\). Then, \(\operatorname{ord}_\ell(q)=d/2\)
is odd and \(H_2\le F_2\). If \(b=0\), the \(2\)-part of \(\kappa\)
has order at most \(2\). If \(b=1\), we have that the \(2\)-part has order \(4\)
and \(m\) is odd. Fix \(\omega=\zeta_{2^{F_2+2}}\) for all labels,
and put \(\eta_{\rm loc}=\eta_{\rm odd}\omega^b\), where
\(\eta_{\rm odd}\in\mu_{L_{\rm odd}}\) and
\(\eta_{\rm odd}^{\,f}=\kappa_{\rm odd}\). Put
\(t_\sigma=\sigma(\omega)/\omega\). Now, \(\omega^{2f}=-1\), so
\(\eta_{\rm loc}^{2f}=\kappa^2\). \(\sigma(\eta_{\rm loc})/\eta_{\rm loc}=t_\sigma^b\) and
\(r_\sigma=(-1)^{(L/2)k_\sigma b}\). The scalars satisfy
\(t_{\sigma\tau}=t_\sigma\sigma(t_\tau)\) and \(t_\sigma^{2f}=1\).
The order of \(t_\sigma\) can exceed \(2\).

In the Fourier basis \(e_l\), with \(l\in\mathbb Z/e\mathbb Z\), put
\(P_e e_l=e_{l+1}\). Next, for \(t\in T_d\), we write
\(R(t)e_l=\theta(t^{(-q)^{-l}})e_l\), and put \(R(v)=\kappa P_e\).
The field transport \(U_{\rm loc}=\eta_{\rm loc}I\) has target
\(\theta^{p^{-1}}\). Similarly, the determinant transport to
\(\theta(\delta\circ\det_d)\) is \(\mathrm{Id}\). Keep the same roots \(\kappa,\eta_{\rm loc}\). For
\(\sigma\in\mathcal H_\ell\), we put
\(G_\sigma=\operatorname{diag}(r_\sigma^l)_{0\le l<e}\,\sigma\).
Since \(r_\sigma\in\{\pm1\}\) and \(r_\sigma^e=1\), for
\(t\in T_d\) we have
\(G_\sigma R(t)G_\sigma^{-1}e_l=\theta^\sigma(t^{(-q)^{-l}})e_l\)
and \(G_\sigma R(v)G_\sigma^{-1}=R(v)\). Thus,
\(G_\sigma G_\tau=G_{\sigma\tau}\),
\(G_\sigma U_{\rm loc}
   =(\sigma(\eta_{\rm loc})/\eta_{\rm loc})\,U_{\rm loc}G_\sigma\), and
\(G_\sigma P_e^j=r_\sigma^jP_e^jG_\sigma\).
Transport \(\theta^{(-q)^{-j}}\) to \(\theta\) by \(P_e^j\).
After \(2f\) field steps, the return is
\(\eta_{\rm loc}^{2f}P_e^2=R(v)^2\). The determinant of \(v\) is
\(1\), and the linear part of \(u\) also has determinant \(1\).
If \(2\mid d\), permutations of the \(d\)-dimensional torus blocks
have determinant \(1\). Hence, tensor permutations and rational
\(\operatorname{Sp}^{\nu}\) suffice on wreath factors.

Suppose that \(d\equiv2\pmod4\), and let \(w_i\) be the active colour weights. Write \(\mathbf G_\sigma\) and \(\mathbf U_{\rm loc}\)
for the corresponding tensor operators. Then,
\(\mathbf G_\sigma\mathbf U_{\rm loc}=t_\sigma^{B_0}\mathbf U_{\rm loc}\mathbf G_\sigma\),
where \(B_0=\sum_{e_i\ {\rm even}} b_iw_i\) is integral. Given an action \(a\) on the labels, let \(j_i(a)\) be the relative \((-q)\)-orbit shift
of label \(i\). The representative returns contribute
\((-1)^{(L/2)k_\sigma Q_a}\), where
\(Q_a=\sum_{e_i\ {\rm even}} b_iw_i j_i(a)\pmod2\). The shifts
\(j_i(a)\) add under composition with index permutation \(\pi_a\).
\(b_{\pi_a(i)}w_{\pi_a(i)}=b_iw_i\). Since \(e_i\) is even
in the sum, \(Q_{ab}=Q_a+Q_b\pmod2\).

Finally, we write \(K_\rho(-1)=(-1)^{\epsilon_\rho}\) with
\(\epsilon_\rho\in\{0,1\}\). The transformation rules for \(K_\rho\)
and \(\delta(-1)^{2E}=1\) make \(\epsilon_\rho\) constant on \(\mathcal O\).
Next, take \(\omega=\zeta_{2^{F_2+2}}\), and put
\(\Phi_{u_J}|_{V_\rho}=\omega^{\epsilon_\rho}A_{u_J}|_{V_\rho}\).
By \hyperref[eq:unitary-ug1]{field conjugation} and
\hyperref[eq:unitary-ug3]{field powers},
\(\Phi_{u_J}^{2f}=R(c_{-1})\) and
\(\Phi_{u_J}^h I_\sigma\Phi_{u_J}^{-h}
   =t_\sigma^{-h\epsilon_\rho}
        B_{c_{b_\sigma^{p^h-1}}}^{-1}I_\sigma\).
In standard coordinates, we write \(u=au_J\). The linear parts of
\(u,u_J\) have determinant \(1\), so \(a\in\mathrm{SU}_n(q)\).
Put \(\Phi_u=R(a)\Phi_{u_J}\). Then, \(\Phi_u\) has the same scalar factors and \(\Phi_u^{2f}=R(u^{2f})\), by covariance with \(R(G)\).
For a matched pair, we let \(\rho_{\rm res}\) be the residual unitary
character. Compare \(\rho_{\rm res}\), the values of \(K_\rho\) in
\hyperref[eq:unitary-ug1]{field conjugation}, and
\hyperref[eq:unitary-ug4]{the \(K_\rho\) condition}. The formulas do
not imply
\(B_0=\epsilon_\rho-\epsilon_{\rho_{\rm res}}\).

\subsection{Unitary Gauss sums}
\label{subsec:unitary-gauss}

Suppose that \(p,\ell\) are distinct odd primes, \(q=p^f\), and
\(d=\operatorname{ord}_\ell(-q)\equiv2\pmod4\). Put
\(C=\mu_{q+1}\), \(T=\F_{q^2}^\times\), \(N(x)=x^{q+1}\), and
\(w(x)=x^{1-q}\). Next, on \(T_e\), we choose \(N_{d/e},\det_e\) from
Section~\ref{subsec:unitary-field-lifts}. Fix matched characters
\(\rho\in\Irr(\mathrm{GU}_n(q))\) and
\(\rho_0\in\Irr(\mathrm{GU}_{n_0}(q))\), with \(\rho_0\) residual.
A colour \(i\) is a \((-q)\)-orbit of a regular character
\(\theta_i\in\Irr(T_{e_i})\), of length \(e_i\). The partitions \(\lambda_i,\mu_i\) are global and residual. Put
\(\nu_i=\theta_i|_C\). For active colours, \(e_i\mid d\),
\(m_i=d/e_i\) and \(\mu_i\) is the \(m_i\)-core of \(\lambda_i\),
with \(|\lambda_i|-|\mu_i|=m_iw_i\). Otherwise, on colour \(i\),
\(\lambda_i=\mu_i\). Write \(\theta_i(-1)=(-1)^{b_i}\), with
\(b_i\in\{0,1\}\).

Next, we let \(\mathcal P\) be the matched labels for \((\rho,\rho_0)\).
Let \(J\) be the full joint stabilizer of \(\mathcal P\). When \(a=(\delta_a,u^{h_a},\sigma_a)\in J\), we let \(\pi_a\) permute the colours, and let
\(j_i(a)\in\mathbb Z/e_i\mathbb Z\) satisfy
\(\theta_i^a=\theta_{\pi_a(i)}^{(-q)^{j_i(a)}}\). See \hyperref[uni:remaining-shifts]{character shift}.
The permutation \(\pi_a\) fixes partitions, ranks, weights.
If \(2\mid e_i\), we put \(s_i(a)=j_i(a)\bmod2\). Thus,
\(s_i(ab)=s_i(b)+s_{\pi_b(i)}(a)\pmod2\). Put
\(\delta_a(-1)=(-1)^{t_a}\), \(P=(p-1)/2\bmod2\),
\(F=f\bmod2\), and \(L=(\ell-1)/2\bmod2\). Let \(k_a\) be the
\(\ell\)-power exponent of \(\sigma_a\). For each period \(m\) of the power actions, adjoin \(\mu_{\ell^m-1}\) to \(\mathbb K\), and record
\(k_a\bmod m\). Given a torus character \(\chi\), we write
\(\chi^{[a]}(x)=\sigma_a(\chi(x^{p^{-h_a}}))\). Next, we let
\(A_a\in\F_p^\times\) satisfy \(\sigma_a(\zeta_p)=\zeta_p^{A_a}\).
Choose the compensator \(y_a=b_{\sigma_a}\) from
Section~\ref{subsec:unitary-mixed-field}. Thus, \(N(y_a)=A_a^{-1}\)
and \(y_{ab}=y_ay_b\).

Next, for \(\rho,\rho_0\), choose Jordan models from \textup{Proposition~\ref{prop:unitary-mixed-field}}. Let
\(K_\rho,K_{\rho_0}\in\Irr(C)\) be the corresponding characters.
\(E_\rho,E_{\rho_0}\) are the integer halves of \(2E_\rho,2E_{\rho_0}\), the even-string dimensions. Put \(K=K_\rho/K_{\rho_0}\) and
\(E=E_\rho-E_{\rho_0}\). In particular, by
\hyperref[eq:unitary-ug4]{the condition on \(K_\rho\)},
\(K=K^{[a]}\delta_a^{2E}\) on \(J\). The calculation below holds for any
\((K,E)\) satisfying \(K=K^{[a]}\delta_a^{2E}\) on \(J\). Write \((\partial c)(a,b)=c(a)\sigma_a(c(b))/c(ab)\).

\begin{lemma}\label{lem:unitary-cyclic-factor}
Let \(\Lambda\in\Irr(T)\) extend \(K\). Next, define
\(\Xi_a\in\Irr(\F_q^\times)\) by
\phantomsection\label{eq:unitary-uc1}
\(\Lambda^{[a]}(\delta_a\circ w)^E=\Lambda(\Xi_a\circ N).\)
Fix the order \(C_\delta A_u^h I_\sigma\). Thus, by {\rm \hyperref[eq:unitary-ug1]{field conjugation of \(I_\sigma\)} and
\hyperref[eq:unitary-ug2]{the \(C_\delta\)-twist}}, the cyclic factor
\(A_{K,E}(a,b)\) satisfies
\phantomsection\label{eq:unitary-uc2}
\phantomsection\label{eq:unitary-uc3}
\(A_{K,E}(a,b)=\sigma_a\!\left(K(y_a^{p^{h_b}-1})^{-1}
 \delta_b\bigl(w(y_a)^E y_a^{\,2E(p^{h_b}-1)}\bigr)\right)\).
\(A_{K,E}(a,b)=(\partial c_\Lambda)(a,b)\,
\sigma_a\bigl(\Xi_b(A_a^{-1})\bigr)\), where \(c_\Lambda(a)=\sigma_a(\Lambda(y_a))\).
\end{lemma}
\begin{proof}
Given \(z\in C\), \(w(z)=z^2\). Thus, the character
\(\chi_a=\Lambda^{[a]}(\delta_a\circ w)^E\Lambda^{-1}\) is trivial on
\(C\), by \(K=K^{[a]}\delta_a^{2E}\). Since \(\ker N=C\) and
\(N(T)=\F_q^\times\), we find a unique
\(\Xi_a\in\Irr(\F_q^\times)\) with \(\chi_a=\Xi_a\circ N\). This
gives \hyperref[eq:unitary-uc1]{the \(\Lambda,\Xi_a\) identity}.
The relation for \(I_{\sigma_a}C_{\delta_b}\) contributes the
value of \(\delta_b^{\sigma_a}\) at \(w(y_a)^E\). The field operator \(A_u^{h_b}\) contributes the inverse character
at \(y_a^{p^{h_b}-1}\). Since \(b\) lies in the joint stabilizer, the target
\(K\)-character is \(\sigma_a(K\delta_b^{-2E})\). Thus, the
\(\delta_b\)-argument in \hyperref[eq:unitary-uc2]{the cyclic factor}
includes \(y_a^{2E(p^{h_b}-1)}\).
Apply \hyperref[eq:unitary-uc1]{the \(\Lambda,\Xi_a\) identity} for
\(b\) at \(y^{p^{h_b}}\), where \(y=y_a\). Then,
\(N(y)\in\F_p^\times\), and
\(\Lambda(y^{p^{h_b}-1})
   =\frac{\sigma_b(\Lambda(y))}{\Lambda(y)}\,
     \frac{\delta_b(w(y)^{p^{h_b}})^E}{\Xi_b(N(y))}\).
\(y^{p^{h_b}-1}\in C\), and
\(w(y)^{1-p^{h_b}}y^{2(p^{h_b}-1)}=N(y)^{p^{h_b}-1}=1\).
Substitution gives
\(\sigma_a(\Lambda(y_a))/\sigma_a\sigma_b(\Lambda(y_a))\).
Since \(y_{ab}=y_ay_b\), the factor is
\(\partial c_\Lambda\), with \(c_\Lambda(a)=\sigma_a(\Lambda(y_a))\).
\end{proof}

The box contributions are
\(K_{\rm b}=\prod_{i\ {\rm active}}\nu_i^{m_iw_i}\) and
\(E_{\rm b}=(d/2)\sum_{i\ {\rm active}}w_i\).
Next, we extend \(K_{\rm b}\) to \(T\) by
\phantomsection\label{eq:unitary-uc4}
\(\Lambda_{\rm b}(x)=
 \prod_{\substack{i\ {\rm active}\\e_i\ {\rm even}}}\theta_i(x)^{m_iw_i}
 \prod_{\substack{i\ {\rm active}\\e_i\ {\rm odd}}}\nu_i(w(x))^{m_iw_i/2}\).
If \(2\mid e_i\), \(T\subseteq T_{e_i}\) and
\(\det_{e_i}(x)=w(x)^{e_i/2}\) for \(x\in T\). If \(2\nmid e_i\),
\(m_i\) is even, and the twist by \(\delta\) changes \(\nu_i\) to
\(\nu_i\delta^{e_i}\). Thus, the twist exponent is \(E_{\rm b}\).
Given \(a\), before returning to the chosen representatives,
\(\Lambda_{\rm b}\) satisfies
\(\Lambda_{\rm b}^{[a]}(x)=\sigma_a(\Lambda_{\rm b}(x^{p^{-h_a}}))\).
For even \(e_i\) and \(x\in T\), we have that an odd \((-q)\)-shift gives
\(\theta_i(x^{-q})/\theta_i(x)=\theta_i(x^{-q-1})\), and an even
shift fixes \(\theta_i(x)\). On even colours put
\(\xi_i=\theta_i|_{\F_q^\times}\) and \(n_i=m_iw_i\). Thus,
\hyperref[eq:unitary-uc4]{\(\Lambda_{\rm b}\)} gives
\phantomsection\label{eq:unitary-uc5}
\(\Xi_a=\prod_{i:\,e_i\ {\rm even}} \xi_{\pi_a(i)}^{-n_i s_i(a)} .\)
In \(\Xi_a\), all other weights are \(0\).

\begin{lemma}\label{lem:unitary-gauss-cochain}
For this assertion, \(d\) may be any even integer.
Let \(n_i\in\mathbb Z\) be invariant weights on even colours, with
\(\xi_i^{[a]}=\xi_{\pi_a(i)}^{(-1)^{s_i(a)}}\) and
\(s_i(ab)=s_i(b)+s_{\pi_b(i)}(a)\pmod2\).
Put \(\Xi_a=\prod_i\xi_{\pi_a(i)}^{-n_i s_i(a)}\),
\(Q_a=\sum_i n_i b_i s_i(a)\bmod2\), and
\(T_a=\sum_i n_i{\bf1}_{\xi_i\ne1}s_i(a)\).
Define \(\tau_q(a)=\sigma_a(\sqrt q)/\sqrt q\) and
\(\tau_{\mathrm i}(a)=\sigma_a(\mathrm i)/\mathrm i\).
There is a cochain \(c_G\) satisfying
\phantomsection\label{eq:unitary-gauss-uniform}
\((\partial c_G)(a,b)=\sigma_a(\Xi_b(A_a^{-1}))
\tau_q(a)^{T_b}\tau_{\mathrm i}(a)^{Q_b}\).
In particular, when \(d\equiv2\pmod4\),
\phantomsection\label{eq:unitary-uc8}
\((\partial c_G)(a,b)=\sigma_a(\Xi_b(A_a^{-1}))(-1)^{Lk_aQ_b}\).
The cochain is \(1\) on pure determinant self-twists and satisfies
\(c_G(az)=c_G(a)\) for \(z=u^{2f}=v_{\rm all}^2\).
\end{lemma}
\begin{proof}
For nontrivial \(\xi\in\Irr(\mathbb F_q^\times)\), put
\(G(\xi)=\sum_{x\ne0}\xi(x)\zeta_p^{\operatorname{Tr}_{\mathbb F_q/\mathbb F_p}(x)}\)
and \(g(\xi)=G(\xi)/\sqrt q\).
Changes of variable in the sums give
\(G(\xi)G(\xi^{-1})=\xi(-1)q\),
\(G(\xi^{p^{-h}})=G(\xi)\), and
\(\sigma_a(G(\xi))=\xi^{\sigma_a}(A_a)^{-1}G(\xi^{\sigma_a})\).
For \(\xi(-1)=(-1)^{b(\xi)}\), set
\(r(\xi)=g(\xi)/\mathrm i^{b(\xi)}\).
Set \(r(1)=1\); at the quadratic character \(\nu_q\), choose the
rational sign of \(g(\nu_q)\) so that \(r(\nu_q)=1\).
This is possible because \(g(\nu_q)^2=\nu_q(-1)\), and is compatible
with field and coefficient actions, which preserve \(\nu_q\).
Thus \(r(\xi^{-1})=r(\xi)^{-1}\),
\(r(\xi^{p^{-h}})=r(\xi)\), and
\phantomsection\label{eq:unitary-uc6}
\(\sigma_a(r(\xi))=\xi^{\sigma_a}(A_a)^{-1}
\tau_q(a)^{{\bf1}_{\xi\ne1}}
\tau_{\mathrm i}(a)^{b(\xi)}r(\xi^{\sigma_a})\).
The last formula also holds for \(\xi=1\); both quadratic ratios
are signs, so inverse exponents give the same values.

Define
\phantomsection\label{eq:unitary-uc7}
\(c_G(a)=\prod_i r(\xi_{\pi_a(i)})^{-n_i s_i(a)}\).
Its values lie in \(\mathbb Q^{\rm ab}\), although they need not have
finite order. Apply the preceding covariance formula to
\(\sigma_a(c_G(b))\), and use the character transport law in the
hypotheses. The \(r\)-terms cancel against \(c_G(a)/c_G(ab)\), since
\(s+t\bmod2=t+(-1)^t s\).
The evaluations at \(A_a\) give \(\sigma_a(\Xi_b(A_a^{-1}))\);
the remaining signs are \(\tau_q(a)^{T_b}\tau_{\mathrm i}(a)^{Q_b}\).
This proves the uniform identity. If \(d\equiv2\pmod4\), then
\(\operatorname{ord}_\ell(q)=d/2\) is odd, so
\(\tau_q(a)=1\) by \citeby[Lemma~2.3(d)]{RSST}, while
\(\tau_{\mathrm i}(a)=(-1)^{Lk_a}\).

For a pure determinant self-twist, the odd shifts on each index cycle
give alternating factors \(r(\xi),r(\xi)^{-1}\).
An odd number of such shifts forces \(\xi=\xi^{-1}\), so that
\(\xi\in\{1,\nu_q\}\) and \(r(\xi)=1\).
Since the weights are constant on cycles, \(c_G(a)=1\).
For \(z=u^{2f}\), the index permutation is \(1\) and the shifts
are \(-2\bmod e_i\), hence \(s_i(az)=s_i(a)\) and
\(c_G(az)=c_G(a)\).
The companion \(c_\Lambda\) depends only on \(\sigma_a\), so it too
is unchanged by \(z\), and equals \(1\) on pure determinant twists.
\end{proof}

Given \(\rho\), the wave-front parts are
\(d_j(\rho)=\sum_i e_i(\lambda_i')_j\). For the regular column, write
\(\beta_{\rho,j}\) for the central character. Put
\(O_\rho=\prod_{d_j(\rho)\ {\rm odd}}\beta_{\rho,j}\) and
\(o_\rho=\sum_{d_j(\rho)\ {\rm odd}}d_j(\rho)\). Let \(\omega_\rho\)
be the central character of \(\rho\), and let \(\nu_C\) be quadratic
on \(C\). The eigenvalue multiplicities give
\(\prod_j\beta_{\rho,j}=\omega_\rho\). Hence,
by Proposition~\ref{prop:unitary-centralizer-line}, we obtain \(K_\rho=\omega_\rho O_\rho^{-1}\nu_C^{D_\rho}\) and
\(2E_\rho=n-o_\rho\). Thus,
\phantomsection\label{eq:unitary-uc9}
\(K=K_{\rm b}K_{\rm o}\) and \(E=E_{\rm b}+E_{\rm o}\), where
\(K_{\rm o}=(O_{\rho_0}/O_\rho)\,\nu_C^{D_\rho-D_{\rho_0}}\) and
\(E_{\rm o}=(o_{\rho_0}-o_\rho)/2\).
The integer \(n-n_0=d\sum w_i\) is even, so \(E_{\rm o}\in\mathbb Z\).
Each pair \((K',E')\) in \hyperref[eq:unitary-uc9]{the formulas for \(K,E\)}
satisfies \(K'=K'^{[a]}\delta_a^{2E'}\) for \(a\in J\), as in Lemma~\ref{lem:unitary-cyclic-factor}. Next, we set \(\omega=\zeta_{2^{v_2(f)+2}}\) and \(t_\sigma=\sigma(\omega)/\omega\)
from Section~\ref{subsec:unitary-mixed-field}. Put
\(B_{\rm b}=\sum_{i:\,e_i\ {\rm even}}b_iw_i\). Since \(m_i\) is
odd for even \(e_i\) and even for odd \(e_i\),
we deduce that \(K_{\rm b}(-1)=(-1)^{B_{\rm b}}\). Set \(\omega^{B_{\rm b}}\) as bulk field-power correction, giving
\(t_{\sigma_a}^{B_{\rm b}h_b}\). The local sorting parity is \(\sum_i n_i b_i s_i(b)\equiv
\sum_{e_i\ {\rm even}}w_i b_i s_i(b)\pmod2\). By
\hyperref[eq:unitary-uc3]{the cyclic factor} and
\hyperref[eq:unitary-uc8]{the \(c_G\) identity}, the bulk quotient is
\(\partial(c_{\Lambda_{\rm b}}c_G)\).

The remaining quotient is \(A_{K_{\rm o},E_{\rm o}}(a,b)
t_{\sigma_a}^{\Delta h_b}\), where
\(\Delta=\epsilon_\rho-\epsilon_{\rho_0}-B_{\rm b}\) and
\(K_\rho(-1)=(-1)^{\epsilon_\rho}\), with \(\epsilon_\rho\in\{0,1\}\).
Given any even \(z\), the root exponent may change by \(z\), since
\(\partial[\omega^{zh_a}](a,b)=t_{\sigma_a}^{zh_b}\) and
\(\omega^{2fz}=1\). If \(d_j(\rho)\) and \(d_j(\rho_0)\) are even
for every \(j\), \(K_{\rm o}=1\), \(E_{\rm o}=0\), and
\(\Delta\in2\mathbb Z\). Thus, rescaling makes the quotient \(1\).
Given \(a\in J\), \(b_{\pi_a(i)}=b_i+e_it_a\bmod2\). Suppose that
\(t_a=1\) and \(e_i\) is odd. Let \(\mathcal C_i\) be the
\(\pi_a\)-cycle of \(i\). Then, \(|\mathcal C_i|\in2\mathbb Z\). The
partitions are constant on \(\mathcal C_i\), so \(\mathcal C_i\)
contributes an even number to \(d_j(\rho)\) and \(d_j(\rho_0)\).
Every even-rank colour \(i\) also contributes an even number to
\(d_j(\rho)\) and \(d_j(\rho_0)\). Consequently, if \(d_j(\rho)\)
or \(d_j(\rho_0)\) is odd for some \(j\), 
we find \(\delta_a(-1)=1\) for all \(a\in J\).

Let \(n_i\in\mathbb Z\) be invariant weights for even \(e_i\). Put \(B=\sum_i n_i b_i\), \(Q_a=\sum_i n_i b_i s_i(a)\bmod2\), and
\(E_*=\sum_i n_i e_i/2\). In \(T\), we choose \(\iota\) of order \(4\),
and put \(Z_\iota=\prod_i\theta_i(\iota)^{n_i}\). Then,
we find \(Z_\iota^2=(-1)^B\). Field and coefficient actions contribute
\((-1)^{B(Ph_a+Lk_a)}\). \(\det_{e_i}(\iota)=(-1)^{(e_i/2)PF}\), so the determinant twist
contributes \((-1)^{E_*PFt_a}\). The representatives at \(\pi_a(i)\) give
\((-1)^{(1+PF)Q_a}\), since \(-q\equiv(-1)^{1+PF}\bmod4\). Thus,
\phantomsection\label{eq:unitary-um2}
\((1+PF)Q_a=B(Ph_a+Lk_a)+E_*PFt_a\pmod2 .\)
Keep \(J\) throughout. With Harish--Chandra multiplicity \(1\),
a coordinate correction on \(J\) is needed.

\begin{lemma}\label{lem:unitary-two-hook-transport}
Let \(q\) be odd. Let \(\mathcal P_{\rm orig}\) be the original labels. Next, let \(\mathcal S\) be the stabilizer of
\(\mathcal P_{\rm orig}\) for determinant, field, coefficient actions.
Let \(J\le\mathcal S\). Choose a \(J\)-stable set \(\mathcal I\) of
colours with common partition \(\lambda\). Next, we choose a partition \(\mu\subseteq\lambda\) with rim hook \(H=\lambda/\mu\) of size \(2\). For each \(i\in\mathcal I\), take \(\mu_i=\mu\). Let \(l\) count distinct selected eigenvalues. Thus, \(\mathcal I\) determines a rational parabolic with Levi
\(L=\mathrm{GL}_l(q^2)\times\mathrm{GU}_{n-2l}(q)\). Let
\(\chi_{\rm reg}\) be the regular character of \(\mathrm{GL}_l(q^2)\).
Then, \(\chi_{\rm reg}\) has compatible ordinary and semilinear
\(J\)-transports. On \(J\), we let \(\rho\) be the original unitary
character and \(\rho'\) the unitary character of rank \(n-2l\) after \(\lambda\mapsto\mu\). Then, \(\rho,\rho'\) share the mixed factor class on \(J\),
with \(u^{2f}=v_{\rm all}^2\). If every determinant twist on \(J\) has
odd order, \(J\) satisfies the conclusion. Also, if
\(q\equiv3\pmod4\) and an original wave-front partition
\(\mathbf d_{\rm orig}\) has an odd part \(d_j\), the conclusion holds.
\end{lemma}
\begin{proof}
\hypertarget{work-H1}{}The regular character \(\chi_{\rm reg}\) is a
multiplicity-one summand of the Gelfand--Graev model for \(\mathrm{GL}_l(q^2)\),
whose centre is connected \citebyparen[\S1.C]{SpinBK}.
Its determinant twists are \(\delta_H(g)=\delta((\det g)^{1-q})\), trivial on
\(\F_p^\times\) since \(p-1\mid q-1\).
Lemma~\ref{lin:odd-cusp}, with base field \(\F_{q^2}\), therefore supplies
compatible transports \(F_H,I_{H,\sigma},D_{H,\delta}\), with \(F_H^{2f}=1\).

\hypertarget{work-H4}{}Let \(I\) be the union of orbits in \(\mathcal I\), and let \(L=\mathrm{GL}_l(q^2)\times\mathrm{GU}_{n-2l}(q)\). By \citeby[Proposition~5.3, Steps~1--2]{FeitMS}, the isotropic space takes each \(s\in I\) with multiplicity \(1\), giving \(\chi_{\rm reg}\). On the residual space, \(\rho'\) has partition \(\mu\) on \(I\) and \(\lambda_i\) on each unselected colour \(i\). Since \(I\) is \(J\)-stable, both labels are stable under \(J\).
By \citeby[Proposition~5.3, Step~3]{FeitMS}, a selected orbit of length \(e\) has hook coefficient \(1\) at \(\mu\), for either parity of \(e\). The unselected orbits have coefficient \(1\) at \(\lambda_i\). Thus, \citeby[(5.2)]{FeitMS} gives \(\langle\rho,R_L^G(\chi_{\rm reg}\otimes\rho')\rangle=1\).

Let \(P_L\) be the rational parabolic with Levi \(L\). In a basis
for \(P_L\), the form has entries in \(\F_p\), and \(P_L\) is defined
over \(\F_p\). The group \(J\) has \(P_L^{J}=P_L\). Thus, inflation to
\(P_L\) and induction to \(G\) give the factors of the
\(L\)-representation. The unique summand of type \(\rho\) has the same factors. The
\(\mathrm{GL}_l(q^2)\)-factor has the compatible operators
\(F_H,I_{H,\sigma},D_{H,\delta}\), so only the factors of \(\rho'\)
remain. Compare the field coordinates on
\(\mathrm{GU}_n(q)\) and \(\mathrm{GU}_{n-2l}(q)\).

\hypertarget{work-H2}{}Next, let \(H_{\rm ad}\) be the adapted Gram matrix. Choose \(B\) with \(B^*B=H_{\rm ad}\). Put \(t=\det B\). For \(h\) field
steps, the coordinate change contributes
\(g_h=B(B^{(p^h)})^{-1}\), with \(\det g_h=t^{1-p^h}\). Let
\(\delta\) have odd order, and choose \(s\) with
\(2s\equiv1\bmod (q+1)_{\rm odd}\). Define
\(\widehat\delta(x)=\delta(w(x))^s\) on \(T\). Then,
\(\widehat\delta|_C=\delta\) and \(\widehat\delta|_{\F_q^\times}=1\).
\(\widehat{\delta^\sigma}=\widehat\delta^{\,\sigma}\) and
\(\widehat{\delta^{p^{-1}}}=\widehat\delta^{\,p^{-1}}\). Replace the
adapted field operator \(A\) by \(R(g_1)A\), and multiply the twist
operator by \(\widehat\delta(t)\). The additional factor is \(1\),
since \(\frac{\widehat\delta(t)}{\widehat\delta^{\,p^{-1}}(t)}
             \,\delta^{p^{-1}}(t^{1-p})=1\). After \(2f\) steps,
\(\prod_{j=0}^{2f-1}g_1^{(p^j)}=B(B^{(q^2)})^{-1}=1\). Hence, an
original inner power \(x\), when present, has the ordinary operator
\(R(x)\) in either coordinate system. If \(q\equiv1\pmod4\), the \(2\)-part of \(C\) has order \(2\). Thus,
\(\delta_a(-1)=1\) implies that \(\delta_a\) has odd order.

\hypertarget{work-U3-1}{}Suppose that \(q\equiv3\pmod4\). Then, \(f\) is odd,
\(p\equiv3\pmod4\), and \(H=v_2(q+1)=v_2(p+1)\ge2\). Put
\(M=2^{H+1}\), and fix an odd part \(d_j\) of either \emph{original}
wave front. Let \(\beta_j\) be the column central character. For
\(a\in J\), \(\beta_j=\beta_j^{[a]}\delta_a^{d_j}\). Indeed, \(\pi_a\) fixes column multiplicities, and \(x^{-q}=x\)
for \(x\in C\). In \(\F_{p^2}^\times\), we choose \(t\) of order \(M\), put
\(z=t^2\), and fix a primitive \(M\)-th root \(\zeta_M\) in
\(\mathbb C\). Then, \(t^{q+1}=t^{p+1}=-1\), and \(z\in C\) has
order \(2^H\). Write \(\delta_a(z)=\zeta_M^{2D_a}\) and \(\beta_j(z)=\zeta_M^{2c_j}\). Next, put \(x_0=c_j/d_j\pmod{2^H}\) and \(r_a=p^{-h_a}\ell^{k_a}\pmod M\).
The formula for \(\beta_j\) gives
\(c_j\equiv r_ac_j+d_jD_a\pmod{2^H}\). Since \(d_j\) is odd,
\phantomsection\label{eq:unitary-u32}
\(D_a=(1-r_a)x_0\pmod{2^H}.\)
The same \(x_0\) satisfies the congruence for \(J\) at every later step \(\lambda\mapsto\mu\).

\hypertarget{work-U3-2}{}The matrix \(H_{\rm ad}\) has a hyperbolic block of
dimension \(2l\) and a residual identity block. Thus,
\(\det H_{\rm ad}=(-1)^l\). By unitary determinant surjectivity,
we choose \(B\) with \(\det B=1\) for even \(l\), and \(\det B=t\) for
odd \(l\). If \(2\nmid l\), replacing
\(T_a=C_{\delta_a}A^{h_a}I_{\sigma_a}\) by \(R(g_{h_a})T_a\) gives
\(\tau(a,b)=\delta_a\bigl(t^{p^{h_a}(p^{h_b}-1)}\bigr)\). Indeed,
the standard field action \(\phi\) satisfies
\(g_h\phi^h(g_k)=g_{h+k}\). \(T_aR(x)=\delta_a(\det\phi^{h_a}(x))^{-1}R(\phi^{h_a}(x))T_a\).
Put \(Z=\zeta_M^{2x_0}\) and \(c_B(a)=Z^{-(p^{h_a}-1)/2}\). Since
\(v_2(q^2-1)=H+1\), the value \(c_B(a)\) depends only on
\(h_a\bmod2f\). By \hyperref[eq:unitary-u32]{the congruence for \(D_a\)},
\phantomsection\label{eq:unitary-u34}
\((\partial c_B)(a,b) =Z^{(p^{h_a}-\ell^{k_a})(p^{h_b}-1)/2} =\tau(a,b).\)
For \(z_0=u^{2f}=v_{\rm all}^2\), \(c_B(z_0)=1\) and
\(c_B(az_0)=c_B(a)\).

\hypertarget{work-H3}{}On an irreducible space \(V\), intertwiners \(S_1,S_2\)
for the same transport satisfy \(S_1=\lambda_0S_2\), with
\(\lambda_0\in\mathbb C^\times\).
The relation \(u^{2f}=v_{\rm all}^2\) fixes the scalar convention on
\(V\). The common group \(X\) consists of determinant self-twists. On
\(X\), twist operators multiply exactly. A cochain \(c\) for the factor quotient satisfies \((\partial c)|_{X\times X}=1\), and \(c|_X\)
is a character of \(X\). In Lemma~\ref{lem:fiber-transport}, the
character \(c|_X\) reindexes eigenspaces for the pairing \(\Omega\)
chosen by descent.
\end{proof}

\hypertarget{work-H5}{}\hypertarget{work-U3-3}{}For \(\mathcal I\), we have that the step \(\lambda\mapsto\mu\) has central-character quotient
\(\chi_{\mathcal I}=\prod_{i\ {\rm selected}}\nu_i^2\). The half-rank changes by \(\sum_{i\ {\rm selected}}e_i\). Next, we put \(\mathcal I_{\rm e}=\{i\in\mathcal I:2\mid e_i\}\) and \(\mathcal I_{\rm o}=\mathcal I\setminus\mathcal I_{\rm e}\). In \hyperref[eq:unitary-uc4]{\(\Lambda_{\rm b}\)}, take weight \(2\) on \(\mathcal I_{\rm e}\) and \(\nu_i\circ w\) on \(\mathcal I_{\rm o}\). The sorting sign in \hyperref[eq:unitary-uc8]{the \(c_G\) identity} is \(1\), and \(\chi_{\mathcal I}(-1)=1\). Thus, choose field-power root \(1\). The central factor on \(J\) is a coboundary. Thus, by Lemma~\ref{lem:unitary-two-hook-transport}, \((K_{\rm o},E_{\rm o})\) has the same class on \(J\). Both models have field-period relation \(u^{2f}=v_{\rm all}^2\). Consider \(J\) separately on \(\rho,\rho_0\). At each step the character \(\chi\) has unrestricted degree \(\chi(1)\).

\hypertarget{work-H6}{}Iterate to the \(2\)-core of every partition. For odd \(e_i\) and active \(i\), \(2\mid m_i\). Indeed, on the abacus with \(2\) runners, an \(m_i\)-hook moves a bead by \(m_i\) places. Thus, runner charges for \((\lambda_i,\mu_i)\) coincide, and \(\operatorname{core}_2(\lambda_i)=\operatorname{core}_2(\mu_i)\). For inactive \(i\), \(\lambda_i=\mu_i\). Let \(t_i,t_i^0\) be the staircase heights of the \(2\)-cores for \(\lambda_i,\mu_i\). Thus, \(t_i=t_i^0\) for odd \(e_i\). Both reduced wave fronts set
\(I_{\rm o}=\left\{j:\sum_{i:\,e_i\ {\rm odd}}
          e_i(t_i+1-j)_+\ \text{is odd}\right\},
       \; x_+=\max(x,0)\) for odd positions.
If \(r<s\), \(d_r(\rho)\ge d_s(\rho)\), so the minimum is \(d_s(\rho)\). Thus, \(D_\rho\bmod2\) counts pairs \((r,s)\) with \(d_r(\rho)\) even and \(d_s(\rho)\) odd. Consequently, we find \(D_\rho\equiv D_{\rho_0}\pmod2\). For each even colour put
\(n_i=\sum_{j\in I_{\rm o}}\bigl((t_i^0+1-j)_+-(t_i+1-j)_+\bigr)\).
Given \(a\in J\), we have that the weights satisfy \(n_{\pi_a(i)}=n_i\). In particular, for \(\lambda_i=\mu_i\), \(n_i=0\). \hyperref[eq:unitary-uc9]{The formulas for \(K,E\)} become
\(K_{\rm o}=\prod_i\nu_i^{n_i}\) and
\(E_{\rm o}=\tfrac12\sum_i e_i n_i\).
Thus, we apply Lemmas \ref{lem:unitary-cyclic-factor} and
\ref{lem:unitary-gauss-cochain} with \(n_i\) and \(\Lambda(x)=\prod_i\theta_i(x)^{n_i}\).
Put \(B=\sum_i n_i b_i\in\mathbb Z\) and
\(Q_a=\sum_i n_i b_i s_i(a)\bmod2\).
Since \(K_{\rm o}(-1)=(-1)^B\), adjust the root exponent \(\Delta\) by an even integer to \(B\). The remaining factor is
\phantomsection\label{eq:unitary-hs2}
\(\mathcal B(a,b)=t_{\sigma_a}^{Bh_b}(-1)^{Lk_aQ_b}.\)

\begin{proposition}\label{prop:unitary-two-hook-scalar}
For the matched unitary labels above,
\(\mathcal B\) is a semilinear coboundary on \(J\). Next, choose \(c\) with
\(\mathcal B=\partial c.\)
For every pure determinant self-twist \(a\), \(c(a)=1\). For \(a\in J\) and \(z_0=u^{2f}=v_{\rm all}^2\), \(c(az_0)=c(a)\).
\end{proposition}
\begin{proof}
First, let \(q\equiv1\pmod4\). Then, \(PF=0\). Apply \hyperref[eq:unitary-um2]{the congruence for \(Q_a\)} with \(n_i\). Thus,
\phantomsection\label{eq:unitary-hs3}
\(Q_a=B(Ph_a+Lk_a)\pmod2 .\)
If \(B\) is even, \(Q_a=0\) and
\(\mathcal B=\partial[\omega^{Bh_a}]\), with \(2f\)-periodic
exponent as above.
\hypertarget{work-H7}{}Suppose \(B\) is odd. With \(s=v_2(f)\), we write \(H=v_2(q-1)\) and \(M=2^{H+1}\). Every active even \(e_i\)
has \(v_2(e_i)=1\), so \(v_2(q^{e_i}-1)=H+1\).
The \(J\)-invariant set \(\mathcal C=\{i:n_i\text{ odd},\ b_i=1\}\) has odd cardinality. Thus, for \(a\in J\), we choose an odd \(\pi_a\)-cycle \(\mathcal C_a\subseteq\mathcal C\) of length \(l\). Given \(i\in\mathcal C_a\), \(\theta_i\) is faithful on the subgroup \(T_{e_i}[M]\) of order \(M\). Every determinant twist \(\delta_a\) has odd order. Thus, along \(\mathcal C_a\), the relation gives \((p^{-h_a}\ell^{k_a})^l\in\langle-q\rangle\pmod M\). Since \(l\) is odd, exponentiation by \(l\) is invertible on the abelian \(2\)-group \((\mathbb Z/M\mathbb Z)^\times/\langle-q\rangle\). Thus,
\phantomsection\label{eq:unitary-hs4}
\(p^{-h_a}\ell^{k_a}\in\langle-q\rangle\pmod M .\)

\hypertarget{work-H8}{}Since \(H\ge s+2\), the group
\(A_2=(\mathbb Z/M\mathbb Z)^\times/\langle-q\rangle\) is cyclic of order
\(2^{H-1}\), with \([q]\) its nontrivial involution.
Hence, \([p]^f=[q]\) gives \(|[p]|=2^{s+1}\).
Thus, \hyperref[eq:unitary-hs4]{the stabilizer congruence} determines
\(h_a\bmod2^{s+1}\) uniquely from \(k_a\).
Put \(\Omega=\omega\mathrm i^P\), of order \(2^{s+2}\).
By \hyperref[eq:unitary-hs3]{the congruence for \(Q_a\)} and
\hyperref[eq:unitary-hs2]{the factor formula},
\(\mathcal B(a,b)=(\sigma_a(\Omega)/\Omega)^{Bh_b}(-1)^{BLk_ak_b}\).
Since \(\sigma_a(\Omega)/\Omega\) has order dividing \(2^{s+1}\), this
cocycle depends only on the dyadic cyclotomic images of \(\sigma_a,\sigma_b\).
It extends continuously to the closure of the coefficient image of \(J\).
Lemma~\ref{red:dyadic-coefficient-cocycle} therefore gives a normalized
cochain depending only on \(\sigma_a\).

\hypertarget{work-U3-4}{}Now, let \(q\equiv3\pmod4\). Keep \(H,M,t,x_0,D_a,r_a\) as above, with \hyperref[eq:unitary-u32]{\(D_a=(1-r_a)x_0\pmod{2^H}\)}. In this case,
\(\omega=\mathrm i\) and
\(\mathcal B(a,b)=(-1)^{Lk_a(Bh_b+Q_b)}\).
Write \(\theta_i(t)=\zeta_M^{u_i}\). Every relevant \(e_i=2a_i\)
has \(a_i\) odd and \(v_2(q^{e_i}-1)=H+1\), so \(u_i\bmod2=b_i\).
The determinant exponent on \(t\) is
\[
 \frac{1-q^{e_i}}{q+1}
       =(1-q)(1+q^2+\cdots+q^{2(a_i-1)})
       \equiv a_i(2-2^H)\pmod M .
\]
By \hyperref[eq:unitary-u32]{the congruence for \(D_a\)}, \(D_a\equiv0\pmod2\). Hence, the determinant twist at \(t\) has additive exponent \(e_iD_a\bmod M\).
Thus, the equation at \(t\) is
\(r_a u_i+e_iD_a\equiv
       u_{\pi_a(i)}(1-2^Hj_i(a))\pmod M\).
Put \(v_i=u_i-e_i x_0\bmod M\), well defined since \(e_i\)
is even. Applying \hyperref[eq:unitary-u32]{the congruence for \(D_a\)} gives
\(r_a v_i\equiv v_{\pi_a(i)}(1-2^Hj_i(a))\pmod M\).
The determinant and transport congruences above hold for every even \(e_i\),
since \(q^2\equiv1\pmod M\) and \(D_a\) is even.
For \(J\)-invariant integers \(z_i\) supported on even colours with \(b_i=1\),
the numbers \(v_i\) are units modulo \(M\).
Multiplying their transport equations cancels the permuted product and gives
\phantomsection\label{eq:unitary-weighted-dyadic}
\(r_a^{B_z}=(1-2^H)^{Q_z(a)}\pmod M,\quad
B_z=\sum_i z_i,\quad Q_z(a)=\sum_i z_i s_i(a).\)
Taking \(z_i=n_i b_i\) gives \(r_a^B=(1-2^H)^{Q_a}\pmod M\).

\hypertarget{work-U3-5}{}Since \(f\) is odd, \(p\equiv q\equiv-1+2^H\bmod M\). With \(Y_a=Bh_a+Q_a\bmod2\)
the last identity gives \(\ell^{Bk_a}\equiv(-1)^{Bh_a}(1-2^H)^{Y_a}\pmod M\). Modulo \(4\), this gives \(Bh_a\equiv BLk_a\bmod2\). Thus, with \(g=\bigl((-1)^L\ell\bigr)^B\), we obtain \(g^{k_a}\equiv(1-2^H)^{Y_a}\pmod M\). Since \(1-2^H\) has order two modulo \(M\),
\(g^{k_a}=(1-2^H)^{Y_a}\) determines \(Y_a\) uniquely from \(k_a\).
Hence, \(\mathcal B(a,b)=(-1)^{Lk_aY_b}\) is again inflated from the
dyadic coefficient image. Lemma~\ref{red:dyadic-coefficient-cocycle}
gives a normalized cochain depending only on \(\sigma_a\).
In these coefficient-dependent cases, pure determinant twists and
\(z_0\) have trivial coefficient image, so \(c(a)=1\) on the former and
\(c(az_0)=c(a)\).
For the earlier even-\(B\) case, \(c(a)=\omega^{Bh_a}\) has the same
normalizations because \(\omega^{2fB}=1\).
All cochains factor through a finite cyclotomic enlargement, as allowed above.
\end{proof}

Next, let \(\alpha_{\rm glob}\) be the global Jordan factor on \(J\), and \(\alpha_{\rm loc}\) the local Fourier factor. For \(d\equiv2\pmod4\), choose the cyclic and Gauss cochains \(c_{\rm cyc},c_{\rm gauss}\) and the coordinate and field cochains \(c_{\rm coord},c_{\rm field}\). Thus, \(\alpha_{\rm glob}=\alpha_{\rm loc}\) after rescaling. For \(u\), apply \hyperref[eq:unitary-ug1]{the field conjugation relation}. For \(\delta_a\), also take \hyperref[eq:unitary-ug2]{the relation for \(\delta\)}. Similarly, for \(u^{2f}\), take \hyperref[eq:unitary-ug3]{the field power relation}. For \(K_\rho\), apply \hyperref[eq:unitary-ug4]{the condition on \(K_\rho\)}. For active \(i\), the matching assigns \(\mu_i\) as the \(m_i\)-core of \(\lambda_i\). The residual label is \(\rho_0\). Lemma~\ref{lem:unitary-two-hook-transport} gives rational induction of multiplicity \(1\). By Lemma~\ref{lem:fiber-transport}, a character \(\xi\in\Irr(X)\) can change the constituent pairing \(\Omega\) in descent. Next, we choose \(\Theta\) as an invariant extension of \(\chi\otimes\psi^\vee\). Choose \(D\) from Proposition~\ref{prop:diag-triple}. For \(c=(x,a)\in\Cen_{\mathrm{SU}_n(q)\rtimes D}(\mathrm{SU}_n(q))\), require \(\Theta(x,x,a)=1\).


\subsectionanchor{uni:remaining-tori}
Let \(q=p^f\) be odd, let \(\ell\ne p\) be odd, and put
\(d=\operatorname{ord}_\ell(-q)\), \(C=\mu_{q+1}\).
Apply Proposition~\ref{uni:degree} for partitions \((\lambda_i,\mu_i)\), and Proposition~\ref{prop:unitary-torus-field-lifts} for lifts \(u,v\). Thus, \(n=Ad+r\),
\(0\le r<d\), and \(A\) counts torus blocks. A colour \(i\) of degree \(e_i\) is a \((-q)\)-orbit represented by \(\theta_i\) on
the cyclic torus \(T_{e_i}\) of order \(q^{e_i}-(-1)^{e_i}\).
Its partition is \(\lambda_i\), its residual partition is \(\mu_i\).
Given an active colour \(e_i\mid d\), we set \(m_i=d/e_i\) and
\(w_i=(|\lambda_i|-|\mu_i|)/m_i\). Thus, we find \(A=\sum_iw_i\).
Write \(\nu_i=\theta_i|_C\) and \(\theta_i(-1)=(-1)^{b_i}\).

The common stabilizer \(J\) is as in \S\ref{uni:relative}. Next, we write \(a=(\delta_a,h_a,\sigma_a)\) in determinant, field, coefficient order. Put \(\delta_a(-1)=(-1)^{t_a}\), and define \(a_\sigma\in\F_p^\times\)
by \(\sigma(\zeta_p)=\zeta_p^{a_\sigma}\). On prime-to-\(\ell\)
roots write \(k_a\) for the \(\ell\)-power exponent of \(\sigma_a\).
Choose \(B\in4\mathbb Z\) divisible by the orders \(m\) of the power actions below. Adjoin \(\mu_{\ell^B-1}\) to determine the residues of \(k_a\). Thus, the colour action is \(\sigma_a\). For each \(a\) write
\phantomsection\label{uni:remaining-shifts}
\(\theta_i^{p^{-h_a}\sigma_a}(\delta_a\circ\det_{e_i}) =\theta_{\pi_a(i)}^{(-q)^{j_i(a)}} .\)
Shifts add modulo \(e_i\) with permutation of the subscripts.
When \(e_i\) is even, we let \(s_i(a)\in\{0,1\}\) be the parity of
\(j_i(a)\). In particular, for \(z=(1,2f,1)\) the shift is \(-2\), and the operator represents \(u^{2f}=v_{\mathrm{all}}^2\).
For global and local factors \(\alpha_{\rm glob},\alpha_{\rm loc}\), we choose \(\alpha_{\rm glob}/\alpha_{\rm loc}\). For a cochain \(c\), we put \(\partial c(a,b)=c(a)\sigma_a(c(b))/c(ab)\). Rescale the global operators by \(c^{-1}\).

For a unitary source \(\rho\) and \(x\in C\), we let \(c_x\) act by \(x\) on even strings and by \(1\) on odd strings. Next, we put \(K_\rho(x)=\kappa_\rho(c_x)\), and let \(2E_\rho\) be the total dimension. For global \(\rho_g\) and residual \(\rho_0\), follow \S\ref{subsec:unitary-field-lifts} and put \(K=K_g/K_0\), \(E=E_g-E_0\).
Set \(T=\F_{q^2}^\times\), \(N(y)=y^{q+1}\), \(w(y)=y^{1-q}\)
and the multiplicative compensators \(b_a=b_{\sigma_a}\) with
\(N(b_a)=a_{\sigma_a}^{-1}\). Thus, by Lemma~\ref{lem:unitary-cyclic-factor}, \(K=K^{p^{-h_a}\sigma_a}\delta_a^{2E}\) permits cyclic normalization. Namely, if
\(\Lambda|_C=K\) and \(\Xi_a\) is defined by
\hyperref[eq:unitary-uc1]{the \(\Lambda,\Xi_a\) identity}, the raw factor is
\(\partial c_\Lambda(a,b)\sigma_a(\Xi_b(a_{\sigma_a}^{-1}))\),
where \(c_\Lambda(a)=\sigma_a(\Lambda(b_a))\). Take \hyperref[eq:unitary-uc2]{the unnormalized cyclic factor}.

\begin{lemma}\label{uni:four-gauss}
Assume \(4\mid d\). Write \(F=f\bmod2\) and
\((p/\ell)=(-1)^R\). The field-period correcting root
\(\omega=\zeta_{2^{v_2(f)+2}}\) is fixed by \(\mathcal H_\ell\).
For the contribution of the \(A\) torus blocks, we put \(n_i=m_iw_i\).
For active colours with even \(e_i\), we write \(\xi_i=\theta_i|_{\F_q^\times}\).
Next, we put \(B_0=\sum_i n_i b_i\) and \(Q_a=\sum_i n_i b_i s_i(a)\). Set
\(T_a=\sum_i n_i\,{\bf1}_{\xi_i\ne1}\,s_i(a)\).
After \(c_\Lambda,c_G\), the global torus factor \(\alpha_{\rm t,g}\) and local torus factor \(\alpha_{\rm t,loc}\) satisfy
\phantomsection\label{uni:four-bulk-sign}
\(\alpha_{\rm t,g}/\alpha_{\rm t,loc}=(-1)^{Rk_a B_0h_b+FRk_a(T_b+Q_b)} .\)
\end{lemma}
\begin{proof}
Since \(4\mid d\), \(q=(-q)^{1+d/2}\) has order \(d\) modulo
\(\ell\), as \(\gcd(d,1+d/2)=1\).
Lemma~\ref{red:field-root-normalization}, with \(m=4\), gives
\(2^{v_2(f)+2}\mid\ell-1\). Thus \(\mathcal H_\ell\) fixes
\(\omega\) and \(i\), and \(\ell\equiv1\pmod4\).
If \(2\nmid f\), the action on \(\sqrt q\) is the one on \(\sqrt p\).
The quadratic Gauss sum for \(\F_p\) has square
\((-1)^{(p-1)/2}p\), and its Galois ratio is \((\ell/p)^{k_a}\).
Since \(i\) is fixed and \(\ell\equiv1\bmod4\), reciprocity gives
\(\sigma_a(\sqrt q)/\sqrt q=(-1)^{FRk_a}\), also for even \(f\).

By \S\ref{subsec:unitary-mixed-field}, the local root ratios are \((-1)^{Rk_am_i b_i}\) on the field root and \((-1)^{FRk_am_i b_i}\) on the rotation root for even \(e_i\). Next, on each block, take the \(w_i\)-fold tensor power. The representative shifts \(j_i(b)\) give the local factor \((-1)^{Rk_a(B_0h_b+FQ_b)}\). If \(2\nmid e_i\), the ratios are \(1\). For a permutation \(\tau_{\rm blk}\) of even-dimensional blocks, \(\det(\tau_{\rm blk})=1\). The rational Specht factor is \(1\).

For the global pair, use \(K_{\mathrm t}=\prod_i\nu_i^{m_iw_i}\),
\(E_{\mathrm t}=dA/2\), and the extension \(\Lambda_{\mathrm t}=\Lambda_{\rm b}\)
of \hyperref[eq:unitary-uc4]{the torus character}.
The determinant and representative-shift calculations preceding
Lemma~\ref{lem:unitary-gauss-cochain} use only the parity of \(e_i\):
for even \(e_i\), \(\det_{e_i}(y)=w(y)^{e_i/2}\), and an odd shift
has ratio \(\theta_i(N(y)^{-1})\); for odd \(e_i\), \(m_i\) is even.
Thus \(\Xi_a\) is still given by \hyperref[eq:unitary-uc5]{the norm defect}.
For arbitrary invariant integer weights on even colours, the same
calculation uses \(K=\prod_i\nu_i^{n_i}\),
\(2E=\sum_i e_i n_i\), and \(\Lambda(y)=\prod_i\theta_i(y)^{n_i}\).

Here \(A_a=a_{\sigma_a}\), \(\tau_{\mathrm i}(a)=1\), and
\(\tau_q(a)=(-1)^{FRk_a}\). The uniform identity of
Lemma~\ref{lem:unitary-gauss-cochain} gives
\(\partial c_G(a,b)=\sigma_a(\Xi_b(A_a^{-1}))\allowbreak
(-1)^{FRk_aT_b}\), with its stated self-twist and period normalizations.
Put \(L(a,b)=(-1)^{Rk_a(B_0h_b+FQ_b)}\).
Dividing \hyperref[eq:unitary-uc3]{the raw cyclic factor} by
\(L(a,b)\partial(c_\Lambda c_G)(a,b)\) gives
\hyperref[uni:four-bulk-sign]{the asserted sign}.
\end{proof}

\begin{proposition}\label{uni:four-bulk}
The sign {\rm \hyperref[uni:four-bulk-sign]{\((-1)^{Rk_aB_0h_b+FRk_a(T_b+Q_b)}\)}}
is \(\partial\mathcal B_{\rm bulk}\) for a finite-image cochain
\(\mathcal B_{\rm bulk}\) depending only on the coefficient action \(\sigma_a\),
with \(\mathcal B_{\rm bulk}(a)=1\) if \(\sigma_a=1\).
\end{proposition}
\begin{proof}
Next, assume \(FR=1\), so \(f\) is odd. \(i\) contributes to \(T_a+Q_a\) only if \(\xi_i\ne1\) and \(\xi_i(-1)=1\). Let \(\mathcal I_{\rm ns}\) be a \(J\)-invariant set of indices \(i\) with \(\xi_i\ne\xi_i^{-1}\). Put \(S_a=\sum_{i\in\mathcal I_{\rm ns}}n_i s_i(a)\bmod2\). Thus, the permutation rule gives \(S_{ab}=S_a+S_b\pmod2\). Since \(\ell\nmid q-1\), we put \(\upsilon_a=p^{-h_a}\ell^{k_a}\in(\mathbb Z/(q-1)\mathbb Z)^\times\). If \(\upsilon_a\) fixes every \(\xi_i\), the inversion count \(N_{\rm inv}\) on each \(\pi_a\)-cycle is even, since \(\xi_i\ne\xi_i^{-1}\). Thus, \(S_a=0\). The \(p\)-power image has odd order dividing \(f\), so \(S\) is zero there. Let \(A_\ell\) be the cyclic \(\ell\)-power image modulo the \(p\)-power subgroup. Consequently, \(S\) factors through \(A_\ell\). Since \(S\) has order at most two, it depends on a finite \(2\)-power residue of \(k_a\).

For \(q\equiv1\bmod4\), let \(\xi_2\) be the quadratic character of \(\F_q^\times\). Then, the remaining \(\xi_i\) is \(\xi_2\). Since \(f\) is odd, \(p\equiv1\bmod4\). With \(H=v_2(q-1)\), we choose \(y\in T\) of order \(2^{H+1}\). Choose a generator \(t\) of \(T\), and write \(\theta_i(t)=\zeta_{q^2-1}^{u_i}\). Since \(\theta_i|_{\F_q^\times}=\xi_2\), \(u_i\equiv(q-1)/2\pmod{q-1}\) and \(v_2(u_i)=H-1\). Thus, \(\theta_i(y)^2=-1\), and \(\theta_i(y)^p=\theta_i(y)^\ell=\theta_i(y)\). For odd \(j_i(a)\), \(\theta_i(y)^{(-q)^{j_i(a)}}=\theta_i(y)^{-1}\). Also, \(w(y)=-1\). Apply \hyperref[uni:remaining-shifts]{the character-shift identity} at \(y\), with weights \(n_i\). Since \(n_i e_i/2=(d/2)w_i\) is even, the determinant factors are \(1\). Put \(\mathcal I_2=\{i:\xi_i=\xi_2\}\). On \(\mathcal I_2\), the remaining factor is \((-1)^{\sum_{i\in\mathcal I_2} n_i s_i(a)}\). Since \(\pi_a\) permutes \(\mathcal I_2\), \(\sum_{i\in\mathcal I_2}n_i s_i(a)\equiv0\pmod2\). The \(T+Q\) sign is a coboundary. For \(FR=0\), the sign is \(1\).
For the field sign \(Rk_a B_0h_b\), it remains to consider \(R=1\)
and \(B_0\) odd. For \(q\equiv3\bmod4\), choose \(\iota\in T\) with \(\iota^2=-1\). Thus, on even colours \(i\), we apply \hyperref[uni:remaining-shifts]{the shift identity} at \(\iota\). Then, \(-q\equiv1\bmod4\), \(\ell\equiv1\bmod4\), and \(p\equiv-1\bmod4\). The determinant exponent is \(\sum_{e_i\ {\rm even}}n_i e_i/2=(d/2)\sum_{e_i\ {\rm even}}w_i\in2\mathbb Z\). Thus, field transport gives \((-1)^{B_0 h_b}=1\).

Suppose \(q\equiv1\bmod4\). Put \(H=v_2(q-1)\), \(M=2^{H+D}\), and \(\mathcal I_*=\{i:n_i\equiv b_i\equiv1\pmod2\}\). The \(J\)-invariant set \(\mathcal I_*\) has odd cardinality. Given \(i\in\mathcal I_*\), \(v_2(e_i)=D\) and \(v_2(q^{e_i}-1)=H+D\). In \(\mu_M\), we choose \(t_M\) of order \(M\), and write \(\theta_i(t_M)=\zeta_M^{u_i^*}\). Since \(\theta_i(-1)=-1\), \(u_i^*\) is a unit modulo \(M\). A determinant twist adds \(\epsilon_{a,i}M/2\), with \(\epsilon_{a,i}\in\{0,1\}\), since \(v_2(q+1)=1\). If \(2\nmid u\), \(u+\epsilon_{a,i}M/2\equiv u(1+M/2)^{\epsilon_{a,i}}\pmod M\). \(q^{2^{D-1}}\equiv1+M/2\pmod M\), by squaring \(q^{2^j}\) for \(0\le j<D-1\), starting from \(v_2(q-1)=H\ge2\). Since \(D\ge2\), \(1+M/2\in\langle-q\rangle\pmod M\).

Put \(U=(\mathbb Z/M)^\times/\langle-q\rangle\). Given \(i\in\mathcal I_*\), the equation gives \([p]^{-h_a}[\ell]^{k_a}[u_i^*]=[u_{\pi_a(i)}^*]\) in \(U\). Since \(\pi_a\) permutes \(\mathcal I_*\), \(([p]^{-h_a}[\ell]^{k_a})^{|\mathcal I_*|}=1\). Odd powers are injective on the \(2\)-group \(U\), so \([p]^{h_a}=[\ell]^{k_a}\). If \((-q)^j\equiv-1\pmod M\), reduction modulo \(4\) makes \(j\) odd and gives \(q^j\equiv1\pmod M\). But \(q\) has order \(2^D\) modulo \(M\), so \([-1]\ne1\) in \(U\). Since \([p]^f=[q]=[-1]\), \([p]\) has even order. Consequently, \(h_a\bmod2\) is uniquely determined by \(k_a\).
The field sign and the \(T+Q\) sign therefore depend only on the dyadic
coefficient image. Their product is a normalized cocycle, so
Lemma~\ref{red:dyadic-coefficient-cocycle} gives \(\mathcal B_{\rm bulk}\)
with the stated normalization.
\end{proof}

\begin{proposition}\label{uni:four-remainder}
If \(4\mid d\), a cochain \(c\) on \(J\) satisfies
\(\mathcal A_{\rm o}=\partial c .\)
The coboundary comparison has field period \(2f\).
\end{proposition}
\begin{proof}
The wavefront parts in column position \(j\) on the two sides are
\(d_j=\sum_i e_i\lambda_{i,j}^{\mathsf t}\) and
\(d_j^0=\sum_i e_i\mu_{i,j}^{\mathsf t}\). If \(d_j,d_j^0\) are even for every \(j\), \(K=K_{\mathrm{t}}\) and \(E=E_{\mathrm{t}}\) by \hyperref[eq:unitary-uc9]{the formulas for \(K,E\)}. Proposition~\ref{uni:four-bulk} suffices for \(d_j,d_j^0\). Otherwise, choose \(j_0\) with \(d_{j_0}\) or \(d_{j_0}^0\) odd. By \hyperref[uni:remaining-shifts]{the character-shift identity}, \(b_{\pi_a(i)}=b_i+e_i t_a\bmod2\). If \(t_a=1\), each \(\pi_a\)-cycle \(\mathcal O\) with odd \(e_i\) has even length. On \(\mathcal O\), the partitions \(\lambda_i,\mu_i\) are constant. Hence, \(d_{j_0}\equiv d_{j_0}^0\equiv0\pmod2\), contrary to the choice of \(j_0\). Thus, \(t_a=0\) for every \(a\in J\).

If \(q\equiv1\bmod4\), \(v_2(q+1)=1\), so \(|\delta_a|\) is odd for \(a\in J\). If \(q\equiv3\bmod4\), we have \hyperref[eq:unitary-u34]{the identity \(\partial c_B=\tau\)} for the original odd column \(j_0\). The cochain \(c_B\) is valid for every even \(d\). Next, for a \(J\)-orbit \(\mathcal I_{\rm rem}\), choose partitions \(\lambda_i^-\) with common domino \(\lambda_i/\lambda_i^-=H\), for \(i\in\mathcal I_{\rm rem}\). Apply the same construction to \(\mu_i\). Put \(l=\sum_{i\in\mathcal I_{\rm rem}}e_i\). Moreover, Lemma~\ref{lem:unitary-two-hook-transport} gives ordinary and semilinear \(J\)-transports for the regular character \(\chi_{\rm reg}\in\Irr(\mathrm{GL}_l(q^2))\). On the corresponding Levi \(L\), the chosen constituent has multiplicity \(1\). Consequently, the comparison has field period \(2f\).

For \(\lambda_i\mapsto\lambda_i^-\) on \(\mathcal I_{\rm rem}\), the central-character quotient is \(\prod_{i\in\mathcal I_{\rm rem}}\nu_i^2\), and the half-dimension changes by \(\sum_{i\in\mathcal I_{\rm rem}}e_i\). On selected even colours \(i\), take weight \(2\). Similarly, on selected odd colours \(i\), take \(\nu_i\circ w\) in cyclic and Gauss normalization. Thus, \(T_a\equiv0\pmod2\), the central sign is \(1\), and both comparisons have period root \(\omega\). The central factor on \(J\) is a coboundary. Thus, the factor \(\mathcal A_{\rm o}'\) satisfies \([\mathcal A_{\rm o}']=[\mathcal A_{\rm o}]\). Iterate to the two \(2\)-cores. For active \(i\) with odd \(e_i\), \(2\mid m_i=d/e_i\). A bead moved by \(m_i\) remains on its runner, so \(\operatorname{core}_2(\lambda_i)=\operatorname{core}_2(\mu_i)\). For inactive \(i\), \(\lambda_i=\mu_i\). Let \(t_i,t_i^0\) be the staircase heights of the \(2\)-cores of \(\lambda_i,\mu_i\). Thus, \(t_i=t_i^0\) for odd \(e_i\). Put \((x)_+=\max(x,0)\). Both reduced wave fronts set \(\mathcal I=\{j:\sum_{e_i\ {\rm odd}}e_i(t_i+1-j)_+\equiv1\pmod2\}\) for odd positions. The parity of \(D_\rho\) counts pairs \(r<s\) with \(d_r\) even and \(d_s\) odd. Thus, \(D_\rho\equiv D_{\rho_0}\pmod2\). Now, \hyperref[eq:unitary-uc9]{the formulas for \(K,E\)} give
\(a_i=\sum_{j\in\mathcal I}
       \bigl((t_i^0+1-j)_+-(t_i+1-j)_+\bigr)\),
\(K_{\mathrm{o}}=\prod_{e_i\ {\mathrm{even}}}\nu_i^{a_i}\), and
\(E_{\mathrm{o}}=\tfrac12\sum_{e_i\ {\mathrm{even}}}e_i a_i\).
Given \(g\in J\), \(a_{\pi_g(i)}=a_i\). The local rotation factor for \(\mathcal A_{\rm o}\) is \(1\). After normalization, Lemma~\ref{uni:four-gauss} leaves \((-1)^{FR k_aT_b}\), with \(T_b=\sum_i a_i{\bf1}_{\xi_i\ne1}s_i(b)\). If \(FR=0\), this sign is \(1\). If \(FR=1\), let \(\mathcal A_{\rm ns}\) be the contribution from \(\xi_i\ne\xi_i^{-1}\). By Proposition~\ref{uni:four-bulk}, \(\mathcal A_{\rm ns}\) is a coboundary. For \(\xi_2\) quadratic on \(\F_q^\times\) and \(q\equiv1\bmod4\), \(\sum_{i:\xi_i=\xi_2}a_i s_i(a)\equiv0\pmod2\), since \(\delta_a(-1)=1\).

For quadratic \(\xi_i\) at \(q\equiv3\bmod4\), use the original odd
column \(j_0\), with \(H=v_2(q+1)\) and \(M=2^{H+1}\).
Put \(\mathcal I_{\rm quad}=\{i:\xi_i=\xi_2\}\),
\(B_*=\sum_{i\in\mathcal I_{\rm quad}}a_i\), and
\(T_{*,a}=\sum_{i\in\mathcal I_{\rm quad}}a_i s_i(a)\).
These colours have \(\theta_i(-1)=-1\), and their weights \(a_i\) are \(J\)-invariant.
Apply \hyperref[eq:unitary-weighted-dyadic]{the weighted transport congruence}
with \(z_i=a_i\) on \(\mathcal I_{\rm quad}\), zero elsewhere:
\(r_a^{B_*}=(1-2^H)^{T_{*,a}}\pmod M\).
Here \(\ell\equiv1\pmod4\), so reduction modulo \(4\) gives
\(B_*h_a\equiv0\pmod2\). Since \(p^2\equiv1\pmod M\), this becomes
\(\ell^{B_*k_a}=(1-2^H)^{T_{*,a}}\pmod M\).
Thus, \(T_{*,a}\bmod2\) depends only on the dyadic coefficient image.
The remaining cocycle \((-1)^{FRk_aT_{*,b}}\) is therefore split by
Lemma~\ref{red:dyadic-coefficient-cocycle}, with a cochain depending only on
\(\sigma_a\). Its value at \(u^{2f}\) is \(1\), so the field period is preserved.
\end{proof}

\begin{proposition}\label{uni:odd-wreath-factor}
Suppose \(d\) is odd. On \(A\) torus blocks of dimension \(d\),
we set \(N_A=\binom A2\) and \(L=(\ell-1)/2\bmod2\).
Given a base colour \(i\), we let \(V_i\) be the base module, of multiplicity \(A_i\), and write \(\theta_i(-1)=(-1)^{b_i}\). Next, we let \(\lambda\) be the quotient partition. On \(V_i^{\otimes A_i}\), we choose \(\mathsf P\), the permutation extension, with Specht character \([\lambda]\otimes\operatorname{sgn}^{b_i}\). The labels \((\lambda,b_i)\) are determinant-equivariant. Let \(V\) be wreath-induced, with local factor \(\alpha_{\rm loc}\). Then,
\phantomsection\label{uni:odd-wreath-sign}
\(\alpha_{\rm loc}(a,b)=(-1)^{N_A L k_a t_b}.\)
The field-period matrix represents \(v_{\mathrm{all}}^2\).
\end{proposition}
\begin{proof}
All active \(e_i,m_i\) are odd. Hence, the signed norm \(N_{d/e_i}:T_d\to T_{e_i}\) gives \((\theta_i\circ N_{d/e_i})(-1)=\theta_i(-1)=(-1)^{b_i}\). Let \(\delta(-1)=(-1)^t\). Thus, the twist \(\delta\) changes \(b_i\) to \(b_i+t\bmod2\). For a transposition \(s\) of two \(d\)-blocks, \(\delta(\det s)=(-1)^t\), and the local rotation \(v\) satisfies \(\det(v)=1\). Thus, \(\delta\) changes the Specht sign and fixes \(j\), the rotation-extension index. If \(b_i=1\), the ordinary label is \(\lambda'\), with \([\lambda'](1)=[\lambda](1)\) and equal hook multisets.

Next, let \(\mathfrak X\) be the colour assignments of \(\{0,\ldots,A-1\}\) with fixed multiplicities. Given \(F\in\mathfrak X\), we put \(b_r=b_{F(r)}\) and \(A_i=|F^{-1}(i)|\). Next, on the summand \(V_F\), we put \(\widetilde s_r=(-1)^{b_rb_{r+1}}\tau_r\), where \(\tau_r\) is the adjacent tensor flip. Given \(\pi\in S_A\), we put \(\operatorname{Inv}(\pi)=\{(r,s):r<s,\ \pi(r)>\pi(s)\}\). Thus, we obtain the sign \(\epsilon_\pi(\mathbf b)=\prod_{(r,s)\in\operatorname{Inv}(\pi)}(-1)^{b_rb_s}\). The operators satisfy \(\widetilde s_r^2=1\), the braid relations, and \(\widetilde s_r\widetilde s_s=\widetilde s_s\widetilde s_r\) for \(|r-s|>1\). Thus, \(S_A\) acts on \(\bigoplus_{F\in\mathfrak X}V_F\). On the equal-colour Young subgroup \(S_{A_i}\), the sign is \(\operatorname{sgn}^{b_i}\). The rational Specht operators \(P_\pi\) satisfy \(P_\pi P_\sigma=P_{\pi\sigma}\).

If \(\mathbf b=(b_0,\ldots,b_{A-1})\), put \(S(\mathbf b)=\sum_{r=0}^{A-1}r b_r\bmod2\). Let \(D_\delta\) be ordinary base transport. Then, on \(V_F\), put \(\widetilde D_\delta=i^{N_A t}(-1)^{t S(\mathbf b)}D_\delta\). Thus, an adjacent swap changes \(S(\mathbf b)\) by \(b_r+b_{r+1}\pmod2\). For \(t\in\{0,1\}\), \((b_r+t)(b_{r+1}+t)-b_rb_{r+1}\equiv t(b_r+b_{r+1}+1)\pmod2\). The extra \(t\) accounts for \(\delta(\det s_r)=(-1)^t\). Thus, \(\widetilde D_\delta\) satisfies the twist relation on every \(\widetilde s_r\), including swaps of colours \(i\ne j\). For bits \(t,t'\), \(S(\mathbf b+t'\mathbf1)-S(\mathbf b)=N_A t'\pmod2\). The two signs are \((-1)^{N_A tt'}\) and \(i^{N_A(t+t'-(t+t'\bmod2))}=(-1)^{N_A tt'}\). Hence, \(\widetilde D_\delta\widetilde D_{\delta'}=\widetilde D_{\delta\delta'}\).

The field fixes the bits \(b_i\). For odd \(d\), Proposition~\ref{prop:unitary-torus-field-lifts} and the Fourier construction have \(\eta_{\mathrm{loc}},\kappa\in\mu_{\ell-1}\), with \(\eta_{\mathrm{loc}}^f=\kappa\). Given \(a\in J\), \(\sigma_a(\eta_{\mathrm{loc}})=\eta_{\mathrm{loc}}\) and \(\sigma_a(\kappa)=\kappa\). Permutation and Specht matrices lie in \(\mathbb Q\). The coefficient scalar for \(\delta_b\) is \((\sigma_a(i)/i)^{N_At_b}=(-1)^{N_A Lk_at_b}\). Thus, the local factor is \hyperref[uni:odd-wreath-sign]{\((-1)^{N_A L k_a t_b}\)}. Fourier rotation relies on \(P_{e_i}^{e_i}=1\), and the power relations \(u^{2f}=v^2\), \(v=u^{f(d+1)}\) hold on each base space. Let \(U_{\rm blk},V_{\rm blk}\) be tensor products of matrices for \(u,v\), and let \(\widetilde P_\pi\) be the block permutation operator. Then, \(\widetilde P_\pi U_{\rm blk}\widetilde P_\pi^{-1}=U_{\rm blk}\) and \(\widetilde P_\pi V_{\rm blk}\widetilde P_\pi^{-1}=V_{\rm blk}\). Hence, \(u^{2f}\) acts by \(v_{\mathrm{all}}^2\). Tensor \(V\) with the residual source \(V_{\rho_0}\).
\end{proof}

\begin{proposition}\label{uni:odd-global-local-factor}
Let \(d\) be odd and \((\rho_g,\rho_0)\) a matched pair. Next, we put
\(K=K_g/K_0\) and \(K(-1)=(-1)^\epsilon\).
 Let \(\alpha_{\rm gr}\) be the corrected factor for \((\rho_g,\rho_0)\). For \(q\equiv1\bmod4\), \(\alpha_{\rm gr}(a,b)\) equals {\rm \hyperref[uni:odd-wreath-sign]{\((-1)^{N_A L k_a t_b}\)}}. For \(q\equiv3\bmod4\), we have that the quotient of \(\alpha_{\rm gr}(a,b)\) by {\rm \hyperref[uni:odd-wreath-sign]{\((-1)^{N_A L k_a t_b}\)}} is \(\partial\mathcal{B}_{\epsilon L}(a,b)\).
\end{proposition}
\begin{proof}
First, \(\operatorname{ord}_\ell(q)=2d\). Since \(\operatorname{ord}_\ell(-q)=d\) is odd, \((-q/\ell)=1\). Thus, \((q/\ell)=(-1)^L\) and \(FR=L\bmod2\). If \(s=v_2(f)\), \(v_2(\operatorname{ord}_\ell(p))=s+1\). Put \(P_0=(p-1)/2\bmod2\). Equivalently, the condition \((p/\ell)=-1\) is equivalent to \(v_2(\operatorname{ord}_\ell(p))=v_2(\ell-1)\). If \(\omega=\zeta_{2^{s+2}}\), \(\sigma_a(\omega)/\omega=(-1)^{Rk_a}\) and \((\ell/p)=(-1)^{R+P_0L}\). For the Jordan model of \(\rho\), \(A_{u_J}^{2f}=K_\rho(-1)^{-1}R_\rho(c_{-1})\). Put \(\widehat A_{u_J}=\omega^{\epsilon_\rho}A_{u_J}\), where \(K_\rho(-1)=(-1)^{\epsilon_\rho}\). Since \(\omega^{2f}=-1\), \(\widehat A_{u_J}^{2f}=R_\rho(c_{-1})\). For \(\rho_g,\rho_0\), the correction contributes \((-1)^{R\epsilon k_a h_b}\).

For the remaining factors, put \(b_a=b_0^{k_a}\). If \(q\equiv3\bmod4\), \(P_0=F=1\), \(R=L\), and \((\ell/p)=1\). If \(q\equiv1\bmod4\) and \(R=0\), \(L=0\) and \((\ell/p)=1\). In either case choose \(b_0\in\F_p^\times\) with \(b_0^2=(\ell\bmod p)^{-1}\). Then, \(N(b_a)=a_{\sigma_a}^{-1}\), \(b_a^{p^{h_b}-1}=1\), and \(w(b_a)=1\). For \(q\equiv1\bmod4\), \(R=1\), \(P_0F=0\) and \(L=F\). Put \(\eta_{\rm ns}=(-1)^F(\ell\bmod p)^{-1}\in\F_p^\times\). Its quadratic character is \((\eta_{\rm ns}/p)=(-1)^{P_0F+R+P_0L}=-1\). In \(\F_{p^2}^\times\), we choose \(b_0\) with \(b_0^2=\eta_{\rm ns}\). Then, \(b_0^p=-b_0\), \(b_0^q=(-1)^F b_0\), and \(N(b_a)=a_{\sigma_a}^{-1}\). \(b_a^{p^{h_b}-1}=(-1)^{k_a h_b}\) and \(w(b_a)=(-1)^{Fk_a}\). The finite coefficient quotient records \(k_a\bmod|b_0|\).

Given \(a\in J\), \((E+N_A)t_a\equiv0\pmod2\). Indeed, if \(t_a=1\), each \(\pi_a\)-cycle \(\mathcal O\) with odd \(e_i\) satisfies \(|\mathcal O|\in2\mathbb Z\), by Proposition~\ref{uni:four-remainder}. Thus, \(d_j,d_j^0\in2\mathbb Z\) for every \(j\), and \(n,r\in2\mathbb Z\). Hence, \(E=(n-r)/2=dA/2\). Since \(d\) is odd, \(A\) is even and \(E\equiv A/2\equiv N_A\bmod2\). If \(t_a=0\), the relation is immediate.
For \(q\equiv1\bmod4,\ R=0\), \hyperref[eq:unitary-uc2]{the unnormalized cyclic factor} \(\alpha_{\rm cyc}\) and field correction \(\alpha_{\rm f}\) both equal \(1\). \hyperref[uni:odd-wreath-sign]{\((-1)^{N_A L k_a t_b}\)} equals \(1\). For \(q\equiv1\bmod4,\ R=1\), \hyperref[eq:unitary-uc2]{the unnormalized cyclic factor} equals \((-1)^{\epsilon k_a h_b+EF k_a t_b}\) after substituting \(b_a\). In particular, \(b_a^{2E(p^{h_b}-1)}=1\). The field correction \((-1)^{R\epsilon k_a h_b}\) cancels \((-1)^{\epsilon k_a h_b}\). Since \(L=F\) and \((E+N_A)t_b=0\bmod2\), \((-1)^{EF k_a t_b}\) equals \hyperref[uni:odd-wreath-sign]{\((-1)^{N_A L k_a t_b}\)}.

Finally, we let \(q\equiv3\bmod4\). Since \(b_a^{p^{h_b}-1}=w(b_a)=1\), the raw cyclic factor \(A_{K,E}(a,b)\) is \(1\). Thus, we obtain the quotient \((-1)^{Lk_a(\epsilon h_b+N_A t_b)}\). In \(C\), we choose \(\iota\) with \(\iota^2=-1\). Evaluate \(K=K^{p^{-h_b}\sigma_b}\delta_b^{2E}\) at \(\iota\). Then, \(K(\iota)^2=(-1)^\epsilon\), \(p^{-h_b}\equiv(-1)^{h_b}\pmod4\), and \(\ell^{k_b}\equiv(-1)^{Lk_b}\pmod4\). Consequently, \(\epsilon(h_b+Lk_b)+Et_b\equiv0\pmod2\). Since \((E+N_A)t_b\equiv0\pmod2\), \(\epsilon h_b+N_A t_b\equiv\epsilon Lk_b\pmod2\). Hence, \((-1)^{\epsilon Lk_a k_b}=\partial\mathcal{B}_{\epsilon L}(a,b)\).
\end{proof}

\begin{corollary}\label{uni:remaining-torus-scope}
For odd \(q\) and each generic pair \((\rho,\tau)\) in {\rm Proposition~\ref{uni:degree}}, we let \(J\) be the joint stabilizer. Let \(\alpha_g,\alpha_l\) be Jordan and Fourier factors on \(J\), with residual unitary factor in \(\alpha_l\).
For \(z=(1,2f,1)\), there is a cochain \(c\) on \(J\) with
\(\alpha_g/\alpha_l=\partial c\), \(c(z)=1\) and
\(c(az)=c(a)\) for \(a\in J\).
\end{corollary}
\begin{proof}
For \(d\equiv2\bmod4\), \hyperref[eq:unitary-uc3]{the cyclic-factor identity} and \hyperref[eq:unitary-uc8]{the \(c_G\) identity} give \(c_{\rm tor}=c_{\Lambda_{\rm b}}c_G\). The full torus-block quotient is \(\partial c_{\rm tor}\). If \(d_j(\rho),d_j(\rho_0)\) are even for every \(j\), put \(c_{\rm even}(a)=\omega^{\Delta h_a}\). By \hyperref[eq:unitary-uc9]{the formulas for \(K,E\)}, \(\Delta\in2\mathbb Z\). Thus, \(\omega^{2f\Delta}=1\), and \(c_{\rm even}(z)=1\), \(c_{\rm even}(az)=c_{\rm even}(a)\). Otherwise, keep \(J\) for the original pair \((\rho,\tau)\). For each \(J\)-orbit, Lemma~\ref{lem:unitary-two-hook-transport} compares factor classes on \(J\) with multiplicity \(1\). The coordinate cochain \(c_{\rm coord}\) has the period \(2f\). If the wave front \(\mathbf d_{\rm int}\) has only even parts, \(c_{\rm coord}\) remains valid at that step. Write \(c_{{\rm g},j}\) and \(c_{0,k}\) for global and residual cochains. Put \(c_{\rm chain}=(\prod_j c_{{\rm g},j})(\prod_k c_{0,k}^{-1})\). Thus, the endpoint factor is \hyperref[eq:unitary-hs2]{\(\mathcal B\)}, a coboundary by Proposition~\ref{prop:unitary-two-hook-scalar}.

If \(4\mid d\), take \(c_\Lambda c_G\). By Propositions~\ref{uni:four-bulk} and \ref{uni:four-remainder}, take \(\mathcal B_{\rm bulk}\), with coordinate and multiplicity-one cochains \(c_{\rm coord},c_{\rm mult}\) for two-hook comparison. If \(2\nmid d\), \textup{Proposition~\ref{uni:odd-global-local-factor}} gives the comparison. Let \(c_{\rm bin}\) and \(c_{\rm comp}\) be binomial and compensator cochains. Given \(a\in J\), both depend only on \(\sigma_a\). In particular, for \(\sigma_a=1\), \(c_{\rm bin}(a)=c_{\rm comp}(a)=1\). For \(z=(1,2f,1)\) and even \(e_i\), \(j_i(az)=j_i(a)-2\pmod{e_i}\), so \(s_i(az)=s_i(a)\). Hence, \(c_G(z)=1\) and \(c_G(az)=c_G(a)\). Given a pure determinant self-twist \(a\), a colour cycle \(\mathcal O\) contributes alternating \(r(\xi)\) and \(r(\xi)^{-1}\). If the inversion count \(N_{\rm inv}(\mathcal O)\) is odd, \(\xi=\xi^{-1}\) and \(r(\xi)=1\). Thus, \(c_G(a)=1\). The coordinate cochains of \S\ref{subsec:unitary-gauss} have period \(2f\). The multiplicity-one restriction \(\varphi_{\rm mult}\) has the same ordinary matrix for \(v_{\mathrm{all}}^2\). Thus, the product satisfies \(c(z)=1\) and \(c(az)=c(a)\).
Given \(h_a+h_b=h_0+2fk\) with \(0\le h_0<2f\), the local carry is \(\tau(v_{\mathrm{all}}^2)^k\). Thus, after the chosen lift change, \(\rho(v_{\mathrm{all}}^2)^k\) is the global carry. 
\end{proof}


\subsectionanchor{subsec:unitary-char-two}

Let \(q=2^f\), let \(\ell\) be odd and set \(d=\operatorname{ord}_\ell(-q)\). With \(G=\mathrm{GU}_n(q)\), we put \(C=\mu_{q+1}\). Next, we let \(\phi\) be entrywise squaring over \(\F_{q^2}\). Keep \(\phi^{2f}=1\) on \(G\). However, the field period on \(H\le G\) or a representation \(V\) may be smaller than \(2f\). Let \(\delta\in\Irr(C)\), \(\sigma\in\mathcal H_\ell\), and \(h\in\mathbb Z\). Put \(a=(\delta,\phi^h,\sigma)\) with determinant twist \(\delta\circ\det\). Let \(J_\chi\) stabilize \(\chi\in\Irr(G)\) under the joint action. Over \(E=\mathbb Q^{\rm ab}\), we let \(P_a\) be a \(\sigma_a\)-semilinear intertwiner for \(a\in J_\chi\). Then, we define \(\alpha(a,b)\in E^\times\) by \(P_aP_b=\alpha(a,b)P_{ab}\). The mixed factor class is \([\alpha]\). Thus, we find \(\alpha(a,b)\alpha(ab,c)=\sigma_a(\alpha(b,c))\alpha(a,bc)\).

Let \(F\) be the unitary Frobenius on \(\mathfrak g=\mathfrak{gl}_n(\overline{\F}_2)\). Fix the grading \(\mathfrak g=\bigoplus_j\mathfrak g(j)\) for the wave-front partition \(\omega\). Next, we choose \(J\in\mathfrak g(-2)\) with Jordan-string coefficients \(1\). Give the Hermitian Gram matrix \(H\) antidiagonal entries \(1\). Put \(U_j=\{u\in G:u-1\in\bigoplus_{k\ge j}\mathfrak g(k)\}\). Given \(\beta\in\F_{q^2}\) with \(\beta+\beta^q=1\), the Springer map is \(\mathcal S(u)=(u-1)(\beta u+\beta^q)^{-1}\). Given \(u\in U_2\), \(\mathcal S(u)_2=(u-1)_2\), since \(\beta+\beta^q=1\). Put \(\theta(u)=(-1)^{\operatorname{Tr}_{q/2}(\operatorname{tr}(J(u-1)_2))}\). Thus, \(\theta(\phi(u))=\theta(u)\) and \(\sigma(\theta(u))=\theta(u)\). Given \(X,Y\in\mathfrak g(1)^F\), the commutator form \(B(X,Y)=\operatorname{Tr}_{q/2}(\operatorname{tr}(J[X,Y]))\) is nondegenerate \citebyparen[pp.~81--83]{FeitMS}. For \(\omega\), the generalized Gelfand--Graev character is \(\Gamma_\omega\). Thus, the comparison requires \(\langle\Gamma_\omega,\chi\rangle_G=1\) for the ambient character \(\chi\).

\begin{lemma}[Quadratic quotient of the unitary source]
\label{uni:char-two-quotient}
Given \(a\ge1\), we let \(E_a\) consist of \((x_1,\ldots,x_a,z)\in\F_{q^2}^{\,a+1}\) with \(z+z^q=x_1^{q+1}\), modulo translation of \(z\) by \(\ker(\operatorname{Tr}_{q/2}:\F_q\to\F_2)\). Put \(t(b)=b+b^q\), \(\mathbf x=(x_1,\ldots,x_a)\), and \(\mathbf y=(y_1,\ldots,y_a)\). Then, the multiplication is
\((\mathbf x,z)(\mathbf y,z')=(\mathbf x+\mathbf y,z+z'+x_1y_1^q+\sum_{j=1}^{a-1}t(x_{j+1}y_j)).\)
Let \(\omega=(w_1,w_2,\ldots)\) be decreasing. Next, we put \(\mathcal P_\omega=\{(i,j):i<j,\ w_j>0,\ w_i\not\equiv w_j\pmod2\}\) and \(a_{ij}=\min(w_i,w_j)\). For \(\mathfrak g(1)^F\ne0\), \(U_1/\ker\theta\) is the central product of \(E_{a_{ij}}\) for \((i,j)\in\mathcal P_\omega\), with entrywise squaring. Let \(\eta_1\) be the faithful irreducible character of \(E_1\). Put \(b=[\alpha_{\eta_1}]\) for the mixed factor class on \(\langle\phi\rangle\times\mathcal H_\ell\). Thus, the source class is \(b^{\epsilon(\omega)}\), where \(b^2=1\) and \(\epsilon(\omega)=\sum_{i<j}(1-(w_i\bmod2))(w_j\bmod2)\pmod2\). If \(\mathfrak g(1)^F=0\), the source class is \(1\).
\end{lemma}
\begin{proof}
Write \(u=1+X+Y\) modulo degree three, with \(X\in\mathfrak g(1)\) and \(Y\in\mathfrak g(2)\). Thus, unitarity gives \(X^*=X\) and \(Y+Y^*=X^2\). For a Jordan string \(s\), let \(Y_s(t)\) be the entry of \(Y\) from weight \(t\) to \(t+2\). If either weight is absent, put \(Y_s(t)=0\). Define \(z(Y)=\sum_s Y_s(-1)+\sum_s\sum_{t\ge0}\bigl(Y_s(t)+Y_s(t)^q\bigr)\). When \(X=0\), \(Y_s(-t-2)=Y_s(t)^q\), so \(z(Y)=\operatorname{tr}(JY)\). Given \(v\in\ker\theta\), \(z((uv-1)_2)-z((u-1)_2)\in\ker\operatorname{Tr}_{q/2}\).

Choose \((i,j)\in\mathcal P_\omega\), and put \(a=\min(w_i,w_j)\). Next, we restrict \(X\) to the strings \(s_i,s_j\). If \(0\le t<a\), let \(x_{t+1}\) be the entry from weight \(t\) to \(t+1\). The entry from \(-t-1\) to \(-t\) is \(x_{t+1}^q\). These entries give \(X\) on \(s_i,s_j\). The middle-weight part of \(Y+Y^*\) gives \(z(Y)+z(Y)^q=x_1^{q+1}\). Let \(u'=1+X'+Y'\) modulo degree three. Next, give \(X'\) coordinates \(y_j\). The degree-two part of \(uu'\) is \(Y+Y'+XX'\). The path from \(-1\) to \(1\) contributes \(x_1y_1^q\) to \(z(XX')\). If \(0\le t<a-1\), the path from \(t\) to \(t+2\) contributes \(x_{t+2}y_{t+1}+(x_{t+2}y_{t+1})^q\). Thus, multiplication gives the law of \(E_a\). The Springer map makes \(\pi_1:U_1/\ker\theta\to\mathfrak g(1)^F\), \(u\ker\theta\mapsto(u-1)_1\), surjective. \(\ker\pi_1=U_2/\ker\theta\cong C_2\), detected by \(z(Y)\) modulo \(\ker\operatorname{Tr}_{q/2}\). Let \(W_{ij}\le\mathfrak g(1)^F\) be the coordinates on \(s_i,s_j\), and put \(P_{ij}=\pi_1^{-1}(W_{ij})\). Then, \(u\ker\theta\mapsto(x_1,\ldots,x_a,z(Y)+\ker\operatorname{Tr}_{q/2})\) gives \(P_{ij}\simeq E_a\).
The spaces \(W_{ij}\) form a direct sum. For distinct \((i,j),(k,l)\in\mathcal P_\omega\), we choose \(X\in W_{ij}\) and \(X'\in W_{kl}\). Then, \(\operatorname{tr}(JXX')=\operatorname{tr}(JX'X)=0\), so \(\operatorname{tr}(J[X,X'])=0\). Put \(Z_0=U_2/\ker\theta\). Then, \([P_{ij},P_{kl}]=1\) and \(P_{ij}\cap P_{kl}=Z_0\). The subgroups \(P_{ij}\) generate \(U_1/\ker\theta\), with common center \(Z_0\). \(\phi(P_{ij})=P_{ij}\), with \(\phi(x_t)=x_t^2\) and \(\phi(z)=z^2\).

The group \(E_a\) has order \(2q^{2a}\). Next, choose \(Z(E_a)\simeq\F_2\). The square of \((\mathbf x,z)\in E_a\) is
\(Q_a(\mathbf x)=\operatorname{Tr}_{q/2}(x_1^{q+1})+ \operatorname{Tr}_{q^2/2}\Big(\sum_{j=1}^{a-1}x_{j+1}x_j\Big).\)
Next, we put \(Q_0=0\) on the zero space, and set
\(B_a(\mathbf x,\mathbf y)=Q_a(\mathbf x+\mathbf y)-Q_a(\mathbf x)-Q_a(\mathbf y)\).
If \(a=1\), \(B_1\) is nondegenerate. Given \(a\ge2\), let
\(e_a=(0,\ldots,0,1)\) and \(W_a=\F_{q^2}e_a\). Then,
\(B_a(te_a,\mathbf y)=\operatorname{Tr}_{q^2/2}(t y_{a-1})\).
\(W_a^\perp=\{\mathbf y:y_{a-1}=0\}\), and \(Q_a\)
induces \(Q_{a-2}\) on \(W_a^\perp/W_a\). Thus, \(B_a\) is
nondegenerate and \(E_a\) is extraspecial. By \citeby[(4)]{SinSorciExtraspecial}, the nonlinear character \(\eta_a\) has \(\eta_a(1)=q^a\) and \(\eta_a(g)=0\) for \(g\notin Z(E_a)\).
With \(E_0=C_2\), let \(\eta_0\) be the nontrivial character of \(E_0\).

Given \(a\ge2\), we put
\(A_a=\{(0,\ldots,0,x_a,0):x_a\in\F_{q^2}\}\).
Then, \(|A_a|=q^2\), \(A_a\cap Z(E_a)=1\), and
\(\phi(A_a)=A_a\). \(\Cen_{E_a}(A_a)\) consists of
the elements with \(x_{a-1}=0\). Projection gives
\(\Cen_{E_a}(A_a)/A_a=E_{a-2}\), with the same \(\phi\)-action.
Let \(V_a\) afford \(\eta_a\). Thus, averaging \(\eta_a\) over \(A_a\)
gives \(\dim V_a^{A_a}=q^a/q^2\). Thus, \(V_a^{A_a}\)
affords \(\eta_{a-2}\). Given any field or coefficient operation
\(t\), we let \(P_t\) be its semilinear intertwiner on \(V_a\).
Then, \(P_t(V_a^{A_a})=V_a^{A_a}\). If
\(P_tP_u=\alpha_a(t,u)P_{tu}\), the restrictions to \(V_a^{A_a}\)
have the same factor \(\alpha_a(t,u)\). \((P_\phi|_{V_a^{A_a}})^{2f}=(P_\phi^{2f})|_{V_a^{A_a}}\).
Consequently, the factor class for \(E_a\) is \(b\) when \(a\)
is odd and \(1\) when \(a\) is even.

With \(\mathcal E=E_1*E_1\), we let \(\Delta\le\mathcal E\)
be the image of \(\{(g,g):g\in E_1\}\). Then,
\(|\Delta|=q^2\), \(\Delta\cap Z(\mathcal E)=1\), and
\(\phi(\Delta)=\Delta\). Let \(\lambda\) be the rational linear
character of \(\Delta Z(\mathcal E)\) with \(\lambda|_\Delta=1\)
and \(\lambda|_{Z(\mathcal E)}\ne1\). Then,
\(\operatorname{Ind}_{\Delta Z(\mathcal E)}^{\mathcal E}\lambda
=\eta_1\otimes\eta_1\), of degree \(q^2\).
On an induced function \(v\), we define
\((F_\phi v)(g)=v(\phi^{-1}(g))\) and
\((I_\sigma v)(g)=\sigma(v(g))\). Since \(\phi^{2f}=1\) on
\(\mathcal E\), \(F_\phi^{2f}=1\) and \(F_\phi I_\sigma=I_\sigma F_\phi\).
Therefore, \(b^2=1\). For \((i,j)\in\mathcal P_\omega\),
\(a_{ij}=w_j\). Since \(w_i\not\equiv w_j\pmod2\), \(w_j\)
is odd exactly when \(w_i\) is even. Thus,
\(\sum_{(i,j)\in\mathcal P_\omega}a_{ij}\equiv\epsilon(\omega)\pmod2\).
For \(m\) zero parts, we put \(\omega^+=(\omega,0^m)\). Then, \(\epsilon(\omega^+)=\epsilon(\omega)\).
\end{proof}

\begin{proposition}[Frobenius on the basic extraspecial representation]
\label{uni:char-two-frobenius}
Write \(s=v_2(f)\), choose \(\zeta_{2^{s+2}}=\exp(2\pi i/2^{s+2})\),
and set \(\alpha=\sqrt2\,\zeta_{2^{s+2}}\), with positive \(\sqrt2\).
The representation \(\eta_1\) has a model over \(\Q(\alpha)\)
with an operator \(U\) for \(\phi\) and \(U^{2f}=1\). If
\(d\) is odd, we have that every \(\sigma\in\mathcal H_\ell\) fixes
\(\Q(\alpha)\) pointwise.
\end{proposition}
\begin{proof}
Let \(C\) be the smooth projective model of \(y^2+y=x^{q+1}\).
By \citeby[Definition~2.1 and (2.6)]{ItoTakeuchiTsushimaCurves}, for \(R(x)=x^q\) the map \((x_1,z)\mapsto (x_1^q,\sum_{i=0}^{f-1}z^{2^i})\) gives \(E_1\simeq H_R^{\mathrm{op}}\).
Thus, (2.7) gives the left action \(g\mapsto t_g\) on \(C\).
The formula is over \(\F_2\), giving \(F_Ct_g=t_{\phi(g)}F_C\) for \(F_C(x,y)=(x^2,y^2)\).
Given an odd prime \(v\), put \(V=H^1_{\mathrm{\acute et}}(C_{\overline{\F}_2},\Q_v)\) and \(T=F_C^*\).
By \citeby[Lemma~2.13]{ItoTakeuchiTsushimaCurves}, \(V\) affords \(\eta_1\), and \(T^{2f}\) is scalar since \(H_R\) is defined over \(\F_{q^2}\).
By \citeby[Theorem~8.12]{CoulterArtinSchreier}, \(C\) is maximal over \(\F_{q^2}\).
Thus, \(\operatorname{tr}(T^{2f})=-q^2\), giving \(T^{2f}=-qI_V\).
On \(V\), the action \(\rho(g)=(t_g^{-1})^*\) satisfies \(T^{-1}\rho(g)T=\rho(\phi(g))\).

Let \(\mathcal A\) be the rational simple component for \(\eta_1\).
Then, \(\mathcal A\otimes_{\Q}\Q_v=\operatorname{End}_{\Q_v}(V)\).
Given \(g\in E_1\), we let \(N_g\) count the fixed points of
\(g^{-1}F_C\). Thus, the fixed-point formula gives
\(\operatorname{tr}(T\rho(g))=1+2-N_g\in\mathbb Z\).
Choose a rational basis \(\rho(g_1),\ldots,\rho(g_m)\) of
\(\mathcal A\). The matrix \((\operatorname{tr}(\rho(g_i)\rho(g_j)))_{i,j}\)
is nonsingular over \(\Q\). Thus, the traces
\(\operatorname{tr}(T\rho(g_i))\in\mathbb Z\) give \(T\in\mathcal A\).

By \citeby[Theorem~4.1]{VdGeerVdVlugtCodes}, \(E_1\) is a central product of \(Q_8\)
and \(f-1\) factors \(D_8\). Hence,
\(\mathcal A=M_{q/2}((-1,-1)_{\Q})\). If \(s=0\), 
\(\alpha=\sqrt{-2}\). For quaternion generators \(i_0,j_0\),
\((i_0+j_0)^2=-2\), so \(\alpha\mapsto i_0+j_0\) embeds
\(\Q(\alpha)\) in \((-1,-1)_{\Q}\). If \(s\ge1\), 
\(\alpha^2/2=\zeta_{2^{s+1}}\), so \(i\in\Q(\alpha)\).
In either case \(\Q(\alpha)\) splits \(\mathcal A\). Thus, \(\eta_1\)
and \(T\) have matrices over \(\Q(\alpha)\). Since
\(\alpha^{2f}=-q\), \(U=\alpha T^{-1}\) satisfies \(U^{2f}=1\).
If \(d=\operatorname{ord}_\ell(-q)\) is odd, \(\operatorname{ord}_\ell(q)=2d\).
Thus, Lemma~\ref{exc:negative-root} with \(p=2\) gives
\(\alpha\in\Q_\ell\), fixed by \(\mathcal H_\ell\).
For \(\sigma\in\mathcal H_\ell\) and \(w\in\Q(\alpha)^q\), entrywise \(\sigma\) satisfies
\(\sigma(Uw)=U\sigma(w)\).
\end{proof}

\begin{lemma}[Dominoes in characteristic two]
\label{uni:char-two-domino}
Let \(\mathfrak p\) be a unitary label, and let \(J\) be its
stabilizer under determinant twists, \(\phi\), and \(\mathcal H_\ell\).
Next, we choose a union of \(J\)-orbits of colours with common partition
\(\lambda\). Next, we choose a partition \(\mu\subseteq\lambda\) with domino \(\lambda/\mu\). Then, let \(\mathfrak p'\) be the new label, with characters \(\chi,\chi'\) for \(\mathfrak p,\mathfrak p'\).
On \(J\), the mixed factors of \(\chi,\chi'\) agree up to
intertwiners. The \(\phi\)-operators \(\Phi_\chi,\Phi_{\chi'}\) have powers \(\Phi_\chi^{2f}=c_\chi I\) and \(\Phi_{\chi'}^{2f}=c_{\chi'}I\), with \(c_\chi=c_{\chi'}\).
This holds on \(J_0\le J\), even if \(\mathfrak p'\) has
additional stabilizers.
\end{lemma}
\begin{proof}
Let \(\mathcal O\) be the selected eigenvalues in
\(\overline{\F}_2\), including each selected \((-q)\)-orbit.
Put \(l=|\mathcal O|\). Every eigenvalue in \(\mathcal O\)
has multiplicity at least \(2\). On an odd orbit
\(\mathcal C\subseteq\mathcal O\), we choose a hyperbolic plane
\(H_{\mathcal C}\) over its Hermitian extension field \(k_{\mathcal C}\).
Next, order its isotropic lines \(D_{\mathcal C},D'_{\mathcal C}\). Given an even
orbit \(\mathcal C\subseteq\mathcal O\), the primary
spaces are \(V,V^\vee\). Choose dual bases \(e_i,f_i\), and take
\(Y=\langle e_1,f_2\rangle\) and \(Y'=\langle f_1,e_2\rangle\)
over the primary field. Both \(Y,Y'\) are isotropic, and
\(Y'\cong Y^\vee\). The trace forms for \(\mathcal O\) give
isotropic spaces \(X,X'\) with \(\dim X=\dim X'=l\). \(V_0=(X\oplus X')^\perp\) is nondegenerate of dimension
\(m=n-2l\). Let \(P\) stabilize \(X\). A rational Levi of \(P\)
is \(L=\mathrm{GL}_l(q^2)\times\mathrm{GU}_m(q)\). If \(m=0\),
only \(\mathrm{GL}_l(q^2)\) occurs.

Place one occurrence of each \(\xi\in\mathcal O\) on \(X\), and take \(\mu\)
for selected colours in \(\mathrm{GU}_m(q)\). The dual element for \(\mathrm{GL}_l(q^2)\) is regular semisimple. Since
\(\mathcal O\) is \(J\)-stable, both Levi labels are
\(J\)-stable. On an odd orbit \(\mathcal C\), unipotent restriction has coefficient \(\pm1\) at \(\mu\)
\citebyparen[Lemma~4.10]{DVVunitary}. On an even orbit \(\mathcal C\),
the two boxes of \(\lambda/\mu\) have one admissible order.
If \(\lambda/\mu\) is a row, the order is \((b,b')\), with \(b\) rightmost. If \(\lambda/\mu\) is a column, the order is \((b,b')\), with \(b\) bottommost.
For unselected \(\mathcal C\), the coefficient is \(1\). Next, let \(\vartheta_1\)
be the regular character with label \(\mathcal O\) on
\(\mathrm{GL}_l(q^2)\), and put
\(\vartheta=\vartheta_1\otimes\chi'\). Let \(R_L^G\) be
Harish--Chandra induction. Thus, for \(\chi\), Jordan decomposition yields
\(\langle R_L^G(\vartheta),\chi\rangle_G=1\), including \(q=2\)
\citeby[Theorems~3.3.7 and~4.7.2]{GeckMalle} as in
\citeby[(5.2)]{FeitMS}.

With \(L_1=\mathrm{GL}_l(q^2)\), let \(U_{\rm GL}\le L_1\) be
upper unitriangular. Next, for \(u\in U_{\rm GL}\), we put
\(\psi(u)=(-1)^{\operatorname{Tr}_{q^2/2}(\sum_i u_{i,i+1})}\).
The character \(\psi\)
defines the Gelfand--Graev representation \(\Gamma_\psi\) of
\(L_1\). The character \(\vartheta_1\) occurs in \(\Gamma_\psi\)
with multiplicity \(1\).
On its induced functions \(v\), put
\((M_\delta v)(g)=\delta((\det g)^{1-q})v(g)\),
\((\mathsf Fv)(g)=v(\phi^{-1}(g))\), and
\((I_\sigma v)(g)=\sigma(v(g))\). Both \(\phi\) and \(\sigma\)
fix \(\psi\), so \(\mathsf F\) and \(I_\sigma\) act on the source model. \(\mathsf FM_\delta\mathsf F^{-1}=M_{\delta\circ(\cdot)^{2^{2f-1}}}\)
and \(I_\sigma M_\delta I_\sigma^{-1}=M_{\sigma\circ\delta}\).
Finally, \(\mathsf F^{2f}=1\).

Let \(W\) be induced from \(P\), with inflated models of
\(\vartheta_1\otimes\chi'\). On \(X\oplus V_0\oplus X'\), choose the Gram matrix \(J_H(x,v,x')=(x',v,x)\).
Then, \(J_H\) is defined over \(\F_2\), and \(\det J_H=1\).
Let \(B:(\F_{q^2}^n,J_H)\to(\F_{q^2}^n,H)\) be an isometry.
Then, \(\det B\in\mu_{q+1}\). In \(\mathrm{GU}_n(q)\), we choose \(A\)
with \(\det A=(\det B)^{-1}\), and replace \(B\) by \(AB\).
Thus, \(\det B=1\). Put \(g_h=B(B^{(2^h)})^{-1}\). Then,
\(\det g_h=1\), \(g_h\phi^h(g_k)=g_{h+k}\), and \(g_{2f}=1\).
In particular, \(\delta(\det g_h)=1\) for each determinant twist
\(\delta\). Thus, the operators on \(W\) give the mixed factors of \(\chi'\). Each \(j\in J\) acts on the \(\chi\)-isotypic subspace of \(W\), where \(\chi\) has multiplicity \(1\). Thus, the operators on \(\chi\) have the factors of \(\chi'\).

Let \(P_j\) and \(P'_j\) be intertwiners on models of \(\chi\).
Put \(z=(1,2f,1)\). If \(P'_j=c(j)P_j\), the common period
operator gives \(P'_{jz}=c(j)P_{jz}\).
In the standard field group, \(P_z=P'_z=1\). Given a carried field lift
\(u=t\phi\) with \(t\in\mathrm{SU}\), covariance with \(t\)
gives the ordinary matrix of
\(t\phi(t)\cdots\phi^{2f-1}(t)=u^{2f}\), with the same \(c(j)\).
Thus, the claim holds on \(J\) at each step \(\lambda\to\mu\).
\end{proof}

\begin{proposition}[Mixed factors in characteristic \(2\)]
\label{uni:char-two-comparison}
Let \(\widetilde M\) be the generic torus normalizer at \(\ell\).
Next, match global labels \(\lambda_i\) with residual labels \(\mu_i\)
by core and quotient. Let \((\chi,\tau)\) be a matched pair.
Let \(J\) be its joint stabilizer, and let
\(\alpha_{\rm glob},\alpha_{\rm loc}\) be the semilinear factors on
\(J\). Then,
\([\alpha_{\rm glob}]=[\alpha_{\rm loc}].\)
If \(2\nmid d\), we have that both classes are \(1\). \(u^{2f}\) acts as before.
\end{proposition}
\begin{proof}
For \(\omega\), let \(S_\omega\) be the source and \(\Gamma_\omega\)
the generalized Gelfand--Graev representation. Induce \(\phi\)-
and \(\mathcal H_\ell\)-intertwiners from \(S_\omega\) to
\(\Gamma_\omega\). For \(\delta\in\Irr(\mu_{q+1})\), let \(D_\delta\) act on an induced
function \(v\) by \((D_\delta v)(g)=\delta(\det g)v(g)\).
Then, \(D_\delta D_{\delta'}=D_{\delta\delta'}\). Let \(F_h\)
and \(I_\sigma\) be the operators for \(\phi^h\) and
\(\sigma\in\mathcal H_\ell\). Thus, their conjugation gives
\(F_hD_\delta F_h^{-1}=D_{\delta\circ(\cdot)^{2^{-h}}}\) and
\(I_\sigma D_\delta I_\sigma^{-1}=D_{\sigma\circ\delta}\), where
\(2^{-h}\) is taken modulo \(q+1\). The source is \(\phi\)-stable,
and its central character \(\theta\) is rational. The centre of
\(\mathrm{GL}_m\) is connected. In type \(A\), all primes are
acceptable \citebyparen[Lemma~6.3(ii) and Corollary~15.7]{Taylor}.
Given \(\chi\in\Irr(G)\) with wave front \(\omega\),
\(\langle\Gamma_\omega,\chi\rangle=1\). Thus, the \(\chi\)-summand has the same class on \(J\). Define
\(\pi:J\to\langle\phi\rangle\times\mathcal H_\ell\) by
\(\pi(\delta,\phi^h,\sigma)=(\phi^h,\sigma)\). Consequently, by
Lemma~\ref{uni:char-two-quotient},
\([\alpha_{\rm glob}]=\pi^*(b^{\epsilon(\omega)})\).

Let \(T\) be a local block torus. Then, \(|T|=q^d-(-1)^d\).
Given \(t\in T\), we let \(T_t\) act on the block. Choose
\(v,u\) with \(vT_tv^{-1}=T_{t^{-q}}\) and
\(uT_tu^{-1}=T_{t^2}\). \(uv=vu\), \(v^d=1\), and
\(u^{2f}=v^2\). If \(2\nmid d\), we let \(N(x)=x^{q^d+1}\) on
\(\F_{q^{2d}}^\times\), and take \(T=\ker N\). Let \(T\) act by
\(T_t(x)=tx\) on the Hermitian trace space \(\F_{q^{2d}}\).
Set \(v(x)=x^{q^{d+1}}\) and \(u(x)=x^2\). If \(2\mid d\),
set \(T=\F_{q^d}^{\times}\), acting on the paired space
\(\F_{q^d}\oplus\F_{q^d}\) with its Hermitian trace form by
\(T_t(x,y)=(tx,t^{-q}y)\). Next, we set \(v(x,y)=(y,x^{q^2})\) and
\(u(x,y)=(x^2,y^2)\). Thus, \(T_t,u,v\) satisfy the displayed
relations. In characteristic \(2\), the normal-basis permutations
for \(v\) and block permutations have determinant \(1\).
Next, in standard Hermitian coordinates, write \(u=A_u\phi\) and
\(a_u=\det A_u\in\mu_{q+1}\).
A unitary basis change of determinant \(c\) replaces \(a_u\) by
\(a_uc^{-1}c^2\). Choose \(c=a_u^{-1}\). Thus, the new linear part of \(u\)
has determinant \(1\), and the conjugates satisfy \((u^g)^{2f}=(v^g)^2\) for a common conjugator \(g\).

For a colour, let \(\kappa=\zeta_d^j\) be the Fourier rotation
scalar. Choose \(\gamma\) with \(\gamma^{2f}=\kappa^2\). If
\(d\) is odd or \(4\mid d\), we choose \(\gamma\in\mu_{\ell-1}\)
with \(\gamma^f=\kappa\). Put \(h=\operatorname{ord}_\ell(2)\).
Given any prime \(s\mid d\),
\(v_s(\operatorname{ord}_\ell(q))=v_s(d)\). Since
\(\operatorname{ord}_\ell(q)=h/\gcd(h,f)\),
\(v_s(\ell-1)\ge v_s(d)+v_s(f)\). Thus, \(\kappa\) has an
\(f\)-th root in \(\mu_{\ell-1}\). If \(d=2d_0\) with \(d_0\)
odd, \(\operatorname{ord}_\ell(q)=d_0\), and the order of
\(\kappa^2\) divides \(d_0\). The same valuation argument gives
\(\gamma\in\mu_{\ell-1}\) of odd order with
\(\gamma^{2f}=\kappa^2\). For every \(\sigma\in\mathcal H_\ell\),
\(\sigma(\gamma)=\gamma\) and \(\sigma(\kappa)=\kappa\).
The Fourier cycle permutations \(P_{\rm cyc}\), tensor permutations
\(P_{\rm tens}\), and Specht matrices \(S_\lambda\) are rational.
Their factor class is \(1\). The determinant twists have operators
\(D_\delta\). Let \(\omega_0\) be the residual wave front. Then,
\([\alpha_{\rm loc}]=\pi^*(b^{\epsilon(\omega_0)})\). If \(2\nmid d\),
Proposition~\ref{uni:char-two-frobenius} gives \(b=1\).

If \(2\mid d\), we apply Lemma~\ref{uni:char-two-domino} on \(J\)
to each orbit \(\mathcal C\) with one partition. At each step \(\lambda_i\to\lambda_i^-\), \(|\lambda_i^-|=|\lambda_i|-2\), so the process ends at
\(\operatorname{core}_2(\lambda_i)\). For active odd \(e_i\mid d\),
\(\lambda_i\) loses \(d/e_i\)-hooks on passing to \(\mu_i\).
Since \(d/e_i\) is even, each bead keeps its \(2\)-abacus runner.
Thus, \(\operatorname{core}_2(\lambda_i)=\operatorname{core}_2(\mu_i)\).
For inactive \(i\), \(\lambda_i=\mu_i\). Let
\(\bar\lambda_i=\operatorname{core}_2(\lambda_i)\) and
\(\bar\mu_i=\operatorname{core}_2(\mu_i)\). Thus,
\(\bar\lambda_i=\bar\mu_i\) for odd \(e_i\).
Let \(\bar\omega,\bar\omega_0\) be the reduced wave fronts.
Given \(k\ge1\), pad partitions by zeros and set
\(\bar\omega_k=\sum_i e_i(\bar\lambda_i^{\mathsf t})_k\)
and \(\bar\omega_{0,k}=\sum_i e_i(\bar\mu_i^{\mathsf t})_k\).
Hence, \(\bar\omega_k\equiv\bar\omega_{0,k}\pmod2\) for every \(k\),
so \(\epsilon(\bar\omega)=\epsilon(\bar\omega_0)\). Hence, by Lemma~\ref{uni:char-two-quotient}, \([\alpha_{\rm glob}]=[\alpha_{\rm loc}]\).
Let \(\rho_\chi,\rho_\tau\) afford \(\chi,\tau\), and let
\(U_\chi,U_\tau\) be field operators. \(U_\chi^{2f}=\rho_\chi(u^{2f})\) and
\(U_\tau^{2f}=\rho_\tau(u^{2f})\).
\end{proof}


\subsectionanchor{uni:degreecoverage}
With \(q=p^f\) and \(p\) prime, we let \(\ell\ne p\) be odd.
Write \(\widetilde G=\mathrm{GU}_n(q)\), \(G=\mathrm{SU}_n(q)\) and \(C=\mu_{q+1}\).
Put
\(d=\operatorname{ord}_\ell(-q),\qquad n=Ad+r,\qquad 0\le r<d.\)
Let \(e_i,\lambda_i\) record lengths and partitions for
\((-q)\)-orbits. If \(g_i=(d,e_i)\),
we put \(m_i=d/g_i,\ b_i=e_i/g_i\). Let \(\kappa_i\) be the
\(m_i\)-core and \((\mu_{ij})_j\) the \(m_i\)-quotient of \(\lambda_i\),
of total size \(w_i\).
Let \(\widetilde M\) be the generic torus normalizer.

\begin{proposition}[Degrees on determinant kernels]\label{uni:degree}
If \(d>1\), the core and quotient labels index
\(\Irr_{\ell'}(\widetilde G)\) and \(\Irr_{\ell'}(\widetilde M)\).
Their restrictions cover \(\Irr_{\ell'}(G)\) and
\(\Irr_{\ell'}(M)\), where \(M=\widetilde M\cap G\). Suppose
that \(d=1\) and \(n\ge2\). Let \(\mathcal P_1\) be parents with
occupied label degree \(1\). Thus, their restrictions cover
\(\Irr_{\ell'}(G)\).
All parents on \(C\wr\mathfrak S_n\) give the corresponding
coverage on \(M\).
Matched parents \(\rho,\tau\) have equal central characters
on \(\Z(\widetilde G)\).
\end{proposition}
\begin{proof}
For \(d>1\), \citeby[Proposition~6.3 and Theorem~6.1]{CabanesSpathTypeA}
give the \(\ell'\)-degree parametrizations and restriction coverage,
since \(\ell\nmid(q+1)\). Lemma~\ref{lem:signed-hook} gives the
degree cut in \((\kappa_i,\mu_{ij})\). A residual hook of length
\(m_i\) requires rank \(e_i m_i=db_i>r\), so residual partitions
are \(m_i\)-cores.
On a full torus block \(T\), the determinant is the signed norm
\(a\mapsto a^{\sum_{j=0}^{d-1}(-q)^j}\).
Thus, \(\det(T)=C\) and \(\widetilde G/G\cong\widetilde M/M\cong C\).
Write \(D_\rho,D_\tau\le\Irr(C)\) for self-twist groups.
Thus, \(D_\rho=D_\tau\) by determinant equivariance.
Hence, for \(t=|D_\rho|\), the constituent degrees are
\(\rho(1)/t,\tau(1)/t\) by \hyperref[lem:detfiber]{the cyclic-quotient formulas}.

If \(d=1\) and \(n\ge2\), \citeby[Notation~6.2 and Theorem~6.1]{CabanesSpathTypeA}
give ambient coverage with \(s\) in the dual diagonal torus
\(C^n\). Thus, the occupied orbits have length \(1\).
The wreath product \(C\wr\mathfrak S_n\) gives all local parents \(\tau\).
\(\lambda_i\) and \(\lambda_i^{\mathsf t}\) have the same hook lengths.
With \(t=|D_\rho|=|D_\tau|\), the degree formulas give
\(v_\ell(\rho(1)/t)=v_\ell(\tau(1)/t)\).
By \citeby[Theorem~6.1]{CabanesSpathTypeA}, \(\Z(\widetilde G)\)
acts on \(\rho,\tau\) by the common torus character.
Each \(z\in C\) has signed norm \(z^{d/e_i}\)
on each active orbit \(i\). Thus, the local scalar at \(z\) is
\(\beta_i(z)^{|\kappa_i|+(d/e_i)w_i}=\beta_i(z)^{|\lambda_i|}\),
where \(\beta_i\) is the orbit character on \(C\).
For inactive \(i\), \(\lambda_i=\kappa_i\). Hence, the two scalars
agree on \(\Z(\widetilde G)\).
\end{proof}

\subsectionanchor{uni:relative}
Fix a parent pair \((\rho,\tau)\) in Proposition~\ref{uni:degree}.
Next, we let \(\phi_p\) be entrywise \(p\)-power, and let \(u\) be a lift
of \(\phi_p\) that normalizes \(\widetilde M\). The operator
\(\phi_p^f\) is the graph operation, and \(|\phi_p|=2f\).
Put \(N=|u|\). Next, we let \(v_{\rm all}\) be the product of rotations
\(v_i\) on the bulk. Put \(a_0=u^{2f}=v_{\rm all}^2\in M\).
Similarly, for \(h\in\mathbb Z\), take powers \(u^h\). Let
\(\delta\in\Irr(C)\) and \(\sigma\in\mathcal H_\ell\). The
triple \((\delta,h,\sigma)\) acts on labels by \(p^{-h}\),
coefficient action, and the twist \(\delta\). Thus, multiplication is
\((\delta,h,\sigma)(\delta',h',\sigma')
       =(\delta\,(\delta')^{p^{-h}\sigma},h+h',\sigma\sigma')\).
Let \(K\) be a finite cyclotomic field. \(K\) contains
coefficients and intertwiner roots for \((\rho,\tau)\). Choose \(B\)
divisible by the exponent periods. Set \(K'=K(\mu_{\ell^B-1})\).
For \(\sigma\in\mathcal H_\ell\), we write
\(\sigma(\zeta)=\zeta^{\ell^{a_\sigma}}\) on \(\mu_{\ell^B-1}\),
where \(a_\sigma\in\mathbb Z/B\mathbb Z\). Take the finite quotient
\(\mathcal H_\ell|_{K'}\) for the coefficient actions, and let
\(J\) stabilize both labels. Next, choose representatives
\(\theta_i\) of the \((-q)\)-orbits. Given \(j\in J\), we define
\(\pi_j\) and \(s_i(j)\bmod e_i\) by
\(\theta_i^{p^{-h_j}\sigma_j}(\delta_j\circ\det_{e_i})
                   =\theta_{\pi_j(i)}^{(-q)^{s_i(j)}}\).
Since \(-q\) fixes determinant labels,
\(s_i(jj')=s_i(j')+s_{\pi_{j'}(i)}(j)\bmod e_i\).
In particular, \(z=(1,2f,1)\) is central in the label group,
\(\pi_z=1\), and \(s_i(z)=-2\bmod e_i\). On both modules,
\(z\) acts through \(a_0\).

\begin{lemma}[Normalization at the inner field power]\label{uni:relativecochain}
Let \(P_j,Q_j\) be normalized \(\sigma_j\)-semilinear intertwiners
for \(\rho,\tau\) on \(J\), with common group action and
\(\det\)-covariance.
Suppose that \(P_z=\rho(a_0)\), \(P_{jz}=P_j\rho(a_0)\),
\(Q_z=\tau(a_0)\), and \(Q_{jz}=Q_j\tau(a_0)\).
Let \(\alpha_P,\alpha_Q\) be their semilinear factors. Suppose that
\(\alpha_P(j,j')/\alpha_Q(j,j')
     =c(j)\sigma_j(c(j'))/c(jj')\), with
\(c(1)=c(z)=1\) and \(c(jz)=c(j)\). Then, the factors agree on
\(J\), with the same identities on every \(j\langle z\rangle\).
\end{lemma}
\begin{proof}
Put \(P'_j=c(j)^{-1}P_j\). Since \(P_j\) is \(\sigma_j\)-semilinear,
\(P'_jP'_{j'}=\alpha_Q(j,j')P'_{jj'}\) and \(P'_z=\rho(a_0),\qquad P'_{jz}=P'_j\rho(a_0)\).
Let \(V,W\) afford \(\rho,\tau\). Then,
\(\Psi_j(F)=P'_jFQ_j^{-1}\) defines a \(\sigma_j\)-semilinear
map on \(\operatorname{Hom}(W,V)\), with
\(\Psi_j\Psi_{j'}=\Psi_{jj'}\). The determinant scalars cancel on
\(\widetilde G\times_C\widetilde M\). Put
\(k=((a_0^{-1},a_0^{-1}),z)\). Then, \(k\) acts trivially, so
\((kj)\cdot F=j\cdot F\) for \(j\in J\).
\end{proof}

Let \(c=\prod_i c_i\), where \(c_i:J\to K'^\times\) come from
the scalar corrections. Then, \(c(z)=1\) and \(c(jz)=c(j)\).
For the cochain
\(c_\Lambda(j)=\sigma_j(\Lambda(b_{\sigma_j}))\), the value depends
only on \(\sigma_j\), and \(c_\Lambda(1)=1\). Thus,
\(c_\Lambda(z)=1\) and \(c_\Lambda(jz)=c_\Lambda(j)\). The
binomial signs \(c_{\rm bin}(j)\) depend on \(h_j\bmod4\), while the
geometric-sum signs \(c_{\rm geo}(j)\) depend on periods dividing \(B\).
Alternatively, for odd \(p\), put
\(c_{\rm G}(j)=\prod_{i:e_i\ {\rm even}}
r(\xi_{\pi_j(i)})^{-n_i(s_i(j)\bmod2)}\). The character
\(\xi_i\) is restricted to \(\F_q^\times\), and \(n_i\) is
invariant. If \(2\mid e_i\), we have that the parity of \(s_i(j)\bmod e_i\)
is well defined. Since \(s_i(z)=-2\bmod e_i\),
we deduce that \(c_{\rm G}(z)=1\) and \(c_{\rm G}(jz)=c_{\rm G}(j)\).

Given an integer \(t\), we put \(c_{\rm root}(j)=\omega^{2t h_j}\),
where \(|\omega|=2^{v_2(f)+2}\). Then, \(\omega^{2f}=-1\), so
\(c_{\rm root}(z)=1\) and \(c_{\rm root}(jz)=c_{\rm root}(j)\).
Indeed, the exponent is \(2t\). The scalar enforcing
\(P_z=\rho(a_0)\) is already part of \(P_z\).
The odd-order correction \(c_{\rm det}(j)\) depends only on
\(\delta_j\). Suppose that \(q\equiv3\bmod4\), and choose
\(h_j\ge0\) modulo \(N\). The other coordinate
factor is \(\eta_j=Z^{-(p^{h_j}-1)/2}\), where
\(|Z|\mid 2^{v_2(q+1)}\). Since \(v_2(q^2-1)=1+v_2(q+1)\),
we deduce that \(\eta_{jz}/\eta_j=Z^{-p^{h_j}(q^2-1)/2}=1\), and \(\eta_z=1\).
Thus, the indicated product \(c\) satisfies \(c(z)=1\) and
\(c(jz)=c(j)\). Let \(V_1,V_2\) be ordinary induced models. Let
\(\iota:V_1\to V_2\) satisfy
\(\iota\rho_1(a_0)=\rho_2(a_0)\iota\). If \(P_j,Q_j\)
satisfy the inner-power identities at \(a_0\) in
Lemma~\ref{uni:relativecochain}, their comparison scalar \(c_\iota\)
satisfies \(c_\iota(z)=1\) and
\(c_\iota(jz)=c_\iota(j)\).

\begin{lemma}[Common operators]
\label{uni:common-operators}
Let \((\rho,\tau)\) be as in {\rm Proposition~\ref{uni:degree}}.
For \(j=(\delta,h,\sigma)\in J\), the modules \(V_\rho,V_\tau\)
admit \(\sigma\)-semilinear intertwiners \(P_j,Q_j\). For
\(x\in\widetilde G\), \(P_j\rho(x)P_j^{-1}
    =\delta(\det(u^hxu^{-h}))^{-1}\rho(u^hxu^{-h})\).
Given \(y\in\widetilde M\), \(Q_j\tau(y)Q_j^{-1}
    =\delta(\det(u^hyu^{-h}))^{-1}\tau(u^hyu^{-h})\).
Thus, the factors \(\alpha_P,\alpha_Q\) satisfy
\(\alpha_P=\alpha_Q\) on \(J\times J\). \(P_z=\rho(a_0)\) and \(P_{jz}=P_j\rho(a_0)\). \(Q_z=\tau(a_0)\) and \(Q_{jz}=Q_j\tau(a_0)\), as in
{\rm Lemma~\ref{uni:relativecochain}}. Both depend on \(h\bmod N\),
where \(|u|=N\).
\end{lemma}
\begin{proof}
Next, we choose the finite field \(K'\) and ordered composition
\(C_\delta A_u^h I_\sigma\) on \((\rho,\tau)\). Given an active
colour \(i\), we write \(N_i=N_{d/e_i}:T_d\to T_{e_i}\). Then,
\(N_i(t^{p^h})=N_i(t)^{p^h}\) and
\(\det_{e_i}\circ N_i=\det_d\). Given \(\theta_i\in\Irr(T_{e_i})\),
\(\sigma(\theta_i(N_i(t)))=(\sigma\theta_i)(N_i(t))\). Next, put
\(\Theta_i=\theta_i\circ N_i\). Given \(j\in J\), the transported
weight \(\Theta_i^j\) is \(\theta_i^j\circ N_{\pi_j(i)}\), with
\(\lambda_i\) and its ordered quotient \((\mu_{ij})_j\).
The correction \(\mathcal R_i\) in Section~\ref{subsec:unitary-field-lifts}
and the sign \(\varepsilon_i\) in Proposition~\ref{uni:odd-wreath-factor}
give the local \(\delta\)-action. When \(p=2\),
\(\mathcal R_i=\varepsilon_i=1\). The core \(\kappa_i\) and quotient
\((\mu_{ij})_j\) determine \(\lambda_i\). Hence, the stabilizers
\(J_\rho,J_\tau\) satisfy \(J_\rho=J_\tau=J\). A residual label
\(\rho_0\) or label \(\mathfrak p'\) in the reduction may have stabilizer
\(J_0>J\). The intertwiners \(P_j,Q_j\) are indexed by \(j\in J\).

Let \(\omega\) be the wave-front class of \(\rho\).
On the generalized Gelfand--Graev model \(\Gamma_\omega\), let
\(R(x)\) be right translation by \(x\). Then,
\(I_\sigma R(x)I_\sigma^{-1}=R(x)\) and
\(A_u^hR(x)A_u^{-h}=R(u^hxu^{-h})\). The determinant multiplier
\(C_\delta\) satisfies
\(C_\delta R(x)C_\delta^{-1}=\delta(\det x)^{-1}R(x)\).
Since \(\mathrm{GL}_n\) has connected centre and adjoint type \(A\),
\citeby[Corollary~15.7]{Taylor} gives \(\langle\Gamma_\omega,\rho\rangle=1\).
Put \(T_j=C_\delta A_u^h I_\sigma\). Then,
\(T_j\Gamma_\omega[\rho]=\Gamma_\omega[\rho^j]\). On the
local torus \(T_d\) and its rotation \(v_i\), Fourier matrices
\(F_i\) have equal covariance. For blocks \(V_i,V_k\) of
equal dimension, the tensor permutation \(\Pi_{ik}\) gives the
relation when \(\dim V_i\) is
even or \(p=2\). For odd \(p,d\), the sign of the transposition
\(\varepsilon_{\rm swap}\) and assignment factor
\(a_{\rm swap}\) in Proposition~\ref{uni:odd-wreath-factor} give
covariance on \(s_i^{\rm blk}\), the adjacent transpositions. The torus factors
\(T_i\), rotations \(v_i\), transpositions \(s_i^{\rm blk}\), and residual
group \(M_0\) generate \(\widetilde M\).

Next, we write \(u=b u_J\), and let \(L_u,L_J\) be their linear parts.
Since \(\det L_u=\det L_J=1\), \(b\in\mathrm{SU}_n(q)\).
If \(2\nmid p\), set \(A_J=\omega^{\epsilon_\rho}A_{u_J}\)
on the \(J\)-orbit in Section~\ref{subsec:unitary-mixed-field},
with \(A_J^{2f}=R(u_J^{2f})\) and \(u_J^{2f}=c_{-1}\)
in a Jordan basis \(\mathcal B_J\). For \(p=2\), the graded field operator
\(u_J\) has order \(2f\). Let \(H=U_1/\ker\theta\), and let
the \(u_J\)-invariant source \(S\in\Irr(H)\) be as above.
Next, let \(E\) be a cyclotomic splitting field. Extend \(S\) to its
cyclic overgroup \(H\langle u_J\rangle\) over \(E\).
The operator \(A_J\) satisfies \(A_J^{2f}=1\).
By Proposition~\ref{uni:char-two-frobenius}, we obtain \(A_J\) on the
basic source \(S_1\), affording \(\eta_1\).

In either case, we set \(A_u=R(b)A_J\). For \(k\ge1\), covariance
with \(R\) gives
\(A_u^k=R\!\left(\prod_{t=0}^{k-1}u_J^t b u_J^{-t}\right)A_J^k
   =R(u^k u_J^{-k})A_J^k\), with factors \(u_J^t b u_J^{-t}\)
ordered by increasing \(t\).
At \(k=2f\), \(A_J^{2f}=R(u_J^{2f})\). Next, we restrict \(A_u^{2f}\) to
\(\Gamma_\omega[\rho]\). Thus, \(P_z=\rho(u^{2f})=\rho(a_0)\). Put
\(g_t=u_J^t b u_J^{-t}\). Then, \(\det g_t=1\), and
\(C_\delta R(g_t)=R(g_t)C_\delta\). The Fourier space
\(\mathcal F_i\) has dimension \(e_i\). Let \(P_e\) cycle the
weights \(\mathcal W_i\), and let \(U_i\) be its field operator. Then,
\(U_i^{2f}=\eta_{\rm loc}^{\,2f}P_e^2=\kappa^2P_e^2=R(v)^2\).
Let \(W_0\) be the residual module. On \(W_{\rm wr}\), tensor
the operators \(U_i\). On \(W_0\), take its field operator \(A_0\).
Thus, \(Q_z=\tau(a_0)\).
If \(j=(\delta,h,\sigma)\), we write \(h=h_0+2fk\) with
\(0\le h_0<2f\) and set \(j_0=(\delta,h_0,\sigma)\).
Since \(ua_0=a_0u\) and \(\det a_0=1\), covariance gives
\(P_j\rho(a_0)=\rho(a_0)P_j\) and
\(Q_j\tau(a_0)=\tau(a_0)Q_j\). Hence,
\(P_j=P_{j_0}\rho(a_0)^k\) and \(Q_j=Q_{j_0}\tau(a_0)^k\).
The identities hold for negative \(k\) by inversion. Since
\(a_0^{N/(2f)}=1\), both formulas depend only on \(h\bmod N\).

If \(2\nmid q\), apply Corollary~\ref{uni:remaining-torus-scope}
on \(J\), including the residual character \(\tau_0\). Furthermore, the
corollary gives \(\alpha_P/\alpha_Q=\partial c\). Replace \(P_j\)
by \(c(j)^{-1}P_j\). Then, \(\alpha_P=\alpha_Q\), while
\(c(z)=1\) and \(c(jz)=c(j)\) give the same operators.
If \(2\mid q\), we apply Proposition~\ref{uni:char-two-comparison}.
For \(a\ge2\), choose \(V_a,A_a\) from
Lemma~\ref{uni:char-two-quotient}. Let the line \(\mathcal I_a(j)\)
consist of \(j\)-intertwiners on \(V_a\). Let the line
\(\mathcal I_{a-2}(j)\) consist of \(j\)-intertwiners on \(V_a^{A_a}\).
Next, for \(P\in\mathcal I_a(j)\), put \(r_j(P)=P|_{V_a^{A_a}}\).
The map \(r_j:\mathcal I_a(j)\to\mathcal I_{a-2}(j)\) is bijective.
Indeed, \(\dim\mathcal I_a(j)=\dim\mathcal I_{a-2}(j)=1\).
Nonzero \(P\) gives invertible \(r_j(P)\).
Given \(P_j\in\mathcal I_a(j)\) and \(P_k\in\mathcal I_a(k)\), \(r_{jk}(P_jP_k)=r_j(P_j)r_k(P_k)\). Thus, the factors
\(\alpha_a,\alpha_{a-2}\) on \(V_a,V_a^{A_a}\) agree. For
\(\mathcal E=E_1*E_1\), we let the diagonal subgroup \(\Delta\) and
character \(\lambda\) be as in Lemma~\ref{uni:char-two-quotient}.
Then, \(\operatorname{Ind}_{\Delta Z(\mathcal E)}^{\mathcal E}\lambda
=\eta_1\otimes\eta_1\). The field operator
\(F_\phi\) permutes cosets, and \(F_\phi^{2f}=1\). At odd \(d\),
the unpaired source \(S_1\) has field operator \(\mathsf U\) and
coefficient operators \(\mathsf I_\sigma\) over \(\Q(\alpha)\),
fixed by \(\mathcal H_\ell\), by
Proposition~\ref{uni:char-two-frobenius}.

If \(2\mid d\), Lemma~\ref{uni:char-two-domino} takes both labels to their \(2\)-cores on \(J\). Let \(m_{\rm g},m_{\rm loc}\) count
the unpaired factors \(E_1\). Then, \(m_{\rm g}\equiv m_{\rm loc}\pmod2\).
Thus, both sides have \(E_1\) with multiplicity \(\epsilon\in\{0,1\}\).
Choose identical \(E_1\)-intertwiners when \(\epsilon=1\).
Given any ordinary model isomorphism \(\iota\), the period operators
\(A_z,A'_z\) satisfy \(\iota A_z=A'_z\iota\). Thus, the scalar
cochain \(c\) satisfies \(c(z)=1\) and \(c(jz)=c(j)\).
Hence, the relative factor quotient is \(\partial c\), even when
the coefficient part \(\alpha_{\eta_1}|_{\mathcal H_\ell\times\mathcal H_\ell}\ne1\).

If \(d=1\), every occupied label has degree \(1\), \(r=0\), and
the \(1\)-quotients are the original partitions \(\lambda_i\).
The odd-\(d\) comparison holds for \((\rho,\tau)\) without a
degree cut. If \(p=2\), the construction covers \((\rho,\tau)\)
without a degree cut. Hence, parents \((\rho,\tau)\) of Proposition~\ref{uni:degree}
are included, even if \(\ell\mid\rho(1)\).
Lemma~\ref{uni:relativecochain} gives the same normalization for
\(p=2\). Next, let \(\mathfrak p\) be the label of \(\rho\).
The construction takes \(\sigma(\mathfrak p)\) and the
exponent of \(\sigma\) on roots of order prime to \(\ell\).
The field \(K'\) records \(\sigma(\mathfrak p)\) and the exponent
on \(\mu_{\ell^B-1}\). Thus, each \(\sigma\in\mathcal H_\ell\) acts by the comparison above.
\end{proof}

\begin{proposition}[Unitary descent]\label{uni:assembly}
Let \(n\ge2\), and let \(S=\mathrm{PSU}_n(q)\) be simple. The universal
cover \(\widehat S\) satisfies \(\imn(S,\ell)\) for every prime
\(\ell\mid |S|\).
\end{proposition}
\begin{proof}
If \(n=2\), then \(\mathrm{PSU}_2(q)\cong\mathrm{PSL}_2(q)\),
and \citeby[Theorem~C]{Tapp} gives \(\imn(S,\ell)\).
At \(\ell=p\), apply \citeby[Theorem~1.3]{RuDef} and \citeby[Theorem~1.1]{JohDefining}. For exceptional \(\operatorname{Mult}(S)\), apply \citeby[Lemma~4.1(2)]{RSF}. If \(\ell=2\) and \(q\) is odd, apply \citeby[Theorem~A(3)]{RSFtwo}.
If \(n=\ell=3\) and \(q\equiv2,5\bmod9\),
apply \citeby[Theorem~A(ii)]{Joh}.
In the remaining cases, \(\widehat S=G=\mathrm{SU}_n(q)\) and \(\ell\nmid2q\).
By \citeby[Theorem~5.14]{SpinMa}, choose \(\mathbf S\) and
\(P\in\Syl_\ell(G)\) with \(\N_G(P)\le M=\N_G(\mathbf S)<G\).
For \(\Gamma=\Aut(G)_P\), \citeby[Lemma~7.1]{CabanesSpathTypeA}
gives \(\Gamma\le\Aut(G)_M\). In the ambient group,
\(\widetilde M=\N_{\widetilde G}(\mathbf S)\) gives \(M=G\cap\widetilde M\).
\citeby[Corollary~C]{RSST} gives equivariance on
\(\Irr_{\ell'}(G)\). On \(\mathcal U=\Irr_{\ell'}(G)\cap\operatorname{UCh}(G)\),
\citeby[Theorem~D]{RSST} gives \(\succeq_c\).

For Proposition~\ref{uni:degree}, fix matched parents \((\rho,\tau)\).
Put \(\mathcal A=\widetilde G\rtimes\langle\phi_p\rangle\),
\(\mathcal B=\widetilde M\langle u\rangle\) and \(\Lambda=\langle u\rangle\).
Then \(\mathcal A=G\mathcal B\), \(G\cap\mathcal B=M\), and
\(\ker(\mathcal A\to\Aut(G))=Z(\widetilde G)\le\widetilde M\).
The image of \(u\) has order \(2f\) modulo \(\widetilde M\), so
\(\Lambda\cap\widetilde M=\langle a_0\rangle\), with \(a_0=u^{2f}\).
Lemma~\ref{uni:common-operators} gives equal full mixed factors,
the common self-twist group \(D_\rho=D_\tau\), and actual matrices
\(P_z=\rho(a_0)\), \(Q_z=\tau(a_0)\) on every \(j\langle z\rangle\).
The normalization preserves them by Lemma~\ref{uni:relativecochain}.
These identities verify the inner-operator hypothesis on
\(\Lambda\cap\widetilde M\), and Proposition~\ref{uni:degree}
gives the same central character.
Proposition~\ref{red:parent-model-comparison} therefore gives the
full \(\succeq_c\) comparison on individual restriction constituents
and extends their pairing equivariantly over each parent orbit.
The degree coverage in Proposition~\ref{uni:degree} completes the proof.
\end{proof}

\endgroup
\subsection{Proof of Theorem~\ref{lin:allprimeassembly}}
\begin{proof}
Suppose that \(S=\mathrm{PSL}_n(q)\). If \(n=2\), \citeby[Theorem~C]{Tapp} gives \(\imn(S,p)\).
At \(p=\operatorname{char}\F_q\), apply \citeby[Theorem~1.3]{RuDef} and \citeby[Theorem~1.1]{JohDefining}. For exceptional \(\operatorname{Mult}(S)\), apply \citeby[Lemma~4.1(2)]{RSF}.
If \(p=2\) and \(q\) is odd, apply \citeby[Theorem~A(3)]{RSFtwo}.
If \(n=p=3\) and \(q\equiv4,7\bmod9\), \citeby[Theorem~A(ii)]{Joh}
gives \(\imn(S,p)\).
Otherwise, the universal cover is \(X=\mathrm{SL}_n(q)\).
By \citeby[Theorem~5.14]{SpinMa}, a Sylow \(\Phi_d\)-torus
\(\mathbf S\) gives \(M=\N_X(\mathbf S)<X\) with
\(\N_X(P)\le M\) for \(P\in\Syl_p(X)\).
\citeby[Lemma~7.1]{CabanesSpathTypeA} gives
\(\Aut(X)_P\le\Aut(X)_M\). Proposition~\ref{lin:genericfamilies}
gives the inductive comparison on \(M\).
For \(S=\mathrm{PSU}_n(q)\), Proposition~\ref{uni:assembly} gives \(\imn(S,p)\).
\end{proof}

\section{Odd orthogonal groups}\label{sec:B}
\begin{theorem}[The odd-dimensional orthogonal family]
\label{spinb:family}
Let \(S=\Omega_{2n+1}(q)\) be a nonabelian simple group of type \(B_n\), where \(n\ge3\) and \(q\) is a prime power. Then \(\imn(S,p)\) holds for every prime \(p\mid |S|\).
\end{theorem}
Given \(2\nmid q\), we fix a regular inclusion
\(X=\operatorname{Spin}_{2n+1}(q)\hookrightarrow\widetilde X.\) Above a spin series of \(X\), we keep full rational series of \(\widetilde X\). For a proper Levi subgroup \(L\), its residual spin factor is \(L_{\mathrm{spin}}\).
We compare induction from \(L\) to \(X\) through the characters of \(L_{\mathrm{spin}}\).
\(M=\N_X(Q)\) is the local comparison group.
\begin{theorem}[Spin groups at odd nondefining primes]
\label{spinb:conditional-assembly}
Let \(X=\operatorname{Spin}_{2n+1}(q)\). Suppose that \(n\ge3\) and that
\(q\) is odd. Let \(p\) be an odd prime dividing \(|X|\), with
\(p\nmid q\), and let \(P\in\Syl_p(X)\). Write \(Q\) for the
largest abelian subgroup of \(P\), which is unique, and \(M=\N_X(Q)\).
Then, we find an \(\Aut(X)_P\times\HH\)-equivariant bijection
\(\Omega_X:\Irr_{p'}(X)\longrightarrow\Irr_{p'}(M)\)
satisfying \(\succeq_c\) in {\rm Definition~\ref{def:inductive}}.
If the Lusztig series \(\mathcal E(X,s)\) is rational with index \(s\), the image of its \(p'\)-characters is the ordinary local packet \(Y_s^X(M)\) of {\rm Proposition~\ref{spinb:rational-packets}}.
\end{theorem}

\subsection{Spin covers and normalizers}
Put \(d=\operatorname{ord}_p(q)\) and
\(\mathcal U=\{\chi\in\mathcal E(X,1):p\nmid\chi(1)\}\).
By Proposition~\ref{spinb:admiss}, the local subgroup \(M=\N_X(Q)\)
is \(\N_X(\mathbf S_d)\) for the Sylow \(d\)-torus
\(\mathbf S_d\) containing \(Q\).
At \(d=1\), \citeby[Theorem~6.2]{SF} gives the equivariant McKay bijection to \(M\),
with each pair above a common \(\omega\in\Irr(\Z(X))\).
For \(\chi\in\mathcal U\), \citeby[Theorem~D]{RSST} gives \(\succeq_c\) on the pairs of \citeby[Theorem~7.8]{SpinMa}.
If \(2\nmid q\), the natural map from \(X\) to \(S\) has central kernel \(\langle z\rangle\) of order two. Since \(z\)
is central, any matched pair \((\chi,\psi)\)
has scalar operators on \(z\), namely
\(\chi(z)/\chi(1),\psi(z)/\psi(1)\). The signs on \(z\) agree by
\hyperref[eq:triple]{the \(\succeq_c\) relation}. If the sign is \(+1\), put \(\pi:X\to S=X/\langle z\rangle\).
The central \(p'\)-kernel argument in Corollary~\ref{red:simple-cyclic-normalizer}
gives \(\pi(\N_X(R))=\N_S(\pi(R))\) for \(R=P,Q\).
If the sign is \(-1\), the comparison is on \(X\).

\subsectionanchor{spinb:torus}

Suppose that \(q\) is odd and that \(p\) is an odd divisor of
\( |X|\) prime to \(q\). The group \(X\) is the rational spin group
for \(S\), whether or not the multiplier of \(S\) is generic. Set
\(d=\operatorname{ord}_{p}(q)\), \(e=\operatorname{ord}_{p}(q^2)\),
and \(n=ew+r\), where \(0\leq r<e\).
Thus, we find \(e=d/\gcd(d,2)\). Write \(\epsilon=1\) if \(d\) is odd and
\(\epsilon=-1\) otherwise, and put \(a=v_p(q^e-\epsilon)\). Thus, \(a\geq1\) and \(w\geq1\). The Frobenius of
\(\mathbf X\) is \(F\), and algebraic subgroups \(\mathbf H\) appear
in bold letters.

\begin{lemma}\label{spinb:charbase}
Suppose that \(A\) is cyclic of order \(p^a\), with \(p\) odd and \(a\ge1\).
If \(V\) is a \(p\)-subgroup of \(\mathfrak S_w\) acting by
permutation of the factors, \(A^w\) is the largest abelian subgroup
of \(A^w\rtimes V\), and is unique, hence characteristic. \(A^w\) contains
every abelian normal subgroup of \(A^w\rtimes V\).
\end{lemma}
\begin{proof}
Put \(E=A^w\). For abelian \(B\le E\rtimes V\), let \(U\le V\) be its image, with orbit lengths \(m_1,\ldots,m_c\).
Each orbit image of the abelian group \(U\) is regular, so \(|U|\le\prod_i m_i\).
Since \(B\cap E\le C_E(U)\), \(|B|\le |A|^c\prod_i m_i\le |A|^w\), strictly if \(U\ne1\): every nontrivial \(m_i=p^k\) satisfies \(m_i<|A|^{m_i-1}\).
Thus, only \(E\) attains the maximum order.
If \(J\lhd E\rtimes V\) is abelian, then \([E,x]\le J\cap E\) and \([E,x,x]=1\) for \(x\in J\).
A nontrivial coordinate cycle of \(x\) has length at least \(p\ge3\).
For \(u\ne1\) supported on a moved coordinate, \([u,x,x]=u(u^x)^{-2}u^{x^2}\ne1\).
Hence, \(J\le E\).
\end{proof}

\begin{proposition}\label{spinb:admiss}
Let \(X=\operatorname{Spin}_{2n+1}(q)\) and keep \(p\) as above.
Given \(P\in\Syl_p(X)\), its unique largest abelian subgroup \(Q\)
lies in a Sylow \(d\)-torus \(\mathbf S\) and satisfies
\(\N_X(Q)=\N_X(\mathbf S)<X.\)
\(\N_X(Q)\) contains \(\N_X(P)\) and is \(\Aut(X)_P\)-stable. Given any \(P'\in\Syl_p(X)\), \(P'=P^x\) for some \(x\in X\), with \(Q'=Q^x\) and \(\mathbf S'=\mathbf S^x\).
\end{proposition}
\begin{proof}
On the natural space \(W\), \citeby[Proposition~4.1]{BGClassicalTori} gives
\((e,\epsilon)^w(1,+)^r\) for the maximal torus
\(\overline{\mathbf T}\) of \(\operatorname{SO}(W)\).
Its active factors are \(C\simeq C_{q^e-\epsilon}\) on isometric
blocks \(W_i\) of dimension \(2e\).
By \citeby{WeirSylow}, with \(A\in\Syl_p(C)\) and
\(V\in\Syl_p(\mathfrak S_w)\), a Sylow \(p\)-subgroup has the form
\(A^w\rtimes V\). The group \(V\) permutes the \(W_i\) with
identical coordinates and fixes \(W_0=(\perp_i W_i)^\perp\).
The covering map \(\pi:X\to\operatorname{SO}(W)\) has kernel and
image index \(2\). Thus, \(\pi|_P\) is an isomorphism onto a
Sylow \(p\)-subgroup of \(\operatorname{SO}(W)\).
By Sylow conjugacy, take \(\pi(P)=A^w\rtimes V\).
Lemma~\ref{spinb:charbase} gives \(\pi(Q)=A^w\).

The algebraic preimage \(\mathbf T=\pi^{-1}(\overline{\mathbf T})\)
is a maximal torus with \(Q\in\Syl_p(\mathbf T^F)\).
Since each toral \(p\)-subgroup is conjugate into \(P\),
\(Q\) has maximal order among them. By
\citeby[Proposition~5.3(b)]{SpinMa}, \(Q\in\Syl_p(\mathbf S^F)\)
for a Sylow \(\Phi_d\)-torus \(\mathbf S\).
By \citeby[Propositions~5.6--5.7]{SpinMa}, \(E=Q[p]\) has maximal toral rank.
\(\mathbf S\) is unique through \(E\) by \citeby[Proposition~5.13]{SpinMa}.
Since \(E\) is characteristic in \(Q\), \(\N_X(Q)\le\N_X(\mathbf S)\).
Conversely, \(Q\) is characteristic in \(\mathbf S^F\), so
\(\N_X(Q)=\N_X(\mathbf S)\).
Since \(Q\) is characteristic in \(P\), \(\N_X(P)\le\N_X(Q)\)
and \(\Aut(X)_P\) normalizes \(\N_X(Q)\).
If \(Q\lhd X\), its image in \(S\) would be abelian and normal.
As \(|\ker\pi|=2\) and \(Q\ne1\), the image is nontrivial.
Thus, \(\N_X(Q)<X\). If \(w<p\), then \(V=1\), so \(P=Q\)
and \(\N_X(Q)=\N_X(P)\). If \(P'=P^x\), uniqueness gives
\(Q'=Q^x\) and \(\mathbf S'=\mathbf S^x\).
\end{proof}

\subsectionanchor{spinb:degree}
Let \(\widetilde X=\operatorname{GSpin}_{2n+1}(q)\), and write
\(\nu\) for its Clifford norm. The norm \(\nu\) has kernel \(X\), and the value on a scalar \(c\) is \(c^2\). Accordingly, for the normalizer comparison, put
\(M=\N_X(\mathbf S)\) and
\(\widetilde M=\N_{\widetilde X}(\mathbf S)\).

\begin{lemma}\label{spinb:norm}
On \(\widetilde M\), the norm \(\nu\) is onto \(\mathbb F_q^\times\).
If \((L,K)=(\widetilde X,X)\) or \((\widetilde M,M)\),
then \(\Theta|_K\) has \(t\in\{1,2\}\) distinct constituents
of degree \(\Theta(1)/t\), for every \(\Theta\in\Irr(L)\).
Each \(\theta\in\Irr(K)\) occurs under some \(\Theta\in\Irr(L)\).
If \(p\) is odd and \(p\nmid\theta(1)\), then \(p\nmid\Theta(1)\).
\end{lemma}
\begin{proof}
In \(\widetilde{\mathbf X}=\mathbf X\Z(\widetilde{\mathbf X})\), we have
\(C_{\widetilde{\mathbf X}}(\mathbf S)=C_{\mathbf X}(\mathbf S)\Z(\widetilde{\mathbf X})\).
On the centre, \(\nu(c)=c^2\) is onto \(\mathbb G_m\).
Thus, the restricted norm has kernel \(C_{\mathbf X}(\mathbf S)\), a connected Levi.
By \citeby[Theorem~1]{LangFF}, \(\nu(C_{\widetilde X}(\mathbf S))=\F_q^\times\).
\citeby[proof of Theorem~4.3]{CSDescentBE} gives
\(\widetilde M=C_{\widetilde X}(\mathbf S)M\).
For either pair \((L,K)\), the quotient map \(\nu\) has
\((\F_q^\times)^2\le\nu(\Z(L))\). Hence, the
\hyperref[lem:detfiber]{cyclic-quotient formulas} give
\(t\mid2\), degree \(\Theta(1)/t\), and multiplicity \(1\).
Thus, \(v_p(\Theta(1))=v_p(\theta(1))\) at every odd \(p\) and every constituent \(\theta\).
By \citeby[Lemma~5.2]{IsaacsCT}, each constituent of \(\operatorname{Ind}_K^L\theta\)
gives a parent \(\Theta\) of \(\theta\).
\end{proof}

Given semisimple \(s\in(\mathbf X^*)^F\), put \(I_s=[(\mathbf X^*)^F:\Cen_{\mathbf X^*}(s)^F]\).
Choose \(y\in\operatorname{Sp}_{2n}\) above \(s\).
By Steinberg's theorem \citebyparen[Theorem~14.16]{MalleTesterman}, \(C_{\operatorname{Sp}_{2n}}(y)\) is connected.
By \citeby[proof of Lemma~6.12]{FeitMS}, the action on \(\{y,-y\}\) embeds the component group \(A_s\) in \(C_2\).
Thus, \(p\nmid 2|A_s|\). By \citeby[Proposition~7.2]{SpinMa}, \(p\nmid\chi(1)\) in \(\mathcal E(X,s)\) exactly when
\(p\nmid I_s\prod_i\lambda_i(1)\), where the connected factor \(L_i\) has unipotent label \(\lambda_i\).
For the centralizers in \citeby[Lemma~6.12]{FeitMS}, put
\(h(t)=at+v_p(t!)\) and \(e'=e/\gcd(e,2)\).
By \citeby[Theorem~24.1]{MalleTesterman}, \(|B^i-1|\) are the
relevant order factors for \(B=q^2,q^4,\eta q\), where \(\eta=1\) for
\(\operatorname{GL}_c(q)\) and \(\eta=-1\) for \(\operatorname{GU}_c(q)\).
Put \(m=\operatorname{ord}_p(B)\). Thus, \(m=e,e',j\),
respectively, with \(j=\operatorname{ord}_p(\eta q)\).
Put \(u=\epsilon q^e\), so \(u\equiv1\pmod p\) and \(v_p(u-1)=a\).
Since \(B^m=u^k\) with \(k\in\{1,2,4\}\), \citeby[Lemma~4.1]{EnguehardMichel}
gives \(v_p(B^{mi}-1)=a+v_p(i)\).
Thus, the contributions are \(h(\lfloor b/e\rfloor)\) for
\(\operatorname{Sp}_{2b}(q)\), \(h(\lfloor b/e'\rfloor)\) for
\(\operatorname{Sp}_{2b}(q^2)\), and \(h(\lfloor c/j\rfloor)\)
for the linear or unitary factor \(L\).
Each floor \(w_i\) gives ambient rank at least \(ew_i\).
In particular, \(\operatorname{Sp}_{2b}(q^2)\) has ambient rank \(2b\).
Thus, \(\sum_i w_i\le w=\lfloor n/e\rfloor\) and
\(v_p(I_s)=a(w-\sum_iw_i)+v_p\bigl(w!/\prod_i w_i!\bigr)\).
By Kummer's theorem \citebyparen[\S1]{GranvilleBinomial},
\(v_p(I_s)=0\) exactly when \(\sum_i w_i=w\) without base-\(p\) carries.

Suppose that \(s\) is quasi-isolated and \(F^*\) exchanges its symplectic factors of rank \(b\).
Then, the rational centralizer of \(s\) has a factor \(\operatorname{Sp}_{2b}(q^2)\) and \(n=2b\) \citebyparen[Lemma~6.12]{FeitMS}.
The formula above gives \(v_p(I_s)=h(\lfloor2b/e\rfloor)-h(\lfloor b/e'\rfloor)\).
If \(e\) is even, the two arguments of \(h\) are equal.
If \(e\) is odd and \(b\ge e\), \(\lfloor2b/e\rfloor\ge2\lfloor b/e\rfloor>\lfloor b/e\rfloor\).
If \(e\) is odd and \(b<e\), then \(\lfloor b/e\rfloor=0<\lfloor2b/e\rfloor\), since \(p\mid|X|\).
Thus, \(v_p(I_s)=0\) exactly when \(4\mid d\).
The central isogeny for \(X\), the component quotient for \(s\), and the parent restriction for \(\chi\) contribute only powers of \(2\), by Lemma~\ref{spinb:norm} and \citeby[Lemma~6.12]{FeitMS}.
Consequently, for \(4\mid d\), a character \(\chi\) in the series of \(s\) has \(p'\)-degree exactly when its unipotent label \(\lambda\in\Irr(\operatorname{Sp}_{2b}(q^2))\) has \(p'\)-degree.

Given \(s\) in the mixed row of \citeby[Lemma~6.12(ii)]{FeitMS}, write \(n=2a_0+b,\allowbreak\; b>0,\allowbreak\; \epsilon=(-1)^{(q-1)/2}\), and let \(\delta=\pm1\) be the scalar of \(z\) for the rational series of \(s\). Then, the linear or unitary \(L\) has period \(j=\operatorname{ord}_p(\delta\epsilon q)\). Set \(a_0=eu+x,\ b=ev+y\), with \(0\leq x,y<e\). If \(\delta=+1\), both symplectic factors lie over \(\F_q\). \(p\nmid I_s\) exactly under the following conditions for \(j\).
\phantomsection\label{spinb:positive-index-ranks}
\[
 j=e:\; 2x+y<e,\; p\nmid (2u+v)!/\bigl((u!)^2v!\bigr),\; j=2e:\; b<e,\; 2x+b<e,\; p\nmid\binom{2u}{u}.
\]
Indeed, for \(j=e\), the contributions are \(u,u,v\). Their shortfall \(\Delta=w-\sum_iw_i\) is \(\lfloor(2x+y)/e\rfloor\). If \(j=2e\), we write \(b=2ev'+y'\) with \(0\le y'<2e\). Then, \(\Delta\) is \(v'+\lfloor(2x+y')/e\rfloor\). Equivalently, \(\Delta=0\) if and only if \(v'=0\) and \(2x+b<e\). Then, \(u,u\) are the only contributions, with coefficient \(\binom{2u}{u}\).

If \(\delta=-1\), the symplectic factor lies over \(\F_{q^2}\). \phantomsection\label{spinb:negative-index-ranks}
If \(e\) is odd and \(j=2e\), the index is divisible by \(p\).
If \(e\) is odd and \(j=e\), the conditions are \(a_0<e\) and \(2a_0+y<e\).
When \(2\mid e\), they are \(j=2e\), \(b<e\), and \((2a_0\bmod e)+b<e\).
If \(e\) is odd and \(j=2e\), the sum is \(\lfloor a_0/e\rfloor+\lfloor b/(2e)\rfloor
\leq\lfloor n/(2e)\rfloor<\lfloor n/e\rfloor\), since \(p\mid |X|\) implies \(n\ge e\). For odd \(e\) and \(j=e\), we have that the shortfall \(\Delta\) is \(u+\lfloor(2x+y)/e\rfloor\). If \(\Delta=0\), only \(L\) contributes positively. If \(2\mid e\), we have that both \(q\) and \(-q\) have order \(2e\) modulo \(p\), because \(-q=q^{e+1}\bmod p\) and \((e+1,2e)=1\). The symplectic factor contributes \(\lfloor2a_0/e\rfloor\). With \(b=2ev'+y'\), we have that the shortfall \(\Delta\) is \(v'+\lfloor((2a_0\bmod e)+y')/e\rfloor\). If \(\Delta=0\), only the symplectic contribution remains. Thus, \(w!/\prod_iw_i!=1\) in both nonempty cases. Each \(\lambda_i\), a unipotent Jordan factor, must satisfy \(p\nmid\lambda_i(1)\) under \hyperref[spinb:positive-index-ranks]{the index conditions for \(\delta=1\)} and \hyperref[spinb:negative-index-ranks]{the index conditions for \(\delta=-1\)}.

\subsectionanchor{spinb:levi}

Let \(\pi:\mathbf X\longrightarrow\operatorname{SO}(V)\) be the covering isogeny over \(\overline{\mathbb F}_q\), with kernel
\(\langle z\rangle\). Suppose that \(\mathbf D\) is a rational Levi subgroup of \(\operatorname{SO}(V)\) on \(V=\perp_iV_i\), with rational nondegenerate spaces \(V_i\) and group of rational points \(D=D_1\times\cdots\times D_t\). Accordingly, each \(D_i\) acts on \(V_i\) by proper isometries. The linear factors \(D_i=\operatorname{GL}_{a_i}(q^{e_i})\) act on \(U_i\oplus U_i^\vee\), where \(U_i\) is their natural space. If \(D_i=\operatorname{GU}_{a_i}(q^{e_i})\), the natural space is over \(\mathbb F_{q^{2e_i}}\). The residual factor is \(\operatorname{SO}(V_0)\), with \(\dim V_0\) odd. The geometric inverse images are \(\widehat D=\pi^{-1}(D)\) and \(\widehat D_i=\pi^{-1}(D_i)\). Since \(\ker\pi=\langle z\rangle\), both groups are finite. For \(\widehat D\), Frobenius may move \(h\in\widehat D\) while fixing its image in \(D\).

\begin{proposition}\label{spinb:rationallevi}
Each \(\widehat D_i\) has a sign homomorphism \(\delta_i\)
defined by \(F(h)=h\) for sign \(+1\), and \(F(h)=zh\) for
sign \(-1\). Consequently, the product \(\delta\) of the signs \(\delta_i\) is a homomorphism on
\(\widehat D\). With \(L=\widehat D^F\), \(\widehat D\simeq
 (\textstyle\prod_i\widehat D_i)/
 \{(z^{u_i})_i:\textstyle\sum_i u_i=0\pmod2\}\) and
\(L=\ker\delta\).
Let \(Q_i\) be any \(p\)-subgroup of \(D_i\), and let \(Q\)
denote the unique odd lift of \(\prod_iQ_i\). Then, the inverse image
of \(\N_D(\prod_iQ_i)\) is \(\N_{\widehat D}(Q)\). Write \(\widetilde Q_i\) for the odd lifts. The normalizers \(\N_{\widehat D_i}(\widetilde Q_i)\) have central product \(\N_{\widehat D}(Q)\), with kernel \(\{(z^{u_i})_i:\sum_i u_i=0\pmod2\}\). \(\N_L(Q)=\ker(\delta|_{\N_{\widehat D}(Q)})\).
\end{proposition}
\begin{proof}
By the Clifford relations in \citeby[Theorem~24.56]{MilneClifford},
\([\widehat D_i,\widehat D_j]=1\) for \(i\ne j\).
Thus, multiplication gives
\(m:\prod_i\widehat D_i\to\widehat D\).
Its image maps onto \(D\) and contains \(z\), so \(m\) is onto.
If \(m((h_i)_i)=1\), then \(\pi(h_i)=1\) for each \(i\), by
the direct product decomposition of \(D\). Thus,
\(h_i=z^{u_i}\) and \(\ker m=\{(z^{u_i})_i:\sum_i u_i=0\pmod2\}\).
By \citeby[Remark~5.2.1]{FKSSpinNorm}, the spinor norm
\(\operatorname{sn}\) is the connecting map for \(\pi\).
Evaluation at \(F\) gives \(H^1(\mathbb F_q,\mu_2)\cong\langle z\rangle\). Thus, \(\delta_i=\operatorname{sn}\circ\pi\)
on \(\widehat D_i\), with \(\delta_i(z)=1\).
By \citeby[proof of Lemma~4.2]{BGClassicalTori}, the restriction
of \(\operatorname{sn}\) to \(D_i\) is its spinor norm on \(V_i\).
Consequently, on \(\widehat D\) the product \(\delta=\prod_i\delta_i\)
is \(\operatorname{sn}\circ\pi\), and \(L=\ker\delta\).
If two factor signs are \(-1\) and all others are \(+1\), their product
lift belongs to \(L\) and lies outside \(\prod_i\widehat D_i^F\).

Put \(Q_D=\prod_i Q_i\). As in Corollary~\ref{red:simple-cyclic-normalizer},
\(Q\) is the unique Sylow \(p\)-subgroup of \(\pi^{-1}(Q_D)\).
Thus, \(F\) fixes \(Q\) pointwise, since \(\pi|_Q\) is injective
and \(Q_D\le D\). The same normalizer formula gives
\(\N_{\widehat D}(Q)=\pi^{-1}(\N_D(Q_D))\) and
\(\N_{\widehat D_i}(\widetilde Q_i)=\pi^{-1}(\N_{D_i}(Q_i))\).
Since \(\N_D(Q_D)=\prod_i\N_{D_i}(Q_i)\), multiplication
maps the lifted normalizers onto \(\N_{\widehat D}(Q)\)
with kernel \(\ker m\). Finally, \(L=\ker\delta\) gives
\(\N_L(Q)=\ker(\delta|_{\N_{\widehat D}(Q)})\).
\end{proof}

Fix irreducible \(\rho_i\) with common scalar \(\rho_i(z)=\varepsilon I\),
where \(\varepsilon\in\{1,-1\}\). Then \(\rho=\bigotimes_i\rho_i\)
is trivial on \(\ker m\) and descends to \(\widehat D\).
Write \(\Theta\) for its character and suppose \(\delta\ne1\).
By \hyperref[lem:detfiber]{the quotient formulas}, if \(\Theta\delta\ne\Theta\),
then \(\Theta|_L\) is irreducible with parents \(\Theta,\Theta\delta\).
If \(\Theta\delta=\Theta\), the tensor factors satisfy
\(\rho_i\simeq\rho_i\delta_i\). Choose \(S_i\) with
\(S_i\rho_i(h)S_i^{-1}=\delta_i(h)\rho_i(h)\).
By \citeby[Corollary~1.6]{IsaacsCT}, \(S_i^2\) is scalar,
so normalize \(S_i^2=1\), with \(S_i=1\) if \(\delta_i=1\).
Thus, \(S=\bigotimes_i S_i\) is the involution for \(\delta\)
on \(\rho\). The spaces \(V_\pm=\ker(S\mp1)\) afford the
constituents of \(\Theta|_L\) by
\hyperref[lem:detfiber]{the quotient eigenspace description}.

Suppose \(\mathcal A\) consists of automorphism and coefficient operations \(a\). The group \(\mathcal A\) permutes the factors with signs \(\delta_i\) and fixes \(\Theta\). If \(a\in\mathcal A\), write \(\pi_a\) for its permutation of factors and \(S_i^a\) for the image of \(S_i\) under \(a\). If \(j=\pi_a(i)\), the factor intertwiner \(T_{a,i}\) satisfies \(T_{a,i}S_i^aT_{a,i}^{-1}=c_i S_{j}\). Since \((S_i^a)^2=S_j^2=1\), uniqueness up to scalar gives \(c_i\in\{1,-1\}\). With the tensor permutation, conjugation gives \(S\mapsto (\prod_i c_i) S\). Put \(c(a)=\prod_i c_i\). The product also tests \(a\in\mathcal A\) even if \(a\) moves \(\rho_i\) or its coefficient field \(K_i\).
Let \(f_0\) pair parents of central sign \(\varepsilon\) and suppose that \(f_0\) is equivariant for the twists \(\delta,\delta'\). With \(\Theta'=f_0(\Theta)\), we write \(L'=\ker\delta'\). Thus, \(f_0(\Theta\delta)=f_0(\Theta)\delta'\), and the irreducible restrictions on \(L\) and \(L'\) are paired. For split restrictions, let \(c'(a)\) denote the local product. Suppose that \(\prod_i c_i\) equals \(c'(a)\) on the joint stabilizer \(B=\mathcal A_{\Theta,\Theta'}\). Write \(\theta_\pm\) and \(\theta'_\pm\) for the constituents. At a representative \(\theta\), we choose the pairing \(f\). Then, we find \(f(\theta^a)=f(\theta)^a\) on the \(\mathcal A\)-orbit. Since \(c(a)=c'(a)\) on \(B\), the value \(f(\theta^a)\) is independent of the choice of \(a\). Conversely, for \((\Theta,\Theta')\), we write \(f_1,f_2\) for the two constituent pairings. Since \(\mathfrak S_2\) is abelian, for \(b\in B\) \(f_1bf_1^{-1}=f_2bf_2^{-1}\) on \(\{\theta'_+,\theta'_-\}\).
By \hyperref[lem:detfiber]{the quotient formulas}, for \(\theta\)
on \(L\) or \(L'\), its parent degree is \(\theta(1)\) or \(2\theta(1)\).
Thus, at odd \(p\), \(p\mid\theta(1)\) exactly when \(p\) divides the parent degree.
If \(\delta=1\), then \(L=\widehat D\). Matching permutations of \(\{\theta_+,\theta_-\}\) alone does not determine \(\alpha:J\times J\to\mathbb C^\times\), a factor set on inertia quotient \(J\).
For \(\widetilde X\), suppose that \(q=s^f\) with \(s\) prime. With \(b=v_2(q-1)\), we let \(C\) be the geometric scalar group \(\mu_{2^{b+1}}\), and put \(\kappa(c)=c^{2^b}\). Write \(\widehat K\) for the preimage of \(\operatorname{SO}(V)^F\) in \(\mathbf{Spin}\). If \(h\in\widehat K\), we write \(\delta(h)\) for its Frobenius sign. Let \(C_{\rm rat}\) be the rational scalar center of \(\widetilde X\), and \(Z_o\) its odd-order part.

\begin{lemma}\label{spinb:pullback}
In \(\mathbf{GSpin}=(\mathbf{Spin}\times\mathbb G_m)/
\langle(z,-1)\rangle\), multiplication induces an isomorphism
\(\{(h,c)\in\widehat K\times C:\delta(h)=\kappa(c)\}/
           \langle(z,-1)\rangle\simeq\widetilde X/Z_o\).
Similarly, with \(\widehat D\) or \(\N_{\widehat D}(Q)\) in place of \(\widehat K\), the isomorphism describes the Levi or \(Q\)-normalizer preimage, respectively. Let \(\varphi\) be the prime-field map. Its \(f\)-th power acts by \((h,c)\mapsto (h,c)(z,-1)^u\), where \((-1)^u=\delta(h)\).
\end{lemma}
\begin{proof}
Since \((q-1)/2^b\) is odd, \(c^{q-1}=\kappa(c)\) for \(c\in C\). Thus, \(\delta(h)=\kappa(c)\) is exactly the condition for \([h,c]\) to lie in \(\widetilde X\). Conversely, every rational element of \(\widetilde X\) has a representative \([h,x]\) with \(h\in\widehat K\) and \(x^{q-1}=\delta(h)\). Then, \(x^{2(q-1)}=1\), so the odd-order part of \(x\) is rational. Modulo \(Z_o\), the scalar is \(c\in C\). If the pair maps to \(Z_o\), its spin coordinate has \(\pi(h)=1\). The remaining scalar \(\zeta\) has odd order and \(2\)-power order. Thus, \(\zeta=1\), and the kernel is \(\langle(z,-1)\rangle\). The orthogonal image of \([h,c]\) is \(\pi(h)\), the image of \(h\). Thus, the description holds on \(\widehat D\) and \(\N_{\widehat D}(Q)\). The map \(\varphi\) acts on both coordinates of \((h,c)\). Its \(f\)-th power follows from \(F(h)=z^uh\) and \(c^q=(-1)^u c\). Thus, on \(\widetilde X/Z_o\), the field relation holds.
\end{proof}

Put
\(J=\{(h,c)\in\widehat K\times C:\delta(h)=\kappa(c)\}\).
Thus, \(J\) has index two in \(\widehat K\times C\). Under its nontrivial quotient
character, \(\tau\in\Irr(C)\) becomes \(\tau\kappa\ne\tau\).
Consequently, by \hyperref[lem:detfiber]{the quotient formulas},
\(\Theta\otimes\tau\) restricts irreducibly for every
\(\Theta\in\Irr(\widehat K)\). The fibres are the orbits of
\((\Theta,\tau)\mapsto(\Theta\delta,\tau\kappa)\).
The quotient by \(\langle(z,-1)\rangle\) imposes
\(\Theta(z)/\Theta(1)=\tau(-1)\). Thus, any parent bijection \(f_0\)
matching central signs and \(\delta\)-twists yields the pullback
bijection \((\Theta,\tau)\mapsto(f_0(\Theta),\tau)\).
Since \(\nu([h,c])=c^2\), a norm twist \(\gamma\) replaces
\(\tau(c)\) by \(\tau(c)\gamma(c^2)\) on both sides. \((\Theta,\tau)^a\) represents the action of \(a\)
on the twist orbit.
\subsectionanchor{spinb:transport}
Let \(C_0\lhd K\) and \(C_1\lhd N\) be finite groups, with \(K\leq N\), \(K\cap C_1=C_0\). In the application, \(N=\N_X(Q)\), \(K=\N_L(Q)\), and the \(C_i\) are the finite centralizers of \(Q\) in \(L\) and \(X\). In particular, for \(\chi\in\Irr_{p'}(N)\), the restriction \(\chi|_{C_1}\) may have several constituents \(\xi\). A semisimple element \(s\) may occur in several rational tori \(\mathbf T\).

\begin{lemma}\label{spinb:inertiatransfer}
Suppose a \(K\)-orbit of characters of \(C_0\) and an \(N\)-orbit of characters of \(C_1\) have representatives \(\beta\) and \(\xi\) with \(I_N(\xi)=C_1 I_K(\beta)\). With \(I_0=I_K(\beta)\), we put \(I_1=I_N(\xi)\). Suppose their associated projective representations \(\mathcal P_0,\mathcal P_1\) on \(I_0,I_1\) have a common factor set \(\alpha\) on the quotients \(I_K(\beta)/C_0=I_N(\xi)/C_1\), denoted by \(U\). The characters of \(K\) and \(N\) above the orbits admit a bijection \(f\). Given \(\chi\in\Irr(K\mid\beta)\), we put \(\chi'=f(\chi)\). Then, \(\chi'(1)/\chi(1)=r\), where \(r\) is \([N:C_1]\xi(1)/([K:C_0]\beta(1))\). On degrees prime to \(p\), the bijection restricts if \(r\) has \(p\)-valuation zero. Let the mixed stabilizer \(\mathcal A\) fix both orbits. Suppose each \(a\in\mathcal A\) admits returns
to \(\beta,\xi\) via conjugation in \(K,N\),
respectively, with the same action on \(U\) and the same comparison
function for \(\mathcal P_0,\mathcal P_1\). Then, \(f\) is
\(\mathcal A\)-equivariant.
\end{lemma}
\begin{proof}
Since \(I_1=C_1 I_0\) and \(I_0\cap C_1=C_0\), we obtain
\(U\cong I_0/C_0\cong I_1/C_1\).
By \citeby[proof of Lemma~1.9(a)]{NSV}, the quotient label
\(E\) of factor \(\alpha^{-1}\) pairs inertia characters.
By \citeby[Theorem~6.11]{IsaacsCT}, induction gives \(\chi,\chi'\)
with degree ratio \([N:I_1]\xi(1)/([K:I_0]\beta(1))=r\).
For both returns, write \(\eta_a\mathcal P_i^a\simeq\mathcal P_i\).
Thus, \citeby[proof of Lemma~1.9(a)]{NSV} gives \(\eta_a^{-1}E^a\)
on both sides. Conjugation in \(K,N\) fixes the induced characters.
Hence, \(f\) is \(\mathcal A\)-equivariant.
\end{proof}

Given non-quasi-isolated \(s\), Proposition~\ref{spinb:rational-packets} gives both inertia quotients as \(U\), for the full rational dual element \(s\). Moreover, Proposition~\ref{spinb:local-projectives} gives the common factor \(\alpha\) through the centralizer induction variety \(Y\). Propositions~\ref{spinb:two-euler} and~\ref{spinb:large-clifford} give mixed comparison for \(E_{\xi,\beta}\) on the larger inertia groups of \(\beta,\xi\). Consequently, the comparison on \((\chi,\chi')\) follows by induction to \(K,N\).

\begingroup
\setlength{\emergencystretch}{3em}


\subsectionanchor{spinb:negative-torus}
Let \(q=r^f\) be odd, with \(r\) prime, and \(d=\operatorname{ord}_p(q)=2e\), and
\(n=ew+h\), \(0\leq h<e,\ w>0\). The faithful cases in \(\mathbf{GSpin}\) occur for even \(e\), or for odd \(e\) and \(q\equiv1\bmod4\).
Thus, \(q^e+1\equiv2\bmod4\) in both cases. Write \(K_s=s(s+1)/2\),
\(f_2=2^{v_2(f)}\), let \(\eta_q\) denote the quadratic character
of \(\F_q^\times\), and put \(\epsilon_\sigma=(c_\sigma/r)\)
where \(\sigma(\zeta_r)=\zeta_r^{c_\sigma}\). We construct the operators in \(\mathbf{GSpin}\). Consequently, the ordinary characters are in \(\operatorname{Irr}(\mathbf{GSpin}^F)\).

Choose a basis \(e_1,\ldots,e_n\) of the maximal isotropic space \(U\). On \(\bigwedge U\), we let \(m_i\) be exterior multiplication, so \(m_i(\omega)=e_i\wedge\omega\). Let \(d_i\) be contraction by the dual vector \(e_i^\vee\), with \(d_i=\iota_{e_i^\vee}\). If \(\omega\in\bigwedge^k U\), the parity operator \(P_0\) has value \(P_0(\omega)=(-1)^k\omega\). With \(L(A)=\bigwedge A\) and \(z=-1\), we put \(T_i(a)=1+(a-1)m_i d_i\) and \(R_i=(m_i+d_i)P_0\). For the unit vector \(v_i\) of hyperbolic pair \(i\) and anisotropic vector \(v_0\), \(R_i=v_iv_0\) in the even Clifford algebra \(\operatorname{Cl}^0(W_{\rm nat})\) of the natural quadratic space \(W_{\rm nat}\) \citebyparen[\S24.h]{MilneClifford}. Hence, the norm of \(R_i\) is \(\nu(R_i)=1\). \(\nu(T_i(a))=a\) and \(\nu(L(A))=\det A\). The identities on \(\bigwedge U\) give \(R_i^2=z\), \(R_iR_j=zR_jR_i\) for \(i\ne j\), and \(R_iT_i(a)R_i^{-1}=aT_i(a^{-1})\). Given \(T_j\) with \(j\ne i\), \(T_j(a)R_i=R_iT_j(a)\). On the subscripts \(i\), the permutation matrices \(L(\pi)\) act by \(i\mapsto\pi(i)\). \(F_r\) fixes \(R_i,L(\pi)\) and satisfies \(F_r(T_i(a))=T_i(a^r)\).

On the residual coordinates, we put \(E_R=\prod_{\rm res} T_i(-1)\). If \(x\) is an active signed permutation, let \(s(x)\) count sign changes modulo \(2\). For the residual quadratic space \(W_R\), we put \(\mathcal C_R=\operatorname{Cl}^0(W_R)\) \citebyparen[\S24.h]{MilneClifford}. On \(W_R\), an active \(R_i\) acts as \(E_R\) by \citeby[\S24.i]{MilneClifford}. Active \(L(\pi),T_i(a)\) fix \(W_R\) pointwise. Thus, \(x\) acts on \(\mathcal C_R\) by conjugation by \(E_R^{s(x)}\). Since \(E_R\) satisfies \(xE_R=E_Rx\), \(j(x)=xE_R^{s(x)}\) is a homomorphism centralizing \(\mathbf{GSpin}(W_R)\). The norm of \(j(x)\) is \(\nu_h(x)=\nu_A(x)(-1)^{h s(x)}\). The two embedded factors \(\mathbf A,\mathbf R\) intersect in \(Z\) and generate the regular normalizer \(\widetilde{\mathbf N}\). The centralizer of \(\mathbf S\) has active torus \(\mathbf T_A\) and residual factor \(\mathbf R\). By \citeby[\S\S6 and~10]{SpaethRegularTori}, the active Weyl quotient \(W=C_{2e}\wr\mathfrak S_w\) rotates and permutes the blocks \(1,\ldots,w\). Multiplication \(\mu:\mathbf A\times\mathbf R\to\widetilde{\mathbf N}\) has kernel consisting of \((c,c^{-1})\) for \(c\in Z\). Since \(Z\) is connected, \citeby[corollary to Theorem~1]{LangFF} gives \(\mathbf A^F\times\mathbf R^F\twoheadrightarrow\widetilde{\mathbf N}^F\).

\begin{lemma}[Rational lifts and their inertia]\label{spinb:negative-lifts}
On block \(l\), we write \(i_l\) for its first coordinate. If \(\pi_l\) cycles the \(e\) coordinates of \(l\), we put
\(u_l=T_{i_l}((-1)^{h+e-1})R_{i_l}L(\pi_l)\),
\(v_A=u_1\cdots u_w\), and \(v=j(v_A)\).
Then, \(F'=\operatorname{Int}(v)F_q\) acts on \(\mathbf A\) by \(\operatorname{Int}(v_A)F_q\) and on \(\mathbf R\) by \(F_q\).
The active norm kernel \(A_h\) has a normal torus \(T\) and a subgroup \(V\) with \(A_h=TV\), \(T\cap V=H=T_2\), and \(V/H=C_{2e}\wr\mathfrak S_w\).
\(T_2\) is elementary abelian of order \(2^w\). Take the quadratic character \(\theta\) defined below, with \(\theta(z)=-1\). Put \(I_\theta=I_{A_h}(\theta)\) and \(\overline I_\theta=I_\theta/T\). A wreath element \((a_1,\ldots,a_w;\pi)\) belongs to \(\overline I_\theta\) if and only if \(a_l\equiv a_m\pmod2\) for all \(l,m\). Below, \(\widetilde\theta\) extends \(\theta\) linearly to \(I_\theta\).
\end{lemma}
\begin{proof}
We calculate \(\det(\pi_l)=(-1)^{e-1}\) for the \(e\)-cycle \(\pi_l\). Hence, \(\nu_A(u_l)=(-1)^h\) and \(\nu_h(u_l)=1\). Thus, \(v\) satisfies \(\nu(v)=1\), \(F_r(v)=v\), and \([v,\mathbf R]=1\). In the twisted fixed group \(\mathbf{Spin}^{F'}\), \(F_r^f=\operatorname{Int}(v^{-1})\).
By \citeby[corollary to Theorem~1]{LangFF} on \(\mathbf{Spin}\), take \(x\) with \(x^{-1}F_q(x)=v\). After conjugation by \(x\), we obtain the field lift \(xF_r(x)^{-1}F_r\) in the split model. Consequently, its \(f\)-th power is \(xv^{-1}x^{-1}\). Before conjugation by \(x\), the two carries are \(v_A^{-1}\) and \(1\) on \(\mathbf A,\mathbf R\).

Put \(E_l=\prod_{i\in l}T_i(-1)\). Choose a fourth root \(\iota\), with \(\iota^2=-1\), in the algebraic base field. Put \(h_l=(-\iota)^e E_l\). Then, \(h_l^2=z^e\).
We calculate \(\mathcal R_l=(R_{i_l}L(\pi_l))^e\), the ordered reflection product on block \(l\), with \(\mathcal R_l^2=z^{K_e}\). For the \(2e\)-th power of \(u_l\), we pair the torus entries at \(i\) before and after its reflection \(R_i\). Then, the two entries have product \((-1)^{h+e-1}\). Thus, \(u_l^{2e}=z^{K_e+he}\), \([u_l,u_m]=z\) for \(l\ne m\), and \(u_lh_lu_l^{-1}=zh_l\). Given \(m\ne l\), \(u_mh_l=h_lu_m\).
Since \(q^e+1\equiv2\bmod4\) in the stated range of \(e,q\), \(F'(h_l)=zh_l\) and \(F'(u_l)=z^{w-1}u_l\). Write \(b_0=(w-1)\bmod2\). Then, \(k_l=h_l^{b_0}u_l\) satisfies \(F'(k_l)=k_l\). Its \(2e\)-th power is that of \(u_l\), since \((h_lu_l)^2=z^{e+1}u_l^2\). In particular, for even \(e\), the extra factor is \(z\).

Let \(\Pi_l=L(\pi)\) exchange blocks \(l,l+1\) at matching coordinate positions. Put \(p_l=E_l\Pi_l\) for odd \(e\), and \(p_l=h_l\Pi_l\) for even \(e\). The two factors of \(p_l\) have equal norm under \(\nu_h\). Under \(F'\), the reordering of \(u_l,u_{l+1}\) in \(v_A\) gives the factor \(z\) on \(\Pi_l\). The prefactor in \(p_l\) also has Frobenius sign \(z\). Thus, \(F'(p_l)=p_l\).
We calculate \(p_l^2=z^e h_lh_{l+1}\), \(p_lk_lp_l^{-1}=k_{l+1}\), and \(p_lk_{l+1}p_l^{-1}=zk_l\). Indeed, \(d_l=p_l\Pi_l^{-1}\) is supported on block \(l\), with \(d_lu_l=zu_ld_l\). Thus, \(p_l^2=d_l\Pi_l d_l\Pi_l^{-1}\). If \(j\notin\{l,l+1\}\), \(p_lk_jp_l^{-1}=k_j\).
The adjacent lifts satisfy \(p_lp_{l+1}p_l=p_{l+1}p_lp_{l+1}\). Indeed, at matching positions, \(d_ld_{l+1}=d_{l+1}d_l\). If \(|l-j|>1\), \(p_lp_j=p_jp_l\).
Put \(H=\langle z,h_1h_2,\ldots,h_{w-1}h_w\rangle\). The images of \(h_lh_{l+1}\) modulo \(z\) are independent adjacent pairs in \(\{\pm1\}^w\). Since \((h_lh_{l+1})^2=1\), \(|H|=2^w\), including \(w=1\).
We calculate \(|T|=(q^e+1)^w\). Indeed, on block \(l\), the cyclic norm kernel has order \(q^e+1\). The isogeny \(\mathbf T_1\to\mathbf T_2\) gives isomorphic rational lattices \(X(\mathbf T_i)\otimes\Q\) as \(F\)-modules. Thus, \citeby[Proposition~25.2]{MalleTesterman} gives \(|\mathbf T_1^F|=|\mathbf T_2^F|\). Since \(q^e+1\equiv2\bmod4\), the full Sylow subgroup \(T_2\) is \(H\).

Put \(V=\langle H,k_l,p_j\rangle\). Since \(k_l^{2e}\in H\), we order the rotations \(k_l\) and reduce exponents modulo \(2e\). We fix a reduced permutation word \(p_\pi\), with corrections in \(H\). Modulo \(H\), the words \(k_1^{a_1}\cdots k_w^{a_w}p_\pi\) represent distinct elements of \(C_{2e}\wr\mathfrak S_w\). Hence, the leading factor in \(H\) is unique. Thus, \(V\cap T=H\).
Given \(g\in A_h\), we choose \(v_g\in V\) with the same signed action. Then, \(gv_g^{-1}\in T\) is rational, so \(A_h=TV\).

On \(\widehat H=\langle z,h_1,\ldots,h_w\rangle\), let \(\lambda_H(z)=-1\).
Take \(\lambda_H(h_l)=i\) for odd \(e\) and \(\lambda_H(h_l)=1\) for even \(e\). Since \(T=H\times T_{2'}\), the restriction \(\lambda_H|_H\) extends to \(\theta\) by \(\theta(T_{2'})=1\).
The rotation \(k_l\) at block \(l\) gives \(\lambda_H^{k_l}(h_l)=-\lambda_H(h_l)\). Thus, the exponent vectors stabilizing \(\theta\) satisfy \(a_l\equiv a_m\pmod2\) for all \(l,m\). Consequently, \([A_h:I_\theta]=2^{w-1}\).
On \(V_\theta=V\cap I_\theta\), generated by \(H,k_l^2,p_l\) and \(k_0=k_1\cdots k_w\), take \(\Lambda|_H=\theta|_H\) and \(\Lambda(p_l)=1\).
If \(e\) is odd, put \((\Lambda(k_l^2),\Lambda(k_0))=((-1)^{(e+1)/2+h},i^{w(w+e)/2+hw})\).
If \(e\) is even, the pair is \((i^{e+1},\zeta_8^{\,w(w+e)})\).
Write \(\beta,\kappa\) for the values at \(k_l^2,k_0\), respectively. Then, \(\beta^e=(-1)^{K_e+he}\) and \(\kappa^2=(-1)^{\binom w2}\beta^w\). Each square \(p_l^2\) has value \(1\).
In \(p_lk_0p_l^{-1}\), conjugation contributes \(z\). The order change between \(k_l,k_{l+1}\) contributes another \(z\). Thus, \(p_lk_0p_l^{-1}=k_0\). The relations and normal form in \(V_\theta\) define a linear character \(\Lambda\).
Finally, we put \(\widetilde\theta(tx)=\theta(t)\Lambda(x)\) for \(t\in T\), \(x\in V_\theta\). The formula is independent of \((t,x)\), since \(T\cap V=H\) and \(\Lambda|_H=\theta|_H\). Since \(V_\theta\) fixes \(\theta\), \(\widetilde\theta\) is multiplicative on \(T V_\theta\).
\end{proof}

\begin{proposition}[The odd-period negative block]\label{spinb:odd-negative}
Suppose that \(e\) is odd and \(q\equiv1\bmod4\). With \(B=K_{ew}+hw\), we put \(W_0=C_e\wr\mathfrak S_w\).
Then, for \(\eta\in\Irr(W_0)\), we have that the active group \(A_h\) has two characters \(\chi_\eta^+,\chi_\eta^-\) above the orbit of \(\theta\), each of degree \(2^{w-1}\eta(1)\). If \(\nu_h(g)\) is nonsquare, \(g\) exchanges \(\chi_\eta^+\) and \(\chi_\eta^-\) with \(\eta\) fixed.
Their coefficient exchange sign is \((\sigma(i)/i)^B\). On the stabilizer of \(\chi_\eta^\pm\), an extension to the field group \(\langle a\rangle\) with \(a^f=v_A^{-1}\) can have ratio \(\epsilon_\sigma^B\).
\end{proposition}
\begin{proof}
In \(\overline I_\theta\) from Lemma~\ref{spinb:negative-lifts}, the subgroup \(W_0\) consists of elements \((2a_1,\ldots,2a_w;\pi)\). Write \(\bar k_0\) for the image of \(k_0\). Then, \(\bar k_0\) is central of order \(2e\), and \(\bar k_0^2\) generates the diagonal subgroup of \(C_e^w\). Since \(e\) is odd, \(\bar k_0^e\) is a central involution outside \(W_0\). Thus, \(\overline I_\theta=W_0\times\langle\bar k_0^e\rangle\).
Extend \(\eta\) to \(\eta^\pm\) on \(\overline I_\theta\), with opposite signs at \(\bar k_0^e\).
By \citeby[Theorem~6.11 and Corollary~6.17]{IsaacsCT}, the characters \(\chi_\eta^\pm=\operatorname{Ind}_{I_\theta}^{A_h}(\widetilde\theta\eta^\pm)\) lie over \(\theta\) and have degree \(2^{w-1}\eta(1)\).
By \citeby[Theorem~4.3.34]{JamesKerber}, the model for \(\eta\) is induced from \(C_e\)-characters and Specht modules over \(\Q\).
Thus, both extensions have models over \(\Q(\mu_{2e})\), fixed by \(\HH\) since \(2e=d\mid p-1\).

The toral and permutation values of \(\widetilde\theta\) are rational apart from \(\kappa\). The exponent of \(i\) in \(\kappa\) is congruent to \(B\) modulo \(2\), since \(K_{ew}-w(w+e)/2=(e^2-1)w^2/2\) is even. Thus, coefficient action at \(k_0\) has ratio \((\sigma(i)/i)^B\).
To conjugate diagonally, choose a scalar \(c\) with \(c^{q-1}=-1\), and put \(t=c E_1\). The two Frobenius signs at \(c,E_1\) cancel under \(F'\). \(\nu_h(t)=-c^2\) is nonsquare, since \(\eta_q(-1)=1\).
Conjugation by \(t\) contributes \(z\) at \(k_0\) and fixes each \(k_l^2\). If \(w>1\), the extra factor at \(p_1\) is \(E_1E_2\), with \(\theta(E_1E_2)=1\). The toral character \(\theta\) is fixed. Thus, \(t\) exchanges \(\chi_\eta^+\) and \(\chi_\eta^-\), independently of their value field \(\Q(\chi_\eta^\pm)\).

\(p_l\), \(k_l^2\), and \(k_0\) are fixed by \(F_r\). Indeed, \(F_r(k_l)=z^{b_0(r-1)/2}k_l\), and \(b_0w\) is even. The field map \(F_r\) fixes \(\theta\), since it fixes \(H\) pointwise. Hence, \(F_r\) fixes the source matrices for \(\widetilde\theta\), including the matrices at toral elements \(t\in T\) permuted by \(F_r\).
Write \(\nu_\eta\) for the quotient scalar at \(k_0\). The scalar at \(v_A\) in the inertia representation is \(\gamma=i^{-b_0w}\kappa\nu_\eta\). Indeed, \(v_A=(\prod_l h_l^{-b_0})k_0\). When \(b_0=1\), the first factor is in \(H\), since \(w\) is even.
We assign to \(a\) the scalar \(\alpha\) on the source space, with \(\alpha^f=\gamma^{-1}\). Thus, after induction from \(I_\theta\), the relation is \(a^f=v_A^{-1}\). If \(\sigma\) fixes \(\chi_\eta^\pm\), we compare the character \(\widetilde\theta\eta^\pm\). The quotient intertwiner \(J\) satisfies \(J(\alpha I)=(\alpha I)J\). Thus, the field ratio is \(\sigma(\alpha)/\alpha\).

If the prime \(s\) is odd and divides \(e\), then \(v_s(\operatorname{ord}_p(r))=v_s(f)+v_s(e)\). Thus, choose the odd part \(\alpha_{2'}\) of \(\alpha\) in \(\mu_{p-1}\).
Write \(\gamma_2\) for the two-power part of \(\gamma\). Its order divides \(2\) for even \(B\), and equals \(4\) for odd \(B\). Indeed, \(b_0w\) is even and \((\nu_\eta)_2\), the two-power part of \(\nu_\eta\), has order at most \(2\).
By Section~\ref{sec:prelim}, \(v_2(\operatorname{ord}_p(r))=1+v_2(f)\).
If \(B\) is even, choose \(\alpha_2\in\mu_{2f_2}\) fixed by \(\HH\).
If \(B\) is odd, choose \(\alpha_2\) of order \(4f_2\).
Since \(p\equiv1\bmod4\) for even \(f\) and \(r\equiv1\bmod4\) for odd \(f\), Section~\ref{sec:prelim} gives \(\sigma(\alpha)/\alpha=\epsilon_\sigma^B\).
\end{proof}

If \(h>0\), write \(N_{\rm full}\) for the full spin normalizer in \(\operatorname{Spin}_{2n+1}(q)\). Let \(\bar\nu_A:N_{\rm full}\to\F_q^\times/(\F_q^\times)^2\) be the active norm class. Then, \(\ker\bar\nu_A=L_\square=\big(A_h\times\operatorname{Spin}_{2h+1}(q)\big)/\langle(z,z)\rangle\).
Indeed, for reciprocal square norms \(\nu_h(a),\nu_R(b)\), choose \(c\in\F_q^\times\) with \(c^2=\nu_h(a)^{-1}\). Then, \((a,b)\) has image equal to that of \((ca,c^{-1}b)\). Since the norms of \((ca,c^{-1}b)\) are \(1\), the remaining common scalars are \(1,z\).
Write \(\chi_{\rm res}^+,\chi_{\rm res}^-\) for the residual pair. Since \(z\) acts by \(-1\) on both pairs, the four products \(\chi_\eta^\epsilon\otimes\chi_{\rm res}^\delta\) belong to \(\Irr(L_\square)\) by \citeby[Problem~4.4]{IsaacsCT}.
The nonsquare coset in \(N_{\rm full}/L_\square\) acts by \((\epsilon,\delta)\mapsto(-\epsilon,-\delta)\). By \citeby[Theorem~6.11]{IsaacsCT}, each orbit yields \(\psi\in\Irr(N_{\rm full})\) of degree \(2^w\eta(1)\chi_{\rm res}(1)\), with \(\chi_{\rm res}=\chi_{\rm res}^+\). The exchange sign is \(s_A(\sigma)s_R(\sigma)\), with \(s_A,s_R\) the signs on the two pairs \((\chi_\eta^+,\chi_\eta^-)\) and \((\chi_{\rm res}^+,\chi_{\rm res}^-)\). If \(h=0\), the pair is \((\chi_\eta^+,\chi_\eta^-)\) from \(A_h\).
On both tensor factors, we choose \(a\) to act by \(F_r\). Then, before induction \(a^f\) has components \(v_A^{-1}\) and \(1\), with product \(v^{-1}\).
If \(\sigma\) fixes \((\chi_\eta^\epsilon,\chi_{\rm res}^\delta)\), we write the field ratios as \(\rho_A,\rho_R\). Then, the tensor ratio is \(\rho_A\rho_R\).
Given \((\chi_\eta^\epsilon,\chi_{\rm res}^\delta)\), we write \(B_0\) for its common stabilizer. Suppose that \(f\) is odd and \(\rho_A\rho_R=1\) on \(B_0\). If \(b\) exchanges both characters, Lemma~\ref{spinb:odd-torsor} gives \(\widehat\psi\) as an extension fixed by \(b\).
If \(b\sigma\) is the mixed action, on \(N_{\rm full}\) \(\alpha_{\rm full}=\alpha_{\rm spin}\) by Lemma~\ref{spinb:diagonal-field}. The root \(\alpha_{\rm spin}\) is for \(\operatorname{Spin}_{2n+1}(q)\).
\subsection{Mixed unitary series}
\label{spinb:unitary-phases}

Suppose that \(q=r^f\) with \(r\) an odd prime. Put \(X=\operatorname{Spin}_{2n+1}(q)\) and suppose that \(p\ne r\) is an odd divisor of \(|X|\). With \(d=\operatorname{ord}_p(q)\), we put \(e=\operatorname{ord}_p(q^2)\) and \(f_2=2^{v_2(f)}\) and \(K_m=m(m+1)/2\). Write \(\Delta_m=(m,m-1,\ldots,1)\).
If \(\sigma\in\HH\), we define \(c_\sigma\) by \(\sigma(\zeta_r)=\zeta_r^{c_\sigma}\). The Legendre symbol is \(\epsilon_\sigma=(c_\sigma/r)\). Thus, the quadratic character \(\eta_q\) of \(\F_q^\times\) has value \(\epsilon_\sigma^f\) at \(c_\sigma\).
Given a diagonal pair \(\{\chi_+,\chi_-\}\), we write \(s_\chi(\sigma)\in\{1,-1\}\) for the sign of \(\pi_\sigma\), its permutation on \(\{\chi_+,\chi_-\}\). Choose a field generator \(\varphi\) and an extension \(\widetilde\chi\) of \(\chi\) to the full field group. If \(\sigma\) stabilizes \(\chi\), we write \(\widetilde\chi^\sigma=\widetilde\chi\lambda_\sigma\), with linear \(\lambda_\sigma\). Then, the field ratio is \(\lambda_\sigma(\varphi)\). The source comparison for \(\chi\) determines \(s_\chi(\sigma)\) and \(\lambda_\sigma(\varphi)\).

Suppose that \(q\equiv1\pmod4\) and \(d=2e\), with \(e\) odd. The faithful mixed \(X\)-series in \citeby[Lemma 6.12]{FeitMS} has labels \((\rho,\lambda)\) for \(\operatorname{Sp}_{2a}(q^2)\) and \(\operatorname{GU}_b(q)\), respectively, with \(n=2a+b\). At \(b=0\), the symplectic labels form \((\rho,\rho)\). Then, we find \(\eta_q(c_\sigma)=\sigma(i)/i\).
Indeed, for even \(f\), we have that both signs are \(1\). If \(2\nmid f\), \(r\equiv1\pmod4\) and \(v_2(\operatorname{ord}_p(r))=1\). Quadratic reciprocity gives that \((p/r)=(r/p)=(-1)^{(p-1)/2}\). Thus, the common \(p\)-power action on \(\zeta_r,i\) gives that \(\eta_q(c_\sigma)=\sigma(i)/i\).

\begin{lemma}[Field extensions of diagonal conjugates]
\label{spinb:diagonal-field}
Let \(H\) be the spin group \(X\) or its normalizer \(N_X(Q)\), in the twisted model \(F'=\operatorname{Int}(v)F_q\), with \(F_r(v)=v\) and \(\nu(v)=1\). In particular, the field generator \(a\) acts by \(F_r\), with \(a^f=v^{-1}\).
Let \(t\) be rational in the regular group \(\widetilde H\), that normalizes \(H\), with nonsquare norm \(b\in\F_q^\times\). With \(c=b^{(1-r)/2}\), we put \(h=c^{-1}tF_r(t)^{-1}\).
Suppose that \(h\in H\). The condition \(h\in H\) holds for the full spin group \(H\), and for a diagonal representative \(t\) in the marked rational torus of \(H\) when \(H\) is a normalizer.
Suppose that \((\rho,A)\) extends a constituent to \(H\langle a\rangle\). Then, an extension of \(\rho^t(x)=\rho(txt^{-1})\) has field operator \(\alpha\rho(h)A\), with \(\alpha^f=\omega_\rho(z)^{-1}\). Write \(\omega_\rho(z)\) for the scalar at \(z=-1\). On a joint coefficient stabilizer \(B\), the ratio for \(\rho^t\) differs from that for \((\rho,A)\) by \(\sigma(\alpha)/\alpha\).
\end{lemma}
\begin{proof}
We calculate \(\nu(tF_r(t)^{-1})=b^{1-r}=c^2\). Hence, \(\nu(h)=1\). On the indicated torus of \(H\), the element \(h\) also normalizes the marked subgroup of \(H\). Since \(hF_r(t)=c^{-1}t\), the operator \(\rho(h)A\) implements \(F_r\) on \(\rho^t\).
The ordered norm of \(c\) is \(b^{-(q-1)/2}=-1\), and \(F_q(t)=v^{-1}tv\). Thus, \(\prod_{j=0}^{f-1}F_r^j(h)=z\,t v^{-1} t^{-1}v\) and \((\rho(h)A)^f=\omega_\rho(z)\rho^t(v^{-1})\). Hence, \((\alpha\rho(h)A)^f=\rho^t(v^{-1})\).
For \(\sigma\) in the coefficient stabilizer, one intertwiner compares \(\rho\) with \(\rho^\sigma\), and \(\rho^t\) with \((\rho^t)^\sigma\). Since \(h\) has ordinary matrix \(\rho(h)\) in both comparisons, only \(\alpha\) contributes the extra ratio \(\sigma(\alpha)/\alpha\).
In the faithful sector \(\omega_\rho(z)=-1\), we choose \(\alpha\) of order \(2f_2\), with \(\alpha^f=-1\). Otherwise, choose \(\alpha=1\). In particular, the choices of \(\alpha\) cover both \(v=1\) and local \(v\).
\end{proof}

If \(f\) is odd and \(\omega_\rho(z)=-1\), we can set \(\alpha=-1\). The diagonal and coefficient actions satisfy \((\rho^t)^\sigma=(\rho^\sigma)^t\).
\(t^2\) acts by an inner automorphism on \(H\langle a\rangle\), including \(Ha\). Indeed, \(s=t^2/b\) is in the spin group \(H\), and lies in the local torus \(T_H\). The correcting elements satisfy \(t h t^{-1}h=sF_r(s)^{-1}\).
Suppose that \(\sigma_0\) exchanges the two branches. The element \(\tau=t\sigma_0\) fixes one branch \(\chi\). Suppose that \(\chi\) has an extension \(\widehat\chi\) fixed by the pure coefficient stabilizer \(\Sigma_\chi\). The fixed extensions form a torsor \(\mathcal T\) under an odd-order subgroup \(C\le\operatorname{Irr}(H\langle a\rangle/H)\).
The square \(\tau^2\) fixes \(\mathcal T\) pointwise, since \(\sigma_0^2\in\Sigma_\chi\). If \(\tau(u)=u\mu\), with \(u\in\mathcal T\), its linear action satisfies \(\tau(\mu)=\mu^{-1}\). Thus, the unique square root \(\sqrt\mu\) in \(C\) gives that \(\tau(u\sqrt\mu)=u\sqrt\mu\). Thus, \(\tau\) fixes an extension of \(\chi\).

\begin{lemma}[The exceptional pairs of \(\mathrm{SL}_2(q)\)]
\label{spinb:weil-rank-one}
Suppose that \(q=r^f\) is odd. Define \(c_\sigma\in\F_r^\times\) by \(\sigma(\zeta_r)=\zeta_r^{c_\sigma}\), and put \(\epsilon_\sigma=(c_\sigma/r)\).
For either exceptional pair of \(\mathrm{SL}_2(q)\), the exchange sign is \(\eta_q(c_\sigma)\). More precisely, the degrees are \((q+1)/2\) for the principal pair and \((q-1)/2\) for the cuspidal pair.
Let \(\chi\) correspond to \(\psi(x)=\zeta_r^{\operatorname{Tr}_{\F_q/\F_r}(x)}\), with full field extension \(\widetilde\chi\) to \(\langle F_r\rangle\). If \(f\) is even, the ratio on \(\operatorname{Stab}_{\HH}(\chi)\) is \(1\) in the principal case, and \(\epsilon_\sigma\) in the cuspidal case. If \(f\) is odd, the ratio is \(1\) for both pairs.
\end{lemma}
\begin{proof}
Take \(\omega_\psi\), the Weil representation for \(\psi(x)=\zeta_r^{\operatorname{Tr}_{\F_q/\F_r}(x)}\) on functions on \(\F_q\). In particular, \(V_\delta\) consists of functions satisfying \(g(-x)=\delta g(x)\), for \(\delta=1,-1\). On \(V_\delta\), the two square classes \(u(\F_q^\times)^2,u'(\F_q^\times)^2\), with \(u=1\), give the irreducible pair \(\{\chi_u,\chi_{u'}\}\) \citebyparen[\S2.2, (2.1)]{SpinLZ}.
Given an additive label \(u\), the nonzero upper-unipotent weights are \(u(\F_q^\times)^2\). Since a coefficient operation \(\sigma\) replaces \(u\) by \(c_\sigma u\), the square class of \(c_\sigma\) gives the exchange sign \(\eta_q(c_\sigma)\).
The operator at \(-I\) is \(g(x)\mapsto\eta_q(-1)g(-x)\). Hence, the two central scalars are \(\delta\eta_q(-1)\).

The field operator \(P g(x)=g(F_r^{-1}x)\) permutes the function basis, with \(P^f=1\). Since \(\operatorname{Tr}_{\F_q/\F_r}\) is invariant under \(F_r\), for unipotent and torus elements \(g_0\) \(P\omega_\psi(g_0)P^{-1}=\omega_\psi(F_r(g_0))\). Similarly, the Fourier formula for \(\omega_\psi\) gives the identity when \(g_0\) is the Weyl representative. Thus, \(P\) implements entrywise \(F_r\).
If \(\sigma\) fixes the constituent, choose \(s\in\F_q^\times\) with \(s^2=c_\sigma\). The dilation \(D_s g(x)=g(sx)\) satisfies \(D_s\omega_\psi(g_0)D_s^{-1}=\omega_\psi(g_0)^\sigma\) for \(g_0\in\mathrm{SL}_2(q)\).
Indeed, for unipotent \(g_0\), the quadratic argument gains the factor \(s^2\). Whenever \(a\in\F_q^\times\), put \(t_a=\operatorname{diag}(a,a^{-1})\). Then, \(D_s\omega_\psi(t_a)=\omega_\psi(t_a)D_s\). In \(\omega_\psi\), the Fourier substitution by \(s\) gives the same kernel factor \(s^2\). The quadratic Gauss sum \(G(\psi)\) in the normalization is fixed, since \(\eta_q(c_\sigma)=1\).
Now, \(s^r/s=(c_\sigma/r)\). On \(V_\delta\), \(D_{-s}=\delta D_s\). Hence, conjugation of \(P\) by \(D_s\) has ratio \(1\) for \(s^r=s\), and ratio \(\delta\) otherwise. If \(2\nmid f\), a return has \(c_\sigma\in(\F_r^\times)^2\). Thus, the full extension ratios are \((1,\epsilon_\sigma)\) for even \(f\), and \((1,1)\) for odd \(f\), on the principal and cuspidal branches \((\chi_{\rm pr},\chi_{\rm cusp})\).

For the other additive square class \(u'(\F_q^\times)^2\), take Lemma~\ref{spinb:diagonal-field} in \(\operatorname{GL}_2(q)\), with determinant as norm and \(v=1\). On the faithful negative blocks, \(\operatorname{ord}_p(q)\) is even. Then, \(v_2(\operatorname{ord}_p(r))=v_2(f)+v_2(\operatorname{ord}_p(q))\), so \(2f_2\mid p-1\).
Consequently, the common diagonal root \(\alpha\) is fixed by \(\HH\). If \(2\nmid f\), we can take \(\alpha\in\{1,-1\}\). Hence, the additional ratio is \(\sigma(\alpha)/\alpha=1\) on \(\operatorname{Stab}_{\HH}(\chi)\) for either member \(\chi\).
If \(f\) is even and \(\omega_\chi(z)=1\) for a principal constituent \(\chi\), the diagonal root is \(\alpha=1\), independently of \(\operatorname{ord}_p(q)\).
\end{proof}

\begin{lemma}[The first equal-symplectic pair]
\label{spinb:rank-two-start}
At \(a=1,\ b=0\), the symplectic labels are \(1\) and \(\operatorname{St}\) of \(\operatorname{Sp}_2(q^2)\).
In the faithful series of \(\operatorname{Spin}_5(q)\), both diagonal pairs have exchange sign \(\eta_q(c_\sigma)^3\). For the standard branch \(\chi\in\{\chi_+,\chi_-\}\), the full field extension has ratio \(\epsilon_\sigma^3\) on its stabilizer \(\operatorname{Stab}_{\HH}(\chi)\). On the other branch \(\chi'\), take the correction in {\rm Lemma~\ref{spinb:diagonal-field}} for \(\operatorname{Spin}_5(q)\).
\end{lemma}
\begin{proof}
Put \(X=\operatorname{Spin}_5(q)\), \(\widetilde X=\operatorname{GSpin}_5(q)\),
\(z=-1\), and \(A=X\rtimes\langle F_r\rangle\).
The connected centralizer has factor \(\operatorname{Sp}_2(q^2)\), whose
unipotent labels \(1,\operatorname{St}\) give precisely the semisimple and regular pairs.
Let \(U\) be standard maximal unipotent, with coordinates \(\pi_1,\pi_2\)
at \(e_1-e_2,e_2\), and set
\(\vartheta(u)=\zeta_r^{\operatorname{Tr}_{q/r}(\pi_1(u)+\pi_2(u))}\).
For \(H=X,\widetilde X\), realize \(\mathcal I_H=\operatorname{Ind}_U^H\vartheta\)
on functions satisfying \(f(ug)=\vartheta(u)f(g)\), with right translation \(R_H\).
The regular parent \(\Theta\) has multiplicity \(1\) in \(\mathcal I_{\widetilde X}\)
\citebyparen[\S1.C]{SpinBK}; reciprocity gives total multiplicity \(1\)
for the regular spin pair in \(\mathcal I_X\).

On the \(\Theta\)-space, multiplication by \(\eta_q\circ\nu\) gives an
involution \(J\), since \(\Theta(\eta_q\circ\nu)=\Theta\).
Its two eigenspaces afford the regular pair and are exchanged by nonsquare norm.
For \(c=c_\sigma\), the torus operators of Section~\ref{spinb:negative-torus}
give \(D(c)=T_1(c^2)T_2(c)\), scaling both simple-root coordinates by \(c\),
with \(\nu(D(c))=c^3\).
The operator \((C_\sigma f)(g)=\sigma(f(D(c)^{-1}g))\) consequently satisfies
\(C_\sigma JC_\sigma^{-1}=\eta_q(c)^3J\).
By \citeby[proof of Lemma~6.13]{FeitMS},
\(\Theta^\sigma=\Theta(\delta_\sigma\circ\nu)\) for a linear \(\delta_\sigma\).
Multiplication by \(\delta_\sigma\circ\nu\) commutes with \(J\), so the same
commutator determines the exchange sign on the spin pair.

Let \(\chi\) be the regular branch selected by \(\vartheta\).
It is field-invariant by \citeby[Lemma~6.12]{FeitMS}.
Thus, \((Pf)(g)=f(F_r^{-1}(g))\) preserves its multiplicity-one space,
and \(P^f=1\) gives \(\widehat\chi\) on \(A\).
If \(\sigma\in\HH\) fixes \(\chi\), then \(\eta_q(c)=1\).
Choose \(d\in\F_q^\times\) with \(d^2=c^3\), and put \(g=d^{-1}D(c)\in X\).
Then \(F_r(g)g^{-1}=d^{1-r}\in\{1,z\}\), equal to \((c/r)^3\) as a scalar.
Since \(\chi\) is faithful at \(z\), coefficient transport on its induced space gives
\(C_{g,\sigma}PC_{g,\sigma}^{-1}=\epsilon_\sigma^3P\),
where \((C_{g,\sigma}f)(x)=\sigma(f(g^{-1}x))\).
This is the asserted extension ratio. If it is \(-1\), then \(f\) is even,
so the relation \(P^f=1\) is preserved.

For the semisimple partner, let \(V\) afford \(\widehat\chi\),
\(\Delta=\{e_1-e_2,e_2\}\), and \(E=\langle F_r\rangle\).
For each standard parabolic \(P_I=L_IU_I\), \(I\subseteq\Delta\),
inflate the \(U_I\)-fixed space \(V^{U_I}\) to \(P_I\rtimes E\).
The alternating induced character
\(\Xi=\sum_{I\subseteq\Delta}(-1)^{|I|}
\operatorname{char}\operatorname{Ind}_{P_I\rtimes E}^{A}V^{U_I}\)
restricts to the signed Alvis--Curtis dual of \(\chi\).
The field action preserves every \(P_I,U_I\); their averaging projectors are rational.
Thus, if \(\widehat\chi^\sigma=\lambda_\sigma\widehat\chi\),
then \(\Xi^\sigma=\lambda_\sigma\Xi\).
Corollary~\ref{red:twisted-extraction} gives the semisimple extension with the same ratio.
Alvis--Curtis duality also commutes with diagonal and coefficient actions,
so the exchange signs agree. Lemma~\ref{spinb:diagonal-field} supplies the
stated correction for the other branch of either pair.
\end{proof}
\begin{lemma}[Comparison over a common two-core]\label{spinb:common-two-core}
Let \(\kappa\) be the \(e\)-core of \(\lambda\), with size \(s<e\). With \(b=ew+s\), we write \(h=2a+s<e\). Suppose that the \(e\)-quotient has degree prime to \(p\). The Harish--Chandra comparison has multiplicity \(1\) on the unitary two-quotient of \(\lambda\), by {\rm Lemma~\ref{spinb:hc-pair}}. Each rank-one step \(\lambda_j\to\lambda_{j+1}\) has exchange sign \(\eta_q(c_\sigma)\). If \(f\) is even, the field ratio is \(\epsilon_\sigma\).
If \(\lambda\) and \(\kappa\) have a common two-core \(\operatorname{core}_2(\lambda)=\operatorname{core}_2(\kappa)\), their exchange-sign ratio is \((\sigma(i)/i)^A\), with \(A=K_{ew}+hw\). If \(f\) is even, the field quotient is \(\epsilon_\sigma^A\).
\end{lemma}
\begin{proof}
The common base is \((\rho,\Delta_{t_0})\), with \(|\Delta_{t_0}|=b_0\). Choose one extension \(\widetilde\chi_0\) at the base. Thus, for \(\lambda,\kappa\), the lengths are \((b-b_0)/2\) and \((s-b_0)/2\).
At each step of multiplicity \(1\), the extensions are determined from \(\widetilde\chi_0\). The rank-one factors are \(\eta_q(c_\sigma)\) for the sign. If \(f\) is even, the ratio factor is \(\epsilon_\sigma\). Hence, the base factors from \(\widetilde\chi_0\) cancel in the quotients for \(\lambda,\kappa\).
Their length difference is \(m=ew/2\), so \(w\) is even and \(K_{2m}+hw\equiv m\pmod2\). Thus, the exchange-sign quotient is \(\eta_q(c_\sigma)^m\). In even field degree \(f\), the field-ratio quotient is \(\epsilon_\sigma^m\). Since \(A\equiv m\pmod2\), both formulas follow for \(\lambda,\kappa\).
\end{proof}

If the two-cores of \(\lambda,\kappa\) differ, the joint base is \((a,b)=(k(k+1),K_t)\). With \(a=k(k+1)\) and \(b=K_t\), we put \(m=\lfloor t/2\rfloor\), \(R=\max(k,m)\) and \(h=R-k\).
The wave-front partition \(\Lambda_{\mathrm{wf}}\) of the regular parent is \((2\alpha_1+1,\,2\beta_1-1,\,\ldots,\,2\alpha_R+1,\,2\beta_R-1,\,2\alpha_{R+1}+1)\), where \(\alpha_j=2(k-j+1)_++(t-2j+2)_+\), \(\beta_j=2(k-j+1)_++(t-2j+1)_+\), and \(x_+=\max(x,0)\).
The symplectic bipartition is \((\Delta_k,\Delta_k)\). Thus, truncated induction with \(\Delta_t\) gives the componentwise sum \((\alpha,\beta)\). Thus, the unique dominance maximum is \((\alpha,\beta)\). Each row has coefficient \(1\) in Littlewood--Richardson induction. If \((\mu,\nu)\) occurs in the induction, the type \(B\) \(b\)-function satisfies \(b_B(\alpha,\beta)\le b_B(\mu,\nu)\).
The partition \(\Lambda_{\mathrm{wf}}\) has \(2k+1\) odd sizes of multiplicity \(1\) and \(h\) of multiplicity \(2\). Accordingly, write \(D_j\) for the sizes of multiplicity \(1\), with \(1\le j\le2k+1\) and \(E_l\) for the sizes of multiplicity \(2\), with \(1\le l\le h\).

\begin{lemma}[The grading and the component squares]\label{spinb:component-squares}
Let \(\mathcal D\) be the multiset of parts of \(\Lambda_{\mathrm{wf}}\). Put \(L=\sum_{D\in\mathcal D}K_{(D-1)/2}\). Then, modulo \(2\) \(L\equiv K_t\) and \(L+K_n\equiv K_m\pmod2\).
Assume that the paired multiplicity spaces \(M_l\) are nonsplit. In \(\operatorname{Cl}(W_{\rm nat})\), choose equal-norm volumes \(v_j\) for the single blocks \(D_j\), and \(v_l'\) for one block of each size \(E_l\). Let \(\delta\) be the common norm. If \(S\subseteq\{1,\ldots,2k+1\}\) indexes single blocks with \(|S|\equiv h\pmod2\), we have that the product \(w(S)\) is allowed. Its square satisfies \(w(S)^2=z^{Q(S)}\), with \(Q(S)=\tfrac12\bigl(\textstyle\sum_{j\in S}D_j+\sum_l E_l\bigr)\pmod2\). \(\sum_{|S|\equiv h\ (2)}(-1)^{Q(S)+K_m}=2^k\).
\end{lemma}
\begin{proof}
We calculate the grading sum \(L\) as \(\sum_{j\le R}(K_{\alpha_j}+K_{\beta_j-1})+K_{\alpha_{R+1}}\). While \(t-2j+2>0\), \(\alpha_j=\beta_j+1\). Thus, the summand is  \(\beta_j^2+\beta_j+1\), which is odd. After \(\Delta_t\) ends, equal rows give \(\alpha_j^2\), which is even. If \(t\) is odd and \(R=m\), the final \(\alpha_{R+1}=1\) contributes \(1\) more odd summand. Thus, there are \(\lceil t/2\rceil\) odd summands, and \(\lceil t/2\rceil\equiv K_t\pmod2\).
Since \(n=2k(k+1)+K_t\equiv K_t\pmod4\), substitute \(t=2m,2m+1\) in \(K_t+K_{K_t}\equiv K_m\pmod2\). This gives that \(L+K_n\equiv K_m\pmod2\).

By \citeby[Theorem~24.56 and its following volume-square formula]{MilneClifford}, \(v_av_b=-v_bv_a\) for distinct odd blocks and \(v_D^2=(-1)^{(D-1)/2}\delta\). With \(u=|S|+h\) even, the normalized product \(w(S)\) has square \((-1)^{\binom u2}\delta^{-u}\prod_D v_D^2\), for the selected sizes \(D\). Thus, its sign exponent is \(\sum (D-1)/2+\binom u2\equiv\sum D/2\pmod2\), giving \(Q(S)\).
If \(S,T\) are even, the polar form is \((S,T)\mapsto|S\cap T|\bmod2\). Write \(V_0\subseteq\F_2^{2k+1}\) for the even-subset space. Then, \(V_0^\perp=\langle\mathbf1\rangle\), where \(\mathbf1\) has odd weight. Thus, \(V_0\cap V_0^\perp=0\), so the polar form on \(V_0\) is nondegenerate. Define \(G_Q=\sum_{|S|\equiv h\ (2)}(-1)^{Q(S)}\).
The Gauss sum \(G_Q\) is \(\operatorname{Re}(i^{\sum_l E_l}\prod_j(1+i^{D_j}))\). Indeed, the summand for \(S\) is real exactly when \(|S|\equiv h\pmod2\).
If \(t\le2k\), no paired blocks occur. Let \(N_1,N_3\) count the single sizes congruent to \(1\) and \(3\bmod4\). Their difference is \(N_1-N_3=(-1)^t(2m+1)\). If \(t>2k\), all block sizes have residue \(2t+1\bmod4\). The paired blocks \(E_l\) contribute angle \((-1)^t h\pi/2\) modulo \(2\pi\), and \(h+k=m\). Thus, the real part is \(2^{(2k+1)/2}\cos((2m+1)\pi/4)=2^k(-1)^{K_m}\).
\end{proof}

\begin{lemma}[The faithful multiplicity module]\label{spinb:refined-source}
On the wave front \(\Lambda_{\mathrm{wf}}\), assume either
\(q\equiv1\pmod4\), or \(t=0\) with arbitrary odd \(q\).
In the latter case there are no paired multiplicity spaces, so \(h=0\).
 Let \(\Theta\) be a faithful parent of \(\widetilde X\), regular with quadratic norm self-twist \(\Theta(\eta_q\circ\nu)=\Theta\). Then, each paired multiplicity space \(\mathcal M_i\) at the selected rational class \(\mathcal C\) is nonsplit.
An irreducible character \(\theta_{\rm src}\) of the spin source \(C\) selects a branch \(\chi\) with multiplicity \(1\). The component module \(W_{\rm comp}\) has a model over \(\Q(i)\). The field intertwiner \(F_{\rm comp}\) can be chosen over \(\Q(i)\), with \(F_{\rm comp}^f=1\).
For \(t=0\), take \(F_{\rm comp}=I\).

\end{lemma}
\begin{proof}
Write \(\widetilde T\) for the rational source torus, including \(Z\), the scalar torus. In particular, the \(h\) two-dimensional spaces \(\mathcal M_i\) have independent reflections \(s_i\).
If a factor of \(\widetilde T\) is split, the reflection exchanges exponents \(a_1,a_2\bmod(q-1)\). The character is faithful on \(\langle z\rangle\) exactly when \(a_1+a_2\) is odd. If \(T_i\le\widetilde T\) is nonsplit, the exponent \(b\bmod(q^2-1)\) is odd. The reflection acts by \(b\mapsto qb\). If \(qb\equiv b\pmod{q^2-1}\), \(q+1\mid b\), contrary to odd \(b\).
Thus, each faithful weight \(\tau\) of \(\widetilde T\) has reflection orbit of size \(2^h\), independently of \(\mathcal C\).
The remaining group \(E\) consists of even subsets of \(\{1,\ldots,2k+1\}\). Its commutator on \(\tau\) is \((-1)^{|S\cap T|}\), with zero radical on \(E\). Thus, adjoin scalars \(U(1)\) to the lifts. By \citeby[Theorem~2.3]{PrasadVemuriHeisenberg}, \(A_{\rm tw}\) has one simple complex module. Hence, \(A_{\rm tw}\simeq\operatorname{Mat}_{2^k}(K)\) over a splitting field \(K\subseteq\mathbb C\), since \(\dim_K A_{\rm tw}=2^{2k}\). The lifts for \(\mathcal C\), after scalar corrections, have commutator \((-1)^{|S\cap T|}\).

Thus, by Clifford induction, an irreducible \(V\) faithful at \(z\) has degree \(2^{k+h}\). Given a family label \(\rho\), its component group has order \(2^{2k+h}\), and its generic-degree denominator is \(2^k\). The symbol \(\rho\) gives the denominator \(2^k\). Since Frobenius exchanges the geometric factors \((\rho,\rho)\), the finite label is over \(\F_{q^2}\). The unitary staircase \(\Delta_t\) has denominator \(1\).
Consequently, the sum of class multiplicities \(m_{\mathcal C}\) is \(\sum_{\mathcal C}m_{\mathcal C}=2^{k+h}\), by \citeby[Proposition~15.4 and (11.15)]{Taylor}. Each \(m_{\mathcal C}\) lies in \(2^{k+h}\mathbb Z_{\ge0}\). Hence, exactly one class \(\mathcal C\) contributes one irreducible module \(V\).

On the regular Gelfand--Graev space \(\mathcal H_{\rm ind}\), define \(J_\nu\phi(g)=\eta_q(\nu(g))\phi(g)\). The norm \(\nu\) is \(1\) on the source unipotent group \(U\), so \(J_\nu\) implements the norm twist. On the \(\Theta\)-isotypic part, \(J_\nu\) splits into the parent intertwiner \(J_\Theta\) and an intertwiner \(J_V\) on \(V\).
Translation by a source element \(y\) contributes \(\eta_q(\nu(y))\). Thus, \(V\simeq V\otimes(\eta_q\circ\nu)\). Given a torus weight \(\tau\), its twist lies in \(\langle s_1,\ldots,s_h\rangle\cdot\tau\). The twist is nontrivial on each \(\mathcal M_i\), so each \(s_i\) occurs. A split \(T_i\) would require \(a_1-a_2=(q-1)/2\bmod(q-1)\) and odd \(a_1+a_2\). If \(q\equiv1\pmod4\), this is impossible since \(4\mid q-1\).
Under the other hypothesis \(t=0\), there are no paired factors to test.
 For \(T_i\) nonsplit, \((q-1)b=(q^2-1)/2\bmod(q^2-1)\), equivalently \(b=(q+1)/2\bmod(q+1)\). Hence, all paired spaces \(\mathcal M_i\), \(1\le i\le h\), are nonsplit.
We fix \(\tau|_Z\). The two admissible exponents \(b_l\) differ by \((q^2-1)/2\). Thus, both exponents are congruent modulo \(q-1\) and modulo \(q+1\). \(q+1\mid 2b_l\). Since the factors \(l\) have a common scalar character and \(b_l\equiv(q+1)/2\pmod{q+1}\), the quotients \(2b_l/(q+1)\) are congruent modulo \(q-1\).
Thus, the squares \(\tau_l^2\) are a common norm pullback. On \(Z\), the square is the pullback along \(c\mapsto c^2\). Consequently, the joint weight \(\tau\) has order at most \(2\) on the common norm kernel \(\widetilde T\cap\ker\nu\).

Write \(\widetilde C\) for the rational source centralizer and \(C\) for its spin source. Suppose that \(\nu(\widetilde C)=\F_q^\times\). The quotient \(\widetilde C/C\) is cyclic. On scalars \(Z\), the norm \(\nu\) is squaring. Therefore, a self-twist \(\lambda\ne1\) of \(V\) is quadratic.
Thus, \(\dim_{\mathbb C}\operatorname{End}_C(V)=2\) by \citeby[Lemma~5.2 and Problem~5.3]{IsaacsCT}.
By \citeby[Theorem~6.2]{IsaacsCT}, \(V|_C=V_+\oplus V_-\) with \(\dim V_+=\dim V_-\). A nonsquare-norm element \(y\in\widetilde C\) exchanges the spin branches \(\chi_+,\chi_-\) and fixes the character \(\vartheta\). Thus, the branch multiplicities satisfy \(m_+=m_-\). Their spaces are \(V_+,V_-\). Selecting its character \(\theta_{\rm src}\) gives that branch with multiplicity \(1\).
Suppose instead that \(\nu(\widetilde C)\ne\F_q^\times\). A nonsplit torus \(T_i\) has surjective norm \(\operatorname{Norm}_{\F_{q^2}/\F_q}\), so \(h=0\).
If a single-block class \(\bar x\) is nonidentity, we choose \(v\) and \(x\) with \(vx=-xv\), where \(v\) is a volume product and \(x\) represents \(\bar x\). Choose \(c\) with \(c^{q-1}=-1\) to correct the Frobenius sign. Then, \(y=cx\) has nonsquare norm, a contradiction. Thus, \(\bar x=1\).
On \(C\), the faithful twisted algebra of \(E\) has one module of degree \(2^k\), including the central-character line at \(k=0\). Each branch multiplicity is divisible by \(2^k\), and their sum is \(2^k\). Therefore, the selected character \(\theta_{\rm src}\) gives the unique occurring branch \(\chi\) with multiplicity \(1\). The other branch \(\chi'\) is the diagonal conjugate of \(\chi\). If the spin pair \(\{\chi_+,\chi_-\}\) is absent, we exclude rank \(0\).

Choose models over \(\F_r\) for the quadratic blocks \(D_j,E_l\). In particular, we let \((B_l,B_l')\) be the paired blocks of size \(E_l\). Assign volume norm \(\delta_{\rm vol}\) to the single blocks \(D_j\) and to \(B_l\). If the norm on \(B_l\) is \(\delta_{\rm vol}\), we set the norm on \(B_l'\) to \(-\delta_{\rm vol}\). Changing \(\delta_{\rm vol}\) changes the total discriminant on \(2k+1\) single blocks. Thus, \(\delta_{\rm vol}\) can give the chosen odd space \(W_{\rm nat}\).
The equal-norm volumes are over \(\F_r\), so each normalized even product \(w\) satisfies \(F_r(w)=w\). Since each \(\mathcal M_l\) is nonsplit, Lemma~\ref{spinb:component-squares} gives \(w^2\in\{1,z\}\). Accordingly, set \(F'=\operatorname{Int}(w)F_q\).
On the spin-source quotient for \(\tau\), the torus image \(\overline T\) has exponent \(2\). The corrected volume lifts \(u_i\) have squares in \(\{1,z\}\), after fourth-root corrections on \(\mathcal M_i\). The commutators \([u_i,u_j]\) are central of order at most \(2\).
Indeed, a reflection \(u_i\) inverts its torus coordinate modulo \(Z\). The corresponding commutator \(c_i\) has order at most \(2\), since \(\overline T\) has exponent \(2\). The reflection \(u_i\) inverts \(c_i\), so it fixes \(c_i\). Other reflections \(u_j\) fix \(c_i\), since its support is in factor \(i\). Thus, \(c_i\) is central. Distinct lifts \(u_i,u_j\) satisfy \(u_iu_j=zu_ju_i\), with central involution \(z\).
Thus, the finite group \(G_{\rm comp}\) has class at most \(2\) and exponent dividing \(4\). Write \(J\) for the image on \(W_{\rm comp}\). Then, its center \(Z(J)\) embeds in \(\mu_4\) by Schur's lemma. Let \(A\le G_{\rm comp}\) lie over a maximal abelian \(M\le J\). The scalar character of \(Z(J)\) extends to \(M\), with inflation \(\vartheta_A\) to \(A\). Thus, with scalars \(U(1)\) adjoined, \citeby[Theorem~2.3]{PrasadVemuriHeisenberg} gives \(W_{\rm comp}\simeq\operatorname{Ind}_A^{G_{\rm comp}}\vartheta_A\) over \(\mathbb C\). Its induced matrices lie in \(\Q(i)\). The field map \(F_r\) acts by \(u_i\mapsto u_i\) or \(zu_i\), through its fourth-root correction. If \(t=0\), there are no paired fourth-root corrections and
all volume lifts are defined over \(\F_r\), so take \(F_{\rm comp}=I\).
If \(r\equiv1\pmod4\), the same choice works.
In the remaining case \(q\equiv1\pmod4\), \(f\) is even.
 By \citeby[Lemma~6.12]{FeitMS}, the spin branch \(\chi\) is field-invariant. Since the source \(\theta_{\rm src}\) has multiplicity \(1\), the selected component module \(W_{\rm comp}\) is field-invariant.
Hence, \(\epsilon_F\) is trivial on the radical \(\mathcal R\) of the represented commutator pairing. On \(G_{\rm comp}/\mathcal R\), write \(\eta_F=(-1)^{\epsilon_F}\). By \citeby[Lemma~3.1]{PrasadVemuriHeisenberg}, the \(\eta_F\)-eigenspace in \(\operatorname{End}_{\mathbb C}(W_{\rm comp})\) is spanned by the matrix \(Y\) of a lift \(y\in G_{\rm comp}\). Thus, \(Y\) implements the field action, with \(Y^2\in\{I,-I\}\). If \(F_{\rm comp}=Y\) or \(F_{\rm comp}=iY\) according to the sign of \(Y^2\), \(F_{\rm comp}^2=1\). Thus, \(F_{\rm comp}^f=1\) for even \(f\), with \(F_{\rm comp}\) defined over \(\Q(i)\).
On the quotient \(G_{\rm comp}/\mathcal R\), the map \(F_q\) is the identity. Thus, in the \(F'\)-model, the scalar of \(w\) on the component is \(\xi^{-1}\), of order dividing \(4\). The full field operator \(P_{\rm src}\) on the selected source space has \(P_{\rm src}^f=\xi^{-1}R(w^{-1})\). Choose \(\alpha^f=\xi\), with \(\alpha\in\mu_{4f_2}\). Then, \((\alpha P_{\rm src})^f=R(w^{-1})\), with the original inner carry \(R(w^{-1})\).
\end{proof}
Choose symplectic family labels \(\rho\) with multiset \(\{0,\ldots,2k\}\), as in Lemma~\ref{spinb:refined-source}. Let \(\mathcal O\) be the wave-front class of \(\rho\). If \(\iota\) is a principal Springer pair on \(\mathcal O\), we write \(\mathcal Y_\iota\) for its local-system function on \(\mathcal O\). Choose representatives \(u\in\mathcal U\subseteq\mathcal O^F\). Their generalized Gelfand--Graev characters are \(\Gamma_u\). Accordingly, define \(\Gamma_\iota\) as the weighted sum of \(\Gamma_u\), with weights \(\mathcal Y_\iota(u)\) for \(u\in\mathcal U\), normalized by \citeby[(11.15)]{Taylor}. Consequently, the projection for \(\Gamma_\iota\) distinguishes the selected classes in \(\mathcal O\).

\begin{lemma}[Projection at the wave front]\label{spinb:wave-projector}
Write \(W\) for the ambient Weyl group and \(W(s)w_1F\) for the rational Weyl coset of \(s\). Let \(\widetilde\varphi_\iota\) be the extended Springer character, and \(\widetilde\epsilon\) the Weyl sign. If \(\Theta\) is regular with wave front \(\operatorname{supp}\iota\), 
\(\langle\Gamma_\iota,\Theta\rangle
      =a_\iota\bigl\langle
        R_{\operatorname{Res}^{WF}_{W(s)w_1F}
           (\widetilde\varphi_\iota\widetilde\epsilon)},\Theta
                    \bigr\rangle\),
with normalization {\rm \citebyparen[Corollary~3.14(i)]{SpinDLM}}. In particular, \(a_\iota=|A_\iota|\) for the algebraic component group \(A_\iota\) on \(\operatorname{supp}\iota\). The uniform function \(R\) is the torus-induction average on \(W(s)w_1F\).
\end{lemma}
\begin{proof}
The regular group has type \(B\), so the odd characteristic \(r\) is very good. Thus, \(r\) is acceptable by \citeby[Lemma~6.3(i)]{Taylor}. Since \(r\) is acceptable, we expand \(\Gamma_\iota\) by \citeby[Theorems~11.10 and~11.13, Lemma~11.16]{Taylor}. The expansion indices \(\gamma\) lie in the block of \(\iota\).
The principal cuspidal Levi \(L_0\) is a torus. In particular, at \(y\in WF\), the Weyl average has factor \(|T_y^F|\). Since the identity indicator on \(T_y^F\) is \(|T_y^F|^{-1}\sum_{\theta\in\Irr(T_y^F)}\theta\), the factor \(|T_y^F|\) cancels \(|T_y^F|^{-1}\).
We expand the torus induction functions \(R_{T_y}^{\widetilde X}(\theta)\) and project to \(\mathcal E(\widetilde X,s)\). Thus, \((y,\theta)\) contributes only if \(s\) is conjugate to its dual. Given \(y_0\in W(s)w_1F\), the pair \((y_0,s)\) has \(|W|/|C_{W(s)}(y_0)|\) ambient conjugates, and \(|W(s)|/|C_{W(s)}(y_0)|\) conjugates with fixed \(s\). Consequently, the average has denominator \(|W(s)|\).
With preferred extensions \(\widetilde\varphi_\gamma\), the principal-block projection is
\(a_\iota\sum_{\gamma}\widetilde P^{\,*}_{\iota,\gamma}
     R_{\operatorname{Res}^{WF}_{W(s)w_1F}
                   (\widetilde\varphi_\gamma\widetilde\epsilon)}\)
\citebyparen[Proposition~3.11]{SpinDLM}. For local intersection cohomology, \(\widetilde P^{\,*}\) is the normalized matrix.

If \(\gamma\) contributes against \(\Theta\), \(\dim\operatorname{supp}\gamma\le\dim\mathcal O\) by \citeby[Proposition~3.13]{SpinDLM}. If the dimensions are equal, \(\operatorname{supp}\gamma=\mathcal O\). The Springer fibre dimension \(d_\gamma\) is compared with Weyl-family invariant \(a_\Theta\). The wave-front description in characteristic \(r\) is \citebyparen[Theorem~14.10]{Taylor}, with connected-center proof for \(\Theta\).
If \(\widetilde P^{\,*}_{\iota,\gamma}\ne0\), \(\operatorname{supp}\iota\subseteq\overline{\operatorname{supp}\gamma}\). On a single support \(\mathcal O\), the matrix \(\widetilde P^{\,*}\) is the identity. Thus, only \(\gamma=\iota\) contributes.
The weighted formula in characteristic \(r\) precedes projection to \(\mathcal E(\widetilde X,s)\). Thus, compare supports with \(\mathcal O\) after projection. A normalization change for \(\mathcal Y_\iota\) rescales row \(\iota\) of \(\widetilde P^{\,*}\) by a nonzero scalar \(c_\iota\).
\end{proof}

\begin{lemma}[Separation by Springer coefficients]\label{spinb:springer-separation}
Let \(\theta_{\rm src}\) be as in {\rm Lemma~\ref{spinb:refined-source}}. Then, \(\langle\Gamma_\iota,\Theta\rangle\) from {\rm Lemma~\ref{spinb:wave-projector}} distinguishes classes for \(2^{2k}\) labels.
\end{lemma}
\begin{proof}
The Weyl family \(\mathcal F\) indexes its columns by complementary sets \(A,B\) in \(\{0,\ldots,2k\}\), of sizes \(k+1,k\). We index both rows from \(0\). Then, the increasing entries of \(\alpha,\beta\) are \(A_i-i\) and \(B_j-j\), respectively. The Schur functions \(s_\alpha,s_\beta\) take decreasing rows. The lengths \(R+1,R\) have beta-sets \(A^h=\{0,\ldots,h-1\}\cup(h+A)\) and \(B^h=\{0,\ldots,h-1\}\cup(h+B)\).
The Springer symbol of row \((A,B)\) is \(U,V\). If \(t\le2k\), we apply \(x\mapsto 2x+(t-2k+x)_+\) to the entries of \(A,B\). If \(t\ge2k\), we write \(t=2m+\varepsilon\) and take
\(U=\{4j+\varepsilon:0\le j<h\}\cup(4h+\varepsilon+3A)\) and
\(V=\{4j+1+\varepsilon:0\le j<h\}\cup(4h+\varepsilon+3B)\).
The formulas coincide at \(t=2k\). The gaps within \(U,V\) are at least \(2\). Their combined entries give the distinguished \(u\)-symbol for \(\Lambda_{\mathrm{wf}}\). Thus, \((U,V)\) gives a principal Springer pair on \(\mathcal O\). The associated Weyl bipartition \(\Phi_{A,B}\) has increasing rows \(U_i-2i,V_j-2j\), by the step-two convention \citebyparen[\S\S5.2, 7.2--7.3]{SpinJLS}.

Thus, \(X,Y\) are alphabets of \(R+1,R\) variables, respectively. For the column \((A',B')\), with bipartition \((\alpha',\beta')\), the entry \(\mathsf M_{(A,B),(A',B')}\) is the coefficient of \(s_{\Phi_{A,B}}\) in \(s_{\alpha'}(X^2)s_{\beta'}(Y^2)s_{\Delta_t}(X,-Y)\). Equivalently, in \(-Y\), each variable \(y\) becomes \(-y\).
For the flip \(\tau(v\otimes w)=w\otimes v\) on \(E\otimes E\), the trace of \((x,y)\tau\) is \(\chi_E(xy)\). Thus, a cycle \(c\) of \(xy\) with length \(l\) gives a cycle of length \(2l\), with signed product \(\epsilon(c)\). Hence, the variables are \(X^2,Y^2\). The unitary coset acts by \(-1\) on its coordinates, giving \(s_{\Delta_t}(X,-Y)\).
Preferred extensions and Weyl sign change \(\mathsf M\) to \(D_1\mathsf M P D_2\), with invertible diagonal \(D_1,D_2\) and a column permutation \(P\). Also, \(\Delta_t^{\mathsf t}=\Delta_t\).

We prove that \(\mathsf M\) is signed diagonal. The entry \(\mathsf M_{(A,B),(A',B')}\) is the coefficient at exponents \(U_i-i,V_j-j\) in the alternant expression
\(\frac{\det(x_i^{\,2(A')^h_j})\det(y_i^{\,2(B')^h_j})}
 {\prod_{i<i'}(x_i+x_{i'})\prod_{j<j'}(y_j+y_{j'})}
          s_{\Delta_t}(X,-Y)\).
Since the exponents are even, \(D_X\mid\Delta_X\) and \(D_Y\mid\Delta_Y\).
If \(t\ge2k\), \(t=2R+\varepsilon\). In \(2R+1\) variables \(z_i\), the staircase is \((\prod z_i)^\varepsilon\prod_{i<j}(z_i+z_j)\), by the alternant formula. Thus, \(D_X,D_Y\) cancel, as does the common \(\varepsilon\)-monomial. The cross factors are \(\prod_{i,j}(x_i-y_j)\), up to sign. We order \(X,Y\) as \((z_1,\ldots,z_{2R+1})\), by \(U-\varepsilon,V-\varepsilon\). The first entries are \(0,1,4,5,\ldots,4h-4,4h-3\). The remaining entries are \(4h+3l\), for \(0\le l\le2k\).
Write \(d_1\le\cdots\le d_{2R+1}\) for sorted exponents, each of \(0,2,\ldots,2h-2\) twice, followed by \(2h,2h+2,\ldots,2h+4k\).
Take a prefix \(\mathcal P\), containing \(u\) variables of \(X\) and \(v\) of \(Y\). Then, the target degree on \(\mathcal P\) is \(\sum_{j=1}^{u+v}d_j+uv\). Indeed, a target exponent \(a_j\) is \(d_j+o_j\), with \(o_j\) counting earlier variables from \(Y\) when \(z_j\in X\), and from \(X\) when \(z_j\in Y\). Indeed, the row indices in \(U,V\) give that \(a_j=d_j+o_j\).
In a contributing determinant monomial \(m\), the degree on \(\mathcal P\) is at least \(\sum_{j=1}^{u+v}d_j\). Each of the \(uv\) internal cross factors contributes degree \(1\) to \(\mathcal P\). The target degree on \(\mathcal P\) attains both bounds. Hence, the exponents \(d_j\) occur in order, and each factor \(x_i-y_j\) contributes to its later endpoint \(z_\ell\).
Each single exponent \(d_j\) belongs to its assigned alphabet \(X\) or \(Y\). Each repeated exponent \(d_j=d_{j+1}\) has one occurrence in each alphabet \(X,Y\). Thus, only the increasing determinant monomials \(m\) contribute with one choice for each \(x_i-y_j\). The labels must satisfy \((A,B)=(A',B')\), and the diagonal coefficient is \(\pm1\).

If \(t<2k\), allow row lengths with total \(N\). Put \(g_N(x)=2x+(t-N+1+x)_+\), initially with \(N=2k+1\).
Suppose that \(N>t+1\). The variable \(z_*\) assigned entry \(0\) has target exponent \(0\). If \(z_*=0\), the determinant of its alphabet \(Z_*\in\{X,Y\}\) is \(0\) unless its assigned row contains \(0\).
Consequently, in \((A,B)\) and \((A',B')\), the assignments at \(z_*\) are absent. For each other position \(z\), replace its entry \(a\) by \(a-1\). The even alternants contribute degree \(2\) at each remaining variable \(z\). Then, division by \(\prod_{z\in Z_*\setminus\{z_*\}}z\) leaves degree \(1\) in \(Z_*\setminus\{z_*\}\). The target becomes \(g_{N-1}\) minus the new row index \(i\), since \(g_N(x+1)-2=g_{N-1}(x)\).
At \(N=t+1\), the exponents \(d_j\) are distinct. The staircase formula for \(s_{\Delta_t}\) and the prefix bounds for \(\mathcal P\) are valid for arbitrary row lengths \((|X|,|Y|)\). Thus, \(\mathsf M\) is signed diagonal for all \(t\).

For principal \(\iota\), Lemma~\ref{spinb:wave-projector} expresses \(\langle\Gamma_\iota,\Theta\rangle\) by the weighted class multiplicities on \(\mathcal U\) and the scalar product with \(R_{\operatorname{Res}^{WF}_{W(s)w_1F}(\widetilde\varphi_\iota\widetilde\epsilon)}\), up to fixed row scalar \(c_\iota\ne0\).
Thus, \(\mathsf M\) separates the coefficient vector \(\mathbf c_\rho\) for the symplectic uniform projection on \(\mathcal F\). The coefficients outside \(\mathcal F\) are \(0\).
Suppose that two labels \(\rho,\rho'\) select the same rational class \(\mathcal C\). Their class multiplicities are both \(2^{k+h}\), so weighted multiplicities coincide for every \(\iota\). Hence, \(\mathbf c_\rho=\mathbf c_{\rho'}\), and their uniform projections \(\rho_{\rm unif},\rho'_{\rm unif}\) coincide. Symplectic unipotent labels \(\rho\) are distinguished by uniform projection \(\rho_{\rm unif}\), by \citeby[Proposition 3.12 and Lemma 4.1]{SpinPan}. Thus, \(\rho=\rho'\). The selection is injective, with \(2^{2k}\) labels and \(2^{2k}\) allowed classes. Hence, selection \(\rho\mapsto\mathcal C\) is bijective.
\end{proof}

\begin{lemma}\label{spinb:hc-pair}
Choose the series \(\mathcal E\) of faithful mixed unitary type with \(q\equiv1\pmod4\), and we write \(\rho\) for its symplectic label of rank \(a\), and
\(\lambda\) for its unitary label of size \(b\), with \(n=2a+b\).
Write \(\boldsymbol\lambda_\rho\) for the ordinary relative bipartition
of \(\rho\). Choose either a predecessor
\(\boldsymbol\mu\subset\boldsymbol\lambda_\rho\), with
\(|\boldsymbol\lambda_\rho/\boldsymbol\mu|=1\), or a predecessor
\(\boldsymbol\mu\subset\operatorname{quot}_2(\lambda)\), with
\(|\operatorname{quot}_2(\lambda)/\boldsymbol\mu|=1\).
Write \(\operatorname{quot}_2(\lambda)\) for the unitary two-quotient
of \(\lambda\). We suppose that the predecessor \(\boldsymbol\mu\) has spin branches
\(\theta'_+,\theta'_-\). Write \(s_{\rm pred}(\sigma)\) for their
exchange sign under \(\sigma\), and \(r_{\rm pred}(\sigma)\) for the field ratio on \(\theta'_\delta\), with \(\delta\in\{+,-\}\).
By {\rm Lemma~\ref{spinb:weil-rank-one}}, we have sign
\(s_1(\sigma)=\eta_q(c_\sigma)\). If \(f\) is even, 
\(r_1(\sigma)=\epsilon_\sigma\).
Take source characters \(\psi_+,\psi_-\) and target characters \(\chi_+,\chi_-\) with multiplicity matrix \(M=(m_{ij})\). \(M\) is a permutation matrix. Thus, \(s(\sigma)=s_1(\sigma)s_{\rm pred}(\sigma)\).
On each stabilizer of \(\chi_i\), \(r(\sigma)=r_1(\sigma)r_{\rm pred}(\sigma)\) when \(f\) is even.
For arbitrary odd \(q\), the same conclusions hold for central sign \(+1\) and equal labels
\((\rho,\rho)\) on \(\operatorname{Sp}_{2a}(q)^2\), with \(a>1\),
when \(\rho\) is noncuspidal and the same corner predecessor
\(\rho'\) is chosen in both factors.
In this case the rank-one source is split principal and \(r_1(\sigma)=1\).
\end{lemma}
\begin{proof}
First, we put \(X'=\operatorname{Spin}_{2(n-2)+1}(q)\) and
\(\widetilde X'=\operatorname{GSpin}_{2(n-2)+1}(q)\).
Choose the regular Levi subgroup \(\widetilde L=\mathrm{GL}_2(q)\times\widetilde X'\), common to both steps, with norm
\(\nu_L(A,y)=\det(A)\nu(y)\).
We have residual ranks \((a-1,b)\) in the symplectic step and
\((a,b-2)\) in the unitary step. Write \(\Theta'\) for the
residual regular parent and \(\omega\) for the scalar character on \(\F_q^\times\). In the original mixed series, take \(t^q=-t\) and a cuspidal
\(\beta\in\Irr(\mathrm{GL}_2(q))\) for \((t,-t)\) in the
symplectic step or \((it,-it)\) in the unitary step.
For the added central-sign-\(+1\) case, take \(t\in\F_q^\times\)
and the split principal \(\beta\) for \((t,-t)\); the residual
symplectic labels are \((\rho',\rho')\).

Consequently, \(t(-t)=-t^2\) and \((it)(-it)=t^2\).
Write \(\omega_\beta\) for the scalar character of \(\beta\). Consequently, \(\omega_\beta=\omega\eta_q\) in the first step and \(\omega_\beta=\omega\) in the second.

Put \(L=\ker(\det\cdot\nu)\) and
\(L_+=\{(A,y)\in L:\det(A)\in(\F_q^\times)^2\}\).
We have a surjective homomorphism
\(\pi:\mathrm{SL}_2(q)\times X'\times\F_q^\times\longrightarrow L_+\),
with \(\pi(x,y,c)=(cx,c^{-1}y)\) and
\(\ker\pi=\langle(-I,z,-1)\rangle\).
Indeed, we set \(c^2=\det A\) for \((A,y')\in L_+\), which gives
the preimage \((c^{-1}A,cy',c)\).
Write \(\tau_+,\tau_-\) for the rank-one branches of \(\beta\),
and \(\theta'_+,\theta'_-\) for the branches of \(\Theta'\).
Write \(\vartheta\) for the scalar character on \(c\in\F_q^\times\) in \((\beta\boxtimes\Theta')\circ\pi\). \(\vartheta=\eta_q\) in either symplectic step and \(\vartheta=1\)
in the unitary step \((a,b-2)\).
At \((-I,z,-1)\), the three central scalars are
\((-1,-1,1)\) in the original cases and
\((\eta_q(-1),1,\eta_q(-1))\) in the added case.
Their product is \(1\).
 Thus, \(\ker\pi\le\ker(\tau_\epsilon\boxtimes\theta'_\delta\boxtimes\vartheta)\) for \(\epsilon,\delta\in\{+,-\}\). Write \(\alpha_{\epsilon,\delta}\) for the descended character on \(L_+\), and the quotient \(L/L_+\simeq C_2\) acts by \((\epsilon,\delta)\mapsto(-\epsilon,-\delta)\).
Hence, we have two orbits \(\mathcal O_s\), each of size \(2\),
with \(s=\epsilon\delta\). Whenever \((\epsilon,\delta)\in\mathcal O_s\), we put
\(\psi_s=\operatorname{Ind}_{L_+}^L\alpha_{\epsilon,\delta}\).
By \citeby{Clifford1937}, \(\psi_+,\psi_-\in\Irr(L)\).
\(s_\psi(\sigma)=s_1(\sigma)s_{\rm pred}(\sigma)\) on \(\{\psi_+,\psi_-\}\).

We extend the rational character \(\vartheta\) to the field group with \(\widehat\vartheta(F_r)=1\). Choose the full field operators
\(\Phi_1,\Phi'\) on the factors \(V_{\tau_\epsilon},V_{\theta'_\delta}\). We keep the original powers \(\Phi_1^f,(\Phi')^f\). The tensor operator \(\Phi_1\otimes\Phi'\), followed by induction
from \(L_+\), has ratio \(r_1(\sigma)r_{\rm pred}(\sigma)\)
whenever \(\sigma\) fixes both factors.
For the added split source, Lemma~\ref{spinb:weil-rank-one} gives
\(r_1=1\) on either branch: if \(f\) is even, its central scalar
\(\eta_q(-1)=1\), so the companion diagonal root is \(1\).

With even \(f\), we have \(\eta_q(c_\sigma)=1\) on \(\{\tau_+,\tau_-\}\). Thus, \(\operatorname{Stab}_{\HH}(\psi_s)\le\operatorname{Stab}_{\HH}(\tau_\epsilon,\theta'_\delta)\).
If \(f\) is odd, choose field extensions of \(\theta'_\delta\)
with value field \(\mathbb Q(\theta'_\delta)\) by \citeby[Lemma~6.13]{FeitMS}. Choose the corresponding extension \(\widehat\tau_\epsilon\) from \textup{Lemma~\ref{spinb:weil-rank-one}}.
Write \(\mathcal S\) for the coefficient stabilizer of \(\psi_s\),
and \(\mathcal S_0\) for its subgroup fixing both factors
\(\tau_\epsilon,\theta'_\delta\). Consequently, \([\mathcal S:\mathcal S_0]\le2\).
Choose the induced extension \(\widehat\psi_s^0\), with
\((\widehat\psi_s^0)^\sigma=\widehat\psi_s^0\) for \(\sigma\in\mathcal S_0\).
Since the field quotient \(C\) has odd order dividing \(f\),
by Lemma~\ref{spinb:odd-torsor}, we obtain the extension
\(\widehat\psi_s\) fixed by \(\mathcal S\), including a simultaneous
exchange of \(\tau_\epsilon,\theta'_\delta\).
Thus, \(r_{\widehat\psi_s}(\sigma)=1\) for \(\sigma\in\mathcal S\).

Write \(\Theta\) for the target regular parent on \(\widetilde X\), with connected algebraic center \(\Z(\widetilde{\mathbf X})\), and we write \(\widetilde s\in\mathrm{GSp}_{2n}(q)\) for the dual label of \(\Theta\), with connected centralizer \(\mathbf C^*\). In the original cases, the centralizer induction uses
\(\mathrm{GL}_1(q^2)\) and a smaller symplectic or unitary factor
\(H'\). In the added split case it uses \(\mathrm{GL}_1(q)^2\)
and \(\operatorname{Sp}_{2a-2}(q)^2\).
Take the trivial unipotent label on these linear tori.

Write \(W_m=C_2\wr\mathfrak S_m\) as relative Weyl group. Write \(b_{\boldsymbol\mu,\boldsymbol\lambda}\) for the branching coefficient along \(W_{m-1}\le W_m\), and \(b_{\boldsymbol\mu,\boldsymbol\lambda}=1\) for \(\boldsymbol\mu\subset\boldsymbol\lambda\) with \(|\boldsymbol\lambda/\boldsymbol\mu|=1\).
By Jordan comparison in \(\widetilde X\), \(\langle R_{\widetilde L}^{\widetilde X}(\beta\boxtimes\Theta'),\Theta\rangle=1\).
In the added case, branching in each symplectic factor has
coefficient \(1\), so their product is again \(1\).

We have a corner predecessor \(\boldsymbol\mu\) for every
noncuspidal \(\boldsymbol\lambda\).

Put \(I=R_{\widetilde L}^{\widetilde X}(\beta\boxtimes\Theta')\)
and \(m_{ij}=\langle\chi_i,R_L^X(\psi_j)\rangle\), with
\(i,j\in\{+,-\}\). \(\nu(\widetilde P)=\F_q^\times\) for the regular parabolic \(\widetilde P\). Hence, \(I|_X=R_L^X((\beta\boxtimes\Theta')|_L)\).
Since \(\widetilde X/X\simeq\F_q^\times\) is cyclic, its regular character is
\(\sum_{\delta\in\Irr(\F_q^\times)}\delta\).
By \citeby[Lemma~5.2]{IsaacsCT} on \(X\), \(\sum_{i,j}m_{ij}
  =\sum_{\delta\in\Irr(\F_q^\times)}
       \langle\Theta(\delta\circ\nu),
          R_{\widetilde L}^{\widetilde X}
               (\beta\boxtimes\Theta')\rangle=2\).
The similitude multiplier satisfies
\(\mu(c\widetilde s)=c^2\mu(\widetilde s)\ne0\), so
\(c\widetilde s\) can be conjugate to \(\widetilde s\) only if \(c^2=1\).
Choose the twists for \(c=1,-1\), which fix both \(\Theta\) and \(\beta\boxtimes\Theta'\). Therefore, \(\mathcal E(\widetilde X,c\widetilde s)\ne\mathcal E(\widetilde X,\widetilde s)\) for \(c^2\ne1\).
By diagonal conjugation, \(m_{ij}=m_{-i,-j}\).
Consequently, \(\sum_jm_{ij}=1\) and \(\sum_im_{ij}=1\). \(M\) is a permutation matrix, since
\(m_{ij}\in\mathbb Z_{\ge0}\).

In the original unitary step, a coefficient power \(k\) gives
\((it)^k/(it^k)=i^{k-1}\in\{1,-1\}\).
Consequently, the sign \(i^{k-1}\) selects the common quadratic self-twist
\(\delta_{\rm quad}\) when \(i^{k-1}=-1\), and the trivial twist when
\(i^{k-1}=1\).
Write \(P_X(\sigma),P_L(\sigma)\) for the branch permutation
matrices on \(\chi_i,\psi_j\). By conjugation and coefficient action on \(I|_X\), \(P_X(\sigma)M=MP_L(\sigma)\).
Thus, we have the same sign \(s(\sigma)\) on \((\chi_i,\psi_j)\) with \(m_{ij}=1\).

Finally, induce \(\widehat\psi_j\) through the field-stable parabolic.
For \(m_{ij}=1\), its base restriction contains \(\chi_i\) once;
\(\chi_i\) is field-invariant by \cite[Lemma~6.12]{FeitMS}.
Lemma~\ref{red:cyclic-coprime-extension}, with coefficient \(1\),
selects \(\widehat\chi_i\). Induction commutes with coefficient
operations and field-quotient twists, so
\(r_{\chi_i}(\sigma)=r_{\psi_j}(\sigma)\) on their common stabilizer.
\(K_n-K_{n-2}=2n-1\) is odd. Hence, the sign \(\eta_q(c_\sigma)\) gives one parity change for \(n\mapsto n-2\) in both steps.
\end{proof}
\begin{lemma}\label{spinb:single-source}
Choose \(k>0\), \(a=k(k+1)\), and \(q=r^f\) with odd prime \(r\).
With \(D=\operatorname{SO}_{4a+1}(q)\), we put \(S=\Omega_{4a+1}(q)\) and \(X=\operatorname{Spin}_{4a+1}(q)\).
Write \(\rho_q\) for the symplectic cuspidal label on
\(\operatorname{Sp}_{2a}(q)\).
Take \(\Theta\in\mathcal E(D,s)\subseteq\Irr(D)\), with \(|s|=2\) and ordered labels \((\rho_q,\rho_q)\),
and write \(\Theta|_S=\chi_++\chi_-\).
We have rational extensions \(\widehat\chi_+,\widehat\chi_-\) to the ordinary field group \(\widehat S\) of \(S\), with
\(\widehat\chi_\pm|_S=\chi_\pm\).
When \(q\equiv3\bmod4\), we choose a faithful involution series \(\mathcal E_X\subseteq\Irr(X)\) with cuspidal label \(\rho_{q^2}\) on \(\operatorname{Sp}_{2a}(q^2)\).
Write \(\theta_+,\theta_-\in\Irr(X)\) for its two spin branches.
If \(4\mid\operatorname{ord}_p(q)\), we have full field extensions
\(\widehat\theta_+,\widehat\theta_-\) on the ordinary field group \(\widehat X\),
with \(\theta_\pm^\sigma=\theta_\pm\) and
\(\widehat\theta_\pm^\sigma=\widehat\theta_\pm\) for \(\sigma\in\HH\).
\end{lemma}
\begin{proof}
First, choose the partition \(\Lambda=(4k+1,4k-1,\ldots,5,3,1)\),
with \(2k+1\) distinct odd parts.
If \(t=0\), the truncated induction of \((\Delta_k,\Delta_k)\) with itself has partition \(\Lambda\), by Section~\ref{spinb:unitary-phases}.
Take Jordan blocks \(V_j\) of \(\Lambda\), with \(\dim V_j=2j+1\) for \(0\le j\le2k\). Choose their volumes \(u_j\in\operatorname{Cl}(V_j)\)
\citebyparen[\S24.h]{MilneClifford}.
Choose models over \(\F_r\), with equal volume norms on \(V_j\), by Lemma~\ref{spinb:component-squares}.
Write \(E\) for the group of normalized products \(U_v\)
and central involution \(z\).
\(E/\langle z\rangle\simeq V=\{v\in\F_2^{2k+1}:\sum_jv_j=0\}\). Write the quotient map as \(\pi_E:E\to V\), with \(\pi_E(U_v)=v\).
\(U_v\) satisfy \(F_r(U_v)=U_v\)
and \(U_v^2\in\langle z\rangle\), with \(\nu(U_v)=1\).
Given \(i\ne j\), \(u_i u_j=z u_j u_i\) by \citeby[Theorem~24.56(b)]{MilneClifford}.
Thus, the even products satisfy \(U_vU_{v'}=z^{v\cdot v'}U_{v'}U_v\).
Since \(V^\perp=\langle(1,\ldots,1)\rangle\) and \(2k+1\) is odd, the form on \(V\) is nondegenerate.
Choose \(w\in E\) for the component of rational class
\(\mathcal C\), and put \(F'=\operatorname{Int}(w)F_q\).

Write \(C_{\rm src}\le D\) for the source centralizer for \(\Lambda\),
and \(\vartheta_{\rm sp}:D\to\{1,-1\}\) for the spinor character,
with \(\ker\vartheta_{\rm sp}=S\).
We have component order \(|V|=2^{2k}\) in \(D\), and we have denominators \((2^k,2^k)\) for \((\rho_q,\rho_q)\).
Consequently, \(\sum_{\mathcal C}m_{\mathcal C}=1\)
by \citeby[Proposition~15.4 and (11.15)]{Taylor}.
Write \(m_{\mathcal C}\) for the source contribution at \(\mathcal C\), and we have one contributing class \(\mathcal C\), with a multiplicity
line \(\mathcal L\) for \(C_{\rm src}\).
\(\Theta\vartheta_{\rm sp}=\Theta\).
On the source space \(\operatorname{Ind}_U^D\theta_U\), we choose
\((J_{\rm sp}f)(g)=\vartheta_{\rm sp}(g)f(g)\).
\(\vartheta_{\rm sp}|_U=1\), since \(U\) is unipotent.
Whenever \(c\in C_{\rm src}\), we write \((L_cf)(g)=f(c^{-1}g)\). Thus, \(J_{\rm sp}L_cJ_{\rm sp}^{-1}=\vartheta_{\rm sp}(c)L_c\).
Write \(\lambda_{\mathcal L}\) for the linear character on \(\mathcal L\).
By the unique occurrence of \(\mathcal L\), \(\lambda_{\mathcal L}=\lambda_{\mathcal L}(\vartheta_{\rm sp}|_{C_{\rm src}})\).
Consequently, \(\vartheta_{\rm sp}|_{C_{\rm src}}=1\).

We suppose that \(\bar w=w\langle z\rangle\ne0\) in \(V\).
Fix \(y\in E\) with \([w,y]=z\) by the nondegenerate form on \(V\), and \(F'(y)=zy\) and \(F'(zy)=y\).
Thus, the natural image \(\bar y\in C_{\rm src}\) is rational,
with \(\vartheta_{\rm sp}(\bar y)=-1\).
We contradict \(\vartheta_{\rm sp}|_{C_{\rm src}}=1\).
Hence, we choose \(\bar w=0\) and \(w=1\).
We have a sign character \(\lambda_{\mathcal L}\) on \(V\),
with \(\mathbb Q(\lambda_{\mathcal L})=\mathbb Q\).
Write \(D_j(c)\) for the grading on \(V_j\), with \(\nu(D_j(c))=c^{K_j}\) and \(K_j=j(j+1)/2\).
Consequently, we have norm \(\nu(D(c))=c^L\), with
\(L=\sum_{v=1}^k(K_{2v}+K_{2v-1})=4\sum_{v=1}^k v^2\).
Write \(\mathcal G=\operatorname{Gal}(\mathbb Q^{\rm ab}/\mathbb Q)\).
When \(\sigma\in\mathcal G\), we write \(\sigma(\zeta_r)=\zeta_r^{c_\sigma}\),
with \(c_\sigma\in\F_r^\times\) and primitive \(\zeta_r\) of order \(r\).
When \(c=c_\sigma\), we choose
\(D_0(c)=c^{-L/2}D(c)\), with \(\nu(D_0(c))=1\).
\(F_r(c^{-L/2})=c^{-L/2}\) and \([D_0(c),U_v]=1\).
\(\Phi^f=1\) on the source, since \(w=1\).

We fix \(d\in D\setminus S\). Since \(C_{\rm src}\le S\),
we have two conjugate source pairs \((U,\theta_U)\) and \((U^d,\theta_U^d)\)
on \(S\).
By \citeby[Lemma~5.2]{IsaacsCT}, \(\langle\operatorname{Ind}_U^S\theta_U,\chi_++\chi_-\rangle_S
 =\langle\operatorname{Ind}_U^D\theta_U,\Theta\rangle_D=1\).
Hence, the chosen source \(\theta_U\) selects one branch \(\chi_+\) with multiplicity \(1\).
Take its isotypic space \(V_{\chi_+}\).
The coefficient operator \(T_\sigma\) from \(D_0(c_\sigma)\) satisfies
\(T_\sigma(V_{\chi_+})=V_{\chi_+}\) and \(\Phi T_\sigma=T_\sigma\Phi\).
Thus, we obtain a full extension \(\widehat\chi_+\), with
\(\widehat\chi_+^\sigma=\widehat\chi_+\) for \(\sigma\in\mathcal G\).
We have rational values on \(\widehat\chi_+\), and we obtain the other branch \(\chi_-\) from the conjugate source \(\theta_U^d\).
\(F_r(d)d^{-1}\in S\), since \(\vartheta_{\rm sp}\)
is field-invariant. Thus, \(d\) normalizes the field group \(\widehat S\),
and we choose \(\widehat\chi_-=\widehat\chi_+^d\).
We have rational extensions \(\widehat\chi_+,\widehat\chi_-\).

In the faithful case, choose the regular
\(\operatorname{GSpin}_{4a+1}(q)\)-parent above
\(\theta_++\theta_-\), with scalar character \(\omega(-1)=-1\).
Its quadratic norm self-twist is the one giving these two constituents.
The wave front above has \(t=h=0\), so the arbitrary-odd-\(q\)
case of Lemma~\ref{spinb:refined-source} applies.
It gives the unique contributing class, a component model over
\(\Q(i)\), and multiplicity-one source characters selecting the
spin branches; when only one branch occurs on the chosen source,
the other is its diagonal conjugate.

The correction \(D_0(c_\sigma)\) constructed above has norm \(1\),
is defined over \(\F_r\), and centralizes the volume group \(E\).
Since \(4\mid p-1\), \(\HH\) fixes the component matrices.
Thus the corrected coefficient transport preserves each selected
source and its multiplicity-one spin constituent \(\theta_\pm\).
The component field intertwiner is \(I\); the scalar normalization
at the actual inner field power is retained as in
Lemma~\ref{spinb:refined-source}.
Finally \(q\equiv3\pmod4\) makes \(f\) odd, so
\cite[Lemma~6.13]{FeitMS} supplies full field extensions with
\(\Q(\widehat\theta_\pm)=\Q(\theta_\pm)\).
They are therefore \(\HH\)-fixed.
\end{proof}

\begin{lemma}\label{spinb:equal-source-step}
Choose the involution series \(\mathcal E\) of rank \(2a\), with \(a\ge1\), and we put \(X=\operatorname{Spin}_{4a+1}(q)\) and \(\widetilde X=\operatorname{GSpin}_{4a+1}(q)\).
Take spin branches \(\chi_+,\chi_-\in\Irr(X)\), with equal labels \((\rho,\rho)\) and central sign \(+1\).
We have coefficient sign \(s(\sigma)=\eta_q(c_\sigma)^a\) on
\(\{\chi_+,\chi_-\}\).
Take field extensions \(\widehat\chi_+,\widehat\chi_-\),
with \(r_{\widehat\chi_\pm}(\sigma)=1\) on \(\operatorname{Stab}_{\HH}(\chi_\pm)\).
When \(q\equiv3\bmod4\) and \(4\mid\operatorname{ord}_p(q)\),
we have the same sign \(s(\sigma)=\eta_q(c_\sigma)^a\) for the faithful
pair \(\theta_+,\theta_-\) with exchanged eigenspaces.
Choose extensions \(\widehat\theta_+,\widehat\theta_-\), with
\(r_{\widehat\theta_\pm}(\sigma)=1\) on \(\operatorname{Stab}_{\HH}(\theta_\pm)\).
\end{lemma}
\begin{proof}
First take central sign \(+1\). For \(a>1\) and noncuspidal
\(\rho\), choose the same corner predecessor \(\rho'\) on both
symplectic factors. Apply the split-principal case of
Lemma~\ref{spinb:hc-pair}, with
\(\widetilde L=\mathrm{GL}_2(q)\times\operatorname{GSpin}_{4a-3}(q)\).
A common central change uses \(\xi\circ\det\) and
\(\xi\circ\nu\), whose tensor is trivial on \(L\).
The lemma gives
\(s_\rho(\sigma)=\eta_q(c_\sigma)s_{\rho'}(\sigma)\)
and preserves the field-extension ratio, since \(r_1=1\).
For odd \(f\), the same ratio \(1\) also follows from
\cite[Lemma~6.13]{FeitMS}.

If the cuspidal rank is \(a_0=k(k+1)>0\), there are \(a-a_0\) steps from Lemma~\ref{spinb:single-source}, with even \(a_0\) and base sign \(1\).
Consequently, the final sign is \(\eta_q(c_\sigma)^{a-a_0}=\eta_q(c_\sigma)^a\).
With principal support of \(\rho\), we instead take the base \(a=1\)
in the Siegel Levi of \(\operatorname{Spin}_5(q)\).
We have Jordan pairs \((1,1)\) and \((\operatorname{St},\operatorname{St})\).
On each \(\operatorname{Sp}_2(q)\), we have the flag character
\(\operatorname{Ind}_{B_1}^{\operatorname{Sp}_2(q)}1=1+\operatorname{St}\).
Thus, we have multiplicity \(1\) at \((1,1),(\operatorname{St},\operatorname{St})\).
Choose the Siegel Levi \(L_{\rm S}\le\operatorname{Spin}_5(q)\) and its determinant kernel \(L_{{\rm S},0}\). Choose the split pair \(\tau_+,\tau_-\) on \(L_{{\rm S},0}\), with source columns \(\psi_+,\psi_-\).
We again obtain a permutation matrix \(M\), with base exponent \(1\).
The principal rank-one extensions from Lemma~\ref{spinb:weil-rank-one}
have ratio \(1\); multiplicity-one Siegel induction retains it.
The remaining \(a-1\) steps give \(\eta_q(c_\sigma)\eta_q(c_\sigma)^{a-1}
=\eta_q(c_\sigma)^a\).

Take central sign \(-1\), with \(q\equiv3\bmod4\) and \(4\mid\operatorname{ord}_p(q)\). Choose the cuspidal character \(\beta\in\Irr(\mathrm{GL}_2(q))\) for the conjugate pair \((t,-t)\).
At \(-I\), we have scalar \(-\eta_q(-1)=1\) on the rank-one branches \(\tau_+,\tau_-\).
We have scalars \((-1,\eta_q(-1))=(-1,-1)\) on \((z,-1)\).
Consequently, we have kernel scalar \(1\).
We obtain four characters \(\alpha_{\epsilon,\delta}\in\Irr(L_+)\).
We have branching coefficient \(b=1\) in the exchanged factor \(\operatorname{Sp}_{2a}(q^2)\).
Thus, we obtain sign \(\eta_q(c_\sigma)\) at every step \(a\mapsto a-1\).
When \(a_0>0\), choose the cuspidal source \(\theta_{\rm src}\) of Lemma~\ref{spinb:single-source}. When \(a_0=0\), we take regular and semisimple pairs \((\chi_{{\rm reg},\pm},\chi_{{\rm ss},\pm})\) from Lemma~\ref{spinb:rank-two-start}.
At \(a=1\), we have grading \(D(c)=T_1(c^2)T_2(c)\),
with \(\nu(D(c))=c^3\) and sign \(\eta_q(c_\sigma)\).
Choose \(\mathsf D_X\) from rational parabolics \(P_I\), including when \(q\equiv3\bmod4\).
\(\sigma(\mathsf D_X\chi)=\mathsf D_X(\chi^\sigma)\),
so we have the same sign \(\eta_q(c_\sigma)\) on \(\chi_{{\rm reg},\pm},\chi_{{\rm ss},\pm}\).
We again obtain exponent \(a\) by the rank steps \(a\mapsto a-1\).
Since \(q\equiv3\bmod4\), we have odd \(f\). By \citeby[Lemma~6.13]{FeitMS}, \(r_{\widehat\theta_\pm}(\sigma)=1\) on \(\operatorname{Stab}_{\HH}(\theta_\pm)\).
\end{proof}
\begin{proposition}
\label{spinb:odd-unitary-phases}
Suppose that \(q\equiv1\bmod4\) and that \(d=2e\), with \(e\) odd. Let \(\mathcal E\) be the faithful series with labels \((\rho,\lambda)\).
Write \(k(k+1)\) for the cuspidal rank of \(\rho\).
In particular, \(\theta_{\rm src}\) has multiplicity \(1\) by {\rm Lemmas~\ref{spinb:refined-source} and~\ref{spinb:springer-separation}}.
On \(\theta_{\rm src}\), we have that the field operator \(P_{\rm src}\) is from {\rm Lemma~\ref{spinb:refined-source}}.
The steps \(a\mapsto a+1\) and \(b\mapsto b+2\) are from {\rm Lemma~\ref{spinb:hc-pair}}.
The pair \((\tau_+,\tau_-)\) is exceptional by {\rm Lemma~\ref{spinb:weil-rank-one}}.
In particular, \(-I\in\mathrm{SL}_2(q)\) acts by \(-1\) on both \(\tau_+,\tau_-\).
On the scalar coordinate \(c\in\F_q^\times\),
we have character \(\eta_q(c)\) for \(a\mapsto a+1\) and \(1\) for \(b\mapsto b+2\).
We have exchange sign \(s_{\mathcal E}(\sigma)=(\sigma(i)/i)^{K_n+K_k}\).
On \(\operatorname{Stab}_{\HH}(\chi_\pm)\), we choose full field extensions \(\widehat\chi_\pm\) with ratio \(r_{\widehat\chi_\pm}(\sigma)=\epsilon_\sigma^{K_n+K_k}\).
Set \(b=ew+s\) and \(h=2a+s<e\), with \(s<e\). By {\rm Lemma~\ref{spinb:common-two-core}}, we write \(\kappa=\operatorname{core}_e(\lambda)\).
Then, \((\rho,\kappa)\) is the residual label and \(\eta\) is the active character of \(p'\)-degree.
By {\rm Proposition~\ref{spinb:odd-negative}}, \(s_{\mathcal E}(\sigma)=s_{\rm act}(\sigma)s_{\rm res}(\sigma)\)
and \(r_{\widehat\chi_\pm}(\sigma)=r_{\rm act}(\sigma)r_{\rm res}(\sigma)\).
\(\operatorname{core}_2(\lambda)\ne\operatorname{core}_2(\kappa)\) is allowed.
\end{proposition}
\begin{proof}
At \((a,b)=(k(k+1),K_t)\), we choose the joint base class \(\mathcal C\) and component representative \(w\),
with \(w^2=z^Q\) and \(Q\in\{0,1\}\).
By Lemma~\ref{spinb:refined-source}, we choose \(\widetilde C\) as rational source centralizer and \(C=\ker(\nu|_{\widetilde C})\) as spin source.
Suppose that \(\nu(\widetilde C)=\F_q^\times\).
On the two irreducible source modules \(V_+,V_-\), we have scalar operators \(w|_{V_\pm}=\omega_\pm I\).
When \(h>0\), \(w|_{\widetilde T}=s_1\cdots s_h\). Choose torus weight \(\tau\), with free orbit \(\langle s_1,\ldots,s_h\rangle\cdot\tau\) of size \(2^h\).
When \(h=0\), we have single-block vector \(\bar w\ne0\). Since \(V_0\cap V_0^\perp=0\), fix \(y\) with \([w,y]=z\).
Thus, we have noncentral \(w\) and opposite scalars \(\omega_-=-\omega_+\).
We find \(\omega_\pm^2=(-1)^Q\).
Consequently, we have coefficient sign \((\sigma(i)/i)^Q\) on \(\omega_+,\omega_-\).
Choose the grading operator \(D(c_\sigma)\), with \(\nu(D(c_\sigma))=c_\sigma^L\), and \([D(c_\sigma),C]=1\).
Thus, the correction to \(\ker\nu\) contributes sign \(\eta_q(c_\sigma)^L\).
We obtain \(s_{\mathcal E}(\sigma)=(\sigma(i)/i)^Q\eta_q(c_\sigma)^L\).
When \(\nu(\widetilde C)\ne\F_q^\times\), \(h=0\) and trivial component \(w=1\).
\(Q=0\). Choose \(\delta\in\widetilde X\) with \(\eta_q(\nu(\delta))=-1\), and \(\chi_-=\chi_+^\delta\).
Thus, we again have \(s_{\mathcal E}(\sigma)=(\sigma(i)/i)^Q\eta_q(c_\sigma)^L\).

With even \(f\), we choose correction \(u^{-1}D(c_\sigma)\),
where \(u^2=c_\sigma^L\) in \(\F_q\).
We have \(D(c_\sigma)\) over \(\F_r\).
Since \(c_\sigma\in\F_r^\times\), \(F_r(u)/u=c_\sigma^{L(r-1)/2}=\epsilon_\sigma^L\).
Thus, the field commutator for \(u^{-1}D(c_\sigma)\) has sign \(\epsilon_\sigma^L\).
By Lemma~\ref{spinb:refined-source}, \(P_{\rm src}^f=\xi^{-1}R(w^{-1})\). Fix \(\alpha P_{\rm src}\), with \(\alpha^f=\xi\), \(\xi^2=(-1)^Q\) and \(\alpha\in\mu_{4f_2}\). Thus, \((\alpha P_{\rm src})^f=R(w^{-1})\).
When \(v_2(p-1)=v_2(f)+1\), we have \(p\equiv1\bmod4\)
and nonsquare \(r\) modulo \(p\).
We fix \(\alpha\in\mu_{2f_2}\) when \(Q=0\).
When \(Q=1\), \(|\alpha|=4f_2\).
By quadratic reciprocity, \(\sigma(\alpha)/\alpha=\epsilon_\sigma^Q\).
Thus, we have complete field ratio \(\epsilon_\sigma^{L+Q}\).
With odd \(f\), we choose extensions \(\widehat\chi_\pm\) with \(\mathbb Q(\widehat\chi_\pm)=\mathbb Q(\chi_\pm)\)
by \citeby[Lemma 6.13]{FeitMS}.
In the complementary domain \(4f_2\mid p-1\),
we have square \(r\) modulo \(p\).
\(\sigma(\alpha)=\alpha\), \(\sigma(i)=i\) and \(F_{\rm comp}^\sigma=F_{\rm comp}\) for \(\sigma\in\HH\).
Also, we have square \(c_\sigma\) in \(\F_r^\times\).
Thus, we have coefficient factor \(1\) and field ratio \(1\) there.

Choose \(v_2(p-1)=v_2(f)+1\).
With odd \(f\), \(\sigma\in\HH\) with \(\sigma(i)/i=-1\) on the pair \(\chi_+,\chi_-\).
With even \(f\), we have \(\sigma\) stabilizing \(\chi_\pm\), with \(\epsilon_\sigma=-1\).
Write \(\lambda_F=\lambda_{F,2}\lambda_{F,\rm odd}\) for a field-quotient character \(\lambda_F\). \(\lambda_{F,2}^\sigma=\lambda_{F,2}\) and odd order \(|\lambda_{F,\rm odd}^\sigma/\lambda_{F,\rm odd}|\). Thus, \(\lambda_F^\sigma/\lambda_F\ne-1\). Consequently, the sign after the \(\lambda_F\)-twist is \(\epsilon_\sigma^{L+Q}\).
Write \(E_\rho\in\F_2\) for the exponent after subtraction of \(K_n\).
By Lemma~\ref{spinb:component-squares}, \(E_\rho=Q+K_m\) at \((a,b)=(k(k+1),K_t)\).
\((a,n)\mapsto(a+1,n+2)\) for symplectic label \(\rho\). \((b,n)\mapsto(b+2,n+2)\) for unitary label \(\lambda\).
Thus, in both steps \(K_{n+2}-K_n=2n+3\equiv1\bmod2\).
By Lemma~\ref{spinb:hc-pair}, we have exponent \(1\) per step. Hence, we have constant \(E_\rho\) along \(a\mapsto a+1\) and \(b\mapsto b+2\).

In family \(\mathcal F\), take absolute defect \(2j+1\).
We have cuspidal rank \(j(j+1)\) and \(\binom{2k+1}{k-j}\) labels of defect \(2j+1\).
With \(j<k\), we assume inductively that \(E_\rho=K_j\).
Thus, we have known exponents \(E_\rho\) except for the cuspidal label \(\rho_{\rm cusp}\).
By Lemma~\ref{spinb:springer-separation}, each allowed class \(\mathcal C\) corresponds to one label \(\rho\).
By Lemma~\ref{spinb:component-squares}, \(\sum_{\mathcal C}(-1)^{Q(\mathcal C)+K_m}=2^k\).
We find \(\sum_{j=0}^k\binom{2k+1}{k-j}(-1)^{K_j}=2^k\).
Consequently, \(E_{\rho_{\rm cusp}}=K_k\).
To verify the sum \(2^k\), we write \((-1)^{K_j}=\operatorname{Re}((1+i)i^j)\).
We pair indices \(j,-j-1\).
\(\tfrac12\operatorname{Re}((1+i)i^k(1-i)^{2k+1})=2^k\).
At \(k=0\), we have one allowed class \(\mathcal C\), with \(E_\rho=0\).
When \(t>0\), we choose the pure unitary staircase \(\Delta_t\) as source base.
When \(t=0\), we choose pairs \((\chi_{{\rm reg},\pm},\chi_{{\rm ss},\pm})\)
of Lemma~\ref{spinb:rank-two-start}.
We have total exponent \(K_n+K_k\).
Thus, \(s_{\mathcal E}(\sigma)=(\sigma(i)/i)^{K_n+K_k}\).
With even \(f\), \(r_{\widehat\chi_\pm}(\sigma)=\epsilon_\sigma^{K_n+K_k}\).
With odd \(f\), \(\eta_q(c_\sigma)=\epsilon_\sigma=\sigma(i)/i\).
Thus, on \(\operatorname{Stab}_{\HH}(\chi_\pm)\), \(\epsilon_\sigma^{K_n+K_k}=1\).
By \citeby[Lemma~6.13]{FeitMS}, \(r_{\widehat\chi_\pm}(\sigma)=1\) there.

Choose \((\rho,\kappa)\) with the same \(\rho\).
With \(h=2a+s\), we write \(b=ew+s\) and \(A=K_{ew}+hw\).
\(K_n-K_h=K_{ew}+hew\equiv A\bmod2\), since \(e\equiv1\bmod2\).
By Proposition~\ref{spinb:odd-negative}, \(s_{\rm act}(\sigma)=(\sigma(i)/i)^A\)
and field ratio \(r_{\rm act}(\sigma)=\epsilon_\sigma^A\).
The active field power is \(v_A^{-1}\). Accordingly, choose extensions \(\widehat\psi_{\rm act},\widehat\psi_{\rm res}\). By simultaneous diagonal conjugation on \(V_{\rm act}\otimes V_{\rm res}\), we choose induced extensions \(\widehat\psi_\pm\in\Irr(I_\pm)\), with \(I_\pm=(M\langle\varphi\rangle)_{\psi_\pm}\). Thus, the factors are \(s_{\rm act}s_{\rm res},r_{\rm act}r_{\rm res}\).
If \(f\) is odd, consider the torsor \(\mathcal T\) of extensions \(\widehat\psi_\pm\) fixed by the pure stabilizer \(S_0\). We find \(S_0=\operatorname{Stab}_{\HH}(\psi_{\rm act})\cap\operatorname{Stab}_{\HH}(\psi_{\rm res})\). On the pair \(\{\psi_+,\psi_-\}\), we have an affine exchange \(\tau:\mathcal T\to\mathcal T\), with \(\tau^2=1\).
Since the translation group \(A_F\) of \(\mathcal T\) has odd order, \(a\mapsto2a\) is bijective on \(A_F\). Then, for \(x\in\mathcal T\), the midpoint \(x+\tfrac12(\tau(x)-x)\) is fixed by \(\tau\). Thus, we choose \(\widehat\psi_\pm\) fixed by \(\tau\). By Lemma~\ref{spinb:diagonal-field}, we choose normalized operators \(D_{\rm glo}(\delta),D_{\rm loc}(\delta)\). Choose ordinary inertia quotients \(I_{\rm glo}/X\simeq I_{\rm loc}/M\). Hence, for \((\delta,\sigma)\), \(\mu^{\rm glo}_{\delta,\sigma}=\mu^{\rm loc}_{\delta,\sigma}\) on \(I_{\rm loc}/M\).
\end{proof}

\subsectionanchor{spinb:cohook-phases}
Set \(d=2e\), with \(e=2j\) and odd \(q\).
Write \(Q_0=q^2\) and \(D=\operatorname{Sp}_{2a}(Q_0)\).
Choose the faithful \(X\)-series with other factor \(\operatorname{GU}_b(q)\)
when \(q\equiv1\bmod4\).
When \(q\equiv3\bmod4\), we instead have factor \(\operatorname{GL}_b(q)\).
Thus, the ranks satisfy
\(n=2a+b,\qquad b=0\quad \text{in the equal-symplectic series }\mathcal E.\)

\begin{lemma}\label{spinb:cohook-degree}
Choose an odd-defect symbol \(\Sigma\) of rank \(a\) and write \(\Sigma_0\) for its \(j\)-cocore, with rank \(c\).
Write \(\boldsymbol\lambda\) for its \(2j\)-quotient, of size \(t\).
With \(W=\lfloor a/j\rfloor\), we put \(A=v_p(Q_0^j+1)\).
We fix \(\eta\in\Irr(C_{2j}\wr\mathfrak S_t)\) with label \(\boldsymbol\lambda\).
Thus, we find \(v_p(\rho_\Sigma(1))=(W-t)A+v_p(W!/t!)+v_p(\eta(1))\).
We have eligible \(\mathcal E\) precisely when \(b<e\) and \((2a\bmod e)+b<e\).
We have a bijection on its \(p'\)-labels with triples \((\Sigma_0,\lambda,\eta)\),
where \(c=a\bmod j\), \(\lambda\vdash b\) and \(\eta\in\Irr_{p'}(C_e\wr\mathfrak S_w)\), and \(w=(a-c)/j\) and residual rank \(h=2c+b<e\).
\end{lemma}
\begin{proof}
First, we choose rows \(\Sigma^{(0)},\Sigma^{(1)}\) of \(\Sigma\).
Choose runners \(B_{u,\varepsilon}\), with \(0\le u<j\) and \(\varepsilon\in\{0,1\}\).
Put \(v\in B_{u,\varepsilon}\) when \(u+jv\in\Sigma^{(\varepsilon+v\bmod2)}\).
We have cohook \(u+jv\mapsto u+j(v-1)\) across the two rows of \(\Sigma\).
Equivalently, on \(B_{u,\varepsilon}\) the bead moves by \(v\mapsto v-1\) into a vacancy.
By packing \(B_{u,\varepsilon}\), we choose cocore \(\Sigma_0\).
Then, \(a-c=jt\), and the displacements give partitions \(\lambda_{u,\varepsilon}\) in \(\boldsymbol\lambda\).
A simultaneous shift of \(\Sigma\) permutes the runners \(B_{u,\varepsilon}\).
We have beta-set shifts in \(\mathcal B(\Sigma)\) at each wrap \(u=j-1\mapsto0\).
We orient \(\Sigma_0\) and order its \(2j\) colours.
Since \(\operatorname{def}(\Sigma)\) is odd, row exchange of \(\Sigma\) exchanges the orientation of \(\Sigma_0\).
We have the same orientation for \(\Sigma_0\) under shifts of \(\Sigma\).
Choose a common shift of \(\Sigma_0\) with sufficiently many beads \(N_{u,\varepsilon}\).
We pad each \(\lambda_{u,\varepsilon}\) to length \(N_{u,\varepsilon}\).
We have packed positions \(N_{u,\varepsilon}-i\), for \(1\le i\le N_{u,\varepsilon}\).
We reconstruct positions \(N_{u,\varepsilon}-i+\lambda_{u,\varepsilon,i}\) on \(B_{u,\varepsilon}\).
Thus, we recover \(\Sigma\) up to equivalence from \((\Sigma_0,\boldsymbol\lambda)\).
A larger shift of \(\Sigma_0\) gives an equivalent \(\Sigma\).

By \citeby[\S3.3]{SpinLMT}, we have numerator valuation \(WA+v_p(W!)\) in \(\rho_\Sigma(1)\).
We have denominator hooks of length \(2jm\) within rows of \(\Sigma\).
Take cohooks of length \(j(2m+1)\) across rows of \(\Sigma\).
In particular, both kinds occur on \(B_{u,\varepsilon}\).
By the valuation formula at \(p\), we have contribution \(A+v_p(l)\) for each quotient hook \(l\).
Since there are \(t\) boxes, \(\eta(1)=t!/\prod l\).
Thus, \(v_p(\rho_\Sigma(1))=(W-t)A+v_p(W!/t!)+v_p(\eta(1))\).
\(t\le W\) and \(A>0\).
Consequently, we have \(p\nmid\rho_\Sigma(1)\) precisely when \(t=W\) and \(p\nmid\eta(1)\).
\(t=W\) precisely when \(c=a\bmod j\).
Any symbol of rank \(c<j\) is already a \(j\)-cocore \(\Sigma_0\).

Put \(N=\lfloor n/e\rfloor\) and \(A_0=v_p(q^{2e}-1)\), and \(v_p(|X|_{r'})=A_0N+v_p(N!)\).
For \(D=\operatorname{Sp}_{2a}(Q_0)\), \(v_p(|D|_{r'})=A_0W+v_p(W!)\).
Since \(e\) is even, \(\operatorname{ord}_p(q)=\operatorname{ord}_p(-q)=2e\).
Set \(B=\lfloor b/(2e)\rfloor\).
With factor \(H_b=\operatorname{GL}_b(q)\) or \(\operatorname{GU}_b(q)\),
\(v_p(|H_b|_{r'})=A_0B+v_p(B!)\).
When \(b\ge e\), we have \(\lfloor b/e\rfloor>B\)
and \(N>W+B\).
We have \(v_p(N!)-v_p(W!)-v_p(B!)\ge0\).
Thus, the centralizer index for \(D\times H_b\) has positive valuation at \(p\).
When \(b<e\), \(B=0\).
Put \(c_*=a\bmod j\).
Thus, \(N=W\) precisely when \(2c_*+b<e\).
In that case \(N=W\), we have matching factorial valuations \(v_p(N!)=v_p(W!)\).
Thus, we have eligible index domain \(b<e\) and \((2a\bmod e)+b<e\).
We have \(p'\)-order for \(H_b\) in that domain.
At \(c=c_*\), we also have \(p'\)-order for the residual group \(R_0\), of rank \(h=2c+b<e\).
Consequently, the degree condition for \(X\) is exactly \(p\nmid\rho_\Sigma(1)\).
\end{proof}

\begin{lemma}
\label{spinb:even-inertia}
We fix \(w\ge1\) active blocks and residual rank \(h\).
Write \(\theta\) for the faithful quadratic character on \(T\).
Take its inertia quotient \(I_\theta\), with index-two subgroup \(W_0=C_e\wr\mathfrak S_w\).
\(I_\theta=\langle W_0,c_0\rangle\), with \([c_0,W_0]=1\) and \(c_0^2=d_0\).
In particular, \(d_0\) generates the diagonal of \(C_e^w\).
By the Clifford lifts for \(\theta\), we have two active characters \(\chi_\eta^+,\chi_\eta^-\)
for each \(\eta\in\Irr(W_0)\).
We have degrees \(\chi_\eta^\pm(1)=2^{w-1}\eta(1)\).
We have exchange sign \(\eta_q(c_\sigma)^{jw}\) and field-extension ratio \(\epsilon_\sigma^{jw}\).
\end{lemma}
\begin{proof}
By Lemma~\ref{spinb:negative-lifts}, choose \(k_l^{2e}=z^{e/2}\),
with \(k_l=h_l^{b_0}u_l\) and \(v_A=u_1\cdots u_w\).
Choose extension \(\widehat\theta\) on \(TV_\theta\), with \(\widehat\theta|_T=\theta\), and \(\widehat\theta(k_l^2)=\beta=i^{e+1}\). \(\widehat\theta(p_l)=1\) and \(\widehat\theta(k_0)=\kappa=\zeta_8^{w(w+e)}\).
We have rotation vector \(c_0=(1,\ldots,1)\) in \(I_\theta\), and \(c_0^2=d_0\), the diagonal generator of \(C_e^w\).
Thus, \([c_0,W_0]=1\).
By common parity, \(I_\theta=\langle W_0,c_0\rangle\).
Choose a representation \(\rho_\eta\) for \(\eta\) on \(W_0\).
Then, we choose \(\nu_\eta\) with \(\nu_\eta^2=\eta(d_0)/\eta(1)\).
We have two extensions \(\widehat\rho_\eta^\pm\), with \(\widehat\rho_\eta^\pm(c_0)=\pm\nu_\eta I\).
Since \([c_0,W_0]=1\), we have all extensions above \(\eta\) in the pair \(\widehat\rho_\eta^\pm\).
Take matrices for \(\rho_\eta,\widehat\rho_\eta^\pm\) over \(\mathbb Q(\zeta_{2e})\).
\(2e\mid p-1\), so \(\HH\) fixes \(\mathbb Q(\zeta_{2e})\).
Thus, we choose tensors \(\widehat\theta\otimes\widehat\rho_\eta^\pm\) and induce to active characters \(\chi_\eta^+,\chi_\eta^-\).
We find \(\chi_\eta^\pm(1)=2^{w-1}\eta(1)\).
Choose a lift \(cE_1\), with \(c^{q-1}=-1\) and \(\eta_q(\nu(cE_1))=-1\).
\(\widehat\theta(k_0^{cE_1})=-\widehat\theta(k_0)\). \((k_l^2)^{cE_1}=k_l^2\) and \(\widehat\theta(p_l^{cE_1})=\widehat\theta(p_l)\). When the permutation lifts \(p_l\) occur, we have correction \(h_1h_2\), with \(\theta(h_1h_2)=1\).
Thus, \(\nu_\eta\mapsto-\nu_\eta\), with \(\eta\) fixed under \(cE_1\).

We find \(v_2(\operatorname{ord}_p(r))=v_2(f)+v_2(2e)\).
Consequently, \(4f_2\mid p-1\).
\(\sigma(\beta)=\beta\) and \(\sigma(\nu_\eta)=\nu_\eta\). Thus, we have coefficient sign \(\sigma(\kappa)/\kappa\).
When \(4\mid e\), \(8\mid p-1\) and even \(j\).
\(\sigma(\kappa)=\kappa\) in that case \(4\mid e\).
When \(e\equiv2\bmod4\), \(|\kappa|=8\) precisely when \(w\) is odd.
When \(e\equiv2\bmod4\) and \(w\) is even, \(\sigma(\kappa)=\kappa\). If \(|\kappa|=8\), \(\kappa^p/\kappa=-1\) exactly when \(p\equiv5\bmod8\).
By the order of \(q\) modulo \(p\), we have the equivalent condition \((q/p)=-1\).
We have \(p\equiv1\bmod4\).
Thus, quadratic reciprocity gives that \(\sigma(\kappa)/\kappa=\eta_q(c_\sigma)^{jw}\).

Choose one branch \(\chi_\eta^\pm\) and its root \(\nu_\eta\), and we have scalar \(\gamma=\kappa\nu_\eta\) for \(v_A\).
\(\theta(\prod_lh_l^{b_0})=1\).
Choose field permutation operator \(P_F\), scaled by \(\alpha\) with \(\alpha^f=\gamma^{-1}\).
With odd prime \(s\mid2e\), \(v_s(\operatorname{ord}_p(r))=v_s(f)+v_s(2e)\).
Thus, we fix \(\alpha_{\rm odd}\) fixed by \(\HH\).
Write \(\alpha=\alpha_2\alpha_{\rm odd}\) and \(\gamma=\gamma_2\gamma_{\rm odd}\) with primary factors. \(|\alpha_2|=2^{v_2(|\alpha|)}\) and \(|\gamma_2|=2^{v_2(|\gamma|)}\), and we put \(t=v_2(e)\) and \(u=v_2(f)\).
When \(t\ge2\), we have two-primary order \(|\alpha_2|\mid2^{u+t+1}\mid p-1\).
When \(t=1\) and \(w\) is even, \(|\alpha_2|\mid2^{u+2}\mid p-1\).
Thus, \(\sigma(\alpha)=\alpha\) in both cases for \(\sigma\in\HH\).
In the remaining case \(t=1\) with odd \(w\), \(|\gamma_2|=8\).
\(|\alpha_2|=2^{u+3}\).
Since \(v_2(\operatorname{ord}_p(r))=u+2\), Section~\ref{sec:prelim} gives \(\sigma(\alpha)/\alpha=\epsilon_\sigma^{jw}\) on \(\operatorname{Stab}_{\HH}(\chi_\eta^\pm)\).
\end{proof}

\begin{proposition}
\label{spinb:even-gluing}
Choose the faithful series \(\mathcal E\) of {\rm Lemma~\ref{spinb:cohook-degree}}, with \(e=2j\).
Write \(\Sigma\) for its symplectic label over \(\F_{q^2}\), of rank \(a\).
Choose partition \(\lambda\vdash b\) and put \(n=2a+b\).
Put \(m_\lambda=\binom b2+\sum_i\binom{\lambda_i}{2}-\sum_i\binom{\lambda'_i}{2}\).
When \(q\equiv1\bmod4\), we write \(\operatorname{core}_2(\lambda)=\Delta_t\)
and \(u\equiv a+(b+K_t)/2\bmod2\).
When \(q\equiv3\bmod4\), we put \(u\equiv a+K_b+m_\lambda\bmod2\).
At \(b=0\), \(u\equiv a\bmod2\) in both cases.
We fix \(\chi_+,\chi_-\in\mathcal E\) and local pair \(\psi_+,\psi_-\) above the orbit of \(\theta\).
Thus, we have sign \(s_\chi(\sigma)=\eta_q(c_\sigma)^u=s_\psi(\sigma)\).
On the common stabilizer \(\operatorname{Stab}_{\HH}(\chi_\pm)=\operatorname{Stab}_{\HH}(\psi_\pm)\),
we choose full field extensions \(\widehat\chi_\pm,\widehat\psi_\pm\) with ratios \(r_{\widehat\chi_\pm}(\sigma)=\epsilon_\sigma^u=r_{\widehat\psi_\pm}(\sigma)\).
At \(h=0\), we have the same factors \(\eta_q(c_\sigma)^u,\epsilon_\sigma^u\).
\end{proposition}
\begin{proof}
First, we fix \(q\equiv1\bmod4\).
\(4f_2\mid p-1\), so \(\sigma(i)=i\) for \(\sigma\in\HH\).
By Lemma~\ref{spinb:refined-source}, we choose module \(V_{\rm comp}\)
and its field operator \(S_{\rm comp}\).
Take its root for normalization \(\gamma_{\rm comp}\in\mu_{4f_2}\).
\(V_{\rm comp}^\sigma\simeq V_{\rm comp}\), \(S_{\rm comp}^\sigma=S_{\rm comp}\)
and \(\sigma(\gamma_{\rm comp})=\gamma_{\rm comp}\).
At the joint base for \((\Sigma,\lambda)\), we have grading factors \(\eta_q(c_\sigma)^L,\epsilon_\sigma^L\).
By Lemma~\ref{spinb:component-squares}, \(L\equiv K_t\bmod2\).
Then, there are \(a-k(k+1)\) symplectic steps \(a\mapsto a+1\) and \((b-K_t)/2\) unitary steps \(b\mapsto b+2\).
Each step contributes exponent \(1\) by Lemma~\ref{spinb:hc-pair}.
Since \(k,k+1\) have opposite parity, \(k(k+1)\equiv0\bmod2\).
Thus, \(L+a-k(k+1)+(b-K_t)/2\equiv a+(b+K_t)/2\bmod2\).
We have global exponent \(u\) in the unitary case \(q\equiv1\bmod4\).

Fix \(q\equiv3\bmod4\), with odd \(f\) and \(4\mid d\).
At \(b=0\), by Lemma~\ref{spinb:equal-source-step}, we have exponent \(a\), including principal support of \(\Sigma\).
With \(b>0\), choose operator \(T\) for opposite parabolics \(P,P^-\) from Section~\ref{spinb:faithful-odd-field}. Thus, \(T^2=(-1)^{K_b}q^{4ab+K_b}I\).
Take its radical coordinates \(\mathcal U_T\), with \(|\mathcal U_T|=q^{4ab+K_b}\).
We have scalar \((-1)^{K_b}\) from \(w_*^2\).
\(T^2=(-1)^{K_b}q^{4ab+K_b}I\) for every \(p\ne r\).
Given \(\rho_\lambda\), we choose a rational model \(V_\lambda\).
By \citeby[Theorem 3]{SpinDuMa}, we choose graph operator \(S_\lambda\) with \(S_\lambda^2=I\)
and coefficient factor \((\sigma(\sqrt q)/\sqrt q)^{m_\lambda}\).
In particular, \(\sigma(i)=i\) and \(\sigma(\sqrt q)/\sqrt q=\eta_q(c_\sigma)\).
Put \(T_0=i^{K_b}q^{-(4ab+K_b)/2}T\), with \(T_0^2=I\).
We have coefficient factor \(\eta_q(c_\sigma)^{K_b}\) for the normalization of \(T\).
Together with \(S_\lambda\), we have additional exponent \(K_b+m_\lambda\).
Thus, \(u\equiv a+K_b+m_\lambda\bmod2\).
If \(f\) is odd, we choose extensions to \(X\rtimes\langle F_r\rangle\) by \citeby[Lemma 6.13]{FeitMS}.
Then, \(\eta_q(c_\sigma)=\epsilon_\sigma\).
On \(\operatorname{Stab}_{\HH}(\chi_\pm)\), \(\epsilon_\sigma^u=\eta_q(c_\sigma)^u=1\).
Hence, we have ratio \(r_{\widehat\chi_\pm}(\sigma)=1=\epsilon_\sigma^u\) there.

Choose cocore \(\Sigma_0\) of rank \(c\), with the same \(\lambda\), and \(a-c=jw\) for every cuspidal support of \(\Sigma\).
Write \(u_{\rm res}\) for the exponent at \((\Sigma_0,\lambda)\).
We find \(u-u_{\rm res}\equiv a-c=jw\bmod2\).
If \(h>0\), the full spin normalizer is \(N_{\rm full}\).
By Lemma~\ref{spinb:negative-lifts}, \(A_h=TV\). Then, the active norm class is \(\bar\nu_A:N_{\rm full}\to\F_q^\times/(\F_q^\times)^2\).
Thus, we have index-two subgroup \(L_\square=\ker\bar\nu_A=(A_h\times\operatorname{Spin}_{2h+1}(q))/\langle(z,z)\rangle\).
Choose residual pair \(\xi_+,\xi_-\), with \(\xi_\pm(z)=-\xi_\pm(1)\).
By Lemma~\ref{spinb:even-inertia}, choose active pair \(\chi_\eta^+,\chi_\eta^-\),
with \(\chi_\eta^\pm(z)=-\chi_\eta^\pm(1)\).
Then, on \(L_\square\) the four characters are \(\alpha_{s,t}=\chi_\eta^s\boxtimes\xi_t\), for \(s,t\in\{+,-\}\).
We have trivial scalar \(1\) on \((z,z)\) in each product \(\alpha_{s,t}\).
We fix \(x\in N_{\rm full}\setminus L_\square\), and \(\alpha_{s,t}^x=\alpha_{-s,-t}\).
Thus, we have two orbits \(\{\alpha_{+,+},\alpha_{-,-}\}\) and \(\{\alpha_{+,-},\alpha_{-,+}\}\).
Choose \(\psi_+=\operatorname{Ind}_{L_\square}^{N_{\rm full}}\alpha_{+,+}\)
and \(\psi_-=\operatorname{Ind}_{L_\square}^{N_{\rm full}}\alpha_{+,-}\).
Thus, \(\psi_+,\psi_-\) are distinct irreducibles of degree \(2^w\eta(1)\chi_{\rm res}(1)\), with \(\chi_{\rm res}=\xi_+\).
By restriction to \(L_\square\), we have orbit sums \(\alpha_{+,+}+\alpha_{-,-}\) and \(\alpha_{+,-}+\alpha_{-,+}\).
Write \(s_A,s_R\) for signs on \((\chi_\eta^+,\chi_\eta^-)\) and \((\xi_+,\xi_-)\).
Consequently, \(s_\psi=s_As_R\).
On both factors of \(L_\square\), we choose the field lift \(a_F\). Then, \(a_F^f=(v_A^{-1},1)\), with product \(v^{-1}\) in \(N_{\rm full}\).
If \(f\) is even, \(\HH\) fixes both pairs.
Thus, \(r_A(\sigma)r_R(\sigma)\) is the tensor ratio on \(L_\square\) and after induction to \(N_{\rm full}\).
If \(f\) is odd, the compatible extensions \(\widehat\psi_\pm\) form a torsor \(\mathcal T\).
By Proposition~\ref{spinb:odd-unitary-phases}, fix \(y\in\mathcal T\) fixed by the remaining exchange \(\tau\).
\(\tau^2=1\) and odd-order translation group \(A_F\) on \(\mathcal T\).
Any diagonal root \(\gamma_{\rm diag}\) lies in \(\mu_{2f_2}\).
\(\sigma(\gamma_{\rm diag})=\gamma_{\rm diag}\) for \(\sigma\in\HH\).
By Lemma~\ref{spinb:even-inertia}, we have active exponent \(jw=a-c\).
Thus, \(s_\chi=s_\psi\) and \(r_{\widehat\chi_\pm}=r_{\widehat\psi_\pm}\).
If \(h=0\), \(b=c=0\) and \(a=jw\).
Choose active characters \(\chi_\eta^+,\chi_\eta^-\) directly, of degree \(2^{w-1}\eta(1)\).
By Lemma~\ref{spinb:even-inertia}, we again have factors \(\eta_q(c_\sigma)^{jw},\epsilon_\sigma^{jw}\).
Thus, \(u\equiv jw\bmod2\), with the same factors at \(h=0\).
\end{proof}

\begin{lemma}
\label{spinb:orthogonal-source}
Choose an involution \(s\in G^*=\operatorname{Sp}_{2n_0}(q)\) and write \(\Theta\in\mathcal E(D_0,s)\), with \(D_0=\operatorname{SO}_{2n_0+1}(q)\) and ordered labels \(\Sigma_1,\Sigma_2\).
Choose their cuspidal ranks \(k(k+1),l(l+1)\).
We have selected multiplicity character \(\vartheta_{k,l}\) of degree \(1\).
Take its field-relation element \(w\), with \(\vartheta_{k,l}(w)=\xi_{k,l}\in\{1,-1\}\).
Thus, with \(\alpha_{k,l}^f=\xi_{k,l}^{-1}\) and \(\alpha_{k,l}\in\mu_{2f_2}\),
we have full field ratio \(r_{\widehat\Theta}(\sigma)=\sigma(\alpha_{k,l})/\alpha_{k,l}\).
At equal supports \(k=l\), we choose \(\xi_{k,k}=1\).
In the mixed linear series \(q\equiv1\bmod4\) with even \(f\),
we take doubled construction \(\mathcal C\) for opposite parabolic \(P^-\).
Take residual involution parent \(\Theta_{\rm res}\). Choose the full field group \(F_{\rm ord}=\langle F_r\rangle\). On \(F_{\rm ord}\), we have ratio \(r_{\mathcal C}(\sigma)=r_{\widehat\Theta_{\rm res}}(\sigma)\).
\end{lemma}
\begin{proof}
First, we order the supports \(k,l\) with \(k\ge l\).
We have row pair \((\alpha,\alpha)\), with \(\alpha_i=(k-i+1)_++(l-i+1)_+\).
Write \(\Lambda_{\rm wf}\) for the support partition of \(\Theta\).
We have \(2l+1\) single odd blocks and \(k-l\) paired sizes in \(\Lambda_{\rm wf}\).
Take cuspidal denominators \(d_k,d_l\), with \(d_kd_l=2^{k+l}\).
The component group has order \(2^{k+l}\).
By \citeby[Proposition~15.4 and (11.15)]{Taylor}, we have total multiplicity \(1\).
Thus, the unique contributing class is \(\mathcal O\), with linear source \(\varrho=\vartheta_{k,l}\).
Set \(R_i=\mathrm O(U_i)\), with \(\dim U_i\in\{1,2\}\). Thus, we have reductive source \(C_{\rm red}=\{(x_i)\in\prod_iR_i:\prod_i\det(x_i)=1\}\).
Take rotation torus \(T_i\le R_i\) and character \(\tau\in\Irr(T_i)\). Choose an available reflection \(r_\tau\) for \(\tau\).
Thus, \(\tau^{r_\tau}=\tau=\tau^{-1}\), so \(\tau^2=1\).
Choose source model \(M\), with reflections over \(\F_r\) and block signs \(\pm1\).
The grading operator \(D(c_\sigma)\) lies in \(D_0\) over \(\F_r\).
By the block construction of \(M\), \(D(c_\sigma)w=wD(c_\sigma)\).
Choose source field scalar \(\alpha_{k,l}\), with \(\alpha_{k,l}^f=\varrho(w^{-1})=\xi_{k,l}^{-1}\).
We have coefficient ratio \(\sigma(\alpha_{k,l})/\alpha_{k,l}\).
Take ordinary induction steps with \(\operatorname{GL}_1(q)\)-characters \(1,\eta_q\).
In particular, \(F_r\) has value \(1\) on both extensions \(\widehat1,\widehat\eta_q\).
By multiplicity \(1\) in each step, we have ratio \(\sigma(\alpha_{k,l})/\alpha_{k,l}\)
for the ordered labels \(\Sigma_1,\Sigma_2\).

If \(k=l>0\), the cuspidal source \(\theta_{\rm cusp}\) is from Lemma~\ref{spinb:single-source}.
We find \(\xi_{k,k}=1\).
With principal support \(k=l=0\), we choose torus characters \(\nu_1,\nu_2\).
We have field extensions \(\widehat\nu_i\) with \(\widehat\nu_i(F_r)=1\).
At \(\Sigma_1=\Sigma_2\), by Lemma~\ref{spinb:equal-source-step}, we have sign \(\eta_q(c_\sigma)^a\) for symplectic rank \(a\), also at principal support \(k=l=0\).
In the mixed linear case \(\Sigma_1=\Sigma_2\), we choose opposite operator \(T\).
\(T^2=q^{4ab+K_b}I\), with graph contribution \(m_\lambda\), and we choose \(\operatorname{core}_2(\lambda)=\Delta_t\).
Thus, we have exchange exponent \(a+(b+K_t)/2\bmod2\).
On \(\Delta_t\), \(K_b+m_\lambda\equiv(b+K_t)/2\bmod2\).
With rim domino \(\lambda/\mu\), \((K_b+m_\lambda)-(K_{b-2}+m_\mu)\equiv1\bmod2\). \((b+K_t)/2-(b-2+K_t)/2=1\). Choose either base branch \(\beta\). Consequently, with even \(f\), \(\beta^\sigma=\beta\).

Choose quartic character \(\xi\), with \(\xi^2=\eta_q\).
Choose ambient special orthogonal group \(D\) and parabolic \(P=LU_P\). We have Levi \(L\simeq\operatorname{GL}_b(q)\times D_0\), with residual character \(\Sigma=\Theta_{\rm res}\). On \(L\), choose \(\mu_\pm=((\xi^{\pm1}\circ\det)\rho_\lambda)\boxtimes\Sigma\). Choose modules \(V_\pm\) with characters \(\mu_\pm\). Fix \(\rho_\pm:P\to\mathrm{GL}(V_\pm)\), with \(\rho_\pm(lu)=\rho_\pm(l)\) for \(l\in L,u\in U_P\).
Write \(I_\pm=\operatorname{Ind}_P^D V_\pm\), with characters \(\operatorname{Ind}_P^D\mu_\pm\).
Since \(C_{D^*}(\widetilde s)\le L^*\), both \(I_+,I_-\) afford the irreducible character \(\chi\).
Choose opposite isometry \(g\) and the corresponding double coset \(\mathcal D\).
After correction by \(g\), the series is still \(\mathcal E(D,\widetilde s)\), with labels \((\rho_\lambda,\Sigma)\).
Choose graph operator \(T_{\rm gr}\) on \(\rho_\lambda\)
and identity operator \(I_\Sigma\) on the residual module \(V_\Sigma\).
We have kernels on \(\mathcal D\) with value \(T_{\rm gr}\otimes I_\Sigma\), and we choose maps \(A_+:I_+\to I_-\) and \(A_-:I_-\to I_+\).
Since \(\chi\) is irreducible, we have scalar composites \(A_-A_+,A_+A_-\).
We have \(q^{4ab+K_b}\) radical entries in the coefficient at \(1\).
On \(\mathcal D\), we have opposite component \(u^-=1\).
Choose the block exchange \(J:E_1\to E_2\), with its map \(E_2\to E_1\), and we have contribution \(J^2T_{\rm gr}^2\) from each radical entry \(u\).
Indeed, in the orthogonal model \(D\), \(J^2=T_{\rm gr}^2=I\).
Thus, \(A_-A_+=q^{4ab+K_b}I_{I_+}\) and \(A_+A_-=q^{4ab+K_b}I_{I_-}\).
Choose doubled space \(\mathcal C=I_+\oplus I_-\) and put \(B=q^{-(4ab+K_b)/2}\left(\begin{smallmatrix}0&A_-\\A_+&0\end{smallmatrix}\right)\),
with \(B^2=I\).
For even \(f\), we have rational scalar \(q^{-(4ab+K_b)/2}\).

By \citeby[Theorem 3]{SpinDuMa}, we take rational \(T_{\rm gr}\) with \(T_{\rm gr}^2=I\).
The rational flag module \(V_\lambda\) affords \(\rho_\lambda\).
Write \(R_\lambda\) for its representation of \(\operatorname{GL}_b(q)\).
Since \(\rho_\lambda\) is absolutely irreducible, \(\operatorname{span}_{\mathbb Q}R_\lambda(\operatorname{GL}_b(q))=\operatorname{End}_{\mathbb Q}(V_\lambda)\).
We have rational traces \(\operatorname{Tr}(R_\lambda(g)T_{\rm gr})\) on graph coset \(\mathcal C_{\rm gr}\).
We have nondegenerate pairing \((A,B)\mapsto\operatorname{Tr}(AB)\) on \(\operatorname{End}_{\mathbb Q}(V_\lambda)\).
Thus, we recover \(T_{\rm gr}\) over \(\mathbb Q\) from its graph traces \(\operatorname{Tr}(R_\lambda(g)T_{\rm gr})\).
On \(\operatorname{GL}_b(q)\), the graph map is \(\gamma(g)=g^{-T}\). Since \([\gamma,F_r]=1\), we choose the extension \(\widehat R_\lambda\) over \(\operatorname{GL}_b(q)\rtimes\langle\gamma,F_r\rangle\) by \citeby[proof of Proposition~8.5]{RSST}. \(\widehat R_\lambda(\gamma)=T_{\rm gr}\) and \(\widehat R_\lambda(F_r)=P_{\rm gr}\). Thus, \(P_{\rm gr}T_{\rm gr}=T_{\rm gr}P_{\rm gr}\).
We have the same relation for \(cP_{\rm gr},dT_{\rm gr}\), with \(c,d\in\mathbb C^\times\).
Choose residual field operator \(P_{\rm res}\) and coefficient operator \(C_\sigma\).
Choose opposite representatives \(\mathcal R\) and unipotent indices \(\mathcal U\) over \(\F_r\).
Write \(P\) for the full field operator on \(\mathcal C\).
Thus, \(PB=BP\) and \(C_\sigma B=BC_\sigma\).
Also, \(C_\sigma P=\frac{\sigma(\alpha_{k,l})}{\alpha_{k,l}}PC_\sigma\).
By the quartic characters \(\xi\circ\det,\xi^{-1}\circ\det\),
\(P(I_+)=I_-\) if and only if \(r\equiv3\bmod4\).
\(C_\sigma(I_+)=I_-\) if and only if \(\sigma(i)=-i\).
Fix \(t_F,t_\sigma\in\{0,1\}\), with \(t_F\equiv(r-1)/2\bmod2\)
and \((-1)^{t_\sigma}=\sigma(i)/i\).
On \(I_+\), put \(\Phi=B^{t_F}P\) and \(\widehat C_\sigma=B^{t_\sigma}C_\sigma\).
We find \(\widehat C_\sigma\Phi=\frac{\sigma(\alpha_{k,l})}{\alpha_{k,l}}\Phi\widehat C_\sigma\).
Since \(f\) is even, \(\Phi^f=B^{t_Ff}P^f=I\).
We fix \(R_D:D\to\mathrm{GL}(I_+)\) with character \(\chi\). Take spinor character \(\vartheta_{\rm sp}:D\to\{1,-1\}\), with \(H=\ker\vartheta_{\rm sp}\). At \(\Sigma_1=\Sigma_2\), \(\chi\vartheta_{\rm sp}=\chi\). Thus, we fix \(J_{\rm sp}\) with \(J_{\rm sp}^2=I\) and \(J_{\rm sp}R_D(g)=\vartheta_{\rm sp}(g)R_D(g)J_{\rm sp}\) for \(g\in D\). Take invariant eigenspaces \(W_\pm=\ker(J_{\rm sp}\mp I)\). We have ratio \(\sigma(\alpha_{k,l})/\alpha_{k,l}\) on both \(W_\pm\). At \(\Sigma_1\ne\Sigma_2\), \(\operatorname{Res}_H^D\chi\in\Irr(H)\).
Therefore, we have ratio \(R_{\rm irr}=\sigma(\alpha_{k,l})/\alpha_{k,l}\).
With equal labels \(\Sigma_1=\Sigma_2\), \(R_\beta=\sigma(\alpha_{k,l})/\alpha_{k,l}\).
If \(D_{\rm res}\) is absent, choose \(R_{\rm res}=1\).
\end{proof}


\subsectionanchor{spinb:unitary-middle}
We fix \(q=r^f\equiv3\bmod4\), with prime \(r\) and odd \(\ell\ne r\).
With central character \(\omega=1\), we write \(\widetilde G=\operatorname{Spin}_{2n+1}(q)\).
Choose the dual lift \(\widetilde s\in\operatorname{Sp}_{2n}(q)\)
with eigenvalues \(1,-1,i,-i\) of multiplicities \(2a,2a,b,b\).
\(b>0\) and \(n=2a+b\).
In \(\operatorname{SO}_{2n+1}(q)\), we write \(H\) for the image of \(\widetilde G\).
Thus, we write \(\widetilde G\to H\), with central kernel \(\langle z\rangle\).
On \(H\), we write symplectic labels \(\rho_1,\rho_2\) and characters \(\chi_+,\chi_-\in\Irr(H)\).
We allow \(\rho_1=\rho_2\) with \(\chi_+\ne\chi_-\).
On the marked normalizer \(N\), we write the partners \(\psi_\pm=\Omega(\chi_\pm)\in\Irr(N)\).

\begin{lemma}
\label{spinb:quadratic-blocks}
Choose a splitting \(\ell\)-modular system \((\mathcal K,\mathcal O,\mathbb F)\).
Thus, \(\mathcal K=\operatorname{Frac}(\mathcal O)\), with \(\operatorname{char}(\mathcal K)=0\).
Write discrete valuation ring \(\mathcal O\), complete for \(v\) with residue field \(\mathbb F\). On \(\mathcal K^\times\), we write \(v:\mathcal K^\times\to\mathbb Z\), with \(v(\mathcal K^\times)=\mathbb Z\) and \(\operatorname{char}(\mathbb F)=\ell\).
Write finite groups \(H\lhd D\), with \([D:H]=2\).
On \(D/H\), we write \(\varepsilon:D\to\{1,-1\}\), with \(\ker\varepsilon=H\).
Thus, we write the \(\mathcal O\)-algebra automorphism \(\tau:\mathcal OD\to\mathcal OD\),
with \(\tau(g)=\varepsilon(g)g\).
Choose a block idempotent \(B\) of \(\mathcal OD\), with \(\tau(B)\ne B\),
and have that \(b_0=B+\tau(B)\) is a block idempotent in \(\mathcal OH\).
\(\varphi:\mathcal OHb_0\to\mathcal ODB\)
and \(\psi:\mathcal ODB\to\mathcal OHb_0\) are inverse algebra maps,
with \(\varphi(y)=yB\) and \(\psi(x)=x+\tau(x)\).
\(\operatorname{Res}_H^D:\operatorname{Irr}(D,B)\to\operatorname{Irr}(H,b_0)\) is bijective.
With a \(D\)-stable block \(b'\) of \(H\), we write one covering block \(B'\),
or two blocks \(B',\tau(B')\).
\end{lemma}
\begin{proof}
Since \(2\in\mathcal O^\times\), \((\mathcal OD)^\tau=\mathcal OH\) by the signs on \(D\setminus H\).
Thus, \(b_0=B+\tau(B)\) belongs to \(\mathcal OH\).
Since \(B\tau(B)=0\), the maps \(\varphi,\psi\) are multiplicative, with \(\psi\varphi(y)=yb_0=y\) and \(\varphi\psi(x)=xB=x\).
Hence, \(b_0\) is primitive in \(Z(\mathcal OH)\) because \(B\) is primitive in \(Z(\mathcal OD)\).
On any simple \(\mathcal KDB\)-module, \(hB\) acts as \(h\) for \(h\in H\), so the isomorphism gives \(\Irr(D,B)\cong\Irr(H,b_0)\) by restriction.
By \citeby[Lemma~2.1.9]{FarrellBlockThesis}, the blocks over \(b'\) form a \(\langle\tau\rangle\)-orbit.
Thus, the blocks are \(B'\) alone or \(B',\tau(B')\).
\end{proof}

\begin{lemma}[Lifting an index-two block correspondence]
\label{spinb:quadratic-block-lift}
Let \(\ell\) be odd, \(H\lhd D\) with \([D:H]=2\),
\(P\in\Syl_\ell(H)\), and \(N_D(P)\le U\le D\).
Put \(H_1=H\cap U\), and let \(\varepsilon\) be the nontrivial
character of \(D/H\).
Suppose that an \(U\times\Gamma\)-equivariant bijection
\(f:\mathcal O_H\to\mathcal O_{H_1}\) of \(\ell'\)-degree
sets matches the full-defect Brauer blocks of \(H,H_1\).
Here \(\Gamma\) consists of mixed transports preserving these
groups and the pointed subgroups at \(P\).
For each \(D\)-invariant \(\vartheta\), suppose that the exchange
characters of \(\Gamma_\vartheta\) on its two extensions and
those of \(f(\vartheta)\) agree whenever the covering block is unique.
Then \(f\) lifts to a \(\Gamma\)-equivariant bijection on the
characters above these sets in \(D,U\), preserving Brauer blocks
and commuting with \(\varepsilon\)-twists.
\end{lemma}
\begin{proof}
Frattini gives \(D=HU\) and \(U/H_1\cong D/H\).
Let \(\mathfrak b\) be the full-defect Brauer correspondence
between \(D,U\).
By \citeby[Theorem~B]{SpinKS}, it preserves covering of the
paired blocks of \(H,H_1\).
The coefficient formula for \(\operatorname{Br}_P\) gives
\(\operatorname{Br}_P\tau=\overline\tau\operatorname{Br}_P\),
where \(\tau(g)=\varepsilon(g)g\); the formula also commutes
with the pointed transports in \(\Gamma\).
Thus \(\mathfrak b\) commutes with both operations and preserves
whether the paired blocks have one or two covering blocks.

If \(\vartheta\) is moved by \(D/H\), pair
\(\operatorname{Ind}_H^D\vartheta\) with
\(\operatorname{Ind}_{H_1}^Uf(\vartheta)\).
Both are irreducible and independent of the orbit representative.
Their blocks are the unique covering blocks: a moved block gives
\(\operatorname{Mat}_2(\mathcal OHb)\), while for a stable block
the induced character is fixed by \(\varepsilon\), excluding
two covering blocks by Lemma~\ref{spinb:quadratic-blocks}.
The same argument and covering compatibility identify their
blocks under \(\mathfrak b\).

If \(\vartheta\) is invariant, its two extensions differ by
\(\varepsilon\).
When two blocks cover its block, Lemma~\ref{spinb:quadratic-blocks}
selects a unique extension in each; pair the extensions in
\(B,\mathfrak b(B)\).
When the covering block is unique, choose an orientation between
the two extension sets.
The assumed equality of exchange characters makes it
\(\Gamma_\vartheta\)-equivariant, so transporting it over
\(\mathcal O_H\) is independent of choices.
The resulting map commutes with \(\varepsilon\), preserves
blocks, and is bijective by Clifford theory.
Its degree factors over \(\vartheta,f(\vartheta)\) are both
\(1\) or both \(2\), so it preserves \(\ell'\)-degree.
\end{proof}

\begin{proposition}
\label{spinb:middle-branches}
With \(K=\mathrm{GU}_b(q)\) and \(R=\mathrm{SO}_{4a+1}(q)\), we put \(D_0=K\times R\).
Write \(\varepsilon_K\) for the quadratic determinant character on \(K\),
and \(\varepsilon_R\) for the spinor character on \(R\).
Put \(L_0=\ker(\varepsilon_K\boxtimes\varepsilon_R)\).
On \(K\), we choose determinant character \(\xi\) with \(\xi^2=\varepsilon_K\).
With equal labels \(\rho_1=\rho_2\), we consider unipotent \(\rho_\lambda\in\Irr(K)\)
and involution-series character \(\Sigma\in\Irr(R)\).
Thus, we find \(\mu=((\xi\rho_\lambda)\boxtimes\Sigma)|_{L_0}\in\Irr(L_0)\).
On \(L_0\), we write \(N_0=L_0\rtimes\langle\gamma_h\rangle\), with \(\gamma_h^2=1\)
and spinor norm \(\operatorname{sn}(\gamma_h)=1\).
On \(K\), we write \(\gamma_h(k)=h\overline k h^{-1}\), with \(h\in K\) and \(\overline k=(k_{ij}^q)\).
Choose extensions \(\widehat\mu_+,\widehat\mu_-\in\Irr(N_0)\).
Whenever \(\epsilon\in\{1,-1\}\), \(\widehat\mu_\epsilon^\sigma=\widehat\mu_{\epsilon s_\lambda(\sigma)s_R(\sigma)}\).
Write \(s_\lambda\) as the graph sign on \(\rho_\lambda\).
With \(a>0\), we write \(s_R\) on the pair \(\Sigma|_{H_R}=\Sigma_++\Sigma_-\), with \(H_R=\ker\varepsilon_R\).
Thus, at \(a=0\), we consider \(s_R=1\).
\end{proposition}
\begin{proof}
Let \(B_K\) be the block of \(\xi\rho_\lambda\).
The dual scalar \(z_{\ell'}\) of \(\xi\) has order \(4\), so
\(z_{\ell'}\ne-z_{\ell'}\).
The disjoint block unions
\(\mathcal E_\ell(K,z_{\ell'})\) and
\(\mathcal E_\ell(K,-z_{\ell'})\) imply
\(\varepsilon_KB_K\ne B_K\)
\citebyparen[Theorem~4.8]{SpinCabanesLocal}.
Thus the product block \(B_0\) of
\((\xi\rho_\lambda)\boxtimes\Sigma\) is moved by the twist
\(\tau_0\) for \(\varepsilon_K\boxtimes\varepsilon_R\).
Lemma~\ref{spinb:quadratic-blocks} gives the block
\(b_L=B_0+\tau_0(B_0)\) of \(L_0\) and the irreducible
restriction \(\mu\).

On the Hermitian space \(V_K\), take unitary conjugation \(c\),
and on \(V_K\perp V_R\) put
\(t=c\oplus(-1)^bI_{V_R}\).
Since \(\det(c)=(-1)^b\) and \(\dim V_R\) is odd,
\(\det(t)=1\), \(t^2=1\), and \(t\) centralizes \(R\).
If its spinor norm is \(1\), take \(h=1\).
Otherwise choose a nonsquare
\(u\in C_{q+1}=\{u\in\F_{q^2}^{\times}:u^{q+1}=1\}\)
and let \(h=\operatorname{diag}(u,1,\ldots,1)\) on \(V_K\).
Here \(-1\) is a square in \(C_{q+1}\), so \(u\ne-1\).
On the norm plane \(W=\F_{q^2}\), multiplication by \(u\)
is \(r_{1+u}r_1\); hence
\(\operatorname{sn}(h)=N_{q^2/q}(1+u)(\F_q^\times)^2\)
by \citeby[\S24.h]{MilneClifford}.
As \((1+u)^{q-1}=u^{-1}\),
\(\eta_q(N_{q^2/q}(1+u))=u^{(q+1)/2}=-1\).
Thus \(\gamma_h=ht\) has spinor norm \(1\) and square \(1\),
since \(tht^{-1}=h^{-1}\).
It acts by \((k,v)\mapsto(h\overline k h^{-1},v)\),
with \(\xi(h\overline k h^{-1})=\xi(k)^{-1}\).

Choose models \(R_\lambda,R_\Sigma\) and a graph-extension
operator \(T_0\) for \(\rho_\lambda\), with \(T_0^2=I\),
from \citeby[Theorem~3]{SpinDuMa}.
Then \(T_K=R_\lambda(h)T_0\) has square \(I\) and implements
\(k\mapsto h\overline k h^{-1}\).
Since \(\Sigma\varepsilon_R=\Sigma\), take its normalized
self-twist \(T_R\), with \(T_R^2=I\).
On \(L_0\), use
\(M(k,v)=\xi(k)R_\lambda(k)\otimes R_\Sigma(v)\).
The identity \(\varepsilon_R(v)=\xi(k)^2\) shows that
\(T=T_K\otimes T_R\) implements \(\gamma_h\) on \(M\).
Thus its two extensions send \(\gamma_h\) to \(\pm T\).

The rational characters \(\rho_\lambda,\Sigma\) have coefficient
intertwiners \(C_{\lambda,\sigma},C_{\Sigma,\sigma}\).
They carry \(T_K,T_R\) with signs
\(s_\lambda(\sigma),s_R(\sigma)\), respectively.
If \(\xi^\sigma=\xi\), use their tensor product.
If \(\xi^\sigma=\xi^{-1}\), multiply it by \(I\otimes T_R\),
which changes the scalar \(\xi^{-1}\) back to \(\xi\) on
\(L_0\) and commutes with \(T\).
In both cases \(T\) therefore has coefficient sign
\(s_\lambda(\sigma)s_R(\sigma)\).
For \(a=0\), take \(T_R=I\); then \(\xi|_{L_0}^2=1\)
and the same calculation gives \(s_R=1\).
\end{proof}

\begin{lemma}
\label{spinb:middle-return}
In {\rm Proposition~\ref{spinb:middle-branches}}, we consider \(q=r^f\equiv3\bmod4\).
At rank \(a\), we consider equal symplectic labels \(\rho_1=\rho_2\).
On \(\lambda\), we write the two-core \(\Delta_t\), with \(m=|\Delta_t|\).
Thus, we put \(g_\lambda=\binom m2\bmod2\).
With \(\sigma\in\mathcal H_\ell\), we write \(\sigma(\zeta_r)=\zeta_r^{c_\sigma}\).
On \(N_0\), \(\widehat\mu_\epsilon^\sigma=\widehat\mu_{\epsilon\eta_q(c_\sigma)^{a+g_\lambda}}\) for \(\epsilon\in\{1,-1\}\).
\(\widehat\mu_{{\rm loc},\epsilon}^\sigma=\widehat\mu_{{\rm loc},\epsilon\eta_q(c_\sigma)^{a+g_\lambda}}\) on \(N_{\rm tor}\).
Write \(N_{\rm tor}\) as the marked torus normalizer, with \(I_{\rm loc}=N_{\rm tor}\cap L_0\).
\(\operatorname{Res}_{I_{\rm loc}}^{N_{\rm tor}}\widehat\mu_{{\rm loc},\pm}=\mu_{\rm loc}\in\Irr(I_{\rm loc})\).
With unequal labels \(\rho_1\ne\rho_2\), we choose distinct conjugate sources \(\theta,\theta'\) on \(L_0\).
Thus, we find \(\Theta_{\rm glob}=\operatorname{Ind}_{L_0}^{N_0}\theta\in\Irr(N_0)\).
On \(I_{\rm loc}\), we choose \(\theta_{\rm loc}\in\Irr(I_{\rm loc})\).
\(\Theta_{\rm loc}=\operatorname{Ind}_{I_{\rm loc}}^{N_{\rm tor}}\theta_{\rm loc}\in\Irr(N_{\rm tor})\).
\end{lemma}
\begin{proof}
By \citeby[Theorem~3]{SpinDuMa}, the two graph extensions of
\(\rho_\lambda\) have field \(\Q\) if
\(m\equiv0,1\pmod4\), and \(\Q(\sqrt{-q})\) otherwise.
These extensions factor through \(K/Z(K)\), so the theorem
applies to the marked graph action.
Their exchange sign is therefore
\((\sigma(\sqrt{-q})/\sqrt{-q})^{g_\lambda}\).
Since \(q=r^f\equiv3\pmod4\), \(f\) is odd.
For \(G_r=\sum_{x\in\F_r}\eta_r(x)\zeta_r^x\),
\(G_r^2=-r\) and
\(\sigma(G_r)=\eta_r(c_\sigma)G_r\).
Taking \(\sqrt{-q}=r^{(f-1)/2}G_r\) gives
\(s_\lambda(\sigma)=\eta_q(c_\sigma)^{g_\lambda}\).
For \(K=1\) or \(\mathrm{GU}_1(q)\), this sign is \(1\).
Lemma~\ref{spinb:equal-source-step} gives
\(s_R(\sigma)=\eta_q(c_\sigma)^a\).
Proposition~\ref{spinb:middle-branches} multiplies these signs,
proving the global assertion.

Put \(e=\operatorname{ord}_\ell(q^2)\) and \(a=eu+c\),
with \(0\le c<e\).
The active spinor self-twist \(T_{\rm act}\) from
Proposition~\ref{spinb:two-colours} has sign
\(\eta_q(c_\sigma)^{eu}\).
On \(R_c=\mathrm{SO}_{4c+1}(q)\), the residual involution
character has normalized self-twist \(T_c\) of sign
\(\eta_q(c_\sigma)^c\), by Lemma~\ref{spinb:equal-source-step}.
Take \(T_c=I\) for \(c=0\).
Thus \(T_{R,\rm loc}=T_{\rm act}\otimes T_c\) is an involution
with sign \(\eta_q(c_\sigma)^{eu+c}=\eta_q(c_\sigma)^a\).
If both factors occur, Clifford theory identifies its two
eigenspaces on
\(H_{\rm tot}=\ker(\varepsilon_{\rm act}\boxtimes\varepsilon_c)\)
with the inductions of the sign pairs \((+,+)\) and \((+,-)\)
from \(\ker\varepsilon_{\rm act}\times\ker\varepsilon_c\).
The other representatives are \((-,-)\) and \((-,+)\), respectively.
Consequently their exchange sign is the product of the two
factor signs, also when both signs are \(-1\).
For \(u=0\) use \(T_c\); for \(a=0\) take the identity.

Let \(Q_K\le K\) be the marked toral subgroup,
\(K_{\rm loc}=N_K(Q_K)\), and
\(\rho_{\lambda,\rm loc}=\Omega_K(\rho_\lambda)\).
By \citeby[Proposition~8.5 and \S8.1]{RSST}, the two graph-extension
sets over \(\rho_\lambda,\rho_{\lambda,\rm loc}\) admit a bijection
commuting with the graph sign and coefficient automorphisms in
\(\operatorname{Gal}(\overline\Q_\ell/\Q_\ell)\).
On a common finite cyclotomic field \(E\) of their values,
embedded in \(\overline\Q_\ell\), this group has the same image
as \(\mathcal H_\ell\).
The local unitary graph sign is therefore \(s_\lambda\).

For active \(K\), \(d=2e\) with odd \(e\).
On \(W=\F_{q^{2e}}\), use the antiunitary involution
\(\iota:x\mapsto x^{q^e}\).
Together with unitary conjugation \(\iota_0\) on the residual
space \(V_0\) and \((-1)^bI_{V_R}\), it gives the local graph
involution \(g_{\rm loc}\).
If its spinor norm is nonsquare, choose a nonsquare
\(\alpha\in C_{q+1}\) and multiply it by \(h=\alpha I_W\).
Its determinant \(\alpha^e\) is nonsquare in \(C_{q+1}\),
so the spinor norm calculation of
Proposition~\ref{spinb:middle-branches} gives
\(\operatorname{sn}(hg_{\rm loc})=1\).
Since \(\iota h\iota^{-1}=h^{-1}\), the corrected lift still
has square \(1\).
For wholly residual \(K\), use the same correction on one
unitary coordinate of \(V_0\); if no correction is needed, take \(h=1\).

Write \(T_{K,\rm loc}\) for the local graph-extension operator
and \(R_{\lambda,\rm loc}\) for its model on \(K_{\rm loc}\).
A coefficient intertwiner fixes \(R_{\lambda,\rm loc}(h)\),
so \(T'_K=R_{\lambda,\rm loc}(h)T_{K,\rm loc}\) retains the
sign \(s_\lambda\).
On the tensor source put
\(T_{\rm loc}=T'_K\otimes T_{R,\rm loc}\).
If \(\sigma\) inverts \(\xi\), the additional correction
\(I\otimes T_{R,\rm loc}\) commutes with \(T_{\rm loc}\),
exactly as in Proposition~\ref{spinb:middle-branches}.
Hence the local exchange sign is
\(s_\lambda(\sigma)\eta_q(c_\sigma)^a
=\eta_q(c_\sigma)^{a+g_\lambda}\).
In the active unitary case \(\operatorname{ord}_\ell(-q)=e\)
is odd; \citeby[Lemma~2.3(c)]{RSST} then fixes \(\sqrt{-q}\),
so both the global and local signs are \(1\).

For unequal \(\rho_1,\rho_2\), the graph exchanges their two
ordered source labels. Core--quotient reconstruction preserves
this distinction locally.
Thus both source inertias have index \(2\), and Clifford theory
gives the asserted irreducible inductions globally and locally.
\end{proof}

\begin{lemma}
\label{spinb:core-block}
We consider \(\ell'\)-degree packet \(\mathcal P\) and core/quotient bijection \(\Omega_{D_0}\) on \(D_0\).
With toral \(\ell\)-subgroups \(Q_K,Q_R\), we put \(Q_{D_0}=Q_K\times Q_R\).
Write Brauer correspondence \(\mathfrak b_{D_0}\) with \(\N_{D_0}(Q_{D_0})\), for defect group \(P_{D_0}\in\Syl_\ell(D_0)\).
With \(\chi\in\mathcal P\), \(\operatorname{bl}(\Omega_{D_0}(\chi))=\mathfrak b_{D_0}(\operatorname{bl}(\chi))\).
Put \(\mathcal P_{L_0}=\{\theta\in\Irr(L_0)\mid\exists\chi\in\mathcal P,\ \langle\operatorname{Res}_{L_0}^{D_0}\chi,\theta\rangle\ne0\}\).
Thus, \(\operatorname{bl}(\Omega_{L_0}(\theta))=\mathfrak b_{L_0}(\operatorname{bl}(\theta))\) for \(\theta\in\mathcal P_{L_0}\).
With defect group \(P_{D_0}\), we write \(\mathfrak b_{L_0}\) with \(\N_{L_0}(Q_{D_0})\).
\end{lemma}
\begin{proof}
Put \(d=\operatorname{ord}_\ell(q)\), \(e=\operatorname{ord}_\ell(q^2)\),
and \(2a=ew+c\), with \(0\le c<e\).
For the orthogonal factor take
\(L_R=T^w\times\mathrm{SO}_{2c+1}(q)\),
\(|T|=q^e-(-1)^{d+1}\), and \(Q_R=(T_\ell)^w\).
Its label is
\(\lambda_R=(\boxtimes_i\lambda_i)\boxtimes\psi_c\),
where \(\lambda_i\in\{1_T,\varepsilon_T\}\) and
\(\psi_c\) has cores \(\kappa_1,\kappa_2\).
If the unitary factor is active, \(d=2e\) with odd \(e\).
Write \(b=ev+j\), \(0\le j<e\), and take
\(L_K=T_U^v\times\mathrm{GU}_j(q)\), \(|T_U|=q^e+1\),
\(Q_K=((T_U)_\ell)^v\), and
\(\lambda_K=(1_{T_U^v}\boxtimes\psi_j)\xi|_{L_K}\),
with \(\psi_j\) the residual \(e\)-core character.
For an inactive factor take \(L_K=K\), \(Q_K=1\).
In either factor \(X\in\{R,K\}\),
\(Q_X=Z(L_X)_\ell\le\ker\lambda_X\) and
\(\ell\nmid|L_X/Q_X|\).
Thus \(L_X=Q_X\times D_X\) for an \(\ell'\)-complement \(D_X\);
each block of \(L_X\) has exactly one character trivial on \(Q_X\).

Let \(\mathbf G^F=X\) and \(\mathbf L^F=L_X\).
The natural \(Q_X\)-weight spaces give \(C_{\mathbf G}(Q_X)=\mathbf L\).
The \(\Phi_d\)-parts of the displayed tori have \(\ell\)-part \(Q_X\), so \(\mathbf L\) is \(d\)-split.
For each \(\chi_X\) in the chosen core packet,
\(\langle\chi_X,R_{\mathbf L}^{\mathbf G}(\lambda_X)\rangle\ne0\):
this follows from the unipotent core parametrization in \cite[Theorem~6.7(ii)]{SpinCabanesLocal} and its compatibility with Jordan decomposition in \cite[Theorem~3.2(ii)]{SpinRossi}, after removing \(\xi\) on \(K\).
The character \(\lambda_X\) lies in an \(\ell'\)-series, since it is trivial on \(Q_X\) and \(|L_X/Q_X|\) is prime to \(\ell\).
The groups have classical type and \(\ell\) is odd, so \cite[Theorem~2.5]{CEBlocks} applies.
As \(C_X(Z(L_X)_\ell)=L_X\), it gives
\((1,\operatorname{bl}_X(\chi_X))\le(Q_X,\operatorname{bl}_{L_X}(\lambda_X))\).

Put \(N_X=\N_X(Q_X)\) and \(b_X=\operatorname{bl}_{L_X}(\lambda_X)\).
Since \(Q_X\lhd N_X\) and \(C_{N_X}(Q_X)=L_X\),
\citeby[Proposition~6.2.2]{BensonRepI} places all block idempotents
of \(kN_X\) in \(Z(kL_X)^{N_X}\), for an algebraically closed field \(k\) of characteristic
\(\ell\). Conversely that invariant centre is central in \(kN_X\).
Hence \(\sum_{b\in b_X^{N_X}}b\) is the unique block \(B_X\) above \(b_X\).
Every local character
\(\operatorname{Ind}_{(N_X)_{\lambda_X}}^{N_X}
(\widehat\lambda_X\eta)\), with
\(\eta\in\Irr((N_X)_{\lambda_X}/L_X)\), belongs to \(B_X\).

Extend the subpair \((Q_X,b_X)\) to a maximal pair \((P_X,c_X)\)
by \citeby[Theorem~5.2(ii)]{SpinCabanesLocal}.
The degree of \(\chi_X\) is prime to \(\ell\), so \(P_X\in\Syl_\ell(X)\).
Its toral coordinates give \(P_X=Q_X\rtimes U\) with permutation
action. Lemma~\ref{spinb:charbase} makes \(Q_X\) its unique largest
abelian subgroup, including \(P_X=1\); hence \(N_X(P_X)\le N_X\).
For \(Q_X\le A\le P_X\),
\(\Cen_X(A)=\Cen_{N_X}(A)\).
The same maximal pair therefore lies above \(b_X\) in \(N_X\).
Uniqueness of \(B_X\) and
\citeby[Theorem~1.17(i)]{SpinCabanesLocal} identify it with
\(\mathfrak b_X(\operatorname{bl}_X(\chi_X))\).

Take products in \(D_0\), whose normalizer is \(N_K\times N_R\).
This proves the assertion for \(\Omega_{D_0}\).
Since \(\ell\ne2\), \(Q_{D_0}\le L_0\).
The quadratic twist
\(\tau_0(g)=(\varepsilon_K\boxtimes\varepsilon_R)(g)g\)
satisfies
\(\operatorname{Br}_{Q_{D_0}}\tau_0
=\overline\tau_0\operatorname{Br}_{Q_{D_0}}\).
Lemma~\ref{spinb:quadratic-blocks} therefore descends the same
block correspondence through \(\operatorname{Res}_{L_0}^{D_0}\),
giving the assertion for \(\Omega_{L_0}\).
\end{proof}

\subsectionanchor{spinb:middle-field}
We consider \(G=\Omega_{2n+1}(q)\) and \(P\in\Syl_\ell(G)\).
By Proposition~\ref{spinb:admiss}, we write toral \(Q\le P\), characteristic in \(P\).
Write companion \(H\le G\), with \(P\le H\) and put \(M=\N_G(Q)\) and \(U=\N_H(Q)\).
Thus, \(P\in\Syl_\ell(M)\cap\Syl_\ell(U)\).
With rational Levi normalizer \(H\), we consider semisimple \(\ell'\)-element \(s\).
We consider companion \(H\) for quasi-isolated reduction at \(s\).
Choose splitting system \((\mathcal K,\mathcal O,k)\), with \(\mathcal K=\operatorname{Frac}(\mathcal O)\) and \(\operatorname{char}(k)=\ell\).
Write series idempotents \(e_s\in Z(\mathcal OG)\) and \(e_s^H\in Z(\mathcal OH)\).
Write \(\bar e_s\in Z(kG)\) and \(\bar e_s^H\in Z(kH)\) modulo \(J(\mathcal O)\).
Write block sums on \(\mathcal E_\ell(G,s),\mathcal E_\ell(H,s)\).
On \(kG\), we write the conjugation action \(u:x\mapsto uxu^{-1}\) of \(Q\).
Thus, we write the Brauer map \(\mathrm{Br}_Q:(kG)^Q\to k\Cen_G(Q)\).
\(\mathrm{Br}_Q(\sum_{g\in G}a_gg)=\sum_{g\in\Cen_G(Q)}a_gg\).
Put \(\overline e_M=\mathrm{Br}_Q(\bar e_s)\in k\Cen_G(Q)\).
Since \(\overline e_M\) is \(M\)-invariant, \(\overline e_M\in Z(kM)\).
Choose its unique central lift \(e_M\in Z(\mathcal OM)\) and put \(\overline e_U=\mathrm{Br}_Q(\bar e_s^H)\in Z(kU)\), with central lift \(e_U\in Z(\mathcal OU)\).
Define \(Y_{s,Q}(M)=\{\psi\in\Irr_{\ell'}(M,e_M)\mid Q\le\ker\psi\}\).
Put \(Y_{s,Q}(U)=\{\varphi\in\Irr_{\ell'}(U,e_U)\mid Q\le\ker\varphi\}\).

Write \(\Delta Q=\{(u,u):u\in Q\}\) and \(\Delta R=\{(u,u):u\in R\}\) for \(R\le Q\).
Put bimodule action \((g,h)v=gvh^{-1}\) for \((g,h)\in G\times H\) and put \(S_Q=\N_{G\times H}(\Delta Q)\le M\times U\).
By \citeby[Proposition~1.12]{SpinRuhDerived} and \citeby[\S1.6]{SpinRuhQuasi}, we write global complex \(\mathcal C\).
Then, we write \(\overline{\mathcal C}^j=k\otimes_{\mathcal O}\mathcal C^j\) in degree \(j\) and put \(\mathcal C_Q^j=(\overline{\mathcal C}^j)^{\Delta Q}/\sum_{R<Q}\operatorname{Tr}_{\Delta R}^{\Delta Q}((\overline{\mathcal C}^j)^{\Delta R})\).
\(\operatorname{Tr}_{\Delta R}^{\Delta Q}(m)=\sum_{u\in[\Delta Q/\Delta R]}um\) for \(m\in(\overline{\mathcal C}^j)^{\Delta R}\).
Choose coset representatives \([\Delta Q/\Delta R]\) in \(\Delta Q\).
Thus, we put \(d_Q^j([m])=[\overline d^{\,j}(m)]\) on \(\mathcal C_Q\).

\begin{lemma}\label{spinb:q-kernel}
Let \(B_M,B_U\) be corresponding full-defect blocks of \(M,U\), and let
\(\mathfrak M_Q:\Irr(U,B_U)\to\Irr(M,B_M)\) be the Morita correspondence
from \(\mathcal C_Q\).
Thus, \(Q\le\ker\varphi\Longleftrightarrow Q\le\ker\mathfrak M_Q(\varphi)\) for \(\varphi\in\Irr(U,B_U)\).
It also maps \(Y_{s,Q}(U)\cap\Irr(U,B_U)\) onto
\(Y_{s,Q}(M)\cap\Irr(M,B_M)\).
\end{lemma}
\begin{proof}
Take the permutation lift \(P_Q\) of \(\mathcal C_Q\) from
\citeby[Proposition~1.12]{SpinRuhDerived} and
\citeby[\S1.6]{SpinRuhQuasi} on the quotient by \(\Delta Q\),
and put \(V_Q=H^{d_Q}(P_Q)\).
Thus \(uv=vu\) for \(u\in Q\), \(v\in V_Q\).
Since \(Q\lhd M,U\), the averaging idempotent
\(e_Q=|Q|^{-1}\sum_{u\in Q}u\) is central in both ordinary
group algebras.
Its left and right actions agree on
\(\mathcal KM\otimes_{\mathcal K C_M(Q)}\mathcal KV_Q
 \otimes_{\mathcal K C_U(Q)}\mathcal KU\).
The quotient map
\(a\otimes v\otimes b\mapsto(a,b^{-1})\otimes v\)
passes this equality to the induced normalizer bimodule
\(\mathcal KW_Q\) and its block summands.
The inverse bimodule has the same property.
The Morita equivalence therefore identifies the submodules on
which \(e_Q\) acts as \(1\); for an irreducible character
this is exactly the condition \(Q\le\ker\varphi\).

The induced perfect isometry preserves height
\citebyparen[\S1]{KLcyclic}.
Both blocks have full defect \(P\), so
\(v_\ell(\varphi(1))=h_U(\varphi)\) and
\(v_\ell(\mathfrak M_Q(\varphi)(1))
=h_M(\mathfrak M_Q(\varphi))\).
It consequently preserves \(\ell'\)-degree.
For the block idempotents \(e_M,e_U\), \(e_MW_Q=W_Qe_U\) preserves the prescribed series,
giving the asserted equality of \(Y_{s,Q}\)-sets.
\end{proof}

Let \(I,I_Q\) be the correspondences afforded by
\(\mathcal C,\mathcal C_Q\), and choose the middle map \(J\) by
Lemmas~\ref{spinb:quadratic-block-lift}, \ref{spinb:core-block}
and~\ref{spinb:middle-return}. Put \(F=I_QJI^{-1}\).

\begin{proposition}
\label{spinb:mixed-unitary-packet}
We consider \(n=2a+b\ge3\), \(b>0\) and \(q\equiv3\bmod4\).
Write \(\ell,s\) from {\rm Section~\ref{spinb:unitary-middle}}.
Put \(\mathcal G^*=(\mathbf G^*)^{F^*}\) and \(m_s=|\mathcal G^*:\Cen_{\mathcal G^*}(s)|_{r'}\), with \(\ell\nmid m_s\).
We assume that \(P\in\Syl_\ell(G)\) lies in companion \(H\).
By {\rm Section~\ref{spinb:degree}}, we write the domain \(\mathcal D_{\rm deg}\).
Then, on \(\mathcal P_s=\mathcal E(G,s)\cap\Irr_{\ell'}(G)\), \(F=I_QJI^{-1}:\mathcal P_s\to Y_{s,Q}(M)\) is bijective.
With \(\chi\in\mathcal P_s\), we put \(E_\chi=(\Aut(G)_P)_{\chi^{\mathcal H_\ell}}\).
Thus, for \(\psi=F(\chi)\), \((G\rtimes E_\chi,G,\chi)_{\mathcal H_\ell}{\rm \hyperref[eq:triple]{\succeq_c}}(M\rtimes E_\chi,M,\psi)_{\mathcal H_\ell}\).
With \(Z=\ker(\pi:\widetilde G\to G)\), we put \(\mathcal P_{\rm triv}=\{\widetilde\chi\in\Irr_{\ell'}(\widetilde G):Z\le\ker\widetilde\chi\}\).
Put \(\widetilde\chi=\chi\circ\pi\), \(\widetilde M=\pi^{-1}(M)\) and \(\widetilde\psi=\psi\circ\pi|_{\widetilde M}\).
By {\rm Section~\ref{sec:B}}, on \(E_\chi\), we choose the lifted action \(E_\chi\to\Aut(\widetilde G)\), with \(\pi(x^a)=\pi(x)^a\).
\((\widetilde G\rtimes E_\chi,\widetilde G,\widetilde\chi)_{\mathcal H_\ell}{\rm \hyperref[eq:triple]{\succeq_c}}(\widetilde M\rtimes E_\chi,\widetilde M,\widetilde\psi)_{\mathcal H_\ell}\).
\end{proposition}
\begin{proof}
Write \(I:\Irr(H,e_s^H)\to\Irr(G,e_s)\) from \(\mathcal C\).
Write \(I_Q:\Irr(U,e_U)\to\Irr(M,e_M)\) from the permutation lift of \(\mathcal C_Q\).
On \(\mathcal O\), we consider coefficient operation \(\sigma\), with \(\sigma|_{\mathbb Z_\ell}=1\).
Write \(\widetilde{\mathbf G}=\operatorname{Spin}_{2n+1}\), with \(\widetilde G=\widetilde{\mathbf G}^F\).
Write quotient \(\pi:\widetilde G\to G\), with \(\ker\pi=\langle z\rangle\) and central character \(+1\).
Thus, we choose projective dual element \(s\), with lift \(\widetilde s\in\operatorname{Sp}_{2n}(q)\).
Write \(\mathbf G^*=\widetilde{\mathbf G}^*\) and minimal dual Levi \(\mathbf L_s^*\) containing \(\Cen_{\mathbf G^*}(s)^\circ\) and write dual Levi \(\widetilde{\mathbf L}_s\) and put \(L=\pi(\widetilde{\mathbf L}_s^F)\).
In particular, by \citeby[Lemma~6.12(ii)]{FeitMS}, \(A_s=H/L\) has order \(2\).
With \(\widetilde s\), we consider \(V_1,V_{-1}\) of dimension \(2a\), and unitary space \(V_{\{\pm i\}}\).
On \(\mathbf L_s^*\), we write the symplectic space \(V_1\perp V_{-1}\).
\(s^m\in\{s,s^{-1}\}\) for odd \(m\).
On \(V_{\{\pm i\}}\), \((-\widetilde s^{-1})|_{V_{\{\pm i\}}}=\widetilde s|_{V_{\{\pm i\}}}\).
Since \(\dim V_1=\dim V_{-1}=2a\), we choose \(g\in\operatorname{Sp}(V_1\perp V_{-1})(q)\), with \(g(V_1)=V_{-1}\) and \(g(V_{-1})=V_1\).
Write the projective image \(\overline g\in(\mathbf L_s^*)^{F^*}\) of \(g\oplus I_{V_{\{\pm i\}}}\).
Thus, \(g\widetilde s g^{-1}=-\widetilde s^{-1}\) and \(\overline g s\overline g^{-1}=s^{-1}\).
Put series projector \(\pi_s=e_s^{L}\) on \(\mathcal OL\) and have that \(\pi_s^\sigma=\pi_s\).
Put central projector \(e_+=(1+z)/2\) on \(\widetilde G\).
On \(G\times L\), we put \(\mathcal P_Y=e_+(\mathcal O\otimes_{\mathbb Z_\ell}\mathcal P_{Y,0})e_+\).
By \citeby[\S1.3]{SpinRuhQuasi}, we choose bounded permutation model \(\mathcal P_{Y,0}=\mathrm G\Gamma_c(Y,\mathbb Z_\ell)\), with \(Y=Y_{\widetilde{\mathbf U}}^{\widetilde{\mathbf G}}\).
Since \(F(\widetilde{\mathbf L}_s)=\widetilde{\mathbf L}_s\), we choose parabolic \(\widetilde{\mathbf P}_s=\widetilde{\mathbf L}_s\ltimes\widetilde{\mathbf U}\).
Put \(\mathcal E_s=\mathcal P_Y\otimes_{\mathcal OL}\mathcal OL\pi_s\).
Over \(\mathcal O\), \(\mathcal E_s^\sigma\simeq\mathcal E_s\).
By \citeby[Theorem~1.1 and Lemma~1.3]{SpinRuhQuasi}, we choose extension \(\mathcal C\) over \(H\).
\(|H^1(F,Z(\widetilde{\mathbf G}))|\mid2\), so \(\ell\nmid|H^1(F,Z(\widetilde{\mathbf G}))|\).

Put \(D=G\times H\) and \(D_1=G\times L\) and write bounded permutation homotopy category \(\mathcal H_{\rm perm}\) over \(\mathcal O\).
We consider ambient block \(b'\), with \(A_{b'}=\mathcal OGb'\) and corresponding algebra \(B_{b'}=\mathcal OHc'\).
In block \(b'\), we put \(\mathcal C_{b'}=b'\mathcal Cc'\), with inverse \(\mathcal C_{b'}^{-1}\).
Thus, \(\mathcal C_{b'}\otimes_{B_{b'}}\mathcal C_{b'}^{-1}\simeq A_{b'}\).
\(\operatorname{End}_{\mathcal H_{\rm perm}}(\mathcal C_{b'})\simeq Z(A_{b'})\).
Since \(Z(A_{b'})\) is local, \(\mathcal C_{b'}\) is indecomposable.
\([D:D_1]=2\) and \(2\in\mathcal O^\times\).
On \(H/L\), we write \(\varepsilon\in\Irr(H/L)\), with \(\varepsilon\ne1\).
Thus, \(\mathcal O[H/L]\simeq\mathcal O\oplus\mathcal O_\varepsilon\).
Put \(\mathcal C_1=(\mathcal C_{b'})^\sigma\) and \(\mathcal C_2=\mathcal C_{(b')^\sigma}\) and have that \(\operatorname{Res}_{D_1}^D\mathcal C_1\simeq\operatorname{Res}_{D_1}^D\mathcal C_2\).
Write \(\mathcal C_i(\nu)=\mathcal C_i\otimes(1_G\boxtimes\nu)\) for \(\nu\in\{1_H,\varepsilon\}\).
\(\operatorname{Ind}_{D_1}^D\operatorname{Res}_{D_1}^D\mathcal C_i\simeq\mathcal C_i\oplus\mathcal C_i(\varepsilon)\).
By Krull--Schmidt in \(\mathcal H_{\rm perm}\), \(\mathcal C_1\simeq\mathcal C_2(\nu)\) for one \(\nu\in\{1_H,\varepsilon\}\).
On the entire block \(b'\), we write \(\nu=\nu_{\sigma,b'}\).
Since \(\ell\ne2\), \(\nu|_Q=1\).
We consider \(m\in((\overline{\mathcal C}_i)^j)^{\Delta Q}\).
Thus, \((m\otimes1)^\sigma=m^\sigma\otimes1\) with twist \(\nu\).
\(\sigma\operatorname{Tr}_{\Delta R}^{\Delta Q}(m)=\operatorname{Tr}_{\Delta R}^{\Delta Q}(\sigma(m))\).
\(\mathrm{Br}_{\Delta Q}(\mathcal C_i(\nu))\simeq\mathrm{Br}_{\Delta Q}(\mathcal C_i)\otimes(1_M\boxtimes\nu|_U)|_{S_Q}\).
Thus, we write local twist \(\nu_Q=\nu|_U\) for \(I_Q\) from \(\mathcal C\).

With \(\mathcal X\subseteq\Irr_{\ell'}(H,e_s^H)\), we write middle bijection \(J:\mathcal X\to\mathcal Y\).
Apply Lemma~\ref{spinb:quadratic-block-lift} using the block
matching of Lemma~\ref{spinb:core-block} and the exchange
characters of Lemma~\ref{spinb:middle-return}.
The resulting map preserves the full-defect blocks and satisfies
\(J(\vartheta^\sigma)=J(\vartheta)^\sigma\) and
\(J(\vartheta\varepsilon)=J(\vartheta)\varepsilon|_U\).
Core--quotient reconstruction commutes with exchanging the two
symplectic labels, so these identities include the unequal-label
induced characters.

Put \(C=\Cen_H(Q)\) and \(\overline C=C/Q\) and write residual ranks \(r_i<e_i\), with torus periods \(e_i\).
Write the component index \(c_{\rm comp}\in\{1,2\}\) in \(\overline C\).
Since \(\ell\ne2\), \(\ell\nmid|\overline C|\).
\(Q\in\Syl_\ell(C)\) and \(Q\le Z(C)\).
Thus, we choose the unique \(\psi_{b_C}\in\Irr(C,b_C)\) with \(Q\le\ker\psi_{b_C}\) in each block \(b_C\).
With \(\overline\psi_{b_C}\in\Irr(\overline C)\), \(\psi_{b_C}=\operatorname{Inf}_{\overline C}^C\overline\psi_{b_C}\).
By Lemma~\ref{spinb:core-block}, we write characters \(\lambda_R,\lambda_K\) on \(L_R,L_K\).
\([D_0:L_0]=[H:L]=2\).
Write normalizer orbits \(\mathcal O_N=\{\psi_{b_C}^U:b_C\overline e_U=b_C\}\).
In the active case, we write \(a=eu+c_0\) and \(b=ev+j\), with \(2c_0+j<e\).
Thus, we write active multiplicities \((u,u,v)\) for \(\widetilde s\).
On \(T\), we write colours \((\mathfrak c_1,\mathfrak c_2,\mathfrak c_4)=(1_T,\varepsilon_T,\xi_T)\), with \(\xi_T^2=\varepsilon_T\) and \(|T|=q^e+1\).
Put \(\mathbf c=(c_0,c_0,j)\).
With inactive \(K\), we write residual unitary space \(V_K\).
Write relative labels \(\eta\in\mathcal D_J\) over \(\mathcal O_N\).
Put multiplicity \(e_{\theta_\eta}=\langle\operatorname{Res}_C^U\theta_\eta,\psi_{b_C}\rangle_C\).
Then, by \citeby{Clifford1937} \(\operatorname{Res}_C^U\theta_\eta=e_{\theta_\eta}\sum_{\psi'\in\psi_{b_C}^U}\psi'\).
\(\ell\nmid[U:U_{\psi_{b_C}}]e_{\theta_\eta}\psi_{b_C}(1)\).
Thus, we find \(J(\mathcal X)=\mathcal Y=Y_{s,Q}(U)\).
By \citeby[\S2.8]{SpinRuhDerived}, we write the series idempotents \(e_M,e_U\).
By Lemma~\ref{spinb:q-kernel}, \(I_Q(Y_{s,Q}(U))=Y_{s,Q}(M)\).
Put \(F=I_QJI^{-1}\) on \(I(\mathcal X)\) and consider \(\vartheta\in\mathcal X\), with \(b'=\operatorname{bl}_G(I(\vartheta))\) and \(\nu=\nu_{\sigma,b'}\).
\(I(\vartheta)^\sigma=I(\vartheta^\sigma\nu)\).
\(F(I(\vartheta)^\sigma)=I_QJ(\vartheta^\sigma\nu)\).
\(I_QJ(\vartheta^\sigma\nu)=I_Q(J(\vartheta)^\sigma\nu|_U)\).
Since \(\nu_Q=\nu|_U\), \(I_Q(J(\vartheta)^\sigma\nu|_U)=I_Q(J(\vartheta))^\sigma\).
Thus, we find \(F(I(\vartheta)^\sigma)=F(I(\vartheta))^\sigma\).

First, \(I(\mathcal X)=\mathcal E(G,s)\cap\Irr_{\ell'}(G)\) under the Lusztig construction for \(I\).
With \(u\ne1\), we consider an \(\ell\)-element \(u\in\Cen_{\mathcal G^*}(s)\).
\(|s|\mid4\) and \(su=us\).
Since \(\ell\ne2\), \((su)_\ell=u\ne1=s_\ell\), so \(su\not\sim s\).
By \(I\), we write full-defect correspondence \(\mathfrak M\).
\(\ell\nmid\vartheta(1)\Longleftrightarrow\ell\nmid I(\vartheta)(1)\).
By \citeby[Lemma~1.3]{SpinRuhQuasi}, we write diagonal action \(\mathfrak d\) on \(\mathcal C\), with \(\mathfrak d(Q)=Q\).
We find \(\mathrm{Br}_{\Delta Q}(\mathcal C^{\mathfrak d})\simeq\mathcal C_Q^{\mathfrak d}\).
Thus, \(I(\vartheta^{\mathfrak d})=I(\vartheta)^{\mathfrak d}\) and \(I_Q(\varphi^{\mathfrak d})=I_Q(\varphi)^{\mathfrak d}\).
With \(N_0=L_0\rtimes\langle\gamma_h\rangle\), we put \(\widehat D_0=D_0\rtimes\langle\gamma_h\rangle\).
Put \(\mathcal N_-=D_0\setminus L_0\).
Then, by the Frattini argument on \(P\), choose \(d_-\in\mathcal N_-\cap\N_{D_0}(Q)\).
Write quotient sign \(\varepsilon_0\in\Irr(N_0/L_0)\), with \(\varepsilon_0(\gamma_h)=-1\).
If \(\rho_1=\rho_2\), we put \(\chi_0=(\xi\rho_\lambda)\boxtimes\Sigma\).
\(\chi_0^{\gamma_h}=\chi_0(\varepsilon_K\boxtimes\varepsilon_R)\ne\chi_0\).
By \citeby[Theorem~6.11]{IsaacsCT},
\(\Xi=\operatorname{Ind}_{D_0}^{\widehat D_0}\chi_0\in\Irr(\widehat D_0)\).
If \(\operatorname{Res}_{L_0}^{N_0}\mu_\pm=\mu\) and \(\mu_+\ne\mu_-\), we consider \(\mu_+,\mu_-\in\Irr(N_0)\).
Since \(\widehat D_0=D_0N_0\) and \(D_0\cap N_0=L_0\),
\citeby[Problem~5.2]{IsaacsCT} gives
\(\operatorname{Res}_{N_0}^{\widehat D_0}\Xi=\operatorname{Ind}_{L_0}^{N_0}\mu=\mu_++\mu_-\).
Thus, \(\mu_\pm^{d_-}=\mu_\mp=\mu_\pm\varepsilon_0\).
With \(\rho_1\ne\rho_2\), \(\Theta_{\rm glob}^{d_-}=\Theta_{\rm glob}=\Theta_{\rm glob}\varepsilon_0\).
Over \(\mathcal O_N\), with \(\rho_1=\rho_2\), \(\mu_{{\rm loc},\pm}^{d_-}=\mu_{{\rm loc},\mp}=\mu_{{\rm loc},\pm}\varepsilon_0|_U\).
Alternatively, with \(\rho_1\ne\rho_2\), \(\Theta_{\rm loc}^{d_-}=\Theta_{\rm loc}=\Theta_{\rm loc}\varepsilon_0|_U\).
\(J(\vartheta\varepsilon_0)=J(\vartheta)\varepsilon_0|_U\).
We obtain \(F(\chi^{\mathfrak d})=F(\chi)^{\mathfrak d}\).

Put \(D=\mathrm{SO}_{2n+1}(q)\) and \(B=D\rtimes\langle F_r\rangle\).
Above \(\chi\in\mathcal P_s\), we consider a \(D\)-parent \(\theta_D\).
With \(\rho_\lambda^{\gamma_h}=\rho_\lambda\), choose rational unipotent \(\rho_1,\rho_2,\rho_\lambda\).
Consider \(g_{\rm inv}\in\operatorname{Sp}_{2n}(q)\), with \(g_{\rm inv}\widetilde s g_{\rm inv}^{-1}=\widetilde s^{-1}\).
Thus, \(g_{\rm inv}(V_1)=V_1\) and \(g_{\rm inv}(V_{-1})=V_{-1}\).
\(g_{\rm inv}(V_i)=V_{-i}\) and \(g_{\rm inv}(V_{-i})=V_i\).
On \(K\), we write the graph action \(k\mapsto\gamma_h(k)\).
By the Jordan labels \((\rho_1,\rho_2,\rho_\lambda)\), \(\mathbb Q(\theta_D)=\mathbb Q\) and \(\theta_D^{F_r}=\theta_D\).
Alternatively, consider the other lift \(s'=-\widetilde s\) of \(s\).
At \(s'\), write the label pair \((\rho_2,\rho_1)\), with \(\mathbb Q(\theta_D)=\mathbb Q\) and \(\theta_D^{F_r}=\theta_D\).
By \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}, choose \(\widehat\theta_D\in\Irr(B)\), with \(\mathbb Q(\widehat\theta_D)=\mathbb Q\).
Next, we put \(D_Q=\N_D(Q)\) and \(B_Q=\N_B(Q)\).
Choose \(\Phi=gF_r\in B_Q\), with \(g\in G\), preserving the marked
torus, and put \(c=\Phi^f\in D_Q\).
On active quartic coordinates, \(d=2e\) with odd \(e\).
Let \(U_4\) be the rational permutation exchanging the inverse
quartic weights; it fixes their common inertia label and has
\(U_4^2=I\).
The coordinate rotations in \(c\) have exponents \(e+1\)
(or \(e-1\) in the inverse convention) on these coordinates,
and \(1\) on the other colours.
Thus \(\rho_{\rm act}(c_{\rm act})=\gamma U_4\), where
\(\gamma\in\mu_d\) and \(c_{\rm act}\) is the active component of \(c\).
If no quartic coordinate is active, take \(U_4=I\).
Put \(D_r=\operatorname{ord}_\ell(r)\).
Since \(d=D_r/\gcd(D_r,f)\), choose
\(\alpha\in\mu_{D_r}\) with \(\alpha^f=\gamma\).
Then \(T_{\rm act}=\alpha U_4\) satisfies
\(T_{\rm act}^f=\rho_{\rm act}(c_{\rm act})\), since \(f\) is odd.
\(D_r\mid\ell-1\) gives \(\alpha^\sigma=\alpha\).
The coefficient correction is \(I\) or \(U_4\) according as
\(\sigma\) fixes or inverts the quartic weight, so it commutes
with \(T_{\rm act}\).
On \(V_O\), we write cyclic/symmetric matrices \(M_{\rm cyc},M_{\rm sym}\), with entries in \(\mathbb Q(\mu_{2e})\).
On the unitary coefficient space \(V_U\), we write \(M_{\rm cyc},M_{\rm sym}\) over \(\mathbb Q(\mu_e)\).
If \(d\) is odd, \(e=d\) and \(2e\mid\ell-1\).
Alternatively, with even \(d\), \(2e=d\mid\ell-1\).
\(\mathbb Q(\mu_{2e}),\mathbb Q(\mu_e)\) are fixed by \(\mathcal H_\ell\).
\(M_{\rm cyc}^\sigma=M_{\rm cyc}\) and \(M_{\rm sym}^\sigma=M_{\rm sym}\).
Choose residual parent \(\theta_{\rm res}\) on \(D_{\rm res}=\mathrm{SO}(V_{\rm res})\).
On \(D_{\rm res}\), let \(\Phi_{\rm res}\) be the image of \(\Phi\)
in \(D_{\rm res}\rtimes\langle\varphi_{\rm res}\rangle\), where
\(|\varphi_{\rm res}|\mid f\) and
\(\Phi_{\rm res}^f=c_{\rm res}\), the residual component of \(c\).
By the Jordan labels of \(\theta_{\rm res}\), \(\mathbb Q(\theta_{\rm res})=\mathbb Q\) and \(\theta_{\rm res}^{\varphi_{\rm res}}=\theta_{\rm res}\).
By \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}, choose \(\widehat\theta_{\rm res}\), with \(\mathbb Q(\widehat\theta_{\rm res})=\mathbb Q\).
Then, put \(T_{\rm res}=\widehat\rho_{\rm res}(\Phi_{\rm res})\).
Thus, put \(\mathcal T=T_{\rm act}\otimes T_{\rm res}\), with \(\mathcal T^f=\rho_{D_Q}(c)\).
If \(x\in D_Q\), \(\mathcal T\rho_{D_Q}(x)\mathcal T^{-1}=\rho_{D_Q}(\Phi x\Phi^{-1})\).
Choose extension \(\widehat\theta_{D_Q}\in\Irr(B_Q)\), with \(\widehat\theta_{D_Q}^\sigma=\widehat\theta_{D_Q}\) for \(\sigma\in\mathcal H_\ell\).

Put \(A=G\rtimes\langle F_r\rangle\) and \(A_Q=A\cap B_Q\).
Then, \(B=DA\) and \(D\cap A=G\).
\([D:G]=[D_Q:M]=2\).
Since \(g\in G\), \(B_Q=D_QA_Q\) and \(D_Q\cap A_Q=M\).
Thus, \(A_Q/M\simeq B_Q/D_Q\).
On \(G\) and \(M\), we write \(\langle F_r\rangle\to\operatorname{Sym}(\{\chi_+,\chi_-\})\) and \(\langle\Phi M\rangle\to\operatorname{Sym}(\{\psi_+,\psi_-\})\).
Since \(f\) is odd, \(\chi_\pm^{F_r}=\chi_\pm\) and \(\psi_\pm^\Phi=\psi_\pm\).
With \(\chi^\delta=\chi\), we choose full parent extensions \(\widehat\theta_D,\widehat\theta_{D_Q}\).
Alternatively, with \(\chi^\delta\ne\chi\), choose the constituent extensions on \(A,A_Q\).
Put \(\psi=F(\chi)\).
Then, by Lemma~\ref{spinb:restrict-field-ratio}, we choose \(\widehat\chi,\widehat\psi\).
With \(S_\chi=(B\times\mathcal H_\ell)_\chi\), put \(S_\psi=(B_Q\times\mathcal H_\ell)_\psi\).
If \((a,\sigma)\in S_\chi\), \(\widehat\chi^{a\sigma}=\widehat\chi\). With \((a,\sigma)\in S_\psi\), \(\widehat\psi^{a\sigma}=\widehat\psi\).
Choose ordinary models \(\rho_\chi,\rho_\psi\) of the jointly invariant extensions \(\widehat\chi,\widehat\psi\) above.
Put \(E_\chi=(\Aut(G)_P)_{\chi^{\mathcal H_\ell}}=(\Aut(G)_P)_{\psi^{\mathcal H_\ell}}\) and \(I=(E_\chi)_\chi=(E_\chi)_\psi\).
Since \(Q\) is characteristic in \(P\), \(E_\chi\) normalizes \(M\).
Identify \(B\) with \(\Aut(G)\). Pull back \(\rho_\chi\boxtimes\rho_\psi^\vee\) through
\((x,m,a)\mapsto(xa,ma)\) on \((G\times M)\rtimes I\).
The resulting ordinary extension \(\Theta\) is joint-invariant by the invariance above.
If \((x,a)\in C_{G\rtimes E_\chi}(G)\), then \(a=\operatorname{Int}(x^{-1})\) and \(x\in N_G(P)\le M\).
Both multiplication maps send this element to \(1\), so \(\Theta(x,x,a)=1\).
Proposition~\ref{prop:diag-triple} gives \(\succeq_c\).

The chosen action on \(\widetilde G\) lifts \(a=dF_r^j\) as \(\operatorname{Int}(h)F_r^j\), where \(h\in\operatorname{GSpin}_{2n+1}(q)\) maps to \(d\in\operatorname{SO}_{2n+1}(q)\).
The central kernel makes the action independent of \(h\) and compatible with multiplication.
Inflate the two models along \(\pi\rtimes1\).
Their factors and mixed functions are unchanged, and a centralizer of \(\widetilde G\) maps into a centralizer of \(G\), preserving the common scalars.
Since \(|Z|=2\) and \(\ell\ne2\), the central preimages are \(\pi^{-1}(P)=Z\times\widetilde P\) and \(\pi^{-1}(Q)=Z\times\widetilde Q\), with unique Sylow \(\ell\)-subgroups \(\widetilde P,\widetilde Q\).
Hence, \(\widetilde M=N_{\widetilde G}(\widetilde Q)\) contains \(N_{\widetilde G}(\widetilde P)\).
The inflated pair has \(Z\) in its kernels and unchanged degrees, giving the stated comparison for the inflated pair.\qedhere
\end{proof}

\subsection{Faithful characters}
\label{spinb:faithful-odd-field}
We fix \(q=r^f\equiv3\pmod4\), with \(r\) prime.
Put \(X=\operatorname{Spin}_{2n+1}(q)\), with central involution \(z=-1\).
Put \(\widetilde X=\operatorname{GSpin}_{2n+1}(q)\).
Put square scalars \(Z_{\mathrm{odd}}=(\F_q^\times)^2\le Z(\widetilde X)\),
with \(|Z_{\mathrm{odd}}|=(q-1)/2\) odd.
Then, we find \(D=\widetilde X/Z_{\mathrm{odd}}\) by Lemma~\ref{spinb:pullback}.
\(X\cap Z_{\mathrm{odd}}=1\) and \([D:X]=2\).
Write the orthogonal map \(\pi:D\to\operatorname{SO}_{2n+1}(q)\),
with \(\ker\pi=\langle z\rangle\) and \(\pi(X)=\Omega_{2n+1}(q)\).
Write natural module \(W=\F_q^{2n+1}\),
with \(\operatorname{End}_{\F_q\pi(X)}(W)=\F_q I_W\).
Since \(\dim W=2n+1\) is odd, \(tI_W\in\operatorname{SO}(W)\Longleftrightarrow t=1\).
Thus, we find \(\Cen_{\operatorname{SO}(W)}(\pi(X))=1\).
Thus, we find \(\Cen_D(X)\le\ker\pi=\langle z\rangle\).
\(Z(D)=\Cen_D(X)=\langle z\rangle\).
\(r\equiv3\pmod4\) and \(f\) is odd.

\begin{lemma}
\label{spinb:odd-torsor}
We fix \(H\triangleleft A\), with \(A/H\) cyclic of odd order \(m\), and we choose \(\chi\in\Irr(H)\), with \(\chi^a=\chi\) for \(a\in A\).
We consider the extension set
\(\mathcal X=\{\theta\in\Irr(A):\operatorname{Res}_H^A\theta=\chi\}\).
Let \(\Gamma\) act on \(\mathcal X\)
by group and coefficient automorphisms \((\alpha,\sigma)\).
Choose \(\alpha\in\Aut(A)\), with \(\alpha(H)=H\).
Choose \(\sigma\in\operatorname{Gal}(\mathbb Q^{\rm ab}/\mathbb Q)\),
with \(\gamma(\theta)=(\theta\circ\alpha^{-1})^\sigma\)
for \(\gamma=(\alpha,\sigma)\in\Gamma\).
We fix \(\Gamma_0\triangleleft\Gamma\), with \(V=\Gamma/\Gamma_0\)
a finite \(2\)-group.
If \(\mathcal X^{\Gamma_0}\ne\varnothing\),
we also have that \(\mathcal X^\Gamma\ne\varnothing\).
\end{lemma}
\begin{proof}
Choose \(u\in\mathcal X^{\Gamma_0}\).
By Clifford theory \citebyparen{Clifford1937}, multiplication makes
\(\mathcal X\) a torsor for \(E=\Irr(A/H)\). Its mixed action satisfies
\(\gamma(\theta\lambda)=\gamma(\theta)\gamma(\lambda)\), so
\(\mathcal X^{\Gamma_0}=uE^{\Gamma_0}\) has odd cardinality.
Normality of \(\Gamma_0\) gives an action of the finite \(2\)-group
\(V\) on this set. Every nontrivial orbit has even size; hence
there is a singleton orbit, whose element belongs to \(\mathcal X^\Gamma\).
\end{proof}

We consider a faithful series \(\mathcal E_{\rm faith}=\mathcal E(X,s)\)
from \citeby[Lemma~6.12]{FeitMS}.
Write Frobenius \(F=F_q\) on \(\mathbf G_{\rm sim}^*=\operatorname{GSp}_{2n}\).
Choose quasi-isolated \(s\in(\mathbf G_{\rm ad}^*)^F\),
with \(\mathbf G_{\rm ad}^*=\operatorname{PSp}_{2n}\).
By \citeby[Lemma~6.12]{FeitMS}, choose a lift \(y\in\operatorname{Sp}_{2n}\) with \(F(y)=-y\).
Write \(i^2=-1\), with \(F(i)=-i\).
Thus, we find \(\widetilde y=iy\in(\mathbf G_{\rm sim}^*)^F\).
Choose \(\Theta\in\Irr(\widetilde X)\), with
\(\operatorname{Res}_X^{\widetilde X}\Theta=\chi_++\chi_-\)
for \(\chi_+\ne\chi_-\) in \(\mathcal E_{\rm faith}\).
Choose rational unipotent character
\(\rho_\Theta=J_{\widetilde y}(\Theta)\)
of \(\Cen_{\mathbf G_{\rm sim}^*}(\widetilde y)^F\).
Write Clifford norm \(\nu:\widetilde X\to\F_q^\times\)
and quadratic character \(\eta_q\in\Irr(\F_q^\times)\).
Put \(\kappa=\eta_q\circ\nu\), with \(\nu_1=1\) and \(\nu_{-1}=\kappa\).
By \citeby[proof of Lemma~6.13]{FeitMS}, \(\Theta^\sigma=\Theta\nu_c\), where \(c=i^{k-1}\in\{1,-1\}\) for \(\sigma(i)=i^k\). By \citeby[proof of Lemma~6.12]{FeitMS}, \(F_r\) fixes the label \(\rho_\Theta\) and gives \(\Theta^{F_r}=\Theta\nu_{i^{r-1}}\). Since \(\Theta|_X\) has two constituents, \citeby{Clifford1937} gives \(\Theta\kappa=\Theta\). Thus, \(\Theta\) is rational and \(F_r\)-fixed.
Write scalar central character
\(\omega_\Theta(t)=\Theta(t)/\Theta(1)\) for \(t\in Z(\widetilde X)\).
\(\omega_\Theta(t)\in\{1,-1\}\) and \(\omega_\Theta(z)=-1\).
Since \(|Z_{\mathrm{odd}}|\) is odd,
\(Z_{\mathrm{odd}}\le\ker\Theta\).
Write quotient map \(\pi_{\rm odd}:\widetilde X\to D\)
and character \(\Theta_D\in\Irr(D)\), with \(\Theta_D\circ\pi_{\rm odd}=\Theta\).

Then, we choose \(\widehat\Theta\in\Irr(B)\) as a rational extension of \(\Theta_D\) by \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses},
with \(B=D\rtimes\langle F_r\rangle\).
Put \(A=X\rtimes\langle F_r\rangle\), with \(B=DA\) and \(D\cap A=X\).
\(|D/X|=2\) and \(A/X\simeq C_f\), with \(f\) odd.
By \citeby[Lemma~6.12]{FeitMS}, \(\chi_\epsilon^{F_r}=\chi_\epsilon\)
for \(\epsilon\in\{+,-\}\).
Thus, we find \(I_B(\chi_\epsilon)=A\).
Write mixed stabilizer
\(S_\epsilon=(B\times\operatorname{Gal}(\mathbb Q^{\rm ab}/\mathbb Q))_{\chi_\epsilon}\).
Then, by Lemma~\ref{spinb:restrict-field-ratio}, we choose extension
\(\widehat\chi_\epsilon\in\Irr(A)\) of \(\chi_\epsilon\).
Whenever \((b,\sigma)\in S_\epsilon\), \(\widehat\chi_\epsilon^{b\sigma}=\widehat\chi_\epsilon\).
\(\widehat\Theta(z)=-\widehat\Theta(1)\)
and \(\widehat\chi_\epsilon(z)=-\widehat\chi_\epsilon(1)\).
Thus, \(\rho_V(z)=-I_V\) for ordinary representations \(\rho_V\)
of \(\widehat\Theta,\widehat\chi_+,\widehat\chi_-\).

We now suppose that \(\mathcal W\) consists of positive cycles
\(\mathcal C_1,\ldots,\mathcal C_w\).
Suppose that \(d=\operatorname{ord}_p(q)=e\) is odd.
By \citeby[Lemma~6.12(ii)(b)]{FeitMS}, \(C^*=\operatorname{Sp}_{2a}(q^2)\times\mathrm{GL}_b(q)\).
Put \(n=2a+b\), with \(b=ew+s_0\) and \(h=2a+s_0<e\).
Since \(2a<e\), \(p\nmid|\operatorname{Sp}_{2a}(q^2)|\).
Thus, \(\mathcal C_i\) is in the linear factor
\(\mathrm{GL}_b(q)\) for \(1\le i\le w\).
Write unipotent labels \(\mathcal U_a\) of \(\operatorname{Sp}_{2a}(q^2)\).
We fix \(\rho\in\mathcal U_a\) and residual character \(\Sigma\)
on the general spin group \(R\) of rank \(2a\).
Choose \(\Sigma\) over \(\rho\) globally and locally.
Write norm \(\nu_R:R\to\F_q^\times\).
Write scalar character \(\omega(t)=\Sigma(t)/\Sigma(1)\)
for \(t\in\F_q^\times\le Z(R)\).
\(\omega(-1)=\eta_q(-1)=-1\).
Since \((\omega\eta_q)(-1)=1\), \(\omega\eta_q=\xi^2\) for \(\xi\in\Irr(\F_q^\times)\).
Choose \(\xi\) with \(\xi^2\eta_q=\omega\).
With \(a>0\), we choose representation
\(\rho_\Sigma:R\to\mathrm{GL}(V_\Sigma)\) of character \(\Sigma\).
Choose operator \(J\in\mathrm{GL}(V_\Sigma)\), with \(J^2=I_{V_\Sigma}\).
Whenever \(x\in R\), \(J\rho_\Sigma(x)J^{-1}=(\eta_q\circ\nu_R)(x)\rho_\Sigma(x)\).

\hypertarget{spinb-parabolic-parent}{}
With \(b>0\), we choose partition \(\lambda\vdash b\)
and unipotent character \(\rho_\lambda\in\Irr(\mathrm{GL}_b(q))\).
Choose Levi subgroup \(\widetilde L=\mathrm{GL}_b(q)\times R\)
of \(\widetilde X\).
Put \(\mu_\lambda=(\xi\circ\det)\rho_\lambda\boxtimes\Sigma\in\Irr(\widetilde L)\).
Thus, we find \(\nu|_{\widetilde L}(A,x)=\det(A)\nu_R(x)\).
Put kernel \(H_{\rm norm}=\ker(\nu|_{\widetilde L})\).
\(\mu_\lambda\gamma=\mu_\lambda\)
implies \(\gamma\in\{1,\nu_2\}\) for \(\gamma\in\Irr(\widetilde L/H_{\rm norm})\).
\(\nu_2=(\eta_q\circ\det)\boxtimes(\eta_q\circ\nu_R)\).
However, we consider linear scalars \((s_{\rm lin},-s_{\rm lin})\)
for \((\mu_\lambda,\mu_\lambda\nu_2)\).
\(s_{\rm lin}\ne-s_{\rm lin}\).
Thus, \(\mu_\lambda\nu_2\ne\mu_\lambda\).
By Clifford theory \citebyparen{Clifford1937}, \(\operatorname{Res}_{H_{\rm norm}}^{\widetilde L}\mu_\lambda\in\Irr(H_{\rm norm})\).
Choose parabolic \(\widetilde P=\widetilde L\mathcal U\)
and inflate \(\mu_\lambda\) by \(\mu_\lambda(lu)=\mu_\lambda(l)\)
for \(l\in\widetilde L,u\in\mathcal U\).
Choose dual Levi \(\mathbf L^*\) for \(\widetilde L\).
Choose semisimple \(s_\lambda\in(\mathbf L^*)^F\),
with \(\mu_\lambda\in\mathcal E(\widetilde L,s_\lambda)\).
\(\Cen_{\mathbf G_{\rm sim}^*}(s_\lambda)\le\mathbf L^*\).
Thus, we find \(\Theta_\lambda=\operatorname{Ind}_{\widetilde P}^{\widetilde X}\mu_\lambda\in\Irr(\widetilde X)\).
\(\operatorname{Res}_X^{\widetilde X}\Theta_\lambda
=\chi_{\lambda,+}+\chi_{\lambda,-}\), with \(\chi_{\lambda,+}\ne\chi_{\lambda,-}\).
Whenever \(\epsilon\in\{+,-\}\), \(\langle\operatorname{Res}_X^{\widetilde X}\Theta_\lambda,
\chi_{\lambda,\epsilon}\rangle_X=1\).
Alternatively, with \(b=0\), we put \(\Theta_\lambda=\Sigma\).
Put \(\chi_{\lambda,+}=\Sigma_+\) and \(\chi_{\lambda,-}=\Sigma_-\),
with \(\operatorname{Res}_X^R\Sigma=\Sigma_++\Sigma_-\).

Put \(K_j=j(j+1)/2\) and take \(b>0\).
Choose hyperbolic spaces \(U_+=\langle e_1,\ldots,e_b\rangle\)
and \(U_-=\langle f_1,\ldots,f_b\rangle\).
By Subsection~\ref{spinb:negative-torus}, we choose coordinate lifts \(w_i=R_i\)
in \(\operatorname{Cl}^0(W)\) \citebyparen[\S24.h]{MilneClifford}.
Then, \(w_i^2=z\) and \(w_iw_j=zw_jw_i\) for \(i\ne j\).
Write residual coordinates \(b+1,\ldots,b+2a\).
Put \(E_R=\prod_{j=b+1}^{b+2a}T_j(-1)\)
and \(\delta_b=E_R^{b\bmod2}\).
\(\delta_b^2=1\) and \(\delta_bw_i=w_i\delta_b\).
Thus, \(\delta_b=1\) for even \(b\).
Put \(w_*=w_1\cdots w_b\delta_b\),
with \(F_r(w_*)=w_*\) and \(\nu(w_*)=1\).
\(\pi(w_*)(U_+)=U_-\) and \(\pi(w_*)(U_-)=U_+\).
\(w_*x=xw_*\) for \(x\in R\).
\(w_*^2=z^{b+\binom b2}=z^{K_b}\).
Write the injection \(\iota:\mathrm{GL}_b(q)\to\widetilde L\),
with \(\iota(A)=(A,1)\).
Then, we find \(w_*\iota(A)w_*^{-1}=(\det A)\iota(A^{-T})\) by \citeby[\S24.h]{MilneClifford} and Subsection~\ref{spinb:negative-torus}.
Since \(2a\) is even, \(\nu(\delta_b)=1\).

Choose representation \(D_\lambda:\mathrm{GL}_b(q)\to\mathrm{GL}(V_\lambda)\)
of character \(\rho_\lambda\).
Choose graph operator \(S_\lambda\in\mathrm{GL}(V_\lambda)\),
with \(S_\lambda^2=I_{V_\lambda}\).
In particular, \(S_\lambda D_\lambda(A)S_\lambda^{-1}=D_\lambda(A^{-T})\).
Since \(\xi^2\eta_q=\omega\), we set \(A_\lambda=S_\lambda\otimes J\).
If \(a=0\), we set \(V_\Sigma=\mathbb C\),
\(\rho_\Sigma=\Sigma=\eta_q\) and \(J=I\).
Thus, we find \(A_\lambda=S_\lambda\).
Put \(P=\widetilde P\cap X\), with Levi subgroup \(H_{\rm norm}\).
Choose representation \(\rho_\mu:P\to\mathrm{GL}(V_\mu)\)
of \(\operatorname{Res}_P^{\widetilde P}\mu_\lambda\).
On \(H_{\rm norm}\), \(\rho_\mu(A,x)=\xi(\det A)D_\lambda(A)\otimes\rho_\Sigma(x)\).
Whenever \((A,x)\in H_{\rm norm}\), \(\det(A)\nu_R(x)=1\).
Thus, \(A_\lambda\rho_\mu(w_*^{-1}lw_*)A_\lambda^{-1}=\rho_\mu(l)\)
for \(l\in H_{\rm norm}\).
\(A_\lambda^2=I_{V_\mu}\).
Put \(V_{\rm ind}=\operatorname{Ind}_P^X V_\mu\).
Since \(\widetilde X=X\widetilde P\), we choose an ordinary model
\(\widetilde\rho_\lambda:\widetilde X\to\mathrm{GL}(V_{\rm ind})\)
of \(\Theta_\lambda\).
\(\operatorname{ch}(V_{\rm ind})=\chi_{\lambda,+}+\chi_{\lambda,-}\).
Thus, \(\dim\mathcal E_\lambda=2\),
with \(\mathcal E_\lambda=\operatorname{End}_X(V_{\rm ind})\).

\hypertarget{spinb-parabolic-kernel}{}
Write Hecke kernel \(K_T:X\to\operatorname{End}(V_\mu)\),
with \(\operatorname{supp}(K_T)=Pw_*P\) and \(K_T(w_*)=A_\lambda\).
\(K_T(p_1gp_2)=\rho_\mu(p_1)K_T(g)\rho_\mu(p_2)\)
for \(p_1,p_2\in P\).
Write product \((K_1*K_2)(g)=|P|^{-1}\sum_{x\in X}K_1(x)K_2(x^{-1}g)\).
Write \(T\in\mathcal E_\lambda\) for \(K_T\)
and \(I\in\mathcal E_\lambda\) for \(K_I\).
Since \(K_I(p)=\rho_\mu(p)\) for \(p\in P\),
\(\operatorname{supp}(K_I)=P\).
\(P\cap Pw_*P=\varnothing\).
Thus, we find \(\mathcal E_\lambda=\mathbb C I\oplus\mathbb C T\).
Choose \(u\in\F_q^\times\setminus(\F_q^\times)^2\)
and \(g_{\rm ns}=\iota(\operatorname{diag}(u,1,\ldots,1))\).
\(\nu(g_{\rm ns})=u\).
Since \(g_{\rm ns}\in\widetilde L\), \(g_{\rm ns}Pg_{\rm ns}^{-1}=P\).
\(g_{\rm ns}w_*g_{\rm ns}^{-1}w_*^{-1}
=u^{-1}\iota(\operatorname{diag}(u^2,1,\ldots,1))\in H_{\rm norm}\).
Consequently, we find \(g_{\rm ns}(Pw_*P)g_{\rm ns}^{-1}=Pw_*P\).
Thus, we find \(\widetilde\rho_\lambda(g_{\rm ns})\mathbb CT\widetilde\rho_\lambda(g_{\rm ns})^{-1}=\mathbb CT\).
By Clifford theory \citebyparen{Clifford1937}, \(\chi_{\lambda,+}^{g_{\rm ns}}=\chi_{\lambda,-}\).
\(\widetilde\rho_\lambda(g_{\rm ns})T\widetilde\rho_\lambda(g_{\rm ns})^{-1}=-T\).
Thus, \(T^2\in\mathbb C I\).
\(P\cap w_*Pw_*^{-1}=H_{\rm norm}\)
and \(|\mathcal U|=q^{4ab+K_b}\).
\(\rho_\mu(w_*^2)=(-1)^{K_b}I_{V_\mu}\).
Since \(A_\lambda^2=I_{V_\mu}\),
we deduce that \(K_{T^2}(1)=|\mathcal U|\rho_\mu(w_*^2)^{-1}=(-1)^{K_b}q^{4ab+K_b}I_{V_\mu}\).
Thus, we find \(T^2=(-1)^{K_b}q^{4ab+K_b}I_{V_{\rm ind}}\).

Choose coefficient operation \(\sigma\) with \(\rho^\sigma=\rho\).
Choose \(\delta_\sigma\in\Irr(\F_q^\times)\),
with \(\Sigma^\sigma=\Sigma(\delta_\sigma\circ\nu_R)\).
Choose intertwiner \(C_\sigma\) on \(V_\Sigma\),
with \(C_\sigma\rho_\Sigma(x)^\sigma C_\sigma^{-1}
=\delta_\sigma(\nu_R(x))\rho_\Sigma(x)\).
Since \(J^2=I\), \(C_\sigma J^\sigma C_\sigma^{-1}=u_\rho(\sigma)J\)
for \(u_\rho(\sigma)\in\{1,-1\}\).
Write eigenspaces \(V_\epsilon=\ker(J-\epsilon I)\),
with \(\epsilon\in\{1,-1\}\).
Then, we find \(C_\sigma(V_\epsilon^\sigma)=V_{\epsilon u_\rho(\sigma)}\).
\(\omega^\sigma=\omega\delta_\sigma^2\)
on \(\F_q^\times\).
Put \(\tau_\sigma=\xi^\sigma/(\xi\delta_\sigma)\).
Since \(\xi^2\eta_q=\omega\), \(\tau_\sigma^2=1\).
\(\tau_\sigma\in\{1,\eta_q\}\).
Hence, we find \(\mu_\lambda^\sigma=\mu_\lambda(\delta_\sigma\circ\nu)(\tau_\sigma\circ\det)\)
on \(\widetilde L\).
Since \(\nu|_{H_{\rm norm}}=1\), \(\mu_\lambda^\sigma|_{H_{\rm norm}}=(\mu_\lambda(\tau_\sigma\circ\det))|_{H_{\rm norm}}\).
Whenever \((A,x)\in H_{\rm norm}\), \(\eta_q(\det A)=\eta_q(\nu_R(x))\).
Thus, with \(\tau_\sigma=\eta_q\), we choose extra operator \(I\otimes J\).
\((I\otimes J)A_\lambda=A_\lambda(I\otimes J)\).

Choose coefficient intertwiner \(B_{\lambda,\sigma}\),
with \(B_{\lambda,\sigma}D_\lambda(A)^\sigma B_{\lambda,\sigma}^{-1}=D_\lambda(A)\).
Define \(s_\lambda(\sigma)\in\{1,-1\}\) by
\(B_{\lambda,\sigma}S_\lambda^\sigma B_{\lambda,\sigma}^{-1}=s_\lambda(\sigma)S_\lambda\).
By \citeby[Lemma~4.4, (4.1)]{FeitMS}, the normalized graph operator has
\(s_\lambda(\sigma)=(\sigma(\sqrt q)/\sqrt q)^{\binom b2+
\sum_{(i,j)\in\lambda}(j-i)}\).
This formula is unchanged by simultaneous change of basis in
\(D_\lambda,S_\lambda\) and its coefficient intertwiners.
Since \(e=\operatorname{ord}_p(q)\) is odd,
\(\mathcal H_p\) fixes \(\sqrt q\) by \citeby[Lemma~2.3(d)]{RSST}.
Thus \(s_\lambda(\sigma)=1\) for every \(b\ge1\) and
\(\sigma\in\mathcal H_p\).
Write \(\tau_\sigma=\eta_q^{t_\sigma}\), with \(t_\sigma\in\{0,1\}\).
On \(V_\mu\), we put \(D_\sigma=(I\otimes J)^{t_\sigma}(B_{\lambda,\sigma}\otimes C_\sigma)\).
Thus, \(D_\sigma\rho_\mu(l)^\sigma D_\sigma^{-1}=\rho_\mu(l)\)
for \(l\in H_{\rm norm}\).
Choose induced coefficient intertwiner \(C_{{\rm ind},\sigma}\)
on \(V_{\rm ind}\).
Then, we find \(C_{{\rm ind},\sigma}T^\sigma C_{{\rm ind},\sigma}^{-1}
=u_\rho(\sigma)s_\lambda(\sigma)T\).
By \(T^2=(-1)^{K_b}q^{4ab+K_b}I\), we choose
\(\beta_\lambda=i^{K_b}q^{(4ab+K_b)/2}\).
Thus, we put \(T_0=\beta_\lambda^{-1}T\), with \(T_0^2=I\).
Whenever \(\sigma\in\mathcal H_p\), \(\sigma(\beta_\lambda)/\beta_\lambda=(\sigma(i)/i)^{K_b}\).
Thus, we write permutation sign
\(\epsilon_\lambda(\sigma)=u_\rho(\sigma)(\sigma(i)/i)^{K_b}\)
on \(\{\chi_{\lambda,+},\chi_{\lambda,-}\}\).
\(\chi_{\lambda,\epsilon}^\sigma
=\chi_{\lambda,\epsilon\epsilon_\lambda(\sigma)}\)
with sign indices \(\epsilon\in\{1,-1\}\).
Write \(e\)-core \(\kappa\) of \(\lambda\), with \(|\kappa|=s_0\).
With \(s_0>0\), we put \(\widetilde X_0=\operatorname{GSpin}_{2h+1}(q)\).
Choose parabolic \(\widetilde P_0=\widetilde L_0\mathcal U_0\),
with \(\widetilde L_0=\mathrm{GL}_{s_0}(q)\times R\).
Choose unipotent \(\rho_\kappa\in\Irr(\mathrm{GL}_{s_0}(q))\)
and \(\mu_\kappa=(\xi\circ\det)\rho_\kappa\boxtimes\Sigma\).
Accordingly, by the construction for \(\mu_\lambda\), \(\Theta_\kappa=\operatorname{Ind}_{\widetilde P_0}^{\widetilde X_0}\mu_\kappa\in\Irr(\widetilde X_0)\).
\(\operatorname{Res}_{\operatorname{Spin}_{2h+1}(q)}^{\widetilde X_0}\Theta_\kappa
=\chi_{\kappa,+}+\chi_{\kappa,-}\).
With \(a>0,s_0=0\), we put \(\chi_{\kappa,\epsilon}=\Sigma_\epsilon\).
With \(h>0\), we write permutation sign
\(\epsilon_\kappa(\sigma)=u_\rho(\sigma)(\sigma(i)/i)^{K_{s_0}}\)
on \(\{\chi_{\kappa,+},\chi_{\kappa,-}\}\).
Thus, \(\epsilon_\kappa(\sigma)=u_\rho(\sigma)\) when \(s_0=0\).
With \(a=0\), we put \(u_\rho(\sigma)=1\) and \(A_\lambda=S_\lambda\).
With \(a=s_0=0\), we put \(\epsilon_\kappa(\sigma)=1\).
\(|\mathcal U|=q^{K_b}\) in the linear parabolic \(P\).
\(T^2=(-1)^{K_b}q^{K_b}I\) when \(a=0\).

Choose active normalizer \(M_{\rm act}\), with \(w\) blocks and residual rank \(h\).
Choose active torus \(T_{\rm act}\triangleleft M_{\rm act}\).
Put \(a_0=(e+1)/2\)
and take quadratic weight \(\vartheta_Q\in\Irr(T_{\rm act})\).
Choose block reflections \(r_1,\ldots,r_w\)
in the Clifford model \((R_i,T_i)\).
Put \(R_w=r_1\cdots r_w\)
and inertia group \(I_{\vartheta_Q}=I_{M_{\rm act}}(\vartheta_Q)\).
Choose distinguished extensions \(\widehat\vartheta_+,\widehat\vartheta_-\)
of \(\vartheta_Q\) to \(I_{\vartheta_Q}\).
\(\widehat\vartheta_\pm(r_i^2)=(-1)^{a_0+h}\).
Write \(\widehat\vartheta_+(R_w)=i^{w(w+e)/2+hw}\)
and \(\widehat\vartheta_-(R_w)=-\widehat\vartheta_+(R_w)\).
Since \(r_ir_j=zr_jr_i\),
\(\widehat\vartheta_\pm(R_w)^2=(-1)^{\binom w2+w(a_0+h)}\).
Choose adjacent block permutations \(s_i\)
with \(\widehat\vartheta_\pm(s_i)=1\).
Write \(\widehat\vartheta_Q=\widehat\vartheta_+\).
Choose relative character \(\eta\in\Irr(C_e\wr\mathfrak S_w)\),
with \(\mathbb Q(\eta)\subseteq\mathbb Q(\mu_e)\).
Since \(e\mid p-1\), \(\eta^\sigma=\eta\)
for \(\sigma\in\mathcal H_p\).
\(w(w+e)/2\equiv K_{ew}\pmod2\).
Thus, we write permutation sign \(\epsilon_{\rm act}(\sigma)
=(\sigma(i)/i)^{K_{ew}+hw}\)
on \(\{\widehat\vartheta_+,\widehat\vartheta_-\}\).
With \(h>0\), we write residual sign \(\epsilon_\kappa(\sigma)\) from
\(\{\chi_{\kappa,+},\chi_{\kappa,-}\}\).
\(K_b-K_{s_0}=K_{ew}+ew s_0\)
and \(h\equiv s_0\pmod2\).
Consequently, \(\epsilon_{\rm act}(\sigma)\epsilon_\kappa(\sigma)
=u_\rho(\sigma)(\sigma(i)/i)^{K_b}=\epsilon_\lambda(\sigma)\)
for every \(\rho\in\mathcal U_a\).

Put \(M=\N_X(Q)\) and a toral cycle \(\mathcal C_{\rm tor}\).
Write eigenvalues \(\lambda_t\in\{1,-1,i,-i\}\) of \(y\)
along \(\mathcal C_{\rm tor}\).
Since \(F(y)=-y\), \(\lambda_{t+1}=-\lambda_t^q\).
Put \(\phi:\{1,-1,i,-i\}\to\{1,-1,i,-i\}\), with \(\phi(t)=-t^q\).
Thus, we find \((\phi(1),\phi(-1),\phi(i),\phi(-i))=(-1,1,i,-i)\).
With cycle length \(e\), \(\lambda_e=\lambda_0\)
for a positive cycle \(\mathcal C_{\rm tor}\).
Alternatively, for a negative cycle \(\mathcal C_{\rm tor}\),
\(\lambda_e=\lambda_0^{-1}\).
With odd \(e\), \(\lambda_0\in\{i,-i\}\)
for a positive cycle \(\mathcal C_{\rm tor}\).
Thus, we write residual factor \(\mathrm{GL}_{b-e}(q)\) after one cycle \(\mathcal C_{\rm tor}\).
With even \(e=2j\), \(\lambda_0\in\{1,-1\}\)
for a negative cycle \(\mathcal C_{\rm tor}\).
Write residual factor \(\operatorname{Sp}_{2(a-j)}(q^2)\) after one cycle \(\mathcal C_{\rm tor}\).
Alternatively, with odd \(e\), \(\phi^e(t)\ne t^{-1}\)
for \(t\in\{1,-1,i,-i\}\).
Therefore, \(\mathcal C_{\rm tor}\) is positive when \(e\) is odd.
With even \(e=2j\), we write \(a=jw+c\), with \(0\le c<j\).
Write residual rank \(h=2c+b<e\).
Write the action of \(M\) on \(\{\mathcal C_1,\ldots,\mathcal C_w\}\)
by permutations \(\pi\) and orientations \(\varepsilon_i\in\{1,-1\}\).
\(\mathcal C_i\mapsto\mathcal C_{\pi(i)}^{\varepsilon_i}\).
Choose active toral character \(\theta_{\rm act}\) for \(Q\),
with orbit \(\mathcal O_Q=\theta_{\rm act}^M\).

Put \(X^*=(\mathbf G_{\rm ad}^*)^F\).
Then, we choose \(s\in X^*\) quasi-isolated by Proposition~\ref{spinb:rational-packets}, with \(p\nmid|s|\) and rational class \(\mathcal C_s=s^{X^*}\).
Put \(C=\Cen_X(Q)\) and ordinary series \(\mathcal E_C(s)\)
above \(\mathcal C_s\).
Accordingly, put \(\mathcal U_s=\bigcup_{m\in M}\mathcal E_C(s)^m\).
\(Q\in\Syl_p(C)\) and \(Q\le Z(C)\).
\(C=Q\times C_0\), with \(p\nmid|C_0|\).
Choose block \(b_C\in\operatorname{Bl}_p(C)\).
Thus, we choose unique \(\chi_{b_C}\in\Irr(C,b_C)\)
with \(Q\le\ker\chi_{b_C}\).
Whenever \(\beta_{b_C}\in\Irr(C_0)\), \(\chi_{b_C}=1_Q\boxtimes\beta_{b_C}\).
\(p\nmid\chi_{b_C}(1)\).
Write \(\bar e_s^X\) for the \(p\)-block union at \(s\).
Write \(\bar b_{s,i}\) on \(C\) above \(\mathcal C_s\).
By \citeby[Theorem~4.14]{BDR}, \(\operatorname{br}_Q(\bar e_s^X)=\sum_i\bar b_{s,i}\).
Put \(\mathcal B_s=\{b_C:\chi_{b_C}\in\mathcal U_s\}\).
Choose ordinary characters \(\chi_{b_C}\in\mathcal U_s\)
within the block union \(\sum_i\bar b_{s,i}\).
\(\mathcal U_s\subseteq\{\chi_{b_C}:b_C\in\mathcal B_s\}\),
since \(p\nmid|s|\).
Thus, we find \(Y_s^X(M)=\{\psi\in\Irr_{p'}(M):\exists b_C\in\mathcal B_s,
\langle\operatorname{Res}_C^M\psi,\chi_{b_C}\rangle_C\ne0\}\).
Whenever \(\psi\in Y_s^X(M)\), \(Q\le\ker\psi\).

With odd \(e\), we write residual labels \((\rho,\lambda_0)\),
with \(\rho\in\mathcal U_a\) and \(\lambda_0\vdash s_0\).
\(s_0<e\), so \(\operatorname{core}_e(\lambda_0)=\lambda_0\).
With even \(e=2j\), we choose residual symbol \(\Sigma_0\)
of rank \(c\) and partition \(\lambda\vdash b\).
Since \(c<j\), \(\operatorname{cocore}_j(\Sigma_0)=\Sigma_0\).
Write \(\mathsf{CQ}\) from partitions \(\lambda\)
to their \(e\)-cores \(\kappa\) and relative characters \(\eta\).
By Lemma~\ref{spinb:cohook-degree}, we write cohook reconstruction \(\mathsf{CH}\)
from \((\Sigma_0,\eta)\) to symbols \(\Sigma\).
Then, we consider all ordinary labels \(\mathcal L_s\) above the cores \(\kappa,\Sigma_0\).
Choose branches \(\psi_{C,+},\psi_{C,-}\) above \(\mathcal O_Q\).
Then, we choose \(\eta\in\Irr(C_e\wr\mathfrak S_w)\) by Clifford theory \citebyparen{Clifford1937}.
\(p\nmid|R_{\rm res}|\)
for the residual group \(R_{\rm res}\).
Write normalizer indices \(\iota\), with \(\iota\mid2^k\) for \(k\ge0\).
Thus, \(\psi(1)_p=\eta(1)_p\)
for the characters \(\psi\) above \(\mathcal O_Q\).
With \(h=0\), we put \(R_{\rm res}=1\) in the degree formula \(\psi(1)_p=\eta(1)_p\).
\(Y_s^X(M)\) consists of the characters \(\psi\)
from \(\mathcal L_s\) with \(p\nmid\eta(1)\).
Choose the positive pairing \(J_{\rm odd}\)
by \((\kappa,\eta)=\mathsf{CQ}(\lambda)\).
Put \(J_{\rm odd}(\chi_{\rho,\lambda,\epsilon})=\psi_{\rho,\kappa,\eta,\epsilon}\),
with \(\epsilon\in\{+,-\}\).
By the sign comparison \(\epsilon_{\rm act}\epsilon_\kappa=\epsilon_\lambda\),
\(J_{\rm odd}(\chi^\sigma)=J_{\rm odd}(\chi)^\sigma\).
Choose diagonal representative \(\delta\in\N_D(Q)\setminus M\).
\(\chi_{\rho,\lambda,\epsilon}^\delta=\chi_{\rho,\lambda,-\epsilon}\)
and \(\psi_{\rho,\kappa,\eta,\epsilon}^\delta=\psi_{\rho,\kappa,\eta,-\epsilon}\).

\begin{proposition}\label{spinb:faithful-field-inertia}
Let \((\chi,\psi)\) be a faithful pair with
\(\chi\in\mathcal E(X,s)\cap\Irr_{p'}(X)\) and \(\psi\in Y_s^X(M)\), paired by \(J_{\rm odd}\) for odd \(d=e\), or by \(J_{\rm even}\) of {\rm Proposition~\ref{spinb:even-gluing}} for even \(e=2j\).
Put \(B=D\rtimes\langle F_r\rangle\), \(A=X\rtimes\langle F_r\rangle\), \(B_Q=N_B(Q)\), and \(A_Q=A\cap B_Q\).
Their field inertias are \(I_\chi=A\) and \(I_\psi=A_Q\). There are extensions \(\widehat\chi\in\Irr(A)\) and \(\widehat\psi\in\Irr(A_Q)\), both fixed by
\(S=(B_Q\times\mathcal H_p)_{\chi,\psi}\).
Thus their ordinary factors are \(1\), with mixed correcting functions \(1\), and their common central character \(\omega\in\Irr(\langle z\rangle)\) satisfies \(\omega(z)=-1\).
\end{proposition}
\begin{proof}
Choose \(P\in\Syl_p(X)\) and its characteristic subgroup \(Q\) from Proposition~\ref{spinb:admiss}. Sylow conjugacy in \(X\) gives \(B=XB_Q\). With \(D_Q=D\cap B_Q\), it follows that
\(D=XD_Q\), \(A=XA_Q\), \(X\cap B_Q=M\),
\(D_Q/M\simeq C_2\), \(A_Q/M\simeq C_f\),
and \(B_Q=D_QA_Q\), \(D_Q\cap A_Q=M\).
By Lemma~\ref{spinb:diagonal-field}, choose \(\Phi=gF_r\in A_Q\), where \(g\in X\), with its actual power
\(\Phi^f=c=gF_r(g)\cdots F_r^{f-1}(g)\in M\).
Use \(F_0=\Phi\) as the marked field generator on \(M\); here \(f\) is odd.

For odd \(d=e\), the block lifts \(k_l\) give factors
\(c_l=z^{a_0(1+h)}(k_l^2)^{a_0}\) in \(c\).
Since \(\widehat\vartheta_Q(k_l^2)=(-1)^{a_0+h}\),
\(\widehat\vartheta_Q(c_l)=(-1)^{a_0(a_0+1)+2a_0h}=1\).
On a model \(\rho_\eta\) of \(\eta\in\Irr(C_e\wr\mathfrak S_w)\), the remaining central rotation \(c_{\rm W}\) has scalar
\(\gamma=\eta(c_{\rm W})/\eta(1)\in\mu_e\).
For \(D_r=\operatorname{ord}_p(r)\), the identity
\(D_r/\gcd(D_r,f)=e\) gives \((\mu_{D_r})^f=\mu_e\).
Choose \(\alpha\in\mu_{D_r}\) with \(\alpha^f=\gamma\), replacing it by \(\alpha^{-1}\) for the inverse carry. Then \(T_\eta=\alpha I\) satisfies
\(T_\eta^f=\rho_\eta(c_{\rm W})\) and commutes with coefficient transport, because \(D_r\mid p-1\).
Induction gives an extension \(\widehat\varphi_{\rm act}\) fixed by \((\mathcal H_p)_{\varphi_{\rm act}}\).
For even \(e=2j\), use Lemma~\ref{spinb:negative-lifts}. Lemma~\ref{spinb:even-inertia} gives active sign
\(\epsilon_{\rm a}(\sigma)=\eta_q(c_\sigma)^{jw}\) and field ratio
\(\epsilon_{\rm f}(\sigma)=(c_\sigma/r)^{jw}\), where
\(\sigma(\zeta_r)=\zeta_r^{c_\sigma}\).
Odd \(f\) makes these signs equal, so the field ratio is \(1\) on the active stabilizer. In either case, write \(\rho_{\rm act}\) for the base representation; its field operator satisfies
\(T_{\rm act}^f=\rho_{\rm act}(c_{\rm act})\).

For residual rank \(h>0\), put \(R_{\rm res}=\operatorname{Spin}_{2h+1}(q)\) and
\(L=(L_{\rm act}\times R_{\rm res})/\langle(z,z)\rangle\).
The active norm class \(\bar\nu_{\rm act}:M\to\F_q^\times/(\F_q^\times)^2\) has kernel \(L\) and image \(C_2\).
The residual label \((\rho,\kappa)\) or \((\Sigma_0,\lambda)\) gives a faithful \(\varphi_{\rm res}\) in its quasi-isolated series.
Since \(f\) is odd, \citeby[Lemma~6.13]{FeitMS} extends it with unchanged field of values to \(\widehat\varphi_{\rm res}\).
Choose models \(\widehat\rho_{\rm act},\widehat\rho_{\rm res}\) of these extensions, with base restrictions \(\rho_{\rm act},\rho_{\rm res}\). Both have scalar \(-1\) on \(z\). Their tensor product descends through
\(\pi_L:L_{\rm act}\times R_{\rm res}\to L\), giving a model \(\rho_L\) with character \(\varphi\in\Irr(L)\).
For component field lifts \(\Phi_{\rm act},\Phi_{\rm res}\), let
\(T_{\rm res}=\widehat\rho_{\rm res}(\Phi_{\rm res})\).
Then \(T_L=T_{\rm act}\otimes T_{\rm res}\) implements \(F_0\) on \(L\) and has
\(T_L^f=\rho_L(c_{\rm act}c_{\rm res})=\rho_L(c)\), where \(c\in L\).
It thus affords an extension \(\widehat\varphi\) of \(\varphi\) to \(H=\langle L,F_0\rangle\), with \(H\cap M=L\) and \(A_Q=MH\).
An element \(c_{\rm norm}\in M\setminus L\) exchanges both factor signs:
\((\varphi_{\rm act}^{\epsilon},\varphi_{\rm res}^{\delta})^{c_{\rm norm}}
=(\varphi_{\rm act}^{-\epsilon},\varphi_{\rm res}^{-\delta})\).
Hence \(I_M(\varphi)=L\), and Clifford induction gives
\(\psi=\operatorname{Ind}_L^M\varphi\) and its extension
\(\widehat\psi_0=\operatorname{Ind}_H^{A_Q}\widehat\varphi\).

Put \(S_{\rm pure}=(\mathcal H_p)_\psi\). Its subgroup \(S_0\) fixing the two factor labels fixes \(\widehat\psi_0\). Since
\(\psi|_L=\varphi+\varphi^{c_{\rm norm}}\), \(S_0\lhd S_{\rm pure}\) has index at most \(2\).
Lemma~\ref{spinb:odd-torsor}, on the extension torsor of odd order \(f\), gives an extension \(\widehat\psi_1\) fixed by \(S_{\rm pure}\).
For \(h=0\), take \(\psi=\varphi_{\rm act}\) and \(\widehat\psi_1=\widehat\varphi_{\rm act}\).
Now put \(S_\psi=(B_Q\times\mathcal H_p)_\psi\) and
\(S_{\rm mix}=S_\psi/(A_Q\times\{1\})\).
The extension set \(\mathcal X_\psi=\{\theta\in\Irr(A_Q):\theta|_M=\psi\}\) has the induced \(S_{\rm mix}\)-action. The pure subgroup embeds by \(\sigma\mapsto(1,\sigma)(A_Q\times\{1\})\), and is normal of index at most \(2\), since \(B_Q/A_Q\simeq C_2\).
A second application of Lemma~\ref{spinb:odd-torsor} gives \(\widehat\psi\) fixed by all \(S_\psi\).
Globally the rational parent \(\Xi_B=\widehat\Theta\in\Irr(B)\) is the unique real extension from \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}. Its constituent extension \(\widehat\chi\) on \(A\) is fixed by \(S_\chi=(B\times\mathcal H_p)_\chi\), by Lemma~\ref{spinb:restrict-field-ratio}.

A \(\delta\in D_Q\setminus M\) exchanges both \(\chi\) and \(\psi\) with their partners, so \(I_B(\chi)=A\) and \(I_{B_Q}(\psi)=A_Q\).
The ordinary models of \(\widehat\chi,\widehat\psi\) have factors and mixed functions \(1\) on these inertias.
\(C_B(X)=C_D(X)=\langle z\rangle\), because \(F_r^i\) is outer modulo \(\operatorname{Inndiag}(X)\) for \(0<i<f\). Both models have scalar \(\omega(z)=-1\).
Thus, for \(\mathcal B=B_{\chi^{\mathcal H_p}}\) and
\(\mathcal B_Q=(B_Q)_{\psi^{\mathcal H_p}}=(B_Q)_{\chi^{\mathcal H_p}}\),
we obtain \((\mathcal B,X,\chi)_{\mathcal H_p}\succeq_c(\mathcal B_Q,M,\psi)_{\mathcal H_p}\), with \(\mathcal B=X\mathcal B_Q\) and \(X\cap\mathcal B_Q=M\).

Since \(Q\) is characteristic in \(P\), \(\N_B(P)\le B_Q\) and \(\N_X(P)\le M\).
Conjugation by \(B\) induces \(\Aut(X)\) by \citeby[Lemma~6.12]{FeitMS}.
Lemma~\ref{red:natural-triple-transport}, with ambient pair \(B,B_Q\), transfers the comparison to the natural triples; both associated models retain \(z\mapsto-I\).
\end{proof}

\subsectionanchor{spinb:siegel-split}

Set \(q=r^f\equiv3\pmod4\), with prime \(r\) and \(n\ge3\).
Put \(X=\operatorname{Spin}_{2n+1}(q)\)
and \(\widetilde X=\operatorname{GSpin}_{2n+1}(q)\).
Choose the Clifford norm
\(\nu:\widetilde X\to\F_q^\times\) \citebyparen[\S24.h]{MilneClifford}.
\(X=\ker\nu\) and \(z=-1\in X\).
By \citeby[Lemma~6.12]{FeitMS}, we choose \((a,b)=(0,n)\).
Consequently, we set \(a=0\) in Subsection~\ref{spinb:faithful-odd-field},
with no residual character \(\rho_{\rm res}\).
Let \(p\ne r\) be odd, with \(e=\operatorname{ord}_p(q)\) odd.
The following construction determines the \(\mathcal H_p\)-action and compatible field extensions.

\begin{proposition}\label{spinb:siegel-field}
Let \(\lambda\vdash n\), let \(\rho_\lambda\in\Irr(\mathrm{GL}_n(q))\) be its unipotent character, and put \(K=n(n+1)/2\).
The two faithful constituents \(\chi_{\lambda,\epsilon}\), \(\epsilon\in\{1,-1\}\), at \((a,b)=(0,n)\) have degree
\(\rho_\lambda(1)\prod_{j=1}^n(q^j+1)/2\).
A nonsquare diagonal automorphism exchanges them.
For \(\sigma\in\mathcal H_p\), they satisfy
\(\chi_{\lambda,\epsilon}^\sigma=\chi_{\lambda,\epsilon(\sigma(i)/i)^K}\).
They have extensions \(\widehat\chi_{\lambda,\epsilon}\) to \(X\rtimes\langle F_r\rangle\), with
\(\widehat\chi_{\lambda,\epsilon}^\sigma=\widehat\chi_{\lambda,\epsilon(\sigma(i)/i)^K}\).
\end{proposition}
\begin{proof}
Take \(a=0\), \(b=n\), \(\xi=1\) and \(\Sigma=\eta_q\) in
\hyperlink{spinb-parabolic-parent}{the parabolic construction} above.
Thus, \(\widetilde P=\widetilde L U\),
\(\widetilde L=\{cL(A):c\in\mathbb F_q^\times,
A\in\mathrm{GL}_n(q)\}\), and
\(\mu(cL(A)u)=\eta_q(c)\rho_\lambda(A)\), with
\(\nu(cL(A))=c^2\det A\).
The dual parameter has multiplier \(-1\), with eigenvalues \(1,-1\)
on paired isotropic spaces of dimension \(n\); its centralizer is the
Siegel Levi. Hence the parent
\(\Theta=\operatorname{Ind}_{\widetilde P}^{\widetilde X}\mu\) is
irreducible. For \(w_*=R_1\cdots R_n\),
\(w_*(cL(A))w_*^{-1}=c\det(A)L(A^{-T})\).
Since \(\rho_\lambda\) is graph-invariant, opposition gives
\(\Theta(\eta_q\circ\nu)=\Theta\). A norm self-twist \(\gamma\circ\nu\)
must satisfy \(\gamma(c^2)=1\) on scalars, so the self-twists are exactly
\(\{1,\eta_q\circ\nu\}\). Since
\(\widetilde X/X\simeq\mathbb F_q^\times\) is cyclic, Clifford theory
gives, for \(P=\widetilde P\cap X\),
\(\Gamma=\Theta|_X=\operatorname{Ind}_P^X(\mu|_P)
=\chi_{\lambda,+}+\chi_{\lambda,-}\).
These two constituents are distinct, conjugate under \(\widetilde X\),
and have scalar \(-1\) at \(z\), since \(\eta_q(-1)=-1\).
As \([X:P]=\prod_{j=1}^n(q^j+1)\), this proves the degree formula.
The parent and kernel calculations use no degree condition on \(\lambda\).

Since \(e\) is odd, \(q^{(p-1)/2}\equiv1\pmod p\), so \(\mathcal H_p\) fixes \(\sqrt q\) \citebyparen[Lemma~2.3(d)]{RSST}.
By \citeby[Lemma~4.4, (4.1)]{FeitMS}, take a rational model \(D_\lambda\), a graph operator \(S_\lambda\) over \(\Q(\sqrt q)\), and a rational field operator \(P_\lambda\), with
\(S_\lambda^2=P_\lambda^f=1\) and \([P_\lambda,S_\lambda]=1\).
Thus, \(S_\lambda\) is \(\mathcal H_p\)-fixed.

Inflate \(D_\mu(cL(A)u)=\eta_q(c)D_\lambda(A)\) to \(\widetilde P\), and realize \(\Gamma\) on the rational induced space
\(\mathcal V=\{f_0:X\to V_\lambda:f_0(pg)=D_\mu(p)f_0(g)\}\), with right action \(R_\Gamma\).
Define \((Tf_0)(g)=\sum_{u\in U}S_\lambda f_0(w_*^{-1}ug)\).
The \hyperlink{spinb-parabolic-kernel}{parabolic-kernel calculation} at \(a=0,b=n\) gives
\(\operatorname{End}_{\overline\Q X}(\mathcal V_{\overline\Q})=\overline\Q I\oplus\overline\Q T\) and \(T^2=(-q)^K I\).
Its supported kernel at \(w_*\) is \(S_\lambda\), so \(T\) is nonscalar.
\(J_tTJ_t^{-1}=-T\), where
\(t=L(\operatorname{diag}(-1,1,\ldots,1))\) and
\((J_tf_0)(g)=D_\mu(t)f_0(t^{-1}gt)\).

Put \(\beta=i^K(\sqrt q)^K\) and \(E_\epsilon=(I+\epsilon T/\beta)/2\).
The eigenspaces \(E_\epsilon\mathcal V_{\overline\Q}\) afford the two constituents.
Since \(T^\sigma=T\) and \(\beta^\sigma/\beta=(\sigma(i)/i)^K\), their projectors satisfy the asserted Galois rule; conjugation by \(J_t\) exchanges them.

The rational operator \((\Phi_rf_0)(g)=P_\lambda f_0(F_r^{-1}(g))\) satisfies \(\Phi_r^f=1\) and implements \(F_r\).
The field fixes \(w_*\), preserves \(U\), and commutes with \(S_\lambda\), so \([\Phi_r,T]=0\).
Thus,
\(\widehat R_\epsilon(gF_r^k)=(R_\Gamma(g)\Phi_r^k)|_{E_\epsilon\mathcal V_{\overline\Q}}\)
extends \(\chi_{\lambda,\epsilon}\).
Its values are \(\operatorname{Tr}(E_\epsilon R_\Gamma(g)\Phi_r^k)\); rationality of \(R_\Gamma,\Phi_r\) and the projector rule give the same \(\mathcal H_p\)-action on these extensions.
\end{proof}

\begin{proposition}\label{spinb:siegel-positive}
Choose \(X,q,r,f,n,\chi_{\lambda,\epsilon}\)
from {\rm Proposition~\ref{spinb:siegel-field}}, with \(\epsilon\in\{1,-1\}\).
Choose an odd prime \(p\ne r\)
with odd \(e=\operatorname{ord}_p(q)\) and \(n=ew\).
Set \(M=N_X(Q)\)
from {\rm Proposition~\ref{spinb:admiss}}.
Put \(W_0=C_e\wr\mathfrak S_w\).
Choose the local set
\(\mathcal P_M=\{\psi_{\delta_\epsilon,\eta}:
\epsilon\in\{1,-1\},\ \eta\in\Irr_{p'}(W_0)\}\).
Choose \(\mathcal U_p=\{\chi_{\lambda,\epsilon}:p\nmid\chi_{\lambda,\epsilon}(1)\}\)
and the \(e\)-quotient \(\boldsymbol\lambda\) of \(\lambda\).
Thus, we choose the bijection
\(\Omega_{\rm Sg}:\mathcal U_p\to\mathcal P_M,\
\chi_{\lambda,\epsilon}\mapsto\psi_{\delta_\epsilon,\eta_{\boldsymbol\lambda}}\).
We fix \(i\in\mathbb C\) with \(i^2=-1\).
\(\Omega_{\rm Sg}(\chi^\sigma)=\Omega_{\rm Sg}(\chi)^\sigma\)
for \(\chi\in\mathcal U_p\) and \(\sigma\in\mathcal H_p\).
Choose the sign action
\(\epsilon\mapsto\epsilon(\sigma(i)/i)^K\)
on \(\chi_{\lambda,\epsilon}\) and \(\psi_{\delta_\epsilon,\eta_{\boldsymbol\lambda}}\) and choose a diagonal automorphism \(\delta\) of \(X\),
with \(\delta\notin\operatorname{Inn}(X)\).
Thus, \(\chi_{\lambda,\epsilon}^\delta=\chi_{\lambda,-\epsilon}\)
and \(\psi_{\delta_\epsilon,\eta}^\delta=\psi_{\delta_{-\epsilon},\eta}\).
Choose the field extensions \((\widehat\chi,\widehat\psi)\)
from {\rm Proposition~\ref{spinb:faithful-field-inertia}}
for \(\psi=\Omega_{\rm Sg}(\chi)\).
\end{proposition}
\begin{proof}
Since \(e\) is odd, \(p\nmid q^j+1\) for every \(j\), so
Proposition~\ref{spinb:siegel-field} gives
\(v_p(\chi_{\lambda,\epsilon}(1))=v_p(\rho_\lambda(1))\).
Apply Lemma~\ref{lem:signed-hook} with one eigenvalue orbit of length
\(1\), \(d=e\), \(n=ew\) and \(n_0=0\). It gives
\(p\nmid\rho_\lambda(1)\) precisely when
\(\operatorname{core}_e(\lambda)=\varnothing\) and
\(p\nmid\eta_{\boldsymbol\lambda}(1)\), where
\(\eta_{\boldsymbol\lambda}(1)=w!/\prod_j\prod_{h\in\operatorname{Hook}(\lambda^{(j)})}h\).
The inverse core--quotient construction recovers the unique
\(\lambda\vdash ew\) from each multipartition of total size \(w\).

For \(B_j=\{(j-1)e+1,\ldots,je\}\), let \(\pi_j\) be its increasing
cycle and put \(v_j=L(\pi_j)\), \(I_j=\prod_{k\in B_j}R_k\),
\(E_j=\prod_{k\in B_j}T_k(-1)\), and \(c_j=I_jv_j\), ordering the
products increasingly. Set \(v=\prod_jv_j\) and
\(F'=\operatorname{Int}(v)F_q\). The cycles have odd length, hence
\(\nu(v_j)=1\), \([v_j,I_j]=1\), and \(F_r(v)=v\).
Lang conjugation transfers \(X,M,Q\) to this marked model, with the
field lift and inner power of Lemma~\ref{spinb:diagonal-field}.
Let \(\widetilde{\mathbf T}_0=\{c\prod_kT_k(t_k):c,t_k\in\overline{\mathbb F}_q^\times\}\),
\(\mathbf T_0=\ker(\nu|_{\widetilde{\mathbf T}_0})\), and
\(T=\mathbf T_0^{F'}\).
For \(\iota^2=-1\) in the algebraic field, set
\(h_j=(-\iota)^eE_j\). Then \(h_j^2=z\), the \(h_j\) commute, and
\(F'(h_j)=zh_j\). Consequently,
\(H=\langle z,h_1h_2,\ldots,h_{w-1}h_w\rangle\simeq C_2^w\),
including \(w=1\). Since \(|T|=(q^e-1)^w\) and
\(q^e\equiv3\pmod4\), \(H=T_2\).
Define \(\theta\in\Irr(T)\) by \(\theta(z)=-1\),
\(\theta(h_jh_{j+1})=-1\), and \(\theta(T_{2'})=1\).
These values agree with the restriction of the character taking
\(h_j\) to \(i\) in the construction of Lemma~\ref{spinb:negative-lifts}.

For the adjacent exchange \(s_j=(B_j,B_{j+1})\) at matching positions,
put \(b_j=E_jL(s_j)\). Its two factors have norm \(-1\), so
\(\nu(b_j)=1\); moreover, \([b_j,v]=[c_j,v]=1\) and
\(F_r(b_j)=b_j\), \(F_r(c_j)=c_j\).
The Clifford relations give
\(c_j^{2e}=z^{e(e+1)/2}\), \([c_j,c_k]=z\) for \(j\ne k\),
\(b_j^2=zh_jh_{j+1}\),
\(b_jc_jb_j^{-1}=c_{j+1}\), and
\(b_jc_{j+1}b_j^{-1}=zc_j\).
Indeed, \(I_j^2=z^{e(e+1)/2}\), \(I_jI_k=zI_kI_j\), and
conjugation by \(E_j\) multiplies the \(e\) reflections of \(I_j\)
by \(z\). Also, \(c_jh_jc_j^{-1}=zh_j\), while \(c_j\) commutes
with the other \(h_k\). The \(b_j\) permute the \(h_k\), satisfy
the braid relations, and commute at distance greater than one, since
\(L(s_j)E_kL(s_j)^{-1}=E_{s_j(k)}\) and the \(E_k\) commute.
Thus these are exactly the finite presentation relations of
Lemma~\ref{spinb:negative-lifts} at \(h=0\). Here only that presentation
and its normal-form argument are used; the present torus has positive cycles.

In particular, for \(N_0=\langle H,c_j,b_j\rangle\), the words
\(h c_1^{u_1}\cdots c_w^{u_w}b_\pi\), with \(0\le u_j<2e\),
have distinct signed Weyl images modulo \(H\).
Hence \(N_0\cap T=H\), and
\(M=TN_0\), since the images generate
\(C_{W(B_n)}(\pi_1\cdots\pi_w)=C_{2e}\wr\mathfrak S_w\).
The same presentation shows that \(\theta\) is fixed exactly by
\(u_1\equiv\cdots\equiv u_w\pmod2\).
Its orbit is all characters \(\vartheta\) of \(T\) satisfying
\(\vartheta(z)=-1\) and \(\vartheta(T_{2'})=1\): the block sign changes
are transitive on these \(2^{w-1}\) characters of \(H\).
Its dual eigenvalues on every positive cycle are \(\{\iota,-\iota\}\),
as in Section~\ref{spinb:faithful-odd-field}; thus it is the orbit
\(\mathcal O_{\rm quad}\) for \((a,b)=(0,n)\).
For \(c_0=c_1\cdots c_w\), it follows that
\(M_\theta/T=W_0\times\langle c_0^eT\rangle\), where
\(W_0=\langle c_j^2T,b_jT\rangle\simeq C_e\wr\mathfrak S_w\) and
\(c_0^eT\) is a central involution outside \(W_0\).

Put \(a_0=(e+1)/2\), \(\beta=(-1)^{a_0}\), and
\(\kappa=i^{w(w+e)/2}\).
The linear-extension calculation of Lemma~\ref{spinb:negative-lifts}
now gives \(\Lambda\in\Irr(M_\theta)\), of degree one, with
\(\Lambda|_T=\theta\), \(\Lambda(c_j^2)=\beta\),
\(\Lambda(b_j)=1\), and \(\Lambda(c_0)=\kappa\).
Its power relations are
\(\beta^e=(-1)^{e(e+1)/2}\) and
\(\kappa^2=(-1)^{\binom w2}\beta^w\);
\(\theta(b_j^2)=1\), and conjugation by \(b_j\) fixes \(c_0\),
since its two central signs cancel. These are the same relations on
\(N_0\cap M_\theta\); extending by \(\theta\) is well-defined because
\(N_0\cap T=H\).
Let \(\pi_2,\pi_0\) be the projections to \(C_2=\langle c_0^eT\rangle\)
and \(W_0\), respectively, and take
\(\delta_\epsilon(c_0^eT)=\epsilon\).
Clifford theory gives
\(\psi_{\delta_\epsilon,\eta}=\operatorname{Ind}_{M_\theta}^M
(\Lambda(\delta_\epsilon\circ\pi_2)(\eta\circ\pi_0))\),
of degree \(2^{w-1}\eta(1)\), exhausting \(\Irr(M\mid\theta)\).
Thus \(\mathcal P_M=\Irr_{p'}(M\mid\theta)\), and the degree comparison
above proves the asserted bijection.

A model for \(\eta\) is induced from \(C_e\)-characters and rational
Specht modules, so it is over \(\mathbb Q(\zeta_e)\).
Since \(e\mid p-1\), \(\mathcal H_p\) fixes this field and
\(\theta,\beta,\Lambda(b_j)\). Hence its only sign change is
\(\epsilon\mapsto\epsilon\,\sigma(\kappa)/\kappa\).
As \(K-w(w+e)/2=(e^2-1)w^2/2\) is even, this ratio is
\((\sigma(i)/i)^K\). Proposition~\ref{spinb:siegel-field} gives the same sign action on \(\chi_{\lambda,\epsilon}\).
For the diagonal action, \(E_1\) has nonsquare norm,
\([E_1,c_0]=z\), and \([E_1,c_j^2]=1\).
Its only possible extra permutation factor is
\([E_1,b_1]=E_1E_2\), of \(\theta\)-value \(1\).
Thus it exchanges the local signs and fixes \(\eta\).
The global diagonal operator has
\(J_tE_\epsilon J_t^{-1}=E_{-\epsilon}\) by
Proposition~\ref{spinb:siegel-field}, so both diagonal actions agree.

It remains to keep the actual positive-cycle field power.
Let \(u\) act by \(F_r\) in the marked model, with \(u^f=v^{-1}\).
Since \(c_j^2=z^{e(e+1)/2}v_j^2\),
\(v_j=z^{a_0}(c_j^2)^{a_0}\), and consequently
\(\Lambda(v_j)=(-1)^{a_0}\beta^{a_0}=1\).
The image \(\bar v=vT\) is central in \(W_0\), of order dividing \(e\).
For a model \(D_\eta\), write
\(D_\eta(\bar v^{-1})=\xi I\), with \(\xi\in\mu_e\).
Lemma~\ref{red:field-root-normalization}, with \(m=e\), gives an
\(\mathcal H_p\)-fixed \(\gamma\) satisfying \(\gamma^f=\xi\).
The inertia model
\(R=\Lambda(\delta_\epsilon\circ\pi_2)(D_\eta\circ\pi_0)\)
is fixed by \(F_r\), which fixes \(H\) pointwise and fixes \(c_j,b_j\).
Giving \(u\) the matrix \(\gamma I\) therefore defines an extension
\(\widehat R\) with \(\widehat R(u)^f=R(v^{-1})\). Induction gives an extension of \(\psi\)
fixed by its pure \(\mathcal H_p\)-stabilizer.

At \(a=s_0=h=0\), these source values are precisely the
\(\widehat\vartheta_\pm\) values of
Section~\ref{spinb:faithful-odd-field}, and the quotient label is
\(\eta_{\boldsymbol\lambda}\). Thus
\(\Omega_{\rm Sg}=J_{\rm odd}|_{\mathcal U_p}\).
Apply Proposition~\ref{spinb:faithful-field-inertia} to this pairing.
In Lemma~\ref{spinb:diagonal-field}, the diagonal corrections on both
sides may be \(\alpha_X=\alpha_M=-1\), since \(f\) is odd.
Their coefficient ratios are \(1\).
Consequently the extensions \(\widehat\chi,\widehat\psi\) are fixed
by the common mixed stabilizer
\(S=(B_Q\times\mathcal H_p)_{\chi,\psi}\), with
\(A=X\rtimes\langle F_r\rangle\),
\(D=\widetilde X/(\mathbb F_q^\times)^2\),
\(B=D\rtimes\langle F_r\rangle\), and \(B_Q=N_B(Q)\).
Their ordinary factors are \(1\), and their central scalars agree:
\(\omega_\chi(z)=\omega_\psi(z)=-1\).
\end{proof}
\subsectionanchor{spinb:rational-normalizer}
Let \(q=r^f\) be odd, with \(r\) prime.
Put \(X=\operatorname{Spin}_{2n+1}(q)\) and \(\widetilde X=\operatorname{GSpin}_{2n+1}(q)\).
Take an odd prime \(p\ne r\) dividing \(|X|\).
For \(P\in\Syl_p(X)\) and \(Q\) of Proposition~\ref{spinb:admiss}, put
\(M=N_X(Q)\), \(C=C_X(Q)\), and \(R=\widetilde X/Z_o\),
with \(Z_o\le Z(\widetilde X)\) as in Lemma~\ref{spinb:pullback}.
Put \(X^*=(\operatorname{PSp}_{2n})^{F_q}\) and \([s]=s^{X^*}\) for semisimple \(s\in X^*\).
A character \(\psi\in\Irr_{p'}(M)\) belongs to \(Y_s^X(M)\) exactly when
\(\langle\psi|_C,\vartheta\rangle_C>0\) for some
\(\vartheta\in\mathcal E(C,t)\), \(t\in[s]\).
Every constituent of \(\psi|_C\) then has parameter in \([s]\).

For a rational Levi \(L\) with \(Q\le L\), put \(K=N_L(Q)\) and take \(s\in L^*\le X^*\).
Define \(Y_s^L(K)\) by the condition
\(\langle\psi_L|_{C_L(Q)},\beta\rangle_{C_L(Q)}>0\),
where \(\psi_L\in\Irr_{p'}(K)\), \(\beta\in\mathcal E(C_L(Q),t)\), and \(t\in s^{L^*}\).
Both definitions retain the full parameter \(s=s_ps_{p'}\).

\begin{proposition}\label{spinb:rational-packets}
Write \(\mathbf X=\operatorname{Spin}_{2n+1}\)
and \(\mathbf X^*=\operatorname{PSp}_{2n}\) over \(\overline\F_q\) and write \(X=\mathbf X^F\), \(X^*=(\mathbf X^*)^F\)
with \(F=F_q\).
We fix odd \(p\mid|X|\), with \(p\ne r\).
Choose \(Q\le P\in\Syl_p(X)\) from {\rm Proposition~\ref{spinb:admiss}}.
\(\Irr_{p'}(M)=\bigsqcup_{[s]}Y_s^X(M)\)
over semisimple classes \([s]=s^{X^*}\).
\(|X^*:C_{X^*}(s)|_p=1\)
when \(Y_s^X(M)\ne\varnothing\).
By {\rm Proposition~\ref{spinb:admiss}}, we write
\(Q^*\le P^*\in\Syl_p(X^*)\) on the dual torus \(\mathbf T^*\).
Put \(M^*_{\rm tor}=N_{X^*}(Q^*)\).
Thus, we choose \(s\in[s]\) with \(s\in C_{X^*}(P^*)\).
Write a centralizer series \(\mathcal E_C(t)\)
occurring below \(Y_s^X(M)\).
\(\mathcal E_C(t)\) belongs to the \(M\)-orbit
of \(\mathcal E_C(s)\).
Choose an \(F\)-stable dual Levi \(\mathbf L^*\),
with \(C_{\mathbf X^*}(s)\le\mathbf L^*\) and \(Q^*\le\mathbf L^*\).
Choose dual rational tori \(\mathbf T,\mathbf T^*\)
in \(\mathbf L,\mathbf L^*\).
Put \(L=\mathbf L^F\), \(C_0=C_L(Q)\)
and \(K=N_L(Q)\), and we consider \(\beta\in\mathcal E(C_0,s)\)
and its positive-degree signed induction \(\xi\in\mathcal E(C,s)\).
Thus, we find \(I_M(\xi)=C I_K(\beta)\).
\phantomsection\label{spinb:actual-inertia}
Write the isomorphism
\(\varphi:I_K(\beta)/C_0\xrightarrow{\sim}I_M(\xi)/C,\ kC_0\mapsto kC\).
\end{proposition}
\begin{proof}
The signed cycles \(\mathcal C_j\) of Proposition~\ref{spinb:admiss}
give the Sylow \(d\)-tori \(\mathbf S_d,\mathbf S_d^*\)
in \(\mathbf T,\mathbf T^*\). Thus, \(Q=(\mathbf S_d^F)_p\) and
\(Q^*=({\mathbf S_d^*}^F)_p\) have maximal toral \(p\)-rank \(w\)
by \citeby[Propositions~5.6--5.7]{SpinMa}.
Put \(E=\{x\in Q:x^p=1\}\) and \(E^*=\{x\in Q^*:x^p=1\}\).
In types \(B_n,C_n\) with \(p\ne r,2\),
\citeby[Theorem~3.4]{ADLToral} gives connected
\(C_{\mathbf X}(E)\) and \(C_{\mathbf X^*}(E^*)\).
By \citeby[proof of Proposition~5.13]{SpinMa},
\(\mathbf S_d\le Z(C_{\mathbf X}(E))^\circ\) and
\(\mathbf S_d^*\le Z(C_{\mathbf X^*}(E^*))^\circ\).
Thus, \(E\le Q\le\mathbf S_d\) gives
\(\mathbf C=C_{\mathbf X}(Q)=C_{\mathbf X}(\mathbf S_d)\),
and \(E^*\le Q^*\le\mathbf S_d^*\) gives
\(\mathbf C^*=C_{\mathbf X^*}(Q^*)=C_{\mathbf X^*}(\mathbf S_d^*)\).
\(Q,Q^*\) are central Sylow subgroups of \(C,C^*\).
Indeed, a larger \(p\)-subgroup of \(C\) containing \(Q\)
would contain a larger abelian \(p\)-subgroup \(\langle Q,x\rangle\)
for \(x\notin Q\), contrary to Lemma~\ref{spinb:charbase}.
For \(C^*\), adjoining \(x\notin Q^*\) gives the same contradiction.
By Proposition~\ref{spinb:admiss}, \(M=N_X(\mathbf S_d)\).
On the dual side, \(\mathbf S_d^*\) is the unique Sylow
\(\Phi_d\)-torus through \(E^*\) by \citeby[Proposition~5.13]{SpinMa}.
Since \(E^*=Q^*[p]\) and \(Q^*=({\mathbf S_d^*}^F)_p\),
\(M^*=N_{X^*}(\mathbf S_d^*)\).

For the signed-cycle representative \(w_d\in W\), put
\(V_d=\ker(w_d-\zeta_d)\) with \(\zeta_d\) a primitive \(d\)-th root.
By \citeby[Proposition~2.19(2)]{EnguehardMichel}, \(M/C\) and \(M^*/C^*\)
are both isomorphic to \(N_W(V_d)/C_W(V_d)\), giving
\(\iota:M/C\xrightarrow{\sim}M^*/C^*\).
Put \(L^*=(\mathbf L^*)^F\), \(K^*=N_{L^*}(Q^*)\) and \(C_0^*=L^*\cap C^*\).
In \(\mathbf L,\mathbf L^*\), the geometric quotient calculation of
\citeby[proof of Proposition~2.19(2)]{EnguehardMichel} gives
\(N_{W_L}(V_d)/C_{W_L}(V_d)\), with \(W_L=W(\mathbf L)=W(\mathbf L^*)\)
in the common \(W\). On this quotient, \(F\) acts through \(w_d\).
The action is trivial on \(N_W(V_d)/C_W(V_d)\), hence also on
\(N_{W_L}(V_d)/C_{W_L}(V_d)\). The torus centralizers
\(C_{\mathbf L}(\mathbf S_d), C_{\mathbf L^*}(\mathbf S_d^*)\) are connected.
By \citeby{LangFF}, \(K/C_0\) and \(K^*/C_0^*\) are the rational quotients.
Thus, \(\iota(KC/C)=K^*C^*/C^*\).
Given \(g\in M\), put \(g^*C^*=\iota(gC)\), and let \(a\) denote conjugation by \(g\) on \(C\).
By \citeby[Lemma~2.23 and the following paragraph]{SpinRuhDerived}, pullback by \(a\)
acts on rational \(C^*\)-classes through the inverse dual automorphism \((a^*)^{-1}\).
Thus, the \(M\)-orbits on the series \(\mathcal E(C,t)\) correspond to \(M^*\)-orbits on rational \(C^*\)-classes.

By \citeby[Theorem~6.2]{IsaacsCT}, the constituents of \(\psi|_C\), for \(\psi\in\Irr(M)\),
form one \(M\)-orbit. Thus, all labels lie in \([s]=s^{X^*}\) for some \(s\).
Hence, \(\Irr_{p'}(M)=\bigsqcup_{[s]}Y_s^X(M)\).
Given \(\psi\in Y_s^X(M)\), choose \(\xi\) below \(\psi|_C\)
and \(t\in[s]\cap C^*\) with \(\xi\in\mathcal E(C,t)\).
Write \(e_\psi\in\mathbb Z_{>0}\), with
\(\psi(1)=[M:I_M(\xi)]e_\psi\xi(1)\) \citebyparen{Clifford1937}.
Thus, \(p\nmid[M:I_M(\xi)]\).
Put \(J_M=\{g\in M:\mathcal E(C,t)^g=\mathcal E(C,t)\}\).
Since \(I_M(\xi)\le J_M\), \(|J_M|_p=|M|_p\).
Write \(I^*=C^*(M^*\cap C_{X^*}(t))\).
\(I^*=\{g^*\in M^*:t^{g^*}\in t^{C^*}\}\).
Since \(Q^*\le C_{C^*}(t)\) is Sylow in \(C^*\),
\([I^*:M^*\cap C_{X^*}(t)]=[C^*:C_{C^*}(t)]\) is prime to \(p\).
\(\iota(J_M/C)=I^*/C^*\) and \([M:J_M]\) is prime to \(p\).
By \citeby[Proposition~5.21]{SpinMa}, \(M^*\) contains a Sylow
\(p\)-subgroup of \(X^*\). Thus,
\(|M^*\cap C_{X^*}(t)|_p=|I^*|_p=|M^*|_p=|X^*|_p\).
Thus, choose \(s\in[s]\cap C_{X^*}(P^*)\), where \(P^*\in\Syl_p(X^*)\) contains \(Q^*\).
\phantomsection\label{spinb:toral-fusion}
By \citeby[Proposition~5.11]{SpinMa}, \(M^*=\N_{X^*}(\mathbf S_d^*)\) controls \(X^*\)-fusion in \(C^*\).
Thus, \(s^{X^*}\cap C^*=s^{M^*}\), and the local series below \(Y_s^X(M)\) lie in the orbit of \(\mathcal E(C,s)\).

Since \(C_{\mathbf X^*}(s)\le\mathbf L^*\), \(C_{\mathbf C^*}(s)\le\mathbf C^*\cap\mathbf L^*\).
By \citeby[Theorem~B$\prime$ and Remark~11.3]{ExcBRJordan}, over a splitting field \(E\) of characteristic \(0\),
signed induction \(\mathcal R_s:\mathcal E(C_0,s)\to\mathcal E(C,s)\) is bijective.
Both series have label \(s=s_ps_{p'}\).
Let \(K_s=\operatorname{Stab}_K(\mathcal E(C_0,s))\) and \(M_s=\operatorname{Stab}_M(\mathcal E(C,s))\).
If \(g^*\in M^*\) stabilizes \(s^{C^*}\), some \(g_0^*\in C^*g^*\) centralizes \(s\).
Since \(C_{\mathbf X^*}(s)\le\mathbf L^*\), we have \(g_0^*\in K^*\).
Thus, \(C_{K^*}(s)\) maps onto the class stabilizer in \(M^*/C^*\).
By the dual action and \(\iota(KC/C)=K^*C^*/C^*\), this gives \(M_s=CK_s\).
By \citeby[Lemma~2.23]{SpinRuhDerived}, the map \(\mathcal R_s\) is \(K_s\)-equivariant.
Thus, \(\xi^{ck}=\xi\) for \(c\in C\) and \(k\in K_s\) exactly when \(\beta^k=\beta\).
Hence, \(I_M(\xi)=CI_K(\beta)\). Since \(K\cap C=C_0\), the map
\(kC_0\mapsto kC\) gives \hyperref[spinb:actual-inertia]{the stated isomorphism}.
\end{proof}

\begin{proposition}\label{spinb:local-projectives}
In characteristic \(0\), we choose a splitting field \(E\).
Write \(L,K,C_0,C,M,s\)
from {\rm Proposition~\ref{spinb:rational-packets}}, with \(P\le L\).
We consider \(\beta\in\mathcal E(C_0,s)\)
and \(\xi=\mathcal R_s(\beta)\).
Thus, we write {\rm \hyperref[spinb:actual-inertia]{\(U_\beta=I_K(\beta)/C_0\simeq I_M(\xi)/C\)}}.
Choose associated models \(\mathcal P_\beta,\mathcal P_\xi\)
with factor \(\alpha:U_\beta\times U_\beta\to E^\times\), and we choose \(\eta\in\Irr_{\alpha^{-1}}(U_\beta)\).
Write the ordinary bijection
\(I_Q:Y_s^L(K)\to Y_s^X(M)\)
with the label \(\eta\) on both inertia quotients \(U_\beta\).
Choose the scalar function \(\kappa_{\xi,\beta}:U_\beta\to E^\times\)
from \((\xi,\beta)\), before the choice of \(\eta\).
We consider a character \(\varphi\in Y_s^L(K)\)
above \(\beta\), with label \(\eta\).
Thus, we find \(I_Q(\varphi)(1)/\varphi(1)=[M:K]|C_0|_r/|C|_r\).
\end{proposition}
\begin{proof}
Let \(\mathbf L\mathbf U\) be a parabolic with radical \(\mathbf U\),
and put \(\mathbf U_0=C_{\mathbf U}(Q)\), \(\mathbf C_0=\mathbf C\cap\mathbf L\).
By \citeby[Example~2.3]{SpinRuhDerived}, \(\mathbf C_0\mathbf U_0\)
is parabolic in \(\mathbf C\). Since \(K\le L\) normalizes
\(Q\) and \(\mathbf U\), it normalizes \(\mathbf U_0=C_{\mathbf U}(Q)\).
Thus, \(I_K(\beta)\) acts on \(Y=Y_{\mathbf U_0}^{\mathbf C}\) by conjugation
as in \citeby[proof of Theorem~5.2]{SpinRuhDerived}.
The \(C,C_0\) actions then give
\(\Delta_0=(C\times C_0)\Delta I_K(\beta)\) acting by
\((ck,k)y=c(kyk^{-1})\). Thus, \(\Delta_0\) is the fibre product
over \(U_\beta\) with quotient maps \(q_K(k)=kC_0,\ q_M(ck)=kC_0\).

By \citeby[Theorem~B$\prime$]{ExcBRJordan}, \(e_{\beta^\vee}H_c^\bullet(Y,E)\) is concentrated in degree
\(j=\dim\mathbf U_0-\dim(\mathbf U_0\cap F(\mathbf U_0))\).
Thus, the Euler character with sign \((-1)^j\) is the character of \(e_{\beta^\vee}H_c^j(Y,E)\).
By the signed bijection \(\mathcal R_s\), its restriction to \(C\times C_0\) is \(\xi\boxtimes\beta^\vee\).
Thus, Proposition~\ref{exc:bridge} gives \(E^{\rm ord}_{\xi,\beta}\) with multiplicity \(1\).
By Corollary~\ref{exc:projective}, we choose
\(\mathcal P_\beta:I_K(\beta)\to\mathrm{GL}(V_\beta)\)
and \(\mathcal P_\xi:I_M(\xi)\to\mathrm{GL}(V_\xi)\).
Thus, both models have factor \(\alpha\) on \(U_\beta\).
Given an initial associated model \(\mathcal P_\xi^0\) with factor \(\alpha_\xi^0\),
\citeby[Remark~1.3]{NSV} gives a scalar function \(\kappa_{\xi,\beta}:U_\beta\to E^\times\) with
\(\alpha(u,v)=\alpha_\xi^0(u,v)
\kappa_{\xi,\beta}(u)\kappa_{\xi,\beta}(v)/\kappa_{\xi,\beta}(uv)\).
\(\kappa_{\xi,\beta}\) is chosen from \((\xi,\beta)\)
before any \(\eta\).
By Lemma~\ref{spinb:inertiatransfer}, the common label \(\eta\)
gives a bijection above \(\beta^K,\xi^M\), with degree ratio
\(\frac{[M:C]}{[K:C_0]}\frac{\xi(1)}{\beta(1)}\).
By \citeby[Remark~10.12]{ExcBRJordan}, \(\xi(1)/\beta(1)=[C:C_0]_{r'}\).
Thus, the ratio is \([M:K]|C_0|_r/|C|_r\).
Since \(Q\) is characteristic in \(P\le L\), we have \(P\le K\).
Therefore, \(p\nmid[M:K]\) and the degree ratio has \(p\)-valuation zero.

Since \(\mathbf S_d^*\) is Sylow in \(\mathbf L^*\) and \(C_0^*=C_{\mathbf L^*}(\mathbf S_d^*)^F\),
\citeby[Proposition~5.11]{SpinMa} gives \(s^{L^*}\cap C_0^*=s^{K^*}\).
Thus, each \(K\)-orbit below \(Y_s^L(K)\) meets \(\mathcal E(C_0,s)\).
By \hyperref[spinb:toral-fusion]{fusion on \(C^*\)}, each \(M\)-orbit below \(Y_s^X(M)\) meets \(\mathcal E(C,s)\).
By the stabilizer argument in Proposition~\ref{spinb:rational-packets}, \(M_s=CK_s\) and \(\mathcal R_s\) is \(K_s\)-equivariant.
Since \(C\) acts trivially on \(\Irr(C)\), the \(M_s\)-orbits on \(\mathcal E(C,s)\) are the \(K_s\)-orbits.
Thus, \(\mathcal R_s\) pairs the \(K_s\)-orbits.
By \citeby[Theorem~6.11]{IsaacsCT}, common quotient labels give \(I_Q:Y_s^L(K)\xrightarrow{\sim}Y_s^X(M)\).
\end{proof}


\subsectionanchor{spinb:two-kernels}
Fix non-quasi-isolated \([s]=s^{X^*}\)
from Proposition~\ref{spinb:rational-packets}.
Choose \(P^*\le L^*\)
and \(C,C_0,K,M\) from Proposition~\ref{spinb:rational-packets}.
Let \(\lambda\in\mathcal E(L,s)\)
and \(\beta\in\mathcal E(C_0,s)\).
The induction pairs are \((\chi,\lambda)\) and \((\xi,\beta)\), with
\(\chi=I_G(\lambda),\qquad \xi=\mathcal R_s(\beta).\)
Thus, we construct the comparison for \((\xi,\beta)\)
before the choice of \(\psi_0\in\Irr(K\mid\beta)\).

\begin{proposition}\label{spinb:two-euler}
Suppose that either \((\mathbf H,\mathbf J;\theta,\gamma)
=(\mathbf X,\mathbf L;\chi,\lambda)\)
or \((\mathbf H,\mathbf J;\theta,\gamma)
=(\mathbf C,\mathbf C_0;\xi,\beta)\).
With \(H=\mathbf H^F\), we put \(J=\mathbf J^F\).
Choose the source overgroup \(\widehat J\) for \(\gamma\).
Define \(\operatorname{ad}:\widehat J\to\operatorname{Inndiag}(X)\langle F_r\rangle\),
with \(\operatorname{ad}(b)(x)=bxb^{-1}\).
Choose the ordinary inertia \(B=I_{\widehat J}(\gamma)\).
For \((\mathbf C,\mathbf C_0)\), take \(K\le\widehat J\) and \(B\le N_{\widehat J}(Q)\).
Thus, we set \(A=HB\), with \(H\cap B=J\).
Choose the quotient maps \(\pi_A:A\to B/J,\ hb\mapsto bJ\)
and \(\pi_B:B\to B/J,\ b\mapsto bJ\) and put \(\Delta=A\times_{B/J}B\).
Choose an ordinary representation
\(E_{\theta,\gamma}:\Delta\to\mathrm{GL}(V_{\theta,\gamma})\),
with \(\operatorname{Tr}(E_{\theta,\gamma}|_{H\times J})
=\theta\boxtimes\gamma^\vee\).
Its character is \(\Sigma_{\theta,\gamma}=\operatorname{Tr}E_{\theta,\gamma}\).
\(\Sigma_{\theta,\gamma}^{b\sigma}=\Sigma_{\theta,\gamma}\)
for every \((b,\sigma)\) in the mixed stabilizer of the marked source and series \([s]\).
Thus, \(E_{\theta,\gamma}(z,z)=I\)
for every diagonal element \((z,z)\) acting trivially on \(\mathbf H\).
Whenever \(q\in Q\), \(E_{\xi,\beta}(q,q)=I\).
Set \(\Delta_0=(C\times C_0)\Delta I_K(\beta)\).
\(E_{\xi,\beta}|_{\Delta_0}
\simeq E^{\rm ord}_{\xi,\beta}\),
with \(E^{\rm ord}_{\xi,\beta}\) from
{\rm Proposition~\ref{spinb:local-projectives}}.
\end{proposition}
\begin{proof}
Fix \(\mathbf X\le\widetilde{\mathbf X}\) and \(\widetilde{\mathbf L}=\mathbf LZ(\widetilde{\mathbf X})\). Put \(B^\circ=\ker(\deg:B\to\langle F_r\rangle)\).
By \citeby[proof of Proposition~4.16, Steps~2--3]{FeitMS}, \(N_X(\mathbf L,\mathcal E(L,s))=L\), and \(b\in B^\circ\) has an algebraic lift \(K_b\in\operatorname{Int}(\widetilde{\mathbf L}^F)\). Thus \(B^\circ\) fixes the radical \(\mathbf U\) with Levi \(\mathbf L\).
For \((\mathbf C,\mathbf C_0)\), it also fixes \(\mathbf V=C_{\mathbf U}(Q)\), since it normalizes \(Q\). The group \(I_K(\beta)\) fixes \(\mathbf V\), with action \((ck,k)y=c(kyk^{-1})\), by Proposition~\ref{spinb:local-projectives}.
Use \(\mathbf W=\mathbf U\) or \(\mathbf V\), respectively. Both pairs satisfy \(C_{\mathbf H^*}(s)\le\mathbf J^*\).

For \(m=|B/B^\circ|>1\), take \(a\in B\) of degree \(f/m\), \(v=a^m\), and \(\varphi=\operatorname{Int}(u)F_r^{f/m}\) inducing \(a\). Then
\(\varphi^m=K_vF\), \(\varphi K_b=K_{aba^{-1}}\varphi\), and
\(K_v=\operatorname{Int}(uF_r^{f/m}(u)\cdots F_r^{(m-1)f/m}(u))\).
Choose these lifts on \(\mathbf X\) before restricting to \(\mathbf C\). For \(m=1\), put \(a=v=1\), \(\varphi=F\).
The cyclic-product construction and coordinate comparison of Section~\ref{spind:dual-transport} apply: their inputs are precisely these lift identities, the radical stability and the ambient inner-field actions just checked.
Explicitly, put
\(\tau(x_0,\ldots,x_{m-1})=(x_1,\ldots,x_{m-1},K_v(x_0))\),
\(\mathcal F=\tau^{-1}\operatorname{diag}(\varphi)\), and
\(\iota_H(x)=(x,\varphi x,\ldots,\varphi^{m-1}x)\).
This identifies \(H,J\) with the product fixed points. The induction variety \(\mathcal Y_0\) for \(\mathbf W^m,\mathcal F\) has \(\Delta\)-action
\((hb,b)y=\widehat hD(b)y\), where \(D(t)_j=K_{a^jta^{-j}}\) for \(t\in B^\circ\) and \(D(a)=\tau\).
In particular \(D(a)^m=D(v)\), and the base action is left and inverse right translation. If \(\mathbf H=\mathbf J\), use \(\mathbf W=1\) and the usual left--right bimodule.

Choose \(\ell_0\nmid r|H||J||B||s|\) and coefficients \(E=\overline\Q_{\ell_0}\). Let \(\mathcal H_0\) be the Euler character of \(\mathcal Y_0\).
Projection to coordinate \(0\) compares the radical \(\prod_j\varphi^j\mathbf W\) with the ordinary variety; changing it to \(\mathbf W^m\) is valid on the full \(s\)-series by \(C_{\mathbf H^*}(s)\le\mathbf J^*\), as in \citeby[proof of Lemma~4.19, Step~3]{FeitMS}.
Thus its coefficient at \(\theta\boxtimes\gamma^\vee\) is \(\epsilon_{\theta,\gamma}\in\{1,-1\}\). Define
\(\Xi_{\theta,\gamma}=\epsilon_{\theta,\gamma}\sum_i(-1)^i\operatorname{ch}(e_{\gamma^\vee}H_c^i(\mathcal Y_0,E))\).
Locally, \(K_{a^jka^{-j}}\) fixes \(\mathbf V,\varphi^j\mathbf V\) for \(k\in I_K(\beta)\), and \(\operatorname{pr}_0D(k)=K_k\operatorname{pr}_0\). The comparison is therefore \(\Delta_0\)-equivariant by \citeby[proof of Theorem~5.2]{SpinRuhDerived}. After the same sign normalization,
\(\Xi_{\xi,\beta}|_{\Delta_0}=\operatorname{tr}E^{\rm ord}_{\xi,\beta}\).

For a corrected mixed stabilizer element \((b,\sigma)\), the marked source and series give \(bBb^{-1}=B\), \(bB^\circ b^{-1}=B^\circ\), and trivial action on \(B/B^\circ\).
Take its ambient algebraic lift \(Z\) of nonnegative degree. With
\(h_j=a^jba^{-j}b^{-1}\in B^\circ\), set \(Z_j=K_{h_j}Z\).
The coordinate argument in Section~\ref{spind:dual-transport} gives
\(Z_j=\varphi^jZ\varphi^{-j}\) and the wrap relation
\(ZK_v^{-1}\varphi=K_v^{-1}\varphi Z_{m-1}\).
Hence \(Z_\bullet=(Z_j)_j\) intertwines the finite \(D(B)\)-actions, including the true relation at \(a^m\), and maps \(\mathbf W^m\) to \((Z\mathbf W)^m\).
Both radicals are stable under these actions. For every coprime power \(s^k\), their projected bimodules agree by \citeby[Lemma~3.1]{SpinRuhDerived} and Lemma~\ref{exc:e7-radical}, since
\(C_{\mathbf H^*}(s^k)=C_{\mathbf H^*}(s)\le\mathbf J^*\).
The unprojected trace is integral by \citeby[Proposition~3.3]{ExcDLTrace}; coefficient transport returns its projector because \((\gamma^b)^\sigma=\gamma\). Thus \(\Xi_{\theta,\gamma}^{b\sigma}=\Xi_{\theta,\gamma}\).
Proposition~\ref{exc:bridge} gives the claimed ordinary tensor extension, with its mixed invariance.

If \(K_z=1\), every conjugate coordinate action \(D(z)_j\) is trivial, so \(E_{\theta,\gamma}(z,z)=I\). In the local case this applies to \(q\in Q\), since \(a\) normalizes \(Q\) and \(\mathbf H=C_{\mathbf X}(Q)\).
Ambient centralizers have field degree zero, because \(F_r^i\notin\operatorname{Inndiag}(X)\) for \(0<i<f\); central scalars have trivial algebraic action.
Finally the displayed restriction to \(\Delta_0\) and the restriction compatibility in Proposition~\ref{exc:bridge} give
\(E_{\xi,\beta}|_{\Delta_0}\simeq E^{\rm ord}_{\xi,\beta}\).
\end{proof}

\begin{proposition}\label{spinb:large-clifford}
Choose the marked source \(\widehat L\)
of {\rm Proposition~\ref{spinb:two-euler}}.
Next, we choose \(\psi_0\in\Irr(K\mid\beta)\) and \(\psi=I_Q(\psi_0)\)
from {\rm Proposition~\ref{spinb:local-projectives}}.
Choose \(\widehat K,\widehat M\)
as inertia groups of \(\psi_0,\psi\).
Choose the common quotient \(T=\widehat K/K\simeq\widehat M/M\).
Fix any associated model \(\Pi_0:\widehat K\to\mathrm{GL}(V_0)\)
with factor \(\alpha:T\times T\to\overline\Q^{\times}\).
Choose \(\Pi:\widehat M\to\mathrm{GL}(V_\Pi)\),
with \(\operatorname{Tr}(\Pi|_M)=\psi\) and factor \(\alpha\).
Thus, \(\mu_a^{\Pi_0}(t)=\mu_a^\Pi(t)\)
for every \(a\) in the mixed stabilizer and \(t\in T\).
We fix \(z\in C_{\widehat K}(K)\cap C_{\widehat M}(M)\), and \(\Pi_0(z)=\lambda_z I\) and \(\Pi(z)=\lambda_z I\),
with \(\lambda_z\in\overline\Q^\times\).
Choose \(\zeta\in\Irr(Q)\), with
\(\beta|_Q=\beta(1)\zeta\) and \(\xi|_Q=\xi(1)\zeta\).
\end{proposition}
\begin{proof}
Take \(\mathcal P_\beta,\mathcal P_\xi\) from \(E_{\xi,\beta}\)
by Corollary~\ref{exc:projective}. Proposition~\ref{spinb:two-euler}
gives \(\mu_a^{\mathcal P_\beta}=\mu_a^{\mathcal P_\xi}\)
on \(U_\beta\) for \(a\) jointly stabilizing \((\beta,\xi)\).
Thus, by Lemma~\ref{spinb:inertiatransfer}, the common label \(\eta\)
gives matching stabilizers of \(\psi_0,\psi\) in the marked source.
Put \(B=(\widehat K)_\beta\).
By Clifford conjugacy for \(\psi_0|_{C_0}\) and \(\psi|_C\),
the marked stabilizers are \(\widehat K=KB\),
\(\widehat M=MB\).
\(B\cap K=I_K(\beta)\), and
\((CB)\cap M=CI_K(\beta)=I_M(\xi)\).
Thus, \(T\simeq B/I_K(\beta)\) in both cases.
Write \(E=E_{\xi,\beta}|_{(CB)\times_{B/C_0}B}\) on \(V_E\).

Given \(\Pi_0\), set \(V_{0,\beta}=e_\beta V_0\) and
\(U_\xi=(V_E\otimes V_{0,\beta})^{C_0}\), with action
\(t\mapsto E(1,t)\otimes\Pi_0(t)\) for \(t\in C_0\).
Since \(B\) fixes \(\beta\), apply Corollary~\ref{exc:projective}
on \(V_{0,\beta}\) by its tensor formula
\(\rho_\xi(x)=(E(x,b)\otimes\Pi_0(b))|_{U_\xi}\)
for \(x\in CB\) and \(b\in B\) with \(xC=bC\).
Thus, \(\rho_\xi(x)\) is independent of \(b\) and has factor
\(\alpha(xM,yM)\). By \(E|_{\Delta_0}\simeq E^{\rm ord}_{\xi,\beta}\),
the restriction of \(\rho_\xi\) to \(I_M(\xi)\) has label \(\eta\),
since \(V_\beta^\vee\) contracts with \(V_\beta\) and leaves the
multiplicity module of \(\Pi_0\).

Take \(\Pi=\operatorname{Ind}_{CB}^{\widehat M}\rho_\xi\)
in the twisted group algebra for \(\alpha\).
Since \(\widehat M=M(CB)\), left cosets are represented in \(M\),
and restriction to \(M\) is ordinary induction from \(I_M(\xi)\).
Thus, \(\operatorname{Tr}(\Pi|_M)=\psi\) by \citeby[Theorem~6.11]{IsaacsCT}.
For a normalized cochain \(u\) on \(T\), the algebra map
\(e_g^u\mapsto u(gM)e_g\) gives
\(\operatorname{Ind}_{CB}^{\widehat M}(u\rho_\xi)\simeq u\Pi\),
with the new factor \(\alpha^u(s,t)=u(s)u(t)u(st)^{-1}\alpha(s,t)\).
Consequently, a joint stabilizer element \(a\) with \(E^a\simeq E\) gives
\(\rho_\xi^a\simeq\mu_a\rho_\xi\) by the tensor construction,
where \(\mu_a=\mu_a^{\Pi_0}\) on \(T\).
Thus, \(\Pi^a\simeq\mu_a\Pi\), and uniqueness in
\citeby[Lemma~1.4]{NSV} gives \(\mu_a^\Pi=\mu_a^{\Pi_0}\).
Given \(a\) stabilizing the orbit, choose \(k\in K\) so that \(ak\) jointly stabilizes \((\beta,\xi)\).
By \citeby[Lemma~1.7(b)]{NSV}, the functions on \(T\) for \(a\) and \(ak\) coincide.
We fix \(z\in C_{\widehat K}(K)\cap C_{\widehat M}(M)\).
\(z\in B\) and \(E(z,z)=I\), and we choose \(\lambda_z\), with \(\Pi_0(z)=\lambda_z I\).
Thus, \(\rho_\xi(z)=\lambda_z I\).
\(zt=tz\) for coset representatives \(t\in M\), and \(\Pi(z)=\lambda_z I\).
\(Q\le Z(C)\cap Z(C_0)\)
and \(E(q,q)=I\) for \(q\in Q\).
Choose the linear character \(\zeta\in\Irr(Q)\) of \(V_\beta|_Q\), and \(\xi|_Q=\xi(1)\zeta\)
and \(\beta|_Q=\beta(1)\zeta\).\qedhere
\end{proof}

Write \(s=s_{p'}t\) with \(t=s_p\), and put
\(\mathbf H^*=C_{\mathbf X^*}(s)\) and
\(\mathbf L^*=C_{\mathbf X^*}(Z(\mathbf H^*)^\circ)\).
For the covering \(\pi:\operatorname{Sp}_{2n}\to\mathbf X^*\),
choose a lift \(\widetilde s\) and put
\(\widetilde{\mathbf H}=C_{\operatorname{Sp}_{2n}}(\widetilde s)\).
By \citeby[proof of Proposition~2.9]{BGKGenII},
\(\widetilde{\mathbf H}\simeq\prod_i\operatorname{Sp}(V_i)\times
\prod_j\operatorname{GL}(W_j)\). By \citeby[(2.2) and Corollary~2.9]{BonnafeQuasi},
\(\pi(\widetilde{\mathbf H})=(\mathbf H^*)^\circ\) and
\([\mathbf H^*:(\mathbf H^*)^\circ]\le2\).
If \(z\in\widetilde{\mathbf H}\) lifts an element of \(Z((\mathbf H^*)^\circ)\),
then \([z,\widetilde{\mathbf H}]\subseteq\ker\pi\).
Since \(\widetilde{\mathbf H}\) is connected, \([z,\widetilde{\mathbf H}]=1\).
Consequently, \(\pi(Z(\widetilde{\mathbf H}))
=Z((\mathbf H^*)^\circ)\), so its component group is a \(2\)-group.
Thus, \(t\in Z(\mathbf H^*)\) has odd order and lies in
\(\mathbf S=Z((\mathbf H^*)^\circ)^\circ\).
The component group acts on \(\mathbf S\) through an involution
\(\iota\), taking \(\iota=1\) in the connected case.
Since \(\iota(t)=t\), the norm map \(x\mapsto x\iota(x)\)
takes \(t^k\) to \(t\) when \(2k\equiv1\pmod{|t|}\).
Its image lies in \(Z(\mathbf H^*)^\circ\), so \(t\in Z(\mathbf L^*)\).
Consequently, \(C_{\mathbf L^*}(s_{p'})=C_{\mathbf L^*}(s)=\mathbf H^*\).
The dual character of \(t\in Z(\mathbf L^*)\) is
\(\vartheta_t:L\to\overline\Q^\times\).
Choose \(a=(b,\sigma)\) in the joint stabilizer
of the full Levi class \([s]_L\).
Then, we find \(t^a=t\) by the \(p\)-part of \(s\).
Thus, we find \(\vartheta_t^a=\vartheta_t\).
Let \(B_0\) be its inertia group and \(B_1=B_0\cap N(Q)\),
with \(B_0=LB_1\) and \(B_1\cap L=K\).
By \citeby[Corollary~1.2]{NSV}, take an associated projective representation \(T\) of \(B_0\)
for \(\vartheta_t\), and put \(T_1=T|_{B_1}\).
Thus, \(T,T_1\) have the same factor on \(T_t=B_0/L\simeq B_1/K\).
For \(a=(b,\sigma)\) in the joint stabilizer, \citeby[Lemma~1.4]{NSV}
gives \(T^a=u_aT\) on \(B_0\). Consequently, \(T_1^a=u_aT_1\)
under the quotient \(T_t\).
\(T_1(z)=T(z)\) on \(C_{B_1}(K)\cap C_{B_0}(L)\),
and \(T_1(q)=\vartheta_t(q)\) on \(Q\).
Thus, we choose the full series \(\mathcal E(L,s)=\vartheta_t\mathcal E(L,s_{p'})\)
with projector \(e_s\).
\subsection{Norm operators}
\label{spinb:norm-operators}
\begin{lemma}\label{spinb:twist-sign}
Let \(V,W\) be modules with splitting field \(F_*\) of characteristic \(0\).
On their joint stabilizer \(D\), suppose that the systems \(P_a,Q_a\) have coefficient action \(\sigma_a\) and common factor \(\alpha\), with \(P_1=I_V\) and \(Q_1=I_W\).
Let \(a,x\in D\) satisfy \(ax=xa\), \(x^2=1\) and \(\sigma_x=1\).
If \(P_x^2=I_V\) and \(Q_x^2=I_W\), then
\(P_aP_xP_a^{-1}=\epsilon_aP_x\) and \(Q_aQ_xQ_a^{-1}=\epsilon_aQ_x\), with
\(\epsilon_a=\alpha(a,x)\alpha(x,a)^{-1}\in\{1,-1\}\).
With \(b^2=\alpha(x,x)^{-1}\), we put \(P'_x=bP_x\) and \(Q'_x=bQ_x\) over \(F_*(b)\).
Then, the common sign is \(\sigma_a(b)b^{-1}\alpha(a,x)\alpha(x,a)^{-1}\) for any extension of \(\sigma_a\) to \(F_*(b)\).
Suppose that \(a\) permutes the paired factors of \(\mathcal T_V=\bigotimes_{i\in I}V_i\) and \(\mathcal T_W=\bigotimes_{i\in I}W_i\) by \(\pi\).
If \(P_{x,i},Q_{x,i}\) have common conjugation sign \(\epsilon_{a,i}\), both tensor signs equal \(\prod_{i\in I}\epsilon_{a,i}\).
\end{lemma}
\begin{proof}
Since \(ax=xa\), the factor set formula in
\citeby[Lemma~1.7(a)]{NSV} gives \(\kappa=\alpha(a,x)/\alpha(x,a)\)
in both systems. \(P_x^2=\alpha(x,x)I_V\) and \(Q_x^2=\alpha(x,x)I_W\).
Thus, \(\sigma_a(\alpha(x,x))=\kappa^2\alpha(x,x)\).
For \(b^2=\alpha(x,x)^{-1}\), this gives \(\sigma_a(b)=\pm\kappa^{-1}b\),
so \(bP_x,bQ_x\) have conjugation scalar
\(\sigma_a(b)b^{-1}\kappa\in\{1,-1\}\). If \(\alpha(x,x)=1\),
take \(b=1\) to obtain \(\kappa\in\{1,-1\}\).
Thus, after \(\pi\) permutes the factors, both signs are
\(\prod_{i\in I}\epsilon_{a,i}\).
\end{proof}

Choose the norm \(\nu:\widetilde{\mathbf X}=\operatorname{GSpin}_{2n+1}\to\mathbf G_m\)
of Lemma~\ref{spinb:norm} \citebyparen[\S24.i, p.~532]{MilneClifford}.
\(\ker\nu=\mathbf X\) and \(\nu(c)=c^2\) for scalars \(c\). By definition, the twist \(\lambda\circ\nu\) has value \(\lambda(\nu(a))\) at \(a\).
Set \(F=F_0^m\), with \(q=r^{km}\)
and \(F_0(c)=c^{r^k}\) on \(\mathbf G_m\).
Set \(\varphi=\operatorname{Int}(l)F_0\)
and \(\varphi^m=\operatorname{Int}(v)F\) from \citeby[Lemma~4.19]{FeitMS}.
Take either \((\mathbf H,\mathbf J)=(\widetilde{\mathbf X},\widetilde{\mathbf L})\)
or \((\mathbf H,\mathbf J)=(C_{\widetilde{\mathbf X}}(Q),C_{\widetilde{\mathbf L}}(Q))\).
Thus, we choose \(H=\mathbf H^F,J=\mathbf J^F\)
and the induction variety \(Y\) for the cyclic Frobenius \(\mathcal F\).
Since \(\nu(\mathbf U)=1\), applying \(\nu\) to the condition for \(Y\)
gives \(\mathcal F((\nu(y_j))_j)=(\nu(y_j))_j\) on \(\mathbf G_m^m\).
Thus, \(\nu(y_j)=\nu(y_0)^{r^{kj}}\) and \(\nu(y_0)^q=\nu(y_0)\).
With \(C=\F_q^\times\), put \(Y_c=\{y\in Y:\nu(y_0)=c\}\).
Thus, \(Y_c\) is open and closed in \(Y\).
Take \(E=\overline\Q_{\ell_0}\) with \(\ell_0\ne r\), and write
\(V_{Y,c}=\bigoplus_iH_c^i(Y_c,E)\), \(V_Y=\bigoplus_cV_{Y,c}\).
For \(\lambda\in\widehat C=\Irr(C)\), let
\(T_\lambda|_{V_{Y,c}}=\lambda(c)I\). Thus,
\(T_\lambda T_\mu=T_{\lambda\mu}\).
Let \(R\) denote the action of \(\Delta\)
of Proposition~\ref{spinb:two-euler} on \(V_Y\).
By its product-variety action, \(xY_c=Y_{u_x(c)}\), with
\(u_x(c)=d_xc^{r^{j_x}}\) and \(d_x=u_x(1)\).
In particular, \(d_{(g,h)}=\nu(g)/\nu(h)\) on \(H\times J\)
and \(u_a(c)=c^{r^k}\) for the marked field generator \(a\).
Thus, \(a^m=v\) in the source gives \(u_a^m=u_v\), also for even \(m\).

Choose the source stabilizer \(B_{\rm tw}\)
of the orbit \(\{\gamma(\lambda\circ\nu):\lambda\in\widehat C\}\).
We impose \(B_{\rm tw}\le N(Q)\) in the local case \(\mathbf H=C_{\widetilde{\mathbf X}}(Q)\).
Take its field kernel \(B_{\rm tw}^\circ\).
Choose a regular dual lift \(\widetilde s\)
and \(\pi^*:\widetilde{\mathbf X}^*\to\mathbf X^*\).
Since \(z_\lambda\in\ker\pi^*\), the central twist satisfies \(\pi^*(z_\lambda\widetilde s)=\pi^*(\widetilde s)=s\).
By Proposition~\ref{spinb:two-euler} and \(C_{\mathbf X^*}(s)\le\mathbf L^*\),
\(b\mathbf U b^{-1}=\mathbf U\) for \(b\in B_{\rm tw}^\circ\).
We construct the cyclic product \(Y\) for \(B_{\rm tw}\)
before the right projector \(e_{\rm orb}\).
Thus, we choose the fibre product \(\Delta\).
Put \(A=\{a_{z,\lambda}:c\mapsto z\lambda(c):z\in\mu_{q-1},\lambda\in\widehat C\}\).
Given \(x\in\Delta,a\in A\), we choose \(x\cdot a=a\circ u_x^{-1}\).
\(x\cdot a\in A\)
and \(a|_{V_{Y,c}}=a(c)I\).
Choose the semidirect product \(A\rtimes\Delta\)
on \(V_Y\).
Write \(\operatorname{Tr}_{\rm alt}\) for the alternating trace.
Thus, \(ax\) has contributions only from fibres \(Y_c\) fixed by \(x\):
\(\operatorname{Tr}_{\rm alt}(ax;Y)
=\sum_{u_x(c)=c}a(c)\operatorname{Tr}_{\rm alt}(x;Y_c)\).
On each such \(Y_c\), the automorphism \(x\) has finite order.
Thus, by \citeby[Proposition~3.3]{ExcDLTrace},
\(\operatorname{Tr}_{\rm alt}(x;Y_c)\in\mathbb Z\);
only \(a(c)\) is affected by \(\sigma\).
Choose an ordinary stabilizer element \(b\) of the marked source \(\mathbf J\).
\(b(Y_c)=Y_{u_b(c)}\).
\(\operatorname{Tr}_{\rm alt}(bxb^{-1};Y_{u_b(c)})
=\operatorname{Tr}_{\rm alt}(x;Y_c)\).

Choose the distinct right series \(\mathcal E'\in\widehat C\cdot\mathcal E(J,\widetilde s)\).
Put \(e_{\rm orb}=\sum_{\mathcal E'}e_{\mathcal E'}\).
Thus, \(T_\lambda e_{\rm orb}T_\lambda^{-1}=e_{\rm orb}\)
for \(\lambda\in\widehat C\).
Whenever \(c\in C\), \(e_{\rm orb}V_{Y,c}\subseteq V_{Y,c}\).
Since \(z_\lambda\) is central, \(C_{\mathbf H^*}(z_\lambda\widetilde s)
=C_{\mathbf H^*}(\widetilde s)\).
By \citeby[Corollary~6.5]{BDR}, we choose the incidence correspondence \(Z_{\rm inc}\)
for radicals \(\mathbf W,\mathbf W'\).
Then, we choose representatives \(g_i,g_{i+1}\) with \(g_{i+1}=u_i g_i v_i\) for products of unipotent elements \(u_i,v_i\).
As \(\nu(u_i)=\nu(v_i)=1\), the norm tuples
\(\boldsymbol\nu(g_i)=(\nu(g_{i,j}))_j\) are constant along \(Z_{\rm inc}\).
Thus, both projections have the same \(c=\nu(g_{0,0})\).
Thus, \(\mathcal C_{\mathbf W,\mathbf W'}T_\lambda
=T_\lambda\mathcal C_{\mathbf W,\mathbf W'}\). By \citeby[proof of Lemma~3.1]{SpinRuhDerived},
it also intertwines \(R(d)\) for
\(d\in N_\Delta(\mathbf W)\cap N_\Delta(\mathbf W')\).
In particular, \(d\) may lie in \(C_{\mathbf U}(Q)\subseteq\mathbf U\).

Put \(N=\mu_{q-1}\times(H\times J)\lhd A\rtimes\Delta\) and
\(\vartheta=\omega\boxtimes\theta\boxtimes\gamma^\vee\), where
\(\omega(z)=z\). The signed Lusztig induction pairs \(\theta,\gamma\),
so the alternating character has multiplicity \(\pm1\) at \(\vartheta\).
Let \(\Xi_\vartheta\) be its signed projection to the \(\vartheta\)-part
on \(I_{\theta,\gamma}=(A\rtimes\Delta)_\vartheta\).
By \hyperref[exc:virtualdet]{the determinant formula}, \(\Xi_\vartheta\)
gives \(\widehat E_{\theta,\gamma}\) extending \(\vartheta\).
For \(a=(b,\sigma)\) jointly stabilizing \((\theta,\gamma)\), put
\(a\cdot f=\sigma\circ f\circ u_b^{-1}\) on \(A\). Thus,
\(\vartheta^a=\vartheta\). The trace and radical comparison give
\(\Xi_\vartheta^a=\Xi_\vartheta\) and
\(\widehat E_{\theta,\gamma}^a\simeq\widehat E_{\theta,\gamma}\).
On the ordinary inertia product \(\Delta_{\theta,\gamma}\), restrict \(\widehat E_{\theta,\gamma}\)
and put \(T=\Delta_{\theta,\gamma}/(H\times J)\).
By Corollary~\ref{exc:projective}, \(\alpha_\theta=\alpha_\gamma\) and \(\mu_a^\theta=\mu_a^\gamma\) on \(T\).
If \(a\) returns \(\widehat C\cdot(\theta,\gamma)\), take \(\lambda_a\)
with \((\theta,\gamma)^{aT_{\lambda_a}}=(\theta,\gamma)\).
Thus, the same comparison at \(aT_{\lambda_a}\) gives
\(\mu_{aT_{\lambda_a}}^\theta=\mu_{aT_{\lambda_a}}^\gamma\).

Let \(\varepsilon\in\widehat C\) be quadratic and suppose that
\(\varepsilon\circ\nu\) satisfies \(\theta(\varepsilon\circ\nu)=\theta\)
and \(\gamma(\varepsilon\circ\nu)=\gamma\).
Thus, \(T_\varepsilon\in I_{\theta,\gamma}\) and \(T_\varepsilon^2=1\).
By \citeby[Corollary~1.6]{IsaacsCT}, each intertwiner for
\(\varepsilon\circ\nu\) is unique up to scalar.
Normalize \(Q_\varepsilon\) on \(V_\gamma\) by \(Q_\varepsilon^2=I\).
Then, \(\widehat E_{\theta,\gamma}(T_\varepsilon)
=P_\varepsilon\otimes Q_\varepsilon^\vee\), where
\(Q_\varepsilon^\vee(f)=f\circ Q_\varepsilon^{-1}\) and
\(P_\varepsilon^2=I\) by \(T_\varepsilon^2=1\).
Since \(u_b(c)=d_bc^{r^{j_b}}\) and \(r\) is odd,
\(\varepsilon\circ u_b^{-1}=\varepsilon(d_b)\varepsilon\).
The coefficient action fixes \(\varepsilon\), so in \(A\)
the stabilizing action takes \(T_\varepsilon\) to \(\varepsilon(d_b)T_\varepsilon\).
By the intertwiner for \(\widehat E_{\theta,\gamma}^a\simeq
\widehat E_{\theta,\gamma}\), the two normalized factor signs
satisfy \(\epsilon_a^\theta\epsilon_a^\gamma=\varepsilon(d_b)\).
In particular, a common diagonal stabilizer element with \(d_b=1\) gives
\(\epsilon_a^\theta=\epsilon_a^\gamma\).

\subsectionanchor{spinb:assembly}
\begin{proposition}\label{spinb:regularlevi-source}
We suppose that \(P\le L\), with factors \((D_i)_i\)
of {\rm Proposition~\ref{spinb:rationallevi}}.
Write \(f_i\)
of {\rm Section~\ref{sec:typeA}} on \(D_i,N_i=N_{D_i}(Q_i)\).
Write their rational labels \(s_i\)
and ordinary local labels \(\eta_i\).
Write the residual spin factor \(S\)
and its marked subgroup \(Q_S\).
We suppose that \(\Phi_S\) satisfies
{\rm \hyperref[eq:triple]{\(\succeq_c\)}} for \(S,N_S(Q_S)\).
Thus, we write a regular correspondence \(\widetilde\Phi_S\)
with full labels \((\widetilde s_S,\eta_S)\) on \(S,N_S(Q_S)\).
We suppose that \(J_S^2=(J'_S)^2=I\)
for the operators \(J_S,J'_S\).
We suppose that \(\epsilon_{a,S}^{\rm glo}=\epsilon_{a,S}^{\rm loc}\)
on the marked preimages \(\widehat S,N_{\widehat S}(Q_S)\).
By {\rm Lemma~\ref{spinb:twist-sign}}, \(\epsilon_{a,i}^{\rm glo}=\epsilon_{a,i}^{\rm loc}\) on matrix factors \(D_i\).
Write central twists \(\lambda_i,\lambda_i|_{\widehat N_i}\)
on \(\widehat D_i,\widehat N_i=N_{\widehat D_i}(Q_i)\).
Thus, \(\Phi_L:\mathcal E(L,s)_{p'}\xrightarrow{\sim}Y_s^L(K)\)
on the chosen factor series \((s_i)_i\).
Write marked actions \(\mathcal A_L\)
on the pairs \((D_i,N_i)\).
\(\Phi_L(\chi^a)=\Phi_L(\chi)^a\)
for \(a\in\mathcal A_L\HH\).
\(\alpha_\chi=\alpha_{\Phi_L(\chi)}\)
and \(\mu_a^\chi=\mu_a^{\Phi_L(\chi)}\) on the inertia quotient \(T_\chi\).
Thus, \(\lambda_z^\chi=\lambda_z^{\Phi_L(\chi)}\) on the common centralizer \(Z_\chi\).
We allow arbitrary \(f\ge1\).
\end{proposition}
\begin{proof}
By Proposition~\ref{spinb:rationallevi}, the geometric preimage \(\widehat D\) has a common involution \(z\), a map \(\pi:\widehat D\to\prod_iD_i\) with kernel \(\langle z\rangle\), and signs \(\delta_i\) with \(L=\ker\delta\), where \(\delta=\prod_i\delta_i\).
Put \(K=N_{\widehat D}(Q)\cap L\).
Since \(p\) is odd, \(\pi|_P\) identifies \(P\) with \(\prod_iP_i\).
If \(a_i\) is the largest order of an abelian subgroup of \(P_i\), every abelian \(B\le\prod_iP_i\) has \(|B|\le\prod_i|\operatorname{pr}_i(B)|\le\prod_i a_i\).
Uniqueness of the maximal abelian subgroup \(Q\) therefore gives \(\pi(Q)=\prod_iQ_i\), with each \(Q_i\) the unique maximal abelian subgroup of \(P_i\).
For \(g\in\widehat D\), Sylow conjugacy in the normal subgroup \(L\) gives \(l\in L\) with \(lg\in N_{\widehat D}(P)\le N_{\widehat D}(Q)\).
Hence \(\delta(N_{\widehat D}(Q))=\delta(\widehat D)\) and \([\widehat D:L]=[N_{\widehat D}(Q):K]\le2\).

For \(D_i=\operatorname{GL}_m(Q_0)\) or \(\operatorname{GU}_m(Q_0)\), put \(\epsilon=1\) or \(-1\), respectively, \(b=\operatorname{ord}_p(\epsilon Q_0)\), and \(v=\lfloor m/b\rfloor\).
The Sylow description in \cite[\S\S2,4]{WeirSylow} is \(P_i=A^v\rtimes V\), with \(A\in\Syl_p(T_b)\), \(|T_b|=Q_0^b-\epsilon^b\), and \(V\in\Syl_p(\mathfrak S_v)\).
Lemma~\ref{spinb:charbase} gives \(Q_i=A^v\).
For \(v>0\), each torus block \(W_j\) has dimension \(b\), and its nontrivial weights on \(Q_i\) have kernel \(\prod_{k\ne j}A_k\).
Thus a normalizer permutes these blocks and preserves their common fixed space of dimension \(m-bv\).
Using \(C_{G_b}(A)=T_b\), \(N_{G_b}(A)/T_b\cong C_b\) from \cite[Lemma~1.11]{VasilievSylowAU}, and the block permutations, one obtains \(N_{D_i}(Q_i)=D_{i,0}\times(N_{G_b}(A)\wr\mathfrak S_v)\).
This is the parent normalizer used in Section~\ref{sec:typeA}; for \(v=0\), it is \(D_i\) and the correspondence is the identity.

On the \(a\) geometric linear factors acting on \(U_j\oplus U_j^\vee\), write \(t_j=\det(g_j)\).
The spin cocharacter lattice \(\{(n_i)\in\mathbb Z^n:\sum_i n_i\in2\mathbb Z\}\), generated by \(e_i-e_j,e_i+e_j,2e_i\), gives the cover equation \(w^2=\prod_jt_j\), with \(z=(1,-1)\).
The simply connected factors \(\operatorname{SL}(U_j)\) lift isomorphically.
Choose the ordering so that \(F(t_0,\ldots,t_{a-1})=(t_{a-1}^{\epsilon q},t_0^q,\ldots,t_{a-2}^q)\).
For \(h\in\widehat D_i\), put \(t=\det\pi(h)\); then \(t_j=t^{q^j}\) and \(t^{Q_0-\epsilon}=1\).
In the linear case \(\delta_i(h)=w^{q-1}=t^{(Q_0-1)/2}\).
In the unitary case, write \(t=\beta/\beta^{Q_0}\); the spinor norm formula in \cite[Theorem and Remark~3.3]{NgoSpinorNorm} gives \(\delta_i(h)=\beta^{(Q_0^2-1)/2}=t^{(Q_0+1)/2}\).
Thus in both cases \(\delta_i(h)=t^{(Q_0-\epsilon)/2}\).

Take a faithful character \(\eta_i\) of the cyclic group \(w(\widehat D_i)\), and put \(\lambda_i=\eta_i\circ w\), so \(\lambda_i(z)=-1\).
Extend the factor correspondence by
\(f_i(\lambda_i^j(\theta_i\circ\pi))=(\lambda_i^j|_{\widehat N_i})(f_i(\theta_i)\circ\pi)\) for \(j=0,1\), where \(\widehat N_i=N_{\widehat D_i}(Q_i)\).
For a marked map \(a:i\mapsto j\), the ratio \(\lambda_i^a/\lambda_j\) is trivial on \(z\) and on the lifted derived factors; it therefore descends to a determinant character of \(D_j\).
The same holds for \(\lambda_i^\sigma/\lambda_i\), and the local ratios are their restrictions.
Consequently these sector changes preserve the factor comparisons from Lemma~\ref{uni:common-operators} in the unitary case and Propositions~\ref{lin:evenfactor}, \ref{lin:odd-d-parity}, \ref{lin:even-period-cochain} in the linear case.
Use their models before restriction to \(\operatorname{SL}\) or \(\operatorname{SU}\), with the inertia quotients and field cochains of Proposition~\ref{lin:genericfamilies}.

For the residual spin factor, Sylow conjugacy gives \(N_{\widehat S}(Q_S)/N_S(Q_S)\cong\widehat S/S\cong C_2\).
Apply \cite[Theorem~2.9]{NSV} to the given comparison on \(S,N_S(Q_S)\), taking the same \(\eta\in\Irr_{\alpha^{-1}}(T_S)\) on matched pairs.
For two constituents exchanged by the diagonal element, use \(J_{\rm res}=\operatorname{diag}(I,-I)\); its transport sign \(\epsilon_a\) records whether they are fixed or exchanged.
For a stable constituent, the two extensions differ by the nontrivial character \(\varepsilon_{\rm res}\) of \(\widehat S/S\).
The assumed matching signs and operators therefore give the required comparison on the residual preimages in both cases.

By Lemma~\ref{spinb:pullback}, write \(C^+=\ker\kappa\), \(J_L=\widehat D\times_{\{1,-1\}}C\), and \(J_K=N_{\widehat D}(Q)\times_{\{1,-1\}}C\).
For a regular character with central character \(\omega_C\) on \(C^+\), choose one extension \(\tau\in\Irr(C)\).
Every factor representative \((\Theta_i,\tau_i)\), with \(\tau_i|_{C^+}=\omega_C\), can be changed to one with scalar character \(\tau\) by \((\Theta_i,\tau_i)\sim(\Theta_i\delta_i,\tau_i\kappa)\).
The local change is identical because \(f_i\) commutes with \(\delta_i\).
The scalar product is \(\prod_i\tau(c_i)=\tau(\prod_i c_i)\), and \(l\in L\) is represented with \(\prod_i c_i=1\).
Changing the common choice to \(\tau\kappa\) tensors by \(\delta\), which is trivial on both \(L\) and \(K\); hence the descended maps are independent of this choice.

The multiplication map \(\prod_i\mathbf H_i\to\mathbf H\) has kernel \(\{(c_i):\prod_i c_i=1\}\cong\mathbb G_m^{t-1}\), so Lang's theorem gives surjectivity on fixed points.
Write \(\mu^*(\widetilde s)=(s_i)_i\).
Each \(\mathbf H_i\) has connected center, so its dual semisimple centralizers are connected and each geometric semisimple class has one rational class.
On a faithful preimage the twist is \(\lambda_i(h)\tau(c)\); it kills \((z,-1)\) since \(\tau(-1)=\lambda_i(z)\).
In the other sector take \(\lambda_i=1\).
These twists are trivial on the derived groups, so they descend through the corresponding torus quotients.
The odd scalar subgroup \(Z_o\) causes no restriction: squaring is an automorphism of \(Z_o\), so any \(\tau_o\in\Irr(Z_o)\) is the restriction of \(\xi\circ\nu\) for some \(\xi\in\Irr(\F_q^\times)\), where \(\nu(c)=c^2\).
Thus both regular labels acquire the same central dual twist \(z_{\tau,i}\).
For an active colour of length \(e\mid b\), the signed norm \(N_{b/e}:T_b\to T_e\) has multiplicity \(b/e\), and \(|\kappa|+(b/e)w_\lambda=|\lambda|\).
Hence the full eigenvalue multiplicities, including their \(p\)-parts, are preserved independently of the rotation and permutation labels \(k_i,\eta_i\).
Together with the full residual label \(\widetilde s_S\), this gives the same regular semisimple tuple on both sides; inflation from the quotient by \(Z_o\) and restriction to \(L\) give exactly the required series \(\mathcal E(L,s)\) and its marked local set.

For matched parents \(\Xi,\Xi'\), tensor the chosen models.
Their factors and transport functions on the joint inertia quotient are \(\alpha=\prod_i\alpha_i\) and \(\mu_a=\prod_i\mu_{a,i}\), so they agree.
If \(\delta\ne1\) and \(\Xi\delta=\Xi\), Section~\ref{spinb:levi} gives the branches \(V_\pm=\ker(\mathcal J\mp I)\), where \(\mathcal J=\bigotimes_iJ_i\).
Its transport sign is \(\prod_i\epsilon_{a,i}\), equal on both sides; therefore the branch stabilizers and their restricted factors and transport functions agree.
Otherwise restriction is irreducible by the cyclic-quotient formulas, and the degree is unchanged.
In the split case it is divided by \(2\), which preserves \(p'\)-degree since \(p\) is odd.
The factor bijections and the matched branches thus give the asserted bijection and its inverse.
Central scalars agree before descent, and \((z,-1)\) acts trivially in both models.
If \([h,c]\) centralizes the image of \([H,1]\), for \(H=L\) or \(K\), then \(([h,t],1)\in(\widehat D\times1)\cap\langle(z,-1)\rangle=1\) for every \(t\in H\).
Such an \(h\) already lies in the centralizer tested before the scalar quotient; both scalars are multiplied by the same \(\tau(c)\), so they remain equal.
Finally, the field relation \(\varphi^f(h,c)=(h,c)(z,-1)^u\), with \((-1)^u=\delta(h)\), is respected by the same descended models.\qedhere
\end{proof}

\subsectionanchor{spinb:involution-target}
Set \(D=\operatorname{SO}_{2n+1}(q)\)
and the quadratic character \(\eta_q:\F_q^\times\to\{1,-1\}\).
Given \(g\in\operatorname{GSpin}_{2n+1}(q)\), we choose \(\varepsilon(\pi(g))=\eta_q(\nu(g))\).
Then, by Subsection~\ref{spinb:norm-operators}, \(\nu(c)=c^2\) on the scalar kernel \(\ker\pi\).
Put \(S=\ker\varepsilon\).
Set \(Q_D=\pi(Q)\), with \(\pi|_Q:Q\xrightarrow{\sim}Q_D\).
Choose \(\pi_M:M=N_X(Q)\to N_S(Q_D)\),
with \(\ker\pi_M=\langle z\rangle\).
Inflation gives \(\Irr(S)\xrightarrow{\sim}\{\chi\in\Irr(X):\chi(z)=\chi(1)\}\).
We fix \(y\in\operatorname{Sp}_{2n}(q)\)
with eigenspaces \(V_+,V_-\) of dimensions \(2a,2b\).
\(a+b=n\).
Choose the ordered unipotent labels \((\rho_0,\rho_1)\)
on \(\operatorname{Sp}(V_+),\operatorname{Sp}(V_-)\).
Thus, \(\Theta_{a,\rho_0;b,\rho_1}\varepsilon
=\Theta_{b,\rho_1;a,\rho_0}\), with dual elements \(y,-y\).
Choose an irreducible restriction \(\Theta|_S\)
unless \((a,\rho_0)=(b,\rho_1)\).
Choose the order \((a,\rho_0;b,\rho_1)\) on the parent group \(D\).

\begin{proposition}\label{spinb:two-colours}
Put \(d=\operatorname{ord}_p(q)\), \(e=\operatorname{ord}_p(q^2)\)
and \(n=ew+h\), with \(0\le h<e\).
Choose \(a=eu+c_0,b=ev+c_1\), with \(0\le c_i<e\).
Since \(p\nmid\Theta(1)\), \(u+v=w\),
\(c_0+c_1=h\) and \(p\nmid\binom wu\).
We fix \(u\) trivial toral characters and \(v\) quadratic characters
on the blocks of \(T_A\).
Choose the residual cores \(\kappa_0,\kappa_1\)
and quotient labels \(\eta_0,\eta_1\).
Thus, we choose the labels \(\eta_0,\eta_1\nu_1\),
where \(\nu_i=\varepsilon_A|_{W_{j_i}}\) and \((j_0,j_1)=(u,v)\).
The parent restrictions \(\Psi|_{N_S(Q_D)}\)
have ordered-label action \((a,\rho_0;b,\rho_1)\mapsto(b,\rho_1;a,\rho_0)\).
Choose a field extension \(\widehat\Psi_A\) of the active parent \(\Psi_A\).
\(\widehat\Psi_A^\sigma=\widehat\Psi_A\)
for \(\sigma\in\operatorname{Stab}_{\HH}(\Psi_A)\).
\end{proposition}
\begin{proof}
Put \(A=v_p(q^{2e}-1)\)
and \(h_p(m)=A\lfloor m/e\rfloor+v_p(\lfloor m/e\rfloor!)\), and \(v_p(|\operatorname{Sp}_{2m}(q)|)=h_p(m)\).
Thus, compare \(h_p(n),h_p(a),h_p(b)\).
When \(c_0+c_1\ge e\), \(h_p(n)-h_p(a)-h_p(b)\ge A\).
When \(c_0+c_1<e\), \(h_p(n)-h_p(a)-h_p(b)=v_p\binom wu\).
Since \(p\nmid\Theta(1)\), \(u+v=w\)
and \(c_0+c_1=h\).
Choose a symbol \(\Lambda_i=(A_i,B_i)\) for \(\rho_i\).
Take its \(e\)-hook core \(\kappa_i\) when \(d\) is odd.
Take its \(e\)-cohook core \(\kappa_i\) when \(d\) is even.
Take residue rows \((A_{i,t},B_{i,t})\)
for \(t\in\mathbb Z/e\mathbb Z\).
Choose the row order \((A_{i,t},B_{i,t})\mapsto(B_{i,t},A_{i,t})\)
after a vertical cohook step \(x\mapsto x-e\).
Thus, we choose the quotient \(\boldsymbol\lambda_i=(\lambda_{i,t})_{0\le t<2e}\).
Take its character \(\eta_i\) of \(W_{j_i}=C_{2e}\wr\mathfrak S_{j_i}\),
with \((j_0,j_1)=(u,v)\).
A runner hook \(t\) contributes valuation \(A+v_p(t)\)
to the degree denominator of \(\rho_i\).
Meanwhile, the numerator has valuation \(Aj_i+v_p(j_i!)\).
By Lemma~\ref{spinb:cohook-degree}, \(p\nmid\rho_i(1)\) exactly when \(\operatorname{rk}(\kappa_i)=c_i\)
and \(p\nmid\eta_i(1)\).
We keep the rows \(A_{i,t},B_{i,t}\) separate in the hook case \(d\) odd.
Thus, we reconstruct \(\Lambda_i\) from \(\kappa_i,\boldsymbol\lambda_i\).
Choose the original labels \(\rho_0,\rho_1\)
from \((\kappa_0,\eta_0),(\kappa_1,\eta_1)\).

Take the blocks \((W_l)_{l=1}^w\)
in the inclusion of Section~\ref{spinb:torus} for \(Q_D\).
Thus, \(D_A=T_A\rtimes W_w\) after the quotient by \(\langle z\rangle\).
Choose the lifts \(R_t,T_t(x),L(\pi_l)\)
for the coordinates \(t\) and cycle \(\pi_l\).
\(\nu(T_t(x))=x\), and we put \(E_l=\prod_{t\in l}T_t(-1)\)
and take the first coordinate \(t_l\in l\).
Thus, we choose \(\widehat k_l=E_l^h(\prod_{t\in l}R_t)L(\pi_l)\)
when \(d=e\) is odd.
Choose \(\widehat k_l=T_{t_l}((-1)^{h+e-1})R_{t_l}L(\pi_l)\)
when \(d=2e\), and we choose the injection \(j\) into the centralizer, with \(\nu(j(x))=(-1)^{h s(x)}\nu(x)\).
Choose the parity \(s(x)\in\mathbb Z/2\mathbb Z\)
of coordinate sign changes in \(x\).
Choose the orthogonal image \(k_l=\pi(\widehat k_l)\).
Let \(\Pi_l\) permute adjacent blocks \(W_l,W_{l+1}\).
Thus, \(k_l^{2e}=1\)
and \(\Pi_l k_j\Pi_l^{-1}=k_{(l,l+1)(j)}\).
\([k_l,k_j]=1\) for \(l\ne j\), since \(\pi(z)=1\).
With \(\varepsilon_A=\varepsilon|_{D_A}\), we set \(\epsilon_q=\eta_q(-1)\).
\(\varepsilon_A|_{T_A}\)
is the product of quadratic characters \(\vartheta_l\) on the blocks \(W_l\).
\((\varepsilon_A(k_l),\varepsilon_A(\Pi_l))=(1,\epsilon_q)\)
when \(d=e\) is odd.
When \(d=2e\), \((\varepsilon_A(k_l),\varepsilon_A(\Pi_l))=((-1)^{w-1},-\epsilon_q^e)\).
Since \(\nu(\widehat k_l)=1\) in the split case \(d=e\),
\(\varepsilon_A(k_l)=1\).
\(\det(\Pi_l)=(-1)^e=-1\)
when \(d=e\) is odd, and \(\varepsilon_A(\Pi_l)=\epsilon_q\).
Choose the block product \(v_A=a_1\cdots a_w\)
in the nonsplit Frobenius \(F=\operatorname{Int}(v_A)F_q\).
Whenever \(j\ne l\), \([a_j,\widehat k_l]=z\).
We obtain \(F(\widehat k_l)\widehat k_l^{-1}=z^{w-1}\).
Thus, \(\widehat\Pi_l v_A\widehat\Pi_l^{-1}=zv_A\)
and \(F(\widehat\Pi_l)\widehat\Pi_l^{-1}=z\).
\(\nu(\widehat k_l)=1\)
and \(\nu(\widehat\Pi_l)=(-1)^e\).
Choose a raw lift \(h\in\mathbf{Spin}\), with \(F(h)=zh\).
Choose \(c\in\overline\F_q^\times\), with \(c^{q-1}=-1\).
Thus, \(F(ch)=ch\) and \(\eta_q(c^2)=-1\).
Choose the nonsplit values \((-1)^{w-1},-\epsilon_q^e\)
for \(\varepsilon_A(k_l),\varepsilon_A(\Pi_l)\).

We fix \(\theta_A\in\Irr(T_A)\), trivial on the first \(u\) blocks, and we choose \(\theta_A|_{T_l}=\vartheta_l\) on the last \(v\) blocks.
Choose \(\widetilde\theta_A(tw)=\theta_A(t)\)
for \(t\in T_A,w\in W_u\times W_v\).
With \(\nu_0=\varepsilon_A|_{W_u}\), set \(\nu_1=\varepsilon_A|_{W_v}\).
Then, we put \(\Psi_A=\operatorname{Ind}_{T_A\rtimes(W_u\times W_v)}^{D_A}
(\widetilde\theta_A\otimes(\eta_0\boxtimes\eta_1\nu_1))\).
By Clifford theory \citebyparen{Clifford1937}, \(\Psi_A(1)=\binom wu\eta_0(1)\eta_1(1)\).
\(\theta_A\varepsilon_A|_{T_A}\)
has quadratic values on the first \(u\) blocks.
Whenever \(t\in T_l,\ u<l\le w\), \((\theta_A\varepsilon_A)(t)=1\).
Thus, choose the labels \(\eta_0\nu_0,\eta_1\)
before the block permutation \((u,v)\mapsto(v,u)\).
Set \(D_R=\operatorname{SO}_{2h+1}(q)\)
and its parent \(\Xi_R\) with ordered cores \((\kappa_0,\kappa_1)\).
Set \(\varepsilon_R=\varepsilon|_{D_R}\).
On \(D_A\times D_R\), we set \(\Psi=\Psi_A\boxtimes\Xi_R\).
We restrict \(\Psi\) to \(N_S(Q_D)=\ker(\varepsilon_A\varepsilon_R)\).
Choose the residual twist \((\kappa_0,\kappa_1)\mapsto(\kappa_1,\kappa_0)\).
Then, \(\Psi\varepsilon=\Psi\) if and only if
\(u=v,\ \eta_0=\eta_1,\ \kappa_0=\kappa_1\).
By reconstruction \((\kappa_i,\eta_i)\mapsto\rho_i\), \((a,\rho_0)=(b,\rho_1)\).
Thus, we choose one irreducible restriction \(\Psi|_{N_S(Q_D)}\)
for each unequal unordered pair \(\{(a,\rho_0),(b,\rho_1)\}\).
Choose two distinct constituents \(\psi_+,\psi_-\),
each with multiplicity \(1\), for \((a,\rho_0)=(b,\rho_1)\).
By Proposition~\ref{spinb:rational-packets}, we choose \(Y_s^X(M)\)
from \((\kappa_i,\eta_i,\pm)\), with inflation along \(\pi_M\).

Choose the source matrices of \(W_j\) over \(\Q(\mu_{2e})\).
The model combines tensor induction from \(C_{2e}\)
and rational Specht modules \(S^\lambda\).
Since \(2e\mid p-1\), \(\sigma|_{\Q(\mu_{2e})}=1\)
for \(\sigma\in\HH\).
\(\theta_A(t),\nu_i(w)\in\{1,-1\}\).
Choose the field carry \(z_{\rm car}=\prod_lk_l^{e+1}\)
when \(d=e\) is odd.
Choose \(z_{\rm car}=\prod_lk_l\) when \(d=2e\).
\(z_{\rm car}\in Z(W_w)\cap(W_u\times W_v)\), and \(\theta_A^{z_{\rm car}}=\theta_A\).
Thus, \(R_{\Psi_A}(z_{\rm car})=\zeta_{\rm car}I\),
with \(\zeta_{\rm car}\in\mu_d\).
Take coset representatives \(t_i\) given by block permutations \(t_i\in W_w\).
\(t_i^{-1}z_{\rm car}t_i=z_{\rm car}\)
on every source summand \(V_i\).
Consider the field action \(F_r\)
on the toral signs \(\theta_A(t)\) and complement matrices \(R_{W_j}(w)\).
\(\theta_A(t^r)=\theta_A(t)\)
and \(R_{W_j}(F_r(w))=R_{W_j}(w)\), and we take \(P_F^f=R_{\Psi_A}(z_{\rm car})\), with \(q=r^f\).
Thus, set \(D_r=\operatorname{ord}_p(r)\)
and \(D_r/\gcd(D_r,f)=d\).
\(\{\alpha^f:\alpha\in\mu_{D_r}\}=\mu_d\)
and \(D_r\mid p-1\), and we choose \(\alpha_{\rm car}\in\mu_{D_r}\), with \(\alpha_{\rm car}^f=\zeta_{\rm car}\).
Consequently, \(\sigma(\alpha_{\rm car})/\alpha_{\rm car}=1\)
and \(\widehat\Psi_A^\sigma=\widehat\Psi_A\).\qedhere
\end{proof}

Choose \((a,\rho_0)=(b,\rho_1)\), with \(u=v\).
Choose an involution \(g\in W_{2u}\)
with \(g\{1,\ldots,u\}=\{u+1,\ldots,2u\}\).
Choose the operator \(J\)
on the induced space \(V_{\Psi_A}\).
Choose the coset permutation \(tH\mapsto tgH\)
for \(H=W_u\times W_u\).
Choose the tensor flip \(v_0\otimes v_1\mapsto v_1\otimes v_0\)
and the coset multiplier \(\varepsilon_A(t)\).
Thus, we find \(J^2=\varepsilon_A(g)I\).
\(\varepsilon_A(g)=\epsilon_q^u\)
when \(d=e\) is odd.
When \(d=2e\), \(\varepsilon_A(g)=(-\epsilon_q^e)^u\).
We fix \(a_A\in\mu_4\), with \(a_A^2=\varepsilon_A(g)\).
Put \(J_A=a_A^{-1}J\), with \(J_A^2=I\).
Whenever \(\sigma\in\HH\), \(J^\sigma=J\).
We fix \(c_\sigma\), with \(\sigma(\zeta_r)=\zeta_r^{c_\sigma}\).
Thus, we find \(\sigma(a_A)/a_A=\eta_q(c_\sigma)^{eu}\).
If \(d=e\) is odd, \((q/p)=1\).
If \(d=2e\) and \(e\) is odd, \((q/p)=(-1)^{(p-1)/2}\).
By quadratic reciprocity for \((p/r),(r/p)\),
we choose the ratio \(\sigma(a_A)/a_A\)
for the \(p\)-power action on \(a_A\).
Its powers cover every \(\sigma\in\HH\).
If \(e\) is even, \(4\mid p-1\).
Thus, \(\sigma(a_A)=a_A\)
and \(\eta_q(c_\sigma)^{eu}=1\).
The residual ranks satisfy \(c_0=c_1\) and \(a-c_0=eu\).
Choose the residual exchange ratio \(\eta_q(c_\sigma)^{c_0}\).
Then, by Lemma~\ref{spinb:orthogonal-source}, \(\eta_q(c_\sigma)^{eu}\eta_q(c_\sigma)^{c_0}=\eta_q(c_\sigma)^a\).
If \(c_0=0\), the residual operator is \(J_R=I\).
\(\sigma(J_R)=J_R\) and residual ratio \(1\).

\begin{lemma}\label{spinb:restrict-field-ratio}
We fix \(X,D\lhd B\), with \(X\le D\) and \([D:X]=2\).
Choose \(A\lhd B\), with \(B=DA\) and \(D\cap A=X\).
Choose \(\Theta\in\Irr(D)\)
and an extension \(\widehat\Theta\in\Irr(B)\).
We suppose that \(\Theta|_X=\sum_i\chi_i\)
with distinct \(A\)-invariant characters \(\chi_i\in\Irr(X)\).
Choose the unique constituent \(\widehat\chi_i\in\Irr(A\mid\chi_i)\)
of \(\widehat\Theta|_A\), with \(\widehat\chi_i|_X=\chi_i\).
Thus, we choose a mixed operation \(t\) fixing \(X,D,A,B\).
We suppose that \(\widehat\Theta^t=\widehat\Theta\lambda_t\),
with \(\lambda_t\in\Irr(B/D)\).
Put \(\chi_i^t=\chi_{i^t}\).
\(\widehat\chi_i^t=\widehat\chi_{i^t}\lambda_t|_A\).
The \(A\)-invariance of the constituents is automatic when \(A/X\)
has odd order.
\end{lemma}
\begin{proof}
The quotient \(A/X\) acts trivially on the at most two
constituents if its order is odd.
For a model \(R\) of \(\widehat\Theta\), the isotypic spaces
\(V_i=e_{\chi_i}V\) are \(A\)-stable and have dimension
\(\chi_i(1)\), by the multiplicity-free restriction.
Thus \(R|_{A,V_i}\) affords the unique constituent
\(\widehat\chi_i\) above \(\chi_i\), and extends it.
Restricting \(\widehat\Theta^t=\widehat\Theta\lambda_t\)
to \(A\) and selecting the \(\chi_{i^t}\)-isotypic part gives
\(\widehat\chi_i^t=\widehat\chi_{i^t}\lambda_t|_A\), since
\(\lambda_t|_X=1\).
\end{proof}

Set \(D=\operatorname{SO}_{2n+1}(q)\), \(X=S\)
and \(B=D\rtimes\langle F_r\rangle\).
Set \(A=S\rtimes\langle F_r\rangle\).
Then, by Lemma~\ref{spinb:restrict-field-ratio}, we choose extensions \(\widehat\chi_i\).
Put \(B_Q=N_B(Q_D)\), \(A_Q=A\cap B_Q\)
and \(D_Q=N_D(Q_D)\).
Put \(S_Q=N_S(Q_D)\).
Consequently, by Sylow conjugacy, \(B_Q/D_Q\simeq B/D\)
and \(A_Q/S_Q\simeq A/S\).
Suppose \(f\) is even. Then, \(\eta_q(c_\sigma)=1\)
for \(c_\sigma\in\F_r^\times\).
\(\eta_q(c_\sigma)^a=1\), so \(\chi_i^\sigma=\chi_i\).
\(P_FJ_A=J_AP_F\)
on the active space \(V_{\Psi_A}\).
Choose the global field action \(\chi_i^{F_r}=\chi_i\)
and the corresponding local branches \(\psi_i^{F_r}=\psi_i\).
Choose the single irreducible restriction \(\Theta|_S\)
when \((a,\rho_0)\ne(b,\rho_1)\).
Thus, \(\widehat\chi_i^t=\widehat\chi_{i^t}(\lambda_t|_A)\)
for the full parent ratio \(\lambda_t\), including \(\lambda_t\ne1\).
The active parent ratio is \(1\) by Proposition~\ref{spinb:two-colours}.
The residual ratio is \(\sigma(\alpha_{k,l})/\alpha_{k,l}\)
from Lemma~\ref{spinb:orthogonal-source}.
If \(2\nmid d\), both ordinary supports are \((k,l)\).
By \citeby[Lemma~8.2]{RSST}, we choose one root \(\alpha_{k,l}\)
for the two supports \((k,l)\).
If \(d\) is even, \(v_2(\operatorname{ord}_p(r))=v_2(f)+v_2(d)\).
Thus, \(2f_2\mid p-1\).
Whenever \(\sigma\in\HH\), \(\sigma(\alpha_{k,l})=\alpha_{k,l}\).
Consider residual ordinary supports \((k',l')\)
that may differ from \((k,l)\) after \(e\)-cohooks.
\(\sigma(\alpha_{k',l'})=\alpha_{k',l'}\)
on the residual source \((k',l')\).
Choose \(D,S,\varepsilon,D_A=T_A\rtimes W_w\)
from Proposition~\ref{spinb:two-colours}.
Choose the centralizer \(C^\circ_{\operatorname{Sp}_{2n}}(y)^F
\simeq\operatorname{Sp}_{2a}(q)^2\times\operatorname{GL}_b(q)\).
Take its unipotent labels \((\rho_0,\rho_1,\lambda)\).
We order the eigenspaces \(V_+,V_-\) of \(y\) for \(1,-1\).
Take \(\iota\in\F_q^\times\), with \(\iota^2=-1\), and order \(V_\iota,V_{-\iota}\).
Thus, we choose the graph map \(\gamma_{\rm gr}(g)=(g^{-1})^{\mathsf T}\)
when \(\iota\) is replaced by \(-\iota\).
\(\chi_\lambda^{\gamma_{\rm gr}}=\chi_\lambda\)
for the unipotent character \(\chi_\lambda\) of \(\operatorname{GL}_b(q)\).

\begin{proposition}\label{spinb:quartic-linear}
Suppose \(q=r^f\equiv1\pmod4\) and \(d=\operatorname{ord}_p(q)=e\) is odd. Write
\(n=2a+b=ew+h\), \(a=eu+c\), \(b=ev+s_0\), with \(0\le h,c,s_0<e\).
If \(p\nmid\chi(1)\) in the series of \(y\), then \(2c+s_0=h\) and \(w=2u+v\).
For ordered labels \(\eta_0,\eta_1\in\Irr(W_u)\) and \(\zeta\in\Irr(C_e\wr\mathfrak S_v)\), the active parent has degree
\(\Psi_A(1)=2^v w!\eta_0(1)\eta_1(1)\zeta(1)/(u!^2v!)\).
Twisting by \(\varepsilon_A\) exchanges \(\eta_0,\eta_1\).
If \(\eta_0=\eta_1\), its self-twist operator can be normalized by \(J_A^2=1\) and
\(U_\sigma J_A^\sigma U_\sigma^{-1}=J_A\).
The full field extension \(\widehat\Psi_A\) is fixed by \(\operatorname{Stab}_{\HH}(\Psi_A)\).
With residual operators \(J_R,\Phi_R\), the full parent uses
\(J=J_A\otimes J_R\) and \(\Phi=\Phi_A\otimes\Phi_R\).
\end{proposition}
\begin{proof}
Put \(A=v_p(q^e-1)=v_p(q^{2e}-1)\). Proposition~\ref{spinb:two-colours} and \(v_p(q^{et}-1)=A+v_p(t)\) give valuations
\(Aw+v_p(w!)\), \(Au+v_p(u!)\), and \(Av+v_p(v!)\) for the ambient symplectic group, each \(\operatorname{Sp}_{2a}(q)\)-factor, and \(\operatorname{GL}_b(q)\), respectively.
The semisimple index therefore has valuation
\(A(w-2u-v)+v_p(w!/(u!^2v!))\).
Here \(w\ge2u+v\), so both terms are nonnegative. Its vanishing gives \(w=2u+v\), \(2c+s_0=h\), and \(p\nmid w!/(u!^2v!)\).
Take ordered \(e\)-hook cores \(\kappa_0,\kappa_1,\kappa_2\) of ranks \(c,c,s_0\) and their quotient labels \(\eta_0,\eta_1,\zeta\). Core/quotient reconstruction recovers \(\rho_0,\rho_1,\lambda\), also at weight \(0\).

On the cyclic tori \(T_l\) of order \(q^e-1\), choose quadratic \(\vartheta\) and quartic \(\tau\) with \(\tau^2=\vartheta\). Let \(\theta_A\) have colours \(1,\vartheta,\tau\) on \(u,u,v\) blocks.
The rotations \(k_l\) of Proposition~\ref{spinb:two-colours} invert \(\tau\); \(k_l^2\) generates its stabilizing \(C_e\).
Thus
\(I=I_{W_w}(\theta_A)=W_u\times W_u\times(C_e\wr\mathfrak S_v)\).
Let \(\widetilde\theta_A\) extend \(\theta_A\) trivially on \(I\). With \(\nu_1=\varepsilon_A|_{W_u}\) on the second factor, put
\(\Psi_A=\operatorname{Ind}_{T_A\rtimes I}^{D_A}(\widetilde\theta_A(\eta_0\boxtimes\eta_1\nu_1\boxtimes\zeta))\).
Let \(R=R_{\Psi_A}\) be this induced model. Clifford theory gives all parents above \(\theta_A^{W_w}\), and
\([W_w:I]=2^v w!/(u!^2v!)\) gives their degrees.

Let \(g\) exchange the two sets of \(u\) blocks and put \(h_4=\prod_{l\text{ quartic}}k_l^e\). They are commuting involutions, \(h_4\) centralizes \(I\), and \(\tau^{h_4}=\tau^{-1}\).
Hence \((\theta_A\varepsilon_A)^{gh_4}=\theta_A\), giving the stated exchange of \(\eta_0,\eta_1\).
The residual parent \(\Psi_R\) has ordered cores \((\kappa_0,\kappa_1,\kappa_2)\); its twist exchanges \(\kappa_0,\kappa_1\) and fixes \(\kappa_2\). Thus the full parent is self-twisted precisely when \(\rho_0=\rho_1\).
Since \(q\equiv1\pmod4\), Proposition~\ref{spinb:two-colours} gives
\(\varepsilon_A(k_l)=\varepsilon_A(\Pi_l)=\varepsilon_A(gh_4)=1\).
For \(\eta_0=\eta_1\), define \(J_A\) on the induced model by right coset translation \(tI\mapsto tgh_4I\), the rational flip of the two tensor factors, and multiplier \(\varepsilon_A(t)\). Then
\(J_AR(x)J_A^{-1}=\varepsilon_A(x)R(x)\) and \(J_A^2=\varepsilon_A(gh_4)I=I\).
Let \(U_4\) be right coset translation by \(h_4\). Quotient matrices may be chosen over \(\Q(\mu_{2e})\), which \(\HH\) fixes because \(2e\mid p-1\).
Thus coefficient transport is \(U_\sigma=I\) or \(U_4\) according as \(\sigma\) fixes or inverts \(\tau\). Since \(U_4J_A=J_AU_4\) and the flip is rational, \(U_\sigma J_A^\sigma U_\sigma^{-1}=J_A\). On the full tensor product the remaining sign is exactly \(\epsilon_{\sigma,R}\).

For the field relation, put \(v_A=\prod_lk_l^{e+1}\in Z(W_w)\cap I\). It has order dividing \(e\), so \(R_{\Psi_A}(v_A)=\gamma I\) with \(\gamma\in\mu_e\), on every induced coset.
Set \(U_F=I\) for \(r\equiv1\pmod4\), and \(U_F=U_4\) otherwise. In the latter case \(f\) is even; hence \(U_F^f=I\) in both cases.
For \(D_r=\operatorname{ord}_p(r)\), choose \(\alpha\in\mu_{D_r}\) with \(\alpha^f=\gamma^{-1}\), using \(D_r/\gcd(D_r,f)=e\).
Then \(\Phi_A=\alpha U_F\) satisfies the source relation
\(\Phi_A^f=R_{\Psi_A}(v_A^{-1})\).
Since \(D_r\mid p-1\), coefficients fix \(\alpha\); also \(U_\sigma\) commutes with \(U_F\). Therefore \(U_\sigma\Phi_A^\sigma U_\sigma^{-1}=\Phi_A\), proving the assertion about \(\widehat\Psi_A\).
Tensor with \(\Phi_R\). For \(v=0\), use \(h_4=1\) and \(U_4=I\).
\end{proof}

\begin{proposition}\label{spinb:regular-base}
We suppose that \(q\equiv1\pmod4\)
and take nonidentity quasi-isolated \(s\in X^*\).
Write the bijection \(\Omega_s:\mathcal E(X,s)_{p'}\xrightarrow{\sim}Y_s^X(M)\).
Put \(R=\widetilde X/Z_o\) and \(M_R=\widetilde M/Z_o\).
Write its regular lift
\(\widetilde\Omega_s:\Irr_{p'}(R\mid\mathcal E(X,s))
\xrightarrow{\sim}\Irr_{p'}(M_R\mid Y_s^X(M))\) and write full rational labels \([\widetilde s]\)
on \((\Theta,\widetilde\Omega_s(\Theta))\), with \(\pi^*(\widetilde s)=s\).
Thus, \(\widetilde\Omega_s(\Theta\lambda)
=\widetilde\Omega_s(\Theta)(\lambda|_{M_R})\)
for norm characters \(\lambda\in\Irr(R/X)\).
\(\alpha_\Theta=\alpha_{\widetilde\Omega_s(\Theta)}\)
and \(\mu_t^\Theta=\mu_t^{\widetilde\Omega_s(\Theta)}\)
on the marked inertia quotient \(T_\Theta\).
\end{proposition}
\begin{proof}
Put \(d=\operatorname{ord}_p(q)\),
\(e=\operatorname{ord}_p(q^2)\), and \(n=ew+h\), with \(0\le h<e\).
By \citeby[Lemma~6.12]{FeitMS}, a dual lift \(y\) has eigenvalues
in \(\{1,-1,\iota,-\iota\}\), where \(\iota^2=-1\) in \(\F_q\).
For the sector trivial on \(z\), use the ordered cores and quotient
labels of Propositions~\ref{spinb:two-colours} and~\ref{spinb:quartic-linear}.
On negative blocks the quartic partition stays in the residue.
In the faithful sector \(F(y)=-y\), a positive block is impossible:
its odd length would give \(\lambda=-\lambda\).
For negative blocks, \(1,-1\) occur when \(e\) is even and
\(\iota,-\iota\) when \(e\) is odd.
Thus the faithful degree domains are those of
Proposition~\ref{spinb:odd-unitary-phases} and
Lemma~\ref{spinb:cohook-degree}.
Their core--quotient inverses, including all branch labels, give
\(\Omega_s\). Section~\ref{spinb:transport} identifies its image
with \(Y_s^X(M)\) for the ambient rational class \([s]\);
the constituents on \(C_X(Q)\) are trivial on \(Q\), since
\(p\nmid|s|\).

First consider the sector trivial on \(z\).
For cuspidal supports \((k,l)\), Lemma~\ref{spinb:orthogonal-source}
gives the full parent field ratio
\(\gamma_{k,l}(\sigma)=\sigma(\alpha_{k,l})/\alpha_{k,l}\),
where \(\alpha_{k,l}^f=\xi_{k,l}^{-1}\) and
\(\alpha_{k,l}\in\mu_{2f_2}\).
If \(d\) is odd, ordinary hooks preserve \((k,l)\), so choose
the same root globally and on the residue.
If \(d\) is even, \(2f_2\mid p-1\), so \(\HH\) fixes both
roots even when the supports differ.
The active field ratio is \(1\) by
Propositions~\ref{spinb:two-colours} and~\ref{spinb:quartic-linear}.
For mixed linear parents at even \(f\), use the doubled
\(I_+\oplus I_-\) model of Lemma~\ref{spinb:orthogonal-source};
it has the residual field ratio for every two-core of the partition.
Consequently, the full global and local parent ratios agree.

For equal symplectic labels of rank \(a\), put
\(b=|\lambda|\), \(K_t=|\operatorname{core}_2(\lambda)|\), and
\(g_\sigma=\eta_q(c_\sigma)\), where
\(\sigma(\zeta_r)=\zeta_r^{c_\sigma}\).
Take \(b=K_t=0\) in the involution case.
The global exchange sign from Lemma~\ref{spinb:orthogonal-source}
is \(g_\sigma^{a+(b+K_t)/2}\).
For odd \(d\), the quadratic Gauss sum satisfies \(G_q^2=q\),
since \(q\equiv1\pmod4\), and is \(\HH\)-fixed by
\citeby[Lemma~2.3(d)]{RSST}.
As \(\sigma(G_q)/G_q=g_\sigma\), all these signs are \(1\).
For even \(d\), the quartic partition is unchanged and
\(a-a_0=eu\) for \(u\) active blocks of each sign colour.
The ratio of global to residual signs is therefore
\(g_\sigma^{eu}\), exactly the active sign calculated after
Proposition~\ref{spinb:two-colours}.
Use sign \(1\) for an absent residue.
The mixed-linear operators \(R_{h_4},J_A\) commute by
Proposition~\ref{spinb:quartic-linear}, including when
\(\sigma(i)=-i\).
Thus global and local branch permutations agree.
Unequal ordered labels restrict irreducibly; for equal labels,
Lemma~\ref{spinb:restrict-field-ratio} carries the common parent
ratio to each field-stable branch.
At even \(f\), \(g_\sigma=1\); at odd \(f\), use the rational
parent extensions from \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}.

For faithful characters, Propositions~\ref{spinb:odd-unitary-phases}
and~\ref{spinb:even-gluing} already compare both exchange signs
and full field ratios, with the actual active power \(v_A^{-1}\).
If \(d=2e\) with odd \(e\), the symplectic label \(\rho\)
and its cuspidal rank \(k(k+1)\) stay in the residue;
the active exponent is \(K_n-K_h\), so
\((K_n+K_k)-(K_h+K_k)=K_n-K_h\).
The partition and its residual core may have different two-cores.
If \(e=2j\), the partition \(\lambda\) stays unchanged,
\(a-a_0=jw\), and the active exponent is \(jw\).
These are precisely the identities
\(s_{\rm glo}=s_{\rm act}s_{\rm res}\) and
\(r_{\rm glo}=r_{\rm act}r_{\rm res}\) in the two propositions,
including \(h=0\).
At even \(f\), \(\HH\) fixes the faithful branches:
for odd \(e\), \(p\equiv1\pmod4\) and \(\sigma(i)=i\);
for even \(e\), \(\epsilon_\sigma^{fu}=1\).
A diagonal element exchanges the branches, so combining it with
\(\sigma\) still cannot fix one. On their remaining joint
stabilizers the possibly nontrivial field ratios match.

For odd \(f\), retain the geometric preimage \(\widehat D\)
of \(\mathrm{SO}_{2n+1}(q)\) in \(\mathbf{Spin}\).
On it \(F_r^{2f}=1\), so
\(\phi_0=F_r^{f+1}\) satisfies \(\phi_0^f=1\) and induces
\(F_r\) on \(X\).
The pure-stabilizer-fixed extensions on
\(X\rtimes\langle\phi_0\rangle\) form a nonempty torsor
under a subgroup of \(\Irr(C_f)\), hence of odd order.
Modulo inner operations and the pure stabilizer, only the remaining
branch exchange acts, of order at most \(2\).
Lemma~\ref{spinb:odd-torsor} selects an extension fixed by this
mixed action; use the paired local choice as in the two faithful
propositions. Lemma~\ref{spinb:restrict-field-ratio} gives the same
conclusion for the nonfaithful parents.
The normalized diagonal operators of
Lemma~\ref{spinb:diagonal-field} and the matched field powers
then give equal factors and correcting functions on the full
marked inertias. The scalar on \(z\) is the common sector sign,
so the natural triples satisfy \(\succeq_c\).

Finally apply Proposition~\ref{spinb:strong-start} to lift
\(\Omega_s\) to \(R,M_R\).
It preserves the full rational class \([\widetilde s]\), the
central characters, and every norm twist, together with the
factors and correcting functions for all joint returns.
\end{proof}

\begin{corollary}\label{spinb:odd-common-endpoint}
We suppose that \(q\equiv3\pmod4\).
We consider nonidentity quasi-isolated classes \(\mathcal S\).
Write one subgroup \(M=N_X(Q)\).
\(\Omega=\bigsqcup_{[s]\in\mathcal S}\Omega_s\)
is a bijection \(\bigsqcup_{[s]\in\mathcal S}\mathcal E(X,s)_{p'}
\xrightarrow{\sim}\bigsqcup_{[s]\in\mathcal S}Y_s^X(M)\).
Thus, \((\chi,\Omega(\chi))\)
satisfies {\rm \hyperref[eq:triple]{\(\succeq_c\)}} for
\(\chi\in\operatorname{Dom}(\Omega).\)
\end{corollary}
\begin{proof}
With \(n,p\) and \(P\in\Syl_p(X)\), write \(n=ew+h\) and \(Q=\prod_{l=1}^wA_l\).
Then, by Proposition~\ref{spinb:admiss}, \(Q\) is characteristic in \(P\).
Write the block signs \(+\) when \(d=e\) is odd,
and \(-\) when \(d=2e\).
Write labels \((\theta_{s,l},\rho_s)\)
on the fixed blocks \((W_l)_l\), for \(s\).
Thus, we write \(M=N_X(Q)\) independently of \([s]\).
Write \(\pi:X\to G=\Omega_{2n+1}(q)\), with \(\ker\pi=\langle z\rangle\), and we put \(\overline P=\pi(P)\) and \(\overline Q=\pi(Q)\).
Since \(p\ne2\), \(\pi^{-1}(\overline Q)=Q\langle z\rangle\)
with unique Sylow subgroup \(Q\).
Thus, \(M/\langle z\rangle\simeq\overline M=N_G(\overline Q)\).
Write inflation along \(M\to\overline M\)
in the sector \(\chi(z)=\chi(1)\).

We consider the mixed sector \(\chi(z)=\chi(1)\)
with multiplicities \((2a,2a,b,b)\).
We consider \(\chi\in\mathcal E(X,s)\), with \(p\nmid\chi(1)\).
By Jordan decomposition, \(p\nmid j_s\)
for the rational semisimple index \(j_s\).
Write the isogeny kernel \(K_s\)
and component group \(A_s\).
\(|K_s|,|A_s|\in\{1,2\}\).
Thus, \(|X|_p=|\operatorname{Sp}_{2a}(q)|_p^2|\operatorname{GU}_b(q)|_p\).
Write \(J=\operatorname{SO}_{4a+1}(q)\times\operatorname{GU}_b(q)\)
in the orthogonal quotient \(\operatorname{SO}_{2n+1}(q)\).
Write the companion \(H\le G\)
of Section~\ref{spinb:middle-field}, with \(J\cap G\le H\).
Since \([J:J\cap G]\le2\), \(|J\cap G|_p=|J|_p\).
\(|\operatorname{SO}_{4a+1}(q)|=|\operatorname{Sp}_{4a}(q)|\).
Write the inclusion \(\operatorname{Sp}_{2a}(q)^2\le\operatorname{Sp}_{4a}(q)\)
on the symplectic sum \(V_1\perp V_2\).
Thus, \(|G|_p\ge|H|_p\ge|J\cap G|_p\ge|G|_p\).
Thus, \(|H|_p=|G|_p\), including \(a=0\).
Choose a Sylow subgroup \(P_H\in\Syl_p(H)\).
By conjugacy in \(G\), choose \(P_H=\overline P\) after conjugation of \(H\).
\(\overline Q\le H\)
by the unique abelian subgroup \(\overline Q\) of largest order in \(\overline P\).
Write \(U=N_H(\overline Q)\).
By Proposition~\ref{spinb:mixed-unitary-packet}, we write
\(I:\Irr(H,e_s^H)\to\Irr(G,e_s)\)
and \(I_Q:\Irr(U,e_U)\to\Irr(\overline M,e_{\overline M})\).
In particular, their Sylow hypothesis \(\overline P\le H\)
holds on every nonempty degree cut \(p\nmid\chi(1)\).
If \(\rho_1=\rho_2\),
by Lemma~\ref{spinb:middle-return}, \(\epsilon_{\rm glob}=\epsilon_{\rm loc}\)
in \(H\).
Choose the residual character \(\rho\)
and its orthogonal sign \(\epsilon_\rho\).
Thus, we write the tensor operator \(J_A\otimes J_\rho\)
with sign \(\epsilon_A\epsilon_\rho\).
Write \(L\lhd H\), with \([H:L]=2\).
Write the block twist \(\nu_\sigma\in\Irr(H/L)\)
for \(I\).
Write \(\nu_{\sigma,Q}=\nu_\sigma|_U\) for \(I_Q\).
Write \(\chi_G\in\Irr(G)\), with \(\chi=\chi_G\circ\pi\).
Put \(\theta=I^{-1}(\chi_G)\).
Write the map \(J_H\) from Section~\ref{spinb:middle-field}, on \(H,U\).
Thus, \(J_H(\theta\nu_\sigma)=J_H(\theta)\nu_{\sigma,Q}\).
\(\nu_{\sigma,Q}\nu_{\sigma,Q}^{-1}=1\)
in \(I_QJ_HI^{-1}\), before the field extensions \(\widehat\chi,\widehat\psi\).

We consider the involution sector \(\chi(z)=\chi(1)\).
By Proposition~\ref{spinb:two-colours}, write cores \((\kappa_0,\kappa_1)\).
\(c_0+c_1=h\) and \(u+v=w\).
Thus, we write exactly \(w\) toral blocks \(W_l\).
Write the ordered orthogonal parent \(\Theta\)
with rational involution \(s\).
\(s^k=s\) when \(\gcd(k,|s|)=1\).
\(\Q(\rho_i)=\Q\)
and \(\rho_i^{F_r}=\rho_i\) for \(i\in\{0,1\}\).
Thus, \(\Q(\Theta)=\Q\) and \(\Theta^{F_r}=\Theta\).
\(2\nmid f\), since \(q=r^f\equiv3\pmod4\).
By \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}, choose \(\widehat\Theta\), with \(\Q(\widehat\Theta)=\Q\).
Write the active root \(\alpha_A\in\mu_{\operatorname{ord}_p(r)}\).
\(\sigma(\alpha_A)=\alpha_A\), since \(\operatorname{ord}_p(r)\mid p-1\).
Choose \(\widehat\Theta_{\rm res}\),
with \(\widehat\Theta_{\rm res}^\sigma=\widehat\Theta_{\rm res}\)
and \(\Q(\widehat\Theta_{\rm res})=\Q\).
Write the branch restrictions \(\chi_\pm,\psi_\pm\)
or the irreducible restrictions \(\chi,\psi\).
By Lemma~\ref{spinb:orthogonal-source}, \(\epsilon_\sigma^{\rm glob}=\epsilon_\sigma^{\rm loc}\).
\(\chi(z)/\chi(1)=\psi(z)/\psi(1)=1\)
in both sectors \(s\).

We consider the faithful sector \(\chi(z)=-\chi(1)\).
Choose \(\iota\in\F_{q^2}\), with \(\iota^2=-1\) and \(\iota^q=-\iota\).
Thus, we write the transition \(x\mapsto-x^q\)
for \(x\in\{1,-1,\iota,-\iota\}\).
Consider a negative block \(W_l\) of odd length \(e\).
We would have that \(-x^{q^e}=x^{-1}\).
Since \(x\in\{1,-1\}\), \(-x^{q^e}=-x\ne x^{-1}=x\).
Consider \(x\in\{\iota,-\iota\}\).
\(q^e\equiv3\pmod4\)
and \(-x^{q^e}=x\ne x^{-1}=-x\).
Thus, \(\{x\in\{1,-1,\iota,-\iota\}:-x^{q^e}=x^{-1}\}=\varnothing\).
\(w\ge1\), since \(p\mid|X|\).
Consider positive blocks \(d=e\)
or negative blocks of even length \(2\mid e\).
By Proposition~\ref{spinb:faithful-field-inertia}, \(\alpha_\chi=\alpha_\psi,\ \mu_t^\chi=\mu_t^\psi\).
\(\chi(z)/\chi(1)=\psi(z)/\psi(1)=-1\).
By \citeby[Lemma~6.12]{FeitMS}, we exhaust the nonidentity classes \([s]\).

\(p\nmid|s|\) in every class \([s]\) above.
Write torus duality in \(C_X(Q)\).
Thus, \(s_p=1\) corresponds to \(1_Q\).
Choose a splitting ring \(\mathcal O\)
with residue field \(k\) of characteristic \(p\).
By \citeby[Theorem~4.14]{BDR}, write \([s]\)
as the ambient class in \(Y_{s,Q}(M)\).
Thus, \(Y_{s,Q}(M)=Y_s^X(M)\).
Choose idempotents \(e_s,e_t\in Z(\mathcal OX)\)
for \(\mathcal E_p(X,s),\mathcal E_p(X,t)\).
We consider classes \([s]\ne[t]\), with \(p\nmid|s||t|\).
\(e_se_t=0\)
and \(\overline e_s\overline e_t=0\) over \(kX\).
Thus, write the Brauer map \(\operatorname{Br}_Q:(kX)^Q\to kC_X(Q)\).
\(\operatorname{Br}_Q(\overline e_s)\operatorname{Br}_Q(\overline e_t)=0\).
Thus, \(Y_s^X(M)\cap Y_t^X(M)=\varnothing\).
Write the marked actions \(\mathcal A_Q=N_{\Aut(X)}(Q)\).
\(\Omega_{s^{a\sigma}}(\chi^{a\sigma})=\Omega_s(\chi)^{a\sigma}\)
for \((a,\sigma)\in\mathcal A_Q\times\HH\).
Write the disjoint union \(\Omega=\bigsqcup_{[s]\in\mathcal S}\Omega_s\).
Thus, \((\chi,\Omega(\chi))\)
satisfies \hyperref[eq:triple]{\(\succeq_c\)}.\qedhere
\end{proof}

\begin{proposition}\label{spinb:strong-start}
Set \(q=r^f\) odd and an odd prime \(p\nmid q\) and put \(\widetilde X=\operatorname{GSpin}_{2n+1}(q)\)
and \(\widetilde M=N_{\widetilde X}(Q)\).
Choose the marked map \(f:\mathcal X\xrightarrow{\sim}\mathcal Y\)
on the nonidentity quasi-isolated classes \(\mathcal S\).
Choose \(\mathcal X=\bigcup_{[s]\in\mathcal S}\mathcal E(X,s)_{p'}\)
and \(\mathcal Y=\bigcup_{[s]\in\mathcal S}Y_s^X(M)\).
We suppose that \((\chi,f(\chi))\)
satisfies {\rm \hyperref[eq:triple]{\(\succeq_c\)}} on the marked groups \(X,M\).
Thus, we take \(\widetilde f:\Irr_{p'}(\widetilde X\mid\mathcal X)
\xrightarrow{\sim}\Irr_{p'}(\widetilde M\mid\mathcal Y)\).
\(\omega_\Theta=\omega_{\widetilde f(\Theta)}\)
on the scalar centre \(Z\).
Choose the full rational class \([\widetilde s]\)
for both \(\Theta,\widetilde f(\Theta)\).
\(\widetilde f(\Theta(\lambda\circ\nu))
=\widetilde f(\Theta)(\lambda\circ\nu)|_{\widetilde M}\)
for \(\lambda\in\Irr(\F_q^\times)\).
\(\alpha_\Theta=\alpha_{\widetilde f(\Theta)}\)
and \(\mu_a^\Theta=\mu_a^{\widetilde f(\Theta)}\)
on their marked inertia quotient \(T_\Theta\).
Choose a quadratic self-twist \(\Theta(\eta\circ\nu)=\Theta\).
Thus, we choose normalized operators \(J_X^2=J_M^2=I\)
with equal signs \(\epsilon_a^X=\epsilon_a^M\).
With \(R=\widetilde X/Z_o\), we set \(M_R=\widetilde M/Z_o\).
We fix \(f_R\), functions \(\alpha,\mu_a\)
and signs \(\epsilon_a\) on \(R,M_R\), with labels from inflation \(\operatorname{Inf}_R^{\widetilde X}\).
\end{proposition}
\begin{proof}
Put \(C=\F_q^\times\), \(m=q-1\) and \(Z=Z(\widetilde X)\).
By Lemma~\ref{spinb:norm}, \(\nu\) maps \(\widetilde X,\widetilde M\)
onto \(C\), with kernels \(X,M\), and \(\nu(c)=c^2\) on
\(Z\simeq C\). In particular, \(Z\cap X=\langle z\rangle\), where \(z=-1\).

To include norm twists in the comparison, take \(A=\mu_m\),
\(N=A\times\widetilde X\), and the automorphisms
\(s_\lambda(a,g)=(a\lambda(\nu(g)),g)\),
\(e_k(a,g)=(a^k,g)\), and \(F_r(a,g)=(a,F_r(g))\),
where \(\lambda\in\Irr(C)\) and \(k\in(\mathbb Z/m\mathbb Z)^\times\).
Set \(B=\langle s_\lambda,e_k,F_r\rangle\),
\(U=N\rtimes B\), \(V=N_U(Q)\), and
\(N'=N\cap V=A\times\widetilde M\).
The characteristic property of \(Q\) and Sylow conjugacy give
\(U=XV\) and \(V=MN_U(P)\).
The map \(p_U((a,g),b)=(g,F_r^{\deg_F(b)})\) has kernel in
\(C_U(X)\) and maps \(V\) onto
\(N_{\widetilde X\langle F_r\rangle}(Q)\).
Thus, \citeby[Theorem~2.9]{NSV} transfers the assumed comparison
to \(U,V\), including the common scalars on \(C_U(X)\).

Apply Lemma~\ref{red:triples-above-normal} to \(X\lhd N\lhd U\).
In the sector of \(\iota_A(a)=a\), its bijection pairs
\(\iota_A\boxtimes\Theta\) with
\(\iota_A\boxtimes\Theta'\).
The degree ratios over \(\chi,f(\chi)\) are equal and belong to
\(\{1,2\}\) by Lemma~\ref{spinb:norm}; hence \(p'\)-degree is preserved.
The same lemma gives \(\omega_\Theta=\omega_{\Theta'}\) on \(Z\).
Furthermore,
\((\iota_A\boxtimes\Theta)^{s_\lambda}
=\iota_A\boxtimes\Theta(\lambda\circ\nu)\).
If \(\sigma(a)=a^j\) on \(A\), then
\((\iota_A\boxtimes\Theta)^{e_{j^{-1}}\sigma}
=\iota_A\boxtimes\Theta^\sigma\).
Thus, field, diagonal, norm-twist and coefficient operations are
ordinary or mixed operations on the same enlarged groups.
The lifted comparison gives equal factors and correcting functions
also when \(\Theta^{gF_r^k\sigma}=\Theta(\lambda\circ\nu)\).
In particular, it retains the common scalar in
\(u^{-1}s_\lambda u=(\lambda(\nu(g)),1)s_{\lambda^{[k]}}\),
where \(u=gF_r^k\) and \(\lambda^{[k]}(c)=\lambda(c^{r^k})\).
The product \(u_1u_2=g_1F_r^{k_1}(g_2)F_r^{k_1+k_2}\)
therefore includes \(\nu(g_1)\nu(g_2)^{r^{k_1}}\) on both sides.

It remains to align the full rational labels without changing this comparison.
Let \(\eta\) be the quadratic character of \(C\),
\(H=XZ=\nu^{-1}(C^2)\), and choose
\(t\in\widetilde M\) with \(\nu(t)\notin C^2\).
Suppose first that \(\chi^t\ne\chi\).
For \(\omega\in\Irr(Z)\) with \(\omega(z)=\chi(z)/\chi(1)\),
the parents are
\(\Theta=\operatorname{Ind}_H^{\widetilde X}(\chi\omega)\) and
\(\Theta'=\operatorname{Ind}_{MZ}^{\widetilde M}(f(\chi)\omega)\).
Use the common representatives \(1,t\) and the common projective
label of Lemma~\ref{red:triples-above-normal} on their first summands.
The relation \((1,t)^{-1}s_\eta(1,t)=(-1,1)s_\eta\)
and \citeby[Lemma~1.6]{NSV} normalize the self-twist operators to
\(J_X=\operatorname{diag}(I,-I)\),
\(J_M=\operatorname{diag}(I,-I)\).
Their squares are \(I\), their matrices are rational, and their
transport sign is the permutation sign of the matched constituents
\(\{\chi,\chi^t\}\), \(\{f(\chi),f(\chi)^t\}\).
Consequently, \(\epsilon_a^X=\epsilon_a^M\), including mixed operations.

For \(\Theta\in\mathcal E(\widetilde X,\widetilde s)\),
let \(\widetilde s_1\) label a constituent of
\(\Theta'|_{C_{\widetilde X}(Q)}\).
The packet condition gives the same adjoint class \([s]\).
The common central character gives the same dual multiplier
\(\mu(\widetilde s)=\mu(\widetilde s_1)=m_\omega\).
Lang's theorem lifts an adjoint conjugator through the scalar kernel,
so \(g\widetilde s_1g^{-1}=c\widetilde s\) with \(c^2=1\).
Since \(\Theta(\eta\circ\nu)=\Theta\),
the two possibilities \(\widetilde s,-\widetilde s\) are rationally conjugate.
Thus, the full classes agree.

If \(\chi^t=\chi\), then \(\chi(z)=\chi(1)\) by
\citeby[Lemma~6.12]{FeitMS}.
Start with parents \(\Theta_0,\Theta_1=\Theta_0(\eta\circ\nu)\)
trivial on \(Z\), viewed on
\(\widetilde X/Z\simeq\operatorname{SO}_{2n+1}(q)\), and their two local parents.
The full lifts have multiplier \(1\); hence their classes differ at most
by \(\widetilde s\mapsto-\widetilde s\).
Order the local parents by these classes when the classes are distinct;
otherwise either order has the required class.
By \citeby[Lemma~6.12 and proof of Proposition~6.15]{FeitMS},
these parents and their local partners are rational and field invariant:
odd powers preserve the \(1,-1\) eigenspaces and the labels
\((\rho_0,\rho_1)\), while inversion on the quartic eigenspaces
acts by opposition and fixes the partition label.
The quadratic twist exchanges the two parents on both sides.
Every other scalar character trivial on \(z\) is
\(c\mapsto\lambda(c^2)\), so common norm twists give all remaining parents.

The ordering adjustment is legitimate on an entire marked orbit.
Indeed, \(\widehat\eta((a,g),b)=\eta(\nu(g))\) is a linear character
of \(U\), trivial on \(A,B\), and fixed by \(\mathcal H_p\).
For \(c\in C_U(N)\), the \(\widetilde X\)-component is scalar,
so \(\widehat\eta(c)=\eta(d^2)=1\).
Tensoring the local projective model by \(\widehat\eta|_V\) therefore
preserves its factors, mixed correcting functions and tested centralizer scalars.
This aligns the classes while retaining the comparison already obtained.

Finally, the common central character pairs the sectors trivial on
the odd scalar subgroup \(Z_o\).
If the image of \(g\in\widetilde X\) normalizes \(QZ_o/Z_o\), then
\(gQg^{-1}\le X\cap QZ_o=Q\), since \(Z_o\cap X=1\).
Hence, the normalizer preimage is \(\widetilde M\), and the map descends
to \(R,\widetilde M/Z_o\).
Inflation retains the full class, norm twists trivial on \(Z_o\),
the same matrices, and therefore the factors, correcting functions and self-twist signs.
\end{proof}


\subsectionanchor{spinb:rank-induction}
\begin{lemma}\label{spinb:regular-small-rank}
We consider \(m\in\{1,2\}\) and odd \(q,p\), with \(p\nmid q\), and we put \(X_m=\operatorname{Spin}_{2m+1}(q)\)
and \(\widetilde X_m=\operatorname{GSpin}_{2m+1}(q)\).
Write the marked subgroup \(Q_m\le X_m\)
and \(\widetilde M_m=N_{\widetilde X_m}(Q_m)\).
Write \(\widetilde\Phi_m\) of
{\rm Proposition~\ref{spinb:regularlevi-source}} on \(\widetilde X_m,\widetilde M_m\).
Write their full rational labels \([\widetilde s]\)
and norm twists \(\lambda\circ\nu_m\).
Thus, we write the correspondence on
\(R_m=\widetilde X_m/Z_{o,m}\), with \(Z_{o,m}\le Z(\widetilde X_m)\) odd.
\end{lemma}
\begin{proof}
Use the pinned isomorphisms
\(\iota_1:\operatorname{Spin}_3\to\operatorname{SL}_2\) and
\(\iota_2:\operatorname{Spin}_5\to\operatorname{Sp}_4\) over \(\F_r\),
with \(\iota_m(z)=-I\).
For \(\mathbf H_1=\operatorname{GL}_2\), \(\mathbf H_2=\operatorname{GSp}_4\),
write \(\delta_1=\det\), \(\delta_2=\mu\).
The map \(\varphi_m([g,c])=c\iota_m(g)\) on
\((\operatorname{Spin}_{2m+1}\times\mathbf G_m)/\langle(z,-1)\rangle\)
has inverse \(A\mapsto[\iota_m^{-1}(c^{-1}A),c]\), where \(c^2=\delta_m(A)\).
Changing \(c\) to \(-c\) does not change this class.
Thus, \(\varphi_m\) commutes with \(F_r\), identifies the full groups
\(\widetilde X_m\) with \(\mathbf H_m^F\), and carries
\(\nu_m([g,c])=c^2\) to \(\delta_m\).
Its dual carries the full rational semisimple classes, and it transports
the rational torus normalizers.

For \(m=1\) and \(p\mid|X_1|\), one has \(d\in\{1,2\}\).
The subgroup \(P_1=Q_1\) lies in the corresponding torus \(T\),
and a nontrivial element has distinct eigenvalues
\(\zeta,\zeta^{-1}\), since \(p\) is odd.
Consequently, \(\widetilde M_1=N_{\mathbf H_1^F}(T)\), with Weyl group \(C_2\).
For \(d=1\), the eligible parents are the split series of degrees
\(1,q\) at equal weights \((\alpha,\alpha)\), and \(q+1\) at
\(\alpha\ne\beta\); nonsplit parents of degree \(q-1\) are excluded.
For \(d=2\), they have degrees \(1,q\) at scalar labels, or \(q-1\)
at nonsplit weights \(\vartheta^q\ne\vartheta\); the degree \(q+1\) series is excluded.
The local weights are \((\alpha,\beta)\) or
\(\{\vartheta,\vartheta^q\}\), respectively.
A free orbit gives induction from \(T\); a fixed weight gives its two extensions.
At scalar labels, the ordered partitions \((2),(1,1)\) give the two
extensions, using their ordered two-quotients
\(((1),\varnothing),(\varnothing,(1))\) when \(d=2\).
Thus, this is the full-label correspondence of Section~\ref{lin:assembly}
in rank \(2\), including all scalar classes \([aI]\).
Lemma~\ref{lin:odd-hc-transport} and
Propositions~\ref{lin:odd-d-parity}, \ref{lin:even-period-cochain}
give the paired matrix models. The relative cochain is \(1\) on pure
determinant self-twists and satisfies \(c(av)=c(a)\) at the inner field
period \(v=u^f\). Hence, their normalization preserves both the
self-twist operators and the actual field power.

For \(m=2\), the uniqueness of the largest abelian subgroup in
Lemma~\ref{spinb:charbase} permits \(\iota_2(Q_2)=Q_{\rm sp}\)
after Sylow conjugacy, with \(Q_{\rm sp}\) from Proposition~\ref{symp:charbase}.
Take the parent map and its operators directly from
Proposition~\ref{symp:positive-all} for odd \(d\), including \(d=1\),
and from Proposition~\ref{symp:gu-assembly} for even \(d\).
These propositions concern \(\operatorname{GSp}_4(q)\) before restriction
to \(\operatorname{Sp}_4(q)\), and compare the factors for all combined
field, coefficient and multiplier operations.
Their construction uses the common full label
\((\widetilde s,\lambda_0,\eta)\) on the global and local centralizer series.
A norm twist \(\lambda\circ\nu_2\) changes both full labels by the same
central dual element \(z_\lambda\).
Thus, use their \(P_\lambda,Q_\lambda\) for the multiplier twists,
including the quadratic self-twist when it occurs.

In either rank, the paired quadratic operators have a common square
\(\kappa I\), since their factors agree.
Rescale both by the same \(c\), with \(c^2\kappa=1\), to obtain
\(J_X^2=J_M^2=I\).
The common factor formula gives equal conjugation scalars under every
combined action, so their eigenspaces are fixed or exchanged together.
This gives the required equal signs \(\epsilon_a\).

The parent maps preserve the scalar character on \(Z_m\).
Since \(Z_{o,m}\cap X_m=1\), the normalizer of
\(Q_mZ_{o,m}/Z_{o,m}\) has preimage \(\widetilde M_m\): a lift \(g\)
satisfies \(gQ_mg^{-1}\le X_m\cap Q_mZ_{o,m}=Q_m\).
The matched sectors therefore descend to the stated quotients,
with the same matrices and field operators.
If \(p\nmid|X_m|\), take \(Q_m=1\) and the identity correspondence
on \(\widetilde X_m\), retaining any central \(p\)-scalars.
\end{proof}

\begin{lemma}\label{spinb:regular-unipotent}
With \(\widetilde X=\operatorname{GSpin}_{2n+1}(q)\)
and \(\widetilde M=N_{\widetilde X}(Q)\), we consider unipotent characters \(\rho_0\in\Irr_{p'}(\widetilde X)\)
with \(\rho_0|_Z=\rho_0(1)1_Z\).
Write their norm translates \(\rho_\lambda=\rho_0(\lambda\circ\nu)\),
with \(\lambda\in\Irr(\F_q^\times)\).
Write their local partners \(\tau_\lambda=\tau_0((\lambda\circ\nu)|_{\widetilde M})\).
\(Y_1^X(M)=\{\tau_0|_M:\rho_0\in\mathcal E(\widetilde X,1)_{p\prime}\}\).
Thus, \(\mu_b^{\rho_\lambda}=\mu_b^{\tau_\lambda}\)
at returns \(\rho_\lambda^b=\rho_\lambda(\kappa\circ\nu)\), with \(\kappa\in\Irr(\F_q^\times)\).
\end{lemma}
\begin{proof}
Proposition~\ref{spinb:admiss} gives \(M=N_X(\mathbf T)\).
By \citeby[Theorem~B, \S\S4.4,8.1 and proof of Theorem~D]{RSST}, the unipotent partners \(\rho_0,\tau_0\) are inflated from
\(\widetilde X/Z,\widetilde M/Z\), restrict irreducibly to \(\chi,\psi\), and have matched field-inertia extensions with equal mixed functions.
The local source extends to \(C_{\widetilde X}(\mathbf T)\) trivially on \(Z\); its labels \((1,\lambda_0,\eta)\) give precisely \(Y_1^X(M)\).

The norm identifies \(\widetilde X/X\) and \(\widetilde M/M\) with \(C=\F_q^\times\).
By \citeby[Corollary~6.17]{IsaacsCT}, twisting by \(\lambda\in\Irr(C)\) gives all parents over \(\chi,\psi\), without repetition.
If \(z_\lambda\in Z(\widetilde{\mathbf X}^*)^{F^*}\) is dual to \(\lambda\circ\nu\), both translated parents retain the full class \([z_\lambda]\); the local centralizer label changes from \(1\) to \(z_\lambda\).
For a corrected field lift \(la\), the additional scalar is \(\lambda(\nu(l))\) in both models.
A mixed operation \(b\) changes the two twists by the same quotient character \(\lambda^b/\lambda\).
Restoring by \(\lambda/\lambda^b\) therefore preserves equality of their mixed functions.
Finally, \(\nu(c)=c^2\) on \(Z\), so the central characters agree.
For odd \(Z_o\le Z\), both parents factor through \(\widetilde X/Z_o,N_{\widetilde X/Z_o}(QZ_o/Z_o)\) exactly when their common central character is trivial on \(Z_o\); their matched functions descend unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{spinb:conditional-assembly}]
Induct on \(n\), retaining the spin and regular maps \(\Omega_X,\widetilde\Omega_X\), their full semisimple labels, norm twists and matching self-twist operators. A residual factor \(X_0\) with \(p\nmid|X_0|\) has \(Q_0=1\) and the identity comparison. Lemma~\ref{spinb:regular-small-rank} supplies regular maps in ranks \(1,2\). The unipotent series and its regular norm translates are given by Lemma~\ref{spinb:regular-unipotent}. For nonidentity quasi-isolated classes, use Proposition~\ref{spinb:regular-base} if \(q\equiv1\pmod4\), and Corollary~\ref{spinb:odd-common-endpoint} otherwise. Proposition~\ref{spinb:strong-start} gives the regular lifts, with equal factors and mixed functions, including norm twists.

For non-quasi-isolated \(s\), put \(\mathbf L^*=C_{\mathbf X^*}(Z(C_{\mathbf X^*}(s))^\circ)\). By \cite[Proposition~4.16, Step~1]{FeitMS}, \(C_{\mathbf X^*}(s)\le\mathbf L^*<\mathbf X^*\); moreover \(s_p\in Z(\mathbf L^*)\) by Section~\ref{spinb:two-kernels}. Let \(L=\mathbf L^F\) be the dual Levi and \(I_G\) signed superregular induction. If \(\chi=I_G(\theta)\) has \(p'\)-degree, its degree formula \(\chi(1)=|X:L|_{r'}\theta(1)\) gives \(|X:L|_p=1\), so choose \(P\le L\). There is a nonzero linear or unitary block \(W\) perpendicular to the residual spin space \(\mathsf V_R\), whose spin rank is therefore less than \(n\).

Apply Proposition~\ref{spinb:regularlevi-source} to the residual maps from induction and the type \(A\) factor maps. The residual involutions satisfy \(J_S^2=(J'_S)^2=I\) and have equal transport signs. Lemma~\ref{spinb:twist-sign} gives the same equality on each matrix factor, including faithful central twists \(\lambda_i\); the ratios \(\lambda_i^a/\lambda_{\pi_a(i)}\) descend to determinant characters and have the same local restrictions. Thus, with \(K=N_L(Q)\), that proposition gives \(\Phi_L:\mathcal E(L,s)_{p'}\to Y_s^L(K)\), with common factors, mixed functions, central scalars and native field relations on the two marked inertias.

For paired constituents \(\beta\in\Irr(C_L(Q))\), \(\xi\in\Irr(C_X(Q))\), the \hyperref[spinb:actual-inertia]{inertia relations} identify \(I_\beta/C_L(Q)\) with \(I_\xi/C_X(Q)\). Proposition~\ref{spinb:local-projectives} gives \(I_Q\), and Proposition~\ref{spinb:large-clifford} gives its associated models. Put \(\Omega_s=I_Q\Phi_LI_G^{-1}\). On the local multiplicity space \((E\otimes U_\beta)^{C_0}\), the two \(C_0\)-twists are inverse, so cancel.

For a full lift \(\widetilde s\), Section~\ref{spinb:norm-operators} supplies \(\widehat E_G,\widehat E_Q\) on the marked inertia \(I_{\widetilde s}\). Norm covariance in induction is explicit: for \(G\in\{\widetilde X,\widetilde M\}\), choose cosets \(t_iJ\) and a model \(\rho\) of \(J\). On \(t_i\otimes V_\rho\), set \(D_\lambda=\lambda(\nu(t_i))I\). Since \(gt_i=t_jh\) implies \(\nu(g)\nu(t_i)=\nu(t_j)\nu(h)\),
\(D_\lambda\operatorname{Ind}_J^G((\lambda\circ\nu)|_J\cdot\rho)(g)D_\lambda^{-1}=\lambda(\nu(g))\operatorname{Ind}_J^G\rho(g)\),
and \(D_\lambda D_\kappa=D_{\lambda\kappa}\). Field maps transport the \(t_i\), and coefficient maps act on \(\lambda(\nu(t_i))\). Let \(Y_G,Y_Q\) be the induction varieties for these modules. On the norm grading \(V_{Y_j}=\bigoplus_cV_{Y_j,c}\), \(j\in\{G,Q\}\), the twist is \(T_{\lambda,j}|_{V_{Y_j,c}}=\lambda(c)I\). Lemma~\ref{spinb:pullback} retains \(u_a^m=u_v\) when \(a^m=v\); hence the construction covers \(\Theta^a=\Theta(\lambda\circ\nu)\) with full regular label \([\widetilde s]\).

For a mixed stabilizer element \(a\), the identities \(\mathbf L^*(s^a)=\mathbf L^*(s)^a\) and \(\mathbf L^*(s^k)=\mathbf L^*(s)\), for \((k,|s|)=1\), allow a correction \(m\in M\) fixing \(L\). Two choices differ by \(N_M(L)\); the marked equivariance of \(\Phi_L\) makes \(\Omega_s\) independent of that choice and equivariant, also for regular norm twists.

Write the ordinary inertia as \(A_\chi=XB_0\), with \(X\cap B_0=L\), and put \(B_1=B_0\cap N_{A_\chi}(Q)\). Sylow conjugacy in \(L\) corrects each \(b\in B_0\) to an element normalizing \(P\), hence \(Q\). Thus \(B_0=LB_1\), \(B_1\cap L=K\), and the local inertia is \(MB_1\). The common quotient is \(T=A_\chi/X=B_0/L\cong B_1/K\cong MB_1/M\). Choose \(r_t\in B_1\), so \(r_tr_ur_{tu}^{-1}\in K\). The Levi pair \(\mathcal P_L,\mathcal P_K\) has one factor \(\alpha\) on \(T\) and one mixed function \(\mu_a\).

Corollary~\ref{exc:projective} and Proposition~\ref{spinb:two-euler} transfer \(\mathcal P_L\) to \(\mathcal P_X\); Proposition~\ref{spinb:large-clifford} transfers \(\mathcal P_K\) to \(\mathcal P_M\). Consequently \(\alpha_X=\alpha_M=\alpha\) and \(\mu_a^X=\mu_a^M=\mu_a\). A cochain \(c:T\to\mathbb C^\times\) multiplies both source and induced models by \(c\), so the comparison respects normalization. For \(z\in C_{A_\chi}(X)\), the diagonal action on \(\widehat E_G,\widehat E_Q\) is trivial. Both models therefore have the Levi scalar \(\lambda_z\). By \cite[Theorem~2.9]{NSV}, this gives \(\succeq_c\) on the inductive overgroups.

Finally, Propositions~\ref{spinb:large-clifford} and~\ref{spinb:rational-packets} identify the disjoint local packets \(Y_s^X(M)\) with the rational classes \([s]\) for which \(\mathcal E(X,s)_{p'}\ne\varnothing\); each has \(|C_{\mathbf X^*}(s)^{F^*}|_p=|X|_p\). Their union is \(\Irr_{p'}(M)\). Combine the maps \(\Omega_s\) with the quasi-isolated maps above. Proposition~\ref{spinb:admiss} gives \(N_X(P)\le M<X\) and \(\Aut(X)_P\)-stability, proving the claim.\qedhere
\end{proof}


\endgroup
\subsection{Proof of Theorem~\ref{spinb:family}}
\begin{proof}
If \(q=2^f\), the inseparable isogeny of
\citeby[\S17.2.2]{SpringerLAG} gives
\(S=\Omega_{2n+1}(q)\cong S_C=\operatorname{Sp}_{2n}(q)\)
on \(\F_q\)-points. The induced isomorphism
\(\widehat\theta:\widehat S\to\widehat S_C\) of universal covers
transports \(\imn(S_C,p)\) from Theorem~\ref{symp:family}
to \(\imn(S,p)\), including \((n,q)=(3,2)\).
If \(S=\Omega_7(3)\), then \(|\operatorname{Mult}(S)|=6\)
\citebyparen{Atlas}. By \citeby[Lemma~4.1(2)]{RSF},
\(\imn(S,p)\) holds for every \(p\mid|S|\).
Otherwise, for odd \(q\), the universal cover is \(X=\operatorname{Spin}_{2n+1}(q)\)
by \citeby[\S6.6, proof of Theorem~6.2]{FeitMS}.
At \(p\mid q\), \citeby[Theorem~1.3]{RuDef} gives \(\imn(S,p)\).
At \(p=2\), apply \citeby[Theorem~A and \S6]{RSFlieTwo}.
If \(p\nmid 2q\), Theorem~\ref{spinb:conditional-assembly} gives \(\Omega_X\) with \(\succeq_c\).
For a residual spin factor \(X_0\) of rank \(m<n\), the induction takes \(X_0=\widehat S_0/Z_0\)
when \(S_0=X_0/Z(X_0)\) is simple, with \(Z_0\le Z(\widehat S_0)\).\qedhere
\end{proof}

\section{Symplectic groups}\label{sec:C}
\begin{theorem}\label{symp:family}
Let \(S=\operatorname{PSp}_{2n}(q)\) be a nonabelian simple group, where \(n\ge2\) and \(q\) is a prime power. Then \(\imn(S,p)\) holds for every prime \(p\mid |S|\).
\end{theorem}
Take \(X=\operatorname{Sp}_{2n}(q)\) with odd \(q,p\) and \(p\nmid q\).
If \(p\mid q-1\), \citeby[Theorem~5.14]{SpinMa} gives \(\N_X(P)\le M=\N_X(T)\)
for a split maximal torus \(T\). On this \(M\), \citeby[Theorem~6.2]{SF} gives the equivariant map \(\Omega_X\),
with each pair above a common \(\omega\in\Irr(\Z(X))\). By Theorem~\ref{symp:odd-family}, the relation \(\succeq_c\) holds.
When \(q\) is even, Section~\ref{symp:even-series} treats rational series
\(\mathcal E(X,s)\) for \(n\ge3\).
Finally, Theorem~\ref{symp:family} includes \(p\mid q\), \(p=2\)
and the exceptional cover \(2.\operatorname{Sp}_6(2)\).
\begin{theorem}\label{symp:odd-family}
Let \(q\) be odd and \(n\ge2\), with nonabelian simple \(S=\operatorname{PSp}_{2n}(q)\)
and universal cover \(X=\operatorname{Sp}_{2n}(q)\).
Let \(p\) be odd with \(p\mid|S|\) and \(p\nmid q\). Next, take \(P\in\Syl_p(X)\) and an abelian normal
subgroup \(D\) containing every abelian normal subgroup of \(P\). Put \(M=N_X(D)\).
There is a bijection \(\Omega_X:\Irr_{p'}(X)\xrightarrow{\sim}\Irr_{p'}(M)\)
with \(\Omega_X(\chi^{a\sigma})=\Omega_X(\chi)^{a\sigma}\) for \((a,\sigma)\in\Aut(X)_P\times\HH\).
\((\chi,\Omega_X(\chi))\) satisfies \(\succeq_c\) in {\rm Definition~\ref{def:inductive}}.
Thus, \(\imn(S,p)\) holds.
\end{theorem}
Section~\ref{symp:odd-assembly} pairs parents \(\widetilde\chi,\widetilde\psi\)
on \(\operatorname{GSp}_{2n}(q),N_{\operatorname{GSp}_{2n}(q)}(D)\). Thus, Theorem~\ref{symp:odd-family}
takes the restrictions \(\widetilde\chi|_X,\widetilde\psi|_M\). The field lift has \(a^f=v\)
on \(M=N_X(D)\) for either torus sign \(\tau\in\{1,-1\}\).
At odd \(p\nmid q\), put \(M_0=\N_X(\mathbf S_d)\), where
\(\mathbf S_d\) is a Sylow \(\Phi_d\)-torus for \(d=\operatorname{ord}_p(q)\).
By the normalizer argument in Section~\ref{symp:normal}, \(M_0=M\).
If \(X\ne\operatorname{Sp}_4(2^f)\), \citeby[Theorem~D]{RSST} gives \(\succeq_c\)
for the pairs of \citeby[Theorem~7.8]{SpinMa} on \(\mathcal U=\mathcal E(X,1)_{p'}\).
If \(S=\operatorname{Sp}_4(2^f)\) with \(f\ge2\) and \(p\ne2\), \citeby[Lemma~5.1]{ExcJohSmall} gives the equivariant parametrization \(\Omega_X\).
For odd \(f\), \citeby[Theorem~5.4]{ExcJohSmall} gives \(\imn(S,p)\) for all \(p\).
At even \(f\), Lemma~\ref{symp:graph-normalizer} gives lifts on \(T_d\)
for \(d\in\{1,2,4\}\), and Theorem~\ref{symp:graph-rank-two} gives \(\succeq_c\) for odd \(p\).
For \(S=\operatorname{Sp}_6(2)\), \citeby[Lemma~4.1(2)]{RSF} gives \(\imn(S,p)\) at every \(p\).
\subsection{Normalizers}
Set \(V=\F_q^{2n}\)
and \(J_n=\left(\begin{smallmatrix}0&I_n\\-I_n&0\end{smallmatrix}\right)\).
Then, we put \(\widetilde X=\operatorname{GSp}(V)\)
and \(C=\F_q^\times\).
Thus, we fix \(\mu:\widetilde X\to C\), with \(g^{\mathsf T}J_ng=\mu(g)J_n\).
\(\ker\mu=X\).
Set \(h_a=\operatorname{diag}(aI_n,I_n)\), with \(\mu(h_a)=a\) for \(a\in C\).
Thus, we obtain \(\mu(\widetilde X)=C\).
Next, let \(\Z(\widetilde X)\le\widetilde H\le\widetilde X\) with \(\mu(\widetilde H)=C\).
Put \(H=\widetilde H\cap X\).
Take \((G,K)\in\{(\widetilde X,X),(\widetilde H,H)\}\), with \(G/K\simeq C\).
For \(\rho\in\Irr(G)\), put
\(T_\rho=\{\delta\in\Irr(C):\rho(\delta\circ\mu)=\rho\}\).
Since \(\mu(cI_{2n})=c^2\), the
\hyperref[lem:detfiber]{cyclic-quotient formulas} give
\(t_\rho=|T_\rho|\mid(2,q-1)\). The \(t_\rho\) constituents of
\(\rho|_K\) each have degree \(\rho(1)/t_\rho\).
If \(q\) is odd, \(|C:C^2|=2\). Then, choose
\(h_m\in\widetilde H\) with \(\mu(h_m)=m\in C\setminus C^2\).

\subsectionanchor{symp:sylow}
Write \(q=\ell^f\), with prime \(\ell\).
We fix an odd prime \(p\ne\ell\), with \(p\mid|X|\).
Put \(X=\operatorname{Sp}(V)\), with \(\dim_{\F_q}V=2n\).
Put \(d=\operatorname{ord}_p(q)\), \(e=d/(d,2)\)
and \(n=ew+r\), with \(0\le r<e\).
Write \(\tau=1\) for odd \(d\)
and \(\tau=-1\) for even \(d\).
Thus, we put \(a=v_p(q^e-\tau)\), with \(a,w\ge1\).
Write the additive valuation \(v_p:\mathbb Q^\times\to\mathbb Z\).
We construct \(D\le P\) from the abstract group \(P\).
We prove that \(\alpha(D)=D\) for \(\alpha\in\Aut(P)\),
without a field model for \(\alpha\) on \(V\).
Put \(K=\F_{q^e}\), \(Q=q^e\) and \(L=\F_{Q^2}\).

\phantomsection\label{symp:posform}
First, we consider \(\tau=1\) and \(V_1=K\oplus K\).
Put \(t_b(x,y)=(bx,b^{-1}y)\), with \(b\in K^\times\).
Thus, we write \(B((x,y),(x',y'))=\operatorname{Tr}_{K/\F_q}(xy'-yx')\).
Alternatively, we consider \(\tau=-1\) and \(V_1=L\).
Choose \(c\in L^\times\), with \(c^Q=-c\).
When \(\ell=2\), we choose \(c=1\).
We fix \(c\ne0\) in \(\ker\operatorname{Tr}_{L/K}\)
when \(\ell\ne2\).
\phantomsection\label{symp:negform}
Put \(B(x,y)=\operatorname{Tr}_{L/\F_q}(cxy^Q)\)
and \(t_b(x)=bx\), with \(b^{Q+1}=1\).
\(B(x,x)=\operatorname{Tr}_{K/\F_q}(x^{Q+1}\operatorname{Tr}_{L/K}(c))=0\).
By the perfect trace pairing \((x,y)\mapsto\operatorname{Tr}_{E/\F_q}(xy)\),
\(\operatorname{rad}(B)=0\), for \(E\in\{K,L\}\).
\(B(t_bx,t_by)=B(x,y)\)
in both models \(V_1\).
Write the torus \(T_1=\{t_b\}\), with \(T_1\simeq C_{q^e-\tau}\).
Thus, we choose \(D_1\le T_1\), with \(|D_1|=p^a\).
We fix the orthogonal sum \(V=V_0\perp V_1\perp\cdots\perp V_w\),
with \(\dim V_0=2r\) and \(V_i\simeq V_1\).
Choose fixed isometries \(\iota_i:V_1\xrightarrow{\sim}V_i\)
and \(D_i=\iota_iD_1\iota_i^{-1}\).
Put \(D=\prod_{i=1}^wD_i\)
and \(P=D\rtimes U\), with \(U\in\Syl_p(\mathfrak S_w)\).
Write \(\pi(V_i)=V_{\pi(i)}\) for \(\pi\in\mathfrak S_w\),
with \(\pi|_{V_0}=I\) and \(\pi|_{V_i}=\iota_{\pi(i)}\iota_i^{-1}\).

\begin{proposition}\label{symp:charbase}
Thus, \(P\in\Syl_p(X)\). Its subgroup \(D\) contains every abelian normal
subgroup of \(P\) and is characteristic in \(P\). Thus, \(M=N_X(D)\) contains \(N_X(P)\) and is
\(\Aut(X)_P\)-stable. If \(X\) is quasisimple with \(|Z(X)|=(2,q-1)\), then \(M<X\).
\end{proposition}
\begin{proof}
By \citeby{WeirSylow}, \(|X|_p=p^{aw}(w!)_p=|P|\). Lemma~\ref{spinb:charbase} makes \(D\)
the largest abelian normal subgroup of \(P\). Thus, \(D\) is characteristic in \(P\), giving
\(N_X(P)\le M\) and \(M^\alpha=M\) for \(\alpha\in\Aut(X)_P\). Under the hypothesis on \(X\), \(|D|=p^{aw}>1\) gives
\(D\nleq Z(X)\). The abelian image \(DZ(X)/Z(X)\) is nontrivial and proper in simple \(X/Z(X)\).
Hence, \(M<X\).
\end{proof}

\subsectionanchor{symp:normal}
Write \hyperref[symp:posform]{\(t_b\)} on \(V_1=K\oplus K\).
Put \(R(x,y)=(x^q,y^q)\)
and \(J(x,y)=(y,-x)\).
Thus, we find \(B(Rx,Ry)=B(x,y)=B(Jx,Jy)\).
\(RJ=JR\), \(R^e=I\)
and \(J^2=t_{-1}\).
\(Rt_bR^{-1}=t_{b^q}\)
and \(Jt_bJ^{-1}=t_{b^{-1}}\).
Write \(h_m(x,y)=(mx,y)\), with \(m\in\F_q^\times\).
Thus, we find \(B(h_mx,h_my)=mB(x,y)\).
\phantomsection\label{symp:positiveconj}
\(h_mRh_m^{-1}=R\)
and \(h_mJh_m^{-1}=t_mJ\).
Thus, we write \(u(x,y)=(x^\ell,y^\ell)\) on \(K^2\).
\(B(ux,uy)=B(x,y)^\ell\)
and \(uR=Ru,uJ=Ju\).
Thus, we find \(u^f=R\).

Alternatively, we consider \(\tau=-1\), with \(V_1=L\).
Thus, we find \((c^{\ell-1})^Q=c^{\ell-1}\).
By the norm map \(N_{L/K}:L^\times\to K^\times\),
we choose \(b_0\in L^\times\), with \(b_0^{Q+1}=c^{\ell-1}\).
If \(\ell=2\), we set \(b_0=1\).
\phantomsection\label{symp:actuallift}
Put \(u(x)=b_0x^\ell\)
and \(v=u^f\).
By \hyperref[symp:negform]{the form \(B\)}, \(B(ux,uy)=B(x,y)^\ell\).
Thus, \(v\in\operatorname{Sp}(V_1)\).
\(ut_bu^{-1}=t_{b^\ell}\)
and \(vt_bv^{-1}=t_{b^q}\).
By \hyperref[symp:actuallift]{the formula for \(u\)}, we write the power \(u^{2ef}\).
\phantomsection\label{symp:exactnegpower}
\(v^{2e}=u^{2ef}=t_{N_{L/\F_\ell}(b_0)}
=t_{N_{K/\F_\ell}(c^{\ell-1})}=t_{c^{Q-1}}=t_{-1}\).
When \(\ell=2\), we write \(t_{-1}=I\).
Write \(\widetilde T_1=\{b\in L^\times:b^{Q+1}\in\F_q^\times\}\).
Thus, \(\widetilde T_1\simeq C_{(Q+1)(q-1)}\).
Write \(\mu:\widetilde T_1\to\F_q^\times\), with \(\mu(b)=b^{Q+1}\).
Thus, we find \(\mu(\widetilde T_1)=\F_q^\times\).

\begin{theorem}\label{symp:localshape}
With \(K_1=N_{\operatorname{Sp}(V_1)}(D_1)\), we consider \(\tau=1\), with \(K_1=\langle T_1,R,J\rangle\)
and \(K_1/T_1\simeq C_e\times C_2\).
We consider \(\tau=-1\), with \(K_1=\langle T_1,v\rangle\)
and \(K_1/T_1\simeq C_{2e}\).
\phantomsection\label{symp:ambientshape}
\(C_X(D)=\operatorname{Sp}(V_0)\times\prod_{i=1}^wT_i\).
Thus, we find \(M=\operatorname{Sp}(V_0)\times(K_1^w\rtimes\mathfrak S_w)\).
Thus, we put \(\widetilde M=N_{\operatorname{GSp}(V)}(D)\).
\(Z(\operatorname{GSp}(V))\le\widetilde M\).
\(\mu(\widetilde M)=\F_q^\times\)
and \(\ker(\mu|_{\widetilde M})=M\).
\end{theorem}
\begin{proof}
First, we write \(d_a=\operatorname{ord}_{p^a}(q)\).
Thus, \(d\mid d_a\), by reduction modulo \(p\).
Since \(q^e\equiv\tau\pmod{p^a}\), \(d_a\mid d\).
Thus, \(d_a=d\).
Choose \(D_1=\langle t_b\rangle\), with \(|b|=p^a\), and put \(t=t_b\).
Thus, \(\F_q[b]=K\) in \hyperref[symp:posform]{the split model}
and \(\F_q[b]=L\) in \hyperref[symp:negform]{the nonsplit model}.
Write \(K_+,K_-\) for the summands
in \hyperref[symp:posform]{\(V_1=K\oplus K\)}.
Thus, \(K_+,K_-\) are irreducible \(\F_qD_1\)-modules.
Thus, \(K_+\not\simeq K_-\), since \(-1\notin\langle q\rangle\) modulo \(p\).
Put \(g_{a_+,a_-}(x,y)=(a_+x,a_-y)\), with \(a_+,a_-\in K^\times\).
Thus, \(C_{\operatorname{GL}_{\F_q}(K^2)}(D_1)=\{g_{a_+,a_-}:a_+,a_-\in K^\times\}\).
Thus, \(B(g_{a_+,a_-}u,g_{a_+,a_-}v)=B(u,v)\)
for \(u,v\in K^2\) exactly when \(a_+a_-=1\).
Put \(m_\beta(x)=\beta x\) on \(V_1=L\), with \(\beta\in L^\times\).
\(C_{\operatorname{GL}_{\F_q}(L)}(D_1)=\{m_\beta:\beta\in L^\times\}\).
Thus, \(B(\beta x,\beta y)=B(x,y)\) exactly when \(\beta^{Q+1}=1\).
Thus, \(C_{\operatorname{Sp}(V_1)}(D_1)=T_1\).

Since \(C_{\operatorname{Sp}(V_1)}(D_1)=T_1\) and \(D_1\) is
the Sylow \(p\)-subgroup of \(T_1\), their normalizers coincide.
For odd \(q\), \citeby[\S5.A and Notation~5.4]{CabanesSpathTypeC}
gives \(K_1/T_1\simeq C_e\times C_2\) for \(\tau=1\)
and \(K_1/T_1\simeq C_{2e}\) for \(\tau=-1\).
Write \(E_1=\{\pm q^j:0\le j<e\}\) and \(E_{-1}=\{q^j:0\le j<2e\}\)
as subsets of \((\mathbb Z/p^a\mathbb Z)^\times\).
If \(2\mid q\), the spectrum of \(t\) is \(\{b^j:j\in E_\tau\}\).
Hence, a conjugate \(t^k\) of \(t\) satisfies \(kE_\tau=E_\tau\).
Since \(1\in E_\tau\), this implies \(k\in E_\tau\).
In both characteristics, the powers \(q^i(-1)^\epsilon\in E_1\)
have representatives \(R^iJ^\epsilon\), with \(0\le i<e\).
\(q^i\in E_{-1}\) has representative \(v^i\), with \(0\le i<2e\).
Thus, the same quotient holds for \(2\mid q\).
We include the relations \(R^e=I,J^2=t_{-1},v^{2e}=t_{-1}\).

The fixed space is \(V_0=V^D\), and each active block \(V_i\)
collects the summands with kernel \(H_i=\prod_{j\ne i}D_j\).
Thus, \(C_X(D)=\operatorname{Sp}(V_0)\times\prod_i T_i\).
By Lemma~\ref{spinb:charbase}, \(D\) is largest abelian in \(P\).
Thus, \(D\) has maximal toral \(p\)-order, and \citeby[Proposition~5.3(b)]{SpinMa} gives
\(D\in\Syl_p(\mathbf S_d^F)\) for a Sylow \(\Phi_d\)-torus \(\mathbf S_d\).
By \citeby[Propositions~5.6--5.7 and~5.13]{SpinMa}, \(D[p]\) has maximal toral rank and determines \(\mathbf S_d\) uniquely.
Thus, the characteristic subgroup \(D[p]\le D\) gives \(\N_X(D)\le\N_X(\mathbf S_d)\).
Conversely, \(D\) is characteristic in \(\mathbf S_d^F\), so \(M=\N_X(\mathbf S_d)\).
Thus, for odd \(q\), \citeby[\S5.A and proof of Theorem~5.1]{CabanesSpathTypeC} gives
\(M=\operatorname{Sp}(V_0)\times(K_1^w\rtimes\mathfrak S_w)\).
If \(2\mid q\), \(N_X(D)\) permutes the kernels \(H_i\) and the blocks \(V_i\).
Thus, \(\iota_i\) give lifts of \(\mathfrak S_w\) and the same product for \(M\).

Fix \(m\in\F_q^\times\)
and \(h_{m,i}(x,y)=(mx,y)\) on positive \(V_i\) and write \(h_{m,i}(x)=b_ix\) on negative \(V_i\), with \(b_i^{Q+1}=m\).
Since the norm \(L^\times\to K^\times\) is onto, each \(b_i\) exists.
Write \(h_{m,0}=\operatorname{diag}(mI_r,I_r)\)
on \(V_0\), with \(h_{m,0}=I\) if \(r=0\).
Put \(h_m=\operatorname{diag}(h_{m,0},h_{m,1},\ldots,h_{m,w})\).
Thus, \(\mu(h_m)=m\)
and \(h_m\in C_{\operatorname{GSp}(V)}(D)\).
\(cI_{2n}\in C_{\operatorname{GSp}(V)}(D)\) for \(c\in\F_q^\times\).
Thus, \(\mu(\widetilde M)=\F_q^\times\).
Since \(\ker\mu=X\), \(\ker(\mu|_{\widetilde M})=N_X(D)=M\).\qedhere
\end{proof}

\begin{corollary}\label{symp:alllifts}
We fix \((G,H)\in\{(\operatorname{GSp}(V),X),(\widetilde M,M)\}\)
and \(\rho\in\Irr(G)\).
Thus, \(\rho|_H=\sum_{i=1}^{t}\chi_i\)
with distinct \(\chi_i\in\Irr(H)\).
Thus, \(t\mid(2,q-1)\)
and
\(\chi_i(1)=\rho(1)/t.\)
We consider even \(q\), with \(t=1\).
Thus, \(p\nmid\chi_i(1)\) exactly when \(p\nmid\rho(1)\), for odd \(p\).
\end{corollary}
\begin{proof}
By Theorem~\ref{symp:localshape}, \(\mu\) gives
\(G/H\simeq\F_q^\times\), and \(\mu(cI_{2n})=c^2\) gives
\((\F_q^\times)^2\le\mu(\Z(G))\). Hence, by
\hyperref[lem:detfiber]{the cyclic-quotient formulas}, \(t\mid(2,q-1)\)
with constituent degrees \(\rho(1)/t\) and multiplicity \(1\).
Thus, \(t=1\) for even \(q\), and \(p\nmid t\) for odd \(p\).
\end{proof}

\subsectionanchor{symp:labels}
Put \(m_0=\operatorname{ord}_p(\ell)\)
and \(N_0=\operatorname{lcm}(q^e-1,(q^e+1)(q-1),2m_0,4)\).
Write \(\mu_h=\{z\in\mathbb C^\times:z^h=1\}\) for \(h\ge1\).
Thus, we write the cyclotomic field \(\mathbb K=\Q(\mu_{N_0})\)
for the matrices \(A\) and semilinear operators \(S_a\).
Put \(\chi_A(g)=\operatorname{tr}(A(g))\)
for each representation \(A:G\to\operatorname{GL}_{\mathbb K}(V_A)\) of finite \(G\).
We fix a cyclic torus \(T\) and \(\theta\in\Irr(T)\).
Put \(\theta^{k\sigma}(t)=\sigma(\theta(t^k))\)
for \(k\in\mathbb Z\) and \(\sigma\in\HH\).
Choose \(\overline q q\equiv\overline\ell\ell\equiv1\pmod{|T|}\).
\(\theta^{q^{-j}}(t)=\theta(t^{\overline q^{\,j}})\)
and \(\theta^{\ell^{-h}}(t)=\theta(t^{\overline\ell^{\,h}})\), for \(j,h\ge0\).

First, we consider odd \(d=e\)
and \(\theta\in\Irr(T_1)\).
Put \(c_0=|\theta^{\langle q\rangle}|\), with \(c_0\mid d\).
We suppose that \(\theta^{-1}=\theta^{q^j}\).
Since \(c_0\mid2j\) and \(2\nmid c_0\), \(c_0\mid j\).
Thus, we obtain \(\theta^{-1}=\theta\).
We consider \(\theta^2\ne1\)
and \(I_\theta=\langle T_1,R^{c_0}\rangle\).
Thus, we find \(I_\theta=(K_1)_\theta\).
Choose extensions \(\widehat\theta_\lambda\in\Irr(I_\theta)\)
with \(\widehat\theta_\lambda(R^{c_0})=\lambda\in\mu_{d/c_0}\).
Choose \(\kappa\in\mu_d\), with \(\kappa^{c_0}=\lambda\).
Put \(s=\theta(-1)\)
and take the basis \(\{e_{\pm,j}:j\in\mathbb Z/c_0\mathbb Z\}\).
Put \(P_0e_{\pm,j}=e_{\pm,j+1}\)
and \(W_s=\begin{pmatrix}0&s\\1&0\end{pmatrix}\otimes I_{c_0}\).
\phantomsection\label{symp:posmatrix}
Write \(A(t_b)e_{\pm,j}=\theta(b^{\pm q^{-j}})e_{\pm,j}\),
\(A(R)=\kappa P_0\) and \(A(J)=W_s\).
Thus, \(P_0W_s=W_sP_0\)
and \(W_s^2=sI=A(t_{-1})\).
\(A(R)A(t_b)A(R)^{-1}=A(t_{b^q})\)
and \(W_sA(t_b)W_s^{-1}=A(t_{b^{-1}})\).
The line \(\mathbb Ke_{+,0}\) affords \(\widehat\theta_\lambda\) on \(I_\theta\).
Thus, \(A\) affords \(\chi_A=\operatorname{Ind}_{I_\theta}^{K_1}\widehat\theta_\lambda\).
By \citeby[Theorem~6.11 and Corollary~6.17]{IsaacsCT},
these exhaust \(\Irr(K_1\mid\theta)\).
Choose \(\kappa'\in\mu_d\), with \((\kappa')^{c_0}=\kappa^{c_0}\).
Put \(z=\kappa'/\kappa\) and \(D_ze_{\pm,j}=z^je_{\pm,j}\).
Thus, \(D_zA_\kappa(x)D_z^{-1}=A_{\kappa'}(x)\)
for \(x\in K_1\).
We consider \(\theta^2=1\), with \(c_0=1\).
Choose linear extensions \(A\), with \(A(R)=\kappa\in\mu_d\)
and \(A(J)=\xi\), where \(\xi^2=s\).
Since \(K_1/T_1\simeq C_d\times C_2\),
\citeby[Corollary~6.17]{IsaacsCT} gives all \(2d\) characters
\(\chi_{\kappa,\xi}\) over \(\theta\), with
\(\chi_{\kappa,\xi}(R)=\kappa\) and \(\chi_{\kappa,\xi}(J)=\xi\).

Put \(\widetilde K_1=N_{\operatorname{GSp}(V_1)}(D_1)\).
Thus, \(\widetilde K_1=K_1\rtimes\{h_m:m\in\F_q^\times\}\)
on \(V_1=K\oplus K\).
By \hyperref[symp:posmatrix]{the matrices \(A\)}, we write \(\theta_0=\theta|_{\F_q^\times}\).
\phantomsection\label{symp:possim}
Put \(A(h_m)e_{+,j}=\theta_0(m)e_{+,j}\)
and \(A(h_m)e_{-,j}=e_{-,j}\).
\(A(h_m)A(R)=A(R)A(h_m)\).
\(A(h_m)W_sA(h_m)^{-1}=A(t_m)W_s\).
Write \hyperref[symp:possim]{\(A(h_m)\)} for \(m\in\F_q^\times\).
\(A(h_m)A(h_n)=A(h_{mn})\)
and \(A|_{K_1}\) is the preceding representation \(A\).
Thus, we choose \(A\) on \(\widetilde K_1\).
Thus, \(zI=t_{z^{-1}}h_{z^2}\)
and \(A(zI)=\theta_0(z)I\) for \(z\in\F_q^\times\).
We consider nontrivial quadratic \(\theta\), with \(\theta^2=1\).
Since \((q^d-1)/(q-1)\) is odd, \(\theta_0^2=1\ne\theta_0\).
Choose \hyperref[symp:posmatrix]{\(A\)} with \(c_0=1\)
and \hyperref[symp:possim]{\(A(h_m)\)} on \(\mathbb K^2\).
\(\operatorname{Spec}(W_s)=\{\xi,-\xi\}\), with \(\xi^2=s\).
Choose \(m\notin(\F_q^\times)^2\), with \(\theta_0(m)=-1\).
\(A(h_m)\ker(W_s-\xi I)=\ker(W_s+\xi I)\).
Thus, \(\chi_A\in\Irr(\widetilde K_1)\)
and \(\chi_A|_{K_1}=\chi_{\kappa,\xi}+\chi_{\kappa,-\xi}\).
We consider \(\theta=1\), with \(A(h_m)=1\).
Thus, we choose each linear extension \(\chi_{\kappa,\xi}\)
separately on \(\widetilde K_1\).
Since \(\widetilde K_1/K_1\simeq\F_q^\times\), the
\hyperref[lem:detfiber]{cyclic-quotient formulas} give
\(\Irr(\widetilde K_1\mid\chi)=\{\chi_A(\delta\circ\mu):\delta\in\Irr(\F_q^\times)\}\)
for each constituent \(\chi\) of \(\chi_A|_{K_1}\).

Alternatively, we consider \(d=2e\)
and \((H_1,B_1)\in\{(K_1,T_1),(\widetilde K_1,\widetilde T_1)\}\).
\(\widetilde K_1=\langle\widetilde T_1,v\rangle\)
and \(H_1/B_1\simeq C_d\).
We fix \(\theta\in\Irr(B_1)\)
and \(c_0=|\theta^{\langle q\rangle}|\), with \(c_0\mid d\).
Put \(I_\theta=\langle B_1,v^{c_0}\rangle=(H_1)_\theta\).
By \hyperref[symp:exactnegpower]{\(v^d=t_{-1}\)}, we choose \(\widehat\theta_\nu(v^{c_0})=\nu\),
with \(\nu^{d/c_0}=s=\theta(-1)\).
\(\theta^{q^{c_0}}=\theta\).
Thus, we consider every \(\widehat\theta_\nu\in\Irr(I_\theta)\)
with the indicated value \(\nu\).
Choose \(\xi\in\mu_{2d}\), with \(\xi^{c_0}=\nu\) and \(\xi^d=s\).
Choose the basis \(\{e_j:j\in\mathbb Z/c_0\mathbb Z\}\)
and \(P_0e_j=e_{j+1}\).
\phantomsection\label{symp:negmatrix}
Put \(A(t_b)e_j=\theta(b^{q^{-j}})e_j\)
and \(A(v)=\xi P_0\).
\(A(v)^{c_0}=\nu I\)
and \(A(v)^d=sI=A(t_{-1})\).
The line \(\mathbb Ke_0\) affords \(\widehat\theta_\nu\) on \(I_\theta\).
Thus, \(\chi_A=\operatorname{Ind}_{I_\theta}^{H_1}\widehat\theta_\nu\).
By \citeby[Theorem~6.11 and Corollary~6.17]{IsaacsCT},
\(\Irr(H_1)\) is indexed by \(\theta\) up to \(H_1\)-conjugacy
and \(\nu^{d/c_0}=\theta(-1)\).

We fix \(\widetilde\theta\in\Irr(\widetilde T_1)\)
and \(\theta=\widetilde\theta|_{T_1}\).
Put \(\widetilde c=|\widetilde\theta^{\langle q\rangle}|\)
and \(c_0=|\theta^{\langle q\rangle}|\).
Thus, we write \(\widetilde\theta^{q^{c_0}}/\widetilde\theta=\lambda\circ\mu\),
with \(\lambda\in\Irr(\F_q^\times)\).
Thus, \(\lambda(z^2)=1\) for \(z\in\F_q^\times\), since \(z^q=z\).
Thus, we obtain \(\lambda^2=1\).
Since \(q\) fixes \(\lambda\circ\mu\), \(\widetilde c\in\{c_0,2c_0\}\).
We consider \(\widetilde c=c_0\).
Thus, \(\chi_A|_{K_1}\in\Irr(K_1)\)
by the distinct weights \(\theta^{q^{-j}}\).
Alternatively, we consider \(\widetilde c=2c_0\)
and \(J_0=P_0^{c_0}\).
Thus, \(J_0^2=I\), \(J_0A(v)=A(v)J_0\)
and \(J_0A(t_b)=A(t_b)J_0\) for \(b\in T_1\).
Thus, we write \(V_\pm=\langle e_j\pm e_{j+c_0}:0\le j<c_0\rangle_{\mathbb K}\).
Given \(x\in K_1\), we write \(A_\pm(x)=A(x)|_{V_\pm}\).
Thus, \(\chi_A|_{K_1}=\chi_{A_+}+\chi_{A_-}\), with \(\chi_{A_\pm}\in\Irr(K_1)\).
Write the weights \(\theta^{q^{-j}}\) with multiplicity \(1\) in \(V_\pm\).
\(A(v)^{c_0}|_{V_\pm}=\pm\xi^{c_0}I\).
We consider odd \(q\)
and nontrivial quadratic \(\theta\), with \(c_0=1\).
Put \(N_T=(Q+1)(q-1)\)
and choose a generator \(\widetilde t\) of \(\widetilde T_1\).
Write \(\widetilde\theta(\widetilde t)=\zeta_{N_T}^k\), with \(\operatorname{ord}(\zeta_{N_T})=N_T\)
and \(k\in\mathbb Z/N_T\mathbb Z\).
Since \(|\mu(\widetilde t)|=q-1\), \(T_1=\langle\widetilde t^{q-1}\rangle\).
Thus, \(k\equiv(Q+1)/2\pmod{Q+1}\).
Thus, \((q-1)k\equiv N_T/2\pmod{N_T}\).
Write the quadratic character \(\lambda_2\in\Irr(\F_q^\times)\).
Consequently, \(\widetilde\theta^q/\widetilde\theta=\lambda_2\circ\mu\ne1\)
and \(\widetilde c=2\).

\subsectionanchor{symp:semilinear}
We fix \(h_a\in\mathbb Z\), \(\sigma_a\in\HH\)
and \(\delta_a\in\Irr(\F_q^\times)\).
Put \(a=(h_a,\sigma_a,\delta_a)\)
for the powers \(u^{h_a}\) of the fixed map \(u\).
Thus, we write \(\mathcal R_a(A)(x)=\delta_a(\mu(x))\sigma_a(A(u^{-h_a}xu^{h_a}))\).
Put \(h_{ab}=h_a+h_b\) and \(\sigma_{ab}=\sigma_a\sigma_b\).
\(\delta_{ab}(c)=\delta_a(c)\sigma_a(\delta_b(c^{\ell^{-h_a}}))\)
for \(c\in\F_q^\times\).
\(\mathcal R_{ab}=\mathcal R_a\circ\mathcal R_b\).
Write \(\delta_a=1\) on the isometry group \(K_1\).
With \(N'=N_0/p^{v_p(N_0)}\), we choose \(k_a\in\mathbb Z\) for \(\sigma_a|_{\mu_{N'}}\).
Thus, \(\sigma_a(z)=z^{p^{k_a}}\) for \(z\in\mu_{N'}\).
Choose \(k_a\) modulo \(\operatorname{ord}_{N'}(p)\).
Put \(\mathcal G_A=\{a:\mathcal R_a(A)\simeq A\}\)
and \(a_f=(f,1,1)\).
Choose \(S_a\) to be \(\sigma_a\)-semilinear.
Write the matrix relation \(\delta_a(\mu(x))S_aA(u^{-h_a}xu^{h_a})S_a^{-1}=A(x)\).
\(u^{h+f}=u^hR\) or \(u^{h+f}=u^hv\).

\begin{proposition}\label{symp:posfactor}
We consider {\rm \hyperref[symp:posmatrix]{\(A\)}
and \hyperref[symp:possim]{\(A(h_m)\)}}, with \(\theta^2\ne1\).
Thus, \(a\in\mathcal G_A\) exactly when
\phantomsection\label{symp:posreturn}
\(\theta^{\ell^{-h_a}\sigma_a}=\theta^{(-1)^{\epsilon_a}q^{j_a}}\)
and \(\delta_a=\theta_0^{\epsilon_a}\).
\((\epsilon_a,j_a)\in\{0,1\}\times\mathbb Z/c_0\mathbb Z\) is unique.
Choose operators \(S_a\), with \(S_aS_b=s^{\epsilon_a\epsilon_b}S_{ab}\)
and \(S_{a_f}=A(R)\).
Put \(s=(-1)^{b_0}\), with \(b_0\in\{0,1\}\).
\phantomsection\label{symp:posnormalized}
\(\widehat S_a\widehat S_b=(-1)^{b_0((p-1)/2)k_a\epsilon_b}\widehat S_{ab}\)
and \(\widehat S_{a_f}=A(R)\).
\end{proposition}
\begin{proof}
For nonquadratic \(\theta\), the orbits \(\theta^{\langle q\rangle}\) and
\((\theta^{-1})^{\langle q\rangle}\) are disjoint, giving unique \(\epsilon_a,j_a\).
The commuting power and coefficient actions make \(j_a\) additive modulo \(c_0\)
and \(\epsilon_a\) additive modulo \(2\).
Also, \(\theta_0^{\ell^{-h_a}\sigma_a}=\theta_0^{(-1)^{\epsilon_a}}\).

Since \(q=\ell^f\), \(d=m_0/\gcd(m_0,f)\), so
\((\mu_{m_0})^f=\mu_d\).
Choose \(\eta\in\mu_{m_0}\) with \(\eta^f=\kappa\).
Both roots are \(\HH\)-fixed, since \(m_0\mid p-1\).
Set \(S_a=\eta^{h_a}P_0^{-j_a}W_s^{\epsilon_a}\sigma_a\).
Here \(P_0^{-j_a}\) shifts \(e_{\pm,i}\) to \(e_{\pm,i-j_a}\),
and \(W_s\) exchanges the two signs.
The label identity therefore gives
\(\delta_a(\mu(x))S_aA(u^{-h_a}xu^{h_a})S_a^{-1}=A(x)\)
for \(x=t_b\), using
\(A(t_b)e_{\pm,i}=\theta(b^{\pm q^{-i}})e_{\pm,i}\).
For \(x=R,J\), use \(uR=Ru\), \(uJ=Ju\), \(P_0W_s=W_sP_0\), and the rational entries.
For \(x=h_m\), the only nontrivial case is \(\epsilon_a=1\), where
\(\theta_0(m)W_s\operatorname{diag}(\theta_0(m)^{-1},1)W_s^{-1}
=\operatorname{diag}(\theta_0(m),1)\).
Thus, \(S_a\) is the required transport on all generators.

The relation \(W_s^2=sI\) gives \(S_aS_b=s^{\epsilon_a\epsilon_b}S_{ab}\).
At \(a_f\), \(j_a=-1\), \(\epsilon_a=0\), hence
\(S_{a_f}=\eta^fP_0=\kappa P_0=A(R)\), also for \(c_0=1\).
Put \(\widehat S_a=\mathrm i^{b_0\epsilon_a}S_a\), with \(\mathrm i^2=-1\).
Since \(\sigma_a(\mathrm i)/\mathrm i=(-1)^{((p-1)/2)k_a}\) and
\(\mathrm i^{b_0(\epsilon_a+\epsilon_b-\epsilon_{ab})}s^{\epsilon_a\epsilon_b}=1\),
the normalized factor is \((-1)^{b_0((p-1)/2)k_a\epsilon_b}\).
The value at \(a_f\) is unchanged because \(\epsilon_{a_f}=0\).
\end{proof}

\begin{proposition}\label{symp:negfactor}
We fix \(H_1\in\{K_1,\widetilde K_1\}\)
in {\rm \hyperref[symp:negmatrix]{the representation \(A\)}}.
Thus, \(a\in\mathcal G_A\) exactly when
\phantomsection\label{symp:negreturn}
\(\theta^{\ell^{-h_a}\sigma_a}(\delta_a\circ\mu)=\theta^{q^{j_a}}\)
and \(\sigma_a(\nu)=\nu\).
\(j_a\in\mathbb Z/c_0\mathbb Z\) is unique.
Put \(s=(-1)^{b_0}\), with \(b_0\in\{0,1\}\).
\phantomsection\label{symp:negfactorformula}
Thus, \(S_aS_b=\left(\tfrac\ell p\right)^{b_0k_a(h_b+fj_b)}S_{ab}.\)
Thus, \(S_{a_f}=A(v)\)
and \(S_{a_f}^{d}=A(t_{-1})\).
\end{proposition}
\begin{proof}
Write the weight orbit \(\theta^{\langle q\rangle}\).
Thus, \(j_a\) is unique modulo \(c_0\).
Since \(uv=vu\) and \(\mu(v)=1\), \(\sigma_a(\nu)=\nu\).
On \(I_\theta\), choose \(\widehat\theta_\nu\).
Thus, \(\operatorname{Ind}_{I_\theta}^{H_1}\widehat\theta_\nu=\chi_A\).
Thus, \(a\in\mathcal G_A\)
exactly when \((\theta^{\ell^{-h_a}\sigma_a}(\delta_a\circ\mu),\sigma_a(\nu))=(\theta^{q^{j_a}},\nu)\).
Thus, \(j_{ab}=j_a+j_b\pmod{c_0}\), since \(\mu(t_b^q)=\mu(t_b)\).
We consider \(s=1\) and \(\eta\in\mu_{m_0}\), with \(\eta^f=\xi\).
Thus, \(\xi^d=1\) in \(\mu_d\).
Alternatively, we consider \(s=-1\), with even \(d\).
Thus, \(v_2(f)<v_2(m_0)\)
and \((2m_0,f)=(m_0,f)\).
Thus, \(\{z^f:z\in\mu_{2m_0}\}=\mu_{2d}\).
Thus, choose \(\eta\in\mu_{2m_0}\), with \(\eta^f=\xi\).
Suppose that \(\eta^{m_0}=1\).
Thus, \(\xi^d=\eta^{fd}=1\), contrary to \(\xi^d=-1\).
Thus, \(\eta^{m_0}=-1\).
Put \(\beta_a=\sigma_a(\eta)/\eta\) in both cases \(s\).
Write the Legendre symbol \(\left(\tfrac\ell p\right)\).
We find \(\beta_a=\left(\tfrac\ell p\right)^{b_0k_a}\).
Since \(m_0\mid p-1\), \(\eta^p/\eta=(-1)^{(p-1)/m_0}\)
when \(s=-1\).
Write the subgroup \((\F_p^\times)^2\) of \(\F_p^\times\), and \(\ell\in(\F_p^\times)^2\) exactly when \(m_0\mid(p-1)/2\).
Thus, \((-1)^{(p-1)/m_0}=\left(\tfrac\ell p\right)\).

Put \(\Delta_a=\xi/\sigma_a(\xi)\)
and \(E_ae_j=\Delta_a^je_j\), and \(\Delta_a^{c_0}=\nu/\sigma_a(\nu)=1\).
Thus, write \(E_a\) on indices \(j\in\mathbb Z/c_0\mathbb Z\).
Put \(S_a=\eta^{h_a}P_0^{-j_a}E_a\sigma_a\).
Then, by \hyperref[symp:negreturn]{the condition on \(\theta\)}, \(\delta_a(\mu(t_b))S_aA(u^{-h_a}t_bu^{h_a})S_a^{-1}=A(t_b)\).
\(E_aP_0E_a^{-1}=\Delta_aP_0\)
and \(\sigma_a(\xi)\Delta_a=\xi\).
Thus, \(S_aA(v)S_a^{-1}=A(v)\).
\(E_aP_0^{-j_b}=\Delta_a^{-j_b}P_0^{-j_b}E_a\) and \(\eta^{h_a}\sigma_a(\eta^{h_b})/\eta^{h_a+h_b}=\beta_a^{h_b}\).
\(\Delta_a\sigma_a(\Delta_b)=\Delta_{ab}\)
and \(E_a\sigma_a(E_b)=E_{ab}\).
\(S_aS_b=\beta_a^{h_b}\Delta_a^{-j_b}S_{ab}\), and \(\Delta_a=\beta_a^{-f}\).
Thus, \(S_aS_b=\hyperref[symp:negfactorformula]{\left(\tfrac\ell p\right)^{b_0k_a(h_b+fj_b)}}S_{ab}\).
\(\beta_a^{fc_0}=\sigma_a(\nu)/\nu=1\), and \(\beta_a^{f(j_b+c_0)}=\beta_a^{fj_b}\).
We consider \(a=a_f\), with \(j_a=-1\) and \(\Delta_a=1\).
Consequently, \(S_{a_f}=\eta^fP_0=\xi P_0=A(v)\).
By \hyperref[symp:exactnegpower]{\(v^d=t_{-1}\)}, \(S_{a_f}^d=A(t_{-1})\).\qedhere
\end{proof}


\subsectionanchor{symp:common}
We fix odd \(q=\ell^f\).
Choose the quadratic character \(\varepsilon_q:\F_q\to\{0,1,-1\}\), with \(\varepsilon_q(0)=0\).
Put \(q^*=\varepsilon_q(-1)q\).
Choose \(\zeta\in\mu_\ell\), with \(\operatorname{ord}(\zeta)=\ell\).
Write \(\omega(x)=\zeta^{\operatorname{Tr}_{\F_q/\F_\ell}(x)}\).
Then, the Gauss sum is
\(G_q=\sum_{x\in\F_q}\varepsilon_q(x)\omega(x).\)
Thus, we put \(M_G=\operatorname{lcm}(\ell,N',4,2d)\)
and choose \(k_\sigma\ge0\) with \(\sigma(z)=z^{p^{k_\sigma}}\) on \(\mu_{M_G}\) for \(\sigma\in\HH\).

\begin{lemma}\label{symp:gausssign}
We fix the quadratic torus character \(\theta\), with \(\theta^2=1\ne\theta\),
and its extension value \(\xi\).
Write \(\xi=\widehat\theta(J)\) for odd \(d\),
or \(\xi=\widehat\theta(v)\) for \(d=2e\).
Thus, \(\sigma(\xi)/\xi=\sigma(G_q)/G_q=(q^*/p)^{k_\sigma}\)
for \(\sigma\in\HH\).
\end{lemma}
\begin{proof}
By \citeby[Corollary~2.3]{ConradGauss}, \(G_q^2=q^*\).
By \citeby[Lemma~4.3]{SpinSFT}, \(\sigma(G_q)/G_q=(q^*/p)^{k_\sigma}\).
At \(d=1\), this is the sign \(\gamma_{\lambda,\sigma}\delta_{\lambda,\sigma}\)
for a nontrivial quadratic \(\lambda\in\Irr(T)\)
by \citeby[Lemma~14.2]{SpinSFT}.
If \(d\) is odd, \(\xi^2=\varepsilon_q(-1)\) and \(q\) is a square modulo \(p\).
Thus, \(\xi^{p-1}=\varepsilon_q(-1)^{(p-1)/2}=(q^*/p)\).
If \(d=2e\), put \(m=(p-1)/d\) and \(A\equiv(q-1)/2\bmod2\).
Then, \(\xi^d=(-1)^{(q^e+1)/2}=(-1)^{1+Ae}\).
\((q/p)=(-1)^m\) and \((-1/p)=(-1)^{em}\).
Consequently, \(\xi^{p-1}=(-1)^{m(1+Ae)}=(q^*/p)\).
In both cases, \(\xi\in\mu_{M_G}\), so
\(\sigma(\xi)/\xi=(\xi^{p-1})^{\sum_{j=0}^{k_\sigma-1}p^j}\).
Thus, the ratio is \((q^*/p)^{k_\sigma}\).\qedhere
\end{proof}

\begin{lemma}\label{symp:tensor}
We fix finite \(H\) and \(w\in\mathbb Z_{\ge0}\).
Choose a splitting field \(\mathbb F\), with \(\operatorname{char}\mathbb F=0\).
Write \(r=|\Irr(H)|,\ \Irr(H)=\{\chi_i:1\le i\le r\}\)
and \(\rho_i:H\to\operatorname{GL}_{\mathbb F}(V_i)\), with \(\operatorname{tr}\rho_i=\chi_i\).
With \(G_w=H^w\rtimes\mathfrak S_w\), we choose \(m_i\in\mathbb Z_{\ge0}\), with \(\sum_i m_i=w\),
and partitions \(\lambda_i\vdash m_i\).
Let \(S^{\lambda_i}\) be the Specht module over \(\Q\).
\phantomsection\label{symp:wreathdeg}
By {\rm \citeby[Theorem~4.3.34]{JamesKerber}}, the distinct labels
\((\mathbf m,\boldsymbol\lambda)\) parametrize \(\Irr(G_w)\), with
\(\psi_{\mathbf m,\boldsymbol\lambda}(1)=\frac{w!}{\prod_i m_i!}
\prod_i\bigl((\dim_{\mathbb F}V_i)^{m_i}\dim_{\Q}S^{\lambda_i}\bigr)\).
We fix homomorphisms \(\pi:\Gamma\to\mathfrak S_w\)
and \(\sigma:\Gamma\to\Aut(\mathbb F)\).
Put \(aj=\pi(a)(j)\) for \(a\in\Gamma\) and fix \(\mathbb F\)-spaces \(W_j\) at positions \(j\in\{1,\ldots,w\}\).
Choose \(\sigma_a\)-semilinear maps \(T_{a,j}:W_j\xrightarrow{\sim}W_{aj}\),
with \(\sigma_a\sigma_b=\sigma_{ab}\).
We suppose that \(T_{a,bj}T_{b,j}=\alpha_j(a,b)T_{ab,j}\),
with \(\alpha_j(a,b)\in\mathbb F^\times\).
Thus, we put \(T_a\) on \(\bigotimes_jW_j\), with
\(T_aT_b=(\prod_j\alpha_j(a,b))T_{ab}\).
We include maps \(T_{a,j}\) between different factors \(W_j,W_{aj}\).
\(\Pi_\pi\Pi_\tau=\Pi_{\pi\tau}\).
\end{lemma}
\begin{proof}
By \citeby[Theorem~4.3.34]{JamesKerber}, take
\(\mathcal V_{\mathbf m,\boldsymbol\lambda}=\operatorname{Ind}_{I_{\mathbf m}}^{G_w}\mathcal E_{\mathbf m,\boldsymbol\lambda}\),
where \(I_{\mathbf m}=H^w\rtimes\prod_i\mathfrak S_{m_i}\) and
\(\mathcal E_{\mathbf m,\boldsymbol\lambda}=\widehat U_{\mathbf m}\otimes_{\Q}\mathcal S_{\boldsymbol\lambda}\).
In this model, \(\widehat U_{\mathbf m}\) extends \(\bigotimes_i V_i^{\otimes m_i}\)
by factor permutations \(\Pi_\pi\), and
\(\mathcal S_{\boldsymbol\lambda}=\bigotimes_{i,\Q}S^{\lambda_i}\).
At \(w=0\), the model is \(\mathbb F\).
On \(\bigotimes_j W_j\), put \(T_a(\bigotimes_jw_j)=\bigotimes_j T_{a,a^{-1}j}w_{a^{-1}j}\).
The factor at position \(abj\) under \(T_aT_b\) is
\(T_{a,bj}T_{b,j}w_j=\alpha_j(a,b)T_{ab,j}w_j\), so
\(T_aT_b=(\prod_j\alpha_j(a,b))T_{ab}\).
On \(\mathcal S_{\boldsymbol\lambda}\), permutations satisfy \(\Pi_a^{\mathcal S}\Pi_b^{\mathcal S}=\Pi_{ab}^{\mathcal S}\).
Thus, \(B_a=T_a\otimes_{\Q}\Pi_a^{\mathcal S}\) has the same multiplier.
Write \(I=I_{\mathbf m}\) and \(\mathcal E=\mathcal E_{\mathbf m,\boldsymbol\lambda}\).
If \(a\in\Aut(G_w)\), put \(I_a=a(I)\) and let
\(B_a:\mathcal E\to\mathcal E_a\) satisfy \(B_a\rho(i)=\rho_a(a(i))B_a\).
Then, the induced map is \(\widehat B_a(g\otimes v)=a(g)\otimes B_av\).
In coset coordinates \(a(g)=g'i_a\), it is \(g'\otimes\rho_a(i_a)B_av\).
By the formulas for \(\widehat B_a,\widehat B_b\) on pure tensors,
\(\widehat B_a\widehat B_b=(\prod_j\alpha_j(a,b))\widehat B_{ab}\).
If \(a^m=\operatorname{Int}(g_0)\), then
\(\widehat B_{a^m}(g\otimes v)=g_0gg_0^{-1}\otimes B_{a^m}v\).\qedhere
\end{proof}

We fix odd \(q\) and \(C=\F_q^\times\).
Choose finite groups \(\widetilde H_i\), indexed by \(1\le i\le t\)
and maps \(\mu_i:\widetilde H_i\twoheadrightarrow C\), with \(H_i=\ker\mu_i\).
Let \(z_i:C\hookrightarrow Z(\widetilde H_i)\) be scalar embeddings,
with \(\mu_i(z_i(c))=c^2\) for \(c\in C\).
Put \(H_0=\prod_iH_i\)
and \(H^\dagger=\{(g_i)\in\prod_i\widetilde H_i:\mu_i(g_i)=\mu_j(g_j)\text{ for all }i,j\}\).
Choose irreducible \(A_i:\widetilde H_i\to\operatorname{GL}(V_i)\)
and \(\chi_i=\operatorname{tr}A_i\).
By \hyperref[lem:detfiber]{the quotient formulas for \(H_i\)}, \(\chi_i|_{H_i}=\sum_{j=1}^{t_i}\chi_{i,j}\),
with distinct \(\chi_{i,j}\in\Irr(H_i)\) and \(t_i\in\{1,2\}\), from the scalars \(z_i(c)\).
We fix a factor \(i\) with two constituents \(\chi_i^+,\chi_i^-\).
\(\chi_i(\varepsilon_q\circ\mu_i)=\chi_i\).
Choose an intertwiner \(Y_i\), with
\(Y_iA_i(g)=\varepsilon_q(\mu_i(g))A_i(g)Y_i\).
By Schur's lemma for \(A_i\), \(Y_i^2=c_iI\), with \(c_i\ne0\).
Choose \(b_i^2c_i=1\)
and put \(X_i=b_iY_i\).
Thus, \(X_i^2=I\)
and \(X_iA_i(g)=\varepsilon_q(\mu_i(g))A_i(g)X_i\).
Put \(X_i=\xi^{-1}W_s\)
in the positive quadratic model \(A_i\).
Put \(X_i=P_0^{c_0}\)
in the negative model \(\widetilde c=2c_0\).
Put \(\mathcal V=\bigotimes_iV_i\)
and \(\widehat X_i=I\otimes\cdots\otimes X_i\otimes\cdots\otimes I\).
On \(\prod_i\widetilde H_i\), we put \(A=\bigotimes_iA_i\).
\(\widehat X_i^2=I\) and \(\widehat X_i\widehat X_j=\widehat X_j\widehat X_i\).

\begin{proposition}\label{symp:fiber}
First, we consider \(k>0\), with \(\chi_i|_{H_i}=\chi_i^++\chi_i^-\) for \(1\le i\le k\).
\(\chi_i|_{H_i}\in\Irr(H_i)\) for \(i>k\).
We fix \(\eta=(\eta_2,\ldots,\eta_k)\in\{1,-1\}^{k-1}\).
Thus, we put \(\mathcal V_\eta=\{v\in\mathcal V:\widehat X_1\widehat X_jv=\eta_jv, 2\le j\le k\}\).
\(\mathcal V|_{H^\dagger}=\bigoplus_\eta\mathcal V_\eta\)
has \(2^{k-1}\) distinct irreducible constituents.
Alternatively, we consider \(k=0\), with \(\mathcal V_\varnothing=\mathcal V\)
and \(\mathcal V|_{H^\dagger}\) irreducible.
Choose \(\sigma_a\)-semilinear isomorphisms \(S_a:\mathcal V\xrightarrow{\sim}\mathcal V\),
with \(S_a(\mathcal V_\eta)=\mathcal V_\eta\).
\((S_a|_{\mathcal V_\eta})(S_b|_{\mathcal V_\eta})
=\alpha(a,b)S_{ab}|_{\mathcal V_\eta}\)
whenever \(S_aS_b=\alpha(a,b)S_{ab}\).
\end{proposition}
\begin{proof}
If \(k>0\), let \(V_i^\pm=\ker(X_i\mp I)\) for \(1\le i\le k\).
An element \(g_i\in\widetilde H_i\) with nonsquare multiplier exchanges \(V_i^+,V_i^-\), so both are nonzero.
Thus, \(V_i^\pm\) afford \(\chi_i^\pm\).
Given \(\epsilon\in\{1,-1\}^k\), put \(V_\epsilon=(\bigotimes_{i=1}^kV_i^{\epsilon_i})\otimes\bigotimes_{i>k}V_i\).
Hence, \(\mathcal V|_{H_0}=\bigoplus_\epsilon V_\epsilon\) is multiplicity free.
Given \(g\in H^\dagger\) with common multiplier \(m\), conjugation by \(A(g)\) gives \(\varepsilon_q(m)\widehat X_i\) from \(\widehat X_i\).
Thus, \(A(g)V_\epsilon=V_{\varepsilon_q(m)\epsilon}\), with both signs of \(\varepsilon_q(m)\) attained by surjectivity.
With \(\eta_j=\epsilon_1\epsilon_j\), the eigenspace \(\mathcal V_\eta=V_\epsilon\oplus V_{-\epsilon}\) is \(H^\dagger\)-stable.
By \citeby[Theorem~6.2]{IsaacsCT}, each irreducible summand of \(\mathcal V_\eta\) restricts to a multiple of this \(H^\dagger\)-orbit.
Multiplicity \(1\) on \(H_0\) gives one summand for each \(\eta\), with distinct restrictions to \(H_0\).
If \(k=0\), \(\mathcal V\) is irreducible on \(H_0\), hence also on \(H^\dagger\).
If \(S_a,S_b\) stabilize \(\mathcal V_\eta\), then \(S_aS_b=\alpha(a,b)S_{ab}\) holds on \(\mathcal V_\eta\).
If \(S_a^m=\lambda A(g_0)\) with \(g_0\in H^\dagger\), then \((S_a|_{\mathcal V_\eta})^m=\lambda A(g_0)|_{\mathcal V_\eta}\).\qedhere
\end{proof}


\subsection{Semisimple elements}
\label{symp:dual}
Suppose that \(q\) is odd and let \(H=\operatorname{SO}_{2n+1}(q)\) be dual to \(X\).
If \(\mathcal E(X,s)_{p'}\ne\varnothing\), Proposition~\ref{symp:scoverage}
places a conjugate of \(s\) in \(C_H(D)\).
For quasi-isolated \(s\ne1\), Proposition~\ref{symp:involutionindex}
gives the valuation of \([H:C_H(s)]\).
Put \(W_+=K\oplus K\), with
\(B_+((x,y),(x',y'))=\operatorname{Tr}_{K/\F_q}(xy'+yx')\).
Alternatively, we put \(W_-=L\), with
\(B_-(x,y)=\operatorname{Tr}_{L/\F_q}(xy^Q)\).
\(B_\tau(x,y)=B_\tau(y,x)\) for \(\tau\in\{1,-1\}\).
By the trace pairing \((x,y)\mapsto\operatorname{Tr}_{E/\F_q}(xy)\),
\(\operatorname{rad}(B_\tau)=0\), with \(E\in\{K,L\}\).
Then, we put \(W=W_0\perp W_1\perp\cdots\perp W_w\),
with \(\dim W_0=2r+1\) and \((W_i,\beta_i)\simeq(W_\tau,B_\tau)\).
Choose \(\beta_0\) on \(W_0\), with
\(\det[\beta_0]\equiv\det[\beta]\prod_i\det[\beta_i]^{-1}\pmod{(\F_q^\times)^2}\),
for the ambient form \(\beta\) on \(W\).
Thus, we write \(H=\operatorname{SO}(W,\beta)\).
Put \(t_b(x,y)=(bx,b^{-1}y)\) on \(W_+\), with \(b\in K^\times\).
\(B_+(t_bu,t_bv)=B_+(u,v)\)
and \mbox{\(\det(t_b)=N_{K/\F_q}(b)N_{K/\F_q}(b^{-1})=1\)}.
Alternatively, we put \(t_b(x)=bx\) on \(W_-\), with \(b^{Q+1}=1\).
\mbox{\(B_-(t_bx,t_by)=B_-(x,y)\)
and \(\det(t_b)=N_{L/\F_q}(b)=N_{K/\F_q}(b^{Q+1})=1\).}
Thus, we write \(T_\tau=\{t_b\}\) on \(W_\tau\), with \(|T_\tau|=q^e-\tau\).
Choose \(D_\tau\in\Syl_p(T_\tau)\), with \(|D_\tau|=p^a\).
Choose fixed isometries \(j_i:W_\tau\xrightarrow{\sim}W_i\).
Put \(T_i=j_iT_\tau j_i^{-1}\) and \(D_i=j_iD_\tau j_i^{-1}\).
Put \(\pi|_{W_i}=j_{\pi(i)}j_i^{-1}\) and \(\pi|_{W_0}=I\), for \(\pi\in\mathfrak S_w\).
\(\det(\pi)=(\operatorname{sgn}\pi)^{2e}=1\).
Thus, we put \(P=D\rtimes U\le H\), with \(D=\prod_iD_i\) and \(U\in\Syl_p(\mathfrak S_w)\).
\(|H|=q^{n^2}\prod_{i=1}^n(q^{2i}-1)\).
By Proposition~\ref{symp:charbase}, \(v_p(|H|)=aw+v_p(w!)=v_p(|P|)\) and \(P\in\Syl_p(H)\).
We consider \(g\in C_{\operatorname O(W,\beta)}(D)\).
Then, by Theorem~\ref{symp:localshape}, \(g(W_i)=W_i\) and \(g(W_0)=W_0\).
\(C_{\operatorname O(W_i,\beta_i)}(D_i)=T_i\),
from \(m_{b_+,b_-}(x,y)=(b_+x,b_-y),b_+b_-=1\) on \(W_+\)
and \(m_b(x)=bx,b^{Q+1}=1\) on \(W_-\).
\(\det(g|_{W_i})=1\) for \(1\le i\le w\).
Thus, \(g\in H\) exactly when \(\det(g|_{W_0})=1\).
\phantomsection\label{symp:dualcentral}
Thus, \(C_H(D)=\operatorname{SO}(W_0,\beta_0)\times\prod_iT_i\),
with \(\operatorname{SO}(W_0,\beta_0)\simeq\operatorname{SO}_{2r+1}(q)\).
We include \(r=0\), with \(\operatorname{SO}_1(q)=1\).

\begin{proposition}\label{symp:scoverage}
We fix \(\chi\in\Irr_{p'}(X)\) and semisimple \(s\in H\), with \(\chi\in\mathcal E(X,s)\).
\(h^{-1}sh=(s_0;t_1,\ldots,t_w)\in{\rm \hyperref[symp:dualcentral]{C_H(D)}}\)
for some \(h\in H\).
\(t_i=t_{u(i)}\) for \(u\in U\).
\(p\nmid|\operatorname{SO}_{2r+1}(q)|.\)
\end{proposition}
\begin{proof}
Put \(\widetilde X=\operatorname{GSp}_{2n}(q)\)
and \(\rho\in\Irr(\widetilde X)\), with \(\langle\rho|_X,\chi\rangle_X>0\).
By Corollary~\ref{symp:alllifts}, \(p\nmid\rho(1)\).
Write \(\widetilde{\mathbf H}=\operatorname{GSpin}_{2n+1}\)
and \(\mathbf H=\operatorname{SO}_{2n+1}\), with Frobenius \(F\), and we put \(\widetilde H=\widetilde{\mathbf H}^{F}\) and \(H=\mathbf H^F\).
Write the central map \(\pi:\widetilde{\mathbf H}\twoheadrightarrow\mathbf H\),
with \(Z=\ker\pi\simeq\mathbb G_m\).
Choose the Jordan pair \((\widetilde s,\varphi)\) for \(\rho\),
with semisimple \(\widetilde s\in\widetilde H\).
\(\varphi\in\mathcal E(C_{\widetilde H}(\widetilde s),1)\)
and \(\rho(1)=[\widetilde H:C_{\widetilde H}(\widetilde s)]_{\ell'}\varphi(1)\)
by \citeby[\S6.2, proof of Lemma 6.5]{FeitMS}.
By \citeby[Proposition~3.17(b)]{SpaethDII}, \(s\) is \(H\)-conjugate
to \(\pi(\widetilde s)\). \citeby{LangFF} gives \(H^1(F,Z)=1\).
Thus, \(\pi(\widetilde H)=H\).
Since \(p\ne\ell\), \(p\nmid[\widetilde H:C_{\widetilde H}(\widetilde s)]\)
and \(p\nmid\varphi(1)\).
Choose \(\widetilde P\in\Syl_p(C_{\widetilde H}(\widetilde s))\).
\(\widetilde P\in\Syl_p(\widetilde H)\).
Thus, \(\pi(\widetilde P)\in\Syl_p(H)\).
Choose \(h\in H\), with \(h^{-1}\pi(\widetilde P)h=P\), and we put \(s'=h^{-1}\pi(\widetilde s)h\).
Thus, \(s'\in C_H(P)\le C_H(D)\).
By \hyperref[symp:dualcentral]{\(C_H(D)\)}, we write \(s'=(s_0;t_1,\ldots,t_w)\).
\(u^{-1}s'u=s'\) for \(u\in U\).
Thus, \(t_i=t_{u(i)}\) for \(1\le i\le w\).
Since \(r<e\), every \(q^{2j}-1\) with \(1\le j\le r\) is prime to \(p\).
Thus, \(v_p(|\operatorname{SO}_{2r+1}(q)|)=0\).
\end{proof}

\begin{proposition}\label{symp:involutionindex}
We consider quasi-isolated \(s\in H\setminus\{1\}\) and put \(W_-=\ker(s+I)\), \(W_+=\ker(s-I)\)
and \(\dim W_-=2A,\dim W_+=2B+1\).
Write the type \(\epsilon\in\{1,-1\}\) of \(W_-\), with \(A+B=n\).
Put \(A_0=\lfloor A/e\rfloor\) and \(B_0=\lfloor B/e\rfloor\) and put \(m=A_0-1\) when \(e\mid A\) and \(\epsilon\ne\tau^{A_0}\).
Alternatively, we put \(m=A_0\) when \(e\nmid A\) or \(\epsilon=\tau^{A_0}\).
\phantomsection\label{symp:indexcrit}
\(\mathcal E(X,s)_{p'}\ne\varnothing\)
exactly when \(m+B_0=w\) and \(p\nmid\binom wm\).
We consider \(\chi\in\mathcal E(X,s)\)
and an ambient Jordan pair \((\widetilde s,\varphi)\) above \(\chi\).
We suppose that \(m+B_0=w\) and \(p\nmid\binom wm\).
\(p\nmid\chi(1)\) exactly when \(p\nmid\varphi(1)\).
\end{proposition}
\begin{proof}
By \citeby[\S14]{TaylorSymp}, \(s^2=1\).
Put \(C_0=C_{\mathbf H}(s)^{\circ F}\). By
\citeby[proof of Proposition~3.5]{CabanesSpathTypeC},
\(C_0=\operatorname{SO}_{2A}^{\epsilon}(q)\times
\operatorname{SO}_{2B+1}(q)\) and \([C_H(s):C_0]=2\).
The odd-prime lifting formula gives
\(v_p(q^A-\epsilon)=a+v_p(A/e)\) if
\(e\mid A\) and \(\epsilon=\tau^{A/e}\), and zero otherwise.
Counting the multiples of \(e\) in the remaining order factors
\(q^{2i}-1\) therefore gives
\(v_p(|\operatorname{SO}_{2A}^{\epsilon}(q)|)=am+v_p(m!)\),
including \(A=1\). Similarly,
\(v_p(|\operatorname{SO}_{2B+1}(q)|)=aB_0+v_p(B_0!)\).
By Proposition~\ref{symp:charbase},
\(\Delta:=v_p([H:C_0])
=a(w-m-B_0)+v_p(w!/(m!B_0!))\).
Since \(m+B_0\le w\), the factorial quotient is a positive integer.
Thus \(\Delta=0\) exactly when \(m+B_0=w\) and
\(p\nmid\binom wm\).

Choose a semisimple lift \(\widetilde s\in\widetilde H\) of \(s\).
By \citeby[Proposition~3.17(b)]{SpaethDII},
\(\pi(C_{\widetilde H}(\widetilde s))=C_0\); its kernel is
\(Z\), so \([\widetilde H:C_{\widetilde H}(\widetilde s)]=[H:C_0]\).
For an ambient Jordan pair \((\widetilde s,\varphi)\) above \(\chi\),
Corollary~\ref{symp:alllifts} and the Jordan degree formula give
\(\rho(1)=t\chi(1)=[H:C_0]_{\ell'}\varphi(1)\), with \(t\mid2\).
Hence \(v_p(\chi(1))=\Delta+v_p(\varphi(1))\).
Taking \(\varphi=1\) proves the existence assertion, and the same
identity gives the stated degree criterion when \(\Delta=0\).\qedhere
\end{proof}


\subsectionanchor{symp:source}
We fix odd \(q\), cuspidal \(\rho\in\Irr(\widetilde X)\)
and \(\widetilde X=\operatorname{GSp}(V)\).
Choose semisimple \(\widetilde s\), with \(\rho\in\mathcal E(\widetilde X,\widetilde s)\)
and quasi-isolated \(s=\pi(\widetilde s)\in H\).
Write the class \(\mathcal O_\rho\) and partition \(\lambda_\rho\)
from \citeby[Proposition~14.4 and Theorem~14.6]{TaylorSymp}.
Choose representatives \(\mathcal R_\rho\) for \(\widetilde X\backslash\mathcal O_\rho^F\)
and generalized Gelfand--Graev characters \(\Gamma_u\), with \(u\in\mathcal R_\rho\).
\(\sum_{u\in\mathcal R_\rho}\langle\Gamma_u,\rho\rangle_{\widetilde X}=1\)
and \(j\in2\mathbb Z_{>0}\) for every part \(j\) of \(\lambda_\rho\).
Thus, we put the unique \(\Gamma_\rho=\Gamma_u\), with \(\langle\Gamma_\rho,\rho\rangle_{\widetilde X}=1\).
Write the weights \(1-j,3-j,\ldots,j-1\) on each Jordan string \(L_j\).
\(V=\bigoplus_{k\text{ odd}}V[k]\).
Since \(\ell\ne2\), we write \(\mathfrak g=\mathfrak{sp}(V)\simeq\operatorname{Sym}^2(V)\).
\(\mathfrak g[k]=0\) for odd \(k\).
Put \(U=U_{\ge1}=U_{\ge2}\)
and \(q_2:U\to\mathfrak g[2]\), with \(\ker q_2=U_{\ge3}\).
Then, by \citeby[\S5, especially Lemma 5.15]{Taylor}, we put
\(\eta=\omega\circ\lambda_2\circ q_2\in\Irr(U)\), with \(\eta(1)=1\).
Choose opposite Jordan elements \(N_\pm\in\mathfrak g[\pm2]\)
and \(\lambda_2(x)=\operatorname{tr}(N_-x)\).
\(q_2(uu')=q_2(u)+q_2(u')\)
and \(\eta(uu')=\eta(u)\eta(u')\).
Thus, \(\Gamma_\rho=\operatorname{Ind}_U^{\widetilde X}\eta\),
without a subspace choice in \(\mathfrak g[1]=0\).
Choose a cyclotomic splitting field \(E\), with \(\mu_{2f\ell(q-1)}\subseteq E\),
and \(\mathcal V=\{F:\widetilde X\to E:F(ux)=\eta(u)F(x)\text{ for }u\in U\}\).
Given \(g,x\in\widetilde X\), we put \([A(g)F](x)=F(xg)\).
Since \(\langle\Gamma_\rho,\rho\rangle=1\), we choose the irreducible summand \(V_\rho\le\mathcal V\).
\(\operatorname{tr}(A(g)|_{V_\rho})=\rho(g)\).
Put \(W_\eta=\{v\in V_\rho:A(u)v=\eta(u)v\text{ for }u\in U\}\).
By \citeby[Lemma~5.2]{IsaacsCT} for \(\operatorname{Ind}_U^{\widetilde X}\eta\),
\(\dim_E W_\eta=1\).

We fix \(t\in\F_\ell^\times\)
and \(D(t)|_{V[k]}=t^{(k+1)/2}I\).
\((k+1)/2\in\mathbb Z\) for odd \(k\).
Since \(B(V[k],V[k'])=0\) unless \(k+k'=0\),
\(B(D(t)x,D(t)y)=tB(x,y)\).
Thus, \(\mu(D(t))=t\)
and \(D(t)D(t')=D(tt')\).
\(t^{(k+3)/2}/t^{(k+1)/2}=t\) on arrows \(V[k]\to V[k+2]\).
Thus, we find \(q_2(D(t)uD(t)^{-1})=tq_2(u)\).
\phantomsection\label{symp:Deta}
Thus, we obtain \(\eta(D(t)uD(t)^{-1})=\eta(u)^t\).
We interpret \(\eta(u)^t=\eta(u)^{n_t}\), with \(1\le n_t<\ell\) and \(\overline{n_t}=t\in\F_\ell\).
Write \(V=\mathop{\perp}_{j\text{ even}}(L_j\otimes W_j)\)
and \(B|_{L_j\otimes W_j}=J_j\otimes\beta_j\).
Choose alternating \(J_j\) over \(\F_\ell\)
and symmetric \(\beta_j\) on \(W_j\).
Choose \(b\in\F_q^\times\), with \(\varepsilon_q(b)=-1\).
By the top and bottom vectors \(e_r,N_+^{j-1}e_s\),
we write the Gram matrix \(M_j=(B(e_r,N_+^{j-1}e_s))_{r,s}\) of \(\beta_j\).
\(M_j\mapsto g^{\mathsf T}M_jg\)
under a basis matrix \(g\in\operatorname{GL}(W_j)\).
Thus, \(g^{\mathsf T}M_jg=\operatorname{diag}(1,\ldots,1,b_j)\) for some \(g\in\operatorname{GL}(W_j)\), with \(b_j\in\{1,b\}\).
Choose the maps \(N_\pm|_{L_j}\) and grading \(L_j=\bigoplus_k L_j[k]\) over \(\F_\ell\).
We consider odd \(f\) and choose \(b\in\F_\ell^\times\), with \(\varepsilon_\ell(b)=-1\).
\(\varepsilon_q(b)=\varepsilon_\ell(b)^f=-1\).
Thus, we write coordinate Frobenius \(v(x)=x^\ell\) and \(v^f=1\).
Alternatively, we consider even \(f\) and \(b\in\F_q^\times\).
Put \(v(x)=x^\ell\) on coordinates of coefficient \(1\),
and \(v(x)=b^{(\ell-1)/2}x^\ell\) on coordinates of coefficient \(b\).
Since \(b(b^{(\ell-1)/2})^2=b^\ell\),
\(B(vx,vy)=B(x,y)^\ell\).
\(v(V[k])=V[k]\)
and \(vN_-=N_-v\).
Thus, we obtain \(\lambda_2(q_2(vuv^{-1}))=\lambda_2(q_2(u))^\ell\).
By \(\operatorname{Tr}_{\F_q/\F_\ell}(z^\ell)=\operatorname{Tr}_{\F_q/\F_\ell}(z)\),
\(vUv^{-1}=U\) and \(\eta(vuv^{-1})=\eta(u)\).
\(vD(t)=D(t)v\) for \(t\in\F_\ell^\times\).
Put \(c=v^f\).
Since \(\prod_{i=0}^{f-1}(b^{(\ell-1)/2})^{\ell^i}=b^{(q-1)/2}=-1\),
\(c=-I\) on coordinates of coefficient \(b\), for even \(f\).
\(c=I\) on coordinates of coefficient \(1\),
and \(c=I\) throughout when \(f\) is odd.
Thus, \(c\in X\), \(c^2=I\)
and \(v^f(g)=cgc^{-1}\) on \(\widetilde X\).
\(v(c)=c\) and \(cD(t)=D(t)c\).
Write \(C=\F_q^\times\), \(F_\ell:m\mapsto m^\ell\)
and \(\delta^{\ell^{-h}\sigma}(m)=\sigma(\delta(F_\ell^{-h}(m)))\).
We fix triples \(a=(h_a,\sigma_a,\delta_a)\in\mathbb Z\times\HH\times\Irr(C)\).
Put \(ab=(h_a+h_b,\sigma_a\sigma_b,\delta_a\delta_b^{\ell^{-h_a}\sigma_a})\).

\begin{proposition}\label{symp:whittaker}
Choose \(\zeta\in\mu_\ell\), with \(\operatorname{ord}(\zeta)=\ell\),
and \(\sigma(\zeta)=\zeta^{t_\sigma}\), with \(t_\sigma\in\F_\ell^\times\).
We fix \(a=(h_a,\sigma_a,\delta_a)\), with \(h_a\in\mathbb Z\)
and \(\delta_a\in\Irr(\F_q^\times)\).
Write the stabilizer \(\Gamma_\rho=\{a:(\delta_a\circ\mu)\rho^{v^{-h_a}\sigma_a}=\rho\}\).
Write \(\kappa_\rho\in\{1,-1\}\), with \(A(c)|_{W_\eta}=\kappa_\rho I\),
and \(\gamma^f=\kappa_\rho^{-1}\), and we choose \(\sigma_a\)-semilinear operators \(T_a\) on \(V_\rho\).
\phantomsection\label{symp:sourcefactor}
\(T_aT_b=\alpha(a,b)T_{ab}\), with
\(\alpha(a,b)=\sigma_a(\delta_b)(t_{\sigma_a})^{-1}(\sigma_a(\gamma)/\gamma)^{h_b}\).
\(T_{(f,1,1)}=A(c)|_{V_\rho}\).
We consider odd \(f\) or \(v_2(f)<v_2(p-1)\).
Choose \(\gamma\) with \(\sigma(\gamma)=\gamma\) for \(\sigma\in\HH\).
\(v_2(f)<v_2(p-1)\) for even \(d\).
\end{proposition}
\begin{proof}
On \(\mathcal V\), define
\[
\begin{aligned}\relax
 [E_\delta F](x)&=\delta(\mu(x))F(x),&
 [F_vF](x)&=F(v^{-1}(x)),\\
 [S_\sigma F](x)&=\sigma(F(D(t_\sigma)^{-1}x)),&
 [L_cF](x)&=F(c^{-1}x).
\end{aligned}
\]
These maps preserve \(\mathcal V\): \(\mu|_U=1\), and
\(\eta(D(t)uD(t)^{-1})=\eta(u)^t\) compensates for the coefficient action.
The identities \(D(t_\sigma)D(t_\tau)=D(t_{\sigma\tau})\) and \(v(D(t))=D(t)\) give
\(S_\sigma S_\tau=S_{\sigma\tau}\) and \(S_\sigma F_v=F_vS_\sigma\).
Direct substitution gives
\phantomsection\label{symp:sourcecomm}
\[
 S_\sigma E_\delta=\sigma(\delta)(t_\sigma)^{-1}
 E_{\sigma(\delta)}S_\sigma,\qquad
 F_vE_\delta=E_{\delta^{\ell^{-1}}}F_v,\qquad
 F_v^f=L_cA(c).
\]
For the first identity, use
\(\mu(D(t_\sigma)^{-1}x)=t_\sigma^{-1}\mu(x)\);
the last identity is \(F(c^{-1}xc)=[L_cA(c)F](x)\).
Also, \(L_c\) commutes with the right action \(A\) and with
\(E_\delta,F_v,S_\sigma\), since \(\mu(c)=1\), \(v(c)=c\) and
\(D(t)c=cD(t)\).

Choose \(0\ne m\in V_\rho^*\) with \(mA(u)=\eta(u)m\), and identify
\(V_\rho\) with its multiplicity-one copy
\(\Phi_m(v)(g)=m(A(g)v)\) in \(\mathcal V\). Then
\(L_c\Phi_m=\Phi_{mA(c)^{-1}}=\kappa_\rho^{-1}\Phi_m\).
As \(\kappa_\rho\in\{1,-1\}\), this scalar equals \(\kappa_\rho\).
The rank-one projector
\(e_\eta=|U|^{-1}\sum_{u\in U}\eta(u)^{-1}A(u)\) also gives
\[
 \kappa_\rho=\operatorname{tr}(A(c)e_\eta)
   =|U|^{-1}\sum_{u\in U}\eta(u)^{-1}\rho(cu).
\]
Let \(\mathcal O=\{(\delta\circ\mu)\rho^{v^{-h}\sigma}\}\) and
\(\mathcal M=\bigoplus_{\rho'\in\mathcal O}V_{\rho'}\le\mathcal V\).
The commutation relations for \(L_c\) give the same scalar
\(\kappa_\rho\) on every summand.

On \(\mathcal M\), set \(T_a=E_{\delta_a}(\gamma F_v)^{h_a}S_{\sigma_a}\).
The identities
\(A(g)E_\delta=\delta(\mu(g))E_\delta A(g)\) and
\(A(g)F_v=F_vA(v^{-1}(g))\) give
\(T_a(V_\rho)=V_{(\delta_a\circ\mu)\rho^{v^{-h_a}\sigma_a}}\).
Moving \(E_{\delta_b}\) and \(\gamma^{h_b}\) through this product yields
\[
 T_aT_b=
 \sigma_a(\delta_b)(t_{\sigma_a})^{-1}
 \left(\frac{\sigma_a(\gamma)}{\gamma}\right)^{h_b}T_{ab},
 \qquad
 T_{(f,1,1)}=\gamma^fL_cA(c)=A(c).
\]
Thus the stated factor and the actual field power both hold.

For \(\kappa_\rho=1\), take \(\gamma=1\).
Otherwise, writing \(\mu_{p-1}=\langle z\rangle\), the equation
\((z^j)^f=-1\) is solvable precisely when
\(\gcd(f,p-1)\mid(p-1)/2\), equivalently
\(v_2(f)<v_2(p-1)\). This includes odd \(f\).
Such a root is fixed by \(\HH\), since \(\HH\) fixes \(\mu_{p-1}\).
Finally, if \(d\) is even, Lemma~\ref{red:field-root-normalization}
with \(m=2\) gives \(2^{1+v_2(f)}\mid p-1\), proving the last assertion.
\end{proof}

\begin{corollary}\label{symp:sourceinverse}
Put the quadratic twist \(x=(0,1,\varepsilon_q)\).
\(\alpha(a,x)/\alpha(x,a)=(q^*/p)^{k_a}\)
for \(a,x\in\Gamma_\rho\).
We consider odd \(d\) and
\(E_\varepsilon=E_{\varepsilon_q}.\)
Choose \(\xi^2=\varepsilon_q(-1)\)
and \(J_\rho=\xi E_\varepsilon\) on the orbit \(\mathcal M\).
\(J_\rho^2=\varepsilon_q(-1)I\)
and \(T_aJ_\rho=J_\rho T_a\).
\end{corollary}
\begin{proof}
By \hyperref[symp:sourcefactor]{\(\alpha(a,b)\)},
\(\alpha(a,x)=\varepsilon_q(t_{\sigma_a})^{-1}\) and \(\alpha(x,a)=1\).
\(\varepsilon_q(t_{\sigma_a})^{-1}=\varepsilon_q(t_{\sigma_a})\).
By Lemma~\ref{symp:gausssign}, \(\varepsilon_q(t_{\sigma_a})=(q^*/p)^{k_a}\).
Write a Levi coordinate \((a,g_0)\), with \(a\in\F_q^\times\)
and the second line \(\mu(g_0)/a\).
\(\varepsilon_q(\mu(g_0)/a)\rho(g_0)
=\varepsilon_q(a)((\varepsilon_q\circ\mu)\rho)(g_0)\).
Thus, we put \(E_\varepsilon=E_{\varepsilon_q}\) on \(V_\rho\oplus V_{(\varepsilon_q\circ\mu)\rho}\)
when \((\varepsilon_q\circ\mu)\rho\ne\rho\).
Choose \(E_\varepsilon\) on \(V_\rho\) when \((\varepsilon_q\circ\mu)\rho=\rho\).
\(E_\varepsilon^2=I\)
and \((\xi E_\varepsilon)^2=\varepsilon_q(-1)I\), with \(\xi\in\{1,i\}\).
By \hyperref[symp:sourcecomm]{\(S_\sigma E_\delta,F_vE_\delta\)},
\(T_aET_a^{-1}=\varepsilon_q(t_{\sigma_a})^{-1}E_\varepsilon\).
We consider odd \(d\).
\(\sigma_a(\xi)/\xi=\varepsilon_q(t_{\sigma_a})\)
by Lemma~\ref{symp:gausssign}.
Thus, \(T_a(\xi E_\varepsilon)T_a^{-1}=\xi E_\varepsilon\),
with \((\xi E_\varepsilon)^2=\varepsilon_q(-1)I\) as in \(J^2=t_{-1}\).\qedhere
\end{proof}

\begin{lemma}\label{symp:symbolcore}
We fix odd \(d\) and a classical symbol \(\Lambda=(A,B)\) and fix a \(d\)-hook \((i,i-d)\) in either row \(A,B\)
and the new symbol \(\Lambda'\).
Thus, \(\Delta(\Lambda')=\Delta(\Lambda)\)
and \(C(\Lambda')=C(\Lambda)\), for the ordinary core \(C(\Lambda)\).
\(\operatorname{rk}C(\Lambda)=(\Delta^2-1)/4\) in types \(B,C\),
and \(\operatorname{rk}C(\Lambda)=\Delta^2/4\) in type \(D\).
\end{lemma}
\begin{proof}
By \citeby[\S10.1]{ExcCravenCyclic}, \(\Delta(\Lambda')=\Delta(\Lambda)\).
The packed rows of \(C(\Lambda)\) are \(\varnothing\) and \(\{0,\ldots,|\Delta|-1\}\)
after a common shift of \(C(\Lambda)\), in the order given by \(\Delta\).
Thus, \(C(\Lambda')=C(\Lambda)\). By \citeby[\S10.1]{ExcCravenCyclic}, the rank is \(\lfloor\Delta^2/4\rfloor\).
For \(H_+\) and \(H_-\) in Proposition~\ref{symp:involutionindex}, the ranks are \(t(t+1)\) and \(u^2\).
The degenerate labels \((\Lambda,+),(\Lambda,-)\) for \(\Lambda=(A,A)\) both give rank \(0\).
By \citeby[Lemma~8.2]{RSST}, the odd-\(d\) unipotent series in classical types \(B,C,D\), outside \({}^3D_4\),
has a common \(1\)-cuspidal source.
\end{proof}

\begin{lemma}\label{symp:commoncore}
We fix \(\sigma:\Gamma\to\operatorname{Aut}(E)\)
and isotypic spaces \(\mathcal M=V\otimes_E L,\mathcal M'=V'\otimes_E L'\).
Choose \(\sigma_a\)-semilinear operators \(T_a,T'_a\) from the common cuspidal source \(\rho_0\in\Irr(K_0)\).
We suppose that \(T_aT_b=\alpha_0(a,b)T_{ab}\)
and \(T'_aT'_b=\alpha_0(a,b)T'_{ab}\), for \(a,b\in\Gamma\).
Choose \(\sigma_a\)-semilinear \(B_a:L\to L\) and \(B'_a:L'\to L'\).
\(T_a(1\otimes z)T_a^{-1}=1\otimes B_azB_a^{-1}\)
for \(z\in\operatorname{End}_E(L)\).
\(T'_a(1\otimes z')(T'_a)^{-1}=1\otimes B'_az'(B'_a)^{-1}\)
for \(z'\in\operatorname{End}_E(L')\).
Write the character operators \(A_a,A'_a\), with \(T_a=A_a\otimes B_a\) and \(T'_a=A'_a\otimes B'_a\).
Write the factors \(\alpha_V,\alpha_{V'},\alpha_L,\alpha_{L'}:\Gamma^2\to E^\times\) on \(V,V',L,L'\).
Thus, we find \(\alpha_V(a,b)/\alpha_{V'}(a,b)=\alpha_{L'}(a,b)/\alpha_L(a,b)\).
\end{lemma}
\begin{proof}
Choose bases of \(V,L\), and let \(C_a^V,C_a^L\) apply
\(\sigma_a\) to their coordinates.
Put \(R_a=T_a(C_a^V\otimes C_a^L)^{-1}\) and
\(Q_a=B_a(C_a^L)^{-1}\).
These maps are \(E\)-linear, and the stated conjugation identity gives
\[
 (1\otimes Q_a^{-1})R_a
 \in\operatorname{End}_{\,1\otimes\operatorname{End}_E(L)}(V\otimes_E L)
 =\operatorname{End}_E(V)\otimes1.
\]
The last equality follows from matrix units on \(L\).
Write this operator as \(P_a\otimes1\) and set \(A_a=P_aC_a^V\).
Then \(T_a=A_a\otimes B_a\); their common semilinearity makes the
tensor map well defined over \(E\).
The same argument applies to the primed spaces.
Multiplication on pure tensors gives
\(\alpha_V\alpha_L=\alpha_0=\alpha_{V'}\alpha_{L'}\),
which is the asserted ratio.
This cancels the entire common source factor, including
\(c_\gamma(a,b)=(\sigma_a(\gamma)/\gamma)^{h_b}\)
in \hyperref[symp:sourcefactor]{\(\alpha(a,b)\)}.
\end{proof}

We consider rank \(0\) and the Levi factor \(C=\F_q^\times\).
Put \(U=1\) and \(\mathcal V_0=\{F:C\to E\}\).
Put \([A_0(m)F](x)=F(xm)\) for \(m,x\in C\).
\(\mathcal V_0=\bigoplus_{\nu\in\Irr(C)}E F_\nu\), with \(F_\nu(x)=\nu(x)\).
Put \(D(t)=t\in C\)
and \(v(x)=x^\ell\) on \(C\).
Then, by \hyperref[symp:sourcecomm]{\(E_\delta,F_v,S_\sigma\)}, we put
\([E_\delta F](x)=\delta(x)F(x)\) and \([F_vF](x)=F(v^{-1}(x))\).
Put \([S_\sigma F](x)=\sigma(F(t_\sigma^{-1}x))\).
\(E_{\varepsilon_q}F_\nu=F_{\varepsilon_q\nu}\).
Thus, we include \(E_{\varepsilon_q}F_1=F_{\varepsilon_q}\)
and \(E_{\varepsilon_q}F_{\varepsilon_q}=F_1\).
By Corollary~\ref{symp:sourceinverse}, we put \(J_0=\xi E_{\varepsilon_q}\),
with \(J_0^2=\varepsilon_q(-1)I\).


\subsectionanchor{symp:principal}
Suppose that \(q\) is odd. Let \(\widetilde B=\widetilde T U_B\) be a split Borel of \(\widetilde X\).
Write \(\widetilde T\simeq(\F_q^\times)^{n+1}\), with coordinates \((a_1,\ldots,a_n;m)\).
Write the two entries \(a_i,m/a_i\) on plane \(i\), with \(\mu(t)=m\).
We fix \(\lambda\in\Irr(\widetilde T)\)
and \(\lambda(tu)=\lambda(t)\) for \(t\in\widetilde T,u\in U_B\).
Put \(I(\lambda)=\{F:\widetilde X\to E:F(bx)=\lambda(b)F(x)\text{ for }b\in\widetilde B\}\).
Thus, we put \([A_\lambda(g)F](x)=F(xg)\) on \(I(\lambda)\).
Put \(N=N_{\widetilde X}(\widetilde T)\)
and \(W=N/\widetilde T\simeq C_2^n\rtimes\mathfrak S_n\).
Write \(\Phi=\{\pm e_i\pm e_j:i<j\}\cup\{\pm2e_i\}\)
and positive roots \(\Phi^+\).
Choose a simple root \(\alpha\), its coroot \(\alpha^\vee:\F_q^\times\to\widetilde T\)
and reflection \(s_\alpha\in W\).
Choose Chevalley maps \(\varphi_\alpha:\operatorname{SL}_2(\F_q)\to\widetilde X\)
from a fixed pinning over \(\F_\ell\).
Put \(n_\alpha=\varphi_\alpha(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right))\)
and \(u_\alpha(t)=\varphi_\alpha(\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right))\).
Thus, \(n_\alpha^2=\alpha^\vee(-1)\)
and \(\mu(n_\alpha)=\mu(u_\alpha(t))=1\).
Put \([I_\alpha^\lambda F](x)=\sum_{t\in\F_q}F(n_\alpha u_\alpha(t)x)\).
Put \(U^\alpha=\langle U_\beta:\beta\in\Phi^+\setminus\{\alpha\}\rangle\).
Since \(s_\alpha(\Phi^+\setminus\{\alpha\})=\Phi^+\setminus\{\alpha\}\),
\(U_B=U^\alpha U_\alpha\) and \(n_\alpha U^\alpha n_\alpha^{-1}=U^\alpha\).
\(F(n_\alpha u_\alpha(t)zx)=F(n_\alpha u_\alpha(t)x)\) for \(z\in U^\alpha\).
\(u_\alpha(t)u_\alpha(s)=u_\alpha(t+s)\)
and \((I_\alpha^\lambda F)(zx)=(I_\alpha^\lambda F)(x)\) for \(z\in U_B\).
\((I_\alpha^\lambda F)(yx)=(s_\alpha\lambda)(y)(I_\alpha^\lambda F)(x)\)
for \(y\in\widetilde T\).
Thus, \(I_\alpha^\lambda:I(\lambda)\to I(s_\alpha\lambda)\).
\(I_\alpha^\lambda A_\lambda(g)=A_{s_\alpha\lambda}(g)I_\alpha^\lambda\).

\begin{lemma}\label{symp:rankone}
Put \(\theta=\lambda\circ\alpha^\vee\).
We consider \(\theta\ne1\), with \(I_\alpha^{s_\alpha\lambda}I_\alpha^\lambda=q\lambda(n_\alpha^2)I\).
Alternatively, we consider \(\theta=1\), with \(s_\alpha\lambda=\lambda\)
and
\(I_\alpha^{s_\alpha\lambda}I_\alpha^\lambda=qI+(q-1)I_\alpha^\lambda.\)
Put \(J_\alpha^\lambda=q^{-1/2}I_\alpha^\lambda\).
\(J_\alpha^{s_\alpha\lambda}J_\alpha^\lambda=\lambda(n_\alpha^2)I\) for \(\theta\ne1\).
We consider odd \(d\).
\(\sigma(\sqrt q)=\sqrt q\) for \(\sigma\in\HH\).
\end{lemma}
\begin{proof}
On the rank-one subgroup \(\varphi_\alpha(\operatorname{SL}_2(q))\),
\(I_\alpha^\lambda\) is \(q\) times the double-coset average at \(n_\alpha\). Thus, the Yokonuma relation in
\citeby[Theorem~6.1]{ThiemHeckeThesis} gives
\(I_\alpha^{s_\alpha\lambda}I_\alpha^\lambda=q\lambda(n_\alpha^2)I+S_\theta I_\alpha^\lambda\),
where \(S_\theta=\sum_{t\in\F_q^\times}\theta(t^{-1})\).
Thus, \(S_\theta=0\) for \(\theta\ne1\), and \(S_\theta=q-1\) for \(\theta=1\).
\((s_\alpha\lambda)(y)=\lambda(y)\theta(\alpha(y))^{-1}\) for \(y\in\widetilde T\).
Thus, write \(s_\alpha\lambda=\lambda\) and \(\lambda(n_\alpha^2)=\theta(-1)=1\) when \(\theta=1\).
Consider \(\theta\ne1\).
Thus, \(J_\alpha^{s_\alpha\lambda}J_\alpha^\lambda=\lambda(n_\alpha^2)I\).
We fix odd \(d\) and \(\xi^2=\varepsilon_q(-1)\).
By Lemma~\ref{symp:gausssign}, \((G_q/\xi)^2=q\)
and \(\sigma(G_q/\xi)=G_q/\xi\).
Choose \(\sqrt q\in\{G_q/\xi,-G_q/\xi\}\).
Thus, \(\sigma(\sqrt q)=\sqrt q\) for \(\sigma\in\HH\).\qedhere
\end{proof}

\begin{proposition}\label{symp:splitinertia}
Write \(\lambda(a_1,\ldots,a_n;m)=\nu(m)\prod_i\theta_i(a_i)\),
with \(\nu,\theta_i\in\Irr(\F_q^\times)\), and we choose \(\lambda\) in its orbit \(W\lambda\)
with \(\theta_i\in\{1,\varepsilon_q\}\cup\Theta\).
Put \(\Theta=\{\theta_i:\theta_i^2\ne1\}\),
with \(\Theta\cap\Theta^{-1}=\varnothing\).
With \(r_0=|\{i:\theta_i=1\}|\), we put \(r_\varepsilon=|\{i:\theta_i=\varepsilon_q\}|\) and \(r_\theta=|\{i:\theta_i=\theta\}|\).
\phantomsection\label{symp:splitroots}
\(W_\lambda=W(B_{r_0})\times W(D_{r_\varepsilon})\times\prod_{\theta\in\Theta}\mathfrak S_{r_\theta}\).
Put \(\mathcal R=\{\alpha\in\Phi:\lambda\circ\alpha^\vee=1\}\).
Thus, we find \(W_\lambda=\langle s_\alpha:\alpha\in\mathcal R\rangle=W(\mathcal R)\).
We include \(W(B_0)=W(D_0)=W(D_1)=\mathfrak S_0=1\).
\end{proposition}
\begin{proof}
A sign change in coordinate \(i\) sends \(a_i\) to \(m/a_i\),
hence replaces \(\theta_i\) by \(\theta_i^{-1}\) and \(\nu\) by \(\nu\theta_i\).
Thus, stabilizers permute equal nonquadratic labels, allow arbitrary sign changes
at trivial labels, and allow exactly the even sign changes at quadratic labels.
This gives \(W(B_{r_0})\times W(D_{r_\varepsilon})\times
\prod_{\theta\in\Theta}\mathfrak S_{r_\theta}\), also as in
\citeby[Proposition~5.5(b)--(c)]{CabanesSpathTypeC} at \(d=1\).
The coroot characters are
\(\lambda\circ(e_i-e_j)^\vee=\theta_i\theta_j^{-1}\),
\(\lambda\circ(e_i+e_j)^\vee=\theta_i\theta_j\), and
\(\lambda\circ(2e_i)^\vee=\theta_i\).
Their kernels therefore give root systems \(C_{r_0}\), \(D_{r_\varepsilon}\),
and \(A_{r_\theta-1}\), whose Weyl groups are precisely these stabilizer factors.
\end{proof}

Put \(\mathcal R^+=\mathcal R\cap\Phi^+\) and
\(\Gamma_\lambda=\{a:a\lambda\in W\lambda\}\).
The field map \(\phi(g)=(g_{ij}^\ell)_{ij}\) has \(\phi^f=1\), and
\((a\lambda)(t)=\delta_a(\mu(t))\sigma_a(\lambda(\phi^{-h_a}(t)))\)
for \(a=(h_a,\sigma_a,\delta_a)\).
Since \(\delta_a\circ\mu\) is trivial on coroots,
\(\mathcal R_{a\lambda}=\mathcal R\); these operations commute with \(W\).
Choose \(w_a\in W\) with \(w_a(a\lambda)=\lambda\).
The restoring elements form \(W_\lambda w_a\).
Since \(W_\lambda=W(\mathcal R)\) acts simply transitively on its chambers,
this coset contains a unique \(c(a)\) preserving \(\mathcal R^+\).
Both \(c(a)c(b)\) and \(c(ab)\) preserve \(\mathcal R^+\) and restore
\((ab)\lambda\), because
\(c(a)c(b)((ab)\lambda)=c(a)a(c(b)(b\lambda))=\lambda\).
Thus, \(c(ab)=c(a)c(b)\).

\begin{lemma}\label{symp:gallery}
Choose \(c=s_{\alpha_1}\cdots s_{\alpha_r}\), with \(r=\operatorname{length}(c)\)
and \(c\mathcal R^+=\mathcal R^+\), and we put \(\lambda_i=s_{\alpha_{i+1}}\cdots s_{\alpha_r}\lambda\)
and \(R_c^\lambda=J_{\alpha_1}^{\lambda_1}\cdots J_{\alpha_r}^{\lambda_r}\).
Put \(u_c=n_{\alpha_r}\cdots n_{\alpha_1}\)
and \([K_c^\lambda F](x)=F(u_cx)\) on \(I_N(\lambda)=\{F:N\to E:F(tx)=\lambda(t)F(x)\text{ for }t\in\widetilde T\}\).
\(I_N(\lambda)\simeq\operatorname{Ind}_{\widetilde T}^N\lambda\).
Thus, we write \(R_c^\lambda:I(\lambda)\to I(c\lambda)\)
and \(K_c^\lambda:I_N(\lambda)\to I_N(c\lambda)\).
We include \(r=0\), with \(u_1=1,R_1^\lambda=K_1^\lambda=I\).
We consider \(c_1,c_2\in W\), with \(c_i\mathcal R^+=\mathcal R^+\).
With \(t=u_{c_1c_2}^{-1}u_{c_2}u_{c_1}\in\widetilde T\), we put \(\beta=(c_1c_2\lambda)(t)\).
Thus, \(R_{c_1}^{c_2\lambda}R_{c_2}^{\lambda}=\beta R_{c_1c_2}^{\lambda}\)
and \(K_{c_1}^{c_2\lambda}K_{c_2}^{\lambda}=\beta K_{c_1c_2}^{\lambda}\).
\end{lemma}
\begin{proof}
By \citeby[\S4.1, Hypothesis~4.6]{FeitMS}, the lifts \(n_\alpha\)
satisfy braid relations of length \(m_{\alpha\beta}\).
By \citeby[Theorem~6.1]{ThiemHeckeThesis}, the operators \(I_\alpha^\lambda\)
satisfy the same relations on \(I(\lambda)\).
\(R_c^\lambda\) has the factor \(q^{-r/2}\) for every reduced word of length \(r\).
Thus, each reduced word gives \(u_c,R_c^\lambda,K_c^\lambda\).
Choose the ambient chamber \(\mathcal C\subset\mathbb R^n\)
and \(\mathcal D=\{x:\alpha(x)>0\text{ for }\alpha\in\mathcal R^+\}\).
\(\mathcal C,c^{-1}\mathcal C\subseteq\mathcal D\).
Since \(\mathcal D\) is convex, we consider reduced galleries \(\mathcal G\)
between \(\mathcal C,c^{-1}\mathcal C\) in \(\mathcal D\).
\(\mathcal G\) crosses \(H_\beta=\{x:\beta(x)=0\}\)
only for \(\beta\in\Phi\setminus\mathcal R\).
Put \(\beta_i=s_{\alpha_r}\cdots s_{\alpha_{i+1}}(\alpha_i)\).
Thus, \(\beta_i\notin\mathcal R\)
and \(\lambda_i\circ\alpha_i^\vee\ne1\).
Write the concatenation \(\mathcal G_2*(c_2^{-1}\mathcal G_1)\)
for \(c_1,c_2\), with every chamber in \(\mathcal D\).
We consider braid moves in rank \(2\)
and adjacent pairs \(s_\alpha s_\alpha\).
Since \(W\) has the Coxeter word property, \(c_1c_2\) has a reduced expression from \(\mathcal G_2*(c_2^{-1}\mathcal G_1)\).
We have that a braid move \(\mathcal G'\leftrightarrow\mathcal G''\) crosses the hyperplanes \(H_\beta\)
separating its endpoint chambers \(\mathcal C',\mathcal C''\subset\mathcal D\).
Write \(\lambda'=w\lambda\) at a pair \(s_\alpha s_\alpha\).
Thus, \(w^{-1}\alpha\notin\mathcal R\) and \(\lambda'\circ\alpha^\vee\ne1\).
By Lemma~\ref{symp:rankone}, \(J_\alpha^{s_\alpha\lambda'}J_\alpha^{\lambda'}=\lambda'(n_\alpha^2)I\)
at the character \(\lambda'\).
\(K_{s_\alpha}^{s_\alpha\lambda'}K_{s_\alpha}^{\lambda'}=\lambda'(n_\alpha^2)I\).
Put \(\mathcal P\) as the set of pairs \(s_{\alpha_P}s_{\alpha_P}\).
Write \(\nu_P=w_P\lambda\), with \(w_P\in W\), at \(P\in\mathcal P\).
Thus, \(\beta_R=\beta_N=\beta=\prod_{P\in\mathcal P}\nu_P(n_{\alpha_P}^2)\).
\(u_{c_2}u_{c_1}=u_{c_1c_2}t\) and that \(F(u_{c_2}u_{c_1}x)=(c_1c_2\lambda)(t)F(u_{c_1c_2}x)\)
for \(F\in I_N(\lambda)\).
Thus, \(\beta=(c_1c_2\lambda)(t)\)
for any reduced expression of \(c_1c_2\).\qedhere
\end{proof}

Put \(\mathcal I=\bigoplus_{\lambda'\in\Irr(\widetilde T)}I(\lambda')\)
and \(\mathcal I_N=\bigoplus_{\lambda'\in\Irr(\widetilde T)}I_N(\lambda')\).
On \(\mathcal I,\mathcal I_N\), we put \([E_aF](x)=\delta_a(\mu(x))\sigma_a(F(\phi^{-h_a}(x)))\).
Thus, substitution in \(E_aE_bF\) gives that \(E_aE_b=E_{ab}\),
with \(ab=(h_a+h_b,\sigma_a\sigma_b,\delta_a\delta_b^{\ell^{-h_a}\sigma_a})\).
\(\phi(n_\alpha)=n_\alpha\)
and \(\phi(u_\alpha(t))=u_\alpha(t^\ell)\) and \(\mu(n_\alpha)=\mu(u_\alpha(t))=1\).
By Lemma~\ref{symp:rankone}, we consider odd \(d\)
and \(\sigma(\sqrt q)=\sqrt q\) for \(\sigma\in\HH\).
Thus, \(E_aR_{c(b)}^{b\lambda}=R_{c(b)}^{ab\lambda}E_a\)
and \(E_aK_{c(b)}^{b\lambda}=K_{c(b)}^{ab\lambda}E_a\).
Put \(T_a=R_{c(a)}^{a\lambda}E_a\)
and \(T_{N,a}=K_{c(a)}^{a\lambda}E_a\), with \(a\in\Gamma_\lambda\).
Then, by Lemma~\ref{symp:gallery}, \(T_aT_b=\alpha_\lambda(a,b)T_{ab}\)
and \(T_{N,a}T_{N,b}=\alpha_\lambda(a,b)T_{N,ab}\).
Put \(u_a=u_{c(a)}\)
and \(t(a,b)=u_{ab}^{-1}u_bu_a\in\widetilde T\).
\(\alpha_\lambda(a,b)=\lambda(t(a,b))\).
Thus, we include the lifts \(u_a,u_b,u_{ab}\) in \(\alpha_\lambda(a,b)\).
Put \(a_f=(f,1,1)\), with \(a_f\lambda=\lambda\).
\(c(a_f)=1\), \(u_{a_f}=1\)
and \(E_{a_f}=I\).
Thus, we obtain \(T_{a_f}=T_{N,a_f}=I\).


\subsectionanchor{symp:multiplicity}
Put \(\mathcal H_\lambda=\operatorname{End}_{\widetilde X}(I(\lambda))\)
and \hyperref[symp:splitroots]{\(W_\lambda=W(\mathcal R)\)}.
\(Z(\operatorname{GSp}_{2n})\simeq\mathbb G_m\)
and \(Z(\operatorname{GSp}_{2n})=Z(\operatorname{GSp}_{2n})^\circ\).
By \citeby[\S4.1, (4.3)]{FeitMS}, we write the generators \(H_s\in\mathcal H_\lambda\)
on the Bruhat cells \(\widetilde B n_s\widetilde B\).
\(H_s^2=(q-1)H_s+qI\)
for simple reflections \(s\) of \(W(\mathcal R)\).
We consider an ambient simple root \(\alpha\in\mathcal R\).
Then, by Lemma~\ref{symp:rankone}, we deduce that \(H_{s_\alpha}=I_\alpha^\lambda\)
and \(H_{s_\alpha}^2=(q-1)H_{s_\alpha}+qI\).
We fix a simple root \(\beta\) of \(\mathcal R\)
and a chamber \(\mathcal C_\beta\) adjacent to \(H_\beta\).
Choose a minimal gallery \(\mathcal G\) to \(\mathcal C_\beta\)
in the chamber \(\mathcal D\) of \(\mathcal R\).
Thus, we choose an invertible link \(J_{\mathcal G}\)
with \(H_{s_\beta}=J_{\mathcal G}H_{s_\alpha}J_{\mathcal G}^{-1}\), for an ambient simple \(\alpha\).
Thus, we obtain \(H_{s_\beta}^2=(q-1)H_{s_\beta}+qI\).
We consider a second generator \(cH_{s_\beta}\) on \(\widetilde B n_{s_\beta}\widetilde B\).
\(c^2=1\) and \(c^2(q-1)=c(q-1)\)
under the quadratic relation \((cH_{s_\beta})^2=(q-1)cH_{s_\beta}+qI\).
Since \(q-1\ne0\), \(c=1\).
We consider the quadratic block \(D_r\), with \(r\ge2\), \(\alpha=e_{r-1}-e_r\), \(\beta=e_{r-1}+e_r\)
and \(b(e_r)=-e_r\).
Choose \(J_b:I(b\lambda)\xrightarrow{\sim}I(\lambda)\).
Thus, \(H_{s_\beta}^{\lambda}=J_bH_{s_\alpha}^{b\lambda}J_b^{-1}\)
for either value \(J_b^2=\varepsilon_q(-1)I\).
Thus, \(\mathcal H_\lambda\simeq\mathcal H(B_{r_0},q)\otimes\mathcal H(D_{r_\varepsilon},q)\otimes\bigotimes_{\theta\in\Theta}\mathcal H(A_{r_\theta-1},q)\)
on \hyperref[symp:splitroots]{\(W_\lambda\)}.
We consider \(c\mathcal R^+=\mathcal R^+\) and \(\lambda'=c^{-1}\lambda\).
\(R_c^{\lambda'}H_s^{\lambda'}(R_c^{\lambda'})^{-1}=H_{csc^{-1}}^\lambda\).
By Lemma~\ref{symp:gallery}, we choose the gallery \(\mathcal G\)
with its one subsystem wall \(H_\beta\).
Thus, \(\operatorname{supp}(H_{csc^{-1}})\subseteq\widetilde B n_{csc^{-1}}\widetilde B\) and \(H_{csc^{-1}}^2=(q-1)H_{csc^{-1}}+qI\).
We consider a block \(\theta_i=\theta\), with \(\theta^2\ne1\)
and \(r=r_\theta\).
Write its generators \(T_1,\ldots,T_{r-1}\) in \(\mathcal H(A_{r-1},q)\).
We fix \(\Lambda\vdash r\), \(N_r=\binom r2\)
and \(c(\Lambda)=\sum_{(i,j)\in\Lambda}(j-i)\).
Put \(w_A(i)=r+1-i\) in \(\mathfrak S_r\)
and \(U_\Lambda=q^{-(N_r+c(\Lambda))/2}T_{w_A}\).
We consider a return \(c\) on \(\{i:\theta_i=\theta\}\), with \(c=I\) or \(c(e_i)=-e_{r+1-i}\) for \(1\le i\le r\).

\begin{lemma}\label{symp:reverse}
Choose a simple \(\mathcal H_\Q(A_{r-1},q)\)-module \(M_\Lambda^0(q)\).
Put \(M_\Lambda(q)=\Q(\sqrt q)\otimes_\Q M_\Lambda^0(q)\).
\(U_\Lambda\in\operatorname{GL}_{\Q(\sqrt q)}(M_\Lambda(q))\)
and \(U_\Lambda^2=I\).
\(U_\Lambda T_iU_\Lambda^{-1}=T_{r-i}\).
Write the coordinate map \(i\mapsto r+1-i\), with all signs \(-1\),
on the block \(\theta_i=\theta\).
\(L_{c\lambda}L_\lambda=K_{c\lambda}K_\lambda=\theta(-1)^rI\)
for paired global and local links \(L_\lambda,K_\lambda\).
\end{lemma}
\begin{proof}
In the rational type \(A\) Hecke model,
\citeby[proof of Lemma~4.4, (4.2)]{FeitMS} gives
\(T_{w_A}^2=q^{N_r+c(\Lambda)}I\) on the simple factor indexed by
\(\Lambda\).
The braid relation \(T_{w_A}T_i=T_{r-i}T_{w_A}\) therefore shows that
the chosen \(U_\Lambda\) has square \(1\), implements reversal,
and has entries in \(\Q(\sqrt q)\).
At parameter \(1\), take \(U_\Lambda(1)=w_A\) on the rational
Specht module.

Choose commuting plane lifts \(J_i\), each with square \(-I\)
on its plane, and put \(j_r=(\prod_iJ_i)P_{w_A}\).
The permutation \(P_{w_A}\) preserves \(\prod_iJ_i\), so
\(j_r^2=-I_{2r}\) and \(\lambda(j_r^2)=\theta(-1)^r\).
All separating roots \(2e_i,e_i+e_j\) have nontrivial coroot
characters \(\theta,\theta^2\).
Lemma~\ref{symp:gallery} thus gives \(j_r=u_ct\), with
\(t\in\widetilde T\).
Set \(L_\lambda=(c\lambda)(t)R_c^\lambda\) and
\([K_\lambda F](x)=F(j_rx)\).
Both products \(L_{c\lambda}L_\lambda,K_{c\lambda}K_\lambda\)
are \(\theta(-1)^rI\).
Since the two multiplicity reversals have square \(1\),
the character links have the same product.
\end{proof}

We consider \(r\ge2\), \(A=\mathcal H_\Q(D_r,q)\)
and \(B=\mathcal H_\Q(B_r,1,q)\), with \(T_0^2=I\).
\((T_i-q)(T_i+1)=0\) for \(1\le i<r\).
Put \(S_0=T_0T_1T_0\), \(S_1=T_1\)
and \(S_i=T_i\) for \(2\le i<r\).
\(S_0S_1=S_1S_0\)
by \(T_0T_1T_0T_1=T_1T_0T_1T_0\).
\(S_0S_2S_0=S_2S_0S_2\) for \(r\ge3\),
from \(T_0T_2=T_2T_0\) and \(T_1T_2T_1=T_2T_1T_2\).
Thus, we write \(A=\langle S_0,S_1,\ldots,S_{r-1}\rangle\)
and \(\tau(a)=T_0aT_0\).
\(\tau(S_0)=S_1\), \(\tau(S_1)=S_0\)
and \(\tau(S_i)=S_i\) for \(i\ge2\).
Thus, \(B=A\rtimes C_2\), with \(C_2=\langle T_0:T_0^2=1\rangle\).
We include \(r=1\), with \(A=\Q\)
and \(B=\Q[C_2]\).
We include \(r=2\), with \(S_0S_1=S_1S_0\)
and \(A\simeq\mathcal H_\Q(A_1,q)\otimes\mathcal H_\Q(A_1,q)\).

\begin{lemma}\label{symp:crossed}
We fix \(\operatorname{char}K=0\), \(A\simeq\prod_iM_{n_i}(K)\)
and \(\tau\in\operatorname{Aut}_K(A)\), with \(\tau^2=1\).
We suppose that \(B_1=A\rtimes C_2\) is split over \(K\), with \(|C_2|=2\).
Put \(B_s=A\oplus AJ\), with \(Ja=\tau(a)J,J^2=s,s\in\{1,-1\}\).
Choose \(\xi^2=s\) and \(K_s=K(\xi)\).
First, we consider a simple \(A\)-module \(M\), with \(M^\tau\not\simeq M\).
Write the matrix \(J=\left(\begin{smallmatrix}0&sI\\I&0\end{smallmatrix}\right)\)
on \(M\oplus M^\tau\).
Thus, \(M\oplus M^\tau\) is simple over \(B_s\).
Alternatively, we consider \(M^\tau\simeq M\).
Write the two extensions \(J=\pm\xi U\) over \(K(\xi)\),
with \(U\in\operatorname{GL}_K(M)\) and \(U^2=I\).
\end{lemma}
\begin{proof}
The algebra \(B_s\) has \(C_2\)-grading with homogeneous unit \(J\).
By \citeby[Proposition~11.16]{CurtisReinerMRT}, if \(M^\tau\not\simeq M\), then \(B_s\otimes_A M\) is the only simple module over \(M\), with restriction \(M\oplus M^\tau\).
On \(1\otimes M\) and \(J\otimes M\), the matrix of \(J\) follows from \(J^2=s\).
If \(M^\tau\simeq M\), the corresponding factor of \(A\) is \(M_m(K)\), with \(\tau(a)=U_0aU_0^{-1}\) and \(U_0^2=tI\).
Given the generator \(u\) in \(B_1\), put \(z=U_0^{-1}u\).
Thus, the centre of \(M_m(K)\rtimes C_2\) is \(K[z]/(z^2-t^{-1})\).
Since \(B_1\) is split, \(t=b^2\) for \(b\in K^\times\), and \(U=b^{-1}U_0\) has \(U^2=I\).
On the same factor in \(B_s\), the central element \(U^{-1}J\) has square \(s\).
Thus, over \(K_s\), its two scalar values are \(\pm\xi\), giving \(J=\pm\xi U\).\qedhere
\end{proof}

Suppose that \(q>1\), \(r\ge1\), and \(B=\mathcal H_\Q(B_r,1,q)\).
For each bipartition \((\Lambda^+,\Lambda^-)\) of \(r\), take the
seminormal module \(M_{\Lambda^+,\Lambda^-}\) from
\citeby[Theorem~3.7]{ArikiKoike1994}, with standard-bitableau basis
\(v_{\mathfrak t}\) and residues \(R_{\mathfrak t}(k)=q^{j-i}\)
or \(-q^{j-i}\) for a box \((i,j)\) in the respective component.
These modules split \(B\) over \(\Q\): different components have
opposite residue signs, and consecutive addable boxes in one component
have distinct contents, so the seminormal denominators are nonzero.
The \(T_i\)-coefficients for \(i>0\) depend only on ratios of residues;
\(T_0\) acts by the sign of the component containing \(1\).

Define \(e(v_{\mathfrak t})=v_{\mathfrak t^\circ}\), where
\(\mathfrak t^\circ=(\mathfrak t^-,\mathfrak t^+)\).
Negating every residue leaves those ratios unchanged. Hence
\(eT_i=T_ie\) for \(i>0\), \(eT_0=-T_0e\), and \(e^2=I\).
For \(\epsilon(T_0)=-T_0\), \(\epsilon(T_i)=T_i\) (\(i>0\)),
this gives \(M_{\Lambda^+,\Lambda^-}^{\epsilon}
\simeq M_{\Lambda^-,\Lambda^+}\).
By Lemma~\ref{symp:crossed}, if \(\Lambda^+\ne\Lambda^-\),
both modules restrict to the same simple \(A\)-module \(V\),
with \(T_0^2=I\) on its two extensions.
If \(\Lambda^+=\Lambda^-\), the spaces \(M^\pm=\ker(e\mp I)\)
are distinct simple \(A\)-modules, \(M=M^+\oplus M^-\),
and \(T_0\) interchanges \(M^+,M^-\).

At \(q=1\), Lemma~\ref{symp:tensor} gives the rational
\(C_2\wr\mathfrak S_r\)-modules \(M_{\Lambda^+,\Lambda^-}(1)\)
with the same maps \(T_0,e\).
For \(r_0>0\), the same seminormal construction gives rational
matrices for \(B_0=\mathcal H_\Q(B_{r_0},q)\), using residues
\(q^{j-i+1},-q^{j-i}\) and respective \(T_0\)-values \(q,-1\).
For \(r_0=0\), put \(B_0=\Q\).
\begingroup
\setlength{\emergencystretch}{3em}

\subsection{Negative blocks}
\label{symp:negative-norm}
By Section~\ref{symp:sylow}, we fix odd \(q=\ell^f\)
and odd \(p\ne\ell\).
Suppose that \(d=\operatorname{ord}_p(q)=2e\) and put \(Q=q^e\).
Write the Legendre symbol \(\varepsilon=(\ell/p)\)
and \(\bar p=p\cdot1_{\F_\ell}\).
Thus, we write the multiplication maps \(b\in\F_{Q^2}^\times\)
on the block \(\F_{Q^2}\).
Put \(\widetilde T=\{b\in\F_{Q^2}^\times:b^{Q+1}\in\F_q^\times\}\)
and \(\mu:\widetilde T\longrightarrow\F_q^\times\), with \(\mu(b)=b^{Q+1}\).
Write the subgroup \(T=\ker\mu\)
and the \hyperref[symp:actuallift]{field lift \(u\)}.
Put \(v=u^f\), with \(ubu^{-1}=b^\ell\)
for \(b\in\widetilde T\).
\(v^d=-I\)
and \(\mu(v)=1\).

\begin{lemma}\label{symp:prime-norm-lift}
We have that some \(z\in\F_{\ell^2}^\times\cap\widetilde T\)
satisfies
\(z^{\ell-1}=\varepsilon\) and \(\mu(z)=\bar p\).
\(\operatorname{ord}(z)\mid2(\ell-1)\)
and \(p\nmid\operatorname{ord}(z)\).
\end{lemma}
\begin{proof}
Put \(m=fe\), so that \(Q=\ell^m\equiv-1\pmod p\) and \(\varepsilon^m=(-1)^{(p-1)/2}\).
By \citeby[Ch.~5, \S3]{IrelandRosen}, quadratic reciprocity gives
\((p/\ell)=\varepsilon\,(-1)^{((p-1)/2)((\ell-1)/2)}
=\varepsilon^{1+m(\ell-1)/2}\).
Set \(a_0=\bar p\varepsilon^m\in\F_\ell^\times\). Then, Euler's criterion gives \(a_0^{(\ell-1)/2}=\varepsilon\).
Choose \(z\in\F_{\ell^2}\) with \(z^2=a_0\). Thus, \(z^{\ell-1}=\varepsilon\) and \(z^Q=\varepsilon^m z\), so \(z^{Q+1}=\bar p\).
Hence, \(z\in\widetilde T\) with \(\mu(z)=\bar p\).
\(z^{2(\ell-1)}=1\). If \(p\mid\ell-1\), then \(d=\operatorname{ord}_p(q)=1\), contrary to \(d=2e\).
Thus, \(\operatorname{ord}(z)\) is prime to \(p\).\qedhere
\end{proof}

We fix a colour \((\theta,\nu)\)
with \(\theta\in\Irr(\widetilde T)\).
From each orbit \(\theta^{\langle q\rangle}\), we choose one representative \(\theta\).
Then, we put \(c=|\theta^{\langle q\rangle}|\), with \(c\mid d\).
Write \(I_\theta=\langle\widetilde T,v^c\rangle\)
and \(\widehat\theta_\nu\in\Irr(I_\theta)\), with
\(\widehat\theta_\nu(1)=1\) and \(\widehat\theta_\nu|_{\widetilde T}=\theta\).
\(\widehat\theta_\nu(v^c)=\nu\)
and \(\nu^{d/c}=\theta(-1)=(-1)^{b_0}\), with \(b_0\in\{0,1\}\).
Accordingly, by Section~\ref{symp:semilinear}, we write \(a=(h_a,\sigma_a,\delta_a)\),
with \(\delta_a\in\Irr(\F_q^\times)\).
Put \(N'=N_0/p^{v_p(N_0)}\)
and \(N_1=\operatorname{lcm}(N',\ell)\).
Choose \(k_a\) with \(\sigma_a(\xi)=\xi^{p^{k_a}}\)
for \(\xi\in\mu_{N_1}\).
Thus, we put \(L_a=p^{k_a}\) and \(t_a=\bar p^{k_a}\in\F_\ell^\times\).
\(\sigma_a(\zeta_\ell)=\zeta_\ell^{t_a}\)
for a primitive root \(\zeta_\ell\).
Choose \(s_{a,r}\in(\mathbb Z/p^r\mathbb Z)^\times\)
for \(r\ge1\), with \(\sigma_a(\xi)=\xi^{s_{a,r}}\) on \(\mu_{p^r}\).
Write \(\theta(t)=\xi_0\xi_1\) for \(t\in\widetilde T\),
with \(\xi_0\in\mu_{N'}\) and \(\xi_1\in\mu_{p^r}\).
Thus, we find \(\sigma_a(\theta(t))=\xi_0^{L_a}\xi_1^{s_{a,r}}\).
Put \(\mathcal G_{\theta,\nu}=\{a:
\theta^{\ell^{-h_a}\sigma_a}(\delta_a\circ\mu)\in\theta^{\langle q\rangle},
\ \sigma_a(\nu)=\nu\}\).
Thus, we put
\phantomsection\label{symp:universal-neg}
\(A(a,b)=\sigma_a(\delta_b)(t_a)^{-1}\)
for \(a,b\in\mathbb Z\times\HH\times\Irr(\F_q^\times)\).

\begin{proposition}\label{symp:one-norm-cochain}
Choose \(z\) from {\rm Lemma~\ref{symp:prime-norm-lift}}
and put \(w=\theta(z)\).
Given \(a\in\mathcal G_{\theta,\nu}\), we put \(C_\theta(a)=w^{-k_aL_a}\).
Then, we choose \(S_a\) by {\rm Proposition~\ref{symp:negfactor}}
and put \(S'_a=C_\theta(a)S_a\).
Thus, we find \(S'_aS'_b={\rm \hyperref[symp:universal-neg]{A(a,b)}}S'_{ab}\)
for \(a,b\in\mathcal G_{\theta,\nu}\).
\(S'_{(f,1,1)}=S_{(f,1,1)}=A(v)\)
and \((S'_{(f,1,1)})^d=A(-I)\).
\(S'_{(0,1,\delta)}=S_{(0,1,\delta)}\)
for
\((0,1,\delta)\in\mathcal G_{\theta,\nu}.\)
\end{proposition}
\begin{proof}
Then, by Lemma~\ref{symp:prime-norm-lift}, \(w^{\ell-1}=\varepsilon^{b_0}\)
and \(w^{2(\ell-1)}=1\).
Put \(M=2(\ell-1)\in\mathbb Z_{>0}\).
Since \(p\nmid M\), choose \(B>0\)
with \(M\mid B\) and \(\operatorname{ord}_M(p)\mid B\).
Take \(\operatorname{ord}_{N_1}(p)\mid B\)
and the field \(\mathbb K(\mu_\ell,\mu_{p^B-1})\).
\(\mu_M,\mu_{N_1}\subseteq\mu_{p^B-1}\).
\(\operatorname{ord}_{p^B-1}(p)=B\), since
\(0<p^j-1<p^B-1\) for \(0<j<B\).
Thus, we choose \(k_a\pmod B\) from \(\sigma_a|_{\mu_{p^B-1}}\).
\(k_a\pmod M\) and \(L_a\pmod M\)
depend only on \(k_a\pmod B\).
Thus, \(C_\theta(a)=w^{-k_aL_a}\)
is defined on the full stabilizer \(\mathcal G_{\theta,\nu}\).

By \hyperref[symp:negreturn]{the conditions on \(\theta,\nu\)}, we write \(j_b\pmod c\)
for \(b\in\mathcal G_{\theta,\nu}\).
Then, \(\delta_b(\bar p)=w^{q^{j_b}-L_b\ell^{-h_b}}\)
by evaluation at \(z\).
We read \(\ell^{-h_b}\) modulo \(\operatorname{ord}(w)\),
with \(\operatorname{ord}(w)\mid M\).
Since \(t_a=\bar p^{k_a}\), \(\hyperref[symp:universal-neg]{A(a,b)}
=w^{k_aL_a(L_b\ell^{-h_b}-q^{j_b})}\).
\(k_{ab}=k_a+k_b\pmod B\)
and \(L_{ab}=L_aL_b\pmod M\).
Thus, \(C_\theta(a)\sigma_a(C_\theta(b))/C_\theta(ab)
=w^{k_aL_a(L_b-1)}\).
\((\ell-1)^2\equiv0\pmod M\)
and \((\ell,M)=1\), and \(\ell^{-h}-1\equiv-h(\ell-1)\pmod M\)
and \(q^j-1\equiv fj(\ell-1)\pmod M\).
Since \(L_a,L_b\) are odd, \(A(a,b)\big/\big(C_\theta(a)\sigma_a(C_\theta(b))/C_\theta(ab)\big)
=\varepsilon^{b_0k_a(h_b+fj_b)}\).
By \hyperref[symp:negfactorformula]{the factor of \(S_aS_b\)}, \(S'_aS'_b=A(a,b)S'_{ab}\).
Consider \(\sigma_a=1\), with \(k_a=0\pmod B\).
Thus, \(C_\theta(a)=1\)
for the field maps \(a=(h_a,1,1)\)
and self-twists \(a=(0,1,\delta_a)\).
Write \(a_f=(f,1,1)\)
and \(a\in\mathcal G_{\theta,\nu}\).
We find \(k_{aa_f}=k_{a_fa}=k_a\pmod B\).
Thus, \(C_\theta(aa_f)=C_\theta(a_fa)=C_\theta(a)\).
\(S'_{a_f}=S_{a_f}=A(v)\)
and \((S'_{a_f})^d=A(v)^d=A(-I)\).\qedhere
\end{proof}

We fix \(X=\operatorname{Sp}_{2n}(q)\)
and \(\pi\in\Irr(X)\).
Write generalized Gelfand--Graev characters \(\Gamma_{\mathcal O}\)
for rational nilpotent orbits \(\mathcal O\).
Thus, we put \(m_\pi(\mathcal O)=\langle\Gamma_{\mathcal O},\pi\rangle_X\)
and \(\mathcal S(\pi)=\{\mathcal O:m_\pi(\mathcal O)>0\}\).
By \citeby[\S3.2]{SympWangRational}, we write the rational order \(\leq_{\rm rat}\)
on the orbits \(\mathcal O\).
Accordingly, write \(\mathcal S_{\max}(\pi)\) as the maximal elements \(\mathcal O\)
of \(\mathcal S(\pi)\) under \(\leq_{\rm rat}\).
By \citeby[Theorem~7.7(ii)]{SympWangRational}, we write the geometric orbit \(\mathcal O_\pi^{\rm st}\)
of \(\mathcal S_{\max}(\pi)\).
Write the partition \(\lambda_\pi\) of \(\mathcal O_\pi^{\rm st}\).
Write the eigenvalue orbit \(\mathcal C_a=\{a^{q^j}:j\geq0\}\)
for \(a\in\overline{\F}_q^\times\setminus\{1,-1\}\).
Put \([a]=\mathcal C_a\cup\mathcal C_{a^{-1}}\)
with one count per class \([a]\).
When \(\mathcal C_a\ne\mathcal C_{a^{-1}}\), we write \(c[a]=|\mathcal C_a|\).
Alternatively, we write \(c[a]=|\mathcal C_a|/2\)
when \(\mathcal C_a=\mathcal C_{a^{-1}}\).
By \citeby[\S2.3]{SympWangRational}, we write the partition \(\lambda[a]\)
for the unipotent character at \([a]\).

\begin{proposition}\label{symp:cuspidal-wave}
Suppose that \(\ell>3(2n-1)\) and let \(\Lambda_+,\Lambda_-\) be the cuspidal symbols at \(+1,-1\) for \(\pi\).
\(\operatorname{rank}(\Lambda_+)=t(t+1)\)
and \(\operatorname{rank}(\Lambda_-)=s^2\).
Put \(R_i=\sum_{[a]\ne[\pm1]}c[a]\lambda[a]^{\mathsf t}_i\)
for \(i\geq1\).
Put \(A_i=\max\{0,t+1-\lceil i/2\rceil\}\)
and \(B_i=\max\{0,s-\lfloor i/2\rfloor\}\) and put \(L_i=R_i+A_i+B_i\).
Thus, we find \(\lambda_\pi=(2L_i)_{L_i>0}\).
Whenever \(\mathcal O\in\mathcal S_{\max}(\pi)\), \(m_\pi(\mathcal O)=1\).
\end{proposition}
\begin{proof}
Then, by \citeby[\S\S1.5, 2.1 and 6.1, Corollaries~6.8--6.9 and Theorem~7.7]{SympWangRational},
we choose the sequence \(\pi=\pi_0\to\cdots\to\pi_k=1\).
Write \(\kappa_j=(\{0,\ldots,j-1\},\varnothing)\)
for \(j\geq1\).
Then, \(\operatorname{rank}(\kappa_j)=\lfloor j^2/4\rfloor\).
Write \(\Lambda_+=\kappa_{2t+1}\)
and \(\Lambda_-=\kappa_{2s}\) for \(s>0\), up to \((A,B)^{\mathsf t}=(B,A)\).
\(D(\kappa_j)\in\{\kappa_j,\kappa_j^{\mathsf t}\}\)
for the Alvis--Curtis dual \(D\).
Then, by \citeby[\S6.1]{SympWangRational}, write \(\kappa_{j-1}\)
or \(\kappa_{j-1}^{\mathsf t}\) after \(\kappa_j\), for \(j>1\).
We obtain \(r_j=\lfloor j^2/4\rfloor-\lfloor(j-1)^2/4\rfloor=\lfloor j/2\rfloor\).
Write \((\{0\},\varnothing)\) at symplectic rank \(0\)
and, for further descent \(i\), \((\{0\},\{0\})\) at orthogonal rank \(0\).
Thus, we write the classical contributions \(D_i^+,D_i^-\)
with \(D_i^{(-1)^{i-1}}=A_i\) and \(D_i^{(-1)^i}=B_i\).
\(A_i=r_{2t+2-i}\)
and \(B_i=r_{2s+1-i}\) until the respective rank \(0\).
Then, by \citeby[Corollary~6.9]{SympWangRational}, we choose
\(\lambda[a]^{(i)}_j=\max\{\lambda[a]_j-i,0\}\)
after \(i\) columns of \(\lambda[a]\).
We find \(\sum_j(\lambda[a]^{(i-1)}_j-\lambda[a]^{(i)}_j)=\lambda[a]^{\mathsf t}_i\).
Thus, \(R_i=\sum_{[a]\ne[\pm1]}c[a]\lambda[a]^{\mathsf t}_i\)
and \(L_i=R_i+A_i+B_i\).

By \citeby[Theorem~7.7(iii),(iv)]{SympWangRational}, write the index sets \(\mathsf N_\pi,\mathsf M_\pi\).
If \(i\in\mathsf N_\pi\cup\mathsf M_\pi\), 
\(D_i^\epsilon=D_{i+1}^{-\epsilon}-1\)
for some \(\epsilon\in\{1,-1\}\).
\(A_i=A_{i+1}-1\)
or \(B_i=B_{i+1}-1\).
Since \(A_i\geq A_{i+1}\) and \(B_i\geq B_{i+1}\),
\(\mathsf N_\pi=\mathsf M_\pi=\varnothing\).
\(\lambda_\pi=(2L_i)_{L_i>0}\)
and \(m_\pi(\mathcal O)=2^{|\mathsf M_\pi|}=1\)
for \(\mathcal O\in\mathcal S_{\max}(\pi)\).
\(m_\pi(\mathcal O)\leq1\)
for cuspidal \(\pi\) on \(\mathcal O\subset\mathcal O_\pi^{\rm st}\)
by \citeby[Theorems~1.1(iii), 1.3(iii), 6.16 and~8.5]{SympPengWang}.\qedhere
\end{proof}

\begin{proposition}\label{symp:all-cusp-source}
We fix \(\ell>3(2n-1)\) and \(n\geq1\).
Choose cuspidal \(\rho\in\Irr(\widetilde X)\),
with \(\widetilde X=\operatorname{GSp}_{2n}(q)\).
Write generalized Gelfand--Graev characters \(\Gamma_Y=\operatorname{Ind}_U^{\widetilde X}\eta\), and \(\langle\Gamma_Y,\rho\rangle=1\)
for some \(\eta\in\Irr(U)\), with \(\eta(1)=1\).
Choose the nilpotent representative \(Y\in\mathfrak{sp}_{2n}(q)\)
with even Jordan blocks \(j\in2\mathbb Z_{>0}\).
Choose the semilinear isometry \(\upsilon_Y\), with \(c_*=\upsilon_Y^f\)
and \(\varphi_Y(x)=\upsilon_Y x\upsilon_Y^{-1}\).
Thus, we write \(\Gamma_\rho=\{a=(h_a,\sigma_a,\delta_a):
(\delta_a\circ\mu)\rho^{\varphi_Y^{-h_a}\sigma_a}=\rho\}\).
We have that the source maps \(T_a\) satisfy
\(T_aT_b={\rm \hyperref[symp:universal-neg]{A(a,b)}}T_{ab}\)
for \(a,b\in\Gamma_\rho\).
\(T_{(f,1,1)}=A(c_*)\)
on the space \(V_\rho\).
\end{proposition}
\begin{proof}
By Corollary~\ref{symp:alllifts}, \(\rho|_X=\pi\)
or \(\rho|_X=\pi+\pi^g\), with \(\pi^g\ne\pi\).
Then, choose \(g\in\widetilde X\)
with \(\mu(g)\notin(\F_q^\times)^2\).
Consider a proper parabolic \(Q<X\)
and the corresponding parabolic \(\widetilde Q<\widetilde X\).
Since their unipotent radical \(U_Q\) is common,
\(V_\pi^{U_Q}\subseteq V_\rho^{U_Q}=0\).
\(\pi\) is cuspidal on \(X\).
By \citeby[proof of Theorem~6.16]{SympPengWang}, we write the cuspidal symbols \(\Lambda_+,\Lambda_-\) of \(\pi\).
Then, the partition is \(\lambda_\pi=(2L_i)_{L_i>0}\) by Proposition~\ref{symp:cuspidal-wave}.
Consider \(\rho|_X=\pi\)
and choose \(\mathcal O\in\mathcal S_{\max}(\pi)\), and \(m_\pi(\mathcal O)=1\)
in the case \(\rho|_X=\pi\).

Alternatively, consider \(\rho|_X=\pi+\pi^g\).
We suppose that \(s=0\), with absent eigenspace \(V_{-1}=0\)
in the dual group \(\operatorname{SO}_{2n+1}\).
Choose the semisimple element \(s_\pi\)
and its centralizer \(C_{\operatorname{SO}_{2n+1}}(s_\pi)\).
The orthogonal factor \(\operatorname{SO}(V_1)\)
is connected, and the other factors \(\operatorname{GL}(V_a)\) are connected.
Thus, \(C_{\operatorname{SO}_{2n+1}}(s_\pi)\) is connected.
By \citeby[Lemma~4.8]{SpinSFTV}, \(\rho|_X\)
is irreducible, contrary to \(\rho|_X=\pi+\pi^g\).
Thus, \(s>0\).
\(A_1=A_2=t\)
and \(B_1=s,B_2=s-1\).
\(L_1-L_2=R_1-R_2+1>0\),
since \(R_1\geq R_2\).
Thus, we write the largest block \(j=2L_1\)
with multiplicity \(1\).
Write the unique largest entries \(2t,2s-1\)
of \(\Lambda_+,\Lambda_-\), including \(t=0\).
In particular, we write the sign \(a_1(\mathcal O)\in\{1,-1\}\)
of the block \(2L_1\).
By \citeby[Theorem~7.7(i)]{SympWangRational}, \(a_1(\mathcal O)=a_1(\mathcal O')\)
for \(\mathcal O,\mathcal O'\in\mathcal S_{\max}(\pi)\).

Next, we fix \(V=\F_q^{2n}\) with alternating form \(\langle\ ,\ \rangle\)
and \(Y\in\mathcal O\).
Put \(W_j=\ker Y^j/(\ker Y^{j-1}+Y\ker Y^{j+1})\)
for even \(j\).
Thus, we write the symmetric form
\(\beta_j^Y([x],[y])=\langle x,Y^{j-1}y\rangle\)
on \(W_j\).
We find \(\beta_j^{gYg^{-1}}(g[x],g[y])
=\mu(g)\beta_j^Y([x],[y])\).
Write \(j=2L_1\), with \(\dim W_j=1\).
Thus, \(\det\beta_j^{gYg^{-1}}/\det\beta_j^Y
=\mu(g)\notin(\F_q^\times)^2\)
in the bases \([x],g[x]\).
We obtain \(\mathcal S_{\max}(\pi)\cap\mathcal S_{\max}(\pi^g)=\varnothing\).
Choose \(\mathcal O\in\mathcal S_{\max}(\pi)\),
with \(\lambda_{\pi^g}=\lambda_\pi\).
\(\dim\mathcal O'=\dim\mathcal O\)
for every rational form \(\mathcal O'\subset\mathcal O_\pi^{\rm st}\).
Then, by \citeby[Theorem~1.1(i)]{SympWangRational}, \(m_{\pi^g}(\mathcal O)=0\) and \(m_\pi(\mathcal O)=1\).
Write the even partition \(\lambda_Y=\lambda_\pi\)
for the chosen \(Y\in\mathcal O\).
The string weights \(1-j,3-j,\ldots,j-1\)
are odd for \(j\in\lambda_Y\).
Thus, \(\mathfrak{sp}(V)[1]\simeq\operatorname{Sym}^2(V)[1]=0\).
Choose \(\eta\in\Irr(U)\), with \(\eta(1)=1\)
and \(\Gamma_{\mathcal O}=\operatorname{Ind}_U^X\eta\).
By \citeby[Lemma~5.2]{IsaacsCT} for \(U\leq X\leq\widetilde X\), \(\langle\operatorname{Ind}_U^{\widetilde X}\eta,\rho\rangle
=\langle\Gamma_{\mathcal O},\rho|_X\rangle=1\).

\phantomsection\label{symp:even-source-operators}
By Proposition~\ref{symp:whittaker}, we write the space
\(\mathcal V=\{F:\widetilde X\to E:F(ux)=\eta(u)F(x)\}\)
and the summand \(V_\rho\).
Whenever \(g,x\in\widetilde X\), \([A(g)F](x)=F(xg)\).
Write the grading \(V=\bigoplus_k V[k]\)
and \(D(t)|_{V[k]}=t^{(k+1)/2}I\) for \(t\in\F_\ell^\times\).
\(\mu(D(t))=t\)
and \(\eta(D(t)uD(t)^{-1})=\eta(u)^t\) for \(u\in U\).
Thus, we write the maps \(E_\delta,S_\sigma\)
on \(\mathcal V\).
By \hyperref[symp:sourcecomm]{the relation for \(S_\sigma E_\delta\)}, \(S_{\sigma_a}E_{\delta_b}=\sigma_a(\delta_b)(t_a)^{-1}E_{\sigma_a(\delta_b)}S_{\sigma_a}\).
We consider odd \(f\) and a representative \(Y\in\mathfrak{sp}_{2n}(\F_\ell)\).
Thus, we choose \(\upsilon_Y^f=I\), with \(c_*=I\).
Alternatively, consider even \(f\).
Write \(m_j=\dim W_j\)
and the basis \((e_{j,1},\ldots,e_{j,m_j})\) of \(W_j\) and write \(\beta_j=\operatorname{Gram}_{(e_{j,k})}(\beta_j^Y)=\operatorname{diag}(1,\ldots,1,d_j)\),
with \(d_j\in\F_q^\times\), and put \(b_j=d_j^{(\ell-1)/2}\).
\(b_j^2d_j=d_j^\ell\)
and \(b_j^{1+\ell+\cdots+\ell^{f-1}}=d_j^{(q-1)/2}\in\{1,-1\}\).
Thus, choose \(\upsilon_Y\) with coefficient action \(x\mapsto x^\ell\)
and scalar \(b_j\) on the final coordinate \(e_{j,m_j}\in W_j\).
\(\upsilon_Y Y\upsilon_Y^{-1}=Y\) and \(\upsilon_Y^f=c_*\),
with \(c_*|_{L_{j-1}\otimes e_{j,m_j}}=d_j^{(q-1)/2}I\)
on the string \(L_{j-1}\) of dimension \(j\).
\(c_*=I\) on \(L_{j-1}\otimes e_{j,k}\)
for \(1\leq k<m_j\).
\(d_j^{(q-1)/2}=-1\)
exactly when \(d_j\notin(\F_q^\times)^2\).
Put \(\varphi_Y(x)=\upsilon_Yx\upsilon_Y^{-1}\)
and \([\mathcal F_YF](x)=F(\varphi_Y^{-1}(x))\), and \(\mathcal F_Y^f=L_{c_*}A(c_*)\)
and \(L_{c_*}|_{V_\rho}=\kappa I\), with \(\kappa\in\{1,-1\}\).
Put \(r=\operatorname{ord}_p(\ell)\), with \(d=r/(r,f)\) even.
Thus, \(v_2(f)<v_2(r)\leq v_2(p-1)\).
Choose \(\gamma\in\mu_{p-1}\)
with \(\gamma^f=\kappa^{-1}\).
Whenever \(\sigma\in\HH\), \(\sigma(\gamma)=\gamma\).
Thus, write \(T_a=E_{\delta_a}(\gamma\mathcal F_Y)^{h_a}S_{\sigma_a}\)
on \(V_\rho\) for \(a\in\Gamma_\rho\).
\(T_aT_b=\hyperref[symp:universal-neg]{A(a,b)}T_{ab}\)
and \(T_{(f,1,1)}=\gamma^fL_{c_*}A(c_*)=A(c_*)\).\qedhere
\end{proof}


\subsectionanchor{symp:odd-source}
Put \(k=\F_q\), with \(q=\ell^f\) odd.
We prove that \(\langle\operatorname{Ind}_U^{\operatorname{GSp}_{2n}(q)}\eta_Y,\rho\rangle=1\)
for cuspidal \(\rho\in\Irr(\operatorname{GSp}_{2n}(q))\).
Set \(k_m=\F_{q^m}\)
with odd prime degree \([k_m:k]=m\).
\(\operatorname{char}k_m=\ell\).
Choose the string \(L_{2b-1}=\langle e_0,\ldots,e_{2b-1}\rangle_k\)
with weights \(2b-1,2b-3,\ldots,1-2b\).
\(\langle e_i,e_{2b-1-i}\rangle=(-1)^i\)
and \(\langle e_i,e_j\rangle=0\) for \(i+j\ne2b-1\).
Choose the symmetric space \((W_{2b},\beta_{2b})\)
and \(V=\bigoplus_b L_{2b-1}\otimes W_{2b}\).
Put \(Y(e_i\otimes w)=e_{i+1}\otimes w\)
and \(Y(e_{2b-1}\otimes w)=0\).
\(\langle Yx,y\rangle=-\langle x,Yy\rangle\).
Thus, we fix \(\lambda:\mathbf G_m\longrightarrow\operatorname{Sp}(V)\)
with \(\lambda(t)(e_i\otimes w)=t^{2b-1-2i}e_i\otimes w\).
\(\lambda(t)Y\lambda(t)^{-1}=t^{-2}Y\),
including strings \(2b>\ell\).
Choose the positive subgroup \(U=\mathbf U_\lambda(k)\)
and \(\operatorname{End}_{\ge r}(V)=\{T:T(V[s])\subseteq\bigoplus_{t\ge s+r}V[t]\}\).
Since all natural weights \(2b-1-2i\) are odd,
\(u-I\in\operatorname{End}_{\ge2}(V)\) for \(u\in U\).
We fix \(\psi:k\to\mathbb C^\times\)
with \(\psi\ne1\).
Put \(\mathcal C(u)=2(u-I)(u+I)^{-1}\)
and \(\eta_Y(u)=\psi(\tfrac12\operatorname{tr}(Y\mathcal C(u)))\).
Since \(\ell\ne2\), \(u+I\) is invertible.
\(\mathcal C(u)\equiv u-I\pmod{\operatorname{End}_{\ge4}(V)}\)
and \(\mathcal C(uv)\equiv\mathcal C(u)+\mathcal C(v)\pmod{\operatorname{End}_{\ge4}(V)}\).
Whenever \(T\in\operatorname{End}_{\ge4}(V)\), \(\operatorname{tr}(YT)=0\).
Thus, \(\eta_Y(uv)=\eta_Y(u)\eta_Y(v)\)
and \(\eta_Y(1)=1\).
Choose the model \(\operatorname{Ind}_U^{\operatorname{Sp}(V)}\eta_Y\)
and \(\operatorname{Wh}_Y(\pi)=\operatorname{Hom}_U(\mathbb C_{\eta_Y},V_\pi)\).
Given \(c\in k^\times\), we put \(\psi_c(x)=\psi(cx)\).
Thus, \(\eta_{cY}^{(\psi)}=\eta_Y^{(\psi_c)}\)
for any trace normalization \(c\).
Given \(a\ge1,c\in k^\times\), we choose \(\mathcal D^{\mathrm{FJ}}_{2a,\psi_c}=\mathcal D^{\mathrm{FJ}}_{2a,c}\).

\begin{lemma}\label{symp:strict-even-exchange}
We fix \(a\ge1\) and \(\epsilon\in k^\times\)
for the rational form \(\epsilon(k^\times)^2\).
Set \(Y=(2a,\epsilon)\oplus Y_0\),
with even parts \(2b<2a\) for \(Y_0\).
Thus, \(\dim\operatorname{Wh}_{Y_0}(\mathcal D^{\mathrm{FJ}}_{2a,\epsilon}(\pi))
=\dim\operatorname{Wh}_Y(\pi)\)
for every ordinary module \(\pi\) of \(\operatorname{Sp}(V)\).
\end{lemma}
\begin{proof}
Since \(2b<2a\), \citeby[Lemma~5.4]{SympWangRational} applies for large \(\ell\).
At other odd \(\ell\), set \(V=A\oplus V_0\oplus A^*\), with \(\dim A=a\), and we choose the Gram matrix
\(J=\left(\begin{smallmatrix}0&0&I_a\\0&J_0&0\\-I_a&0&0\end{smallmatrix}\right)\),
with \(J_0\) on \(V_0\).
Take weights \(u_i=2a+1-2i\)
on \(A\), for \(1\le i\le a\).
We fix \(V_v\le V_0\), with \(|v|\le2a-3\).
Put \(F_0=Y_0\), of degree \(-2\).
Thus, choose \(\eta_A(n)=\psi(\sum_{i=1}^{a-1}n_{i,i+1})\)
on the upper group \(U_A\le\operatorname{GL}(A)\).
Choose the last coefficient \(\epsilon\)
on the root coordinate \(Z_{aa}\).
We fix \(B:V_0\to A\) and \(D:A\to V_0\),
with companions \(-J_0^{-1}B^{\mathsf t}\) and \(-D^{\mathsf t}J_0\).
Set \(Z=Z^{\mathsf t}\)
and the upper block \(Z-\tfrac12BJ_0^{-1}B^{\mathsf t}\).
We consider all matrices \(B,D,Z\) over \(k\).

We fix \(C_0\) generated by \(U_A,U_0\), all coordinates \(Z\)
and the entries \(B_{i,v}\) with \(v<u_i\).
Thus, choose \(\eta_0|_{U_A}=\eta_A\)
and \(\eta_0|_{U_0}=\eta_{Y_0}\).
\(\eta_0(Z)=\psi(\epsilon Z_{aa})\)
and \(\eta_0(B_{i,v})=1\) for \(v<u_i\).
Put \(X_j=\bigoplus_{i=1}^{a-1}V_{u_i+j-2}^*\)
and \(Y_j=\bigoplus_{i=2}^{a}V_{u_i+j}\) for even \(j\ge2\).
Thus, we choose the rows \(B\) in \(X_j\)
and the columns \(D\) in \(Y_j\).
\(u_i+j-2>0\) for \(i<a\)
and \(u_i+j>0\) for \(i\ge2\).
\(BJ_0^{-1}(B')^{\mathsf t}=0\)
and \(D^{\mathsf t}J_0D'=0\) within \(X_j,Y_j\).
Thus, \(X_j,Y_j\) are additive groups.
\(u_i-2=u_{i+1}\)
and \(\dim X_j=\dim Y_j\), and we put \(H_X=\langle C_0,X_j:j\ge2\rangle\)
and \(H_Y=\langle C_0,Y_j:j\ge2\rangle\).
Choose \(\eta_X|_{C_0}=\eta_Y|_{C_0}=\eta_0\)
and \(\eta_X|_{X_j}=\eta_Y|_{Y_j}=1\).
By the positive coordinates \(D_{v,i}\) with \(v>u_i\),
\(H_Y=U\) for \(Y\).
Then, we choose \(H_X\) for \(\mathcal D^{\mathrm{FJ}}_{2a,\epsilon}\)
followed by \(\operatorname{Wh}_{Y_0}\).
The groups \(X_j\)
include all rows \(B_i\) with \(i<a\).
Choose the negative entries \(B_{a,v}\), with \(v<0\),
as a polarization of the oscillator \(\omega_\psi\).
Put \(L=V_{0,>0}=\bigoplus_{v>0}V_v\), and \(L=L^\perp\) in \(V_0\)
and \(U_0L=L\).
Thus, we fix \(\mathcal S(L)\), the Schr\"odinger model on \(L\),
and the functional \(\operatorname{ev}_0(f)=f(0)\).
\(\det(u|_L)=1\)
for \(u\in U_0\), and \(\psi(0)=1\).
Whenever \(u\in U_0\), \(\operatorname{ev}_0(\omega_\psi(u)f)=\operatorname{ev}_0(f)\).
Thus, we choose the residual character \(\eta_{Y_0}\)
on \(U_0\) in the model for \(H_X\).

Choose the nonzero pairs \((X_j,Y_j)\)
in decreasing order \(j\) and put \(C_j=\langle C_0,X_s\ (s<j),Y_s\ (s>j)\rangle\).
Thus, choose \(\eta_j|_{C_0}=\eta_0\),
with \(\eta_j|_{X_s}=1\) for \(s<j\)
and \(\eta_j|_{Y_s}=1\) for \(s>j\).
Take temporary weights \(u_i+j-1\) on \(A\),
the weights \(v\) on \(V_v\) and \(-u_i-j+1\) on \(A^*\).
\(\deg(X_j)=\deg(Y_j)=1\)
and \(\deg(C_j)\ge2\).
\((u-I)V[r]\subseteq\bigoplus_{s>r}V[s]\)
for \(u\in U_AU_0\) in the original grading \((u_i,v,-u_i)\).
Choose the extra entries \(X_s\), with \(s<j\),
or positive entries \(B\), under the action on \(X_j\).
Take entries \(Y_s\), with \(s>j\),
under the action on \(Y_j\).
Thus, upper entries \(B,B'\)
contribute only to \(Z\).
\(i<a\) for every row \(X_j\),
so the contribution at \(Z_{aa}\) is \(0\).
The lower images \(D(A)\)
are isotropic in \(V_0\).
Choose \([x,y]=xyx^{-1}y^{-1}\).
Take diagonal degrees \(\ge4\) for \([X_j,Y_s]\) with \(s>j\)
and \([X_s,Y_j]\) with \(s<j\).
\([Y_j,B]\) has diagonal degree at least \(4\)
for each positive entry \(B\).
Thus, \(\eta_j(c)=1\) on diagonal coordinates \(c\)
of degree \(\ge4\).
\([Y_j,Z]\) contributes entries \(B\)
with source weights \(-v\) for \(v>0\), and the entries \(B\) lie in \(C_0\).
Thus, \(xC_jx^{-1}=yC_jy^{-1}=C_j\)
and \(\eta_j(xcx^{-1})=\eta_j(ycy^{-1})=\eta_j(c)\)
for \(x\in X_j,y\in Y_j,c\in C_j\).
\(X_j\cap C_j=Y_j\cap C_j=1\)
by temporary degrees \(1\) and \(\ge2\).
\([X_j,Y_j]\le C_j\).

We fix \(b_i\in V_{u_i+j-2}^*\)
and \(y_i\in V_{u_i+j}\), with \(y_1=0\).
Consequently, in the upper block \(BD\), \(c_A(B,D)=\sum_i(BD)_{i,i+1}=\sum_{i=1}^{a-1}b_i(y_{i+1})\).
Choose the residual block \(J_0^{-1}(DB)^{\mathsf t}J_0-DB\), and \(J_0F_0=-F_0^{\mathsf t}J_0\).
Thus, \(\tfrac12\operatorname{tr}(F_0(J_0^{-1}(DB)^{\mathsf t}J_0-DB))
=-\operatorname{tr}(F_0DB)\).
Higher commutators \([x,y]\)
contribute off-diagonal entries with character \(1\),
or diagonal degree \(\ge4\), and \(\eta_j([x(b),y(y)])
=\psi(\sum_{i=1}^{a-1}b_i(y_{i+1}-F_0y_i))\).
Take arbitrary \(z_i\in V_{u_i+j-2}\)
and put \(y_1=0\).
Choose \(y_{i+1}=z_i+F_0y_i\)
for \(1\le i<a\), and \(F_0y_i\in V_{u_i+j-2}\)
and \(y_{i+1}\in V_{u_{i+1}+j}\).
Thus, \(\Phi_j:y\mapsto(y_{i+1}-F_0y_i)_{i=1}^{a-1}\)
is a bijection \(Y_j\xrightarrow{\sim}\bigoplus_{i=1}^{a-1}V_{u_i+j-2}\).
\(\eta_j([x(b),y(y)])\) is a perfect pairing \(X_j\times Y_j\to\mathbb C^\times\).
We include the full expression \(-\operatorname{tr}(F_0DB)\),
also for small \(\ell\).

Put \(G_j=C_jX_jY_j\)
and take the characters \(\eta_j^X,\eta_j^Y\)
on \(C_jX_j,C_jY_j\).
\(\eta_j^X|_{C_j}=\eta_j^Y|_{C_j}=\eta_j\),
with \(\eta_j^X|_{X_j}=\eta_j^Y|_{Y_j}=1\).
Since \(X_j,Y_j\) occupy distinct degree-one blocks, \(G_j/C_j\simeq X_j\oplus Y_j\).
The perfect pairing gives \(\Z(G_j/\ker\eta_j)=C_j/\ker\eta_j\simeq\mu_\ell\).
Thus, \(G_j/\ker\eta_j\) is a Heisenberg group over \(\F_\ell\), with Lagrangians \(X_j,Y_j\) modulo its centre.
By \citeby[Theorem~3.2.1 and Remark~3.2.2]{MarkingGH},
\(\operatorname{Ind}_{C_jX_j}^{G_j}\eta_j^X\simeq\operatorname{Ind}_{C_jY_j}^{G_j}\eta_j^Y\).
Take induction in stages through \(j\)
from \(C_0\) to \(H_X,H_Y\).
Thus, \(\operatorname{Ind}_{H_X}^{\operatorname{Sp}(V)}\eta_X
\simeq\operatorname{Ind}_{H_Y}^{\operatorname{Sp}(V)}\eta_Y\).
We obtain \(\dim\operatorname{Wh}_{Y_0}(\mathcal D^{\mathrm{FJ}}_{2a,\epsilon}(\pi))
=\dim\operatorname{Wh}_Y(\pi)\).
Alternatively, set \(X_j=Y_j=0\) for every \(j\),
with \(H_X=H_Y=C_0\).\qedhere
\end{proof}

\begin{lemma}\label{symp:coprime-source}
Set \(A=\langle a\rangle\), with odd prime order \(|A|=m\),
acting on finite \(H\) with \((m,|H|)=1\).
We fix \(U\le H\) and \(\eta\in\Irr(U)\),
with \(U^a=U\), \(\eta^a=\eta\) and \(\eta(1)=1\).
Choose \(\chi\in\Irr(H)\), with \(\chi^a=\chi\)
and \(\langle\operatorname{Ind}_U^H\eta,\chi\rangle=1\).
\(\langle\operatorname{Ind}_{U^A}^{H^A}(\eta|_{U^A}),\chi^*\rangle=1\)
for the Glauberman correspondent \(\chi^*\in\Irr(H^A)\).
Set \(H=\mathbf G(k_m)\) and \(A=\langle F_q\rangle\),
with \(\mathbf G\in\{\operatorname{Sp}_{2n},\operatorname{GSp}_{2n}\}\).
We have that the inverse correspondent \(\chi\) is cuspidal
whenever \(\chi^*\) is cuspidal and \(m>|\mathbf G(k)|+|W(C_n)|\).
\end{lemma}
\begin{proof}
First, we put \(\widehat\eta(ua^i)=\eta(u)\)
on \(U\rtimes A\).
Choose \(\widehat V=\operatorname{Ind}_{U\rtimes A}^{H\rtimes A}\widehat\eta\).
We fix \(c\in H^A\), with \([a,c]=1\)
and \((|a|,|c|)=1\).
We find \(\langle ac\rangle=\langle a\rangle\times\langle c\rangle\).
Consequently, an \(ac\)-fixed coset \(hU\)
is fixed by \(a\) and \(c\).
Then, by coprime conjugacy in \(U\rtimes A\), we choose \(u\in U\)
with \(hu\in H^A\) for each \(A\)-fixed coset \(hU\).
\(a\) acts by \(1\)
on the line at \(huU\).
Thus, \(\widehat V(ac)
=\operatorname{Ind}_{U^A}^{H^A}(\eta|_{U^A})(c)\).
By \citeby[Theorem~3]{SympGlauberman}, choose the canonical extension \(\widehat\chi\).
Then, \(\widehat\chi(ac)=\epsilon_\chi\chi^*(c)\),
with \(\epsilon_\chi\in\{1,-1\}\).
Choose the multiplicity space \(M_\chi\)
in \(\widehat V\) relative to \(\widehat\chi\).
Thus, choose an ordinary action \(A\to\operatorname{GL}(M_\chi)\).
\(\tau_1\ne\tau_2\) implies \(\tau_1^*\ne\tau_2^*\)
for \(\tau_1,\tau_2\in\Irr(H)^A\), and nonfixed orbits \(\tau^A\)
contribute trace \(0\) at \(ac\).
Thus, \(\langle\operatorname{Ind}_{U^A}^{H^A}(\eta|_{U^A}),\chi^*\rangle
=\epsilon_\chi\operatorname{tr}(a|_{M_\chi})\).
\(\dim M_\chi=1\)
and \(|\operatorname{tr}(a|_{M_\chi})|=1\), and \(\epsilon_\chi\operatorname{tr}(a|_{M_\chi})\in\mathbb Z_{\ge0}\)
so \(\langle\operatorname{Ind}_{U^A}^{H^A}(\eta|_{U^A}),\chi^*\rangle=1\).

By \citeby[Proposition~4.2.2]{SympCotner}, we consider cuspidal \(\chi^*\in\Irr(\mathbf G(k))\).
Choose \(m>|\mathbf G(k)|+|W(C_n)|\)
for the trace calculation on \(aH^A\).
Then, \(q^m\equiv q\pmod m\).
Thus, \(|\mathbf G(k_m)|\equiv|\mathbf G(k)|\pmod m\)
and \((m,|H|)=1\).
Suppose that \(\chi\) belongs to a proper series
\(R_{\mathbf L(k_m)}^{\mathbf G(k_m)}(\lambda)\), with cuspidal \(\lambda\).
Take standard \(\mathbf L\) and the orbit \(\lambda^{N_H(\mathbf L)/\mathbf L(k_m)}\).
Since the orbit is \(A\)-stable and its size is \(\le|W(C_n)|<m\),
every member \(\lambda'\) satisfies \((\lambda')^a=\lambda'\).
Choose the canonical extension \(\widehat\lambda\)
and its composition with \(\mathbf P(k_m)\to\mathbf L(k_m)\).
We induce to \(H\rtimes A\)
and take the fibre trace \(\widehat\lambda(ac)\).
Thus, we choose the signed character
\(\epsilon_\lambda R_{\mathbf L(k)}^{\mathbf G(k)}(\lambda^*)\)
on \(aH^A\).
Put \(b=\langle R_{\mathbf L(k_m)}^{\mathbf G(k_m)}(\lambda),\chi\rangle>0\), and \(b^2\le\dim\operatorname{End}_H(R_{\mathbf L(k_m)}^{\mathbf G(k_m)}(\lambda))
\le|W(C_n)|\).
Thus, \(0<b<m\).
Choose \(\zeta_m\) of order \(m\)
and the eigenvalue polynomial \(P(X)=\sum_{r=0}^{m-1}n_rX^r\)
for the action \(a|_{M_\chi}\).
In particular, \(n_r\in\mathbb Z_{\ge0}\)
and \(P(1)=b<m\).
By the minimal polynomial \(1+X+\cdots+X^{m-1}\),
\(P(\zeta_m)\ne0\).
\(\langle R_{\mathbf L(k)}^{\mathbf G(k)}(\lambda^*),\chi^*\rangle\ne0\),
contrary to cuspidal \(\chi^*\).\qedhere
\end{proof}

\begin{proposition}\label{symp:odd-cusp-source}
We fix \(n\ge1\), odd \(q\)
and cuspidal
\(\rho\in\Irr(\operatorname{GSp}_{2n}(q)).\)
\(\langle\operatorname{Ind}_U^{\operatorname{GSp}_{2n}(q)}\eta_Y,\rho\rangle=1\)
for an even partition \(\lambda_Y\) and linear \(\eta_Y\).
Take even \(d=\operatorname{ord}_p(q)\).
Choose the notation \(\Gamma_\rho,c_*\)
of {\rm Proposition~\ref{symp:all-cusp-source}}.
\(T_aT_b=A(a,b)T_{ab}\)
and \(T_{(f,1,1)}=A(c_*)\) on \(V_\rho\).
\end{proposition}
\begin{proof}
First, fix \(q\ge q_0(n,\ell)\)
for every branching formula of rank \(\le n\).
Put \(\mathbf Z=Z(\mathbf G)\) and \(Z=Z(\mathbf G^F)\).
By \citeby[Introduction]{SympWangGGP} and \citeby[Introduction]{SympWangLusztig},
we choose the group \(X_T=(\mathbf T^F/Z)^\wedge\)
at each regular character choice \(\theta\).
Then, put \(r_T=\dim\mathbf T-\dim\mathbf Z>0\)
and \(\mathcal B_T=\bigcup_{1\ne w\in W_T}\{\theta\in X_T:w\theta=\theta\}\).
Take proper subtori and translates \(S\)
for \(\mathcal B_T\), with bounded numbers \(|\pi_0(S)|\).
Thus, \(|\mathcal B_T|\le C_Tq^{r_T-1}\)
and \(|X_T|\ge c_Tq^{r_T}\), for constants \(C_T,c_T>0\).
Fix \(q_0(n,\ell)\) with \(c_Tq^{r_T}-C_Tq^{r_T-1}>2|W_T|\)
at every rank \(\le n\), and \(|X_T\setminus\mathcal B_T|>2|W_T|\)
for fixed odd characteristic \(\ell\).

Choose a cuspidal constituent \(\pi\)
of \(\rho|_{\operatorname{Sp}_{2n}(q)}\).
By Proposition~\ref{symp:cuspidal-wave}, we choose the notation \(R_i,A_i,B_i\)
and put \(L_i=R_i+A_i+B_i\).
Choose a maximizing sign \(\psi\)
for \(\mathcal D^{\mathrm{FJ}}_{2L_1,\psi}(\pi)\) at \(L_1\).
Then, by \citeby[Theorem~6.16]{SympPengWang},
\(\mathcal D^{\mathrm{FJ}}_{2L_1,\psi}(\pi)=\pi_1\)
with cuspidal \(\pi_1\) and multiplicity \(1\).
Take initial classical ranks \(t(t+1),s^2\)
and \(L_1=R_1+t+s\).
Choose the remaining ranks \(s(s-1),t^2\)
on the classical sides \((+1,-1)\).
If \(s=0\), the rank is \(0\).
By \citeby[Theorem~1.1 and Corollary~1.3]{SympWangGGP},
we take cuspidal \(\pi_1\) at the extreme ranks \(s(s-1),t^2\).
We repeat with cuspidal \(\pi_i\)
and indices \(L_i\).
Accordingly, the classical losses are \(t,t,t-1,t-1,\ldots\)
and \(s,s-1,s-1,\ldots\).
By \citeby[\S6.1 and proof of Theorem~6.16]{SympPengWang},
choose the partitions \(\lambda\mapsto(\lambda_2,\lambda_3,\ldots)\)
at each step \(i\).
Then, take ordinary branching multiplicities \(\langle\ ,\ \rangle\)
in the finite groups \(\operatorname{Sp}_{2n_i}(q)\).

Take staircase partitions \(\lambda[a]\)
on the unitary factors \(C_{[a]}\), and singletons \((1)\) on the linear factors \(C_{[a]}\).
Thus, \(R_i>0\) implies \(R_i>R_{i+1}\).
\(A_i\ge A_{i+1}\)
and \(B_i\ge B_{i+1}\).
\(L_i>L_{i+1}\) whenever \(R_i>0\).
Put \(r=\min\{j\ge0:R_{j+1}=0\}\).
By Section~\ref{symp:source}, we fix \(\Gamma_r\), Taylor's model on \(\pi_r\),
with \(\langle\Gamma_r,\pi_r\rangle=1\).
Choose the even parts \(2(A_{r+j}+B_{r+j})\) for \(j\ge1\).
Choose the orbit \(\mathcal O\)
for the chosen constituent \(\pi_r\).
Choose a diagonal element \(g\)
and the model \(\mathcal O^g\) for \(\pi_r^g\).
Thus, we choose the rational sign \(\epsilon_i\)
at each preceding strict part \(2L_i\).
By Lemma~\ref{symp:strict-even-exchange}, \(\langle\operatorname{Ind}_U^{\operatorname{Sp}_{2n}(q)}\eta_Y,\pi\rangle=1\).

Choose \(\rho|_{\operatorname{Sp}_{2n}(q)}=\pi\).
Then, by induction in stages for \(U\le\operatorname{Sp}_{2n}(q)\),
\(\langle\operatorname{Ind}_U^{\operatorname{GSp}_{2n}(q)}\eta_Y,\rho\rangle=1\).
Alternatively, we fix \(r\ge1\) and \(\rho|_{\operatorname{Sp}_{2n}(q)}=\pi+\pi^g\).
By the argument for \(s=0\) in Proposition~\ref{symp:all-cusp-source},
\(s>0\).
Consequently, the partitions are \((\lambda_2,\lambda_3,\ldots)\), with ranks \(s(s-1),t^2\) at \(2L_1\).
By \citeby[Corollary~1.3(i)]{SympWangGGP},
we choose the sign pair \((\epsilon_+,\epsilon_-)\)
for the fixed character \(\psi\).
Thus, the orthogonal signs are \(\epsilon_-,-\epsilon_-\) for \(\pi,\pi^g\).
Thus, \(\mathcal D^{\mathrm{FJ}}_{2L_1,\psi}(\pi^g)=0\).
We find \(\dim\operatorname{Hom}_{H_X}(\eta_X,\pi^g)
=\dim\operatorname{Hom}_{H_Y}(\eta_Y,\pi^g)=0\).
Alternatively, we set \(r=0\) and Taylor's model
\(\operatorname{Ind}_U^{\operatorname{GSp}_{2n}(q)}\eta_Y\) on \(\rho\).
Thus, \(\langle\operatorname{Ind}_U^{\operatorname{GSp}_{2n}(q)}\eta_Y,\rho\rangle=1\)
for \(q\ge q_0(n,\ell)\).

Take arbitrary \(k\)
and an odd prime \(m>|\operatorname{GSp}_{2n}(k)|+|W(C_n)|\).
We fix \(q^m\ge q_0(n,\ell)\).
Then, choose \(\rho_m\) corresponding to \(\rho\) by Lemma~\ref{symp:coprime-source} and cuspidal over \(k_m\).
Choose the model \(\operatorname{Ind}_{U_m}^{\operatorname{GSp}_{2n}(k_m)}\eta_{Y_m}^{(\widetilde\psi)}\)
of multiplicity \(1\) on \(\rho_m\).
Put \(\psi_m=\psi\circ(m^{-1}\operatorname{Tr}_{k_m/k})\).
Fix \(c\in k_m^\times\), with \(\widetilde\psi(x)=\psi_m(cx)\)
and \(\eta_{Y_m}^{(\widetilde\psi)}=\eta_{cY_m}^{(\psi_m)}\).
The symmetric forms \(\beta_{2b}\)
are classified by \(\dim W_{2b}\) and \(\det\beta_{2b}(k_m^\times)^2\).
Since \(m\) is odd, we choose the isomorphism
\(k^\times/(k^\times)^2\xrightarrow{\sim}k_m^\times/(k_m^\times)^2\).
Choose the strings \(L_{2b-1}\) and forms \(\beta_{2b}\) over \(k\) and fix \(g\in\operatorname{Sp}_{2n}(k_m)\)
with \(g(cY_m)g^{-1}=Y\in\mathfrak{sp}_{2n}(k)\).
\(\langle\operatorname{Ind}_{U(k_m)}^{\operatorname{GSp}_{2n}(k_m)}\eta_{Y,m},\rho_m\rangle=1\).
Thus, \(U(k_m),\eta_{Y,m}\)
are stable under \(A=\langle F_q\rangle\).
\(U(k_m)^A=U(k)\)
and \(\eta_{Y,m}|_{U(k)}=\eta_Y\), since
\(m^{-1}\operatorname{Tr}_{k_m/k}(x)=x\) for \(x\in k\).
By Lemma~\ref{symp:coprime-source}, \(\langle\operatorname{Ind}_{U(k)}^{\operatorname{GSp}_{2n}(k)}\eta_Y,\rho\rangle=1\).

The source-operator construction in the proof of
Proposition~\ref{symp:all-cusp-source}, starting at
\hyperref[symp:even-source-operators]{the induced function space},
uses only odd characteristic, an even partition,
a linear source of multiplicity \(1\), and even
\(d=\operatorname{ord}_p(q)\).
These hypotheses hold for the source just constructed.
It therefore supplies \(\HH\)-fixed \(\gamma\) and
\(T_a=E_{\delta_a}(\gamma\mathcal F_Y)^{h_a}S_{\sigma_a}\), with
\(T_aT_b=A(a,b)T_{ab}\) and
\(T_{(f,1,1)}=A(c_*)\).\qedhere
\end{proof}

\subsection{Unitary Levi descent}
\label{symp:unitary-colours}
We fix negative colour modules \(V_i\)
with representatives \((\theta_i,\nu_i)\).
We prove that \(T_aT_b=A(a,b)T_{ab}\)
for maps \(T_a:V_i\to V_j\) between colours \(i,j\).
Write \(b=(h_b,\sigma_b,\delta_b)\)
and a rotation \(j_b\) for an arrow \(b:i\to j\).
\phantomsection\label{symp:colour-arrow}
Thus, \(\theta_i^{\ell^{-h_b}\sigma_b}(\delta_b\circ\mu)
=\theta_j^{q^{j_b}}\) and \(\sigma_b(\nu_i)=\nu_j\).
Put \(c_i=|\theta_i^{\langle q\rangle}|\)
and \(c=c_i=c_j\) along \(b:i\to j\).
\(\delta_b\circ\mu\) is fixed by \(q\).
Thus, \(j_b\in\mathbb Z/c\mathbb Z\)
is unique and \(j_{ab}=j_a+j_b\pmod c\).
We fix a connected component \(I_0\)
and \(b_0\in\{0,1\}\).
Since \(\mu(-I)=1\), \(\theta_i(-1)=(-1)^{b_0}\) for \(i\in I_0\).

\begin{proposition}\label{symp:norm-colour-transport}
Choose the \(\sigma_a\)-semilinear maps \(T_a:V_i\to V_j\)
between negative colours \(i,j\), and \(T_aT_b={\rm \hyperref[symp:universal-neg]{A(a,b)}}T_{ab}\)
for \(b:i\to j,a:j\to k\).
We consider \(\sigma_a=1\)
for the field and multiplier maps \(a\).
By {\rm Proposition~\ref{symp:negfactor}}, \(T_a=R_a\).
Write the tensor space \(\mathcal V=\bigotimes_i V_i\)
and the ordinary permutation maps \(P_\pi\).
Thus, we find \(\mathcal T_a\mathcal T_b
=\sigma_a(\prod_i\delta_{b,i})(t_a)^{-1}\mathcal T_{ab}\).
By {\rm Proposition~\ref{symp:fiber}}, \(\mathcal T_a\mathcal T_b|_{\mathcal V_\epsilon}
=\sigma_a(\prod_i\delta_{b,i})(t_a)^{-1}\mathcal T_{ab}|_{\mathcal V_\epsilon}\)
on each stable common-multiplier constituent \(\mathcal V_\epsilon\).
\end{proposition}
\begin{proof}
First, we put \(w_i=\theta_i(z)\)
for \(i\in I_0\).
Since \(\theta_i^{q^c}=\theta_i\), \(1=w_i^{q^c-1}=\varepsilon^{b_0fc}\)
and \(w_i^{\ell-1}=\varepsilon^{b_0}\).
By Proposition~\ref{symp:negfactor}, choose \(\xi^c=\nu_i\)
and \(\eta^f=\xi\).
Whenever \(\sigma_a\in\HH\), \(\sigma_a(\eta)/\eta=\varepsilon^{b_0k_a}\).
Thus, \(\sigma_a(\nu_i)/\nu_i
=\varepsilon^{b_0k_afc}=1\).
By \hyperref[symp:colour-arrow]{the formula for \(\nu_i\)},
\(\nu_i=\nu_j\) for \(i,j\in I_0\).
Fix \(\xi,\eta\) throughout \(I_0\)
and bases \(\{e_{i,t}:t\in\mathbb Z/c\mathbb Z\}\) of \(V_i\).
Put \(Pe_{i,t}=e_{i,t+1}\)
and \(D_ae_{i,t}=(\xi/\sigma_a(\xi))^te_{i,t}\).
Write \(R_a=\eta^{h_a}P^{-j_a}D_a\sigma_a:V_i\to V_j\),
with \(\sigma_a(\sum_t x_te_{i,t})=\sum_t\sigma_a(x_t)e_{j,t}\).
Whenever \(t\in\mathbb Z/c\mathbb Z\), we put \(\lambda_{i,t}=\theta_i^{q^{-t}}\).
Then, by \hyperref[symp:colour-arrow]{the formula for \(\theta_i\)},
\(\lambda_{i,t}^{\ell^{-h_a}\sigma_a}(\delta_a\circ\mu)
=\lambda_{j,t-j_a}\).
\(D_aPD_a^{-1}=(\xi/\sigma_a(\xi))P\)
and \((\xi/\sigma_a(\xi))^c=1\).
Thus, we write the rotation matrix \(R_a\)
on the lines \(\mathbb K e_{j,t-j_a}\).
Put \(r(a,b)=(\sigma_a(\eta)/\eta)^{h_b}
(\xi/\sigma_a(\xi))^{-j_b}\), and \(R_aR_b=r(a,b)R_{ab}\)
and \(r(a,b)=\varepsilon^{b_0k_a(h_b+fj_b)}\).
Since \(P^c=I\) and \(\varepsilon^{b_0fc}=1\), \(R_a(j_a+c)=R_a(j_a)\) and \(r(a,b;j_b+c)=r(a,b;j_b)\).

Put \(C_i(a)=w_i^{-k_aL_a}\)
and \(T_a=C_i(a)R_a\) for \(a:i\to j\).
Fix \(b:i\to j\) and \(a:j\to k\) and put \(B(a,b)=C_j(a)\sigma_a(C_i(b))/C_i(ab)\).
Thus, \(B(a,b)=w_i^{k_aL_aL_b}w_j^{-k_aL_a}\).
By \hyperref[symp:colour-arrow]{the formula at \(z\)},
\(\delta_b(\bar p)=w_j^{q^{j_b}}w_i^{-L_b\ell^{-h_b}}\).
Then, \(A(a,b)/B(a,b)
=w_i^{k_aL_aL_b(\ell^{-h_b}-1)}w_j^{-k_aL_a(q^{j_b}-1)}\).
By Proposition~\ref{symp:one-norm-cochain},
\(A(a,b)/B(a,b)=\varepsilon^{b_0k_a(h_b+fj_b)}=r(a,b)\).
Consequently, \(T_aT_b=A(a,b)T_{ab}\)
for every \(b:i\to j,a:j\to k\).
We consider \(\sigma_a=1\), with \(k_a=0\)
and \(C_i(a)=1\).
Thus, \(T_a=R_a\)
for field maps \((h_a,1,1)\) and multiplier maps \((0,1,\delta_a)\).

By Lemma~\ref{symp:tensor}, we write \(\mathcal T_a\)
with the ordinary permutations \(P_{\pi_a}\).
Write \(v=\bigotimes_i v_i\in\mathcal V\).
Thus, \(\mathcal T_a\mathcal T_b(v)=\prod_i A_i(a,b)\mathcal T_{ab}(v)\).
We obtain \(\prod_i A_i(a,b)=\sigma_a(\prod_i\delta_{b,i})(t_a)^{-1}\).
Write quadratic involution products \(J_\alpha\)
from Proposition~\ref{symp:fiber}.
Put \(\mathcal V_\epsilon=\bigcap_\alpha\ker(J_\alpha-\epsilon_\alpha I)\),
with \(\epsilon_\alpha\in\{1,-1\}\).
We suppose that \(\mathcal T_a\mathcal V_\epsilon=\mathcal V_\epsilon\)
and \(\mathcal T_b\mathcal V_\epsilon=\mathcal V_\epsilon\).
Thus, \(\mathcal T_a\mathcal T_b|_{\mathcal V_\epsilon}
=\sigma_a(\prod_i\delta_{b,i})(t_a)^{-1}\mathcal T_{ab}|_{\mathcal V_\epsilon}\).\qedhere
\end{proof}

We fix the Sylow \(d\)-torus \(\mathbf S\).
Choose an active colour \((\theta,\nu)\)
on a norm-one block of \(\mathbf S\).
Let \(x\ne x^{-1}\) be its eigenvalue
with \(x^{q^e}=x^{-1}\).
Thus, inversion on \([x]=x^{\langle q\rangle}\)
has order \(2\).
Write \(|[x]|=2c\)
and \(e\equiv c\pmod{2c}\).
Put \(D=e/c\), with \(2\nmid D\).
We fix \([x]\) with multiplicity \(m\) and the hermitian space \(W_x\).
Over \(\F_{q^{2c}}/\F_{q^c}\), \(\operatorname{Isom}(W_x)=\operatorname{GU}_m(q^c)\).
Since \(\operatorname{ord}_p(q^c)=2D\), \(\operatorname{ord}_p(-q^c)=D\).
We consider every pair \([y]\ne[y^{-1}]\)
in the residual space \(V_{\mathrm{res}}\).

\begin{lemma}\label{symp:gu-hc-source}
We fix the unipotent partition \(\lambda\)
of \(\operatorname{GU}_m(q^c)\).
Put \(\operatorname{core}_2(\lambda)=\Delta_t=(t,t-1,\ldots,1)\)
and \(r=(|\lambda|-|\Delta_t|)/2\) and choose the cuspidal character \(\tau=\tau_{[x]}\in\Irr(\operatorname{GL}_{2c}(q))\),
with \(\tau^\vee=\tau\).
Thus, we write \(\tau^{\otimes r}\)
and the label \(\Delta_t\) on the symplectic cuspidal core \(\rho_0\).
We fix \(r>0\) and the Hecke algebra \(\mathcal H_{t,r}\)
of type \(B_r\).
In particular, \(q^{c(2t+1)}\) occurs at \(s_0\)
and \(q^{2c}\) at \(s_i\), for \(1\le i<r\).
\end{lemma}
\begin{proof}
By Jordan decomposition in \(\operatorname{GSp}_{2n}(q)\),
we write the ordinary series \(R_{L}^{\operatorname{GSp}_{2n}(q)}(\tau^{\otimes r}\otimes\rho_0)\).
Write \(\lambda\rightsquigarrow\mu\) when \(\lambda\setminus\mu\)
is a rim domino of size \(2\).
Thus, write one Levi step \(\operatorname{GL}_{2c}(q)\)
for \(\lambda\rightsquigarrow\mu\).
Write the staircase \(\Delta_t\)
at the cuspidal unitary rank \(|\Delta_t|\).
Then, by \citeby[Lemma~2.1 and its proof]{SympSrinivasanQuadratic},
we write \(\operatorname{quot}_2(\lambda)=(\alpha,\beta)\), with \(|\alpha|+|\beta|=r\).
Fix the orbit \([x]\) of length \(2c\)
for each cuspidal block \(\tau\).
Since \([x]=[x^{-1}]\), \(\tau^\vee=\tau\).
Write the permutations \(\mathfrak S_r\)
and the dualities \(C_2^r\) on \(\tau^{\otimes r}\).
Thus, write \(W(B_r)=C_2^r\rtimes\mathfrak S_r\).
By \citeby[\S\S7.2 and 7.6]{SympLustStevensDepthZero},
we write \(n_Q=2c\) and \(E_0=n_Q(2t+1)/2\).
Thus, \(E_0=c(2t+1)\)
at the sign change \(s_0\).
Fix adjacent equal blocks \(\operatorname{GL}_{2c}(q)\)
with exponent \(E_i=2c\).
Thus, \(T_{s_i}^2=q^{E_i}+(q^{E_i}-1)T_{s_i}\)
for \(0\le i<r\).\qedhere
\end{proof}

We consider \(\lambda\rightsquigarrow\lambda'\), with \(\lambda\setminus\lambda'\) a \(D\)-hook. Thus,
\(|\lambda|-|\lambda'|=D.\)
Since \(D\) is odd, we allow \(\operatorname{core}_2(\lambda)
\ne\operatorname{core}_2(\lambda')\).
We compute \((t,r)\) and \((t',r')\)
separately for the two ordinary series \(\lambda,\lambda'\).

\begin{lemma}\label{symp:gl-selfdual-operators}
We fix \(m=2c>1\)
and \(H=\operatorname{GL}_m(q)\).
Choose an arbitrary cuspidal \(\tau\in\Irr(H)\)
with \(\tau^\vee=\tau\).
Choose simultaneous maps \(F_h,S_\sigma,C\)
for field, coefficient and duality actions \(h,\sigma,\iota\).
Thus, \(F_hF_k=F_{h+k}\), \(S_\sigma S_\upsilon=S_{\sigma\upsilon}\)
and \(C^2=I\).
\(F_hS_\sigma=S_\sigma F_h\), \(F_hC=CF_h\)
and \(CS_\sigma=S_\sigma C\).
Choose a symplectic involution \(n\)
on a similitude Levi \(\widetilde L\).
Write \(C\otimes I\) on \(V_\tau\otimes V_{\pi_0}\),
with identity \(I\) on the residual factor \(V_{\pi_0}\).
\end{lemma}
\begin{proof}
By \citeby{Green}, choose the regular character \(\vartheta\)
of \(\F_{q^m}^\times\) for \(\tau\).
Since \(\tau^\vee=\tau\), \(\vartheta^{q^c}=\vartheta^{-1}\) on \(\vartheta^{\langle q\rangle}\).
\(\operatorname{ord}(\vartheta)\mid q^c+1\)
and \(q^c+1\mid(q^{2c}-1)/(q-1)\), and we choose a generator \(z\) of \(\F_{q^{2c}}^\times\)
and \(\F_q^\times=\langle z^{(q^{2c}-1)/(q-1)}\rangle\).
Thus, \(\omega_\tau=\vartheta|_{\F_q^\times}=1\).
Fix the upper unitriangular subgroup \(U_H\le H\)
and \(\psi(y)=\zeta_\ell^{\operatorname{Tr}_{\F_q/\F_\ell}(\sum_{i=1}^{m-1}y_{i,i+1})}\).
By \citeby[\S8.4]{ExcCarter}, \(\langle\operatorname{Ind}_{U_H}^H\psi,\tau\rangle=1\)
for each cuspidal \(\tau\).
Write the summand \(\mathcal V_H\)
of \(\operatorname{Ind}_{U_H}^H\psi\) with trivial scalar action \(\omega=1\).
Put \(J_{i,m+1-i}=(-1)^{i-1}\)
and \(J_{ij}=0\) for \(i+j\ne m+1\).
Put \(\iota(x)=Jx^{-\mathsf t}J^{-1}\)
and \(x^{-\mathsf t}=(x^{-1})^{\mathsf t}\).
Since \(J^{\mathsf t}=-J\), \(\iota^2=1\).
\(\iota(U_H)=U_H\)
and \(\iota(y)_{i,i+1}=y_{m-i,m+1-i}\), and \(\psi\circ\iota=\psi\).
Put \(D_H(t)=\operatorname{diag}(t^{m-1},t^{m-2},\ldots,t,1)\).
\(\iota(D_H(t))=t^{1-m}D_H(t)\)
and \((D_H(t)yD_H(t)^{-1})_{i,i+1}=ty_{i,i+1}\), and we write \(t_\sigma\in\F_\ell^\times\),
with \(\sigma(\zeta_\ell)=\zeta_\ell^{t_\sigma}\).
Thus, put \([CF](x)=F(\iota(x))\)
and \([S_\sigma F](x)=\sigma(F(D_H(t_\sigma)^{-1}x))\).
Whenever \(h\in\mathbb Z/f\mathbb Z\), we write \([F_hF](x)=F(x^{\ell^{-h}})\).
Whenever \(y\in U_H,x\in H\), \(S_\sigma F(yx)=\psi(y)S_\sigma F(x)\).
Since \(D_H(t_\sigma t_\upsilon)=D_H(t_\sigma)D_H(t_\upsilon)\),
\(S_\sigma S_\upsilon=S_{\sigma\upsilon}\).
\(J,D_H(t)\) are defined over \(\F_\ell\).
\(F_hC=CF_h\)
and \(F_hS_\sigma=S_\sigma F_h\).
\(\iota(D_H(t))=t^{1-m}D_H(t)\)
with scalar \(t^{1-m}I\).
Whenever \(F\in\mathcal V_H,z\in Z(H)\), \(F(zx)=F(x)\).
Thus, \(CS_\sigma=S_\sigma C\)
and \(C^2=I\) on \(\mathcal V_H\).
Write the multiplicity-one spaces \(V_\tau\subseteq\mathcal V_H\)
for colour maps \(V_\tau\to V_{\tau'}\), including returns \(\tau'=\tau\).

We fix the residual factor \(\widetilde X_0\)
and a representation \(\pi_0\) of \(\widetilde X_0\).
Write the inclusion \((A,g)\mapsto\operatorname{diag}(A,g,\mu(g)A^{-\mathsf t})\)
of \(\widetilde L=H\times\widetilde X_0\) and put \(n=\left(\begin{smallmatrix}0&J\\-J^{-\mathsf t}&0\end{smallmatrix}\right)\)
on the outer pair \(A\oplus A^*\).
Thus, we write \(n\oplus I\) on \(A\oplus V_0\oplus A^*\),
with identity \(I\) on \(V_0\).
\(n^2=I\)
and \(n\in X\).
On \(\widetilde L\), \(n(A,g)n^{-1}=(\mu(g)\iota(A),g)\).
Since \(\omega_\tau=1\), \(C\otimes I\)
is the operator on \(V_\tau\otimes V_{\pi_0}\).
We fix disjoint matrices \(n_i,n_j\),
with \(n_in_j=n_jn_i\), and \(n_i^{\ell^h}=n_i\)
and \(P_\pi n_iP_\pi^{-1}=n_{\pi(i)}\).\qedhere
\end{proof}

\begin{proposition}\label{symp:gu-hecke}
Write ordinary multiplicity spaces \(M\)
for the unitary colours \(\lambda\).
Write \(M'\) for the partitions \(\lambda'\),
with \(\lambda\rightsquigarrow\cdots\rightsquigarrow\lambda'\).
Then,
\(T_a^MT_b^M=T_{ab}^M\) and \(T_a^{M'}T_b^{M'}=T_{ab}^{M'}\).
\end{proposition}
\begin{proof}
By Lemma~\ref{symp:gl-selfdual-operators},
write an action \(C_2^r\rtimes\mathfrak S_r\)
on \(V_\tau^{\otimes r}\).
Put \(G=\operatorname{GSp}_{2n}(q)\).
Write \(\mathcal H_{t,r}=\operatorname{End}_G(R_L^G(\tau^{\otimes r}\otimes\rho_0))\)
and its double-coset line \(\mathcal H_s\), with \(\dim\mathcal H_s=1\).
Choose the maps \(F_h,S_\sigma,P_\pi\)
from \(\mathcal H_s\) to the target line \(\mathcal H_{s'}\).
By Lemma~\ref{symp:gu-hc-source}, we fix \(E>0\)
and \(T_s^2=q^E+(q^E-1)T_s\).
Consider \(aT_s\ne0\)
with \((aT_s)^2=q^E+(q^E-1)aT_s\).
Thus, \(a^2q^E=q^E\)
and \(a^2(q^E-1)=a(q^E-1)\).
Since \(q^E\ne1\), \(a=1\).
By \citeby[Lemma~4.7]{FeitMS}, \(T_s\mapsto T_{s'}\).

Fix a block of dimension \(m=2c\)
and inner symplectic rank \(r_0\).
Write the crossed roots \(\mathcal R_s\),
with \(|\mathcal R_s|=N\).
We count \(2mr_0\) roots with an inner coordinate,
\(\binom m2\) sums and \(m\) long roots.
We obtain \(N=2mr_0+m(m+1)/2\equiv c\pmod2\).
Thus, \(E=c(2t+1)\equiv N\pmod2\).
We fix an adjacent transposition \(s_i\)
of two blocks of dimension \(m\), and \(N=m^2\)
and \(E=m=2c\).
Write the root sum \(R_s\)
with the lift \(n_s\) and intertwiner \(C_s^2=I\).
The coefficient \([I]R_s^2=q^N\)
by the inverse formula for \(R_s\), and we write \(R_s=a_sT_s\)
and \(a_s^2q^E=q^N\).
Thus, \(a_s\in\{q^{(N-E)/2},-q^{(N-E)/2}\}\subseteq\mathbb Q^\times\).
The linear coefficient \(q^E-1\ne0\)
fixes the sign \(a_s/q^{(N-E)/2}\) under \(\mathcal H_s\to\mathcal H_{s'}\).

Then, \(\mathcal H_{t,r,\mathbb Q}\) is split over \(\mathbb Q\) by \citeby[Lemma~4.7(iii)]{FeitMS}.
Given a simple module \(M\), the matrices are \(r_M(T_s)\in\operatorname{Mat}_{\dim M}(\mathbb Q)\).
Write coefficient action \(T_a^M(v)=\sigma_a(v)\)
on the rational model \(M\).
\(T_a^MT_b^M=T_{ab}^M\)
for every return \(a,b\).
Write the ordinary flip \(P_\pi(\bigotimes_i v_i)=\bigotimes_i v_{\pi^{-1}(i)}\)
on factors \(M_i\) with equal labels \(M_i\simeq M_j\).
Thus, \(P_\pi P_\omega=P_{\pi\omega}\)
and \(S_\sigma P_\pi=P_\pi S_\sigma\).
We fix the two pairs \((t,r),(t',r')\)
separately for \(\lambda,\lambda'\).
\(T_a^MT_b^M=T_{ab}^M\)
and \(T_a^{M'}T_b^{M'}=T_{ab}^{M'}\).\qedhere
\end{proof}


\begin{lemma}\label{symp:unitary-inertia}
Put \(T=\{x\in\F_{q^{2e}}^\times:x^{q^e+1}=1\}\).
We fix an active colour \(\theta\in\Irr(T)\)
with \(\theta^2\ne1\) and \(|\theta^{\langle q\rangle}|=2c\).
Choose an arbitrary extension \(\widetilde\theta\in\Irr(\widetilde T\mid\theta)\).
\(|\widetilde\theta^{\langle q\rangle}|=2c\).
Thus, \(I_{\widetilde\theta}=\langle\widetilde T,v^{2c}\rangle\)
with \(I_{\widetilde\theta}/\widetilde T\simeq C_D\), for \(D=e/c\).
Choose \(\Lambda(\widetilde\theta)\in\Irr(I_{\widetilde\theta}\mid\widetilde\theta)\)
with \(\Lambda(\widetilde\theta)(v^{2c})=\widetilde\theta(-1)\), and \(\Lambda(\widetilde\theta^a)=\Lambda(\widetilde\theta)^a\)
for field maps \(a=u^h\), coefficient maps \(a=\sigma\in\HH\),
multiplier twists \(a=\delta\circ\mu\) and rotations \(a=v^j\).
\end{lemma}
\begin{proof}
Put \(\widetilde\theta^{q^{2c}}/\widetilde\theta=\delta\circ\mu\),
with \(\delta\in\Irr(\F_q^\times)\).
\((\delta\circ\mu)(zI)=1\)
and \(\mu(zI)=z^2\), for \(z\in\F_q^\times\).
Thus, \(\delta^2=1\).
\((\delta\circ\mu)^q=\delta\circ\mu\)
and \(|\widetilde\theta^{\langle q\rangle}|\in\{2c,4c\}\), and we write \(d=2cD\), with \(2\nmid D\).
Since \(|\widetilde\theta^{\langle q\rangle}|\mid d\),
\(|\widetilde\theta^{\langle q\rangle}|=2c\).
By \hyperref[symp:negmatrix]{the model \(A\)},
write \(\widetilde K=\langle\widetilde T,v\rangle\)
and \(K=\langle T,v\rangle\).
We fix \(\chi\in\Irr(\widetilde K\mid\widetilde\theta)\)
and its space \(V_\chi\).
Choose the lines \(\mathbb K e_t\)
with distinct weights \(\theta^{q^{-t}}\), for \(t\in\mathbb Z/2c\mathbb Z\).
\(v(\mathbb K e_t)=\mathbb K e_{t+1}\)
and \(\chi|_K\in\Irr(K)\).
Suppose that \(\chi(\delta\circ\mu)=\chi\)
for \(\delta\in\Irr(\F_q^\times)\).
Since \(\widetilde K/K\simeq\F_q^\times\), \(\delta=1\)
by \hyperref[lem:detfiber]{the quotient formulas for \(\widetilde K/K\)}.

\((v^{2c})^D=-I\)
and \(s=\widetilde\theta(-1)\in\{1,-1\}\).
Since \(2\nmid D\), \(s^D=s\).
Write every inertia value \(\zeta=s\kappa\),
with \(\kappa\in\mu_D\) and \(\zeta^D=s\).
Thus, \(\zeta\in\mu_{2D}\subseteq\mu_d\)
and \(\sigma(\zeta)=\zeta\), for \(\sigma\in\HH\).
\(d\mid p-1\)
and \(uv=vu\) for the field lift \(u\), and we consider multiplier twists \(\delta\circ\mu\)
and rotations \(v^j\).
Since \(\mu(v)=1\), \((\delta\circ\mu)(v^{2c})=1\).
\(u^{-h}(-I)u^h=-I\),
\(v^{-j}(-I)v^j=-I\) and \(\delta(\mu(-I))=1\), and \(\Lambda(\widetilde\theta^a)(v^{2c})
=\Lambda(\widetilde\theta)^a(v^{2c})=s\).
Thus, \(\Lambda(\widetilde\theta^a)=\Lambda(\widetilde\theta)^a\)
on \(I_{\widetilde\theta^a}=I_{\widetilde\theta}\).\qedhere
\end{proof}


\subsectionanchor{symp:conjugate-levi}
Put \(\widetilde{\mathbf G}=\operatorname{GSp}_{2n}\)
over \(\F_q\), with \(q=\ell^f\) and \(2\nmid q\).
Put \(\widetilde G=\widetilde{\mathbf G}(\F_q)\).
We fix a split rational Borel \(\widetilde{\mathbf B}\)
and \(\widetilde B=\widetilde{\mathbf B}(\F_q)\).
Choose a standard Levi \(\mathbf L\)
and \(L=\mathbf L(\F_q)\).
We fix a cuspidal pair \((L,V)\)
and \(P=LU\).
Write \(r_V:L\to\operatorname{GL}(V)\)
with \(r_V(lu)=r_V(l)\), for \(l\in L,u\in U\).
Put \(I_P(V)=\{v:\widetilde G\to V:v(xg)=r_V(x)v(g),\ x\in P\}\).
Put \(V(x)=r_V(x)\) for \(x\in P\).
Write the reflection group \(W_V=\N_{\widetilde G}(L,V)/L\)
and a positive system \(\mathcal R_V^+\).
Since \(Z(\widetilde{\mathbf G})\simeq\mathbf G_m\), \(W_V\)
is the full relative group \(\N_{\widetilde G}(L,V)/L\).
By \citeby[\S4.1, (4.3)]{FeitMS}, \(E_s>0\)
in \(T_s^2=q^{E_s}+(q^{E_s}-1)T_s\).

\begin{lemma}\label{symp:levi-links}
Then, we fix \(w\in W(C_n)\)
with \(w\Delta_L=\Delta_{L'}\) and \(w\mathcal R_V^+=\mathcal R_{{}^nV}^+\).
Write the positive systems \(\Delta_L,\Delta_{L'}\)
from the ambient chamber \(\widetilde B\).
Choose a lift \(n\in\widetilde G\)
of \(w\) and \(P'=L'U'\).
Put \(J_n:I_P(V)\to I_{P'}({}^nV)\), with
\([J_nv](g)=q^{l(w)/2}|U'|^{-1}\sum_{y\in U'}v(n^{-1}yg)\).
Write the absolute Weyl length \(l(w)\)
of \(w\Delta_L=\Delta_{L'}\).
Thus, \(J_{n_s}\cdots J_{n_1}=J_{n_s\cdots n_1}\)
on the naturally conjugated sources \({}^{n_j\cdots n_1}V\).
Write \(n'=hn\), with \(h\in L'\), and \({J_{hn}=r_{{}^nV}(h^{-1})J_n}\).
We fix prime-field isometries \(n\)
and coefficient automorphisms \(\sigma\).
\(\mathcal S_\sigma J_n
=\sigma(q^{l(w)/2})q^{-l(w)/2}J_n\mathcal S_\sigma\).
We consider field maps \(\phi^h\) on \(U'\)
and multiplier twists \(\delta\circ\mu\), with \(\delta(\mu(n))=1\).
\(\mathcal F_hJ_n=J_{\phi^h(n)}\mathcal F_h\)
and \(M_\delta J_n=J_nM_\delta\).
\end{lemma}
\begin{proof}
First, we put \([R(x)v](g)=v(gx)\)
for \(x,g\in\widetilde G\).
\(J_nR(x)=R(x)J_n\)
and \(r_{{}^nV}(l')=r_V(n^{-1}l'n)\), for \(l'\in L'\).
Since \(l'U'(l')^{-1}=U'\), \([J_nv](l'u'g)=r_{{}^nV}(l')[J_nv](g)\)
for \(l'\in L',u'\in U'\).
Put \(K_n=q^{-l(w)/2}J_n\)
and \(\mathcal I(w)=\{\alpha\in\Phi^+:w^{-1}\alpha\in\Phi^-\}\) and write the ordered root product \(U(w)=\prod_{\alpha\in\mathcal I(w)}U_\alpha\),
with \(|U(w)|=q^{l(w)}\).
Put \(U_c=U'\cap nUn^{-1}\).
\(U'=U_cU(w)\) and \(|U'|=|U_c|q^{l(w)}\).
Thus, \([K_nv](g)=q^{-l(w)}\sum_{y\in U(w)}v(n^{-1}yg)\).
Choose \(w=w_s\cdots w_1\)
with \(l(w)=\sum_jl(w_j)\).
By \citeby[Propositions~10.2.2 and 10.7.2]{ExcCarter},
we choose elementary parabolic changes \(w_j\), with \(b_j=l(w_j)\).
Suppose that \(l(w_2w_1)=l(w_2)+l(w_1)\).
\((y_1,y_2)\mapsto n_2y_1n_2^{-1}y_2\)
is a bijection \(U(w_1)\times U(w_2)\to U(w_2w_1)\).
Thus, \(K_{n_2}K_{n_1}=K_{n_2n_1}\)
and \(J_{n_2}J_{n_1}=J_{n_2n_1}\).
We find \(q^{l(w_2)/2}q^{l(w_1)/2}=q^{l(w_2w_1)/2}\).
Thus, \(J_{\mathbf s}=J_{\mathbf t}\)
for braid paths \(\mathbf s,\mathbf t\) with \(n_{\mathbf s}=n_{\mathbf t}\).

Choose a shortest path \(\mathcal C_0,\ldots,\mathcal C_s\)
for \(w\).
Put \(w_{<j}=w_{j-1}\cdots w_1\)
and take a current relative root \(\beta_j\).
We suppose that its wall \(\ker\beta_j\)
occurs at step \(j\).
Thus, \(\alpha=w_{<j}^{-1}\beta_j\in\mathcal R_V^+\).
\(w\alpha<0\)
by \(l(w)=l(w_s\cdots w_{j+1})+l(w_jw_{<j})\), and \(w\alpha>0\)
by \(w\mathcal R_V^+=\mathcal R_{{}^nV}^+\).
Thus, \(\ker\beta_j\)
is absent from the shortest path \(\mathcal C_0,\ldots,\mathcal C_s\).
Write the split-centre coordinates \(x_1,\ldots,x_t\)
of \(\mathbf L\), modulo \(Z(\widetilde{\mathbf G})\).
We consider the walls \(x_i=x_j,x_i=-x_j,x_i=0\)
in the restricted arrangement \(\mathcal H\).
Choose a chamber \(\mathcal C\)
with \(0<|x_{\pi(1)}|<\cdots<|x_{\pi(t)}|\)
and \(\operatorname{sgn}(x_i)=\epsilon_i\).
We consider one crossing \(A_i\leftrightarrow A_j\)
or \(A_i\leftrightarrow A_i^*\) at each wall \(H_j\), and \(H_i\ne H_j\)
for \(i\ne j\) along a shortest path \(\mathcal C_0,\ldots,\mathcal C_s\).
Thus, write \(b_j\) for the positive root count at \(H_j\), with \(l(w)=\sum_jb_j\).
\(b_j=(\dim A_i)(\dim A_k)\)
for \(A_i\leftrightarrow A_k\), including \(\dim A_i\ne\dim A_k\) and that \(b_j=2(\dim A_i)r_0+(\dim A_i)(\dim A_i+1)/2\)
for \(A_i\leftrightarrow A_i^*\) across inner rank \(r_0\).

Put \(\mathcal H_{\mathrm{rel}}=\{\ker\alpha:\alpha\in\mathcal R_V^+\}\).
By \citeby[Propositions~10.5.1, 10.7.3]{ExcCarter},
we choose an elementary lift \(n\) at \(H_j\notin\mathcal H_{\mathrm{rel}}\).
\(K_{n^{-1}}K_n=q^{-b_j}I\)
on the corresponding cuspidal pair \((L,V)\).
Then, by \citeby[proof of Proposition~4.16, Step~1]{FeitMS},
\(J_{n^{-1}}J_n=q^{b_j}K_{n^{-1}}K_n=I\).
Fix two paths \(\mathcal P_1,\mathcal P_2\)
with positive relative systems \(\mathcal R_{V_j}^+\).
Then, we consider the concatenation \(\mathcal P_2*\mathcal P_1\)
in one relative chamber \(\mathcal C_{\mathrm{rel}}\).
Thus, choose rank \(2\) braid steps \(\mathbf s\leftrightarrow\mathbf t\)
and adjacent inverse crossings \((n,n^{-1})\).
The wall sets \(\mathcal H(\mathbf s)=\mathcal H(\mathbf t)\)
exclude \(\mathcal H_{\mathrm{rel}}\).
\(J_{\mathbf s}=J_{\mathbf t}\)
and \(J_{n^{-1}}J_n=I\).
Thus, \(J_{n_s}\cdots J_{n_1}=J_{n_s\cdots n_1}\)
for compatible lifts \(n_1,\ldots,n_s\).

Write \(n'=hn\), with \(h\in L'\), and \(v(n^{-1}h^{-1}yg)=r_{{}^nV}(h^{-1})v(n^{-1}yg)\).
Thus, we obtain \({J_{hn}=r_{{}^nV}(h^{-1})J_n}\).
We consider a repeated reflection lift \(n\)
with \(n^2=h\in L\), and \(J_nJ_n=J_h=r_V(h^{-1})\)
on the naturally conjugated source \({}^nV\).
We fix linear source matrices \(S_1,\ldots,S_s\)
after the links \(J_{n_1},\ldots,J_{n_s}\).
We find \((S_sJ_{n_s})\cdots(S_1J_{n_1})
=S_s\cdots S_1J_{n_s\cdots n_1}\).
We suppose that \(S_s\cdots S_1=cI\)
and obtain that \((S_sJ_{n_s})\cdots(S_1J_{n_1})=cJ_{n_s\cdots n_1}\).

Put \([\mathcal S_\sigma v](g)=\sigma(v(g))\)
and \([\mathcal F_hv](g)=v(\phi^{-h}(g))\).
Write the bijection \(\phi^h:U'\to\phi^h(U')\)
and \(|\phi^h(U')|=|U'|\), and \(\mathcal F_hJ_n=J_{\phi^h(n)}\mathcal F_h\)
on the field-conjugate parabolics \(\phi^h(P),\phi^h(P')\).
Since \(n\in\operatorname{Sp}_{2n}(\F_\ell)\),
\(\phi^h(n)=n\) and \(\mu(n)=1\).
Whenever \(\delta\in\Irr(\F_q^\times)\), we put \([M_\delta v](g)=\delta(\mu(g))v(g)\).
\(\mu(y)=1\)
for \(y\in U'\), and \(\delta(\mu(n))=1\).
Thus, \(M_\delta J_n=J_nM_\delta\).
\(\sigma(|U'|^{-1})=|U'|^{-1}\)
and \(\mathcal S_\sigma K_n=K_n\mathcal S_\sigma\), and \(\mathcal S_\sigma J_n
=\sigma(q^{l(w)/2})q^{-l(w)/2}J_n\mathcal S_\sigma\).\qedhere
\end{proof}

We fix a mixed operation \(a\)
on the cuspidal pairs \((L,V)\).
Write the returning coset \(\mathcal C(a)=W_{V'}w_a\)
and the positive systems \(\mathcal R_{V^a}^+,\mathcal R_{V'}^+\).
Put \(\mathcal C_{V'}=\{w\mathcal R_{V'}^+:w\in W_{V'}\}\).
\(W_{V'}\) acts simply transitively on \(\mathcal C_{V'}\).
Thus, we choose the unique \(c(a)\in\mathcal C(a)\)
with \(c(a)\mathcal R_{V^a}^+=\mathcal R_{V'}^+\).
\(c(a)c(b)=c(ab)\)
for composable operations \(a,b\).
Thus, we choose one block word \((n_1,\ldots,n_s)\)
at the cuspidal labels \(V_j,V_j'\) of both calculations.
We consider \(\mathcal H_s,\mathcal H_{s'}\) for simple reflections \(s,s'\),
with \(s'=c(a)sc(a)^{-1}\).
\(J_{c(a)}T_sJ_{c(a)}^{-1}\in\mathcal H_{s'}\)
by the adjacent-wall path \((c(a),s,c(a)^{-1})\).
Thus, \(\dim\mathcal H_s=\dim\mathcal H_{s'}=1\)
and \(J_{c(a)}T_sJ_{c(a)}^{-1}=a_sT_{s'}\).
\(T_s^2=q^E+(q^E-1)T_s\),
with \(E>0\) and \(q^E\in\mathbb Q\).
By \citeby[Lemma~4.7]{FeitMS}, \(a_s=1\)
under group and coefficient actions \(a\).

\begin{lemma}\label{symp:quadratic-link}
We fix a cuspidal character \(\pi\)
of the similitude group \(G_0\).
With \(\epsilon=\varepsilon_q\), we put \(s=\epsilon(-1)\) and \(\xi^2=s\).
Write \(\pi_\epsilon=\pi\otimes(\epsilon\circ\mu)\)
for the quadratic coordinate \(\theta=\epsilon\).
We fix the outer reflection \(j\).
Thus, we find \((\epsilon\otimes\pi)^j=\epsilon\otimes\pi_\epsilon\).
We suppose that \(\pi_\epsilon=\pi\)
and choose \(E\), with \(E^2=I\).
Whenever \(g\in G_0\), \(E r_\pi(g)E^{-1}=\epsilon(\mu(g))r_\pi(g)\).
We consider odd \(d\)
and mixed maps \(S_a:V_\pi\to V_{\pi^a}\).
Choose the signs \(E_\pi\)
with \(S_a(\xi E_\pi)S_a^{-1}=\xi E_{\pi^a}\).
By {\rm Proposition~\ref{symp:odd-cusp-source}}, we consider even \(d\).
We include both cases \(d\equiv0,1\pmod2\).
\(A_a^\chi A_b^\chi={\rm \hyperref[symp:universal-neg]{A(a,b)}}A_{ab}^\chi\)
on each ordinary Harish--Chandra character \(\chi\), including \(\pi_\epsilon\ne\pi\).
\end{lemma}
\begin{proof}
First, choose a basis \((e,f)\)
on the outer symplectic plane \(H\).
Put \(j(e)=-f\), \(j(f)=e\)
and \(j|_{H^\perp}=I\).
Thus, \(j^2|_H=-I\)
and \(j(x,g)j^{-1}=(\mu(g)x^{-1},g)\)
on \(\operatorname{GL}_1(q)\times G_0\).
\(\epsilon(-1)=s\)
is the scalar at \(j^2\).
Write \(\phi\) for the field map
and \(S_a\) for the source map on \(V\).
Define \((\widehat S_av)(x)=\delta_a(\mu(x))S_a(v(\phi^{-h_a}(x)))\)
before the parabolic change \(P\to P'\).
Put \(r_{V^a}(l)=\delta_a(\mu(l))S_ar_V(\phi^{-h_a}(l))S_a^{-1}\)
for \(l\in L\).
\((\widehat S_av)(lx)=r_{V^a}(l)(\widehat S_av)(x)\), and \(\mu(u)=1\)
for \(u\in U\), and \(\widehat S_av\in I_{P^a}(V^a)\).

Suppose that \(\pi_\epsilon=\pi\)
and fix the root-sum operator \(\mathcal I\).
Write its kernel \(f_j\)
with \(f_j(j)=E\).
We fix the crossed radical \(U_j\)
with \(|U_j|=q^N\), and \(E^2=I\)
and \([1]\mathcal I^2=|U_j|\epsilon(-1)=sq^N\).
Thus, we choose the normalized generator \(T\)
with \(T^2=q^{e_H}+(q^{e_H}-1)T\), for \(e_H>0\).
\(\mathcal I=aT\)
and \(a^2=sq^{N-e_H}\), and we choose the sign \(E\)
with \(\mathcal I=\xi q^{(N-e_H)/2}T\).
Accordingly, by Lemma~\ref{symp:levi-links}, \(T\mapsto T'\)
on the target double-coset line \(\mathcal H_{j'}\).
Write \(S_aE_\pi S_a^{-1}=c_aE_{\pi^a}\)
and \(\widehat S_a\mathcal I_\pi\widehat S_a^{-1}=c_a\mathcal I_{\pi^a}\), and \(c_a=\sigma_a(\xi q^{(N-e_H)/2})/(\xi q^{(N-e_H)/2})\).
Consider odd \(d=\operatorname{ord}_p(q)\).
\((q/p)=1\)
and \(\sigma(\sqrt q)=\sqrt q\), for \(\sigma\in\HH\).
We include square \(q\), with \(\sqrt q\in\mathbb Q\).
Thus, \(c_a=\sigma_a(\xi)/\xi\in\{1,-1\}\).
\(\sigma_a(\xi)c_a=\xi\)
and \(S_a(\xi E_\pi)S_a^{-1}=\xi E_{\pi^a}\).
We allow rescaling \(S'_a=u_aS_a\), with \(u_a\in\mathbb K^\times\).
Thus, \(S'_aE_\pi(S'_a)^{-1}=S_aE_\pi S_a^{-1}\).

If \(d\) is even, we choose the model \(\mathcal V\) common to all \(\pi\otimes(\delta\circ\mu)\).
By Lemma~\ref{symp:commoncore}, we include rank \(0\)
with \(\mathcal V_0=\{F:\F_q^\times\to\mathbb K\}\).
Put \([E_\epsilon F](x)=\epsilon(\mu(x))F(x)\)
on \(\mathcal V\), and \([E_\epsilon F](z)=\epsilon(z)F(z)\) on \(\mathcal V_0\).
Then, by \hyperref[symp:sourcecomm]{the formula for \(E_\epsilon\)},
\(S_aE_\epsilon S_a^{-1}=\epsilon(t_a)^{-1}E_\epsilon\).
Thus, we write \(\delta_{ab}(z)=\delta_a(z)\sigma_a(\delta_b(z^{\ell^{-h_a}}))\)
for \(z\in\F_q^\times\).
\(S_aS_b=A(a,b)S_{ab}\)
and \(\widehat S_a\widehat S_b=A(a,b)\widehat S_{ab}\).

We suppose that \(\pi_\epsilon=\pi\)
and write the relative groups \(W(B_{r_+}),W(B_{r_-})\).
By \citeby[Lemma~4.7(iii)]{FeitMS}, choose rational models \(M\)
of the corresponding Hecke algebras \(\mathcal H_+,\mathcal H_-\).
The normalized generators \(T_s\)
satisfy \(T_s\mapsto T_{s'}\) under the mixed maps \(a\).
Put \(B_a=C_{\sigma_a}P_{\omega_a}\)
on the rational factors \(M\).
Write \([C_\sigma v]_i=\sigma(v_i)\)
and \(P_\omega(\bigotimes_i v_i)=\bigotimes_i v_{\omega^{-1}(i)}\).
Thus, \(B_aB_b=B_{ab}\).
Put \(\widehat S_a=A_a^\chi\otimes B_a\)
on the isotypic space \(V_\chi\otimes M\).
By Lemma~\ref{symp:commoncore}, \(A_a^\chi A_b^\chi=A(a,b)A_{ab}^\chi\).

Alternatively, we suppose that \(\pi_\epsilon\ne\pi\)
and fix the number \(r_-\) of quadratic coordinates.
On \(C_2^{r_-}\rtimes\mathfrak S_{r_-}\), we put \(\eta((u_1,\ldots,u_{r_-}),\omega)=\prod_i u_i\).
\(W(D_{r_-})=\ker\eta\)
because \(\eta=-1\) has source action \(\pi\mapsto\pi_\epsilon\).
We consider \(r_->0\)
and the sources \(V_0=V,V_1={}^jV\).
Whenever \(i=0,1\), put \(\mathcal I_i=I_P(V_i)\).
Write \(J_{10}:\mathcal I_0\to\mathcal I_1\)
and \(J_{01}:\mathcal I_1\to\mathcal I_0\)
for the last reflection \(j\).
We include \(E_\epsilon\) and the divisor \(q^{N/2}\)
in \(J_{10},J_{01}\).
Thus, \(N=2m+1\)
for inner symplectic rank \(m\).
By Lemma~\ref{symp:levi-links}, \(J_{01}J_{10}=J_{10}J_{01}=sI\)
from \(j^2|_H=-I\) and \(E_\epsilon^2=I\).
Write the coefficient ratio \(c_a\)
of \(J_{10},J_{01}\).
Then, \(c_a=\epsilon(t_a)^{-1}(\sqrt q/\sigma_a(\sqrt q))^N\).
By Lemma~\ref{symp:gausssign}, \(G_q^2=sq\)
and \(\sigma_a(G_q)/G_q=\epsilon(t_a)\).
Thus, \(\sigma_a(\xi)/\xi\in\{1,-1\}\)
and \(\sigma_a(\sqrt q)/\sqrt q\in\{1,-1\}\).
Since \(N\) is odd, \(c_a=\sigma_a(\xi)/\xi\).
Put \(J'_{10}=\xi^{-1}J_{10}\)
and \(J'_{01}=\xi^{-1}J_{01}\), and \(J'_{01}J'_{10}=J'_{10}J'_{01}=I\).
We fix the stabilizer \(\Gamma_{\{\pi,\pi_\epsilon\}}\)
of the unordered pair \(\{\pi,\pi_\epsilon\}\).
Write \(j(a)\in\{0,1\}\)
for its permutation \(i\mapsto i+j(a)\pmod2\).
Thus, \(j(ab)=j(a)+j(b)\pmod2\).
Thus, \(\widehat S_aJ'_{ij}\widehat S_a^{-1}=J'_{a(i),a(j)}\).

With \(J'_{00}=J'_{11}=I\), we put \(R_a=J'_{0,j(a)}\widehat S_a\).
Then, \(R_aR_b=A(a,b)R_{ab}\)
on the returned induced space \(\mathcal I_0\).
By Section~\ref{symp:multiplicity}, write \(\varphi\)
for the fork action on \(\mathcal H(D_{r_-})\).
Put \(\mathcal H_i=\operatorname{End}_{\widetilde G}(\mathcal I_i)\)
and \(\mathcal H_i\simeq\mathcal H(D_{r_-})\).
Consequently, \(\varphi:\mathcal H_1\to\mathcal H_0\)
is \(h\mapsto J'_{01}hJ'_{10}\).
Using Lemma~\ref{symp:crossed} for the two degenerate labels
\(M^+,M^-\), choose rational tableau maps \(B_a\)
with \(B_aB_b=B_{ab}\).
Fix \(\Gamma_\chi=\{a:\chi^a=\chi\}\)
before the factorization \(R_a=A_a^\chi\otimes B_a\).
Whenever \(a,b\in\Gamma_\chi\), \(A_a^\chi A_b^\chi=A(a,b)A_{ab}^\chi\).
We include \(r_-=0\), with no \(J_{10},J_{01},\varphi\).
We fix a field period \(a=(h,1,1)\)
with \(\phi^h=\operatorname{Int}(z_a)\), \(z_a\in L\) and \(\mu(z_a)=1\).
\(j(a)=0\)
and \(S_a=r_V(z_a)\), and \((\widehat S_av)(x)=r_V(z_a)v(z_a^{-1}xz_a)=v(xz_a)\).\qedhere
\end{proof}

\begin{lemma}\label{symp:row-inertia}
We fix an ordered symbol \(\Lambda=(B_0,B_1)\).
We consider negative period \(d=2e\)
and its ordered core \(\Lambda_0=(B_0^0,B_1^0)\) and write \(\lambda_{j,t}\), for \(0\le j<e,t\in\{0,1\}\),
for the \(2e\) quotient partitions of \(\Lambda\).
Thus, \((B_0,B_1)\mapsto(B_1,B_0)\)
has action \((\Lambda_0,\lambda_{j,t})\mapsto(\Lambda_0^{\mathrm{row}},\lambda_{j,1-t})\).
\(\lambda_{j,t}\mapsto\lambda_{j,1-t}\)
is the quadratic twist \(\chi_s\mapsto\chi_{s+e}\) on \(C_{2e}\).
Alternatively, we consider positive odd \(d\)
and the \(d\)-hook core \(\Lambda_0\).
Write the core exchange \(\Lambda_0\mapsto\Lambda_0^{\mathrm{row}}\)
and the orientation sign \(\chi_{j,t}\mapsto\chi_{j,1-t}\).
We include fixed labels \(\Lambda=\Lambda^{\mathrm{row}}\)
and the index \(2\) sign kernel \(\ker\varepsilon\).
Write the constituents \(V^+,V^-\).
We fix \(g\) with odd diagram action \(\varepsilon(g)=-1\).
\(gV^+=V^-\) and \(gV^-=V^+\).
\end{lemma}
\begin{proof}
First, we fix finite beta-sets \(B_0,B_1\)
and negative period \(d=2e\).
Put \(C_{j,t}=\{k\ge0:j+ek\in B_{t+k\bmod2}\}\),
with \(0\le j<e,t\in\{0,1\}\), and we consider a cohook \((j+ek,r)\mapsto(j+e(k-1),1-r)\),
with \(k\ge1\) and \(r=t+k\pmod2\).
Thus, \(C_{j,t}\mapsto(C_{j,t}\setminus\{k\})\cup\{k-1\}\)
when \(k-1\notin C_{j,t}\).
Write \(C_{j,t}=\{k_1<\cdots<k_m\}\)
and \(\lambda_{j,t}=(k_m-m+1,\ldots,k_2-1,k_1)\) and put \(C^0_{j,t}=\{0,\ldots,m-1\}\)
for the packed runner \(C_{j,t}\).
\(k_i=\lambda_{j,t,m+1-i}+i-1\)
for \(1\le i\le m\).
Write the inverse construction \((C^0_{j,t},\lambda_{j,t})\mapsto C_{j,t}\), and \(\operatorname{rk}(\Lambda)-\operatorname{rk}(\Lambda_0)
=e\sum_{j,t}|\lambda_{j,t}|\).
Thus, we write the block weight \(w=\sum_{j,t}|\lambda_{j,t}|\).
Put \(\delta(\Lambda)=|B_0|-|B_1|\)
and \(\delta(\Lambda')=\delta(\Lambda)\pm2\) for one cohook \(\Lambda\to\Lambda'\), and \(\delta(\Lambda')=\delta(\Lambda)+2\pmod4\)
when \(\delta(\Lambda)\in2\mathbb Z\).
Thus, write the orthogonal types \(\varepsilon(\Lambda),\varepsilon(\Lambda')\),
with \(\varepsilon(\Lambda')=-\varepsilon(\Lambda)\)
and \(\varepsilon(\Lambda_0)=(-1)^w\varepsilon(\Lambda)\).

Write the runner index \(s=j+et\pmod{2e}\), and \((B_0,B_1)\mapsto(B_1,B_0)\)
has runner action \(s\mapsto s+e\).
Choose \(z\) generating \(C_{2e}\)
and \(\chi_s(z)=\zeta_{2e}^s\).
Whenever \(\varepsilon_b(z)=-1\), \(\chi_{s+e}=\chi_s\varepsilon_b\).
We consider the common shift \(B_r'=\{0\}\cup(B_r+1)\),
for \(r\in\{0,1\}\).
Thus, \(C'_{j+1,t}=C_{j,t}\)
for \(j<e-1\).
At \(j=e-1\), \(C'_{0,1-t}=\{0\}\cup\{k+1:k\in C_{e-1,t}\}\).
\(\lambda'_{j+1,t}=\lambda_{j,t}\)
and \(\lambda'_{0,1-t}=\lambda_{e-1,t}\).
Thus, \(s'=s+1\pmod{2e}\).
Choose a common origin \(\lfloor(|B_0|+|B_1|)/2\rfloor\equiv0\pmod{2e}\).
Write the shift counts \(n_a,n_b\)
for two choices \(B_r^{(a)},B_r^{(b)}\).
\(n_a-n_b\in2e\mathbb Z\).
We consider positive odd \(d\)
and \(C_{j,t}=\{k\ge0:j+dk\in B_t\}\), for \(0\le j<d\).
Write the hook step \((j+dk,t)\mapsto(j+d(k-1),t)\),
with \(k\ge1\) and \(j+d(k-1)\notin B_t\), and \(\operatorname{rk}(\Lambda)-\operatorname{rk}(\Lambda_0)=dw\),
with \(w=\sum_{j,t}|\lambda_{j,t}|\).
\((B_0,B_1)\mapsto(B_1,B_0)\)
has quotient action \(\lambda_{j,0}\leftrightarrow\lambda_{j,1}\) at each \(j\).
Thus, \(B_0=B_1\)
if and only if \(B_0^0=B_1^0\) and \(\lambda_{j,0}=\lambda_{j,1}\) for every \(j\).
We verify both directions through \(k_i=\lambda_{j,t,m+1-i}+i-1\).

Put \(W_{\mathrm{loc}}=C_{2e}\wr\mathfrak S_w\)
in the negative case \(d=2e\).
Alternatively, we put \(W_{\mathrm{loc}}=(C_d\times C_2)\wr\mathfrak S_w\)
for positive odd \(d\).
Write the induced tensor model \(M_{\mathrm{loc}}\)
with Specht factors \(S^{\lambda_{j,t}}\), and \(\chi_s\mapsto\chi_s\varepsilon_b\)
permutes the factors \(S^{\lambda_{j,t}}\).
Write \(\chi_{j,t}(z,u)=\zeta_d^ju^t\)
in the positive case \((z,u)\in C_d\times C_2\).
Whenever \(\varepsilon_b(z,u)=u\), \(\chi_{j,t}\varepsilon_b=\chi_{j,1-t}\).
Suppose that the quotient label \((\lambda_{j,t})\)
is fixed by \(t\mapsto1-t\).
Thus, choose the tensor flip \(E_b\)
on \(M_{\mathrm{loc}}\), with \(E_b^2=I\).
Write \(K_b=\mathbb Q(\mu_{2e})\) for \(d=2e\)
and \(K_b=\mathbb Q(\mu_{2d})\) for odd \(d\).
\(E_b\) is defined over \(K_b\).
\(d\mid p-1\)
and \(\mathbb Q(\mu_{2d})=\mathbb Q(\mu_d)\) for odd \(d\).
Consequently, \(\sigma|_{K_b}=1\), for \(\sigma\in\HH\).
By Section~\ref{symp:multiplicity}, choose \(E_r\)
on a fixed residual parent \(V_r\), with \(E_r^2=I\).
Then, put \(E=E_r\otimes E_b\)
on \(V=V_r\otimes M_{\mathrm{loc}}\).
\(E r_V(g)E^{-1}=\varepsilon_r(g)\varepsilon_b(g)r_V(g)\)
for the total reflection sign \(\varepsilon=\varepsilon_r\varepsilon_b\).
Thus, we put \(V^+=\ker(E-I)\)
and \(V^-=\ker(E+I)\).
When \(\varepsilon(g)=-1\), \(r_V(g)Er_V(g)^{-1}=-E\).
\(gV^+=V^-\)
and \(gV^-=V^+\).
Write \(J\subseteq\{r,b\}\)
for the present factors \(V_r,V_b=M_{\mathrm{loc}}\).
Whenever \(i\notin J\), we put \(V_i=\mathbb K,E_i=I\).
We include \(J=\varnothing\), with \(\varepsilon=1,E=I,V^-=0\).

For the split parent algebra \(\mathcal A\), the sign automorphism
\(\alpha\) either exchanges two simple blocks or fixes one.
In the first case
\((\mathcal A_1\oplus\mathcal A_2)^\alpha
 \cong\operatorname{Mat}_m(\mathbb K)\);
the two parent modules restrict to the same simple module.
In the second case \(\alpha=\operatorname{Ad}(E)\) on
\(\mathcal A_0=\operatorname{End}(V)\), and
\(\mathcal A_0^\alpha=\operatorname{End}(V^+)\oplus\operatorname{End}(V^-)\).
The invertible odd generator exchanges \(V^\pm\), so both are nonzero
when \(\varepsilon\ne1\).

Tensoring with a projective factor \(U\) multiplies the parent factor
\(c(a,b)\) by \(c_U(a,b)\).
If \(T_a^{(i)}E_i(T_a^{(i)})^{-1}=\eta_i(a)E_i\), then
\((T_a^{(1)}\otimes T_a^{(2)})(E_1\otimes E_2)
 (T_a^{(1)}\otimes T_a^{(2)})^{-1}
 =\eta_1(a)\eta_2(a)(E_1\otimes E_2)\).
This determines transport of the signs.
For the full mixed stabilizer \(\Gamma_\chi\), compute on the parent
orbit and then restrict to the returned constituent;
the product retains \(c(a,b)\), or \(c(a,b)c_U(a,b)\) after tensoring.
This includes an exchanged pair of parent blocks and a coefficient
operation followed by an odd diagram map.
\end{proof}


Write \(\mathbf G=\operatorname{Sp}_{2n}\)
and \(X=\mathbf G^F\), with \(F=F_q\).
Under the regular inclusion \(\mathbf G\hookrightarrow\widetilde{\mathbf G}\),
we write the dual map \(\pi^*:\widetilde{\mathbf G}^*\to\mathbf G^*\).
Choose dual Sylow \(d\)-tori \(\mathbf S,\mathbf S^*\).
Put \(\mathbf C=C_{\widetilde{\mathbf G}}(\mathbf S)\), \(C=\mathbf C^F\)
and \(N=\N_{\widetilde G}(\mathbf S)\).
In \(\widetilde{\mathbf G}^*\), we write \(\mathbf C^*\) for the group dual to \(\mathbf C\).
\hypertarget{symp-jordan-parameters}{}Then, by \citeby[\S4.D]{RSST}, we fix the tuple \((\mathbf S^*,s,\lambda_0,\eta_0)\).
With semisimple \(s\in\mathbf C^{*F}\), we put \(\mathbf H_s=C_{\widetilde{\mathbf G}^*}(s)\).
Next, we write \(\mathbf L_s=C_{\mathbf C^*}(s)\)
and \(\mathcal W_{s,\lambda_0}=\N_{\mathbf H_s^F}(\mathbf L_s,\lambda_0)/\mathbf L_s^F\).
\(\lambda_0\in\operatorname{UCh}(\mathbf L_s^F)\cap\Irr_{p'}(\mathbf L_s^F)\)
is \(d\)-cuspidal and \(\eta_0\in\Irr_{p'}(\mathcal W_{s,\lambda_0})\).
\(|\mathbf G^{*F}:C_{\mathbf G^*}(\pi^*(s))^F|_p=1\).
We fix \(x\in C_{\mathbf G^*}(\pi^*(s))^F\)
with \(|x|=p^r\), for \(r\ge0\).
Thus, \((\mathbf S^*,\lambda_0,\eta_0)^x
\sim_{C_{\mathbf G^*}^{\circ}(\pi^*(s))^F}(\mathbf S^*,\lambda_0,\eta_0)\)
from \citeby[\S4.D]{RSST}.
In \(\mathbf H_s^F\), we write \(\psi_{\eta_0}\) for the unipotent \(d\)-Harish--Chandra character.
Put \(\rho=J_{\widetilde G,s}^{-1}(\psi_{\eta_0})\)
and \(\xi_0=J_{C,s}^{-1}(\lambda_0)\).
Write \(I_{\xi_0}=N_{\xi_0}\)
and \(\mathcal W_{s,\lambda_0}\simeq I_{\xi_0}/C\).
Choose \(\widehat\xi_0\in\Irr(I_{\xi_0})\)
with \(\widehat\xi_0|_C=\xi_0\).
Then, we define \(\tau=\operatorname{Ind}_{I_{\xi_0}}^N
(\widehat\xi_0\otimes\operatorname{Inf}_{I_{\xi_0}/C}^{I_{\xi_0}}\eta_0)\).
By \citeby[Corollary~4.7 and proof of Theorem~B]{RSST},
we write \(\widetilde\Omega(\rho)=\tau\) for the ordinary correspondence \(\rho\leftrightarrow\tau\).

\begin{proposition}\label{symp:gu-assembly}
If \(q\) is odd and \(d=2e\), we fix the characters \(\rho,\tau\).
By {\rm Proposition~\ref{symp:odd-cusp-source}}, we choose \(T_a\) on the cores \(\pi_0\).
Write \(\Gamma_{\rho,\tau}=\{a=(h_a,\sigma_a,\delta_a):\rho^a=\rho,\ \tau^a=\tau\}.\)
Choose \(\widehat\xi_0\) and character maps \(R_a^\rho,R_a^\tau\)
with factors \(\alpha_\rho,\alpha_\tau\), and \(\alpha_\rho(a,b)=\alpha_\tau(a,b)
=A(a,b)\beta(a,b)\)
for \(a,b\in\Gamma_{\rho,\tau}\).
\end{proposition}
\begin{proof}
First, fix the outer blocks \(A_i\)
with nonreciprocal pairs \([x_i]\ne[x_i^{-1}]\).
On \(A_i\), we write the cuspidal characters \(\vartheta_i\) and central characters \(\omega_i\).
In the models \(\rho,\tau\), \((m_i,\lambda_i,\omega_i)_\rho=(m_i,\lambda_i,\omega_i)_\tau\).
By Lemma~\ref{symp:gl-selfdual-operators}, the inclusion is \((A,g)\mapsto\operatorname{diag}(A,g,\mu(g)A^{-\mathsf t})\).
Under \(A_i\leftrightarrow A_i^*\), \(\vartheta_i\otimes\pi_0
\mapsto\vartheta_i^\vee\otimes(\pi_0\otimes(\omega_i\circ\mu))\).
Accordingly, in \(\rho,\tau\), we include \(\omega_i\circ\mu\) on the core \(\pi_0\).
Choose ordered bases \(\mathcal B_i\)
on the corresponding blocks \(A_i\).
On \(\bigoplus_i(A_i\oplus A_i^*)\), write block permutations \(P_\omega\) and inverse-transpose matrices \(j_i\).
With the bases \(\mathcal B_i\), \((P_\omega,j_i)_\rho=(P_\omega,j_i)_\tau\).
Then, by Lemma~\ref{symp:levi-links}, we choose \(J_n\)
with the chosen positive relative systems \(\mathcal R_V^+\).
Along \((n_1,\ldots,n_s)\), \(J_{n_s}\cdots J_{n_1}=J_{n_s\cdots n_1}\)
and \(J_{hn}=r_{{}^nV}(h^{-1})J_n\).
The crossed-root counts \(N_\rho,N_\tau\) have the same parity.
Indeed, the nonreciprocal blocks \(A_i\), their partitions and central characters agree on both sides and are preserved as a set by every transport.
For \(\dim A_i=a\), \(\dim A_j=b\), their transposition contributes \(ab\) on both sides.
An orientation change contributes \(2ar_s+a(a+1)/2\), where \(r_s\) is the inner rank on side \(s\), so the difference is even.
A crossing with a self-dual block of dimension \(2c\) contributes \(2ac\).
These counts are given by Lemma~\ref{symp:levi-links} and add along composite links.
Consequently, \(q^{(N_\rho-N_\tau)/2}\in\Q_{>0}\), and coefficient automorphisms act identically on the two link normalizations.
Write \(U_a\) for the outer source maps
and \(B_a\) for their multiplicity maps on \(M_A\).
After the links \(J_n\), we define \(\mathcal U_a=U_a\otimes B_a\)
and \(\mathcal U_a\mathcal U_b=\beta_A(a,b)\mathcal U_{ab}\).
We obtain \(\beta_A^\rho(a,b)=\beta_A^\tau(a,b)=\beta_A(a,b)\).

Fix the quadratic character \(\epsilon\in\Irr(\F_q^\times)\)
and a quadratic norm-one colour \(\theta\).
Under \(v_i\), \(\widetilde\theta^{v_i}/\widetilde\theta=\epsilon\circ\mu\).
Then, by \hyperref[symp:sourcecomm]{the source relation for \(E\)},
\(T_aET_a^{-1}=\epsilon(t_a)^{-1}E\)
when \(\pi_0\otimes(\epsilon\circ\mu)=\pi_0\) and \(E^2=I\).
At \(-I\), \(\theta(-1)=(-1)^{(Q+1)/2}=(-1)^{b_0}\).
Then, by Proposition~\ref{symp:negfactor}, we choose \(\xi\)
with \(\xi^d=\theta(-1)\).
We find \(\sigma_a(\xi)/\xi=\varepsilon^{b_0fk_a}\).
By Lemma~\ref{symp:prime-norm-lift}, \(\varepsilon^{b_0fk_a}=(p/\ell)^{fk_a}=\epsilon(t_a)\).
On \(\F_\ell^\times\), \(\epsilon|_{\F_\ell^\times}=\varepsilon_\ell^f\)
and \(t_a=p^{k_a}\cdot1_{\F_\ell}\).
Thus, \(T_a(\xi E)T_a^{-1}=\xi E\)
and \((\xi E)^d=\theta(-1)I\).
Alternatively, we suppose that \(\pi_0\otimes(\epsilon\circ\mu)\ne\pi_0\).
On quadratic coordinates \(i\), we fix \(v_{\mathbf m}=\prod_i v_i^{m_i}\).
Since \(\epsilon^2=1\), \(\pi_0\otimes(\epsilon\circ\mu)^{\sum_i m_i}=\pi_0\)
if and only if \(\sum_i m_i\in2\mathbb Z\).
Thus, \(\sigma_a(\prod_i\xi_i^{m_i})/\prod_i\xi_i^{m_i}=1\)
for each such rotation word \(v_{\mathbf m}\).
In the index \(2\) parent, we keep \(\pi_0,\pi_0\otimes(\epsilon\circ\mu)\).
By Lemma~\ref{symp:unitary-inertia}, we include \(\theta_i^2\ne1\)
with \(\Lambda(\widetilde\theta_i)(v_i^{2c_i})=\widetilde\theta_i(-1)\).

We order the colours \((\theta_i,\nu_i)\)
in adjacent positions \(i\).
Above \(\theta_i\), choose \(\widetilde\theta_i\in\Irr(\widetilde T_i\mid\theta_i)\)
with \(\widetilde\theta_i=\widetilde\theta_j\) on equal coordinate models \(i,j\).
We fix \(\lambda_i^\mu\in\Irr(\F_q^\times)\).
With \(\widetilde\theta_i'=\widetilde\theta_i(\lambda_i^\mu\circ\mu)\), we write \(\pi_0'=\pi_0\otimes((\prod_i\lambda_i^\mu)^{-1}\circ\mu)\).
Thus, \(\pi_0'\prod_i\widetilde\theta_i'
=\pi_0\prod_i\widetilde\theta_i\)
on the common-multiplier centralizer \(C\).
We include residual rank \(0\)
with a character \(\lambda_\mu\in\Irr(\F_q^\times)\) in place of \(\pi_0\).
With \(v_i,P_\omega\), we fix a word \(w\).
Write \(\widetilde\theta_i^w=\widetilde\theta_{w(i)}(\lambda_{w,i}\circ\mu)\)
and \(\lambda_w=\prod_i\lambda_{w,i}\) when \(\theta_i^w=\theta_{w(i)}\).
\(w\in I_{\xi_0}\)
exactly when \(\theta_i^w=\theta_{w(i)}\)
and the net multiplier twist \(\lambda_w\) satisfies \(\pi_0\otimes(\lambda_w\circ\mu)=\pi_0\).
Then, by \hyperref[symp:negmatrix]{\(\widetilde\theta^{v_i}/\widetilde\theta=\epsilon\circ\mu\)},
\(\lambda_{v_i}=\epsilon\) on quadratic coordinates \(\theta_i^2=1\ne\theta_i\).
By Lemma~\ref{symp:unitary-inertia}, \(\lambda_{v_i^{2c_i}}=1\)
on nonquadratic coordinates \(\theta_i^2\ne1\).
If \(\theta_i=1\), we choose \(\widetilde\theta_i=1\) and rotation value \(1\).
Thus, we write the generators \(v_i^{r_i}\), \(v_{\mathbf m}\)
and \(P_\omega\) for \(I_{\xi_0}/C\).
Write coordinate operators \(R_i\) and permutation matrices \(P_\omega\).
\(R_iR_j=R_jR_i\)
because disjoint coordinates \(i,j\) share only \(E\).
\(P_\omega R_iP_\omega^{-1}=R_{\omega(i)}\).
Write \(R(v_{\mathbf m})\) for an allowed rotation word \(v_{\mathbf m}\), and \(R(v_{\mathbf m})R(v_{\mathbf n})=R(v_{\mathbf m+\mathbf n})\)
and \(R(v_{\mathbf m+2e\mathbf e_i})=\widetilde\theta_i(-I)R(v_{\mathbf m})\).
Thus, \(\widehat\xi_0|_C=\xi_0\).
Choose \(\widehat R_{\xi_0}:I_{\xi_0}\to\operatorname{GL}(V_{\xi_0})\) with character \(\widehat\xi_0\), and \(\Lambda(\xi_0^n)=\Lambda(\xi_0)^n\)
for \(n\in N\) and ordered representatives \(\xi_0\).
Then, by Proposition~\ref{symp:norm-colour-transport}, \(C_i(m_\lambda)=1\)
for pure multiplier maps \(m_\lambda=(0,1,\lambda)\).
Thus, \(\Lambda(\xi_0\otimes(\lambda\circ\mu))
=\Lambda(\xi_0)\otimes(\lambda\circ\mu)\).

Next, from \(\mathcal U_b\), write the net core twist \(\omega_b\) on \(\pi_0\).
Put \(\Delta_b=\delta_b\omega_b\)
and \(A_\Delta(a,b)=\sigma_a(\Delta_b)(t_a)^{-1}\).
By Proposition~\ref{symp:gu-hecke}, \(B_a^{\mathrm U}\) satisfies \(B_a^{\mathrm U}B_b^{\mathrm U}=B_{ab}^{\mathrm U}\)
for both staircase sizes \((t,r),(t',r')\).
By Lemma~\ref{symp:quadratic-link}, \(T_a\) has factor \(A_\Delta(a,b)\) in both ordinary series \(\rho,\tau\).
We decompose the local multiplier \(\Delta_b=\delta_{b,0}\prod_i\delta_{b,i}\).
By Proposition~\ref{symp:norm-colour-transport}, \(\sigma_a(\delta_{b,0})(t_a)^{-1}\prod_i\sigma_a(\delta_{b,i})(t_a)^{-1}=A_\Delta(a,b)\).
Put \(\beta(a,b)=\beta_A(a,b)A_\Delta(a,b)/\hyperref[symp:universal-neg]{A(a,b)}\).
Thus, \(\alpha_\rho(a,b)=\alpha_\tau(a,b)=A(a,b)\beta(a,b)\).
On a stable common multiplier space \(V_\chi\), \((R_aR_b)|_{V_\chi}=A(a,b)\beta(a,b)R_{ab}|_{V_\chi}\).
We consider a self-twist \(m_\lambda=(0,1,\lambda)\).
\(\mathcal U_{m_\lambda}=I\), \(\omega_{m_\lambda}=1\)
and \(t_{m_\lambda}=1\).
Thus, \(\beta(a,m_\lambda)=\beta(m_\lambda,a)=1\).

Apply the induced-operator construction of Lemma~\ref{symp:tensor} to
\(\operatorname{Ind}_{I_{\xi_0}}^{\widetilde M}
(\widehat\xi_0\otimes\eta_0)\), using rational Specht modules and their factor permutations.
It preserves the source multiplier, giving
\(R_a^\tau R_b^\tau=A(a,b)\beta(a,b)R_{ab}^\tau\).

\(\Lambda(\xi_0^a)=\Lambda(\xi_0)^a\)
on \(I_{\xi_0^a}=I_{\xi_0}^a\).
By Lemma~\ref{symp:row-inertia}, we include \(\Lambda\mapsto\Lambda^{\mathrm{row}}\) on cores and quotients \((\kappa_i,\lambda_{i,j})\).
We keep both eigenspaces \(V^+,V^-\)
when the ordered parent label \(\Lambda\) is fixed.
Then, we write \(D_i=e/c_i\)
on each unitary factor \(\operatorname{GU}_{m_i}(q^{c_i})\).
From the \(D_i\)-core \(\kappa_i\) and quotient \((\lambda_{i,j})\), \(\lambda_i\) is unique.
By \citeby[Corollary~4.7 and proof of Theorem~B]{RSST}, we write \(\rho\leftrightarrow\tau\) from the connected-centre Jordan maps \(J_{\widetilde G,s},J_{C,s}\).
Under fields, \(\sigma_a\in\HH\) and multiplier maps \(m_\lambda\), \(\widetilde\Omega(\rho^a)=\widetilde\Omega(\rho)^a\).
At \(z\in Z(\widetilde G)\), \(\rho(z)/\rho(1)=\tau(z)/\tau(1)\).
We include every combined return \(a=(h_a,\sigma_a,\delta_a)\)
through the cochains \(C_i(a)\) on all composable colour arrows \(a,b\).
At \(a_f=(f,1,1)\), \(C_i(aa_f)=C_i(a_fa)=C_i(a)\).
With \(E^2=I\), \(C_i(a_f)=1\).
Thus, \(T_{a_f,i}=A_i(v_i)\)
with \(u_i^f=v_i\) and \(v_i^{2e}=-I\) on every active coordinate \(i\).\qedhere
\end{proof}


\subsectionanchor{symp:odd-assembly}
We fix \(X=\operatorname{Sp}_{2n}(q)\) and \(\widetilde G=\operatorname{GSp}_{2n}(q)\).
From Section~\ref{symp:sylow}, \(D\le P\), \(M=\N_X(D)\) and
\(\widetilde M=\N_{\widetilde G}(D)\).
Write \(\mathbf G=\operatorname{Sp}_{2n}\) with \(F=F_q\).
On \(V_i\), write \(\mathbf T_i\) for the active torus.
Their \(\Phi_d\)-subtori \(\mathbf S_i\) give the Sylow
\(\Phi_d\)-torus \(\mathbf S=\prod_i\mathbf S_i\) of
Theorem~\ref{symp:localshape}, with \(D=(\mathbf S^F)_p\)
and \(D[p]\) of maximal toral rank \(w\).
Thus, \citeby[Proposition~5.13]{SpinMa} gives uniqueness of
\(\mathbf S\) through \(D[p]\). The group \(\widetilde G\) normalizes \(\mathbf G\)
and its elements are \(F\)-fixed. Thus, \(\widetilde M\) normalizes
\(\mathbf S\). Conversely, \(\N_{\widetilde G}(\mathbf S)\) normalizes
\(D=(\mathbf S^F)_p\), so \(\widetilde M=\N_{\widetilde G}(\mathbf S)\)
and \(M=\N_X(\mathbf S)\). \(Z(\widetilde G)\le\widetilde M\).

\begin{lemma}\label{symp:positive-odd-cusp}
With odd \(d\), we write \(n=dw+r\), with \(0\le r<d\).
On a nonquadratic colour \([z]\ne[z^{-1}]\), we fix its degree \(c\)
and put \(D_c=d/c\).
Choose the cuspidal character \(\tau\in\Irr(\operatorname{GL}_c(q))\)
and its central character \(\omega\in\Irr(\F_q^\times)\).
Write the ordinary multiplicities \(m,m_0\)
and the active count \(b=(m-m_0)/D_c\), and \(\omega^m=\omega^{m_0}(\omega^{D_c})^b\).
Thus, \(\omega(-1)^m=\omega(-1)^{m_0}\theta_d(-1)^b\),
with torus character \(\theta_d\) on \(\F_{q^d}^\times\).
At \(a_f=(f,1,1)\), we choose local maps \(S_{a_f,i}=A_i(R)\).
\end{lemma}
\begin{proof}
First, we fix an eigenvalue \(z\in\F_{q^d}^\times\)
and write \(c=|z^{\langle q\rangle}|\).
\(c\mid d\) and \(2\nmid c\).
If \(z^{-1}=z^{q^j}\), \(c\mid2j\) and \(c\mid j\).
Thus, \(z=z^{-1}\) and \(z\in\{1,-1\}\).
On \([z]\ne[z^{-1}]\), we choose the regular character \(\theta_c\)
of \(\F_{q^c}^\times\) for \(\tau\).
Put \(\theta_d=\theta_c\circ N_{\F_{q^d}/\F_{q^c}}\).
Since \(N_{\F_{q^d}/\F_{q^c}}(t)=t^{D_c}\) for \(t\in\F_q^\times\),
\(\theta_d|_{\F_q^\times}=\omega^{D_c}\).
Write the partition \(\lambda\) on the connected Jordan factor \(\operatorname{GL}_m(q^c)\) and put \(\kappa=\operatorname{core}_{D_c}(\lambda)\)
and write its quotient \((\nu_0,\ldots,\nu_{D_c-1})\).
Thus, \(m=|\lambda|\), \(m_0=|\kappa|\)
and \(b=\sum_j|\nu_j|\).
\(|\lambda|=|\kappa|+D_c\sum_j|\nu_j|\).
\(b=(m-m_0)/D_c\)
for the degree \(d\) torus blocks \(\mathbf T_i\).

With odd \(c\), put \(T(t)=\operatorname{diag}(t^{(c+1)/2-i})_{i=1}^c\),
\(w_0(e_i)=e_{c+1-i}\), \(H=T(-1)w_0\), and
\(\iota(A)=HA^{-\mathsf t}H^{-1}\).
Then \(H^{\mathsf t}=H\), \(H^2=I\), \(\det T(t)=1\), and \(\iota(T(t))=T(t)\).
Take the Gelfand--Graev model \(\mathcal V_c\), its cuspidal summand \(V_\tau\),
and coefficient maps \(S_\sigma\) from the centered odd-rank model of Lemma~\ref{lin:odd-cusp},
with characteristic \(\ell\) and field maps \(F_h=\Phi^h\). Write \(R_c\) for right translation and
\(r_\tau(A)=R_c(A)|_{V_\tau}\).
If \(C_0\) is the graph transport of that lemma, put
\(C=R_c(T(-1)^{-1})C_0\).
It implements \(\iota\) and maps \(V_\tau\) to \(V_{\tau^\vee}\).
Since \(T(-1)\) is field-fixed, has determinant \(1\), and is fixed by the graph map,
\(C^2=I\), \(CF_h=F_hC\), and \(CS_\sigma=S_\sigma C\).
Thus, these are the compatible transports for the required inner-conjugate graph action.

In the Levi \(\widetilde L\), we write \((A,g)\mapsto\operatorname{diag}(A,g,\mu(g)A^{-\mathsf t})\).
On \(W_c\oplus W_c^*\), put \(j_c=\left(\begin{smallmatrix}0&H\\-H&0\end{smallmatrix}\right)\).
Choose \(j_c\oplus I\) on \(W_c\oplus V_{\rm mid}\oplus W_c^*\),
with residual space \(V_{\rm mid}\) for \(g\).
\(j_c\in\operatorname{Sp}_{2c}(\F_\ell)\)
and \(j_c^2=-I_{2c}\), and \(j_c(A,g)j_c^{-1}=(\mu(g)\iota(A),g)\).
We fix \(\pi:\operatorname{GSp}(V_{\rm mid})\to\operatorname{GL}(V_\pi)\).
Consequently, \((r_\tau\boxtimes\pi)^{j_c}\simeq r_\tau^\vee\boxtimes(\pi\otimes(\omega\circ\mu))\).
On repeated coordinates \(i\), we write the lifts \(j_i\).
With \(i\ne j\), \(j_ij_j=j_jj_i\)
and \(P_\alpha j_iP_\alpha^{-1}=j_{\alpha(i)}\).
Thus, \(\omega^m=\omega^{m_0}(\omega^{D_c})^b\).
Since \(2\nmid D_c\), \(\theta_d(-1)=\omega(-1)^{D_c}=\omega(-1)\).
Consequently, \(\omega(-1)^m=\omega(-1)^{m_0}\theta_d(-1)^b\).

By \hyperref[symp:posmatrix]{\(W_s^2=sI\)}, choose \(W_s\)
with \(s=\theta_d(-1)\) on the local block \(V_i\).
Write \(W_s=\left(\begin{smallmatrix}0&s\\1&0\end{smallmatrix}\right)\otimes I_c\)
and \(P_\alpha P_\beta=P_{\alpha\beta}\) on equal coordinates \(i\).
Thus, \(W_s^2=\theta_d(-1)I\)
in both directions \([z]\leftrightarrow[z^{-1}]\).
For a rotation scalar \(\kappa\in\mu_d\),
Lemma~\ref{red:field-root-normalization}, with \(m=d\), gives an
\(\HH\)-fixed \(\eta\) with \(\eta^f=\kappa\).
Choose the same root on repeated colours.
Proposition~\ref{symp:posfactor} then gives
\(S_{(f,1,1),i}=A_i(R)\), with \(u_i^f=R\).\qedhere
\end{proof}

\begin{proposition}\label{symp:positive-all}
With odd \(q,p\), we suppose that \(p\nmid q\) and \(d=\operatorname{ord}_p(q)\in2\mathbb Z+1\).
Choose \(\widetilde\Omega:\Irr_{p'}(\widetilde G)\xrightarrow{\sim}\Irr_{p'}(\widetilde M)\)
with \(\widetilde\Omega(\rho)=\tau\).
Write \(\Gamma_\rho=\{a=(h_a,\sigma_a,\delta_a):\rho^a=\rho\}\)
and \(\Gamma_\tau=\{a:\tau^a=\tau\}\).
\(\Gamma_\rho=\Gamma_\tau\)
for field, \(\sigma_a\in\HH\) and multiplier actions \(\delta_a\circ\mu\).
Choose \(r_\rho:\widetilde G\to\operatorname{GL}(V_\rho)\) and \(r_\tau:\widetilde M\to\operatorname{GL}(V_\tau)\)
with characters \(\rho,\tau\).
Choose character maps \(R_a^\rho,R_a^\tau\)
with \(\alpha_\rho(a,b)=\alpha_\tau(a,b)\) for \(a,b\in\Gamma_\rho\).
Thus, \(\rho(z)/\rho(1)=\tau(z)/\tau(1)\)
for \(z\in Z(\widetilde G)\).
At the field period \(f\), \(T_{u,\rho}^f|_{V_\rho}=r_\rho(u^f)\)
and \(T_{u,\tau}^f|_{V_\tau}=r_\tau(u^f)\), with \(u^f\in M\).
\end{proposition}
\begin{proof}
Take the \hyperlink{symp-jordan-parameters}{tuple}
\((\mathbf S^*,s,\lambda_0,\eta_0)\), retaining the full
\(p\)-part in \(s=s_ps_{p'}\).
Put \(C=C_{\widetilde G}(\mathbf S)\),
\(\xi_0=J_{C,s}^{-1}(\lambda_0)\) and
\(I_{\xi_0}=(\widetilde M)_{\xi_0}\).
The global and local parents are
\(\rho=J_{\widetilde G,s}^{-1}(\psi_{\eta_0})\) and
\(\tau=\operatorname{Ind}_{I_{\xi_0}}^{\widetilde M}
(\widehat\xi_0\otimes
 \operatorname{Inf}_{I_{\xi_0}/C}^{I_{\xi_0}}\eta_0)\).
Keep the nonclassical factors in the residual Levi as in
Proposition~\ref{symp:scoverage}.
For the two classical symbols \(\Lambda_\pm\),
Lemma~\ref{symp:symbolcore} gives
\(\operatorname{core}_1(\Lambda_\pm)
=\operatorname{core}_1(\operatorname{core}_d(\Lambda_\pm))\).
Hence both parents have the same cuspidal source
\(\pi\in\Irr(\widetilde L_0)\).
On each further common factor choose the same source space \(V_i\),
multiplicity space \(M_i\) and projective maps with factor \(c_i(a,b)\).

For the symplectic factor of \(\pi\), use the even, multiplicity-one
Gelfand--Graev source supplied by the first assertion of
Proposition~\ref{symp:odd-cusp-source}.
The operator calculation of Proposition~\ref{symp:whittaker}
then applies to that source. For a source operation
\(a=(h_a,\sigma_a,\Delta_a)\), let \(\Delta_a\) include the full
multiplier character from the oriented blocks described below.
Choose \(\gamma^f=\kappa_\pi^{-1}\) and retain the full source factor
\(\alpha_\pi(a,b)=
 \sigma_a(\Delta_b)(t_{\sigma_a})^{-1}
 (\sigma_a(\gamma)/\gamma)^{h_b}\).
The same \(\gamma\) is used on both sides, with
\(T_{(f,1,1)}=r_\pi(c_*)\).
Here \(\gamma\) need not be \(\HH\)-fixed.
At residual rank zero use the multiplier model from
Lemma~\ref{symp:quadratic-link}.
All other common source factors are unchanged.

Order the common Levi blocks and choose one orientation in each
\(\{[z],[z^{-1}]\}\).
Lemma~\ref{symp:levi-links} supplies the normalized parabolic links,
including \(J_{hn}=r_{{}^nV}(h^{-1})J_n\).
On a nonquadratic colour of degree \(c_i\), write its partition
\(\Lambda_i\), core \(\Lambda_{i,0}\), quotient
\(\boldsymbol\nu_i\), and \(m_i-m_{i,0}=D_i b_i\), with \(D_i=d/c_i\).
By Lemma~\ref{symp:positive-odd-cusp},
the orientation twist and square on the global and local models agree:
\(\omega_i^{m_i}
 =\omega_i^{m_{i,0}}(\omega_i^{D_i})^{b_i}\) and
\(\omega_i(-1)^{m_i}
 =\omega_i(-1)^{m_{i,0}}\theta_{i,d}(-1)^{b_i}\).
These are the full multiplier characters, not just their values at \(-1\).
Use the same block bases and positional permutations.
The source reversals are those of that lemma, and the multiplicity
reversals are the involutions of Lemma~\ref{symp:reverse}.
Since \(d\) is odd,
\(E_0=\Q(\sqrt q,\mu_{2d})\) is fixed by \(\HH\).
Thus the changing type \(A\) multiplicity factors and their
core--quotient partners have genuine diagram and coefficient maps;
each common \(M_i\) retains its identical projective maps.
If a self-dual cuspidal general linear factor occurs, use
Lemma~\ref{symp:gl-selfdual-operators}; its central character is trivial.
This accounts for every combined transport
\(a=(h_a,\sigma_a,\delta_a)\).

For quadratic colours put \(\epsilon=\varepsilon_q\) and
\(s=\epsilon(-1)\).
If \(\pi_\epsilon=\pi\), the reflection construction in
Lemma~\ref{symp:quadratic-link} gives \(J=\xi E\),
with \(\xi^2=s\), \(J^2=sI\), and \(T_aJT_a^{-1}=J\).
The local torus character restricts to \(\epsilon\) on \(\F_q^\times\),
so it has the same square and covariance.
The factor \(\alpha_\pi\), including its \(\gamma\)-term, is kept
in the source maps; scalar rescaling of these maps does not change
their conjugation action on the reflection or Hecke generators.
The normalized Hecke generators have positive rational parameters
and are transported as based generators, as in that lemma.

If \(\pi_\epsilon\ne\pi\), realize all
\(\pi_\nu=(\nu\circ\mu)\pi\) on \(V_\pi\), with matrices
\(r_{\pi_\nu}(g)=\nu(\mu(g))r_\pi(g)\).
Corollary~\ref{symp:alllifts} shows that no nontrivial multiplier
twist fixes \(\pi\).
Thus the restoring character for a field--coefficient map \(a_0\)
is unique and satisfies
\(\gamma_{ab}=\gamma_a\gamma_b^{a_0}\).
Pure multiplier changes act by identity between these twist models.
Use \(J_{10},J_{01}\) of Lemma~\ref{symp:quadratic-link},
with \(J_{01}J_{10}=J_{10}J_{01}=sI\);
locally use \(W_s=\left(\begin{smallmatrix}0&s\\1&0\end{smallmatrix}\right)\otimes I\).
Consequently a transport exchanging the two sources has the same
factor \(s^{j(a)j(b)}\) on both sides.
The multiplier corrections from all other oriented colours remain
in the common source factor.

For the quadratic residual rank \(r_-\) and active weight \(w_-\),
\(n_-=r_-+dw_-\).
The local parent algebra is
\(\mathcal H_{E_0}(B_{r_-};1,q)
 \otimes E_0[(C_d\times C_2)\wr\mathfrak S_{w_-}]\).
Its relevant subalgebra consists of words even for the product of
the residual and active sign characters.
The global version is the corresponding even subalgebra of
\(\mathcal H_{E_0}(B_{n_-};1,q)\).
Lemma~\ref{symp:row-inertia} pairs their labels through the ordered
core and quotient. It includes both eigenspaces \(V^\pm\) of a fixed
parent and the odd maps exchanging them.
Replacing \(J_i\) by \(\xi^{-1}J_i\) on an even word of length \(2k\)
only contributes \(\xi^{-2k}=s^{-k}\), fixed by \(\HH\).
Thus the two even algebras have the same coefficient transport.
The conventions \(\mathcal H(B_0)=E_0\), \(\mathfrak S_0=1\)
include an absent residual or active factor and \(n_-=0\).

Construct \(\widehat\xi_0\) on \(I_{\xi_0}\) from these same source
operators and the presentation in Theorem~\ref{symp:localshape}.
Choose \(\widehat\theta_i(R_i^{c_i})=1\) on each nonquadratic
base colour and place its remaining cyclic value in \(\eta_0\).
The rotation, reflection-square and permutation relations are
\(R_i^d=1\), \(J_i^2=t_{i,-1}\) and
\(P_\alpha J_iP_\alpha^{-1}=J_{\alpha(i)}\).
The chosen \(E\), or even words when \(\pi_\epsilon\ne\pi\),
satisfy these relations on the source.
Hence \(\widehat\xi_0\) is an ordinary extension of \(\xi_0\).
On an opposite orientation take its conjugate with the retained
twist \(\omega_i^{m_i}\circ\mu\).
It follows that the extension map
\(\xi_0\mapsto\widehat\xi_0\) is equivariant.
The Jordan correspondence of \citeby[Theorem~B and \S4.4]{RSST}
therefore gives \(\widetilde\Omega(\rho^a)=\widetilde\Omega(\rho)^a\).
The norm identities above match the central characters.
Conversely, the core and quotient recover every \(\Lambda_i\);
Lemma~\ref{symp:row-inertia} recovers the signs \(V^\pm\).
Thus \(\Gamma_\rho=\Gamma_\tau\).

On \(V_\rho\otimes M_\rho,V_\tau\otimes M_\tau\), the preceding
links and source operators give maps
\(\mathcal T_a^\rho,\mathcal T_a^\tau\) with a common factor
\(\gamma_0(a,b)\).
It contains \(\alpha_\pi\), all common factors \(c_i\), the multiplier
corrections and the same quadratic reflection squares.
Choose multiplicity maps \(B_a^\rho,B_a^\tau\) with common factor
\(\beta(a,b)\): the changing factors have the genuine maps just
constructed, while the common \(M_i\) use identical maps.
Lemma~\ref{symp:commoncore} gives
\(\mathcal T_a^\rho=R_a^\rho\otimes B_a^\rho\),
\(\mathcal T_a^\tau=R_a^\tau\otimes B_a^\tau\), and hence
\(\alpha_\rho=\gamma_0/\beta=\alpha_\tau\).
In particular the possible nontrivial factor
\((\sigma_a(\gamma)/\gamma)^{h_b}\) cancels in this comparison.

It remains to keep the actual inner field period.
On the local active blocks, Lemma~\ref{symp:positive-odd-cusp}
gives \(S_{(f,1,1),i}=A_i(R_i)\), with identical roots on repeated
colours. The common source has period \(r_\pi(c_*)\).
Choose an adapted field \(v\) on the global Levi model, with
\(v^f\in L\) and \(T_v^f=r_V(v^f)\).
Its induced operator is
\([\mathcal F_v f_L](g)=T_v f_L(v^{-1}gv)\).
The covariance of \(f_L\) gives
\([\mathcal F_v^f f_L](g)
 =r_V(v^f)f_L(v^{-f}gv^f)=f_L(gv^f)\).
The multiplicity operators form a genuine diagram action:
\(B(p_\alpha)=P_\alpha\), \(B(u_i)=U_i\),
where \(U_i^2=1\), distinct \(U_i\) commute, and
\(P_\alpha U_iP_\alpha^{-1}=U_{\alpha(i)}\),
by Lemmas~\ref{symp:reverse} and~\ref{symp:row-inertia}.
Since \(v^f\) is inner, its diagram image has \(f\)-th power \(1\);
therefore \(B_v^f=1\).

Write
\(\mathcal V_\rho=\bigoplus_{\rho'\in\{\rho^{u^j}\}}V_{\rho'}\)
and \(\mathcal V_\tau\) for its paired field orbit.
On these spaces the adapted operators consequently have periods
\(r_{\mathcal O_\rho}(v^f)\) and \(r_{\mathcal O_\tau}(v^f)\).
For the marked lift \(u=xv\), with \(x\in X\), set
\(T_{u,\rho}=r_{\mathcal O_\rho}(x)T_{v,\rho}\).
Then \(u^f=N_v(x)v^f\), where
\(N_v(x)=xv(x)\cdots v^{f-1}(x)\), so
\(T_{u,\rho}^f=r_{\mathcal O_\rho}(u^f)\);
the local construction gives \(T_{u,\tau}^f=r_{\mathcal O_\tau}(u^f)\).
The correction has \(\mu(x)=1\), so every multiplier twist is
trivial on it. Restriction to \(V_\rho,V_\tau\) proves the required
period identities, also when \(v^f\ne1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{symp:odd-family}]
Put \(\widetilde G=\operatorname{GSp}_{2n}(q)\),
\(M=N_X(D)\), \(\widetilde M=N_{\widetilde G}(D)\) and
\(\Gamma=\Aut(X)_P\).
By Theorem~\ref{symp:localshape}, the multiplier gives
\(\widetilde G/X\simeq C\simeq\widetilde M/M\), with \(C=\F_q^\times\).
Proposition~\ref{symp:charbase} gives \(N_X(P)\le M<X\) and
\(M^a=M\) for \(a\in\Gamma\).
If \(d=1\), then \(e=1\), the residual rank is zero and
Theorem~\ref{symp:localshape} gives \(M=N_X(T)\) for the split maximal torus \(T\).
Theorem~\ref{exc:split-pinned-triple} gives the required comparison,
including \(n=2\) since \(q\) is odd. Thus, assume \(d>1\).

For odd \(d\), take \(\widetilde\Omega\) from
Proposition~\ref{symp:positive-all}; for even \(d\), take it from
Proposition~\ref{symp:gu-assembly}.
The common label is \((\mathbf S^*,s,\lambda_0,\eta_0)\) as in
\citeby[\S4.D]{RSST}, retaining both \(s_p\) and \(s_{p'}\) in \(s\).
These constructions commute with multiplier twists, field maps and
\(\mathcal H_p\), and preserve the character of \(Z(\widetilde G)\).
For paired parents \(\rho,\tau=\widetilde\Omega(\rho)\), the combined
actions \(a=(h_a,\sigma_a,\delta_a)\) therefore have the same stabilizer.
The constructed \(\sigma_a\)-semilinear models satisfy
\(P_aP_b=\alpha(a,b)P_{ab}\) and
\(Q_aQ_b=\alpha(a,b)Q_{ab}\).
In the odd case this is the common-source calculation in
Proposition~\ref{symp:positive-all}; in the even case the common factor
is \(A(a,b)\beta(a,b)\) in Proposition~\ref{symp:gu-assembly}.
The multiplier corrections and the residual source are included in
these factors, also when the residual rank is zero or the quadratic
source has two multiplier translates.

The actual field period is required for descent.
Write the marked lift as \(u=b\phi\), with \(b\in X\), \(\phi^f=1\),
and \(b_*=u^f=b\phi(b)\cdots\phi^{f-1}(b)\in M\).
For odd \(d\), the active blocks have
\(S_{a_f,i}=A_i(R_i)\) by Proposition~\ref{symp:positive-all}.
For even \(d\), Proposition~\ref{symp:norm-colour-transport} gives
\(T_{a_f,i}=A_i(v_i)\), including \(v_i^{2e}=-I\).
The residual inner period is retained in the common source.
The ordinary multiplicity operators have period \(1\) by the common
Hecke models in the two assembly propositions.
Their change from an adapted lift \(v\) to \(u=xv\), \(x\in X\), is
\(T_{xv}^f=r(N_v(x))T_v^f\), where
\(N_v(x)=xv(x)\cdots v^{f-1}(x)\).
Consequently, on the parent orbit spaces,
\(P_{a_f}|_{V_\rho}=r_\rho(b_*)\) and
\(Q_{a_f}|_{V_\tau}=r_\tau(b_*)\).
This retains the inner matrix when \(u^f\ne1\).

Put \(Y=\{\delta\in\Irr(C):\rho(\delta\circ\mu)=\rho\}\),
which is also the self-twist group of \(\tau\).
By Corollary~\ref{symp:alllifts}, \(|Y|\le2\), and both parent
restrictions are multiplicity free.
Apply Lemma~\ref{lem:fiber-transport} with quotient map \(\mu\).
On \(F_0=\widetilde G\times_C\widetilde M\), its fixed space is
\(W=(V_\rho\otimes V_\tau^\vee)^Y\); the operators
\(P_a\otimes Q_a^\vee\) have factor \(1\).
If \(|Y|=2\), the paired self-twist operators have a common square
\(\kappa I\). After a common rescaling to square \(1\), \(W\)
contains the equal-sign pairs, each with multiplicity \(1\).
The lemma gives their full mixed equivariance and the independence
from the restoring twist modulo \(Y\).

In Proposition~\ref{red:parent-model-comparison}, take
\(L=\widetilde G\), \(\Lambda=\langle u\rangle\),
\(\mathcal A=\widetilde G\langle u\rangle\) and
\(\mathcal B=\widetilde M\langle u\rangle\).
The lift \(u\) normalizes \(\widetilde M\), and multiplier surjectivity
gives \(\mathcal A=X\mathcal B\).
Conjugation maps \(\mathcal A\) onto \(\Aut(X)\) with kernel
\(Z(\widetilde G)\le\widetilde M\).
\(\langle u\rangle\cap\widetilde M=\langle u^f\rangle\).
The checked period makes its operator on \(W\) equal to
\(r_\rho(u^f)\otimes r_\tau(u^f)^\vee\); all its powers satisfy the
same identity. Thus, the inner-overlap hypothesis of that proposition
holds. The common central character makes every diagonal
\((z,z)\), \(z\in Z(\widetilde G)\), act trivially.
It follows that each constituent pair satisfies \(\succeq_c\),
including the correcting functions on the full mixed stabilizer and
the centralizer scalars.

Finally, Corollary~\ref{symp:alllifts} makes \(p'\)-degree equivalent
for a parent and each restriction constituent. The bijection
\(\widetilde\Omega\) and Lemma~\ref{lem:fiber-transport} therefore
give a bijection \(\Omega_X:\Irr_{p'}(X)\to\Irr_{p'}(M)\).
Transport along the parent orbits gives its
\(\Gamma\times\mathcal H_p\)-equivariance. Hence, \(\imn(S,p)\) holds.
\end{proof}


\subsection{Even characteristic}
\label{symp:even-series}
Suppose that \(q=2^f\) and \(n\ge3\), and let \(S=\operatorname{Sp}_{2n}(q)\).
We fix an odd prime \(\ell\mid|S|\) and put \(d=\operatorname{ord}_\ell(q)\).
Write the split adjoint group \(\mathbf G\) of type \(B_n\), with \(F=F_q\).
By \citeby[proof of Proposition~6.23]{FeitMS}, the isogeny \(\pi:\mathbf G\to\operatorname{Sp}_{2n}\)
gives \(\pi:\mathbf G^F\xrightarrow{\sim}S\), equivariant for \(F_2\).
Write \(\mathbf G^*=\operatorname{Sp}_{2n}\).
Choose \(P\in\Syl_\ell(S)\).
By \citeby[Theorem~5.14]{SpinMa}, \(\operatorname{Sp}_{2n}\)
has a Sylow \(d\)-torus \(\mathbf T_{\rm sc}\) with
\(\N_S(P)\le\N_S(\mathbf T_{\rm sc})\).
By \citeby[Proposition~2.72]{JohThesis},
\(\Aut(S)_P\) normalizes \(\mathbf T_{\rm sc}\).
Then, we put \(\mathbf T=(\pi^{-1}(\mathbf T_{\rm sc}))^\circ\).
Thus, we find \(\pi(\mathbf T^F)=\mathbf T_{\rm sc}^F\).
Put \(C=\Cen_{\mathbf G}(\mathbf T)^F\)
and \(N=\N_{\mathbf G}(\mathbf T)^F\).
\(\pi(N)=N_{\operatorname{Sp}_{2n}}(\mathbf T_{\rm sc})^F\).
Since \(\pi F_2=F_2\pi\), \(\mathbf T^a=\mathbf T\) for \(a\in\Aut(S)_P\).
Consequently, we find \(\N_S(P)\le N<S\).
Choose the local group \(N\) for \(\mathcal E(S,s)\), with \(s\in(\mathbf G^*)^F\).
\(\operatorname{Out}(S)=\langle F_2\rangle\)
for \(n\ge3\).
Since \(q\) is even, \(z\mapsto z^2\) is bijective on \(\F_q^\times\).
\(\mu(zI)=z^2\) for the multiplier \(\mu\).
Thus, we find \(\operatorname{GSp}_{2n}(q)=S\times\F_q^\times\).
On \(S\times\F_q^\times\), we write the characters \(\chi\boxtimes1\), with \(\chi\in\Irr(S)\).
Thus, \((\chi\boxtimes1)^{a\sigma}=\chi^{a\sigma}\boxtimes1\)
for \(a\in\Aut(S)\) and \(\sigma\in\mathcal H_\ell\).

\begin{lemma}\label{symp:even-inertia}
Choose rational semisimple \(s\in(\mathbf G^*)^F\), with \(s\ne1\).
We assume that \(\chi\in\mathcal E(S,s)\) and \(\ell\nmid\chi(1)\).
Write \(\mathbf L\) for the rational Levi dual to \(\Cen_{\mathbf G^*}(s)\).
With \(\mathbf T\le\mathbf L\), we put \(L=\mathbf L^F\),
\(\mathbf C=\Cen_{\mathbf G}(\mathbf T)\) and \(\mathbf M=\Cen_{\mathbf L}(\mathbf T)\).
Put \(M=\mathbf M^F\) and \(K=\N_{\mathbf L}(\mathbf T)^F\).
Write the linear character \(\theta_s\in\Irr(L)\) for central \(s\in\mathbf L^*\).
On \(M\), we choose the unipotent source \(\lambda\)
in the label \((\mathbf T^*,s,\lambda,\eta)\).
Put \(K_\lambda=I_K(\lambda)\) and \(\beta_0=\theta_s|_M\,\lambda\).
Thus, we write the signed induction \(\xi=\varepsilon R_{\mathbf M}^{\mathbf C}(\beta_0)\),
with \(\varepsilon\in\{1,-1\}\) and \(\xi(1)>0\).
\(\xi\in\Irr(C)\), \(I_N(\xi)=CK_\lambda\),
\(C\cap K_\lambda=M\) and \(I_N(\xi)/C\simeq K_\lambda/M\).
\end{lemma}
\begin{proof}
On \(V^*=\overline{\F}_q^{\,2n}\), write \(V_x=\ker(s-xI)\).
By \citeby[Proposition~6.23, (6.6)]{FeitMS}, \(\mathbf H^*=\Cen_{\mathbf G^*}(s)\)
is the connected proper Levi
\(\operatorname{Sp}(V_1)\times\prod_{\{x,x^{-1}\},\,x\ne1}\operatorname{GL}(V_x)\).
On \(\{x,x^{-1}\}\), we consider the permutation by \(F\).
Write rational factors \(\operatorname{GL}_m^\varepsilon(q^a)\) and \(\operatorname{Sp}(V_1)^F\)
of \((\mathbf H^*)^F\), with \(\varepsilon\in\{1,-1\}\).
Put \(m=\dim V_x\) and \(a=|\operatorname{Orb}_F(\{x,x^{-1}\})|\)
for each linear or unitary factor \(\operatorname{GL}_m^\varepsilon(q^a)\).
By \citeby[Proposition~6.23, Step~2]{FeitMS}, signed induction gives
\(\chi(1)=|S:L|_{2'}\vartheta(1)\) for the corresponding \(\vartheta\in\mathcal E(L,s)\).
Since \(\ell\ne2\) and \(\ell\nmid\chi(1)\), \(\ell\nmid[S:L]\).
By \citeby[Theorem~B and \S4.4]{RSST}, choose the representative \(s\)
in \(s^{(\mathbf G^*)^F}\), with \(\mathbf T^*\le\mathbf H^*\).
Write the full dual label \((\mathbf T^*,s,\lambda,\eta)\).
Thus, \(\Cen_{\mathbf C^*}(s)=\mathbf C^*\cap\mathbf L^*=\mathbf M^*\).
\(\varepsilon R_{\mathbf M}^{\mathbf C}:\mathcal E(M,s)\to\mathcal E(C,s)\)
is bijective.
\(\mathbf H^*=\Cen_{\mathbf G^*}(s_\ell)\cap\Cen_{\mathbf G^*}(s_{\ell'})\), with \(s=s_\ell s_{\ell'}\).

Put \(C^*=(\mathbf C^*)^F\).
On the dual normalizer \(N_{\mathbf G^*}(\mathbf T^*)^F\), we choose \(u\)
stabilizing the rational class \([s]_{C^*}\).
Since \([usu^{-1}]_{C^*}=[s]_{C^*}\), choose \(c\in C^*\) with \(cus(cu)^{-1}=s\).
Thus, \(cu\in N_{\mathbf L^*}(\mathbf T^*)^F\).
By \citeby[corollary to Theorem~1]{LangFF} for connected \(\mathbf M^*\), \((N_{\mathbf L^*}(\mathbf T^*)/\mathbf M^*)^F
=N_{\mathbf L^*}(\mathbf T^*)^F/(\mathbf M^*)^F\).
\(I_N(\mathcal E(C,s))=CK\) on the primal labels \((\mathbf T^*,s,\lambda,\eta)\).
\((\varepsilon R_{\mathbf M}^{\mathbf C}\beta)^k
=\varepsilon R_{\mathbf M}^{\mathbf C}(\beta^k)\) for \(k\in K\).
\(\theta_s^k=\theta_s\) on \(L\) for \(k\in K\).
Since \(\varepsilon R_{\mathbf M}^{\mathbf C}\) is injective on \(\mathcal E(M,s)\),
\(I_N(\xi)=CK_\lambda\).
Whenever \(m\in M\), \(\lambda^m=\lambda\).
Thus, \(C\cap K_\lambda=M\)
and \(I_N(\xi)/C\simeq K_\lambda/M\).\qedhere
\end{proof}

On \(L\), we index the rational factors \(L_i\) by \(i\in\mathcal I\), with \(\mathcal I=\mathcal I_A\sqcup\mathcal I_C\).
Write \(L_i=\mathrm{GL}_{m_i}^{\varepsilon_i}(Q_i)\) for \(i\in\mathcal I_A\),
with \(\varepsilon_i\in\{1,-1\}\) and \(Q_i=2^{a_i}\).
Write \(L_i=\operatorname{Sp}_{2m_i}(Q_i)\) for \(i\in\mathcal I_C\).
Given \(i\in\mathcal I_A\), put \(e_i=\operatorname{ord}_\ell(\varepsilon_iQ_i)\).
With \(i\in\mathcal I_C\), put \(e_i=\operatorname{ord}_\ell(Q_i)/\gcd(2,\operatorname{ord}_\ell(Q_i))\).
Write \(m_i=e_iw_i+c_i\), with \(0\le c_i<e_i\).
On the natural module \(V_i\), write \(V_i=\bigoplus_{j=1}^{w_i}V_{i,j}\oplus V_{i,0}\).
For the active summands, \(\dim V_{i,j}=e_i\) and \(\dim V_{i,0}=c_i\) for \(i\in\mathcal I_A\).
For \(i\in\mathcal I_C\), \(\dim V_{i,j}=2e_i\) and \(\dim V_{i,0}=2c_i\).
Let \(T_i\) denote the image of \(\mathbf T^F\) on \(V_i\).
Then, \(V_{i,0}=V_i^{T_i}\) by the independent active weights of \(T_i\).
Thus, \(kV_{i,0}=V_{i,0}\) for \(k\in K\).
Put \(L_{i,\rm res}=\mathrm{GL}_{c_i}^{\varepsilon_i}(Q_i)\) for \(i\in\mathcal I_A\)
and \(L_{i,\rm res}=\operatorname{Sp}_{2c_i}(Q_i)\) for \(i\in\mathcal I_C\).
On \(K\), write \(\mathrm{pr}:K\to\prod_iL_{i,\rm res}\), with \(\mathrm{pr}(k)=(k|_{V_{i,0}})_i\).
Thus, \(\mathrm{pr}(kk')=\mathrm{pr}(k)\mathrm{pr}(k')\).
At \(w_i=0\), \(V_{i,0}=V_i\) and \(\mathrm{pr}_i(k)=k|_{V_i}\).
On each extra central torus \(T_0\), take the unipotent character \(1_{T_0}\).
Let \(\lambda_i\in\Irr(L_{i,\rm res})\) be the residual components of \(\lambda\).
Since \(\lambda\) is trivial on the active tori \(T_i\), \(\lambda=(\boxtimes_i\lambda_i)\circ\mathrm{pr}|_M\).
\phantomsection\label{symp:res-source}
Put \(\Lambda_\lambda=(\boxtimes_i\lambda_i)\circ\mathrm{pr}|_{K_\lambda}\).
\(\mathrm{pr}(M)=\prod_iL_{i,\rm res}\).
Thus, \(\Lambda_\lambda|_M=\lambda\in\Irr(M)\).
On spaces \(W_i\), choose \(A_i:L_{i,\rm res}\to\operatorname{GL}(W_i)\) with character \(\lambda_i\).
Put \(A_\lambda=(\boxtimes_iA_i)\circ\mathrm{pr}|_{K_\lambda}\).
For an internal active rotation \(r\), \(\mathrm{pr}(r)=1\) and \(A_\lambda(r)=I\).
If \(a\) normalizes \(L,\mathbf T\), let its permutation be \(i\mapsto i^a\) on \(\mathcal I\).
Then, \(\mathrm{pr}(k^a)=\mathrm{pr}(k)^a\), with inner or field maps on \(L_{i,\rm res}\).
On \(i\in\mathcal I_A\), we also include \(g\mapsto(g^{-1})^{\rm tr}\).
Thus, \(\Lambda_\lambda^{a\sigma}=\Lambda_{\lambda^{a\sigma}}\) for \(\sigma\in\mathcal H_\ell\).
If \(L_{i,\rm res}=\operatorname{Sp}_4(Q_i)\) and \(L_{i,\rm res}^a=L_{i,\rm res}\),
\(a|_{L_{i,\rm res}}\in\operatorname{Inn}(L_{i,\rm res})\langle F_2\rangle\).
By Section~\ref{symp:exceptional-graph}, we write \(\gamma_{\rm exc}:\operatorname{Sp}_4(q)\to\operatorname{Sp}_4(q)\), with \(\gamma_{\rm exc}^2=F_2\).

On a residual \(H=\operatorname{Sp}_{2m}(Q)\), we fix \(Q=2^a\) and \(m\ge2\).
Then, we write \(\phi:x\mapsto x^2\), with \(|\phi|=a\).
We fix any unipotent \(\psi\in\Irr(H)\).
By \citeby[Proposition~6.23, Step~3]{FeitMS}, for \(\psi\), we choose the ordinary cuspidal support \((\mathbf L_0,\lambda_0)\).
Write the Frobenius eigenvalue \(\omega_\psi=\omega_{\lambda_0}\in\{1,-1\}\).
\(Z(\mathbf L_0)\) is connected and \(\mathbb Q(\lambda_0)=\mathbb Q(\psi)=\mathbb Q\).
With toral \(\mathbf L_0\), \(\lambda_0=1\).
Alternatively, we write type \(B_{j(j+1)}\) on \(\mathbf L_0/Z(\mathbf L_0)\), including \(\mathbf L_0=\mathbf H\) in type \(B_2\).
By \citeby[Hypothesis~4.12 and Proposition~6.23, Step~3]{FeitMS}, \(k\in2\mathbb Z\)
and \(2^{k/2}\in\mathbb Q\).
Choose \(\iota_\ell:\overline\Q\hookrightarrow\overline\Q_\ell\), with odd \(\ell\).
If \(\alpha^a=\omega_\psi\), in \citeby[Hypothesis~4.12]{FeitMS}, we choose \((\mathbb K_{\rm F},\gamma_{\rm F},\varepsilon_{\rm F})=(\mathbb Q,1,\alpha)\).
By \citeby[Corollary~4.13(i),(iii)]{FeitMS}, we choose \(Y\in\Irr(H\rtimes\langle\phi\rangle)\)
with \(Y|_H=\psi\) and \(Y^\sigma=Y\gamma_\sigma\).
Then, we find \(\gamma_\sigma(\phi)=\sigma(\alpha)/\alpha\).
If \(a=1\), we put \(Y=\psi\) and \(\alpha=\omega_\psi\).
On a finite cyclotomic \(E\supseteq\mathbb Q(Y,\alpha)\), we put \(E_\ell=\mathbb Q_\ell\iota_\ell(E)\).
Since \(\mathcal H_\ell|_E\simeq\operatorname{Gal}(E_\ell/\mathbb Q_\ell)\), \(Y^\sigma=Y\gamma_\sigma\)
for every \(\sigma\in\mathcal H_\ell\).
Put \(h=\operatorname{ord}_\ell(2)\), \(t=v_2(a)\) and \(d_H=h/\gcd(h,a)=\operatorname{ord}_\ell(Q)\).
With even \(d_H\), \(2^{t+1}\mid h\mid\ell-1\).
Thus, with \(\omega_\psi=-1\), we choose primitive \(\alpha\in\mu_{2^{t+1}}\subseteq\mathbb Q_\ell\), with \(\alpha^a=-1\).
With \(\omega_\psi=1\), we choose \(\alpha=1\).
If \(d_H\) is even, \(\alpha^\sigma=\alpha\) for \(\sigma\in\mathcal H_\ell\) in both cases \(\omega_\psi=\pm1\).
If \(d_H\) is odd, \(\omega_\psi=\omega_\vartheta\) by \citeby[Lemma~8.2 and Corollary~8.4]{RSST}
for the unipotent \(d_H\)-cuspidal source \(\vartheta\).
On the common field period \(a\), we choose \(\alpha^a=\omega_\psi=\omega_\vartheta\).
Thus, we write the ratio \(\sigma(\alpha)/\alpha\) for both ordinary field extensions of \(\psi,\vartheta\).
On residual \(\operatorname{Sp}_2(Q)\), we write \(\mathbb Q[\mathbb P^1(\mathbb F_Q)]=\mathbb Q\oplus V_{\operatorname{St}}\).
Since \(\phi\) permutes \(\mathbb P^1(\mathbb F_Q)\), we choose rational extensions of \(1,\operatorname{St}\)
on \(\mathbb Q,V_{\operatorname{St}}\).
If \(T\) is a residual torus, we extend \(1_T\) trivially.

\begin{lemma}[Extension on the inertia of \(\xi\)]
\label{symp:even-source}
With \(s,\lambda\) as in {\rm Lemma~\ref{symp:even-inertia}}, we choose \(F_0\) as an adapted
field generator with \(F_0^h=F\). We require that \(F_0\) stabilizes
\(\mathbf L\) and the rational central series of \(s\).
We lift \(F_0\) to \(a=lF_0\) with \(l\in L\).
Choose \(a\) to stabilize \(\mathbf T\) and \(\lambda\), and put \(v=a^h\in K_\lambda\).
On the cyclic field image of \(\lambda\) with maximal ordinary period, we extend
\(\xi\) to \(CK_\lambda\langle a\rangle\). The mixed ratios for \(\xi\) match the mixed ratios for \(\beta_0\) under a chosen extension to
\(K_\lambda\langle a\rangle\). Before choosing \(\eta\), we choose the restriction to \(CK_\lambda\) equivariantly on the orbit of \(\xi\).
\end{lemma}
\begin{proof}
Choose \(F_0\) on the rational series by \citeby[Proposition~6.23, Step~2]{FeitMS}, take its required power on the source inertia, and conjugate \(\mathbf T,\lambda\) within \(L\).
For \(a=lF_0\) and \(\varphi=\operatorname{Int}(l)F_0\), the native relation is
\(\varphi^h=\operatorname{Int}(v)F\), where \(v=lF_0(l)\cdots F_0^{h-1}(l)\).
The central character \(\theta_s\) extends to \(Y_s\) on \(L\langle F_0\rangle\) by \(Y_s(F_0)=1\); thus \(Y_s(a)=\theta_s(l)\) and \(Y_s(a)^h=\theta_s(v)\).
For a corrected mixed transport \((b,\sigma)\) fixing the central label, its geometric part sends \(F_0\) to \(\operatorname{Int}(c)F_0\), with \(c\in L\) by rational normalizer correction. The identities \(F_0^h=F\), \(bF=Fb\), and \(Z(\mathbf G)=1\) give
\(cF_0(c)\cdots F_0^{h-1}(c)=1\).
Lang's theorem \citebyparen[corollary to Theorem~1]{LangFF} yields \(c=m^{-1}F_0(m)\); the norm identity makes \(F(m)=m\), so \(m\in L\). Hence \(\theta_s(c)=1\), and \(Y_s\) is invariant under the corrected transport.

Since \(\Lambda_\lambda\) is \(a\)-stable and \(K_\lambda\langle a\rangle/K_\lambda\) is cyclic, choose its extension \(Y_\lambda\) by \citeby[Corollary~11.22]{IsaacsCT}, with operator \(T^h=A_\lambda(v)\).
On an \(a\)-cycle of \(k\) factors, \(T_k\) is the positional permutation composed with their intertwiners. Its \(k\)-th power has the cyclic products as components; raising each to \(h/k\) gives the required \(v\)-action. The active components have identity source matrix by \hyperref[symp:res-source]{the definition of \(\Lambda_\lambda\)}.
Thus \(Y_0=Y_\lambda Y_s|_{K_\lambda\langle a\rangle}\) extends \(\beta_0\), retaining \(\theta_s\) on the active tori and the actual matrix at \(v\).

Choose \(\mathbf P=\mathbf L\mathbf U\) and put \(\mathbf V=C_{\mathbf U}(\mathbf T)\), the radical in \(\mathbf C\) with Levi \(\mathbf M\).
The group \(K_\lambda\) normalizes \(\mathbf V\). The cyclic product of \citeby[Lemma~4.19]{FeitMS}, for \(B=K_\lambda\langle a\rangle\) and \(B_1=K_\lambda\), gives an ordinary fibre product \(\mathcal D\) with base \(C\times M\) and quotient \(B/M\).
Its Euler character \(\Xi_0\) has coefficient \(\pm1\) at \(\xi\boxtimes\beta_0^\vee\), since \(C_{\mathbf C^*}(s)=\mathbf M^*\); retain the full ordinary-series projector for \(s=s_\ell s_{\ell'}\).

For a corrected mixed stabilizer element \((b,\sigma)\), the geometric part normalizes \(B\), acts trivially on \(B/K_\lambda\), and has \([b,a]\in K_\lambda\) fixing \(\beta_0\).
Use inner-field lifts on \(\mathbf G\) before restricting to \(\mathbf C\). As in Section~\ref{spind:dual-transport}, compare the product radicals at position \(j\) by
\(t_j=\operatorname{Int}(a^jba^{-j}b^{-1})b\), so \(t_j\varphi^j=\varphi^jb\).
At the final position use \(\varphi^h=\operatorname{Int}(v)F\).
Both original and transported radicals \(\mathbf V_{\rm prod},\mathbf V'_{\rm prod}\) are stable under the ordinary finite diagonal actions. Lemma~\ref{exc:e7-radical} therefore identifies their projected Euler characters:
\(e_s\Xi_0=e_s\Xi'_0\).
The unprojected character is integer-valued; coefficient transport of its projector, together with the correction of \(s,\beta_0\), makes \(e_s\Xi_0\) jointly invariant.

Apply Proposition~\ref{exc:bridge} to the sign of \(e_s\Xi_0\) with coefficient \(1\), obtaining an invariant tensor model \(V\) on \(\mathcal D\).
If \(U_0\) affords \(Y_0\), the contraction \((V\otimes U_0)^M\) is an ordinary extension \(X_\xi\).
Corollary~\ref{exc:projective} gives it the same mixed ratios as \(Y_0\). These ratios are trivial on \(K_\lambda\), because its stabilizing source action fixes \(\Lambda_\lambda\) and \(\theta_s\).
For an element jointly stabilizing \(\xi\), Lemma~\ref{symp:even-inertia} supplies a correction in \(C\) matching \(s\) and \((\mathbf M,\beta_0)\). This inner conjugation fixes the extension character on \(CK_\lambda\).
Consequently \(\Lambda(\xi)=X_\xi|_{CK_\lambda}\) is stabilizer-invariant and can be chosen equivariantly on each orbit, before and independently of the relative Weyl label \(\eta\).
\end{proof}

\begin{proposition}[A Sylow torus normalizer]
\label{symp:even-fixed-local}
Let \(S=\operatorname{Sp}_{2n}(2^f)\) with \(n\ge3\).
If \(s\ne1\), the Sylow \(d\)-torus \(\mathbf T\) gives the mixed comparison on \(S,N\) for the \(\ell'\)-degree characters in \(\mathcal E(S,s)\).
With labels \((s,\lambda,\eta)\), the local character is
\phantomsection\label{symp:fixed-normalizer-map}
\(\psi_N=\operatorname{Ind}_{CK_\lambda}^{N}
       \left(\Lambda(\xi)\,
       \operatorname{Inf}_{CK_\lambda/C}^{CK_\lambda}\eta\right)\),
with inflation along \(CK_\lambda/C\cong K_\lambda/M\) by {\rm Lemma~\ref{symp:even-inertia}}.
\end{proposition}
\begin{proof}
Write \(\chi=\varepsilon R_{\mathbf L}^{\mathbf G}(\theta_s\psi)\), with positive degree, where \(\psi\) is unipotent with source \(\lambda\) and relative label \(\eta\in\Irr(K_\lambda/M)\). Take \(\xi\) from Lemma~\ref{symp:even-inertia}.
Clifford correspondence makes \hyperref[symp:fixed-normalizer-map]{\(\psi_N\)} irreducible. Replacing \(\Lambda(\xi)\) by \(\Lambda(\xi)\nu\), for \(\nu\in\Irr(K_\lambda/M)\) linear, replaces \(\eta\) by \(\eta\nu^{-1}\) and leaves \(\psi_N\) and its degree unchanged.
Lemma~\ref{symp:even-source} chooses \(\Lambda(\xi)\) equivariantly before \(\eta\). Together with the labels \((s,\lambda,\eta)\), \citeby[Theorem~B and \S4.4]{RSST} therefore gives the equivariant bijection.

By \citeby[\S8.1, Proposition~8.5 and Lemma~8.6]{RSST}, the unipotent pair on \(L,K_\lambda\) has matching coefficient actions; \(\eta\) has a model over \(\Q_\ell\). Internal active rotations have matrix \(A_\lambda(r)=I\) by \hyperref[symp:res-source]{the definition of \(\Lambda_\lambda\)}.
All extension choices are included, since
\((\Lambda_\lambda\nu)(\eta\nu^{-1})=\Lambda_\lambda\eta\).
On symplectic factors use the ordinary field extensions of \citeby[Corollary~4.13(i),(iii)]{FeitMS}.
For \(H=\operatorname{Sp}_4(2^{f_H})\), \(2^{f_H}\ge4\), take the adapted exceptional lift \(a_H\) of Lemma~\ref{symp:graph-normalizer}. Its square is the field class of \(F_2\); Proposition~\ref{symp:graph-unipotent} therefore gives the pair on \(a_H^2\), retaining the common finite-normalizer matrix at \(a_H^{2f_H}\).
For \(H=\operatorname{Sp}_4(2)\), the ordinary field action is trivial. The six unipotent degrees are \((1,16,9,1,5,5)\), with repeated degrees denoting distinct labels. At \(\ell=3,d_H=2\), five labels match \(W_H\) dihedral of order \(8\); at \(\ell=5,d_H=4\), four labels match \(W_H=C_4\). Coefficients fix these Weyl labels, since \(i\in\Q_5\) in the latter case. Inner lifts act by their actual \(H\)-matrices. If \(\ell\nmid|H|\), use the identity comparison on this residual factor, also inside a larger Levi.

For an orbit of factors, choose \(t_i:L_0\to L_i\) and put \(b_i=t_{bi}^{-1}bt_i\). Let \(e_i\) be the factor set of the component model. Then \((bc)_i=b_{ci}c_i\), so tensoring with positional permutations gives factor
\(\prod_i e_i(b_{ci},c_i)\), with the coefficient action of \(b\) in the semilinear case. These factors are equal for the paired models, and the tensor flips satisfy their exact permutation law.
Lemma~\ref{symp:even-source} also gives the local matrix at every cycle power \(v=a^h\).
On \(B=K_\lambda\langle a\rangle\), the source extensions are \(Y_\lambda\nu\), for \(\nu\in\Irr(B/K_\lambda)\). If \(Y_{\rm glo}\) is the paired extension of \(\psi\), a common twist changes both mixed functions by the same factor, for each mixed stabilizer element \(\kappa\):
\(\mu_{Y_{\rm glo}\nu,\kappa}/\mu_{Y_{\rm glo},\kappa}=\nu^\kappa\nu^{-1}=\mu_{Y_\lambda\nu,\kappa}/\mu_{Y_\lambda,\kappa}\).
Twist both extensions by the same central character extension \(Y_s\) from Lemma~\ref{symp:even-source}.

For the induction from \(L\) to \(S\), use the cyclic-product comparison in the proof of Proposition~\ref{spinb:two-euler}.
Here \(\mathbf L^*=C_{\mathbf G^*}(s)\), so the stabilizer in \(S\) of the Levi series is \(L\). Its field-degree-zero part fixes the parabolic radical \(\mathbf U\). The adapted inner-field lifts and native powers are those of Lemma~\ref{symp:even-source}, chosen on \(\mathbf G\). Thus the same product and full-series projector construction applies to \((\mathbf G,\mathbf L;\chi,\theta_s\psi)\). It gives \(\widehat\chi\) with the mixed ratios of \(Y_sY_{\rm glo}\), as in \citeby[Proposition~6.23, Step~2 and Lemma~4.19]{FeitMS}.

On the ordinary inertia of \(\eta\), let \(J_\eta\) be the common quotient for \(X_\xi,Y_0\). Its field image is cyclic; choose a field extension \(\widehat\eta\) by the same intertwiner construction as for \(Y_\lambda\), retaining the native power. Multiply both \(X_\xi,Y_0\) by this same model. Its factors and mixed functions occur on both sides and cancel in their comparison. Induction gives \(\widehat\psi_N\).
For a joint stabilizer element of \(\psi_N\), correct first in \(N\) to the chosen Clifford constituent on \(CK_\lambda\), then in \(C\) to \(\beta_0\). These inner corrections do not change either extension character. The mixed ratios for \(\chi,\theta_s\psi,\psi_N\) consequently agree.
Since \(Z(S)=1\), the automorphism action is faithful. Pull back the two models through the inertia action maps from \(S\rtimes\Aut(S)_P\) and \(N\rtimes\Aut(S)_P\); both kill the common centralizing pairs. This proves \(\succeq_c\).
\end{proof}


\subsectionanchor{symp:exceptional-graph}
\leavevmode\hypertarget{work-C102}{}
Set \(S=\operatorname{Sp}_4(q)\), with \(q=2^f\) and \(f\ge2\).
Choose an odd prime \(\ell\mid|S|\)
and \(d=\operatorname{ord}_\ell(q)\in\{1,2,4\}\).
Choose the adjoint group \(\mathbf G\)
of type \(B_2\), with \(S=\mathbf G^F\).
Choose the exceptional isogeny \(\tau\),
with \(\phi=\tau^2\) and \(F=\phi^f\).
By \citeby[Propositions~6.24--6.25]{FeitMS}, \(\Aut(S)=S\rtimes\langle\tau\rangle\) and \(\operatorname{ord}(\tau|_S)=2f\).
Choose \(\mathbf T_0\) as the pinned maximal torus,
with \(\phi(\mathbf T_0)=\tau(\mathbf T_0)=\mathbf T_0\).
We fix \(P_S\in\Syl_\ell(S)\).
At even \(f\), Theorem~\ref{symp:graph-rank-two} gives the comparison on \(N_S(P_S)\).

\begin{lemma}\label{symp:graph-normalizer}
\leavevmode\hypertarget{work-C103}{}
Choose \(W=\langle s,t:s^2=t^2=(st)^4=1\rangle\),
\(w=st\) and \(z=w^2\), and we fix \(v\in\{1,z,w\}\)
and \(F_v=\operatorname{Int}(v)F\).
Put \(S_v=\mathbf G^{F_v}\),
\(T_v=\mathbf T_0^{F_v}\) and \(W_v=C_W(v)\).
Take \((d,v)\in\{(1,1),(2,z),(4,w)\}\).
Thus, \(P=(T_v)_\ell\in\Syl_\ell(S_v)\)
and \(M=N_{S_v}(P)=T_v\rtimes W_v\).
Choose the faithful injection
\(\jmath_v:S_v\hookrightarrow\Aut(S_v),\ x\mapsto\operatorname{Int}(x)\) and write \(x\) for \(\jmath_v(x)\) in \(\Aut(S_v)\).
Thus, we fix \(a\in\Aut(S_v)\)
with the exceptional outer coset \(aS_v\).
\(a(T_v)=T_v\) and \(a(W_v)=W_v\).
At \(d=1,2\), the map \(a\) exchanges \(s,t\).
\((|T_v|,a^{2f})=((q-1)^2,1)\) at \(d=1\) and
\(((q+1)^2,z)\) at \(d=2\).
At \(d=4\), we have \(a(w)=w\) and \((|T_v|,a^{2f})=(q^2+1,w^{f-1})\).
\end{lemma}
\begin{proof}
Choose the Tits representatives \(s,t\in N_{\mathbf G}(\mathbf T_0)\).
\(\alpha^\vee(-1)=1\)
for each coroot \(\alpha^\vee\) in characteristic \(2\).
Thus, \(s^2=t^2=(st)^4=1\).
In \(N_{\mathbf G}(\mathbf T_0)\), choose the subgroup \(\langle s,t\rangle\simeq W\).
\(\phi(s)=s\), \(\phi(t)=t\),
\(\tau(s)=t\) and \(\tau(t)=s\).
With \(v\in\{1,z\}\), set \(a=\tau|_{S_v}\).
Since \(\tau(v)=v\), \(\tau F_v=F_v\tau\).
We find \(a^{2f}=F|_{S_v}=\operatorname{Int}(v^{-1})|_{S_v}\).
Next, we set \(v=w\)
and \(a=(\operatorname{Int}(s)\tau)|_{S_w}\).
Since \(s\tau(w)s=w\), \((\operatorname{Int}(s)\tau)F_w=F_w(\operatorname{Int}(s)\tau)\).
\(a(w)=w\)
and \(a^2=\operatorname{Int}(w)\phi|_{S_w}\), and \(F|_{S_w}=\operatorname{Int}(w^{-1})|_{S_w}\).
Thus, \(a^{2f}=\operatorname{Int}(w^{f-1})|_{S_w}\).
Put \(s_v=1\) for \(v=1,z\)
and \(s_v=s\) for \(v=w\).
By \citeby[corollary to Theorem~1]{LangFF}, choose \(x_v\in\mathbf G\) with \(F(x_v)=x_vv\).
Then, choose \(\iota_v:S_v\xrightarrow{\sim}S,\ g\mapsto x_vgx_v^{-1}\).
Put \(u_v=x_vs_v\tau(x_v)^{-1}\).
Since \(vs_v=s_v\tau(v)\), \(F(u_v)=u_v\).
We find \(\iota_va\iota_v^{-1}=\operatorname{Int}(u_v)\tau\).
Thus, \(\langle aS_v\rangle=\Aut(S_v)/S_v\simeq C_{2f}\).

By \citeby[\S5 and Table~5.1]{ExcJohSmall}, \(\mathbf T_0\) is a
Sylow \(\Phi_d\)-torus for \(F_v\), with the stated \(|T_v|\).
The relative Weyl groups have \(2\)-power order. Thus, \citeby[Theorem~3.2]{EnguehardMichel} gives \(P=(T_v)_\ell\in\Syl_\ell(S_v)\). By \citeby[Theorem~3.3]{EnguehardMichel}, \(\mathbf T_0\) is the unique Sylow \(\Phi_d\)-torus normalized by \(P\). Hence, \(N_{S_v}(P)=N_{\mathbf G}(\mathbf T_0)^{F_v}\), since \(P\) is characteristic in \(T_v\).
Since \(F_v|_W=\operatorname{Int}(v)\), the rational Tits representatives
give \(N_{\mathbf G}(\mathbf T_0)^{F_v}=T_v\rtimes W_v\).\qedhere
\end{proof}

\begin{proposition}\label{symp:graph-unipotent}
We fix \(S_v,T_v,M,a\) from
{\rm Lemma~\ref{symp:graph-normalizer}}.
Put \(\mathcal U_\ell=\mathcal E(S_v,1)\cap\Irr_{\ell'}(S_v)\) and \(\mathcal Y_\ell=\{\psi\in\Irr(M):T_v\le\ker\psi\}\).
Choose the unipotent comparison \(f_{\rm unip}:\mathcal U_\ell\to\mathcal Y_\ell\).
Take ordinary extensions \(\widehat\chi,\widehat\psi\)
for \(\psi=f_{\rm unip}(\chi)\).
Thus, \(\mu_{\chi,g,\sigma}=\mu_{\psi,g,\sigma}\)
on the common quotient \(\mathcal C_\chi\)
for \((g,\sigma)\in(\Aut(S_v)_P\times\mathcal H_\ell)_\chi\).
\end{proposition}
\begin{proof}
On \(S_v\), we choose \(\mathcal U=\{1,\operatorname{St},v_0,c,u_+,u_-\}\).
We find \((1(1),\operatorname{St}(1),v_0(1),c(1),u_+(1),u_-(1))
=(1,q^4,q(q+1)^2/2,q(q-1)^2/2,q(q^2+1)/2,q(q^2+1)/2)\).
In particular, by \citeby[pp.~131--134, Propositions~6.24--6.25]{FeitMS}, \(\mathcal U\subseteq\operatorname{CF}(S_v,\mathbb Q)\).
\(u_+^a=u_-\), \(u_-^a=u_+\)
and \(\chi^a=\chi\) for \(\chi\in\{1,\operatorname{St},v_0,c\}\).
Choose the rational extensions \(\widehat1,\widehat{\operatorname{St}}\)
on \(S\rtimes\langle\tau\rangle\).
Take rational extensions \(\widehat u_+,\widehat u_-\)
on \(S\rtimes\langle\phi\rangle\).
By Lemma~\ref{symp:graph-normalizer}, take \(\iota_v:S_v\to S\).
Then, \(\iota_va\iota_v^{-1}=\operatorname{Int}(u_v)\tau\).
Fix \(R_{v_0}:S\to\mathrm{GL}_{v_0(1)}(\mathbb Q)\)
and \(R_{c,\ell}:S\to\mathrm{GL}_{c(1)}(\mathbb Q_\ell)\).
By the cited models, fix \(C\in\mathrm{GL}_{v_0(1)}(\mathbb Q)\)
and \(A\in\mathrm{GL}_{c(1)}(\mathbb Q_\ell)\).
Consequently, \(CR_{v_0}(g)C^{-1}=R_{v_0}(\tau(g))\)
and \(AR_{c,\ell}(g)A^{-1}=R_{c,\ell}(\tau(g))\).
Choose \(I_{v_0}=I_{\mathbb C^{v_0(1)}}\)
and \(I_c=I_{\mathbb C^{c(1)}}\).
Put \(B_{v_0}=b_vC\)
and \(B_c=b_cA\).
Set \(b_v=\sqrt{2q}\),
with \(C^{2f}=(2q)^{-f}I_{v_0}\), and we set \(b_c=\alpha\sqrt{2q}\),
with \(\alpha^{2f}=(-1)^{f+1}\) and \(A^{2f}=(-q)^{-(f+1)}I_c\).
Thus, \(B_{v_0}^{2f}=I_{v_0}\)
and \(B_c^{2f}=I_c\).
Choose the extension \(\widehat R_{c,\ell}\)
with \(\widehat R_{c,\ell}|_S=R_{c,\ell}\) and \(\widehat R_{c,\ell}(\tau)=B_c\).
Thus, choose \(\widehat c_\ell=\operatorname{Tr}\widehat R_{c,\ell}\)
at the chosen \(\ell\)-adic place.
Choose \(\widehat c\) as the complex character of \(\widehat R_{c,\ell}\)
under the fixed injection \(\iota_\ell:\mathbb Q^{\rm ab}\hookrightarrow\overline{\mathbb Q}_\ell\) and fix \(\sigma\in\mathcal H_\ell\).
Then, by the decomposition action \(\mathcal H_\ell\), choose \(\widetilde\sigma\in\operatorname{Gal}(\overline{\mathbb Q}_\ell/\mathbb Q_\ell)\)
with \(\widetilde\sigma\iota_\ell=\iota_\ell\sigma\).
Thus, \(\widetilde\sigma(A)=A\)
and \(\widetilde\sigma(R_{c,\ell}(g))=R_{c,\ell}(g)\) for \(g\in S\).
Choose the quotient characters \(\varepsilon_{\chi,\sigma}\)
with \(\widehat\chi^\sigma=\varepsilon_{\chi,\sigma}\widehat\chi\)
for \(\chi=v_0,c\).
\(\varepsilon_{v_0,\sigma}(\tau)=\sigma(b_v)/b_v\)
and \(\varepsilon_{c,\sigma}(\tau)=\sigma(b_c)/b_c\).
We find \(\varepsilon_{\chi,\sigma}|_S=1\).
Thus, \(\varepsilon_{\chi,\sigma}(u_v\tau)=\varepsilon_{\chi,\sigma}(\tau)\).
Set \(K=\mathbb Q(\zeta_{16f})\) for the scalars \(b_v,b_c,i\).
Then, take \(\iota_\ell|_K:K\hookrightarrow\overline{\mathbb Q}_\ell\).
By the finite decomposition group \(D_\ell(K/\mathbb Q)\),
\(K^{\mathcal H_\ell}=K\cap\mathbb Q_\ell\).

\hypertarget{work-C104}{}
First, we set \(d=1\)
and \(\mathcal U_\ell=\{1,\operatorname{St},v_0,u_+,u_-\}\).
Set \(d=2\)
and \(\mathcal U_\ell=\{1,\operatorname{St},c,u_+,u_-\}\).
Thus, at \(d=1,2\), \(W_v=W\).
Choose the rational model \(\rho:W\to\mathrm{GL}_2(\mathbb Q)\),
with \(\rho(s)=\left(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\right)\)
and \(\rho(t)=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\), and we put \(J=\rho(s)+\rho(t)\).
Thus, \(J^2=2I_2\), \(J\rho(s)J^{-1}=\rho(t)\)
and \(J\rho(t)J^{-1}=\rho(s)\).
We find \(\rho(z)=-I_2\).
Choose \(D_1(a)=J/\sqrt2\)
at \(d=1\).
Since \(J^2=2I_2\), \(D_1(a)^{2f}=I_2\).
Choose \(D_2(a)=i\alpha J/\sqrt2\)
at \(d=2\).
Thus, \(D_2(a)^{2f}=(i\alpha)^{2f}I_2=-I_2=\rho(z)\).
Thus, we consider both models \(D_1,D_2\)
on the finite group \(H=\langle W_v,a\rangle\).
Take scalar ratios \(r_1=b_v/(1/\sqrt2)=2\sqrt q\)
and \(r_2=b_c/(i\alpha/\sqrt2)=-2i\sqrt q\).
\(q\equiv1\pmod\ell\) at \(d=1\)
and \(-q\equiv1\pmod\ell\) at \(d=2\).
Then, by Hensel, \(r_1\in K\cap\mathbb Q_\ell\)
at \(d=1\), and \(r_2\in K\cap\mathbb Q_\ell\) at \(d=2\).
At \(d=1\), \(\sigma(r_1)=r_1\).
\(\sigma(r_2)=r_2\)
at \(d=2\).
Thus, \(\sigma(b_v)/b_v=\sigma(1/\sqrt2)/(1/\sqrt2)\)
at \(d=1\).
At \(d=2\), \(\sigma(b_c)/b_c=\sigma(i\alpha/\sqrt2)/(i\alpha/\sqrt2)\).
Put \(\psi_\eta=\operatorname{Inf}_{W_v}^{M}\eta\).
Take linear labels \(\eta_{\epsilon,\epsilon'}\)
with \(\eta_{\epsilon,\epsilon'}(s)=\epsilon\), \(\eta_{\epsilon,\epsilon'}(t)=\epsilon'\)
and \(\epsilon,\epsilon'\in\{1,-1\}\).
Choose the pairings \(f_{\rm unip}(1)=\psi_{\eta_{1,1}}\)
and \(f_{\rm unip}(\operatorname{St})=\psi_{\eta_{-1,-1}}\).
Choose \(f_{\rm unip}(u_+)=\psi_{\eta_{1,-1}}\)
and \(f_{\rm unip}(u_-)=\psi_{\eta_{-1,1}}\).
We pair \(f_{\rm unip}(v_0)=\psi_{\operatorname{Tr}\rho}\) at \(d=1\)
and \(f_{\rm unip}(c)=\psi_{\operatorname{Tr}\rho}\) at \(d=2\).
\(\eta_{\epsilon,\epsilon'}(z)=1\), and we choose \(\widehat\eta_{\epsilon,\epsilon'}|_W=\eta_{\epsilon,\epsilon'}\).
Thus, put \(\widehat\eta_{1,1}(a)=\widehat\eta_{-1,-1}(a)=1\).
Put \(\widehat\eta_{1,-1}(a^2)=\widehat\eta_{-1,1}(a^2)=1\), and \(\eta_{\epsilon,\epsilon'}^a=\eta_{\epsilon',\epsilon}\).
Since \(u_+,u_-\) are rational, \(u_\epsilon^{a^{2j+1}\sigma}=u_{-\epsilon}\)
for \(\epsilon\in\{+,-\}\).

\hypertarget{work-C105}{}
Next, we set \(d=4\)
and \(\mathcal U_\ell=\{1,\operatorname{St},v_0,c\}\).
By Lemma~\ref{symp:graph-normalizer}, \(W_v=\langle w\rangle\simeq C_4\)
and \(a(w)=w\).
Given \(j\in\{0,1,2,3\}\), choose \(\rho_j(w)=i^j\).
Thus, we choose extensions \(D_j(a)=b_j\)
with \(b_j^{2f}=i^{j(f-1)}\).
\(\ell\equiv1\pmod4\).
First, we take odd \(f\).
Set \(b_j=1\) when \(i^{j(f-1)}=1\)
and \(b_j=i\) when \(i^{j(f-1)}=-1\).
By odd \(f\), \(\alpha=1\)
and \(b_v=b_c=2^{(f+1)/2}\in\mathbb Q\).
\(b_j\in\mathbb Q_\ell\)
because \(i\in\mathbb Q_\ell\).
Next, we suppose that \(f\) is even
and put \(t_2=v_2(f)\), \(h=\operatorname{ord}_\ell(2)\).
Since \(h/\gcd(h,f)=4\), \(v_2(h)=t_2+2\).
\(\ell\equiv1\pmod8\), and \((2/\ell)=1\).
Thus, \(h\mid(\ell-1)/2\)
and \(v_2(\ell-1)\ge t_2+3\).
\(\sqrt2\in\mathbb Q_\ell\)
and \(\mu_{2^{t_2+3}}\subseteq\mathbb Q_\ell\), and we choose \(\alpha\in\mu_{2^{t_2+2}}\)
of order \(2^{t_2+2}\).
Since \(f\) is even, \(\alpha^{2f}=-1\).
\(\{z^{2f}:z\in\mu_{2^{t_2+3}}\}=\mu_4\), and we choose \(b_j\in\mu_{2^{t_2+3}}\)
with \(b_j^{2f}=i^{j(f-1)}\).
Thus, \(\sigma(b_j)=b_j\),
\(\sigma(b_v)=b_v\) and \(\sigma(b_c)=b_c\).
Take any fixed pairing \(f_{\rm unip}:\mathcal U_\ell\to\{\psi_{\rho_0},\psi_{\rho_1},\psi_{\rho_2},\psi_{\rho_3}\}\).
\(\chi^a=\chi\) and \(\rho_j^a=\rho_j\)
for \(\chi\in\mathcal U_\ell\).
Thus, \(\widehat\chi^\sigma=\widehat\chi\)
and \(\widehat\psi_{\rho_j}^\sigma=\widehat\psi_{\rho_j}\) for \(\psi_{\rho_j}=f_{\rm unip}(\chi)\).

\leavevmode\hypertarget{work-C106}{}
Choose \(H_\eta=\operatorname{Stab}_H(\eta)\) and choose the corresponding model \(D_\eta\)
from \(D_1,D_2,D_j,\widehat\eta_{\epsilon,\epsilon'}\).
Thus, \(\operatorname{Tr}(D_\eta|_{W_v})=\eta\).
Thus, we choose \(\widehat\psi_\eta(th)=\operatorname{Tr}D_\eta(h)\)
for \(t\in T_v,h\in H_\eta\).
Choose \(\mathcal A_v=\Aut(S_v)\)
and \(\Gamma_v=(\mathcal A_v)_P\), and \((\Gamma_v)_{\psi_\eta}=T_v\rtimes H_\eta\).
By the label actions \(f_{\rm unip}\), \((\Gamma_v)_\chi=(\Gamma_v)_\psi\).
By Sylow conjugacy, \(\mathcal A_v=S_v\Gamma_v\).
Take \(\jmath:\Gamma_v/M\xrightarrow{\sim}\mathcal A_v/S_v,\ xM\mapsto xS_v\).
Put \(\mathcal C_\chi=(\mathcal A_v)_\chi/S_v\)
and \(\bar a=aS_v\).
\(\mathcal C_\chi=\jmath((\Gamma_v)_\psi/M)\), and we fix \(\varepsilon_{\psi,\sigma}^{\rm loc}\)
with \(\widehat\psi^\sigma=\varepsilon_{\psi,\sigma}^{\rm loc}\widehat\psi\).
Thus, write \(\varepsilon_{\psi,\sigma}=\varepsilon_{\psi,\sigma}^{\rm loc}\circ\jmath^{-1}\)
on \(\mathcal C_\chi\).
\(\mathcal C_\chi\le\langle\bar a\rangle\simeq C_{2f}\) and that \(\mathcal C_{u_+}=\mathcal C_{u_-}=\langle\bar a^2\rangle\), and we choose the ordinary extensions \(\widehat\chi,\widehat\psi\)
from the matrices \(B_{v_0},B_c,D_1,D_2,D_j\)
or the rational models \(\widehat1,\widehat{\operatorname{St}},\widehat u_+,\widehat u_-\).
Then, \(\varepsilon_{\chi,\sigma}(\bar a^r)=\varepsilon_{\chi,\sigma}(\bar a)^r\)
for \(\chi\ne u_+,u_-\).
By the computed scalar ratios \(r_1,r_2,b_j\),
\(\varepsilon_{\chi,\sigma}=\varepsilon_{\psi,\sigma}\) on \(\mathcal C_\chi\).
\(\chi^\sigma=\chi\)
and \(\psi^\sigma=\psi\).
Choose \((g,\sigma)\in(\Gamma_v\times\mathcal H_\ell)_\chi\).
Thus, \(g\in(\Gamma_v)_\chi=(\Gamma_v)_\psi\).
\(\widehat\chi^g=\widehat\chi\)
and \(\widehat\psi^g=\widehat\psi\).
Thus, \(\mu_{\chi,g,\sigma}=\varepsilon_{\chi,\sigma}
=\varepsilon_{\psi,\sigma}=\mu_{\psi,g,\sigma}\)
on \(\mathcal C_\chi\).\qedhere
\end{proof}

\begin{theorem}\label{symp:graph-rank-two}
Let \(S=\operatorname{Sp}_4(2^f)\) with even \(f\ge2\).
Choose an odd prime \(\ell\mid|S|\) and \(P\in\Syl_\ell(S)\).
Put \(M=N_S(P)\) and \(\Gamma=\Aut(S)_P\).
Take a \(\Gamma\times\mathcal H_\ell\)-equivariant bijection
\(\Omega:\Irr_{\ell'}(S)\to\Irr_{\ell'}(M)\).
\((S\rtimes D,S,\chi)_{\mathcal H_\ell}{\rm \hyperref[eq:triple]{\succeq_c}}
 (M\rtimes D,M,\Omega(\chi))_{\mathcal H_\ell}\),
with \(D=\Gamma_{\chi^{\mathcal H_\ell}}\).
\end{theorem}
\begin{proof}
By Lemma~\ref{symp:graph-normalizer}, the Lang model \(X=S_v\)
has \(M_v=N_X(P_v)=N_X(T_v)\), with \(P_v=(T_v)_\ell\).
By Sylow conjugacy, choose \(\iota_v:X\xrightarrow{\sim}S\)
with \(\iota_v(P_v)=P\).
Then, \(\iota_v(M_v)=M\).
Set \(\tau_0=\iota_v^{-1}\tau\iota_v\),
with \(|\tau_0|=2f\).
Put \(\mathcal A=\Aut(X)=X\rtimes\langle\tau_0\rangle\)
and \(\Gamma_v=N_{\mathcal A}(P_v)\).
By \citeby[Lemma~1.13]{IsaacsFGT}, \(\mathcal A=X\Gamma_v\).
With \(W_v=C_W(v)\), put \(H=\langle W_v,a\rangle\).
By Lemma~\ref{symp:graph-normalizer}, \(a\) normalizes \(T_v,W_v\), and \(a^{2f}\in W_v\).
Since \(aX\) has order \(2f\), \(H\cap X=W_v\). Thus, \(T_v\cap H=1\) and
\(T_vH\) contains \(N_X(P_v)=T_vW_v\) and maps onto \(\mathcal A/X\).
Hence, \(\Gamma_v=T_v\rtimes H\).

\hypertarget{work-C108}{}
By \citeby[Lemma~5.1]{ExcJohSmall}, the parametrization on \(\Irr_{\ell'}(X)\)
and \(\Irr_{\ell'}(M_v)\) is equivariant.
Write \(X^*=(\mathbf X^*)^{F^*}\) and choose \(s_0\in T_v^*\)
dual to \(\theta\in\Irr(T_v)\), with \(\mathbf C=C_{\mathbf X^*}(s_0)\).
Set \(W_\theta=(W_v)_\theta\) and \(I_\theta=T_v\rtimes W_\theta\).
By \citeby[\S\S3.2 and~5]{ExcJohSmall}, \((\theta,\eta)\) gives the local character
\(\psi_{\theta,\eta}=\operatorname{Ind}_{I_\theta}^{M_v}
(\Theta_\theta\operatorname{Inf}_{W_\theta}^{I_\theta}\eta)\),
where \(\Theta_\theta(tx)=\theta(t)\) for \(t\in T_v,x\in W_\theta\).
Thus, a regular \(s_0\) gives \(W_\theta=1\).
If \(s_0\ne1\) is nonregular, \citeby[Table~5.1]{ExcJohSmall} gives \(d\in\{1,2\}\), semisimple rank \(1\) for \(\mathbf C\), and \(W_\theta\simeq C_2\). Then, \(1,\operatorname{St}\) match
\(1_{W_\theta},\operatorname{sgn}_{W_\theta}\), respectively.
At \(s_0=1\), the equivariant map is \(f_{\rm unip}\)
of Proposition~\ref{symp:graph-unipotent}.
Thus, \(\Omega_v:\Irr_{\ell'}(X)\to\Irr_{\ell'}(M_v)\)
combines these maps.

\hypertarget{work-C109}{}
We fix \(\chi\in\mathcal E(X,s_0)\)
with \(s_0\ne1\).
By \citeby[\S3.2 and Table~5.1]{ExcJohSmall}, its Jordan label lies in
\(\{1_{\mathbf C^{F^*}},\operatorname{St}_{\mathbf C^{F^*}}\}\).
When \(\mathbf C=\mathbf T_v^*\), \(1_{\mathbf C^{F^*}}=\operatorname{St}_{\mathbf C^{F^*}}\).
Thus, we choose the semisimple character \(\chi_{s_0}\)
or a regular character \(\chi\).
Choose \(n_\chi=\chi_{s_0}(1)=[X^*:C_{X^*}(s_0)]_{2'}\).
Hence, \(n_\chi\) is odd.
By \citeby[corollary to Theorem~1]{LangFF} on \(\mathbf T_v^*\), choose a rational representative \(w_-\) of \(-1\in W\).
Then, \(s_0^{w_-}=s_0^{-1}\).
\(\overline{\chi_{s_0}}=\chi_{s_0}\)
by the unique Jordan label \(1_{\mathbf C^{F^*}}\).
Since \(X=[X,X]\), \(\det\chi_{s_0}=1_X\).
Put \(H_s=\mathcal A_{\chi_{s_0}}\).
By \citeby[Theorem~2.3]{NTRationalClasses}, a unique real extension
\(\widehat\chi_{s_0}\) exists on \(H_s\) with \(\det\widehat\chi_{s_0}=1_{H_s}\).
Every mixed transport \((g,\sigma)\) fixing \(\chi_{s_0}\) normalizes \(H_s\) and preserves reality and determinant \(1\).
Uniqueness therefore gives \(\widehat\chi_{s_0}^{g\sigma}=\widehat\chi_{s_0}\).

Next, we choose a regular character \(\chi\).
Choose a maximal unipotent subgroup \(U\le X\)
from the split pinning for \(\tau_0\).
Take its simple coordinates \(x(u),y(u)\in\mathbb F_q\)
modulo the nonsimple root groups \(U_{\rm ns}\).
Put \(\lambda_U(u)=(-1)^{\operatorname{Tr}_{\mathbb F_q/\mathbb F_2}(x(u)+y(u))}\), and \((x(\tau_0(u)),y(\tau_0(u)))=(y(u)^2,x(u))\).
Since \(\operatorname{Tr}(z^2)=\operatorname{Tr}(z)\),
\(\lambda_U^{\tau_0}=\lambda_U\).
Choose \(\widehat\lambda_U(u\tau_0^j)=\lambda_U(u)\)
on \(B_U=U\rtimes\langle\tau_0\rangle\) and choose \(\mathcal V_{\rm GG}=\operatorname{Ind}_{B_U}^{\mathcal A}\widehat\lambda_U\)
with rational induced model \(R_{\rm GG}\).
Then, by \citeby[Propositions~3.36 and~3.40]{JohThesis}, \(\langle\operatorname{Tr}R_{\rm GG}|_X,\chi\rangle=1\).
A mixed stabilizer of \(\chi\) normalizes \(\mathcal A_\chi\) and fixes the rational character of \(\mathcal V_{\rm GG}\).
Its multiplicity-one constituent above \(\chi\) is therefore an ordinary extension \(\widehat\chi\) to \(\mathcal A_\chi\), fixed by that stabilizer, by Corollary~\ref{red:twisted-extraction}.
Choose the associated ordinary models \(\mathcal P_\chi\)
for the two cases \(\chi_{s_0},\chi\).
Thus, \(\alpha_{\mathcal P_\chi}=1\)
and \(\mu_{\mathcal P_\chi,g,\sigma}=1\) for every \((g,\sigma)\) in the mixed stabilizer.

\hypertarget{work-C110}{}
Fix \(\theta\ne1\) and put \(H_\theta=\operatorname{Stab}_H(\theta)\), \(K_\theta=T_v\rtimes H_\theta\).
Since \(H_\theta\) fixes \(\theta\), the rule \(\widehat\theta(th)=\theta(t)\) extends \(\theta\) to \(K_\theta\).
If \(\eta=1_{W_\theta}\), take \(\widehat\eta=1_H\). If \(\eta=\operatorname{sgn}_{W_\theta}\ne1\), then \(d\in\{1,2\}\) and \(W_v=W\).
In this case, the reflection determinant \(\delta\) of \(W\) has \(\delta(s)=\delta(t)=-1\) and \(\delta(z)=1\).
Since \(a\) exchanges \(s,t\) and \(a^{2f}\in\{1,z\}\), \(\delta\) extends to \(\widehat\eta\) on \(H\) with \(\widehat\eta(a)=1\).
Thus, both choices satisfy \(\widehat\eta|_{W_\theta}=\eta\) and \(\widehat\eta(H)\subseteq\{1,-1\}\).
By \citeby[Theorem~6.11]{IsaacsCT}, for \(\psi=\psi_{\theta,\eta}\) we have \(\Gamma_{v,\psi}=M_vH_\theta=M_vK_\theta\), with \(K_\theta\cap M_v=I_\theta\).
Put \(\widehat\psi=\operatorname{Ind}_{K_\theta}^{\Gamma_{v,\psi}}
(\widehat\theta\operatorname{Inf}_{H_\theta}^{K_\theta}(\widehat\eta|_{H_\theta}))\).
By \citeby[Problem~5.2]{IsaacsCT}, the single double coset gives \(\widehat\psi|_{M_v}=\psi\).
Choose \((g,\sigma)\) in the mixed stabilizer of \(\psi\) in \(\Gamma_v\times\mathcal H_\ell\) and write \(g=th\), with \(t\in T_v,h\in H\).
Since \(t\in M_v\), \(\widehat\psi^t=\widehat\psi\).
Choose \(w_0\in W_v\) with \(\theta^{hw_0\sigma}=\theta\), and we put \(r=hw_0\).
Since \(\theta^{r\sigma}=\theta\), \(H_\theta^r=H_\theta\).
On \(K_\theta\), \(\widehat\theta^{r\sigma}=\widehat\theta\).
\(\widehat\eta^{r\sigma}=\widehat\eta\)
because \(r\in H\) and \(\widehat\eta(H)\subseteq\mathbb Q\).
Thus, \(\widehat\psi^{r\sigma}=\widehat\psi\).
\(w_0\in M_v\le\Gamma_{v,\psi}\).
Thus, \(\widehat\psi^{g\sigma}=\widehat\psi\).
Choose the ordinary local model \(\mathcal P_\psi\)
with character \(\widehat\psi\).
Thus, \(\alpha_{\mathcal P_\psi}=1\)
and \(\mu_{\mathcal P_\psi,g,\sigma}=1\).

\leavevmode\hypertarget{work-C111}{}
For \(\theta=1\), Proposition~\ref{symp:graph-unipotent} supplies ordinary extensions with equal mixed functions on their common quotient.
For \(\theta\ne1\), the extensions above have factor and mixed functions \(1\).
Put \(\psi=\Omega_v(\chi)\), \(D_v=(\Gamma_v)_{\chi^{\mathcal H_\ell}}=(\Gamma_v)_{\psi^{\mathcal H_\ell}}\) and \(I=(\Gamma_v)_\chi=(\Gamma_v)_\psi\), using equivariance of \(\Omega_v\).
Pull the tensor of the ordinary models for \(\widehat\chi,\widehat\psi^\vee\) back through
\((x,m,a)\mapsto(\operatorname{Int}(x)a,\operatorname{Int}(m)a)\) on \((X\times M_v)\rtimes I\).
The equal mixed functions cancel, giving a joint-invariant ordinary extension \(\Theta\) of \(\chi\boxtimes\psi^\vee\).
Since \(Z(X)=1\), a centralizing \((x,a)\in X\rtimes D_v\) has \(a=\operatorname{Int}(x^{-1})\) and \(x\in N_X(P_v)=M_v\).
Both multiplication maps send it to \(1\), so \(\Theta(x,x,a)=1\).
Proposition~\ref{prop:diag-triple} gives \(\succeq_c\) on \(X,M_v\).
By \citeby[Theorem~6.26]{FeitMS}, \(Z(S)=1\)
and \(\operatorname{Mult}(S)=1\).
Thus, choose the universal cover \(X\xrightarrow{\iota_v}S\)
and \(\iota_v(M_v)=M\).
Thus, the comparison \(\Omega\) is on \(M=N_S(P)\).\qedhere
\end{proof}



\endgroup
\subsection{Proof of Theorem~\ref{symp:family}}
\begin{proof}
Write \(X\) for the universal cover of \(S\).
By \citeby[\S6.6, proof of Theorem~6.1]{FeitMS}, \(X=\operatorname{Sp}_{2n}(q)\) except for \(S=\operatorname{Sp}_6(2)\), when \(X=2.S\).
If \(S=\operatorname{Sp}_6(2)\), \(\imn(S,p)\) follows from \citeby[Lemma~4.1(2)]{RSF} for every \(p\mid |S|\).
At \(p\mid q\), apply \citeby[Theorem~1.3]{RuDef} and \citeby[Theorem~1.1]{JohDefining}, with the latter covering \(C_2(2^f)\).
If \(p=2\) and \(q\) is odd, apply \citeby[Theorem~A and \S5]{RSFlieTwo}.
Thus, consider \(X=\operatorname{Sp}_{2n}(q)\) for odd \(p\nmid q\).
Suppose that \(q\) is odd, and choose \(P\in\Syl_p(X)\).
By Proposition~\ref{symp:charbase}, take \(D\).
Thus, \(\N_X(P)\le\N_X(D)<X\), and \(\N_X(D)\) is \(\Aut(X)_P\)-stable.
By Theorem~\ref{symp:odd-family}, \(\Omega_X\) gives \(\imn(S,p)\)
with \(M=\N_X(D)\).

Suppose that \(q=2^f\) and \(n\ge3\).
With \(d=\operatorname{ord}_p(q)\), let \(N=\N_X(\mathbf T)\) from Section~\ref{symp:even-series}.
Thus, \(\widetilde X=X\times Z\) and \(\widetilde N=N\times Z\), with \(Z=\F_q^\times\).
By \citeby[\S4.4, proof of Theorem~B]{RSST}, the tuples \((\mathbf T^*,s,\lambda,\eta)\) index the characters above \(\Irr_{p'}(X)\) and \(\Irr_{p'}(N)\).
On \(\widetilde C=C\times Z\), extend \(\xi\boxtimes 1_Z\) by \(\Lambda(\xi)\boxtimes 1_Z\) if \(s\ne1\).
For each \(\delta\in\Irr(Z)\), extend \(\xi\boxtimes\delta\) by \(\Lambda(\xi)\boxtimes\delta\).
Thus, restriction gives the correspondence on \(X,N\).
If \(s\ne1\), Lemma~\ref{symp:even-inertia} gives the label group \(K_\lambda/M\).
Hence, the local map in \citeby[\S4.4]{RSST} gives \(\psi_N\) from Proposition~\ref{symp:even-fixed-local}.
If \(s=1\), \citeby[Theorem~D]{RSST} gives the unipotent comparison on \(N\).
Thus, the bijection \(\Irr_{p'}(X)\to\Irr_{p'}(N)\) satisfies \(\succeq_c\) on both parts.
If \(n=2\) and \(q=2^f\), simplicity gives \(f\ge2\).
If \(f\) is odd, \citeby[Theorem~5.4]{ExcJohSmall} gives \(\imn(S,p)\).
At even \(f\), Theorem~\ref{symp:graph-rank-two} gives the mixed comparison on \(\N_X(P)\)
for \(d\in\{1,2,4\}\). The local group is the Sylow \(d\)-torus normalizer by Lemma~\ref{symp:graph-normalizer}.
Consequently, \(\imn(S,p)\) holds on each universal cover \(X\) in the stated family.
\end{proof}

\section{Even orthogonal groups}\label{sec:D}
\begin{theorem}[Triality and natural orthogonal groups]\label{spind:triality-family}
Let \(S\) be a nonabelian simple group equal to \({}^3D_4(q)\) or \(\mathrm P\Omega_{2n}^{\epsilon}(q)\), where \(n\ge4\) and \(\epsilon\in\{1,-1\}\) in the latter case, and \(q\) is a prime power. Then \(\imn(S,p)\) holds for every prime \(p\mid |S|\). If \(S={}^3D_4(q)\) and \(P\in\Syl_p(S)\), there is an \(\HH\)-equivariant bijection \(\Irr_{p'}(S)\to\Irr_{p'}(\N_S(P))\).
\end{theorem}

\begin{theorem}[Natural groups in characteristic \(2\)]
\label{spind:even-family}
Let \(q=2^f\), let \(n\ge4\), and let \(S=\mathrm P\Omega_{2n}^{\epsilon}(q)\) be simple for \(\epsilon\in\{1,-1\}\). Its universal cover satisfies \(\imn(S,p)\) for every prime \(p\mid |S|\).
\end{theorem}

For the universal cover \(X\), \citeby[Theorem~B]{CS} gives the ordinary
central comparison with \(\N_X(P)\), where \(P\in\Syl_p(X)\).
For simply connected \(X=\mathbf X^F\), \(p\nmid2q\), put
\(d=\operatorname{ord}_p(q)\). By \citeby[Theorem~5.14]{SpinMa},
a Sylow \(\Phi_d\)-torus \(\mathbf S_d\) may be chosen with
\(\N_X(P)\le M_0=\N_X(\mathbf S_d)\).
The unipotent subset \(\mathcal U=\mathcal E(X,1)_{p'}\) is covered by
\citeby[Theorem~D]{RSST}.
For \(X=\operatorname{Spin}_{2n}^{\epsilon}(q)\), let
\(\langle z_0\rangle\) be the kernel of
\(X\to\mathrm{SO}_{2n}^{\epsilon}(q)\).
Theorem~\ref{spind:faithful-sector} treats the central sign \(-1\) for odd
\(q\) and \(n\ge5\); the remaining series and their local images are
collected in Theorem~\ref{spind:natural-family-assembly}.
The rank-four cases are Theorems~\ref{spind:four-odd-family}
and~\ref{spind:minus-four-odd-family}; characteristic \(2\) is treated in
Section~\ref{spind:even-char}, including triality in
Section~\ref{spind:even-d4}.
\subsection{Spin restriction and Levi induction}
Write \(W^\pm=\{\pm1\}^n\rtimes\mathfrak S_n\) and \(\varepsilon_W(\varepsilon,\pi)=\prod_i\varepsilon_i\).
Its kernel \(W^+=\ker\varepsilon_W\) is the Weyl group of type \(D_n\).
By \citeby[\S4.1.2]{SpinJLS}, the bipartition character \(\chi_{\alpha,\beta}\)
restricts irreducibly to \(W^+\) when \(\alpha\ne\beta\).
If \(\alpha=\beta\), then \(n=2|\alpha|\) and the restriction is
\(\chi_++\chi_-\), with \(\chi_+\ne\chi_-\) of degree
\(\chi_{\alpha,\alpha}(1)/2\). \(W^\pm\setminus W^+\) exchanges
\(\chi_+\) and \(\chi_-\).
The twist satisfies \(\chi_{\alpha,\beta}\varepsilon_W=\chi_{\beta,\alpha}\).
For the spin cover \(X\), \hyperref[eq:triple]{\(\succeq_c\)} compares extension actions.


\subsectionanchor{spind:line}

Suppose that \(k=\F_q\) with odd \(q\). Choose a nondegenerate quadratic space \(W\) of even dimension. Let \(H\) be a hyperbolic plane. Next, put \(G=O(W\perp H)\). If \(\gamma\in\Irr(k^\times)\) satisfies \(\gamma^2=1\) and \(\rho\in\Irr(O(W))\), choose a singular line \(L\le H\) and its stabilizer \(P_L\le G\). Put \(U_\gamma\rho=\operatorname{Ind}_{P_L}^{G}(\gamma\otimes\rho)\), where \(\gamma\otimes\rho\) is inflated along the actions on \(L\) and \(L^\perp/L\). Write \(D_\gamma\) for the adjoint of \(U_\gamma\) in the Witt tower. If \(W\) has no singular line, set \(D_\gamma\rho=0\).

\begin{lemma}\label{spind:linebound}
Given \(\rho\in\Irr(O(W))\),
\(\langle U_\gamma\rho,U_\gamma\rho\rangle
 \ \leq\ 2+\langle D_\gamma\rho,D_\gamma\rho\rangle\).
\end{lemma}
\begin{proof}
Let \(\eta\) be the inflation of \(\gamma\otimes\rho\) to \(P_L\).
Then, \(\mathcal I_\rho\) is its induced module with fibre \(V_{L_i}\)
at \(L_i\).
By \citeby[Lemma~5.2 and Problem~5.6]{IsaacsCT},
\(\langle U_\gamma\rho,U_\gamma\rho\rangle\) sums the contributions
from \(P_L\backslash G/P_L\). These correspond to \(G\)-orbits of
ordered singular lines \((L_1,L_2)\), by Witt's theorem.
At \(L_1=L_2\), the contribution is \(1\).
If \(L_1,L_2\) are nonorthogonal, the two quotients
\(L_i^\perp/L_i\) are isometric to \((L_1+L_2)^\perp\).
The line scalars are inverse, so \(\gamma^2=1\) gives equal fibre
actions on \(G_{12}=\operatorname{Stab}_G(L_1,L_2)\). Thus, the
contribution is \(1\), since \(G_{12}\) contains \(\mathrm O((L_1+L_2)^\perp)\).

If \(L_e\ne L_x\) and \(L_e\perp L_x\), complete them to
hyperbolic planes \(H_e,H_x\) with residual space \(W'\).
The line radical \(R_x\) in \(\mathrm O(H_x\perp W')\) fixes \(H_e\).
Since \(R_x\) acts trivially on \(V_{L_x}\), a fibre map
\(V_{L_e}\to V_{L_x}\) factors through \((V_{L_e})_{R_x}\).
The exchanged radical \(R_e\) puts its image in \(V_{L_x}^{R_e}\).
By averaging in characteristic \(0\), \(V_R\cong V^R\) for each radical \(R\).
The scalars on \(L_e,L_x\) select the \(\gamma\)-parts, both
affording \(D_\gamma\rho\) on \(\mathrm O(W')\).
Thus, the contribution of \((L_e,L_x)\) is at most
\(\langle D_\gamma\rho,D_\gamma\rho\rangle\).
When \(W\) has Witt index \(0\), the contribution is \(0\).
\end{proof}

\begin{proposition}\label{spind:onehook}\leavevmode\hypertarget{work-D699}{}
Write \(\mathcal S(\rho)\) and \(\mathcal P(\rho)\) for the supports of \(U_\gamma\rho\) and \(D_\gamma\rho\).
With ordered partitions \((\alpha,\beta)\), suppose that at each rank \(\mathcal S(\rho)\) lists the one-box additions to \((\alpha,\beta)\)
and \(\mathcal P(\rho)\) lists its one-box deletions. Then, \(U_\gamma\rho\) and \(D_\gamma\rho\) have multiplicities \(1\).
In the involution series of \(O(W)\), let \(\Lambda_+,\Lambda_-\) be the ordered Jordan symbols at \(1,-1\).
By {\rm \citeby[\S3.3, (6.14), Theorem~8.12]{SpinPan}}, \(U_\gamma\) fixes \(\Lambda_{-\epsilon}\)
and adds one box to \((\alpha,\beta)\) for the symbol \(\Lambda_\epsilon\) selected by \(\gamma\),
at fixed defect. Thus, \(U_\gamma\rho\) and \(D_\gamma\rho\) have multiplicities \(1\) in this series.
\end{proposition}
\begin{proof}
With \(Y\) the Young lattice, \(Y^2\) is \(2\)-differential
by \citeby[Definition~1.1 and Corollary~1.4]{StanleyDiffPosets}.
Thus, \(|\mathcal S(\rho)|=|\mathcal P(\rho)|+2\), including at \(\alpha=\beta\).
By adjunction, \(\langle D_\gamma\rho,D_\gamma\rho\rangle=|\mathcal P(\rho)|\)
if the lower-rank multiplicities are \(1\), with \(\mathcal P(\rho)=\varnothing\) at the bottom.
Hence, Lemma~\ref{spind:linebound} gives \(\sum_{\rho'\in\mathcal S(\rho)}m_{\rho'}^2\le|\mathcal S(\rho)|\),
where \(m_{\rho'}\) is the multiplicity of \(\rho'\). Since each \(m_{\rho'}\ge1\), all are \(1\).
\end{proof}

Let \(A\) be a finite group fixing \(H\) and its ordered lines \(L,L'\) by field operations. Suppose that \(\widehat\rho\) extends \(\rho\) to \(O(W)\rtimes A\) and extend \(\gamma\) by \(1_A\). Inflate the product \(\widehat\eta=\gamma\otimes\widehat\rho\) to \(P_A=P_L\rtimes A\). Put \(G_A=G\rtimes A\) and \(\widehat{\mathcal I}_\rho=\operatorname{Ind}_{P_A}^{G_A}\widehat\eta\). Since \(G_A=GP_A\), \citeby[Problem~5.6]{IsaacsCT} gives \(\widehat{\mathcal I}_\rho|_G\simeq\mathcal I_\rho\). If \(A\) fixes a successor \(\rho'\), its isotypic space \(V_{\rho'}\) affords an extension \(\widehat\rho'\) by Proposition~\ref{spind:onehook}.

Suppose that \(b\) is a mixed operation fixing \(\rho,\rho',P_L\), with \(\widehat\eta^b=\widehat\eta\lambda\), with \(\lambda\) linear on \(A\). Via \(P_A/P_L\simeq G_A/G\), induction gives \(\widehat{\mathcal I}_\rho^b\simeq\widehat{\mathcal I}_\rho\otimes\lambda\). \(e_{\rho'}\) is fixed by \(b\), so \((\widehat\rho')^b=\widehat\rho'\lambda\). Thus, each line induction \(U_\gamma\) gives the twist \(\lambda\), including \(\lambda\ne1\). If a field lift \(a\) satisfies \(a^f=v\in G\), take the finite group \(\langle G,a\rangle\) with that relation. Given a cover \(\pi_A:\widehat G_A\to\langle G,a\rangle\), we have that the kernel \(\ker\pi_A\) must act trivially.

\subsectionanchor{spind:mixed}

Let \(q=\ell^f\) be odd and \(V\) a quadratic space of dimension \(2n\) and positive semisimple rank. Put \(B=O(V)\), \(K=\mathrm{SO}(V)=\ker\Delta\), and \(J=\Omega(V)=\ker(\nu|_K)\), where \(\Delta\) is the determinant and \(\nu\) the quadratic spinor norm. Characters of \(J\) are inflated along \(\pi:X=\operatorname{Spin}(V)\to J\) when working on \(X\).

\begin{lemma}[The doubled-partition flag]\label{spind:folded-multiplicity}
Let \(V=H^b\perp W\), with \(H^b\) split, \(b=2|\lambda|>0\), and let \(t=(-I_{2b},t_0)\) be rational semisimple in the dual group, with \(-1\) absent from the spectrum of \(t_0\). Put \(B_-=O(H^b)\), \(B_0=O(W)\), and let \(h\in\mathcal E(B_0,t_0)\) have a nondegenerate symbol at \(+1\). Let \(d_\lambda\) be the unipotent character of \(B_-\) with equal rows \((\lambda,\lambda)\), and \(\rho\in\Irr(B)\) the ordered parent of \(d_\lambda,h\) in the modified parametrization. Let \(P\) stabilize a maximal singular \(b\)-space \(L_b\le H^b\). For \(\tau\vdash b\), set
\(F_\tau(u)=\operatorname{Ind}_P^B(((\eta_q\circ\det)U_\tau)\boxtimes u)\),
with inflation from \(\mathrm{GL}_b(q)\times B_0\), where \(\eta_q\) is quadratic and \(U_\tau\) is the unipotent character labelled \(\tau\).
Then \(\chi_B=\rho|_J\) is irreducible and
\(\langle F_\tau(h)|_J,\chi_B\rangle_J=[s_\tau]s_\lambda^2\), where \(s_\mu\) is the Schur function of a partition \(\mu\).
For \(\tau=2\lambda\) this multiplicity is \(1\). If an ordinary \(\widehat B\)-module \(Y\), with \(\widehat B\ge B\) normalizing \(J\), restricts to \(F_{2\lambda}(h)\) on \(B\), its \(\chi_B\)-space extends \(\chi_B\) to \(\widehat B_{\chi_B}\) and inherits the mixed quotient twists of \(Y\) that are trivial on \(J\). If \(t^2=1\), then \(\chi_B\) is rational-valued and invariant under semilinear similarities.
\end{lemma}
\begin{proof}
The opposite order at \(+1\) replaces \(h\) by \(h\Delta_0\), where \(\Delta_0=\det_W\).
Since \(U_\tau\) occurs in split Borel induction for \(\mathrm{GL}_b(q)\), the constituents of \(F_\tau(u)\) occur in \(U_{\eta_q}^b u\) for irreducible \(u\). Under \(U_{\eta_q}\), only the symbol at \(-1\) can change \citebyparen[(6.11), (6.14), Theorem~8.12]{SpinPan}. Thus, among the \(t_0\)-series characters \(u\), only \(h\) and \(h\Delta_0\) can yield \(\rho\).

Choose a rational dual torus \(T\ni t_0\) with \(c=\langle R^{B_0}_{T,t_0},h\rangle_{B_0}\ne0\). The series of \(h\) ensures such a \(T\). \(R^{B_0}_{T,t_0}\Delta_0=R^{B_0}_{T,t_0}\), since \(R^{B_0}_{T,t_0}\) is induced from \(\operatorname{SO}(W)\) \citebyparen[(3.4)]{SpinPan}. Thus, \(h\Delta_0\) has coefficient \(c\). Since \(\Delta|_P\) is inflated from \(\Delta_0\), we deduce that \(F_\tau(h\Delta_0)=F_\tau(h)\Delta\). Therefore, expanding \(R^{B_0}_{T,t_0}\) yields \(\langle F_\tau(R^{B_0}_{T,t_0}),\rho\rangle_B=c\,\langle F_\tau(h),\rho+\rho\Delta\rangle_B\).
Given \(w\in\mathfrak S_b\), we let \(T_w\) have type \(w\) in \(\mathrm{GL}_b(q)\). By \citeby[\S3.1]{SpinPan}, the torus expansion of \(U_\tau\) has coefficients \(\chi^\tau(w)/b!\), with Specht character \(\chi^\tau\). Since \(\eta_q\circ\det\) corresponds to the dual Levi scalar \(-I_b\), we deduce that the coefficients of \(R^B_{T_w\times T,t}\) in the expansion of \(F_\tau(R^{B_0}_{T,t_0})\) are \(\chi^\tau(w)/b!\). The induction stages are \(T_w\times T\), the connected Levi, and \(K\), with ordinary induction \(K\le B\) at the end \citebyparen[(3.4)]{SpinPan}. The centralizer of \(t\) has factors \(B_-\) and the centralizer of \(t_0\). Thus, the pairing \citeby[(1.3)]{SpinPan} gives \(\langle R^B_{T_w\times T,t},\rho\rangle_B=c\,\langle R^{B_-}_{T_w,1},d_\lambda\rangle_{B_-}\). For the residual character \(h\Delta_0\), the pairing with \(R^{B_0}_{T,t_0}\) is also \(c\). Adding \(H^b\) raises both rational ranks by \(b\), so their signs cancel.

In \(B_-\), the torus expansion is induction of \(U_\tau\) from the stabilizer \(P_b\) of \(L_b\). Since \(P_b\le\operatorname{SO}(H^b)\), we consider \(d_\lambda|_{\operatorname{SO}(H^b)}\), which has two constituents of label \((\lambda,\lambda)\). Let \(\omega_{\lambda,\lambda}\) be the \(W(B_b)\)-character of label \((\lambda,\lambda)\). The two Weyl characters in \(\omega_{\lambda,\lambda}|_{W(D_b)}\) correspond to the two constituents of \(d_\lambda|_{\operatorname{SO}(H^b)}\). Thus, by \citeby[Theorem~3.2.7]{GeckMalle}, the coefficient is \(\langle\omega_{\lambda,\lambda}|_{\mathfrak S_b},\chi^\tau\rangle\). The source subgroup in \(W(B_b)\) contains the signs \(C_2^b\). Hence, \citeby[Problem~5.2]{IsaacsCT} gives \(\omega_{\lambda,\lambda}|_{\mathfrak S_b}=\operatorname{Ind}_{\mathfrak S_{b/2}\times\mathfrak S_{b/2}}^{\mathfrak S_b}(\chi^\lambda\boxtimes\chi^\lambda)\), with Frobenius characteristic \(s_\lambda^2\) for the Schur function \(s_\lambda\). For \(b=2\), the two factors of \(W(D_2)\) have rank \(1\).

Cancelling \(c\) gives \(\langle F_\tau(h),\rho+\rho\Delta\rangle_B=[s_\tau]s_\lambda^2\). With the row orders of (6.14), \(F_\tau(h)\) has the positive order of \(h\). Under \(h\mapsto h\Delta_0\), the positive rows exchange. Given \(\alpha\in\Irr(B/J)\) with \(\alpha|_K=\nu\), \(\rho\alpha\) lies over \(-t\). If \(t\) and \(-t\) are rationally conjugate, \(\rho\alpha\) has the degenerate symbol at \(+1\). Since the symbol of \(F_\tau(h)\) at \(+1\) is nondegenerate, \(\langle F_\tau(h),\rho\alpha\rangle_B=0\) also when \(H^b\) and the \(+1\) space are isometric \citebyparen[Corollaries~8.13--8.14]{SpinPan}. The symbol at \(+1\) also gives \(\rho\Delta\ne\rho\). Thus, by the quotient twist formula, \(\chi_B=\rho|_J\in\Irr(J)\). By \citeby[Lemma~5.2]{IsaacsCT},
\phantomsection\label{eq:orthogonal-folded-multiplicity}
\(\langle F_\tau(h)|_J,\chi_B\rangle_J =\sum_{\alpha\in\Irr(B/J)} \langle F_\tau(h),\rho\alpha\rangle_B =[s_\tau]s_\lambda^2 .\)

Suppose now that \(t^2=1\).
In the modified parametrization of \citeby[Theorem~8.12]{SpinPan},
write \((L_-,L_+)\) for the symbols of \(\rho\).
By \citeby[Corollaries~8.3 and 8.13]{SpinPan}, the labels of \(\rho^m\)
and \(\rho\Delta\) are \((L_-^{\rm t},L_+)\) and
\((L_-^{\rm t},L_+^{\rm t})\), with \(m\) of nonsquare multiplier.
Thus, \(L^{\rm t}\) has the rows of \(L\) exchanged, and \(L=L^{\rm t}\)
means that \(L\) is degenerate. If \(g\in B\), then \(\rho^{gm}=\rho^m\).

Exactly one of \(L_-,L_+\) is degenerate, and the restriction \(\chi_B\) is already irreducible. The \hyperref[lem:detfiber]{cyclic-quotient formulas} give \(\xi=\rho|_K\in\Irr(K)\), invariant under \(B\), with \(\xi|_J=\chi_B\) and \(\Irr(K\mid\chi_B)=\{\xi,\xi\nu\}\). The stated action of \(m\) gives \(\rho^m\in\{\rho,\rho\Delta\}\), hence \(\xi^m=\xi\). Thus \(\chi_B\) is invariant under \(B,m\) and scalars, which generate \(\mathrm{GO}(V)\). By \cite[Theorem~A(i),(ii)]{SpinSFT}, \(\xi\) is rational-valued and \(\xi^{F_\ell}=\xi\). The same properties hold for \(\chi_B\), proving its invariance under semilinear similarities.

If \(\tau=2\lambda=(2\lambda_i)_i\), we have that the weight-\(2\lambda\) space in the tensor square is \(L_\lambda\otimes L_\lambda\), where \(L_\lambda\) is the highest weight line for \(\lambda\). Hence, we find \([s_{2\lambda}]s_\lambda^2=1\). If a flag module \(Y\) for \(\widehat B\) has character \(F_{2\lambda}(h)\) on \(B\), its isotypic summand \(Y_{\chi_B}\) affords an extension to \(\widehat B_{\chi_B}\). For a mixed stabilizer \(a\) of \(\chi_B\), with \(\kappa|_J=1\), restrict an intertwiner \(Y^a\simeq Y\otimes\kappa\) to this isotypic summand to obtain \((Y_{\chi_B})^a\simeq Y_{\chi_B}\otimes\kappa|_{\widehat B_{\chi_B}}\).
\end{proof}


\subsectionanchor{spind:rational-stabilizers}
Let \(q=p^f\) be odd, \(\eta_q\) the quadratic character of \(\F_q^\times\), and \(J=\Omega(V)\), \(K=\operatorname{SO}(V)\) as in Section~\ref{spind:mixed}. Semilinear similarities of \(V\) act on \(J\), also in rank \(4\).
\hypertarget{work-D719}{}
Suppose that a noncentral rational involution \(t\) has split negative space \(H^b\), with \(b=2|\lambda|\), and positive space \(W\ne0\). Let \(H_+\in\Irr(K_0)\), \(K_0=\operatorname{SO}(W)\), be nondegenerate unipotent, and choose \(h\in\Irr(\mathrm O(W))\) above \(H_+\). Compare Pan's parent \(\rho\in\Irr(\mathrm O(V))\) with its regular lift on \(H=\operatorname{GSO}(V)\).
\hypertarget{work-D720}{}
The source on \(\mathrm{GL}_b(q)\times\operatorname{GSO}(W)\) is \((\eta_q\circ\det)\boxtimes\widetilde H_+\). A nontrivial multiplier twist changes the series of \(\widetilde H_+\), so \(\widetilde H_+|_{K_0}=H_+\). For \(\widetilde t=z\,\mathrm{vol}(H^b)\), with \(z\) central, let \(\widetilde\rho_\pm\in\Irr(H)\) have connected labels \((D_\lambda^\pm,H_+)\), where \(d_\lambda|_{\operatorname{SO}(H^b)}=D_\lambda^++D_\lambda^-\). The map \(H^*\to K^*\) has connected central kernel. Both components of \(C_{K^*}(t)\) preserve the two eigenspaces, even at equal ranks; the nonidentity component has determinant \(-1\) on each. Its lift sends \(\widetilde t\) to \(-\widetilde t\), fixes \(H_+\), and exchanges \(D_\lambda^\pm\). Thus the \(H/K\)-twists in this series are precisely \(\widetilde\rho_\pm\), with common irreducible restriction \(\xi_H\) to \(K\).

Let \(F_\tau^H\) be induction from \(((\eta_q\circ\det)U_\tau)\boxtimes\widetilde H_+\). A reflection on \(W\) fixes \(L_b\), so its \(K\)-, \(H\)- and \(\mathrm O(V)\)-orbits coincide. The restricted sources coincide as well, giving \(F_\tau^H|_K=F_\tau(h)|_K\). Jordan decomposition intertwines rational parabolic induction \citebyparen[\S4.7]{GeckMalle}; since \(H_+\) is irreducible, reciprocity and the preceding Siegel flag calculation give \(\langle F_\tau(h)|_K,\xi_H\rangle_K=[s_\tau]s_\lambda^2\).

\hypertarget{work-D721}{}
The coefficient at \(\tau=2\lambda\) is \(1\); choose a constituent \(\rho'\) of \(F_{2\lambda}(h)\) above \(\xi_H\). Each \(U_{\eta_q}\)-step preserves the positive symbol and starts at negative rank \(0\), so the negative label \(d'\) is principal-series. Nondegeneracy at \(+1\) gives \(\rho'|_K=\xi_H\), with parents \(\rho',\rho'\Delta\). If \((\mu,\omega)\) is the Weyl bipartition of \(d'\), the \(W(D_b)\)-calculation in Section~\ref{sec:D} and \citeby[\S\S2.1, 3.3]{SpinPan} identifies the same coefficient with \([s_\tau]s_\mu s_\omega\). Hence \(s_\mu s_\omega=s_\lambda^2\).

The dominance extremes \(\mu+\omega\) and \((\mu'+\omega')'\) imply \(\mu_i+\omega_i=2\lambda_i\) and equality of the multisets \(\{\mu_i,\omega_i\}_{>0}\) and twice \(\{\lambda_i\}_{>0}\). With zero padding, \(\sum_i(\mu_i-\omega_i)^2=2\sum_i(\mu_i^2+\omega_i^2)-\sum_i(2\lambda_i)^2=0\), so \(\mu=\omega=\lambda\). A reflection exchanges \(D_\lambda^\pm\), making \(d'=d_\lambda\) their unique orthogonal parent. The two positive orders give \(\rho,\rho\Delta\); therefore \(\xi_H=\rho|_K\) and \(\xi_H|_J=\chi_B\).

\hypertarget{work-D722}{}
Let \(Y\) have linear label \((\eta_q\circ\det)U_{2\lambda}\) on the semilinear group. Let \(k_\sigma\) be the field twist on the \(W\)-source, inflated to \(Y\). Since \(b\) is even, \((\eta_q\circ\det)(zI_b)=\eta_q(z)^b=1\) for \(z\in\F_q^\times\). \(U_{2\lambda}\) has a rational field extension. Hence, \(Y^\sigma=Yk_\sigma\) on the semilinear flag overgroup. Thus, \(\chi_B\) has multiplicity \(1\) by the \hyperref[eq:orthogonal-folded-multiplicity]{folded multiplicity formula}. Thus, \(\widehat\chi_B\) has \(\widehat\chi_B^\sigma=\widehat\chi_B k_\sigma\) on the stabilizer of \(\chi_B\). The residual involution has twist \(k_\sigma\) if precisely one of \(L_+,L_-\) has equal rows.

\hypertarget{work-D708}{}\hypertarget{work-D709}{}

Let \(V_+,V_-\) be isometric sign spaces of rank \(a\) with equal unordered symbols. Assume \(V=V_+\perp V_-\). Thus, \(V_+\perp V_-\) is split. Let \(\ell\) be an odd prime distinct from \(p\), put \(d=\operatorname{ord}_\ell(q)\) and \(e=d/\gcd(d,2)\), and set \(\tau=1\) if \(d\) is odd and \(\tau=-1\) otherwise. The common rank \(r\) is the core rank for \(\tau=1\) and the cocore rank for \(\tau=-1\). Thus, the common weight is \(u=(a-r)/e\).

We consider cores of rank \(r\) and quotients of weight \(u\) in the normalizer with factor \(\mathfrak S_{2u}\), before choosing a Sylow \(\ell\)-subgroup. If \(u>0\), we require \(2r<e\) or \(2r=e\) with \(\tau=-1\), together with \(\pi\in\Irr_{\ell'}(C_{2e}\wr\mathfrak S_u)\) and \(\ell\nmid\binom{2u}{u}\). Indeed, the doubled residue of rank \(2r\) must have order prime to \(\ell\), and the two sets of \(u\) blocks give the index \(\binom{2u}{u}\). If \(\overline Q=1\), we choose \(\chi\mapsto\chi\).

The torus weight is \(1\) on \(u\) blocks and quadratic on the other \(u\). The orientation is stable under \(\nu\). Since \(\nu\) swaps the weights, the partner of \(\pi\) is \(\pi\) times \(\nu\) on the one-colour complement. On \(\mathfrak S_u\), the permutation sign is given by \(\nu\). Keep the ordered cores of \(t\) on the residue \(U\). Thus, the signed inverse has \(\pi\) and its twist by \(\nu\), with the ordered cores of rank \(r\).

\hypertarget{work-D710}{}
Write \(B=\mathrm O(V)\) and \(B_Q=\mathrm N_B(\overline Q)\), where \(\overline Q\) is the image of \(Q\) on \(V\). Thus, the residue is \(U=V^{\overline Q}\). On \(U^\perp\), the coordinate kernels distinguish the \(2u\) blocks. By Lemma~\ref{spind:equal-two-colours}, in \(B_Q\), each cyclic factor comes from \(\overline Q\)-weight orbits paired by inversion. Hence, \(B_Q\) is the direct product of \(\mathrm O(U)\) and the torus wreath normalizer on \(U^\perp\). Since the odd-order lift of \(\overline Q\) is unique, \(B_Q\cap J\) is the image of \(\mathrm N_X(Q)\) on \(V\). By Frattini with characteristic \(Q\), \(B_Q/(B_Q\cap J)\simeq B/J\).

Suppose that the symbols on \(V_\pm\), or on the signs of \(U\ne0\), are principal-series on split spaces. Choose \(L\) over \(\F_p\) and \(\xi\in\Irr(\mathrm{GL}(L))\) as in Lemma~\ref{spind:isometric-principal-flag}; let \(F_0\) be the split field map. In Borel induction with weights \(1,\eta_q\), prime-field permutation representatives make every normalized double-coset kernel \(F_0\)-fixed. Thus, on the rational isotypic component \(V_\xi\otimes L_\xi\), the field operator is \(A\otimes1\). Dividing its character by \(\dim L_\xi\) gives a rational extension of \(\xi\), by the argument of Proposition~\ref{spind:marking-double-triples}.

Let \(P_L\) be the semilinear stabilizer of \(L\). Inflate the extended \(\xi\) across its radical and induce. Since \(F_0(L)=L\), restriction to \(\mathrm O(V)\) or \(\mathrm O(U)\) is one flag induction; its rational, \(F_0\)-stable constituent \(\rho_L\) has multiplicity \(1\) by Lemma~\ref{spind:isometric-principal-flag} and Proposition~\ref{spind:separated-field-triples}. Its isotypic space therefore gives a rational extension. For equal rows, let the independent multiplier act trivially on the Levi source. The stabilizer of \(L\) has every multiplier, so restriction still gives one induction. Here \(\rho_L\) is row-transposition invariant and scalar matrices act by \(\eta_q(z)^a=1\), since \(a\) is even.

On restriction to \(\mathrm{SL}(L)\), the same single Borel induction has supporting representatives in \(\mathrm{SL}(L)(\F_p)\); its normalized kernels are again \(F_0\)-fixed. Hence so are \(\xi_\pm\) and the determinant-square Levi characters \(\xi'_\pm\) restricting irreducibly to them. Their multiplicity \(1\) on the smaller flag fixes the corresponding spin-image constituents. All conjugates are fixed because \(F_0\) acts trivially on \(B/J\) and \(\mathrm O(U)/\Omega(U)\). For equal rows, a proper similarity of any multiplier fixes \(L\) pointwise, hence the branch above \(\xi\), both special orthogonal branches, and the determinant involution of \(\rho_L\).

Write \(W=V\) or \(W=U\ne0\), with \(W=W_+\perp W_-\) and \(W_+\simeq W_-\) of common rank \(j\). Thus, \(W\) is split of rank \(2j\), including for nonsplit \(W_\pm\). Choose the split pinning for \(F_0\) on \(W\). If the symbol on \(W\) is nondegenerate, its parent on \(\mathrm O(W)\) restricts irreducibly to \(\operatorname{SO}(W)\). Given \(g\in\operatorname{SO}(W)\) with \(\nu(g)=-1\), conjugation by \(g\) exchanges the two \(\Omega(W)\)-constituents. Since \(g\) acts diagonally on \(X_W=\operatorname{Spin}(W)\), both inflations to \(X_W\) lie in one inner-diagonal orbit \(\mathcal O\). By Proposition~\ref{spind:separated-field-triples}, the parent on \(\operatorname{SO}(W)\) is \(F_0\)-fixed, so \(F_0(\mathcal O)=\mathcal O\).

If \(f\) is even and \(j\ge2\), then \(q\ge9\) and \(X_W\) is universal in split type \(D_{2j}\), including \(D_4\). By \citeby[Theorem~A]{SpaethDII}, \(\mathcal O\) contains \(\chi\) fixed by \(F_0\). On \(X_W\), the diagonal outer group is \(H^1(F_q,Z(\mathbf X_W))\) for the algebraic spin group \(\mathbf X_W\). Both \(F_0\) and \(F_q\) fix the centre \(\mu_2\times\mu_2\) pointwise. Thus, every diagonal translate is \(F_0\)-fixed and \(\mathcal O\) is pointwise fixed. If \(j=1\), \(\Omega_4^+(q)=(\mathrm{SL}_2(q)\times\mathrm{SL}_2(q))/\langle(-I,-I)\rangle\). In Lemma~\ref{spind:equal-rank-one}, take Weil models at \(c\in\F_q^\times\). Since \(c^p/c=c^{p-1}\) is square, the models for \(c,c^p\) are equivalent by rescaling with \(\sqrt{c^p/c}\) on each parity space. Thus, \(F_0\) fixes the tensor constituents. The flag \(L\) gives the \(F_0\)-fixed constituents for equal rows. If \(f\) is odd, the field permutation centralizes \(\mathrm O(W)/\Omega(W)\), acting transitively. Thus, its order divides \(2\). Its order divides \(f\), so the permutation is trivial. If \(U=0\), the residual character is \(1\).

In the norm orientation, \(\rho,\rho_U\) are rational-valued by
Lemma~\ref{spind:involution-residual-rational}.
For odd \(f\), choose their unique real, rational extensions over
\(C_f\) by \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}.
For even \(f\), apply Lemma~\ref{spind:common-field-character}
with quartic partition \(\varnothing\).
If \(d\) is odd, an \(e\)-hook stays in one row and preserves
its length, so the full symbols and their cores have the same signed
defects. The lemma therefore gives extensions with the same
\(\lambda_\sigma\in\Irr(C_f)\).
If \(d\) is even, it gives \(\mathcal H_\ell\)-fixed extensions
on both sides, independently of the signed defects.
The lemma retains the actual field powers; an inner isometry correction
does not change \(\lambda_\sigma\).

On \(U\), tensor the extension of \(\rho_U\) with the active extension on \(b\) from Lemma~\ref{spind:equal-two-colours}. The active relation is \(b^f=v^{-1}\) with \(v\) the product of paired rotations. \(b\) acts by a scalar in \(\mu_{\operatorname{ord}_\ell(p)}\) and the active extension is \(\mathcal H_\ell\)-fixed. Thus, on \(b\), the local tensor extension has twist \(\lambda_\sigma\), also when \(\lambda_\sigma\ne1\) at odd \(d\). The action of \(b\) on \(U\) is \(F_0\). For the spin lift of \(v\), if \(x^{-1}F_q(x)=v\), then \(xF_0(x)^{-1}\) is \(F_q\)-fixed since \(F_0(v)=v\). Thus, on \(J\), the automorphisms \(b,F_0\) differ by an inner action, so \(b\) fixes the \(F_0\)-fixed global constituents. Locally, \(b\) has scalar active operator. On \(U\), it fixes the idempotents for \(\rho_U|_{\Omega(U)}\).

For a nondegenerate common symbol, the self-twist group is
\(\langle\nu\rangle\).
Specialize Proposition~\ref{spind:equal-global} to
\(c=j_\lambda=0\). Its normalized norm involution \(H\) has
\(T_\sigma H=g_\sigma^aHT_\sigma\), where
\(g_\sigma=\eta_q(a_\sigma)\) and
\(\sigma(\zeta_p)=\zeta_p^{a_\sigma}\).
Thus its two eigenspaces have permutation sign \(g_\sigma^a\).
On the active factor put
\(\widehat J_A=J_A/\sqrt{\kappa^u}\), with
\(\kappa=\tau\eta_q(-1)^e\).
Lemma~\ref{spind:isometric-active-square} gives its sign
\(g_\sigma^{eu}\).
If the residual core is nondegenerate, the same specialization of
Proposition~\ref{spind:equal-global} gives sign \(g_\sigma^r\)
on its normalized idempotent difference.
For a degenerate core, Lemma~\ref{spind:isometric-principal-flag}
gives rational constituents and even \(r\).
Choose \(\theta\) in their regular \(\Delta\)-orbit and take
\(\sum_{c\in\Delta}\nu(c)e_{\theta^c}\) as the residual
\(\nu\)-involution. It is rational and has sign \(1=g_\sigma^r\).
For \(U=0\), take the identity.
Since \(eu+r=a\), the tensor involution has sign
\(g_\sigma^{eu}g_\sigma^r=g_\sigma^a\).
Both isometric inertias are \(\ker\nu\); conjugation by an element
of \(B_Q\) with \(\nu=-1\) gives the second pair.
A nonsquare multiplier takes \(\langle\nu\rangle\) to
\(\langle\nu\det\rangle\).
Parents above a fixed constituent differ by \(B/J\)-twists and
have the same self-twist group, so such a multiplier cannot return
this orientation, even combined with a coefficient automorphism.

\hypertarget{work-D711}{}\hypertarget{work-D712}{}
Suppose that \(L_-=L_+\) is degenerate. These symbols and their nonempty \(U\)-cores have equal rows, so \(\rho,\rho_U\) are principal-series. The half-turn-fixed weight-\(u\) quotient has even \(u\); the maximal flags give extensions trivial on scalar matrices. On the active torus use \(\widehat\theta\) of Proposition~\ref{spind:marking-balanced-torus}, with equally many exponents \(1,-1\), so \(\widehat\theta(zI)=1\). Inducing from its inertia gives the two-colour parent, with twist \(\nu\) on the marked complement. This also applies when \(\ell\mid q-1\): then \(\widehat\theta^2=1\), so it is trivial on the odd-order subgroup \(T_{\rm odd}\). Proper similarities fix the determinant intertwiner, and the extension is over \(\mathbb Q(\zeta_{\ell-1})\), using the field root for \(b\).

Lemmas~\ref{spind:equal-two-colours} and~\ref{spind:equal-active-det} give commuting active involutions \(D_A,H_A\) for \(\det,\nu\), fixed by \(b,\mathcal H_\ell\). Tensor them with the signed differences \(D_U,H_U\). The local restriction has squared norm \(4\), with its four joint eigenspaces permuted transitively by \(B_Q/(B_Q\cap J)\), by Proposition~\ref{spind:isometric-four}. The flag on \(V\) likewise gives four global constituents fixed by \(b,\mathcal H_\ell\).

For a nonsquare multiplier \(m\), choose \(h\) in the torus normalizer proper on each factor, using diagonal lifts on split blocks and field norms otherwise. On either parent, \(hDh^{-1}=D\), while \(hHh^{-1}\) and \(DH\) implement \(\nu^h=\nu\det\) in a one-dimensional intertwining space. Both square to \(1\); adjusting the sign of \(D\) therefore matches the actions. The \(D,H\)-eigenvalue correspondence is then equivariant for isometries, \(h,b,\sigma\).

In both cases, multiplicity \(1\) gives stabilizer extensions \(\widehat\chi\) on \(V_\chi\), with \(\widehat\chi^\sigma=\widehat{\chi^\sigma}\lambda_\sigma\). Isometries transport these spaces; since \(\lambda_\sigma\) is inflated from the field quotient, an isometric correction of \(b\) leaves its value unchanged. For unequal rows, use a common section \(s\) over \((\F_q^\times)^2\) in the semilinear isometries, whose errors lie in \(\{I,-I\}\). Proposition~\ref{spind:isometric-parent-actions} matches the scalar at \(-I\) and the quadratic colours on \(Q\); for equal rows all scalars are \(1\). Lemma~\ref{red:common-central-section} therefore gives equal factor sets and correcting functions. The common section also matches centralizer scalars, and \(\ker(X\to\operatorname{SO}(V))\) acts trivially on both models.

\hypertarget{work-D713}{}\hypertarget{work-D714}{}

Suppose that \(t\) also has eigenvalues \(i,-i\); keep the partition at \(i\). For \(L_-=L_+\), the two core Gram determinants coincide. The \(i,-i\) residue of dimension \(2c_0\) has type \(\eta_q(-1)^{c_0}\) by \citeby[(7.17)]{FeitMS}, hence square Gram determinant. Thus \(\det B_U=z^2\) for a Gram matrix \(B_U\) on \(U\), with \(z\in\F_q^\times\). If \(\dim U=2m\) and \(x=A\varphi\) has multiplier \(\mu\), set \(E_U(x)=\det(A)z/(\mu^m\varphi(z))\). Taking determinants in \(A^TB_UA=\mu\varphi(B_U)\) gives \(E_U(x)^2=1\). Multiplication of semilinear similarities gives \(E_U(xy)=E_U(x)\varphi(E_U(y))=E_U(x)E_U(y)\). Hence \(E_U\) is a rational character, independent of the sign of \(z\), restricting to \(\det\) on \(\mathrm O(U)\) and to \(1\) on scalar similarities. Set \(E_U=1\) when \(U=0\).
Pull back \(E_U\) to the normalizer of \(\overline Q\) through its action on \(U=V^{\overline Q}\). Its twist transposes both cores, is trivial on scalar errors, and has mixed correction \(1\). With active orientation fixed, the ordered \(U\)-cores therefore recover the \(V\)-symbol; an absent or equal-row core is determinant-fixed.

\hypertarget{work-D715}{}\hypertarget{work-D716}{}
Suppose that \(L_-,L_+\) are distinguishable. Fix \(\rho_U\) and its semilinear extension \(\widehat\rho_U\). Thus, the cores of \(L_-,L_+\) take their row orders from \(\rho_U\). Row transposition of \(L_\pm\) transposes the core on \(U\) and half-turns the quotient. Thus, \(U\)-cores control the orders, with twist \(\nu\) on its one-colour complement. At \(i\), keep the partition and quotient. Thus, \(L_-,L_+\) and the partition at \(i\) follow by Proposition~\ref{spind:natural-fourth-parent}. Consequently, only the \(v_j\)-scalars vary with runner order. Given \(v_j\), the field roots lie in \(\mu_{\operatorname{ord}_\ell(p)}\) with powers given by Section~\ref{spind:unequal-comparison-section}. On \(Q\), the character is fixed. If one \(L_\pm\) alone has equal rows, take that \(L_\pm\) with the quadratic colour. For nonsquare \(m\), the quotient half-turn acts. If \(L_-,L_+\) both have equal rows, \(m\) fixes their quotients.

The twist by \(\det\) transposes both \(L_-,L_+\), the twist by \(\nu\) exchanges them, and multiplier \(m\) nonsquare transposes \(L_-\) alone. The label at \(i\) is fixed by both twists and \(m\). Thus, distinguishable \(L_-,L_+\) have self-twist group disjoint from \(\{\nu,\nu\det\}\), even if the cores coincide. If \(L_-,L_+\) are nondegenerate, a nonsquare multiplier \(m\) exchanges the orientations. If one of \(L_-,L_+\) alone is degenerate, the restriction has \(1\) branch. If both \(L_\pm\) are degenerate, there are \(2\) branches given by the eigenspaces of \(D\). Thus, the branches on \(B_Q\) match via the extended packet at \(U\) and the signed inverse. If one \(L_\pm\) is degenerate, the extension at \(U\) is given by Proposition~\ref{spind:mixed-original-all}.

\hypertarget{work-D717}{}
Let \(Y\) have rank \(4\), and consider characters trivial on \(Z_Y\). By \citeby[Lemma~7.42(i)]{FeitMS}, a rational lift \(t_Y\) with both signs has involution type \(I(1,3)\) or \(I(2,2)\), and type \(Q(1,2)\) if it also has eigenvalues \(i,-i\). In type \(I(2,2)\), the paired flag uses the \(D_4\) central node and rational rank-one complements at both signs. Put \(\mathbf R=\operatorname{Spin}(Y)\), \(R=\mathbf R^F\), and let \(\mathbf S_Y\) be the projected Sylow \(d\)-torus. If \(\ell\nmid|R|\), then \(\mathbf S_Y=1\) and use the identity correspondence on \(R\).

Suppose that \(\ell\mid |R|\). Write \(\epsilon_\pm\) for the sign-plane types and \(\kappa=\eta_q(-1)\). Thus, the plane factors have orders \(q-\epsilon_\pm\). The remaining factor is \(\mathrm{GL}_2(q)\) for \(\kappa=1\) and \(\mathrm{GU}_2(q)\) for \(\kappa=-1\), with \(p'\)-part \((q-\kappa)(q^2-1)\). The isogeny kernels and \(A(s_Y)\) have \(2\)-power orders. Hence, a character of \(\ell'\)-degree in the series has \(\ell\mid q-\tau\) for a unique \(\tau\in\{1,-1\}\). With \(A=v_\ell(q-\tau)\), we let \(k\) count planes of type \(\tau\). The fourth-root space has type \(+1\), so \(R\) has type \(\epsilon_+\epsilon_-\). Put \(m=4\) in positive type and \(m=3\) in negative type. Given \(s_Y\in R^*\), the image of \(t_Y\), the valuations are \(v_\ell(|R|)=mA+v_\ell(m!)\) and \(v_\ell(|C_{R^*}(s_Y)|)=(k+1+\delta_{\tau,\kappa})A\). Indeed, the split order has degrees \(2,4,4,6\), and in negative type one \(q^4-1\) becomes \(q^4+1\). If \(m=4\), \(k\in\{0,2\}\), whereas for \(m=3\) \(k=1\). Thus, the valuations coincide exactly when \(\tau=\kappa\), \(k=m-2\), and \(\ell\ge5\). Then, the connected labels \(1,\mathrm{St}\) have degrees \(1,q\), respectively.

Let \(Q_Y\) be the \(\ell\)-part of the marked torus for \(s_Y\). Thus, by Lemmas~\ref{spind:four-common-torus} and~\ref{spind:minus-four-orbits}, \(N_R(Q_Y)=N_{\mathbf R}(\mathbf S_Y)^F\) for each type of \(R\). In positive type, the mark of \(s_Y\) is from Lemma~\ref{spind:four-quartic-domain}. Thus, \(m_\mu\) in Proposition~\ref{spind:four-quartic-all} pairs \(1,\mathrm{St}\) by its sign, and \(J_I,m_I\) pair the orientations above \(l/4\) and its Weyl conjugates. Given \(R\) of negative type, the weight is \((-1,i,i,1)\), with the distinguished plane at coordinate \(4\). Thus, by Proposition~\ref{spind:minus-four-quartic-all}, the sign on \((23)\) pairs \(1,\mathrm{St}\), and the sign on \(v\) pairs the orientations. With either weight \(\omega\), \(\omega^{-1}\) is Weyl-conjugate to \(\omega\). Hence, all characters above the \(\omega\)-orbit are paired.

Pull back both projective models along the ambient semilinear Levi action \(\iota\), which fixes \(Z_Y=\langle z_0\rangle\). Their factor sets and mixed correcting functions pull back together, also for \(\sigma(i)=-i\); in negative type the operators retain the \(C_{2f}\)-relation. Lemma~\ref{spind:faithful-sign} gives scalar \(1\) at \(z_0\), as required by Proposition~\ref{spind:uniform-projected-middle}. Thus a lift \(m_0\) induces the same inner action \(m_0^2\) on both factors.
\subsectionanchor{spind:levitransfer}

Let \(X=\operatorname{Spin}^{\eta}_{2n}(q)\), with Witt type \(\eta\) and \(q\) odd. Fix an odd prime \(\ell\nmid q\), and write \(Z_X\) for the spin kernel. Suppose that \(\chi\in\mathcal E(X,s)\) satisfies \(Z_X\le\ker\chi\), with both signs in a lift \(t\) of \(s\) to \(\operatorname{SO}(V)\). By \citeby[Proposition~7.3, Step~1]{FeitMS}, we obtain the lifts \(t,-t\). The full centralizer lifts to \(\{g\in\operatorname{SO}(V):gtg^{-1}\in\{t,-t\}\}\). Thus, for rational \(s\), \(F^*(t)\in\{t,-t\}\).

Let \(V_u\) be the \(u\)-eigenspace of \(t\), and write \(V_\pm=V_{\pm1}\).
By \citeby[proof of Proposition~7.3, Step~1]{FeitMS}, the lifted torus
\(\widetilde{\mathbf Z}_s\) fixes \(V_+\perp V_-\).
If \(t\) and \(-t\) are conjugate in \(\mathrm{SO}(V)\), the torus
has equal scalars on \(V_u,V_{-u}\).
By Proposition~\ref{spind:uniform-fourth-power}, the fixed space \(Y\)
is \(V_+\perp V_-\) in the independent case, and
\(V_+\perp V_-\perp(V_i\oplus V_{-i})\) in the paired case, with \(i^2=-1\).
Since \(\mathbf L\) is proper, \(\dim Y<2n\).
If \(n\ge5\), take the natural semilinear action on \(Y\). In rank \(4\), it fixes \(Z_Y=\ker(\operatorname{Spin}(Y)\to\operatorname{SO}(Y))\). Thus, both forms of \(Y\) have the local weights in \hyperlink{work-D717}{\(Q(1,2)\)}.

For the projection \(\pi\) of Lemma~\ref{spind:fibre}, the fibre over \([\pi(s)]\) is \(\{[s],[ks]\}\), where \(k\) generates \(\ker\pi\). For independent blocks, Lemma~\ref{spind:sharp} gives \(s^\sharp=ks\) equivariantly. Thus, apply Proposition~\ref{spind:orbit-descent} on \(\{[s],[ks]\}\). If the blocks balance, \([s]=[ks]\). Thus, for \(L,I=\N_{\mathbf L}(\mathbf S)^F\), Proposition~\ref{spind:uniform-projected-middle} gives the tensor extensions above \([s]\). If \(F^*(t)=t\), apply Corollary~\ref{spind:separated-proper-levi} for both inductions. If \(F^*(t)=-t\), Theorem~\ref{spind:faithful-sector} gives it.


\subsectionanchor{spind:local-transfer}
Let \(\mathbf G\) be simply connected of natural type \(D_n\), \(n\ge5\), with Frobenius \(F\) of either Witt type over \(\F_q\). Write \(q=r^f\) with \(r\) odd, and fix an odd prime \(p\ne r\). Thus, for \(F\)-stable \(\mathbf A\), we put \(A=\mathbf A^F\) and \(A^*=(\mathbf A^*)^{F^*}\). Take semisimple \(s\in G^*\) with \(p\nmid[G^*:\Cen_{G^*}(s)]\). The order \(|s|\) may be divisible by \(p\). Thus, for \(P^*\in\Syl_p(G^*)\), we can conjugate \(s\) so that \(P^*\le\Cen_{G^*}(s)\). Write \([s]_{A^*}\) for its \(A^*\)-class.

Let \(Q^*\) be the characteristic abelian base of \(P^*\), with corresponding Sylow \(d\)-torus \(\mathbf S^*\) for \(d=\operatorname{ord}_p(q)\). In the block description, \(\mathbf K^*=\Cen_{\mathbf G^*}(Q^*)=\Cen_{\mathbf G^*}(\mathbf S^*)\), with \(Q^*\in\Syl_p(K^*)\) and \(Q^*\le\Z(K^*)\). The orthogonal factor of \(K^*\) has order prime to \(p\). Since \(\mathbf S^*\) is the \(d\)-part of \(\Z(\mathbf K^*)^\circ\), every normalizer of \(P^*\) normalizes \(\mathbf S^*\), also for nonabelian \(\mathbf K^*\). Let \(\mathbf S\) be the primal torus. Thus, \(D=\N_{\mathbf G}(\mathbf S)^F\) is local for all eligible \(s\).

Put \(\mathbf C_s^*=\Cen_{\mathbf G^*}(s)\), and let \(t_0\) be a lift of \(s\). If \(s\) is non-quasi-isolated, \citeby[Proposition~7.3, Step~1]{FeitMS} gives \(\mathbf Z_s\le\Z(\mathbf C_s^*)^\circ\) with \(\mathbf L^*=\Cen_{\mathbf G^*}(\mathbf Z_s)\). For a graph return \(\delta\), the corrected action fixes \(\mathbf Z_s\) pointwise. Two lifts of \(\delta\) differ by \(c\in\mathbf C_s^*\), so they agree on \(\Z(\mathbf C_s^*)^\circ\). For the quartic exception \(s\), see Proposition~\ref{spind:quartic-complete}.
\hypertarget{work-D523}{}Given \(m=\operatorname{lcm}(2,|t_0|)\), take \(j\in(\mathbb Z/m\mathbb Z)^\times\)
for the coefficient action on \(\mu_m\).
Since \(\langle s^j\rangle=\langle s\rangle\), the full dual centralizers coincide.
\(xt_0^j x^{-1}=-t_0^j\) if and only if \(xt_0x^{-1}=-t_0\),
by the odd inverse exponent modulo \(m\).
Thus, \(t_0,t_0^j\) give the same \(\mathbf Z_s\) and graph corrections.
Under conjugation by \(x\), we have \(\mathbf Z_{s^x}=(\mathbf Z_s)^x\).
Consequently, \(s\mapsto\mathbf Z_s\) is jointly equivariant.

Since \(\mathbf Z_s\) centralizes \(Q^*\), \(\mathbf Z_s\le\mathbf K^*\). Hence, \(\mathbf S^*\le\mathbf L^*\). Put \(\mathbf J^*=\Cen_{\mathbf K^*}(\mathbf Z_s)=\mathbf K^*\cap\mathbf L^*=\Cen_{\mathbf L^*}(\mathbf S^*)\). The full centralizer \(\mathbf C_s^*\) lies in \(\mathbf L^*\), so \(\Cen_{\mathbf K^*}(s)\le\mathbf J^*\). A rational maximal torus \(\mathbf T^*\) of \(\Cen_{\mathbf J^*}(s)^\circ\) contains \(s,\mathbf Z_s,\mathbf S^*\). Thus, duality on \(\mathbf T^*\) gives \(\mathbf S\le\mathbf L\), \(\mathbf K=\Cen_{\mathbf G}(\mathbf S)\), and \(\mathbf J=\mathbf K\cap\mathbf L=\Cen_{\mathbf L}(\mathbf S)\). Let \(Y_K,Y_L\) be the cocharacter subspaces for \(\mathbf K,\mathbf L\). Indeed, each root \(\alpha\) of \(\mathbf J\) has \(\alpha|_{Y_K}=\alpha|_{Y_L}=0\). Put \(I=\N_{\mathbf L}(\mathbf S)^F\). For signed Lusztig induction, write
\phantomsection\label{spind:signed-arrows}
\(\mathcal R_{G,L}:\mathcal E(L,s)\to\mathcal E(G,s)\) and \(\mathcal R_{K,J}:b=\mathcal E(J,s)\to B=\mathcal E(K,s)\).
Thus, \(\mathbf C_s^*\le\mathbf L^*\) and \(\Cen_{\mathbf K^*}(s)\le\mathbf J^*\) give bijections by \citeby[Theorem~3.3.22]{GeckMalle}, with multipliers \([G:L]_{r'}\) and \([K:J]_{r'}\). Since \(P^*\le L^*\) and \(Q^*\le J^*\), both multipliers are prime to \(p\). Thus, both maps restrict to \(p'\)-degree characters.

\hypertarget{work-D522}{}Let \(\mathcal B_L=\mathcal E(L,s)\) and \(\chi\in\mathcal E(G,s)\) have \(p'\)-degree. If \(\beta=\mathcal R_{G,L}^{-1}(\chi)\), \(\chi(1)=[G:L]_{r'}\beta(1)\), so \(p\nmid[G:L]\). Take \(P\in\Syl_p(G)\) and conjugate the marked pair \((\mathbf L,\mathcal B_L)\) so that \(P\le L\). By \citeby[(7.3)]{FeitMS}, precisely \(L\) stabilizes the marked pair.
Whenever \(P\le L'\), the transporter can be chosen in \(\N_G(P)\) by Sylow conjugacy in \(L'\) \citeby[Theorem~1.12]{IsaacsFGT}.
Hence, the orbit under \(\N_G(P)\) has stabilizer \(\N_L(P)\).
If a joint operation returns \(\chi\), its dual conjugator transports \(\mathbf Z_s\). By \citeby[Proposition~7.3, Step~2]{FeitMS}, take the conjugate pair \((\mathbf L',\mathcal B_{L'})\). Its Sylow correction lies in \(\N_G(P)\). Since \hyperref[spind:signed-arrows]{\(\mathcal R_{G,L}\)} is equivariant for the correction, \(\beta\) is fixed. Corrections differ by \(\N_L(P)\), whose inner conjugation fixes \(\beta\). Thus, the Levi action on \(\beta\) is well-defined.

\begin{lemma}[Inertia of a rational local series]\label{spind:orbit-inertia}
Let \(I_b\le I\) and \(D_B\le D\) stabilize \(b\) and \(B\), respectively. Suppose that \(\mathcal R_{K,J}(\gamma)=\alpha\). Then, \(D_B=KI_b,\allowbreak\; K\cap I_b=J,\allowbreak\; D_\alpha=KI_\gamma\), and \(K\cap I_\gamma=J\). In the given rational \(G^*\)-class, the \(K^*\)-classes in orbits of \(p'\)-size form one orbit under \(D^*=\N_{\mathbf G^*}(\mathbf S^*)^{F^*}\). In the chosen \(L^*\)-class, the \(J^*\)-classes in orbits of \(p'\)-size form one orbit under \(I^*=\N_{\mathbf L^*}(\mathbf S^*)^{F^*}\).
\end{lemma}
\begin{proof}
Suppose that \(x\in D^*\) fixes \([s]_{K^*}\). In \(K^*\), choose \(k\) with \(kx\in\Cen_{G^*}(s)\). Since \(\Cen_{G^*}(s)\le L^*\), \(kx\in L^*\cap D^*=I^*\), fixing \([s]_{J^*}\). Conversely, \(K^*\) and the \(I^*\)-stabilizer of \([s]_{J^*}\) fix \([s]_{K^*}\). Their intersection is \(J^*\). If \(l\in L^*\) and \(k\in K^*\) satisfy \(s^l=s^k\), the quotient centralizes \(s\) and lies in \(L^*\), so \(k\in J^*\).
By \citeby[Proposition~7.3, Step~2]{FeitMS}, the actions on \(b,B\) correspond to those on \([s]_{J^*},[s]_{K^*}\). Write \(W_{\mathbf A}(\mathbf S)\) for the stabilizer in \(W(\mathbf A)\) of the subspace of \(\mathbf S\). Thus, the inclusion \(W_{\mathbf L}(\mathbf S)/W(\mathbf J)\to W_{\mathbf G}(\mathbf S)/W(\mathbf K)\) is injective. Indeed, \(W(\mathbf L)\cap W(\mathbf K)=W(\mathbf J)\), since for central subspaces \(U_L,U_K\), the intersection fixes \(U_L+U_K\) pointwise. The inclusion is \(F\)-equivariant. By \citeby{LangFF}, connectedness of \(\mathbf J,\mathbf K\) gives rational representatives of the \(F\)-fixed cosets. Thus, \(D_B=KI_b\) and \(K\cap I_b=J\). Since \hyperref[spind:signed-arrows]{\(\mathcal R_{K,J}\)} is \(I_b\)-equivariant and injective, \(D_\alpha=KI_\gamma\) and \(K\cap I_\gamma=J\).

Given \(t\in K^*\), its class stabilizer in \(D^*\) is \(K^*\Cen_{D^*}(t)\).
Since the central Sylow subgroup \(Q^*\) of \(K^*\) lies in \(\Cen_{D^*}(t)\),
the orbit has \(p'\)-size exactly when \(t\) centralizes a Sylow \(p\)-subgroup
of \(D^*\). This criterion also holds for \(J^*\) and \(I^*\), since
\(Q^*\le J^*\) is central and Sylow there. By \citeby[Proposition~5.11]{SpinMa},
\(D^*\) controls \(G^*\)-fusion in \(K^*\). The same proposition applies
in \(\mathbf L^*\), where \(\mathbf S^*\) is still a Sylow \(d\)-torus,
so \(I^*\) controls \(L^*\)-fusion in \(J^*\). Both orbits through the classes of \(s\) have \(p'\)-size, since \(P^*\) centralizes
\(s\) and is Sylow in both \(D^*\) and \(I^*\).
\end{proof}

\begin{proposition}[Clifford induction over the two rational series]
\label{spind:clifford-transfer}
Consequently, we find a bijection \(\mathcal C_{D,I}\) from \(\Irr(I)\) above the \(I\)-orbit of \(b\) to \(\Irr(D)\) above the \(D\)-orbit of \(B\). Given \(\nu\longleftrightarrow\phi\), the degree ratio is
\phantomsection\label{spind:degree-ratio}
\(\frac{\phi(1)}{\nu(1)} =\frac{[D:I]}{[K:J]_r}.\)
Thus, \(\mathcal C_{D,I}\) restricts to the \(p'\)-degree subsets.
\end{proposition}
\begin{proof}
We fix a parabolic \(\mathbf P\) with Levi \(\mathbf L\) and radical \(\mathbf U\). On the roots of \(\mathbf K\), the cocharacter gives radical \(\mathbf V=\mathbf U\cap\mathbf K\) with Levi \(\mathbf J\). Since \(I_\gamma\le L\) normalizes \(\mathbf K\), it fixes \(\mathbf V\). With \(H_\gamma=(KI_\gamma)\times_{I_\gamma/J}I_\gamma\), we put \(N_0=K\times J\). With trivial field quotient, \(H_\gamma\) acts on \(\mathcal X_{\mathbf V}\) by \citeby[proof of Lemma~4.19, Step~2]{FeitMS}. More precisely, \((g,h)\) acts by \(x\mathbf V\mapsto (gh^{-1})(hxh^{-1})\mathbf V\). Thus, \((k,j)\in N_0\) acts by \(x\mathbf V\mapsto kxj^{-1}\mathbf V\). The alternating cohomology character \(\Xi\) of \(\mathcal X_{\mathbf V}\) has multiplicity \(\pm1\) at \(\vartheta=\alpha\boxtimes\gamma^\vee\) by \hyperref[spind:signed-arrows]{signed induction}. Thus, we choose \(\Xi\) with multiplicity \(+1\).

By Proposition~\ref{exc:bridge}, the virtual determinant of \(\Xi\)
gives an ordinary extension \(E\) of \(\vartheta\) to \(H_\gamma\).
For \(N_0\le H_1\le H_\gamma\), the same proposition gives \(E|_{H_1}\) from \(\Xi|_{H_1}\).
Let \(P_\gamma\) be associated with \(\gamma\) on \(I_\gamma\), on a space \(V_\gamma\). Thus, by Corollary~\ref{exc:projective}, \(E\) pairs it with \(P_\alpha\) for \(\alpha\) on \(KI_\gamma\), on a space \(V_\alpha\). The common factor is \(c_1\). An irreducible module \(T_1\) of factor \(c_1^{-1}\) is common to both quotients via \(KI_\gamma/K\simeq I_\gamma/J\) (Lemma~\ref{spind:orbit-inertia}).
Thus, \citeby[Theorem~6.11]{IsaacsCT} (Clifford correspondence)
induces \(P_\gamma\otimes T_1\) to \(I\) and \(P_\alpha\otimes T_1\) to \(D\),
giving the paired characters under \(\mathcal C_{D,I}\). A common cochain \(\zeta\) on the models is cancelled by \(\zeta^{-1}\) on \(T_1\).

Since \(K\cap I_\gamma=J\), the ratio of induction indices is \([D:I]/[K:J]\). The ratio of source degrees is \(\alpha(1)/\gamma(1)=[K:J]_{r'}\), since the common dimension \(\dim T_1\) cancels. Thus, \(\phi(1)/\nu(1)=[D:I]/[K:J]_r\) as in the \hyperref[spind:degree-ratio]{degree formula}. \(I^*\) contains \(P^*\), so \([D^*:I^*]\) is prime to \(p\). Since \(|K|=|K^*|\), \(|J|=|J^*|\) and the normalizer quotients have \(|D/K|=|D^*/K^*|\) and \(|I/J|=|I^*/J^*|\), \([D:I]=[D^*:I^*]\). Thus, \(p\nmid\phi(1)\) if and only if \(p\nmid\nu(1)\). If \(\mathbf J=\mathbf K\), then \(\mathbf V=1\) and ordinary Clifford correspondence gives \(\mathcal C_{D,I}\) on the orbit of \(b\).
\end{proof}

\subsectionanchor{spind:dual-transport}
We extend \(\mathcal C_{D,I}\) of Proposition~\ref{spind:clifford-transfer} to inertia groups in \(G\rtimes\Aut(G)_P\). Thus, a joint return \((z,\sigma)\) to a character \(\chi\) can have \(z\) moving its rational class.
\hypertarget{work-D684}{}Write \(q=r^f\) and \(F=\delta^eF_r^f\) with \(e\in\{0,1\}\) and diagram involution \(\delta\). Thus, we put \(D_0=\mathbf G_{\rm ad}^F\rtimes\langle\delta\rangle\) and \(\widetilde{\mathcal A}=D_0\rtimes\mathbb Z\), where \(1\in\mathbb Z\) acts by \(F_r\). By \citeby[Proposition~7.3, Step~4]{FeitMS}, the natural automorphism group for \(n\ge5\) is \(\mathcal A=\widetilde{\mathcal A}/\langle(\delta^e,f)\rangle\). Indeed, \((\delta^e,f)\) acts by \(F\), which centralizes \(D_0,F_r\). Thus, an action in \(\mathcal A\) lifts uniquely at degree \(j\) if \(j\bmod f\) is its field class. Over \(G\), lift through its action in \(\mathcal A\). In particular, the identity of \(\Aut(G)\) has degree-zero lift \(1\) on \(\mathbf G\).

Let \(\mathcal A_0\) be the ordinary stabilizer, with kernel \(B_1\) of the field degree modulo \(f\). Given \(b\in B_1\), its lift of degree \(0\) is \(K_b\). If \(\mathcal A_0/B_1\) has order \(m>1\), choose \(a\in\mathcal A_0\) of degree \(f/m\bmod f\) and lift it to \(\varphi\) of degree \(f/m\). Thus, by the lift identities of \citeby[Proposition~7.3, Step~4]{FeitMS},
\phantomsection\label{spind:actual-wrap}
\(\varphi^m=K_{a^m}F\) and \(\varphi K_b=K_{aba^{-1}}\varphi\).
If \(\mathcal A_0=B_1\), we set \(m=1,a=1,\varphi=F\). When \(\mathcal A_0\) stabilizes \(\mathbf K,\mathbf J\), restrict the lifts to both. Thus, \(\mathbf K\) has its action from \(\mathbf G\) even for elements trivial on \(K\).

Let \(z\) normalize \(\mathcal A_0,B_1,\mathbf S\), with \((z,\sigma)\) returning both rational series. Take \(Z\) of degree \(j_0\ge0\) above \(z\). Since \(\mathcal A_0/B_1\) comes from the abelian degree quotient, \(h_j=a^jza^{-j}z^{-1}\in B_1\). In the product of \citeby[Lemma~4.19]{FeitMS}, set \(Z_j=K_{h_j}Z\) for \(0\le j<m\). On geometric points \(Z_j=\varphi^j Z\varphi^{-j}\), by the action and degree. Thus, \(Z_j\) is a morphism by \(Z_j=K_{h_j}Z\). Set \(\sigma_0=K_{a^m}\). Thus, the adjacent maps are \(\varphi\) and the wrap map is \(\sigma_0^{-1}\varphi\). \(Z_j\varphi=\varphi Z_{j-1}\;(1\leq j<m)\) and \(Z\sigma_0^{-1}\varphi=\sigma_0^{-1}\varphi Z_{m-1}\).
Indeed, the wrap follows from \(\varphi^m=\sigma_0F\) and \(ZF=FZ\), including the diagram factor for \(e=1\). Write \(Z_\bullet=(Z_0,\ldots,Z_{m-1})\) on \(\mathbf G^m\). For the coordinate shift \(\tau\), conjugation by \(Z_\bullet\) gives \(D(zaz^{-1}a^{-1})\tau\), where \(D(c)_j=K_{a^jca^{-j}}\). Thus, the finite actions match under \(Z_\bullet\), including the relation at \(a^m\).

Suppose that \(B_1\) fixes \(\mathbf U\). Since \(z\) normalizes \(B_1\),
\(B_1\) also fixes \(Z\mathbf U\).
Via \(Z_\bullet\), the two étale sites are equivalent.
\(D(B_1),\tau\) fix \(\mathbf U^m,(Z\mathbf U)^m\)
and satisfy \(u\mathcal F=\mathcal F u\) for \(u\in D(B_1)\cup\{\tau\}\).
By Lemma~\ref{exc:e7-radical} and Section~\ref{exc:levi}, the \(e_s\)-parts agree.
Before projection, \(\Xi_m\) takes values in \(\mathbb Z\)
by \citeby[Proposition~3.3]{ExcDLTrace}.
Hence, \(\Xi_m^\sigma=\Xi_m\) and \(e_s\mapsto e_s^\sigma\).
Since \((z,\sigma)\) fixes \(\vartheta\), the normalized
\(\vartheta\)-part is also invariant.
By Proposition~\ref{exc:bridge}, \((E^\sharp)^{(z,\sigma)}\simeq E^\sharp\).

On \(H_\gamma\), compare \((\mathbf V)_j\) and \((\varphi^j\mathbf V)_j\)
for the product of \(\mathbf K\). For \(i\in I_\gamma\), conjugation on
the second tuple is \(\varphi^j\operatorname{Int}(i)\varphi^{-j}\) on
coordinate \(j\). On the first tuple, \(a^j i a^{-j}\in I_\gamma\)
fixes \(\mathbf V\). Thus, the \(K\times J\)-actions agree. By \citeby[proof of Lemma~4.19, Step~3]{FeitMS},
projection to coordinate \(0\) relates the second product to
\(\mathcal X_{\mathbf V}\) by purely inseparable maps.
For \(i\), equivariance follows from the representatives \(\varphi^j(x)\)
over the representative \(x\) at coordinate \(0\).
Consequently, on \(H_\gamma\), both constructions give the same
normalized \(\vartheta\)-part.
By Proposition~\ref{exc:bridge}, \(E^\sharp|_{H_\gamma}=E\) in Proposition~\ref{spind:clifford-transfer}.

Suppose that \(D\rtimes\Aut(G)_P\) stabilizes \(\mathbf S\). In its product with \(\HH\), we let \(V^\#\) stabilize \(\mathbf L,\mathcal E(L,s),b\) jointly. Then, the stabilizer of \(B\) is \(KV^\#\), with \(V^\#\cap D=I_b\). Indeed, if \((z,\sigma)\) fixes \([s]_{K^*}\), we choose a correction in \(K^*\) taking the powered element back to \(s\). Hence, \(\mathbf Z_s,\mathbf L^*\) are fixed by construction, and \(\mathbf J^*\) is fixed since \(\mathbf S^*\) is fixed. Take \(\mathbf T_s^*\) rational and maximally split in \(\Cen_{\mathbf J^*}(s)^\circ=\Cen_{\mathbf K^*}(s)^\circ\). Since \(\gcd(j,|s|)=1\), the connected centralizers at \(s^j,s\) coincide. Thus, rational torus conjugacy in \(\Cen_{\mathbf J^*}(s)^{\circ F^*}\) returns \(\mathbf T_s^*\). Its primal class returns up to \(K\)-conjugacy. The Weyl coset of \(\mathbf T_s^*\) lifts to \(K\) by \citeby[Proposition~7.3, Step~2]{FeitMS}. Hence, the correction belongs to \(V^\#\). Conversely, \(V^\#\) fixes \(B\) by \hyperref[spind:signed-arrows]{\(\mathcal R_{K,J}\)}. The stabilizer in \(G\) of \((\mathbf L,\mathcal E(L,s))\) is \(L\) by \citeby[(7.3)]{FeitMS}. Since \(D\cap L=I\), the additional stabilizer of \(b\) is \(I_b\). If the return exchanges \([s],[ks]\), it carries the marks of \([s],[ks]\) as in Section~\ref{spind:rational-stabilizers}.

\begin{proposition}[Passage from a matched Levi series]
\label{spind:relative-assembly}
Suppose that \(f_{L,I}\) pairs \(\beta\in\mathcal E(L,s)\) with \(\nu=f_{L,I}(\beta)\) over the \(I\)-orbit of \(b\). Assume that \(\beta,\nu\) have common central character \(\omega\). Assume mixed tensor-extension comparison on \(A_{\beta,\nu}\), their common stabilizer. Each return \((z,\sigma)\) has a correction in \(D\) then \(K\) to the chosen series. On \(\mathcal X_{\mathbf U},\mathcal X_{\mathbf V}\), the ordinary field-free groups fix \(\mathbf U,\mathbf V\), respectively. If a return exchanges \([s],[ks]\), take simultaneous corrections for \([s],[ks]\). Then, \(f_{G,D}=\mathcal C_{D,I}\circ f_{L,I}\circ\mathcal R_{G,L}^{-1}\) gives the mixed comparison on \(G,D\). The maps are {\rm \hyperref[spind:signed-arrows]{\(\mathcal R_{G,L}\)}} and \(\mathcal C_{D,I}\) of {\rm Proposition~\ref{spind:clifford-transfer}}.
\end{proposition}
\begin{proof}
With fixed \(P\in\Syl_p(G)\), in \(D\rtimes\Aut(G)_P\), let \(V_0\) be the ordinary stabilizer of \(\mathbf L,\mathcal E(L,s),b\). Thus, correction in \(D\) selects the eligible \(K\)-series by Lemma~\ref{spind:orbit-inertia}, and correction in \(K\) selects its class. In \(\nu|_J\), the constituents from \(b\) form one \(I_b\)-orbit by Clifford theory. Thus, for \(W=(V_0)_{\nu,\gamma}\), \((V_0)_\nu=I_bW\) and \((V_0)_\nu/I_b\simeq W/I_\gamma\). If the return is \((z,\sigma)\), correct first on \(b\) and then on \(\gamma\). Consequently, under \hyperref[spind:signed-arrows]{\(\mathcal R_{G,L}\)}, the character \(\chi\) has unique preimage \(\beta\) in \(\mathcal E(L,s)\).

Over \(W\), the \(\gamma\)-isotypic action is \(P_\gamma\otimes T_1\). The product for \(K,J\) pairs \(P_\gamma,P_\alpha\) with common correcting functions. Thus, on \(KW\), take \(P_\alpha\otimes T_1\) with the displayed multiplicity module \(T_1\). The intertwiners agree on \(T_1\), so its factors cancel on \(W/I_\gamma\). Induce to the inertia groups over \(I,D\). On a representative \(g\), the paired matrices have factor on \(W/I_\gamma\) in common. Since \(E^\sharp|_{H_\gamma}=E\), the restrictions are \(\nu,\phi\). If \(g\) changes by a source element \(h\), we choose the matrix at \(h\) as basis change. Thus, \(g\) is immaterial to the comparison.

On \(G,L\), the product compares \(\chi,\beta\). Thus, compose the comparisons for \((\chi,\beta),(\beta,\nu),(\nu,\phi)\) with one model at each of \(\beta,\nu\). If either model is multiplied by \(\zeta\), the adjacent cochains change by \(\zeta,\zeta^{-1}\). On pairs centralizing \(G\), the ambient action on \(\mathbf G\) is trivial. Thus, \(\beta,\nu\) give equal scalars there. Consequently, \(f_{G,D}\) satisfies the central comparison on \(G,D\).
Finally, for a \(p'\)-degree character \(\phi\) of \(D\) above \(B\), Clifford theory gives \(p\nmid[D:D_B]\). The analogous \(I\)-index for \(\nu\) is prime to \(p\). Thus, all eligible \(\nu,\phi\) above \(b,B\) follow by Lemma~\ref{spind:orbit-inertia} and Proposition~\ref{spind:clifford-transfer}. If \([s]\ne[ks]\), combine the corrected comparisons on \(\{[s],[ks]\}\).
\end{proof}


\subsectionanchor{spind:two-lift-orbits}
Take \(G,L,K,J,D,I\) and \(P\in\Syl_p(G)\) with \(P\le I\) from Section~\ref{spind:local-transfer}. Suppose that \(V_\pm\ne0\), and put \(Y_0=V^{\widetilde{\mathbf Z}_s}\) for the natural module \(V\). Given any nonzero pair \(\{\lambda,-\lambda\}\), choose one representative in \(\Lambda\). Thus, \(\mathbf A_0=\prod_{\lambda\in\Lambda}\mathrm{GL}(U_\lambda)\). Moreover, Frobenius permutes the pairs \(\{U_\lambda,U_{-\lambda}\}\), allowing \(F^*(U_\lambda)=U_{-\mu}\). On an independent scalar block, \(t|_{U_\lambda}=cI\) and \(t|_{U_{-\lambda}}=c^{-1}I\). If \(U_\lambda\) is balanced, its eigenvalues \(c,-c\) have multiplicity \(d_\lambda/2\), where \(d_\lambda=\dim U_\lambda\).

\begin{lemma}[Rational fibre of the factor projection]\label{spind:fibre}
For the proper Levi \(\mathbf L^*\) with factors from \(Y_0,\mathbf A_0\), the factor projection \(\pi\) has kernel \(\langle k\rangle\) of order \(2\). Its nonempty fibres are \(\{[s],[ks]\}\). If all \(U_\lambda\) are balanced, we find \([s]=[ks]\).
\end{lemma}
\begin{proof}
The matrices on \(U_\lambda,U_{-\lambda}\) are \(a_\lambda,a_\lambda^{-T}\). Thus, the lifted torus centralizer is \(\mathrm{SO}(Y_0)\times\mathbf A_0\). Put \(-1_A=(-I_{U_\lambda})_{\lambda\in\Lambda}\). Passage to the adjoint quotient gives
\[
\begin{split}
\pi:
 \bigl(\mathrm{SO}(Y_0)\times\mathbf A_0\bigr)/
       \langle(-1_{Y_0},-1_A)\rangle
 &\longrightarrow
 \mathrm{PSO}(Y_0)\times(\mathbf A_0/\langle-1_A\rangle),\\
 [(y,a)]&\longmapsto(\bar y,\bar a).
\end{split}
\]
Thus, \(\ker\pi=\{1,k\}\) with \(k=[(1,-1_A)]\) rational. A rational \([(y,a)]\) can have \(F^*(y,a)=(-y,-a)\).

Suppose \(h\) conjugates \(\pi(s_1)\) to \(\pi(s_2)\) over \(\F_q\). Take a lift \(g_0\) of \(h\), and a rational maximal torus \(\mathbf T\le\mathbf L^*\) containing \(s_1\). Thus, \(g_0^{-1}F^*(g_0)\in\langle k\rangle\le\mathbf T\). By \citeby[corollary to Theorem~1]{LangFF}, choose \(t\in\mathbf T\) with \(t^{-1}F^*(t)=(g_0^{-1}F^*(g_0))^{-1}\). Then, \(g=g_0t\) is rational and \(gs_1g^{-1}\in\{s_2,ks_2\}\). This gives the fibre \(\{[s_2],[ks_2]\}\).
If the blocks are balanced, write \(s=[(y,a)]\) and \(\mathcal N_a^-=\{u\in\mathbf A_0:uau^{-1}=-a\}\). Exchanging the two eigenspaces on each \(U_\lambda\) gives a point of \(\mathcal N_a^-\). The set \(\mathcal N_a^-\) is a torsor under \(\Cen_{\mathbf A_0}(a)\), a product of \(\mathrm{GL}\)-factors. Since \(F^*(a)=\pm a\) and \(F^*(-1_A)=-1_A\), this torsor is \(F^*\)-stable. By \citeby[Theorem~2]{LangFF}, take \(u\in(\mathcal N_a^-)^{F^*}\). Hence, \([(1,u)]\) conjugates \(s\) to \(ks\).
\end{proof}

\begin{lemma}[Transport of the relative sign]\label{spind:sharp}
Let \(t\in\mathrm{SO}_{2n}\) lift \(s\) geometrically. Thus, put \(Y=\ker(t^2-1)\), \(E=\operatorname{im}(t^2-1)\), and \(j_t=1_Y\perp(-1_E)\). Write \(s^\sharp\) for the image of \(j_tt\). Then, \(s\mapsto s^\sharp\) is an involution on rational \(s\). Let \(u\) be a composite of natural isometries \(g\), similarities \(h\), field operations \(F_r^i\), or permitted coefficient powers \(b\). \(u(s)=s_1\) if and only if \(u(s^\sharp)=s_1^\sharp\). For independent scalar blocks, \(s^\sharp=ks\) in {\rm Section~\ref{spind:levitransfer}}. \(s,s^\sharp\) have common full centralizer \(\mathbf C_s^*\) and Levi \(\mathbf L^*\).
\end{lemma}
\begin{proof}
By semisimplicity, the natural space is \(Y\perp E\) for the isometry \(t\). The eigenvalues on \(E\) are paired as \(u,u^{-1}\) with \(u\ne u^{-1}\). Thus, \(\dim E\) is even and \(j_t\in\mathrm{SO}_{2n}\). \(j_tt=tj_t\), \(j_{-t}=j_t\), and \((j_tt)^2=t^2\). Thus, either lift \(t,-t\) gives the projective map of square \(1\). If \(F^*(t)=\pm t\), the rational decomposition gives \(F^*(j_t)=j_t\). Hence, \(s^\sharp\) is rational. For semilinear similarities, \(Y,E\) are transported by the maps for \(u\). Given a coefficient operation on \(\mu_{2|t|}\), take exponent \(b\) with \(\gcd(b,2|t|)=1\). Thus, \(b\) is odd and \((u^b)^2=1\) exactly when \(u^2=1\). Hence, \(j_{t^b}=j_t=j_t^b\), giving \((s^b)^\sharp=(s^\sharp)^b\). The converse follows from \((s^\sharp)^\sharp=s\).
For geometric conjugation, the stabilizers give \(\Cen_{\mathbf G^*}(s)=\Cen_{\mathbf G^*}(s^\sharp)\), and \(\Cen_{G^*}(s)=\Cen_{G^*}(s^\sharp)\). For independent blocks, \(Y_0=Y\), so \(j_t\) acts by \(-1_A\) on all chosen spaces. Thus, \(s^\sharp=ks\) with \(k\) from Lemma~\ref{spind:fibre}. Their tori are \(\mathbf Z_s=\mathbf Z_{s^\sharp}\), the common connected centre.
\end{proof}

\begin{corollary}[Frobenius exchanges the sign spaces]
\label{spind:exchanged-discriminant}\leavevmode\hypertarget{work-D675}{}
Suppose that \(F^*(t)=-t\), both \(V_\pm\) are nonzero, and \(E\ne0\). Assume that no \(g\in\mathrm{SO}_{2n}\) conjugates \(t\) to \(-t\). The two rational lifts \(s,ks\) in {\rm Lemma~\ref{spind:fibre}} are conjugate exactly when \(V_+\) is split over \(\F_{q^2}\). If \(V_+\) is nonsplit,
\([s]_{G^*}\ne[ks]_{G^*}.\)
\end{corollary}
\begin{proof}
With \(k_0=\F_q\), we write \(k_2=\F_{q^2}\). Since \(F^*\) exchanges \(V_+,V_-\), both have even dimension \(m\). In \(Y(k_0)\), the coordinates are \(v,F^*(v)\) for \(v\in V_+(k_2)\). Thus, \(Y\) is the restriction of scalars of \(V_+(k_2)\), with form \(\operatorname{Tr}_{k_2/k_0}(B_2)\) for the form \(B_2\) on \(V_+\). An exchange \(T\) of the sign spaces satisfies \(T(cv)=c^q T(v)\) for \(c\in k_2\). Since \(B_2(v,w)\) is determined by the traces \(\operatorname{Tr}_{k_2/k_0}(cB_2(v,w))\), an isometric \(T\) satisfies \(B_2(Tv,Tw)=B_2(v,w)^q\).

With \(B_2=\operatorname{diag}(1,\ldots,1,b)\), write \(T=A\sigma\), where \(\sigma(x)=x^{(q)}\) on \(k_2^m\). Then, \(A^{\mathsf T}B_2A=B_2^{(q)}\) gives \(\det A=\pm b^{(q-1)/2}\). The matrix \(A=\operatorname{diag}(1,\ldots,1,b^{(q-1)/2})\) gives an exchange. By \citeby[Ch.~III, \S9.4, Proposition~6]{BourbakiAlgebraI}, \(\det_{k_0}(T)=(-1)^mN_{k_2/k_0}(\det A)=b^{(q^2-1)/2}\), since \(\det_{k_0}(\sigma)=(-1)^m\) and \(m\) is even. Since \(-1\) is square in \(k_2\), \(B_2\) is split exactly when \(\det_{k_0}(T)=1\).

Let \(g\) lift a projective conjugator \(s\mapsto ks\). Thus, \(g|_Y\) exchanges \(V_+,V_-\) and \(g|_E\) centralizes \(t|_E\), or \(g|_Y\) fixes both signs and \(g|_E\) acts by \(t|_E\mapsto-t|_E\). In the latter case, join \(g|_E\) to an exchange on \(Y\) and correct by a reflection in \(V_+\). This gives a proper conjugator \(t\mapsto-t\), contrary to hypothesis. Hence, \(g|_E\) centralizes \(t|_E\) and has determinant \(1\) by reciprocal pairing. Thus, \(\det(g|_Y)=1\). If \(F^*(g)=-g\), the defect on \(Y\) is \(-1_Y\). Since \(-1_Y\in\mathrm{SO}(V_+)\times\mathrm{SO}(V_-)\), Lang's theorem corrects the defect on \(Y\) in that connected \(F^*\)-stable group. Thus, the correction fixes \(V_\pm\) and has determinant \(1\). Conversely, a rational proper exchange on \(Y\) extends by \(1_E\) to a rational Levi element \(h\) with \(hsh^{-1}=ks\).
\end{proof}

Since \(V_\pm\ne0\), take \(\mathbf Z_s=\Z(\Cen_{\mathbf G^*}(s))^\circ\)
from \citeby[proof of Proposition~7.3, Step~1]{FeitMS}.
By \citeby[proof of Proposition~7.3, Step~2]{FeitMS}, a primal cocharacter
\(\lambda\in\mathfrak z_s\) defines \(\mathbf U\) with Levi \(\mathbf L\).
Each corrected field-free action \(a\) fixes \(\mathbf U\).
Thus, \(\mathbf U\cap\mathbf K\) is fixed with Levi \(\mathbf J\).
For field or mixed returns \((z,\sigma)\),
Section~\ref{spind:dual-transport} compares radicals on \(G,L\) and \(K,J\).

\begin{proposition}[Descent on a projected rational class]
\label{spind:orbit-descent}
For independent blocks, assume that \(f_{L,I}\) bijects the eligible characters of \(L,I\) over the fibre of \([\pi(s)]\). Assume matching central characters at \((\beta,\nu)\) and equivariance under \(A_\pi\), the joint stabilizer of \([\pi(s)]\). On the pair stabilizer \(A_{\beta,\nu}\), assume central mixed comparison. Put \(W=\N_G(\mathbf L)/L\). Thus, \(f_{L,I}\) extends over the \(W\)-orbit of \([\pi(s)]\). The induced map \(\bar f\) has the central mixed comparison on \(G,D\). For \(\nu=f_{L,I}(\beta)\), classes \(u,v\) may differ.
\end{proposition}
\begin{proof}
Set \(M_1=D\cap\N_G(\mathbf L)\). Since \(P\in\Syl_p(L)\), we have \(\N_G(\mathbf L)=L\N_{\N_G(\mathbf L)}(P)\) by \citeby[Lemma~1.13]{IsaacsFGT}. Since \(P\) determines its characteristic base and \(\mathbf S\), \(\N_{\N_G(\mathbf L)}(P)\le M_1\). Thus, \(W=M_1/I\simeq\N_G(\mathbf L)/L\), since \(L\cap D=I\). By \citeby[Proposition~7.3, Step~2]{FeitMS}, \(W\) acts on rational \(L\)-series by dual normalizer cosets. On \(\Irr(I)\), \(W\) acts through conjugation by \(M_1\).

Thus, put \(\mathcal C=W[s]_{L^*}\cup W[s^\sharp]_{L^*}\) by Lemma~\ref{spind:fibre}. Let \(\mathcal X_L,\mathcal X_I\) be the eligible characters on \(L,I\) above \(\mathcal C\). Since \(\mathbf C_s^*\le\mathbf L^*\) on each class, \(W\) acts freely on \(\mathcal C\) by \citeby[(7.3)]{FeitMS}. Given \(\nu\in\mathcal X_I\), the constituents of \(\nu|_J\) form one \(I\)-orbit, with class in \(\mathcal C\). Conversely, each class selects one eligible \(I\)-orbit by Lemma~\ref{spind:orbit-inertia}.
Given \(\beta\in\mathcal X_L\), set \(\chi=\mathcal R_{G,L}(\beta)\). The fibres on \(\mathcal X_L\) are the \(W\)-orbits. Indeed, \hyperref[spind:signed-arrows]{\(\mathcal R_{G,L}\)} is bijective on each class in \(\mathcal C\). If two classes fuse in \(G^*\), a rational conjugator takes \(\mathbf L^*\) to the Levi \(\mathbf L^*\) by Lemma~\ref{spind:sharp}. Thus, some \(w\in W\) conjugates the classes and fixes \(\chi\) after induction.
Given \(\nu\in\mathcal X_I\), we set \(\phi=\mathcal C_{D,I}(\nu)\) via Proposition~\ref{spind:clifford-transfer}. If the images of \(\nu_1,\nu_2\) are both \(\phi\), restriction to \(K\) gives one \(D\)-orbit. Hence, both \(L^*\)-classes lie in one \(G^*\)-class. Thus, a coset in \(W\) conjugates the two \(L^*\)-classes. Its representative \(m_1\in M_1\) transports the normalized extension \(E\) by conjugation and fixes \(\phi\). Thus, injectivity at the class of \(\nu_2\) gives \(\nu_1^{m_1}=\nu_2\). Conversely, \(M_1\)-conjugation fixes the image on \(D\). Hence, the fibres on \(\mathcal X_I\) are the \(W\)-orbits. Thus, equivariance at \([\pi(s)]\) gives a well-defined extension of \(f_{L,I}\) over \(W\) and a bijection \(\bar f:\mathcal X_L/W\to\mathcal X_I/W\).

For stabilizers, we set \(A=G\rtimes\Aut(G)_P\), \(A_D=D\rtimes\Aut(G)_P\), and \(V=\N_{A_D}(\mathbf L)\). By equivariance of \(f_{L,I}\) \(V_\beta=V_\nu\). Since \(W\) acts freely and \(I\) acts by inner automorphisms on \(L,I\), \(V_\beta\cap G=I\). \(A_\chi=GV_\beta\) and \((A_D)_\phi=DV_\nu\). Indeed, an outer return represented in \(\Aut(G)_P\) returns the ambient rational class of \(\chi\), or that of \(\phi|_K\) locally. Thus, \citeby[Proposition~7.3, Step~2]{FeitMS} gives return to \(\mathbf L\). Both Levis contain \(P\), so a correction in \(L\) puts the conjugator in \(\N_G(P)\), which normalizes \(\mathbf S\). Thus, the corrected element lies in \(V\). Its action on \(\beta\) or \(\nu\) stays in the \(W\)-orbit, so \(M_1\) gives the correction. For \((z,\sigma)\), Lemma~\ref{spind:sharp} gives equivariance of \(s\mapsto s^\sharp\). Thus, \(f_{L,I}\) gives one \(W\)-correction for both \(\beta,\nu\), and the ordinary quotient is \(V_\nu/I\).

Let \(u,v\) be the rational classes of \(\beta,\nu\), respectively. Thus, the paired extension at \(u\) compares \(\chi,\beta\). Locally, choose \(\gamma\) in \(\nu|_J\) above \(v\), with \(\alpha=\mathcal R_{K,J}(\gamma)\). Thus, for \(H=(V_\nu)_\gamma\), Clifford theory gives \(V_\nu=IH\), \(H\cap I=I_\gamma\) and \(H/I_\gamma\simeq V_\nu/I\). Given \((z,\sigma)\) in the mixed stabilizer, correct in \(I\) to return \(\gamma\) and leaves \(\beta,\nu\) fixed. Consequently, the paired extension at \(v\) compares \((\alpha,\gamma)\). By Section~\ref{spind:dual-transport}, its ordinary restriction is \(E\) for \(\nu\mapsto\phi\). Thus, take the common module \(T_1\) on \(H/I_\gamma\). Induction in Proposition~\ref{spind:relative-assembly} compares \(\nu,\phi\) on \(V_\nu/I\).

Compose the comparisons at \((\chi,\beta),(\beta,\nu),(\nu,\phi)\) with one model for each of \(\beta,\nu\). If a model changes by \(\zeta\), the adjacent cochains change by \(\zeta,\zeta^{-1}\). The centralizing scalars coincide for each \((\chi,\beta),(\beta,\nu),(\nu,\phi)\). Thus, \(\bar f\) gives the central mixed comparison on \(\mathcal X_L/W,\mathcal X_I/W\). The projectors on \(G,L\) are at \(u\), and those on \(K,J\) are at \(v\), also for \(u\ne v\).
\end{proof}

\subsectionanchor{spind:central-product-middle}

\begin{lemma}[The quotient shared by the Levi and its normalizer]
\label{spind:shared-quotient}
Given \(f_{L,I}\) of {\rm Proposition~\ref{spind:orbit-descent}}, suppose that \(\dim Y_0=2a\) with \(a\ge4\), and that \(Y_0^\perp\ne0\). Put \(\mathbf R=\operatorname{Spin}(Y_0)\). Thus, on the complement \(Y_0^\perp\), we let \(\mathbf H\le\operatorname{Spin}(Y_0^\perp)\) cover the oriented groups \(\prod_\lambda\mathrm{GL}(U_\lambda)\), including scalars. Write \(z_0\) for the natural spin involution in \(\mathbf R,\mathbf H\).
Thus, multiplication gives a central isogeny \(\pi_0:\mathbf R\times\mathbf H\to\mathbf L\) with kernel \(\langle(z_0,z_0)\rangle\). For Sylow \(d\)-tori \(\mathbf S_R,\mathbf S_H\), \(\mathbf S=\pi_0(\mathbf S_R\times\mathbf S_H)\). Given \(T\in\{R,H\}\), we put \(I_T=\N_{\mathbf T}(\mathbf S_T)^F\) and \(J_T=\Cen_{\mathbf T}(\mathbf S_T)^F\). Thus, we write \(B_0=\pi_0(R\times H)\), \(B_I=\pi_0(I_R\times I_H)\), and \(B_J=\pi_0(J_R\times J_H)\). Then, \(B_I=I\cap B_0\) and \(B_J=J\cap B_0\), with \(J/B_J\simeq I/B_I\simeq L/B_0\simeq C_2\) via inclusions.
\end{lemma}
\begin{proof}
With \(V_1=Y_0\), we put \(V_2=Y_0^\perp\). Thus, by \citeby[Theorem~24.56(b)]{MilneClifford}, \(\operatorname{Cl}^0(V_1)\) and \(\operatorname{Cl}^0(V_2)\) have \(xy=yx\) for \(x\in\operatorname{Cl}^0(V_1)\), \(y\in\operatorname{Cl}^0(V_2)\) in \(\operatorname{Cl}(V_1\perp V_2)\). On \(V_1,V_2\), the images give \(\mathrm{SO}(V_1)\) and the block group on \(V_2\). Thus, \(\ker\pi_0\) consists of pairs of kernel scalars \(1,z_0\) with product \(1\), so \(\ker\pi_0=\langle(z_0,z_0)\rangle\) for all blocks together. Since \(F\) fixes \(V_1\) and permutes the other weight pairs, \(\pi_0\) is rational and \(F(z_0,z_0)=(z_0,z_0)\).

The connected preimage \(\pi_0^{-1}(\mathbf S)^\circ\) is a \(d\)-torus by the cocharacter criterion. Thus, \(\mathbf S_R,\mathbf S_H\) are \(d\)-tori as well, so \(\pi_0(\mathbf S_R\times\mathbf S_H)=\mathbf S\) by dimension, with Sylow projections. Thus, \(\pi_0(r,h)\) normalizes \(\mathbf S\) exactly when \(r,h\) normalize \(\mathbf S_R,\mathbf S_H\). If \(\pi_0(r,h)\) centralizes \(\mathbf S\), then the commutator of \((r,h)\) with \(\mathbf S_R\times\mathbf S_H\) takes values in \(\ker\pi_0\). Since the torus is connected, \([(r,h),\mathbf S_R\times\mathbf S_H]=1\). The converse follows by \(\pi_0\), so \(B_I=I\cap B_0\) and \(B_J=J\cap B_0\).
The connecting map on \(L\) has kernel \(B_0\) and target \(H^1(F,\langle(z_0,z_0)\rangle)=C_2\). Take \(\mathbf T\) rational maximal containing \(\mathbf S\). Since \(\pi_0^{-1}(\mathbf T)\) is connected, Lang gives surjectivity on \(\mathbf T^F\). Thus, \(\mathbf T^F\le J\le I\le L\) gives the three quotient isomorphisms with \(C_2\).
\end{proof}

Take the determinant cover \(\mathbf B=\mathbf H\), allowing \(\mathbf B=\mathbf L\) for central \(c\) in its dual. For a Sylow \(d\)-torus \(\mathbf S_B\), put \(B=\mathbf B^F\), \(C_B=\Cen_{\mathbf B}(\mathbf S_B)^F\), and \(N_B=\N_{\mathbf B}(\mathbf S_B)^F\). In the independent case, the tuple \(t\) is scalar on each \(U_\lambda\), so its image \(c\) is central in \(\mathbf H^*=\mathbf A_0^*/\langle-1_A\rangle\). This \(c\) is rational even if \(F^*(t)=-t\) on the blocks.
If \(\mathbf B=\mathbf H\), the determinant covers are isomorphisms on \([\mathbf H,\mathbf H]\) onto the derived block groups. If \(\mathbf B=\mathbf L\le\mathbf G\), \(\mathbf G\) is simply connected. Thus, \([\mathbf B,\mathbf B]\) is simply connected, and \(\Z(\mathbf B^*)\) is dual to \(\mathbf B/[\mathbf B,\mathbf B]\). By \citeby[Proposition~23.2]{MalleTesterman}, \(B\to(\mathbf B/[\mathbf B,\mathbf B])^F\) is onto. Hence, \(c\) defines the character \(\alpha_c\) of \(B\). On each rational maximal torus \(\mathbf T\), the restriction \(\alpha_c|_{\mathbf T^F}\) is dual to \(c\). By \citeby[Proposition~2.5.21]{GeckMalle}, \(\mathcal E(B,c)=\alpha_c\mathcal E(B,1)\) and \(\mathcal E(C_B,c)=(\alpha_c|_{C_B})\mathcal E(C_B,1)\) since \(c\) lies in the dual Levi. Since \(c\) is central, its singleton class is \(N_B\)-fixed. Thus, distinct \(c\) give disjoint \(N_B\)-characters above the \(C_B\)-series.

Take \(f_1\) on \(\mathbf B_{\rm ad}\), via \(\pi_{\rm ad}:\mathbf B\to\mathbf B_{\rm ad}\). Thus, an orbit of \(F\) of length \(h\) gives a factor over \(q^h\). By Lemma~\ref{spind:uniform-toral-cover}, the block torus is \(\mathbf S_B\), with normalizer \(N_B\). The toral centre contributes \(1\). On each classical factor \(B_i\), take the adjoint pair \((\chi_i,\psi_i)\) by \citeby[\S8.1 and proof of Theorem~D]{RSST}. Their restrictions to \(B_i^{\rm der}\) and its torus normalizer \(N_i^{\rm der}\) are irreducible. Thus, both pullbacks to \(B,N_B\) are irreducible. If the Sylow torus \(\mathbf S_i\) of \(B_i\) is central, take the map \(\chi_i\mapsto\chi_i\).

Under \(\pi_{\rm ad}\), the unipotent series \(\mathcal E(C_B,1)\) corresponds to \(\mathcal E(C_{\rm ad},1)\) for the adjoint centralizer \(C_{\rm ad}\). Since \(\mathbf S_B\) is central in \(\Cen_{\mathbf B}(\mathbf S_B)\), every unipotent source \(\lambda\) of \(C_B\) is \(d\)-cuspidal. Under \(\pi_{\rm ad}\), both geometric quotients are \(W_B=\N_{\mathbf B}(\mathbf S_B)/\Cen_{\mathbf B}(\mathbf S_B)\). By Lang's theorem, we choose \(W_B^F\) at both levels. For central \(\mathbf T_0\), the finite normalizer and centralizer of \(\mathbf S_B\mathbf T_0\) are \(N_B,C_B\). Thus, \(\lambda\) has the adjoint stabilizer in \(W_B^F\). Take its adjoint extension \(\widehat\lambda\) and relative labels \(\eta_\lambda\). Clifford induction with \(\widehat\lambda\) and \(\eta_\lambda\) gives all characters above \(\lambda\) with matching degrees. Thus, the \(p'\)-degree characters over \(\mathcal E(C_B,1)\) are all covered.

The field powers \(F_r^j\), inverse transpose \(g\mapsto(g^{-1})^T\), and adjoint conjugations act on \(B_i\). If they permute a factor orbit \(\mathcal O\), we choose one pair \((\rho_i,\rho'_i)\) at \(B_i\) and transport it along \(\mathcal O\). By Proposition~\ref{spind:uniform-parent-descent}, tensor factors over \(\mathcal O\) give equal cocycle products for \(g\) and equal mixed functions at \(g\) and its inner powers \(g^m\).
Define the correspondence \(f_c\) for \(c\) by
\phantomsection\label{eq:spind-scalar-translate}
\(\alpha_c\chi_0\longleftrightarrow(\alpha_c|_{N_B})\psi_0\), with \(\psi_0=f_1(\chi_0)\).
Thus, the local series on \(C_B\) is \((\alpha_c|_{C_B})\mathcal E(C_B,1)\) for any scalar values of \(\alpha_c\). Any return fixing \(c\) also fixes \(\alpha_c\). By conjugacy of Sylow \(d\)-tori \(\mathbf S_B\), choose common outer representatives \(s_a\) with \(\mathbf S_B^{s_a}=\mathbf S_B\). Thus, set \(P_c(xs_a)=\alpha_c(x)\) for \(x\in B\). Under \(P_c(g)P_c(h)=\gamma(g,h)P_c(gh)\), its contribution is \(\gamma(a,b)=\alpha_c(s_as_bs_{ab}^{-1})^{-1}\). Since \(s_as_bs_{ab}^{-1}\in N_B\), this factor is common. If \((g,\sigma)\) returns the character, \(g(s_a)s_{a^g}^{-1}\in N_B\) for the transported coset \(a^g\). Both models evaluate \(\alpha_c\) on this correction. \(\sigma\) carries \(\alpha_c\) to \(\alpha_{c^\sigma}\). Thus, both mixed functions for \((g,\sigma)\) coincide, also for an inner power \(g^m\). On a centralizing element \(x\), both linear factors have value \(\alpha_c(x)\). Thus, \hyperref[eq:spind-scalar-translate]{\(f_c\)} gives the central mixed comparison.

If \(z_0\) has scalar \(1\), let \(A_0\) be the product of the blocks \(A_i\) of linear or unitary type. For \(\eta_i\) quadratic, put \(\eta=\prod_i(\eta_i\circ\det_i)\). Thus, \(H\) maps onto \(\ker\eta\). Indeed, on a rational block \(A_i\), the determinant-root cover has kernel \(\mu_2\) and includes the derived group of \(A_i\). By Lang's theorem, the image in \(A_i\) has index \(2\) also for unitary \(A_i\). Hence, the signs multiply to \(\eta\). Let \(N_A\) be the torus normalizer product. Take \(\mathbf T_A\) rational maximal containing the Sylow torus \(\mathbf S_A\). Thus, \(T_A\le N_A\). Since the inverse image of \(\mathbf T_A\) is connected, \(T_A\to H^1(F,\mu_2)\) is onto by Lang's theorem. Consequently, \(\eta\) is onto on \(N_A\).
The \(\eta\)-twist multiplies the natural scalar tuple \(\widetilde c\) by \(-1_A\). Similarly, on \(N_A\), the twist acts by \(\widetilde c\mapsto-\widetilde c\) in the dual centralizer. Thus, \(\widetilde c,-\widetilde c\) give distinct series on \(A_0\) and distinct orbits on \(N_A\). Thus, by Clifford theory, restriction to \(\ker\eta\) or \(N_A\cap\ker\eta\) is irreducible. If a return includes \(\eta\), both signs are \(\eta(s_a)\).

For a general central character, \hyperref[eq:spind-scalar-translate]{\(f_c\)} has \(\alpha_c\) on \(H\). The unipotent factors are trivial on \(z_0\), so both paired scalars are \(\alpha_c(z_0)\). If \(c\) lifts rationally to \(\mathbf A_0^*\), the determinant character product gives \(\alpha_c\). Hence, \(\alpha_c(z_0)=1\). Conversely, if \(\alpha_c(z_0)=1\), take a rational maximal torus \(\mathbf T_H\) of \(\mathbf H\) with image \(\mathbf T_A\). Then, \(\alpha_c|_{T_H}\) factors through the image in \(T_A\). Since \(T_A\) is abelian, extend the character to \(T_A\). Its dual element lifts \(c\) rationally. Thus, when \(F^*\) exchanges the two geometric lifts \(\widetilde c,-\widetilde c\), both paired scalars are \(-1\).


\subsection{Exchanged signs and quartic series}
\label{spind:quartic-series}

\begin{proposition}[The odd-rank quartic series]
\label{spind:quartic-complete}
Let \(X=\operatorname{Spin}_{2n}^{\epsilon}(q)\), with odd \(n\ge5\), \(\epsilon\in\{1,-1\}\), and \(q=r^f\) for an odd prime \(r\). Fix an odd prime \(p\ne r\) dividing \(|X|\). Let \(\widetilde s\in\mathrm{SO}_{2n}\) lift \(s\in(\mathbf X^*)^F\), with eigenvalues \(i,-i\) of multiplicity \(n\) and \(i^2=-1\). Thus, \(\mathcal E(X,s)\) is the exceptional case of {\rm \citeby[Proposition~7.3]{FeitMS}}. Take \(L,A,H\) from {\rm \citeby[Propositions~7.7 and~7.14]{FeitMS}} and put \(e=\operatorname{ord}_p(\epsilon q)\) and \(d=\operatorname{ord}_p(q)\).
The set \(\mathcal E(X,s)\) contains characters of \(p'\)-degree if and only if \(e\) is odd. Then, we choose \(\mathbf S\) as an ambient Sylow \(d\)-torus in \(\mathbf L\) dual to \(\Cen_{\mathbf X^*}(s)\), and put \(M=\N_{\mathbf X}(\mathbf S)^F\). Then, a bijection \(f_s\) pairs the \(p'\)-part of \(\mathcal E(X,s)\) with \(\mathcal X_M(s)\) of \(p'\)-degree over the eligible orbit of \(s\). Under \(f_s\), central characters match at \(\chi_\lambda,f_s(\chi_\lambda)\). On the natural overgroups, \(f_s\) gives mixed comparison for \(X,M\). The labels on \(X,L\) are both \(\lambda\vdash n\) for every \(m=n\bmod e\).
\end{proposition}

\hypertarget{work-D677}{}By \citeby[Proposition~7.7, Step~1 and Lemma~7.11]{FeitMS}, \(\Cen_{\mathbf X^*}(s)\) is the connected Levi \(\mathbf L^*\) with roots \(e_i-e_j\). Hence, the geometric class of \(s\) contains one rational class. Although \(F^*(\widetilde s)\) can equal \(-\widetilde s\), the series has the rational label \(s\) in \(\mathbf X^*\).
Write \(T_\epsilon=\F_q^\times\) if \(\epsilon=1\), and \(T_\epsilon=\mu_{q+1}\) if \(\epsilon=-1\). On \(T_\epsilon\), we write \(\eta\) for its quadratic character. The groups \(\mathrm{GL}_n^\epsilon(q)\) are \(\mathrm{GL}_n(q)\) and \(\mathrm{GU}_n(q)\), respectively. Thus, by \citeby[Proposition~7.7 and Lemma~7.11]{FeitMS},
\[
\begin{split}
 L&=\{(A,z)\in\mathrm{GL}_n^\epsilon(q)\times T_\epsilon:
                      \det A=z^2\},\\
 \beta_0(A,z)&=\eta(z),\;
 \beta_\lambda(A,z)=\eta(z)u_\lambda(A),\;
 \chi_\lambda=\varepsilon_{\mathbf X}\varepsilon_{\mathbf L}
                      R_{\mathbf L}^{\mathbf X}(\beta_\lambda).
\end{split}
\]
Given \(\lambda\vdash n\), the unipotent character is \(u_\lambda\). The rank signs are \(\varepsilon_{\mathbf X},\varepsilon_{\mathbf L}\). The character \(\beta_0\) is dual to \(s\in\Z(\mathbf L^*)\). Since the full centralizer is \(\mathbf L^*\), signed induction gives the bijection \(\beta_\lambda\mapsto\chi_\lambda\) onto \(\mathcal E(X,s)\) by \citeby[Theorem~3.3.22]{GeckMalle}. The map \(\pi_L:(A,z)\mapsto A\) has \(|\ker\pi_L|=[\mathrm{GL}_n^\epsilon(q):\operatorname{im}\pi_L]=2\). Thus, we find \(\chi_\lambda(1)/\beta_\lambda(1)=[X:L]_{r'}=\prod_{j=1}^{n-1}(q^j+\epsilon^j)\). If \(e\) is odd, \((\epsilon q)^j\not\equiv-1\bmod p\) for all \(j\), so the degree cut is \(p\nmid u_\lambda(1)\), including \(\lambda=(n)\). If \(e=2b\), odd \(n\) gives \(p\nmid q^n-\epsilon\). Thus, since \(p\mid|X|\), some \(q^{2j}-1\) with \(j<n\) is divisible by \(p\). Then, \(b\mid j\), and \(p\mid q^b+\epsilon^b\) excludes all \(\lambda\).

\begin{lemma}[Normalization on the unitary field coset]
\label{spind:quartic-root}
Suppose that \(d=2e\) with \(e\) odd. In {\rm \citeby[Lemma~7.8]{FeitMS}}, take a rational-valued \(\psi\in\Irr(Y)\) invariant under \(b\) acting with order dividing \(2f\). Suppose its intertwiner \(V\) in the rational central simple algebra \(\mathcal A_\psi\) satisfies
\([V^*V]=[r]^h\) and \(V^{2f}=(-1)^h(V^*V)^f\).
 Then, \(\psi\) extends to \(Y\rtimes\langle b\rangle\), with \(|b|=2f\), by an \(\HH\)-fixed character \(\widehat\psi\).
\end{lemma}
\begin{proof}
Scale \(V\) rationally so that \(V^*V=r^h\). With \(a=v_2(f)\), we choose \(\zeta\) of order \(2^{a+2}\). If \(h\) is even, we set \(c=r^{-h/2}\). If \(h\) is odd, set \(c=\zeta r^{-h/2}\). Since \(\zeta^{2f}=-1\), both choices give \((cV)^{2f}=1\) and an extension with \(b\) acting by \(cV\).
By Section~\ref{sec:prelim}, \(v_2(\operatorname{ord}_p(r))=a+1\) and \(\sigma(\zeta)/\zeta=\sigma(\sqrt r)/\sqrt r\) for \(\sigma\in\HH\). Thus, \(c\) is \(\HH\)-fixed also for odd \(h\). For \(\rho:Y\to\mathcal A_\psi^\times\), the trace of \(\rho(y)V^k\) is its rational reduced trace. Hence, \(\widehat\psi(yb^k)=c^k\operatorname{Trd}_{\mathcal A_\psi}(\rho(y)V^k)\) is fixed by \(\HH\), for any Schur index.
\end{proof}

\begin{lemma}[Comparison with the same Levi label]
\label{spind:quartic-global}
If \(2\nmid e\), the pair on the overgroups \(A,H\) of {\rm \citeby[Propositions~7.7 and~7.14]{FeitMS}} is \((\chi_\lambda,\beta_\lambda)\). It has matching factors \(\alpha\), mixed functions \(\mu_{g,\sigma}\) and centralizing scalars \(c_z\).
\end{lemma}\begin{proof}
Put \(h=n(n-1)/2\). If \(\epsilon=1\), take the opposite
parabolics from \cite[Proposition~7.7, Step~4]{FeitMS}.
Their induced spaces afford \(\chi_\lambda\), and their radicals
have order \(q^h\). If \(f\) is even, \(\sqrt q\) is rational.
If \(f\) is odd, the odd order \(e\) gives
\((r/p)=(q/p)=1\), so \(\HH\) fixes \(\sqrt q\).
Lemma~\ref{exc:six-four-rational-opposites}, with
\(a=q^{h/2}\), therefore gives the comparison with source
\(\beta_\lambda\), including its mixed functions and centralizing scalars.

If \(\epsilon=-1\), \(d=2e\). Take \(G,C,\widetilde L\) as before \citebyparen[Lemma~7.11]{FeitMS}. Thus, \(A=XH\), \(X\cap H=L\), and \(D_0=\Cen_A(X)\le H\). With \(\Delta=A\times_{A/X}H\), we put \(Y=(G\times_{G/X}\widetilde L)/\operatorname{diag}(C)\). Thus, \(\Delta/\operatorname{diag}(D_0)=Y\rtimes\langle b\rangle\), with \(b^{2f}=1\) and \(b^f=(j,j)\) for the exchange \(j\) of the two halves. Take \(\mu=\lambda\) in \citeby[Lemma~7.11]{FeitMS}, with indicator \(\nu(u_\lambda)=(-1)^{s_\lambda}\). Thus, the rational \(\psi_\lambda\) restricts irreducibly to \(\chi_\lambda\boxtimes\beta_\lambda^\vee\), with norm class \([r]^{h+2s_\lambda}=[r]^h\). \(\nu(\psi_\lambda)=(-1)^h\), and both \(j\)-twisted indicators are \(1\) by \citeby[Lemma~7.13]{FeitMS}. Thus, the irreducible restriction gives \(\nu_{b^f}(\psi_\lambda)=1\cdot1\). Thus, the sign in \citeby[Lemma~7.8(iv)]{FeitMS} is \((-1)^h\). By Lemma~\ref{spind:quartic-root}, we obtain \(\widehat\psi_\lambda\) invariant under \(\HH\). Inflate \(\widehat\psi_\lambda\) to \(\Delta\), trivial on \(\operatorname{diag}(D_0)\). The tensor occurs with multiplicity \(1\), so Corollary~\ref{exc:projective} gives the comparison.
\end{proof}

Write \(n=ew+m\), with \(0\le m<e\). Since the order condition on \(p\) implies \(e\mid j\) for some \(1\le j\le n\) when \(e\) is odd, \(w>0\). The factors \(q^{2j}-1\) and \(q^n-\epsilon\) give multiplicity \(w\) for \(\Phi_d(q)\) by that test. Thus, the \(w\) blocks of length \(e\) in \(L\) give an ambient Sylow \(d\)-torus \(\mathbf S\). With \(K=\Cen_{\mathbf X}(\mathbf S)^F\), we put \(J=\Cen_{\mathbf L}(\mathbf S)^F\) and \(I=\N_{\mathbf L}(\mathbf S)^F\) and \(H'=\N_H(\mathbf S)\). For \(H\) in Lemma~\ref{spind:quartic-global}, conjugacy in \(L\) gives \(H=LH'\) and \(\N_A(\mathbf S)=MH'\), with \(H'\cap X=I\) and \(\Cen_A(X)\le H'\).

\begin{lemma}[The maps from \(L\) to \(I\) and from \(I\) to \(M\)]
\label{spind:quartic-middle}\leavevmode\hypertarget{work-D678}{}
Thus, the \(\beta_0\)-translate of the unipotent comparison on \(L,I\) is a central mixed correspondence \(f_{L,I}\). Thus, its image \(\mathcal X_I(s)\) consists of the \(p'\)-characters over \(\mathcal E(J,s)\). \(f_{I,M}:\mathcal X_I(s)\to\mathcal X_M(s)\) is an \(\HH\)-equivariant bijection. If \(m\le1\), \(f_{I,M}\) gives mixed comparison on \(H',MH'\).
\end{lemma}
\begin{proof}
The centre of \(\mathbf L\) has equation \(a^n=z^2\) and is connected since \(n\) is odd. By Lang, we obtain \(L\twoheadrightarrow L_{\rm ad}\). Under \(\pi_{\rm ad}\), take the quotient comparison for \hyperref[eq:spind-scalar-translate]{\(f_c\)}. The adjoint centralizer preimage has central \(d\)-part \(\mathbf S\), including the central \(d\)-part of \(\mathbf L\). Thus, the comparison of \citeby[Theorem~D and its proof]{RSST} on \(L_{\rm ad}\) gives the unipotent comparison on \(L,I\). The local \(p'\)-set is over \(\mathcal E(J,1)\), as for \(f_c\).

Thus, the action on \(\mathbf L_{\rm ad}\) gives the ordinary models. Put \(\tau_0(x,y)=\beta_0(xy^{-1})\) on the fibre product. Since \(\beta_0\) is invariant, \(\tau_0\) is linear and gives twists \(\beta_0,(\beta_0|_I)^\vee\). It is trivial on \(\operatorname{diag}(\Cen_A(X))\).
In \(\mathbf K^*\), the full centralizer of \(s\) is \(\mathbf J^*=\mathbf L^*\cap\mathbf K^*\). Thus, signed induction \(\mathcal R_{K,J}\) pairs \(\gamma\in\mathcal E(J,s)\) with \(\alpha\in\mathcal E(K,s)\). By Lemma~\ref{spind:orbit-inertia}, \(M_{\mathcal E(K,s)}=KI\) and \(M_\alpha=KI_\gamma\). Since \(I_\gamma\le L\), it fixes the radical \(\mathbf U\cap\mathbf K\). By Proposition~\ref{spind:clifford-transfer}, we obtain the extension \(E\) on \(K,J\). The coefficient return fixes \(s\) of order \(2\) and the alternating character \(\Xi\), which is integer-valued. Thus, \(E\) is fixed. Induction with \(T_1\) gives \(f_{I,M}\). Its image is \(\mathcal X_M(s)\) by Lemma~\ref{spind:orbit-inertia}.

If \(m\le1\), the orthogonal residue has dimension \(\le2\), so \(K=J=T\) is a torus. Its character is \(\theta=\beta_0|_T\), with \(M_\theta=I\) by the dual centralizer \(\mathbf L^*\). Thus, \((MH')_\theta=H'\), since \(H'\) fixes \(\theta\). Given \(\nu\in\mathcal X_I(s)\), we choose \(Q_\nu\) on its label stabilizer \((H')_\nu\). Induce on the common cover. The \(M\)-restriction is irreducible by \citeby[Theorem~6.11]{IsaacsCT}. If \((g,\sigma)\) returns \(\nu\), its coset matrices have factor \(a\) on both sides. \(z\in\Cen_A(X)\) acts by the matched scalar \(c_z\) on each coset. Thus, \(f_{I,M}\) gives mixed comparison on \(I,M\).
\end{proof}

\begin{lemma}[The local opposite parabolics in the split group]
\label{spind:quartic-split}\leavevmode\hypertarget{work-D679}{}
If \(\epsilon=1\) and \(m\ge2\), {\rm Lemma~\ref{spind:quartic-middle}} gives mixed comparison for \(f_{I,M}\).
\end{lemma}
\begin{proof}
Restrict the two cocharacters of Lemma~\ref{spind:quartic-global}
to \(\mathbf K\). They give opposite parabolics with Levi
\(\mathbf J\) and radicals \(V_\pm\) of order \(q^b\), where
\(b=m(m-1)/2\). The group \(H'\) permutes them.
The source \(\gamma=(\beta_0|_J)u_\mu\), with active labels \(1\),
is fixed by \(I,H'\) and \(\HH\).
Both inductions afford \(\alpha\), since the full dual centralizer
is \(\mathbf J^*\). \(\HH\) fixes \(\sqrt q\) by
Lemma~\ref{spind:quartic-global}.
Apply Lemma~\ref{exc:six-four-rational-opposites} with
\(a=q^{b/2}\). It supplies equal factors, mixed functions and
centralizing scalars for \(\alpha,\gamma\).
Since \(M_\alpha=KI_\gamma\), Proposition~\ref{spind:clifford-transfer}
and the relative-module construction in the proof of
Proposition~\ref{spind:relative-assembly} give the comparison on
\(I,M\) for every common inverse-factor label on \(I_\gamma/J\).
\end{proof}

\subsectionanchor{spind:quartic-witness}
In the negative case \(d=2e\) of Proposition~\ref{spind:quartic-complete}, we also treat even \(m\). Thus, we let \(e\) be odd and \(m\ge2\). On the spin group \(\mathbf R\) in dimension \(2m\), we put \(F_R=\operatorname{Int}(j_m)F_q\) with \(j_m(V_\pm)=V_\mp\) for the isotropic halves \(V_+,V_-\). Then, we find \(R=\mathbf R^{F_R}=\operatorname{Spin}_{2m}^{(-1)^m}(q)\). The oriented Levi \(\mathbf L_R\) has \(L_R=\{(A,z)\in\mathrm{GU}_m(q)\times\mu_{q+1}:\det A=z^2\}\). Choose the regular inclusion of \(\mathbf R\) from \citeby[\S7, before Lemma~7.10 and Proposition~7.36]{FeitMS}. Thus, \(\widetilde R,\widetilde L_R,Z_t\) are the rational points of \(\widetilde{\mathbf R},\widetilde{\mathbf L}_R,\mathbf Z_t\), respectively, with \(\dim\mathbf Z_t=2\). Hence, we find \(D_t=\widetilde R/R=\widetilde L_R/L_R\).

\begin{lemma}
\label{spind:quartic-branches}
Since \(\widetilde L_R/\mathrm{SU}_m(q)\) is abelian, the linear character \((A,z)\mapsto\eta(z)\) of \(L_R\) extends to \(\widetilde\eta\) on \(\widetilde L_R\). Given \(\rho\vdash m\), we set \(\widetilde\beta=\widetilde\eta u_\rho\), where \(u_\rho\) is the unipotent character for \(\rho\). Let \(\Theta\) be the signed induction of \(\widetilde\beta\) to \(\widetilde R\). Since the full dual centralizer is \(\widetilde{\mathbf L}_R^*\), \(\Theta\in\Irr(\widetilde R)\). Put \(Y_t=(\widetilde R\times_{D_t}\widetilde L_R)/\operatorname{diag}(Z_t)\) and \(\psi(x,y)=\Theta(x)\widetilde\beta(y^{-1})\).
If \(m\) is even, we put \(h_m=m(m-1)/2\) and \(\delta=-\eta_q(-1)\), where \(\eta_q\) is quadratic on \(\F_q^\times\). Write \(\beta_\rho^\pm\) for the two extensions of \(\eta(z)u_\rho(A)\) to \(L_R\langle j_m\rangle\). Then, \(\Theta|_R=\Theta_++\Theta_-\) with distinct \(\Theta_\pm\in\Irr(R)\). The \(\HH\)-actions on \(\{\beta_\rho^+,\beta_\rho^-\}\) and \(\{\Theta_+,\Theta_-\}\) both correspond to the action on \(\{\kappa:\kappa^2=\delta^{h_m}\}\). On the stabilizer in \(\HH\), the coefficient ratios for \(\Theta_\pm,\beta_\rho^\pm\) coincide on the field generator \(a_{\rm fld}\) for suitable extensions.
\end{lemma}
\begin{proof}
For \(\Theta\), the regular self-twist has order \(2\) and fixes \(\rho\) by \textup{\citebyparen[Proposition~7.41, Step~1]{FeitMS}}. Thus, \(\Theta|_R=\Theta_++\Theta_-\), with multiplicity one. Let \(\zeta_r\) be a primitive \(r\)-th root of unity, and write \(\sigma(\zeta_r)=\zeta_r^{c_\sigma}\).
Suppose first that \(\rho\) is the staircase \(2\)-core of even size \(k=b(b+1)/2\ge6\). Put \(t=\lceil b/2\rceil\), \(d_j=2b-1-4j\), and \(a_0=2^{t-1}\). Here \(t\) is even. By \cite[Proposition~7.41, Step~3]{FeitMS}, the wave front is \((d_0^2,\ldots,d_{t-1}^2)\), the total multiplicity is \(a_0\), and the branch multiplicities at each rational pair are equal. Hence a nonzero branch source has dimension at most \(a_0/2\).

For \(q\equiv1\bmod4\), let \(\varepsilon_j\) be the types of its multiplicity planes. The rotation-torus character group is \(\Lambda/D\Lambda\), where \(\Lambda=\mathbb Z^t+\mathbb Z(1/2,\ldots,1/2)\) and \(D=\operatorname{diag}(\varepsilon_jq-1)\). Since \(z_0=-1\), source weights are half-integral. Each plane represents both norm classes, so even products of square-spinor-norm reflections lift and act by even inversions. No proper nonempty subset inversion fixes a weight \(w\): an unchanged coordinate forces the difference into \(D\mathbb Z^t\), with even coordinates, whereas the changed coordinates of \(-2w\) are odd. Full inversion fixes a weight only if all \((\varepsilon_jq-1)/2\) are odd. Otherwise its orbit has size \(a_0\), exceeding the dimension bound. Thus all planes \(U_j\) are nonsplit; their types determine the unique rational pair by the cited Step~3.

On their rotation torus \(T_0\), the weights fixed by full inversion are \(\omega_\epsilon=(q+1)(\epsilon_0,\ldots,\epsilon_{t-1})/4\), modulo \((q+1)\Lambda\), with \(\epsilon_j=\pm1\) and \(\epsilon\sim-\epsilon\). The central character selects the parity of \(\prod_j\epsilon_j\), leaving one even-inversion orbit \(\Omega\) of size \(a_0/2\). The dimension bound gives multiplicity \(1\). For \(q\equiv3\bmod4\), \cite[Proposition~7.41, Step~5]{FeitMS} gives the same source and weights. In both cases \(\omega^2=1\) and the total source trace is \(2\sum_{\omega\in\Omega}\omega\).

The inversion stabilizer of \(\omega\in\Omega\) is \(\langle-1\rangle\). Choose its spin lift \(w_0\) from the prime-field reflections in \cite[Proposition~7.41, Steps~4--5]{FeitMS}. It commutes with even products of plane lifts and, as a product of \(k\) orthogonal unit vectors, satisfies \(w_0^2=z_0^{h_k}\), \(h_k=k(k-1)/2\). Since the central scalar at \(z_0\) is \(\delta\), the two weight extensions have scalars \(\pm\kappa\), \(\kappa^2=\delta^{h_k}\). The nonsquare-spinor-norm rotation of the cited Steps~4--5 exchanges these scalars and hence \(\Theta_\pm\). Induction gives source dimension \(|\Omega|=a_0/2\), with multiplicity \(1\) in each branch.

On each doubled block of size \(d_j=2l_j+1\), use weights \(l_j,\ldots,-l_j\). Their positive sum \(2\sum_jl_j(l_j+1)/2\) is even, so the grading lifts to \(\lambda_{\rm gr}\) in \(\mathbf R\). The prime-field element \(g_\sigma=\lambda_{\rm gr}(c_\sigma)\) restores the source character \(\xi^\sigma\) and centralizes \(T_0\). Since \(\omega\) is rational, it changes only the scalar \(\kappa\) by \(\sigma(\kappa)/\kappa\). Apply the coset-normalization argument of the \hyperlink{higher-staircase-field}{staircase construction} with form \(\operatorname{Int}(w_0)F_q\): the field permutation \(P_0\) on the induced model \(R_0\) satisfies \(P_0^f=\kappa R_0(w_0)^{-1}\). Choose \(\alpha_0^f=\kappa^{-1}\). The operator of \(g_\sigma\) commutes with \(P_0\), since \(g_\sigma,w_0\) are prime-field elements. Thus, when \(\sigma(\kappa)=\kappa\), the normalized field operator \(\alpha_0P_0\) has ratio \(\sigma(\alpha_0)/\alpha_0\). Multiplicity \(1\) carries this ratio to \(\Theta_\pm\).

Put \(f_2=2^{v_2(f)}\). Lemma~\ref{red:field-root-normalization}, with \(m=2\), gives \(2f_2\mid p-1\). Choose \(\alpha_0\) in \(\mu_{2f_2}\) for \(\kappa=\pm1\), and in \(\mu_{4f_2}\) for \(\kappa=\pm i\). In the first case it is \(\HH\)-fixed. In the second, \(\delta=-1\) and \(h_k\) is odd. For even \(f\), the root calculation in the proof of Lemma~\ref{spind:quartic-root} identifies its ratio with \(\sigma(\sqrt r)/\sqrt r=(c_\sigma/r)\), since \(p\equiv1\bmod4\). For odd \(f\), choose \(\alpha_0\in\mu_4\); the stabilizer of \(\kappa\) fixes it, and quadratic reciprocity with \(r\equiv1\bmod4\), \(\operatorname{ord}_p(q)=2e\) gives \((c_\sigma/r)=1\) on that stabilizer. Hence the field ratio is \((c_\sigma/r)^{h_k}\) for \(\delta=-1\), and \(1\) for \(\delta=1\).

For arbitrary \(\rho\), use the marked rim \(2\)-hook matching of \cite[Proposition~7.25]{FeitMS}, as in the proof of Proposition~\ref{spind:odd-quartic-domino}. Here the central cocharacter \(e_1-e_2\) has quartic value \(1\), and the derived quotient is \(D_a=(\mathrm{SL}_2(q)\times\operatorname{Spin}_{2a}^+(q))/\langle(-1,z_0)\rangle\). Both central scalars are \(\delta\); the other coset \(gD_a\) acts by the two diagonal involutions. Pairing one \(\mathrm{SL}_2(q)\) branch with both spin branches therefore gives the two rank-\(a+2\) characters, with coefficient \(1\) and product permutation signs. Lemma~\ref{spinb:weil-rank-one} gives the plane sign \(\eta_q(c_\sigma)\). It equals \(\sigma(i)/i\) for \(\delta=-1\), and \(1\) otherwise: for even \(f\), both signs are \(1\) since \(p\equiv1\bmod4\); for odd \(f\), apply reciprocity to the \(p\)-power action using \(\operatorname{ord}_p(q)=2e\). Since \(h_{a+2}\equiv h_a+1\bmod2\), this gives the asserted permutation. An empty \(2\)-core starts at \(\operatorname{Spin}_4^+(q)=\mathrm{SL}_2(q)^2\), pairing a cuspidal character on one factor with \(1\) or \(\mathrm{St}\) on the other.

If \(\sigma\) fixes both factor branches, their field ratios multiply by Lemma~\ref{spinb:weil-rank-one}. If it swaps both, then \(f\) is odd, \(\delta=-1\), and \(h_a\) is odd. On the subgroup fixing them separately the ratio is \(1\); the fixed extensions form a torsor under a subgroup of \(\Irr(C_f)\). Lemma~\ref{spinb:odd-torsor} gives a \(C_2\)-fixed choice. The coefficient-one Levi summand inherits this extension. Induction therefore gives ratio \((c_\sigma/r)^{h_m}\) for \(\delta=-1\), and \(1\) for \(\delta=1\), on the branch stabilizer.

Finally, for \(u_\rho\) on \(\mathrm{PGU}_m(q)\), the norm class is \([r]^{s_\rho}\), with ordinary indicator \((-1)^{s_\rho}\) and inverse transpose twisted indicator \(+1\) by \cite[Lemma~7.10 and the first paragraph of the proof of Lemma~7.13]{FeitMS}. Thus, Lemma~\ref{spind:quartic-root} with \(h=s_\rho\) gives an \(\HH\)-fixed extension \(U_\rho\) to the field group \(\langle b\rangle\) of order \(2f\). Since \(j_m^2=z_0^{h_m}\), the matrix for \(j_m\) on the Levi branch is \(\kappa U_\rho(b^f)\) for \(\kappa^2=\delta^{h_m}\). For the pure field lift \(a_{\rm fld}^f=j_m^{-1}\), the matrix is \(\alpha_0 U_\rho(b)\) with \(\alpha_0^f=\kappa^{-1}\). Thus, the branch ratio is \(\sigma(\kappa)/\kappa\), and the pure field ratio is \(\sigma(\alpha_0)/\alpha_0\), equal to that for \(\Theta_\pm\).
\end{proof}

\begin{proposition}
\label{spind:quartic-residual-extension}
Given \(m\ge2\), we have that the character \(\psi\) is irreducible and has an \(\HH\)-fixed ordinary extension \(\Psi\) to \(Y_t\rtimes\langle b\rangle\). The common prime field map \(b\) has order \(2f\) and satisfies \(b^f=(j_m,j_m)\).
\end{proposition}
\begin{proof}
If \(m\ge5\) is odd, choose the pair \((\rho,\rho)\) in Lemma~\ref{spind:quartic-global}. Thus, \(\psi=\psi_{\rho,\rho}\) of \citeby[Lemma~7.11]{FeitMS}, because a twist \(\nu\in\Irr(D_t)\) on \(\widetilde\beta\) occurs also on \(\Theta\) and cancels on \(Y_t\). If \(m=3\), \(R=\operatorname{Spin}_6^-(q)=\mathrm{SU}_4(q)\). The projective label in type \(A_3\) is \(\operatorname{diag}(1,1,1,-1)\). Since the multiplicities \(3,1\) differ, no scalar \(z\ne1\) fixes the eigenvalue multiset \(\{1,1,1,-1\}\). Thus, the full dual centralizer is \(\mathbf L_R^*\). The tensor \(\psi\) restricts irreducibly to \((R\times L_R)/\operatorname{diag}(\Z(R))\). The cohomological calculation in \cite[proof of Lemma~7.11]{FeitMS} with \(h=3\) gives norm class \([r]^3\) and indicator \(\nu(\psi)=-1\). \(\nu_{j_m}=1\) on both factors by the rank \(3\) cases in \citeby[proof of Lemma~7.13]{FeitMS}. Thus, \(\nu_{b^f}(\psi)=1\), and \citeby[Lemma~7.8(iv)]{FeitMS} with Lemma~\ref{spind:quartic-root} gives \(\Psi\).

Suppose that \(m\) is even and put
\(P_t=\widetilde R\times_{D_t}\widetilde L_R\).
The central \(Z_t\)-actions cancel on
\(V_\Theta\otimes V_{\widetilde\beta}^\vee\).
Since \(\widetilde\beta|_{L_R}\) is irreducible, the
\(1\times L_R\)-commutant is \(\operatorname{End}(V_\Theta)\otimes1\).
Projection \(P_t\to\widetilde R\) is onto, so its full commutant
is scalar and \(\psi\) is irreducible.
For a coefficient or field operation \(\tau\),
\(\widetilde\beta^\tau=\widetilde\beta\nu_\tau\), with
\(\nu_\tau\in\Irr(D_t)\), since \(\eta u_\rho\) is fixed on \(L_R\).
Equivariance of signed induction gives \(\Theta^\tau=\Theta\nu_\tau\).
These twists cancel on \(P_t\); thus \(\psi\) is rational-valued and \(b\)-fixed.

Put \(\widehat Y=Y_t\rtimes\langle b\rangle\), with \(|b|=2f\).
Since \(\psi^b=\psi\), Clifford theory \citebyparen{IsaacsCT} gives an ordinary extension
\(\Psi_0\in\Irr(\widehat Y)\) of \(\psi\).
For even \(m\), \(j_m\in R\). Thus
\(j_2=(j_m^{-1},1)b^f\) acts as \((1,j_m)\), and
\(K_1=(R\times L_R\langle j_m\rangle)/\operatorname{diag}(Z(R))\)
is a subgroup of \(\widehat Y\). Put \(I=K_1\langle b\rangle\);
then \(I/K_1\cong C_f\).

The restriction of \(\Psi_0\) to \(R\times L_R\) has the two
multiplicity-one constituents
\(\Theta_\pm\boxtimes\beta^\vee\), where
\(\beta=\widetilde\beta|_{L_R}\).
A regular diagonal representative exchanges \(\Theta_+,\Theta_-\).
Choose its unitary half with nonsquare determinant
\(d_0\in\mu_{q+1}\). Its commutator with \(j_m\) has determinant
\(d_0^2\) on that half and central coordinate \(d_0\), hence
quadratic value \(\eta(d_0)=-1\).
It therefore exchanges \(\beta_\rho^+,\beta_\rho^-\) as well.
Twisting \(\Psi_0\) by a character of
\(\widehat Y/Y_t\cong C_{2f}\) whose value at \(b^f\) is \(-1\)
interchanges the two possible pairings. Choose the pairing
\[
 \Psi_0|_{K_1}=\gamma_++\gamma_-,\qquad
 \gamma_\pm=\Theta_\pm\boxtimes(\beta_\rho^\pm)^\vee.
\]
The diagonal \(Z(R)\) acts trivially, since the factor central characters agree.

Let \(\mathcal H_0\) be the subgroup of \(\HH\) fixing both branches.
Lemma~\ref{spind:quartic-branches} gives the same permutation on
both factors, so \([\HH:\mathcal H_0]\le2\).
Take the pure field extensions of \(\Theta_+\) and
\(\beta_\rho^+\) from that lemma.
Their tensor gives an extension \(\widehat\gamma_+\) of
\(\gamma_+\) to \(I\): the normalized pure field powers are
\(j_m^{-1}\) on both factors, and replacing them by \(j_m\)
changes each by the same central value
\(z_0^{h_m}\). These values cancel on the tensor, giving the actual
relation \(b^f=(j_m,j_m)\).
Their coefficient ratios at the field generator also cancel.
Hence \(\widehat\gamma_+\) is fixed by \(\mathcal H_0\).

The \(\gamma_+\)-summand of \(\Psi_0|_I\) is another extension
of \(\gamma_+\), so it differs from \(\widehat\gamma_+\) by
\(\lambda\in\Irr(I/K_1)=\Irr(C_f)\).
Inflate the same \(f\)-th-root value at \(b\) to
\(\widehat Y/Y_t\) and twist \(\Psi_0\) to remove \(\lambda\).
The resulting \(\Psi\) has this summand equal to
\(\widehat\gamma_+\).
For \(\sigma\in\mathcal H_0\), rationality of \(\psi\) gives
\(\Psi^\sigma=\Psi\xi_\sigma\), where
\(\xi_\sigma\in\Irr(\widehat Y/Y_t)\).
The selected \(K_1\)-pairing forces \(\xi_\sigma(b^f)=1\),
and equality on the selected \(I\)-summand then gives
\(\xi_\sigma(b)=1\). Thus \(\Psi^\sigma=\Psi\).

If \(f\) is even, \(2f_2\mid p-1\) gives \(p\equiv1\pmod4\).
All square roots of \(\delta^{h_m}\) are then \(\HH\)-fixed,
so Lemma~\ref{spind:quartic-branches} gives \(\mathcal H_0=\HH\).
If \(f\) is odd, the extensions with the selected \(K_1\)-pairing
form a torsor under \(\Irr(C_f)\), stable under \(\HH\), because
both branch permutations agree. Its \(\mathcal H_0\)-fixed subset
is nonempty by the construction and has odd cardinality.
The quotient \(\HH/\mathcal H_0\), of order at most \(2\),
has a fixed point on this subset, by the orbit argument in
Lemma~\ref{spinb:odd-torsor}.
This gives an \(\HH\)-fixed ordinary extension in both cases.
\end{proof}


\subsectionanchor{spind:quartic-local}
Suppose that \(\epsilon=-1\) and \(2\le m<e\) in Proposition~\ref{spind:quartic-complete}. The \(w\) unitary cycles have odd length \(e\). Over \(\overline{\F}_q\), the active space is \(V_A=U_A\oplus U_A^\vee\), with \(ew\) oriented lines in \(U_A\). Thus, on the torus coordinates \((x_i)\) of \(U_A\), the map \(F\) cyclically permutes the powers \(x_i^{-q}\). Since \(e\) is odd, each cycle has sign \(-1\). Since \(n=ew+m\) is odd, the residual \(2m\)-space has sign \((-1)^m\). Thus, we fix \(\mathbf R,\mathbf L_R\) of Section~\ref{spind:quartic-witness}. Given an \(F\)-stable group \(\mathbf H\), we write \(H=\mathbf H^F\).

\begin{lemma}\label{spind:quartic-coordinate}\leavevmode\hypertarget{work-D680}{}
Let \(\mathbf T_A\) be the spin torus on \(V_A\), with spin kernels \(\langle z_A\rangle\) on \(V_A\) and \(\langle z_R\rangle\) on the residual space \(V_R\). Then, a connected central torus \(\mathbf T_0\le\mathbf K\) is stable under \(H'\). The quotients of \(\mathbf K\) and \(\mathbf J\) by \(\mathbf T_0\) are \(\mathbf C=(\mathbb G_m\times\mathbf R)/\langle(-1,z_R)\rangle\) and \(\mathbf B=(\mathbb G_m\times\mathbf L_R)/\langle(-1,z_R)\rangle\), respectively. \(F(z)=z^{-q}\) on the scalar coordinate \(z\), and \(B=\mathrm{GU}_m(q)\times\mu_{q+1}\). Let \(\gamma\) in the translated unipotent series of \(J\) have residual partition \(\rho\), and let \(\alpha\) be its signed induction to \(K\). Then, \(\gamma=\gamma_c\circ q_J\) and \(\alpha=\alpha_c\circ q_K\) for the quotient maps \(q_J:J\to B\) and \(q_K:K\to C\), where \(\gamma_c(A,z)=\eta(z)u_\rho(A)\) and \(\alpha_c=\varepsilon_{\mathbf C}\varepsilon_{\mathbf B} R_{\mathbf B}^{\mathbf C}(\gamma_c)\).
\end{lemma}
\begin{proof}
On \(V_A\), the spin projection is \(\pi_A:\mathbf T_A\to\mathrm{SO}(V_A)\). Given \(\mathbf S\), its centralizer in \(\mathrm{SO}(V_A\oplus V_R)\) has factors \(\pi_A(\mathbf T_A)\) and \(\mathrm{SO}(V_R)\). \(xy=yx\) in the even Clifford algebra for \(x\in\operatorname{Cl}^0(V_A)\) and \(y\in\operatorname{Cl}^0(V_R)\) by \citeby[Theorem~24.56]{MilneClifford}. Thus, the product on \(\mathbf T_A\times\mathbf R\) has kernel \(\langle(z_A,z_R)\rangle\). Consequently, \(\mathbf K=(\mathbf T_A\times\mathbf R)/\langle(z_A,z_R)\rangle\) and \(\mathbf J=(\mathbf T_A\times\mathbf L_R)/\langle(z_A,z_R)\rangle\).

The character lattice of \(\mathbf T_A\) is \(\Lambda_A=\mathbb Z^{ew}+\mathbb Z(1/2,\ldots,1/2)\). Define \(t:\mathbf T_A\to\mathbb G_m\) by the primitive weight \((1/2,\ldots,1/2)\). Then, \(t(a)^2=\det(\pi_A(a)|_{U_A})\) for \(a\in\mathbf T_A\), and \(t(z_A)=-1\). Thus, \(\mathbf T_0=\ker t\) is connected and embeds into \(\mathbf K\). Since \(t(F(a))=t(a)^{-q}\), the quotient coordinate has \(F(z)=z^{-q}\). Oriented permutations on \(U_A\) fix \(t^2\), while exchanging \(U_A,U_A^\vee\) gives \(t^2\mapsto t^{-2}\). Since \(\Lambda_A\) is torsion free, these actions give \(t\mapsto t\) and \(t\mapsto t^{-1}\), respectively. The diagonal action fixes \(\mathbf T_A\) elementwise. \(t(a)\mapsto t(a)^r\) for the field map. Hence, \(H'\) stabilizes \(\mathbf T_0\), and the quotient of \(\mathbf K\) is \(\mathbf C\) with Levi \(\mathbf B\).

Since \(\mathbf T_0\) is connected, \(q_J:J\to B\) and \(q_K:K\to C\) are onto by \citeby[Proposition~23.2]{MalleTesterman}. On \(\mathbf L_R\), we write \((A,z')\) with \(\det A=(z')^2\). Then, the map \(\varrho:\mathbf B\to\mathrm{GL}_m\times\mathbb G_m\) acts by \([u,(A,z')]\mapsto (A,uz')\). Given any \((A,z)\), choosing either root \((z')^2=\det A\) gives the class \([z/z',(A,z')]\). Thus, \(\varrho\) is an isomorphism with \(F\varrho=\varrho F\). Write \(U_R\) for the residual half on which \(A\) acts. Since \((t(a)z')^2=\det(\pi_A(a)|_{U_A})\det A\), the coordinate \(z=t(a)z'\) is the half determinant on \(U_A\oplus U_R\). The two signs at \((z_A,z_R)\) cancel in \(t(a)z'\). Therefore, the quadratic factor in \(\gamma\) is \(\eta(z)\), as in \citeby[before Lemma~7.11]{FeitMS}, and \(\gamma=\gamma_c\circ q_J\).

The central isotypy \(q_K\) carries \(\mathbf J\) to \(\mathbf B\)
and has connected kernel \(\mathbf T_0\).
Compatibility with Lusztig induction \citebyparen[2.3.13--2.3.16]{GeckMalle}
gives
\(R_{\mathbf J}^{\mathbf K}(\gamma_c\circ q_J)
 =R_{\mathbf B}^{\mathbf C}(\gamma_c)\circ q_K\).
The split-rank differences are equal, since both ranks change by
that of \(\mathbf T_0\). Thus the signs agree and
\(\alpha=\alpha_c\circ q_K\).
\end{proof}

\begin{lemma}
\label{spind:quartic-central-change}\leavevmode\hypertarget{work-D681}{}
Let \(\mathbf C'=\mathbf C\times_{\mathbf R_{\rm ad}}\widetilde{\mathbf R}\) with \(\widetilde{\mathbf R}\) as in {\rm Section~\ref{spind:quartic-witness}}. Write \(\pi:\mathbf C'\to\mathbf C\) and \(v:\mathbf C'\to\widetilde{\mathbf R}\) for the projections, and put
\(\mathbf B'=\pi^{-1}(\mathbf B).\)
Then, \(C'/R=B'/L_R\) and a linear character \(\lambda_0\) of this quotient satisfies
\(\gamma_c\circ\pi=\lambda_0(\widetilde\beta\circ v),\qquad \alpha_c\circ\pi=\lambda_0(\Theta\circ v).\)
\end{lemma}
\begin{proof}
The kernel of \(\pi\) is the connected central torus \(\mathbf Z_t\), so \(\mathbf C'\) is connected and \(\pi:C'\to C\) is onto by \citeby[Proposition~23.2]{MalleTesterman}. The diagonal copy of \(\mathbf R\) maps onto \(\mathbf R_{\rm ad}\), giving \(\mathbf C'=\mathbf R\operatorname Z(\mathbf C')\), \(\mathbf B'=\mathbf L_R\operatorname Z(\mathbf C')\), and \(v(\mathbf B')=\widetilde{\mathbf L}_R\). Hence \(\mathbf B'/\mathbf L_R\cong\mathbf C'/\mathbf R\); Lang's theorem for \(\mathbf R,\mathbf L_R\) gives \(B'/L_R\cong C'/R\).

The two characters on \(B'\) have the same unipotent factor \(u_\rho\) on \(\mathrm{PGU}_m(q)\), and their linear factors agree on \(L_R\). The ratio of these linear factors is \(\lambda_0\in\Irr(B'/L_R)=\Irr(C'/R)\), giving \(\gamma_c\circ\pi=\lambda_0(\widetilde\beta\circ v)\). Both projections are central isotypies restricting to the identity on
\(\mathbf R\), with kernels in the corresponding Levis.
Thus they commute with Lusztig induction
\citebyparen[2.3.13--2.3.16]{GeckMalle}, with equal rank signs.
The linear factor \(\lambda_0\) on \(C'/R\) also commutes with induction.
Applying these facts to the first character identity gives
\(\alpha_c\circ\pi=\lambda_0(\Theta\circ v)\).
\end{proof}

\begin{proposition}
\label{spind:quartic-local-field}\leavevmode\hypertarget{work-D682}{}
Given \(K,J\) of {\rm Lemma~\ref{spind:quartic-coordinate}}, let
\(\Delta_{K,J}=(KH')\mathbin{\times}_{H'/J}H'.\)
Thus, the character \(\Psi\) of {\rm Proposition~\ref{spind:quartic-residual-extension}} gives an \(\HH\)-fixed extension \(\widehat\Xi\) of \(\alpha\otimes\gamma^\vee\) to \(\Delta_{K,J}\), with \(\operatorname{diag}(\Cen_A(X))\) in its kernel.
\end{proposition}
\begin{proof}
Let \(\mathbf L_{\rm a}\) be the image of \(\mathbf L_R\) in \(\mathbf R_{\rm ad}\), and put \(\Gamma=L_{\rm a}\rtimes\langle\varphi\rangle\), with \(|\varphi|=2f\). Diagonal elements fix the scalar coordinate \(z\), while \(\varphi(z)=z^r\). On \(\mathbf C\), the involution \(J_m([z,x])=[z^{-1},j_mxj_m^{-1}]\) satisfies \(F=J_m\varphi^f\), so \(\varphi^f|_C=J_m|_C\).
Let \(\widehat\rho_t\) afford \(\Psi\) on \(V\otimes W^\vee\), where \(V,W\) afford \(\Theta,\widetilde\beta\). Lemma~\ref{spind:quartic-central-change} descends the models \(\lambda_0(\rho_\Theta\circ v)\), \(\lambda_0(\rho_{\widetilde\beta}\circ v)\) to \(\rho_C,\rho_B\) on \(C,B\). Their tensor has character \(\alpha_c\otimes\gamma_c^\vee\). Let \(l\in\widetilde L_R\) and \(\varphi\) act by \(\widehat\rho_t(l,l)\) and \(\widehat\rho_t(b)\). These operators represent \(\Gamma\), since \(\widetilde L_R/Z_t=L_{\rm a}\), diagonal \(Z_t\) is in the kernel, and \(b^{2f}=1\).

Diagonal conjugation fixes \(\lambda_0\), as \(C'/R\) is abelian. For \(u=\varphi\) or \(u=\sigma\in\HH\), Proposition~\ref{spind:quartic-residual-extension} gives the same twist \(\nu_u\in\Irr(D_t)\) on \(\widetilde\beta,\Theta\). Since \(\gamma_c^u=\gamma_c\), the equation \(\lambda_0^u(\nu_u\circ v)=\lambda_0\) holds on \(B'\), hence on \(C'\) by \(B'/L_R=C'/R\). Consequently the intertwiner \(T_u\) for \(\Psi\) acts correctly on independent arguments of \(C\times B\). For \(u=\varphi\), Schur's lemma makes \(T_u\) a scalar multiple of \(\widehat\rho_t(b)\). Thus these matrices define a representation \(\mathcal P\) of \(\mathcal G=(C\times B)\rtimes\Gamma\). For \(u=\sigma\), the \(\HH\)-invariance of \(\Psi\) also gives intertwining at \(b\), so the character \(\Xi\) of \(\mathcal P\) is \(\HH\)-fixed. If \(y\in B\) and \(\pi(y')=y\) for \(y'\in B'\), its adjoint image \(y_{\rm a}\) acts by \(\rho_C(y)\otimes\rho_B(y)^\vee\), because the two \(\lambda_0(y')\)-factors cancel.

In \cite[before Lemma~7.11]{FeitMS}, \(H=\langle\widetilde L,\phi_r,j\rangle\), with prime field map \(\phi_r\) and exchange \(j\). Since \(H'\) stabilizes \(\mathbf S\), its action on \(V_R\) has the three forms from \(H\). By Lemma~\ref{spind:quartic-coordinate}, permutations of blocks in \(U_A\) fix \(t\). Exchanging \(U_A,U_A^\vee\) acts by \(t\mapsto t^{-1}\). On the residual Levi, \(j\) gives \(A\mapsto A^{-T}\) up to conjugation in \(\mathbf L_{\rm a}\). Since \(\varphi^f=J_m\) on \(C\), an element \(y\in H'\) induces an action on \(C\) of the form \(a\varphi^j\). Since the action is rational, \(F(a)=a\) in the adjoint residual group, so \(a\in L_{\rm a}\).

The action of \(\Gamma\) on \(C\) is faithful.
Indeed, \(\operatorname{ord}_{q+1}(r)=2f\): this order divides \(2f\),
and every proper divisor is at most \(f\), whereas
\(0<r^j-1<q+1\) for \(1\le j\le f\).
Thus the scalar subgroup \(\mu_{q+1}\) detects every field power.
A remaining \(a\in L_{\rm a}\) centralizing \(R\) is scalar on
its absolutely irreducible natural module, by Steinberg's
Theorems~7.4 and~9.3; for \(m=2\), use the irreducible tensor of
the two natural \(\mathrm{SL}_2(q)\)-modules.
Hence \(a=1\) in \(\mathbf R_{\rm ad}\).
The described action therefore defines
\(\zeta:H'\to\Gamma\), with \(\Cen_A(X)\le\ker\zeta\).

Put \(\bar k=q_K(k)\) for \(k\in K\) and \(\bar j=q_J(j)\) for \(j\in J\). Define \(\Phi:\Delta_{K,J}\to\mathcal G\) by \(\Phi(x,y)=((\overline{xy^{-1}},1),g_y)\). Since \(xy^{-1}\in K\) and \(g_y\) acts on \(C\) by conjugation by \(y\), \(\Phi\) is a homomorphism. For \((k,j)\in K\times J\), \(\rho_C(\bar k\bar j^{-1})\rho_C(\bar j)=\rho_C(\bar k)\) on \(V\), and the matrix on \(W^\vee\) is \(\rho_B(\bar j)^\vee\). Thus, \(\Xi\circ\Phi\) restricts to \(\alpha\otimes\gamma^\vee\). Given \(y\in\Cen_A(X)\), \(\Phi(y,y)=1\). Consequently, \(\widehat\Xi=\Xi\circ\Phi\) is \(\HH\)-fixed and trivial on \(\operatorname{diag}(\Cen_A(X))\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{spind:quartic-complete}]
\hypertarget{work-D683}{}
The eligible range is \(e\) odd. Take
\(f_{X,L}:\chi_\lambda\mapsto\beta_\lambda\) from
Lemma~\ref{spind:quartic-global}, and \(f_{L,I}\) from
Lemma~\ref{spind:quartic-middle}.
For residual rank \(m\le1\), the latter also gives the comparison
\(f_{I,M}\). For \(m\ge2\), use Lemma~\ref{spind:quartic-split}
when \(\epsilon=1\), and Proposition~\ref{spind:quartic-local-field}
with Corollary~\ref{exc:projective} when \(\epsilon=-1\).
The common quotient is \(I_\gamma/J\cong KI_\gamma/K\), and
\(M_\alpha=KI_\gamma\) by Lemma~\ref{spind:quartic-middle}.
Use the same inverse-factor multiplicity module on these quotients,
as in the proof of Proposition~\ref{spind:relative-assembly}.
Its intertwining factors cancel on both sides, so Clifford induction
gives the comparison on \(I,M\). Composition with one associated
model at each shared character then gives
\(f_s=f_{I,M}\circ f_{L,I}\circ f_{X,L}\) with all mixed functions
and centralizing scalars. Lemma~\ref{spind:quartic-middle} supplies
the unique eligible orbit and exhausts \(\mathcal X_M(s)\);
Proposition~\ref{spind:clifford-transfer} preserves the degree cut.
\end{proof}

\begin{corollary}
\label{spind:sign-free-odd}\leavevmode\hypertarget{work-D685}{}
Let \(q\) be odd, \(n\ge5\), and
\(X=\operatorname{Spin}_{2n}^\epsilon(q).\)
Suppose that \(p\nmid q\) is odd and \(s\in\mathbf X^{*F}\) is eligible with natural lift \(\widetilde s\) having no eigenvalues in \(\{1,-1\}\). Let \(\mathbf S\) be the Sylow \(d\)-torus for the correspondence and set \(M=\N_{\mathbf X}(\mathbf S)^F\). Then, the correspondence on \(\mathcal E(X,s)\) and \(\mathcal X_M(s)\) satisfies {\rm \hyperref[eq:triple]{\(\succeq_c\)}} for the natural overgroups.
\end{corollary}
\begin{proof}
If \(\widetilde s\) has spectrum \(\{i,-i\}\), Proposition~\ref{spind:quartic-complete} gives the comparison for odd \(n\). If \(2\mid n\), it follows from Lemma~\ref{spind:quartic-even-branches}. Otherwise, let \(\mathbf L^*\) be the proper Levi for \(s\) in \citeby[Proposition~7.3, Step~1]{FeitMS}. If the scalars on pairs \(\{x,x^{-1}\}\) are independent, \(\mathbf L^*\) has only oriented blocks. Thus, for \(s\), Corollary~\ref{spind:uniform-toral-series} gives \(\succeq_c\).
With the fixed torus of \(s\), the action of \(-\widetilde s\) is \(\{x,x^{-1}\}\mapsto\{-x,-x^{-1}\}\). Each orbit \(\mathcal O_j\) of size \(2\) gives an oriented half of dimension \(2b_j\) in the balanced block. If \(\{x,x^{-1}\}\) is fixed, \(x=-x^{-1}\). Hence, the residual orthogonal space \(Y\) has spectrum in \(\{i,-i\}\) for \(\widetilde s\) and rank \(a=n-2\sum_j b_j<n\). If \(a\le3\), then Theorem~\ref{spind:uniform-low-residue} gives the comparison on \(\mathbf L^*\) and its image in \(\mathbf X^*\), including \(D_3=A_3\). If \(a\ge4\) and \(p\nmid|\operatorname{Spin}(Y)^F|\), take the identity comparison on \(\operatorname{Spin}(Y)^F\). Otherwise, the comparison for odd \(a\) is Proposition~\ref{spind:quartic-complete}, and for even \(a\) it is Lemma~\ref{spind:quartic-even-branches}. The map \(\operatorname{Spin}(Y)^F\to\mathrm{PSO}(Y)^F\) has kernel order \(2^c\) and image index \(2^{c'}\) for integers \(c,c'\ge0\). Thus, the odd-\(p\) degree condition passes to \(\operatorname{Spin}(Y)^F\).

On the determinant cover for \(V_j\), the values at \(z_0\) agree by Proposition~\ref{spind:uniform-parent-descent}. Thus, the \(V_j\)-tensors on the quotient by \(\langle z_0\rangle\) are paired by Proposition~\ref{spind:uniform-projected-middle}. On each \(V_j\ne0\), choose \(u_j\) with \((u_j\widetilde s u_j^{-1})|_{V_j}=-\widetilde s|_{V_j}\). On the balanced \(V_j\), the product centralizer of \(\widetilde s\) is connected. Thus, by Lang's theorem, \((u_j)_j\) has a rational correction \(u\). Thus, for the factor projection \(\pi_{\rm fac}\) of Lemma~\ref{spind:fibre}, the fibre is \(\pi_{\rm fac}^{-1}(\pi_{\rm fac}([s]))=\{[s]\}\). For the transporter and radical at \([s]\), take Corollary~\ref{spind:uniform-toral-series}. Thus, on \(X,M\), the two inductions give \(\succeq_c\) by Proposition~\ref{spind:relative-assembly}.
\end{proof}

\subsectionanchor{spind:exchanged-symbols}
With \(X=\operatorname{Spin}_{2n}^{\epsilon}(q)\) and \(q\) odd, we let \(z_0\) generate the kernel of \(\pi_{\rm nat}:X\to\operatorname{SO}_{2n}^{\epsilon}(q)\). Suppose that \(p\mid |X|\) is odd and \(p\nmid q\). Put \(d=\operatorname{ord}_p(q)\), \(e=\operatorname{ord}_p(q^2)=d/(2,d)\), and \(\tau=1\) for odd \(d\) and \(\tau=-1\) for even \(d\). Thus, \(n=ew+R\) for \(w\) active blocks of dimension \(2e\) and sign \(\tau\), with \(R<e\) or \(R=e\) with residual sign \(-\tau\). Given \(v_p(|X|)\), Lemma~\ref{spind:even-base} takes the factors \(q^n-\epsilon\) and \(q^{2j}-1\) for \(1\le j<n\), also valid for odd \(q\). Since \(|\ker\pi_{\rm nat}|=2\), the block Sylow group lifts through \(\pi_{\rm nat}\). In the Sylow group \(P\), let \(Q\) be the toral base. Thus, \(\mathbf S\) is the product of the central \(d\)-parts of the block tori. The \(Q\)-weights other than \(1\) determine the active tori. Hence, \(K=\Cen_X(Q)=\Cen_{\mathbf X}(\mathbf S)^F\) and \(M=\N_X(Q)=\N_{\mathbf X}(\mathbf S)^F\). Write \(T_{\rm act}\) for the finite active torus. Thus, \(U_Q=O_{2'}(T_{\rm act})\). In particular, \(U_Q\) contains the \(\ell\)-part of \(T_{\rm act}\) for each odd prime \(\ell\ne p\).

\begin{lemma}
\label{spind:faithful-sign}\leavevmode\hypertarget{work-D636}{}
Let \(s\) label a rational series of \(X\) or an eligible series of \(K\) below a character of \(M\). Take a natural lift \(t\in\mathrm{SO}_{2n}(\overline{\F}_q)\) of \(s\). Then, the central character \(\kappa\) has \(\kappa(z_0)=-1\) exactly when \(F^*(t)=-t\). In that case, \(F^*(V_+)=V_-\) and \(F^*(V_-)=V_+\) for the eigenspaces \(V_\pm=\ker(t\mp1)\). For an active eigenvalue coordinate
\phantomsection\label{spind:active-fourth}
\(\xi\), \(\xi^{q^e-\tau}=(-1)^e\). \(U_Q\) acts trivially exactly when \(\xi_{2'}=1\) for each \(\xi\), with odd part \(\xi_{2'}\).
\end{lemma}
\begin{proof}
Choose a rational maximal torus \(\mathbf T_{\rm ad}^*\) containing \(s\), with inverse image \(\mathbf T_{\rm so}^*\). By \citeby[Proposition~2.2.20, \S\S2.4.4--2.4.5 and Lemma~2.5.7]{GeckMalle}, \(\kappa(z_0)=1\) exactly when \(s\) has a lift in \((\mathbf T_{\rm so}^*)^{F^*}\). Since \(F^*(-t)=-F^*(t)\), either lift is rational exactly when \(F^*(t)=t\). This also gives the result for \(K\) on a maximal torus of \(K\). If \(\chi\in\Irr(M)\) lies above \(\theta\in\Irr(K)\), \(\chi(z_0)/\chi(1)=\theta(z_0)/\theta(1)\). For \(m\in M\), the constituents \(\theta,\theta^m\) give the ambient rational class \([s]\).

Suppose that \(F^*(t)=-t\). If \(t v=\pm v\), \(tF^*(v)=\mp F^*(v)\). Thus, \(F^*(V_\pm)=V_\mp\). On an active cycle of length \(e\), we write \(\xi_{j+1}=-\xi_j^{\delta_j q}\) for \(0\le j<e\), with \(\xi_e=\xi_0=\xi\) and \(\prod_j\delta_j=\tau\). Since \(q\) is odd and each \(\delta_j=\pm1\), \(\xi=(-1)^e\xi^{\tau q^e}\). This gives the \hyperref[spind:active-fourth]{formula for \(\xi\)}. The central isogenies of tori have \(2^b\) as kernel order and \(2^{b'}\) as image index for integers \(b,b'\ge0\). Hence, the maps give isomorphisms on \(U_Q\) and its dual \(U_Q^*\). \(F^*(t_{2'})=t_{2'}\) since \(F^*(t)=-t\). Thus, the character on \(U_Q\) pairs with the tuple \((\xi_{b,2'})_{b=1}^w\). By perfect duality on \(U_Q\), the action is trivial exactly when \(\xi_{b,2'}=1\) for every \(b\).
\end{proof}

Suppose that \(F^*(t)=-t\). If \(e\) is even, we find \(\tau=-1\) and \(v_2(q^e+1)=1\). Thus, when \(U_Q\) acts trivially, the \hyperref[spind:active-fourth]{formula for \(\xi\)} gives \(\xi=\pm1\). The Frobenius \(F^*\) exchanges their eigenspaces on a block \(W\), so \(\dim(W\cap V_+)=\dim(W\cap V_-)=e\). If \(e\) is odd, we find \(\xi^{q^e-\tau}=-1\). Thus, if \(\xi^4=1\), we find \(v_2(q^e-\tau)=1\) and \(\xi=\pm i\). Conversely, if \(v_2(q^e-\tau)=1\) and \(U_Q\) acts trivially, then \(\xi=\pm i\) for each pair \(\{\xi,\xi^{-1}\}\). On the residual space \(V_0\), we write \(t_0=t|_{V_0}\). Consequently, \(t^4=1\) exactly when \(U_Q\) acts trivially, \(v_2(q^e-\tau)=1\) for odd \(e\), and \(t_0^4=1\).

Write \(X_0=\operatorname{Spin}(V_0)^F\). The central product map to \(K\) on the active torus and \(X_0\) gives \(t\mapsto t_0\) on dual tori. Thus, restriction to \(X_0\) gives the label \(t_0\). For either lift \(t\) and every isometry conjugate \(t_0'\) of \(t_0\), the number \(c_0=\tfrac12\dim\ker(t_0^2+1)=\tfrac12\dim\ker((t_0')^2+1)\) is fixed. At \(R=0\), we put \(c_0=0\). If \(t^4=1\) and both \(V_+,V_-\) occur, then \(\dim V_+=\dim V_-\) by \(F^*(V_+)=V_-\). Also, \(1=\det t=(-1)^{\dim V_-}\), since each quartic pair contributes \(1\). Thus, we put \(\dim V_+=\dim V_-=2a\) and \(n=2a+c\) for \(c\) quartic pairs. Consequently, the shapes are \(\mathrm I(a,a)\) for \(c=0\) and \(\mathrm Q(a,c)\) for \(c>0\) by \citeby[Lemma~7.16]{FeitMS}.

\begin{lemma}
\label{spind:exchanged-parent}\leavevmode\hypertarget{work-D630}{}
Let \(B=B_AH\) be the central product of \(B_A\) and the residual factor \(H\). Put \(M_0=\ker a_B\cap\ker d_B\) for the determinant bit \(a_B\) and rational boundary bit \(d_B\). Thus, we find \(J=H\cap M_0\). Suppose that \(B_A\) meets the sign classes in \(B/M_0\) and \(\vartheta_A\lambda|_{B_A}=\vartheta_A\) for the corresponding \(\lambda\in\Irr(B/M_0)\). For a constituent \(\nu\in\Irr(M_0)\) of the full parent, we put \(\mathcal O_\nu=\{\theta\in\Irr(J):\langle\nu|_J,\theta\rangle_J>0\}\). Then, \(\mathcal O_\nu\) is one \(H\)-orbit and determines the parent on \(H\) up to \(\lambda\in\Irr(B/M_0)\).
\end{lemma}
\begin{proof}
Given \(h\in H\), choose \(b_A\in B_A\) with inverse quotient signs, so \(b_Ah\in M_0\). Since \(b_A\) centralizes \(H\), conjugation by \(b_Ah\) on \(J\) equals that by \(h\). Hence, \(\mathcal O_\nu\) is one \(H\)-orbit by \citeby{Clifford1937}. If \(\theta,\theta'\in\Irr(H)\) share a constituent on \(J\), \(\langle\theta|_J,\theta'|_J\rangle_J>0\). By reciprocity for \(J\le H\), the inner product is \(\sum_{\lambda\in\Irr(H/J)}\langle\theta,\lambda\theta'\rangle_H\). Thus, \(\theta=\lambda\theta'\) for some \(\lambda\in\Irr(H/J)\).
The subgroup \(H/J\) of the abelian \(B/M_0\) gives an extension \(\widetilde\lambda\in\Irr(B/M_0)\) of \(\lambda\). As a character of \(B\), it has \(\widetilde\lambda|_{M_0}=1\) and \(\vartheta_A\widetilde\lambda|_{B_A}=\vartheta_A\). Hence, the twist from \(B/M_0\) fixes \(\nu|_J\) and gives \(\lambda\theta'\) on \(H\). In the full parent \(V_\vartheta\), the constituents on \(M_0\) label primitive central idempotents of \(\operatorname{End}_{M_0}(V_\vartheta)\), with one per \(M_0\)-isotypic summand.
\end{proof}

\begin{proposition}
\label{spind:exchanged-inverse}\leavevmode\hypertarget{work-D635}{}
Suppose that \(n\ge5\), \(a>0\) and \(t^4=1\) with \(F^*(t)=-t\) as in {\rm Lemma~\ref{spind:faithful-sign}}. Thus, both \(V_+,V_-\) are nonzero. If \(2\mid e\), take the model of {\rm Proposition~\ref{spind:exchanged-multiplicity}}. If \(2\nmid e\), take that of {\rm Corollary~\ref{spind:odd-exchange-all}} on \(\mathcal D\). The degree and core tests give \((\Lambda,\lambda)\) in the eligible set. Its image \(\chi_M\in\Irr(M)\) determines \(a,c\) and the rational class of \(s\). Its cover labels \((\mathcal O_\nu,\eta)\) for \(\nu\in\Irr(M_0)\) determine \(\Lambda\) and \(\lambda\vdash c\). Thus, the paired idempotents on \(M_0\) select the individual constituents.
\end{proposition}
\begin{proof}
Put \(A=v_p(q^e-\tau)\). For \(b\) active blocks and their permutations in \(\mathfrak S_b\), by Lemma~\ref{spind:even-base}, we obtain the valuation \(f(b)=bA+v_p(b!)\). Since \(A>0\), \(f\) is strictly increasing. \(f(u+v)-f(u)-f(v)=v_p\binom{u+v}{u}\ge0\). On \(V_+\) over \(q^2\), the block periods are \(e\) if \(e\) is odd and \(j\) if \(e=2j\). Thus, on \(V_+\oplus V_-\) the ranks are \(2e,e\), respectively. For the rank-\(c\) factor \(A_c\) of sign \(\tau_A\), the period \(\operatorname{ord}_p(\tau_A q)\) is \(e\) if \(e\) is odd and \(\tau_A=\tau\), and \(2e\) otherwise. The valuation for \(b\) blocks in either factor is \(f(b)\), by the factors of \(q^{2e}-1\). A block of rank \(2e\) has sign \(\tau^2\) and valuation \(f(1)<f(2)\). Thus, a block of rank \(2e\) prevents the inclusion of \(P\). By Lemma~\ref{spind:even-base}, rank \(R\) contributes no block for \(R<e\) or \(R=e\) with sign \(-\tau\).

\hypertarget{work-D632}{}If \(e=2j\), then \(d=4j\) and the active blocks lie in \(V_+\oplus V_-\). Thus, \(a_0=a-jw\), \(c_0=c\) and \(R=2a_0+c\), with split residual form at \(R=e\). If \(e\) is odd, then \(\tau_A=\tau\) and the active blocks lie in \(A_c\), by Lemma~\ref{spind:odd-exchange-degree}. In that case \(a_0=a\), \(c_0=c-ew\) and \(R=2a+c_0\), with sign \(-\tau\) at \(R=e\). Hence, \(c_0\) determines \(c\) and \(a=(n-c)/2\). In particular, \(c=0\) occurs only for even \(e\).

Let \(b\) be the available block count and \(w\) the weight of \(\eta\). If \(e=2j\), the cohook degree formula of \citeby[\S13.8]{ExcCarter} gives \(v_p(u(1))=(b-w)A+v_p(b!/w!)+v_p(\eta(1))\) for the unipotent label \(u\). If \(2\nmid e\), the formula is Lemma~\ref{spind:odd-exchange-degree}. Since \(w\le b\) and \(A>0\), the valuation is zero exactly when \(w=b\) and \(p\nmid\eta(1)\). Thus, with \(R\) and the stated sign, the labels \(\eta\) are exactly those with \(p\nmid\eta(1)\). The other factor has \(p'\)-order.
In the even case \(e=2j\), the label is \(\eta\in\Irr(C_{2j}\wr\mathfrak S_w)\) and the core \(\Lambda_0\) is the \(j\)-cocore. If \(c>0\), \(a_0<j\). If \(c=0\) and \(a_0=j\), the residual sign is \(+1\) and the half-defect \(h_0\) is even. A further \(j\)-cohook would give rank \(0\) with half-defect \(h_0\pm1\). Since the rank is at least \((h_0\pm1)^2\ge1\), no such move exists. Hence, \(\Lambda_0\) is a \(j\)-cocore.

\hypertarget{work-D631}{}Write the ordered symbol as \(\Lambda=(L_0,L_1)\). Shift both rows to total length \(2m\) with \(m=a+2j(w+1)\). For normalized length \(2m'\), one row \(C\) has \(0\notin C\), so rank \(a\) is at least \(h^2+m'-|h|\) for half-defect \(h\). Thus, \(m'\le a\) and each row gains at least \(2j(w+1)\) initial beads. Given \(r\bmod j\), the runners are
\(R_{r,\ell}=\{u\ge0:r+ju\in L_{\ell+u\bmod2}\}\quad(\ell=0,1).\)
By Bessenrodt--Gramain--Olsson, Theorem~5.4, the \((j,1)\)-twist maps a \(j\)-cohook to the move \(u\mapsto u-1\) on \(R_{r,\ell}\). Thus, the packed runners of \(\Lambda_0\) and the gap partitions on \(R_{r,\ell}\) recover \(\Lambda\). The row exchange maps \(R_{r,0}\) to \(R_{r,1}\), so the colour \(k\in\mathbb Z/(2j)\) becomes \(k+j\). Hence, \(\eta\) becomes \(\eta\varepsilon_W\) for the linear character \(\varepsilon_W\) with value \(-1\) on each cyclic generator and \(1\) on permutations.

If \(\Lambda_0\) has unequal rows, fix parent \(P_0\) for an order, and \(P_1\) for the other. The orbit \(\mathcal O_\nu\) from Lemma~\ref{spind:exchanged-parent} gives \(\{(\eta,P_0),(\eta\varepsilon_W,P_1)\}\). In the orientation \(P_0\) we read the quotient \(\eta\), changing colours by \(k\mapsto k+j\) if the representative is \((\eta\varepsilon_W,P_1)\). Thus, \((\Lambda_0,\eta)\) in order \(P_0\) determines \(\Lambda\). If \(\eta\varepsilon_W\ne\eta\), the other orbit \(\{(\eta\varepsilon_W,P_0),(\eta,P_1)\}\) gives a different \(\Lambda\), since row exchange reorders \(\Lambda_0\). If the rows of \(\Lambda_0\) are equal, the orbit \(\{\eta,\eta\varepsilon_W\}\) determines \(\Lambda\) up to row order, also for \(\Lambda_0=\varnothing\). Then, \(\eta=\eta\varepsilon_W\) exactly when \(\Lambda\) has equal rows. Since \(c=c_0\), we recover \(\lambda\vdash c\) directly.

At \(R=0\), the active group is restricted to \(M_{\emptyset}=\ker d_A\cap\ker a_A\) for the rational boundary \(d_A\) and parity \(a_A\). Let \(V_\eta\) afford the active parent of degree \(2^w\eta(1)\). Thus, the self-twist operators \(S,T\) in Proposition~\ref{spind:exchanged-multiplicity} satisfy \(S^2=T^2=1\) and \(ST=(-1)^wTS\). The quotient inner product gives \(\dim\mathcal C_{M_{\emptyset}}=4\) for \(\mathcal C_{M_{\emptyset}}=\operatorname{End}_{M_{\emptyset}}(V_\eta)\), with basis \(1,S,T,ST\) in the four twist spaces. If \(w\) is even, \((1\pm S)(1\pm T)/4\) are its primitive central idempotents. Thus, \(V_\eta|_{M_{\emptyset}}\) has four constituents. If \(w\) is odd, \(\mathcal C_{M_{\emptyset}}\cong M_2(\mathbb C)\). Consequently, \(V_\eta|_{M_{\emptyset}}\) has one constituent of multiplicity \(2\), with central idempotent \(1_{\mathcal C_{M_{\emptyset}}}\). If \(R>0\), the determinant and volume parity is \(h\equiv h_0+w\pmod2\). The active field exponent is \(jw=a-a_0\).

If \(2\nmid e\), the orthogonal factor has label \(\Lambda\). Since \(|\rho|=c_0<e\), the partition \(\rho\) is an \(e\)-core. The ordered \(e\)-quotient of \(\eta\in\Irr(C_e\wr\mathfrak S_w)\) and the core \(\rho\) determine \(\lambda\) at fixed charge. \(\eta\) is independent of the residual orientation \(P_0,P_1\). For the connected torus \(\mathbf T_b\) on block \(b\), Lang's theorem gives \(j_b\in\mathbf T_b\)\hypertarget{work-D634}{} with the chosen boundary over \(-I\). Thus, \(j_bj_c=j_cj_b\) for every pair \(b,c\). In corresponding signed bases take \(j_A=\prod_b j_b\). Its boundary is the volume \(\omega_A\), and \(j_A^2\in B_A\). Thus, whenever \(\pi\in\mathfrak S_w\), \(\pi j_A\pi^{-1}=j_A\). On \(C_e\wr\mathfrak S_w\), conjugation by \(j_A\) is trivial. Thus, the weight extension \(\widehat\theta_A\) changes by a linear \(\nu_A\in\Irr(C_e\wr\mathfrak S_w)\), with \(\nu_A|_{\mathfrak S_w}=1\). Since \(j_A^2\in B_A\), its conjugation fixes \(\vartheta_A\). Thus, Clifford induction for \(\vartheta_A\) gives \(\nu_A^2=1\). \(\operatorname{ord}(\nu_A|_{C_e})\mid e\). Since \(e\) is odd, \(\nu_A|_{C_e}=1\) and so \(\nu_A=1\). Thus, \(\omega_A\) with the residual lift fixes \(\eta\), also for \(\rho=\varnothing\). Both orientations of nondegenerate \(\Lambda\) occur over \(\eta\). If \(\Lambda\) is degenerate, its orbit includes \(\chi_+,\chi_-\) on the spin group.

\hypertarget{work-D633}{}Finally, put \(\epsilon=(-1)^v,\allowbreak\; r_0=(q-1)/2\bmod2,\allowbreak\; l_2=(q^2-1)/8\bmod2\), and \(t_1=v+cr_0\bmod2\). By Lemma~\ref{spind:faithful-sign}, the faithful case has \(y=1\) in \citeby[(7.16) and (7.24)]{FeitMS}. If \(t_1=1\), the two cocycles \(x=0,1\) represent one rational class by \citeby[(7.17)]{FeitMS}. If \(t_1=0\), the classes \([s_0],[s_1]\) are distinct. The central character at \(\omega_V\) is \(\kappa_x(\omega_V)=(-1)^{x+ar_0+cl_2}i^c\) by \citeby[(7.24)]{FeitMS}. Thus, \(\kappa_0(\omega_V)=-\kappa_1(\omega_V)\), independently of \((\Lambda,\lambda)\). Since the characters on \(X,M\) agree at \(\omega_V\), the values of \(a,c\) and \(\kappa_x(\omega_V)\) determine \(x\). If \(\sigma(i)=i^b\) and \(t_1=0\), then \(\sigma\) acts by \(x\mapsto x+c(b-1)/2\bmod2\). Finally, on \(\mathcal O_\nu\) from Lemma~\ref{spind:exchanged-parent}, the idempotents of \(\operatorname{End}_{M_0}(V_\vartheta)\) project onto the constituents of \(\vartheta|_{M_0}\).
\end{proof}

\subsectionanchor{spind:exchanged-operators}

\begin{lemma}\label{spind:four-space-source}
Set \(d=4j\) as in {\rm Proposition~\ref{spind:exchanged-inverse}}. Thus, we write \(q=r^f\) with \(r\) prime and field map \(F_r(x)=x^r\) on coordinates. For a primitive \(r\)-th root \(\zeta_r\) and \(\sigma\in\HH\), we put \(\sigma(\zeta_r)=\zeta_r^b\) and \(\varepsilon_\sigma=(b/r)\). Since \(4j\mid p-1\), \(\HH\) fixes \(\mu_{4j}\). \(\varepsilon_\sigma\) is determined by the action on \(\zeta_r\).
Given a degenerate symbol \(\Lambda\), induction of \(\Delta\boxtimes\Delta\) on the two blocks gives \(\Delta_4\) on the determinant cover \(C_4\). The field multiplier of \(\Delta_4\) under \(\HH\) is \(1\), and its scalar at \((-I_4,1)\) is \(1\). \(\Delta_4\) extends across the volume lift \(h_4\), with \(\rho_4(h_4)=I\) and field multiplier \(1\).
\end{lemma}
\begin{proof}
On an isotropic \(m\)-space, we put \(C_m=\{(A,t):A\in\mathrm{GL}_m(q),\ t\in\overline{\F}_r^\times,\ t^2=\det A\}\). The projection \(\pi_m:C_m\to\mathrm{GL}_m(q)\) has kernel \(\langle z\rangle\) with \(z=(I,-1)\). Since \(\operatorname{diag}(A,A^{-T})\) has Clifford norm \(\det A\), the lift in \(C_m\) has coordinate \(t\) with \(t^2=\det A\). Write \(A=ts\) on \(C_2\), with \(s\in\mathrm{SL}_2(\overline{\F}_r)\). Thus, \(F_q(s)=t^{1-q}s\) since \(F_q(A)=A\). Take \(\Delta\) on \(C_2\) from the cuspidal Weil source \(W_{\rm Weil}\) with its quartic torus character. Write \(k=(r-1)/2\bmod2\) and \((-1)^{z'}=-\eta_q(-1)\) with \(z'\in\{0,1\}\). Thus, \(z'+kf\equiv1\pmod2\).

On the Weil parent \(W_{\rm Weil}\) of Lemma~\ref{spinb:weil-rank-one}, the sign is \(J\) and the field map is \(B\). Let \(T_\sigma\) give the semilinear equivalence for \(\sigma\). Thus, the relations are \(J^2=1\), \(BJ=JB\) and \(B^f=J^{z'}\). \(T_\sigma B T_\sigma^{-1}=\varepsilon_\sigma^{z'}B\) and \(T_\sigma J T_\sigma^{-1}=\varepsilon_\sigma^f J\).
Under \(F_r(t)=t^r\), the quartic character gains the factor \(\delta(t)^k\), where \(\delta(t)=t^{q-1}\). Since \(t,s\) both give \(\delta(t)\), the field map on \(\Delta\) is \(B_C=J^kB\). Consequently, \(B_C^f=J\) and \(B_C^{2f}=1\), with \(T_\sigma B_C T_\sigma^{-1}=\varepsilon_\sigma B_C\). The factor \(J^k\) also occurs when \(\varepsilon_\sigma^{z'}=1\).

In \(C_4\), the block Levi has cover \((C_2\times C_2)/\langle(z,z)\rangle\) with root \(t=t_1t_2\). Thus, the cover acts on \(\Delta\boxtimes\Delta\). On \(U\), the lift \((u,1)\) acts by \(I\). After induction to \(C_4\), we obtain \(\mathcal I_4\). Choose \(\kappa\in\Irr(T_{\rm sq})\), where \(T_{\rm sq}=\mu_{2(q-1)}\) and \(\kappa(-1)=-1\). Then, \((A,t)\mapsto\kappa(t)^{-1}\chi_\Delta(A,t)\) gives a character \(\pi\) of \(\mathrm{GL}_2(q)\). Since \(\Delta^{U_2}=0\) for \(U_2=\{(u,1):u\in\mathrm{GL}_2(q)\text{ upper unitriangular}\}\), the character \(\pi\) is cuspidal. By \citeby{Green}, \(\pi\boxtimes\pi\) gives two Harish--Chandra constituents on \(\mathrm{GL}_4(q)\), each of multiplicity \(1\), with labels \((2),(1,1)\). Their degrees have ratio \(q^2\), the ratio of degrees of \(\operatorname{St}\) and \(1\) in \(\mathrm{GL}_2(q^2)\). Hence, the smaller constituent \(\chi_{\min}\) has label \((2)\), and \(\Delta_4\) has character \((A,t)\mapsto\kappa(t)\chi_{\min}(A)\). Indeed, the source space of \(\mathcal I_4\) carries the common twist \(\kappa(t_1t_2)\).

On \(\mathcal I_4\), the field map acts by \(F_r\) on cosets and \(B_C\otimes B_C\) on \(\Delta\boxtimes\Delta\). Under \(T_\sigma\otimes T_\sigma\), the multiplier is \(\varepsilon_\sigma^2=1\). Since the two summands of \(\mathcal I_4\) have different degrees and multiplicity \(1\), the smaller summand \(\Delta_4\) is \(F_r\)-stable. Write \(B_4\) for the field map on \(\Delta_4\) and \(\rho_4\) for its representation. Thus, \(B_4^{2f}=1\). Since \(F_q(A,t)=(A,\eta_q(\det A)t)\) and \(\rho_4(z)=-I\), \(B_4^f\rho_4(A,t)B_4^{-f}=\eta_q(\det A)\rho_4(A,t)\). Given \(x\in\F_q^\times\), the two scalar actions on \(\Delta\boxtimes\Delta\) give \(\rho_4(xI_4,x^2)=\eta_q(x)^2I=I\). In particular, \(\rho_4(-I_4,1)=I\).

Choose \(\gamma^{q-1}=-1\) and put \(h_4=(\gamma I_4,\gamma^2)\). The element \(h_4\) centralizes \(C_4\), and \(F_q(h_4)h_4^{-1}=(-I_4,1)\). \(\gamma^2,\gamma^{r-1}\in\F_q^\times\), with \(h_4^2=(\gamma^2I_4,(\gamma^2)^2)\) and \(F_r(h_4)h_4^{-1}=(\gamma^{r-1}I_4,(\gamma^{r-1})^2)\).
Since both elements act by \(I\) on \(\Delta_4\), we set \(\rho_4(h_4)=I\) for the extension with field multiplier \(1\). In the ambient Levi choose \(h_R\) with residual boundary \(\omega_R\). Thus, the diagonal lift is \(h_4h_R\) with boundary \((-I_4,1)\omega_R\).
\end{proof}

For the degenerate flag of type \(\mathrm I(2,2)\), we choose a maximal isotropic space \(W_{\rm max}\) over \(\F_r\) in the designated family. By Lemma~\ref{spind:four-space-source}, \(\Delta_4\) has label \(1\) on the remaining \(\mathrm{GL}_2(q^2)\). Thus, \(L_{\rm sp}\) is the rational spin Levi. Since \(B_4^f\) gives the determinant twist, the spaces \(E_\pm=\ker(B_4^f\mp I)\) afford the two constituents on \(L_{\rm sp}\). Thus, a lift \(g\) of nonsquare determinant satisfies \(gE_\pm=E_\mp\). By \citeby[Proposition~7.41]{FeitMS}, proper-isometry induction for \(E_\pm\) gives \(\chi_\pm\), each of multiplicity \(1\). The proper parent \(\chi_{\rm pr}\) has spin restriction \(\chi_++\chi_-\) by transitivity. \(\omega_V\) acts by \(+1\) and \(h_4\) fixes \(W_{\rm max}\).

The graph automorphism \(g_{\rm gr}\) exchanges the two families at \(W_{\rm max}\) and satisfies \(g_{\rm gr}(\omega_V)=z_0\omega_V\). Hence, \(\chi_{\rm pr}^{g_{\rm gr}}\) has scalar \(-1\) at \(\omega_V\). By \citeby{Clifford1937}, induction of \(\chi_{\rm pr}\) across \(g_{\rm gr}\) is irreducible. Its spin constituents are \(\chi_+,\chi_-,\chi_+^{g_{\rm gr}},\chi_-^{g_{\rm gr}}\). Each preceding pair of boxes has \(R>0\), so the incidence actions of \citeby[Lemma~7.19 and Proposition~7.20]{FeitMS} carry \(B_4,h_4\) and the common scalar at \(z_0\). Thus, each pair adds \(0\) to the field exponent.

\begin{lemma}
\label{spind:fixed-colour-operator}
Let \(\Lambda=(B_\xi,B_\xi)\) have rank \(a>0\). Then, the active parent \(\vartheta_A\) for \(e=2j\) extends across the volume diagonal \(d_A'\) in its stabilizer, with coefficient multiplier \(1\) at \(d_A'\).
\end{lemma}
\begin{proof}
Since the rows of \(\Lambda\) are the beta sets \(B_\xi\), by Proposition~\ref{spind:exchanged-inverse}, \(R_{k,0}=R_{k,1}\) for \(0\le k<j\). Thus, the core is \((B_{\xi_0},B_{\xi_0})\) for \(\xi_0=\operatorname{core}_j(\xi)\). The quotient repeats \(\operatorname{quot}_j(\xi)\) twice. Put \(u=(|\xi|-|\xi_0|)/j\). Hence, \(w=2u\) and \(\eta\varepsilon_W=\eta\). Given \(\theta\in\Irr(C_j\wr\mathfrak S_u)\) with label \(\operatorname{quot}_j(\xi)\), wreath induction gives \(\eta(1)=\binom{2u}{u}\theta(1)^2\). Thus, the degree test \(p\nmid\eta(1)\) for the fixed labels is \(p\nmid\binom{2u}{u}\theta(1)\).

Let \(\theta_A\in\Irr(T_A)\) be the active weight and \(I_A\) its inertia group. The alternating diagonal \(d_A'\) has boundary \(\omega_A\), the active volume. Since \(jw\) is even, \((d_A')^2=1\), and \(F_r(d_A')=d_A'\). For the exponents \(n_b\) of rotations in \(I_A\), the parity is common. Thus, \(\sum_b n_b\equiv0\bmod2\) since \(w=2u\). \(d_A'I_A(d_A')^{-1}=I_A\). Given any squared rotation \(r_b^2\), conjugation by \(d_A'\) contributes the sign of \(\theta_A\) on block \(b\). \(d_A'x(d_A')^{-1}=x\) for \(x\in T_A\cup\mathfrak S_w\). On \(r_1\cdots r_w\), it contributes \(\omega_A\) with \(\theta_A(\omega_A)=1\) from the \(w\) blocks. Thus, the quotient twist is \(\varepsilon_W\) and the square root on \(r_1\cdots r_w\) is fixed.

Since \(\eta\varepsilon_W=\eta\), the colours in \(W=C_{2j}\wr\mathfrak S_w\) \(t,t+j\) carry equal partitions. Let \(w_{\rm col}\in\mathfrak S_w\) exchange the blocks for \(t,t+j\), with \(w_{\rm col}^2=1\). Let \(S_{\rm col}\) exchange their Specht factors. Thus, for \(f\) in the induced model of \(\eta\), choose \(X_Af(g)=\varepsilon_W(g)S_{\rm col}f(w_{\rm col}^{-1}g)\). This gives the twist \(\eta\varepsilon_W\), and \(X_A^2=1\) since \(\varepsilon_W(w_{\rm col})=1\). The coefficients of \(X_A\) lie in \(\Q(\zeta_{2j})\), so they are fixed under \(\HH\). On the source space for \(I_A\), we have that the field operator \(P_A\) is scalar on the wreath factor \(V_\eta\). Thus, \(X_AP_A=P_AX_A\), with the square on \(r_1\cdots r_w\) fixed. Since \(d_A'\) acts by \(X_A\), induction in stages extends \(\vartheta_A\). For the boundary sign operator \(S_A\) and volume operator \(U_A\), its relations are \(X_A^2=1\), \(X_AS_AX_A^{-1}=U_AS_A\) and \(X_AU_AX_A^{-1}=U_A\). Thus, the boundary action of \(d_A'\) multiplies \(S_A\) by \(U_A\).
\end{proof}

\begin{proposition}
\label{spind:exchanged-multiplicity}
Let \(q=r^f\) be odd and \(N=\operatorname{Spin}_{2n}^{\epsilon}(q)\), with \(n=2a+c\ge5\) and \(a>0\). Suppose that \(p\ne r\) is an odd divisor of \(|N|\) and \(\operatorname{ord}_p(q)=4j\). In the faithful series \(Q(a,c)\) for \(c>0\) or \(\mathrm I(a,a)\) for \(c=0\), we choose the eligible \((\Lambda,\lambda)\) of {\rm Proposition~\ref{spind:exchanged-inverse}}. Then, for \(M=N_N(Q)\), we have that the marked pairs \((\chi,\psi)\) at \(N,M\) give the relation \(\succeq_c\) on their natural triples. Conversely, \((\Lambda,\lambda)\) at \(N\) is recovered by {\rm Proposition~\ref{spind:exchanged-inverse}} from \(\psi\).
\end{proposition}
\begin{proof}
Put \(b=|\operatorname{core}_2(\lambda)|\) for \(c>0\), and \(b=0\) otherwise; set \(b_2=(c-b)/2\) and \(f_2=2^{v_2(f)}\).
\hypertarget{even-exchanged-staircase}{}Lemma~\ref{red:field-root-normalization}, with \(m=4\), gives \(4f_2\mid p-1\) and \((\mu_{4f_2})^f=\mu_4\), and \(\HH\) fixes these roots.
For cuspidal rank \(s^2\), \(s\ge2\), use the \hyperlink{higher-staircase-field}{staircase construction} from \cite[Proposition~7.30, Steps~3--5]{FeitMS}: its multiplicity-one source \(V_{\rm st}\) is irreducible on \(B_\Delta\), with reductive model over \(\Q(i)\). Write \(w^2=z_0^{Q_b}\), \(\tau=s+b\bmod2\), and \(w_B=wu_0^\tau\), for a perpendicular unit vector \(u_0\). Its source scalar has \(\kappa^2=(-1)^{Q_b+\tau}\). Choose \(\alpha^f=\kappa^{-1}\), \(\beta^f=i^\tau\) in \(\mu_{4f_2}\). These roots are \(\HH\)-fixed, so their coefficient ratios contribute no \(Q_b\)-term. For \(\sigma(\zeta_r)=\zeta_r^{b_\sigma}\), the half-grading lift \(x_\sigma\) restores the source and has \(F_r(x_\sigma)x_\sigma^{-1}=z_0^{s(1-\varepsilon_\sigma)/2}\). Induction absorbs this boundary and the volume coset restores either \(w_B\)-extension. Since \(z_0=-1\), the resulting character satisfies \(\nu_\sigma|_{P_{\rm pin}}=1\), \(\nu_\sigma(b_F)=\varepsilon_\sigma^s\), with native relations \(b_F^{2f}=w^{-2}\), \((b_F^fw)^2=1\), including \(b=0\).

\hypertarget{work-D373}{}For cuspidal ranks \(s^2,u^2\), \(s,u\ge2\), put \(c_2=b\) and \(w=(s^2-u^2)/j\). Along the rim-domino chain from \(b\) to \(c\), the sign of rank \(2u^2+c'\) is constant. An allowed endpoint \(2u^2+c=2j\) has \(2u^2+c'<2j\) earlier; the common quotient \(\eta\) therefore gives eligible labels by Proposition~\ref{spind:exchanged-inverse}. At \(b=0\), start with \(\mathrm I(s^2,s^2)\), \(\mathrm I(u^2,u^2)\), with positive residue \(u^2\).

For one domino, use \(W_+=\langle e_1,f_2\rangle\), \(W_-=\langle f_1,e_2\rangle\) in \(V_c\), with \(e_1,e_2\) a Hermitian hyperbolic pair in unitary type. By \cite[Proposition~7.25, Step~1]{FeitMS}, \(\mathbf S,Q\) fix these planes, \(U_0=C_U(Q)\), and mixed transports can be corrected there, then any displaced Sylow subgroup restored while the planes stay fixed. Induction therefore preserves \(V_A\). Since \(\xi_1\xi_2^{-1}=1\) on the central torus of \(W_+\), its source group is \((\widehat S_1\times P_R)/\langle(-I,z_0)\rangle\), with residual \(\Phi_R\) at \(\lambda^-\), parity \(0\), and boundary \(d_S+d_R=0\). Take \(\Theta\) of Lemma~\ref{spind:odd-extracted-weil}, quadratic principal for \(q\equiv3\bmod4\), cuspidal for \(q\equiv1\bmod4\). Both central factors act by \(-1\), so \(\Theta\boxtimes\Phi_R\) descends. It has field matrix \(B\otimes B_R\), boundary matrix \(B^f\), \(B^{2f}=1\), and coefficient multiplier \(\varepsilon_\sigma\).
By \cite[Proposition~7.25, Step~2]{FeitMS}, the selected summands have coefficient \(1\) and matched twists under \(\pi_D\); retain both if \(SU_\omega=-U_\omega S\). The normalized volume \(i^n\rho(\omega)\) gains \(i^2=-1\), also for odd \(c\) by unchanged form parity. Thus its eigenspaces pair on the central quotient and each domino adds \(1\) to the field exponent. The exponents are \(s+b_2,u+b_2\), with difference \(jw\bmod2\), since \(s^2-u^2=jw\). The common \(B^f,w\)-actions retain \((b_F^fw)^2=1\).

\hypertarget{work-D380}{}For \(c>0\) even and empty \(2\)-core, stop at \(c'=2\). Put \(t_A=-\eta_q(-1)\), \(S_1=\mathrm{SL}_2(q)\); then \(\operatorname{Spin}_4^+(q)=S_1^2\), \(z_0=(-I,-I)\). On \(V_1\otimes V_2\), the lift has opposite eigenvalues twice, giving adjoint label \((s_1,1)\), with \(s_1\) a toral involution of torus order \(q-t_A\). The second factor carries \(V=1\) for \((2)\), \(V=\operatorname{St}\) for \((1,1)\); \(\gamma_{\rm gr}\) exchanges the two orders. Constants and augmentation on \(\mathbb P^1(\F_q)\) extend \(V\) to \(\widehat S_1\), with scalar \(1\) at \(-I\) and field permutation of order dividing \(f\).
On \(P^+=\{(g_1,g_2)\in\widehat S_1^2:d(g_1)=d(g_2)\}\), the parent from \(\Theta\boxtimes V\) is irreducible: the simultaneous nonsquare diagonal exchanges its two Weil constituents \(\theta_\pm\boxtimes V\). Its graph conjugate has the faithful central scalar in the other factor, also at \(q=3\), so graph induction is irreducible by \citeby{Clifford1937}. Choose an \(F_r\)-fixed lift \(g_{\rm gr}\); its square acts by \(\rho_{P^+}(g_{\rm gr}^2)\). Both cosets consequently retain the source field ratio \(\varepsilon_\sigma\), with finite ratio \(1\) and four distinct spin constituents.

For \(c'>2\), apply \cite[Proposition~7.25]{FeitMS}; at \(c'=4\), choose \(\gamma_{\rm gr}\) on \(W_+,W_-\). On \(C_2=\{(A,t):A\in\mathrm{GL}_2(q),\ t^2=\det A\}\), the source \((A,t)\mapsto\Theta(t^{-1}A)\) is trivial at \((xI_2,x)\). For \(\gamma^{q-1}=-1\), \(h_2=(\gamma I_2,\gamma)\) has boundary \((-I_2,-1)\); its square and field commutator are scalar elements with parameters \(\gamma^2,\gamma^{r-1}\in\F_q^\times\). Thus \(h_2\mapsto I\) satisfies both relations. Coupling with the residual lift gives \(h_2h_R\), finite ratio \(1\), and another factor \(\varepsilon_\sigma\) per plane. The final exponent is \(1+(c-2)/2=b_2\).

For a positive staircase \(\delta_m\), put \(b=m(m+1)/2\), \(\mathbf G_b=\operatorname{Spin}_{2b}\), \(N_b=\mathbf G_b^F\), \(Z=Z(\mathbf G_b)\), \(t=\lceil m/2\rceil\), and \(d_k=2m-1-4k\), \(0\le k<t\). For even \(b\), the faithful cases of \cite[proof of Proposition~7.41, Steps~3--4]{FeitMS} give one source orbit and two irreducible volume sources of degree \(2^{t-2}\). A volume element exchanges them while preserving \(Z\), and the graph \(g_{\rm gr}\) changes the geometric class; induction gives the parent \(\Phi_{\rm st}\) over all four conjugates.

For odd \(b>1\), the alternate rows \(\gamma,\nu\) still satisfy \(\gamma'+\nu'=\delta_m'\), \(|\nu|<|\gamma|\), and \(n(\delta_m)=2n(\gamma)+2n(\nu)+|\nu|\). Thus the truncated-induction calculation of the cited Step~3 gives wave front \((d_0^2,\ldots,d_{t-1}^2)\). Its component group consists of \(F\)-fixed signs \((a_k)\) with \(\prod_k a_k=1\); \(-I\) is trivial on each multiplicity plane. The degree and index polynomials have lowest coefficient of absolute value \(1\), so the total rational-class multiplicity is \(2^{t-1}\), by \cite[Lemma~7.28]{FeitMS} and \cite[Proposition~15.4]{Taylor}. Exchange of the two eigenspaces has determinant \(-1\), so the dual centralizer is connected and \(\widetilde\chi|_{N_b}=\chi\). If \(\Delta\in\F_2^{2t}\) records the determinant bits of orthogonal lines in the multiplicity planes, then \(\mathbf1\cdot\Delta=1\). The volume group \(B_{\rm vol}\) has exponent space \(H_\Delta=\{v:\mathbf1\cdot v=\Delta\cdot v=0\}\), with nondegenerate commutator \(v\cdot v'\), and hence faithful degree \(2^{t-1}\). The lifted rotation torus has lattice \(\{v\in\mathbb Z^t:\sum_kd_kv_k\equiv0\bmod2\}\), is connected, and contains \(Z\). Lang's theorem therefore identifies spin and regular source orbits. The multiplicity sum gives one orbit and an irreducible volume source, also when \(t=1\).

In either parity, the reductive source group \(C\) has \(r'\)-order. Fixing \(i,\zeta_r\) preserves the label and volume character, so its values lie in \(\Q(\zeta_r,i)\cap\Q(\zeta_{|C|})\subseteq\Q(i)\). Apply the irreducible Clifford model of the \hyperlink{higher-staircase-field}{staircase construction} over \(\Q(i)\), with field matrix \(I\). Doubled block sizes give grading exponent \(0\); the \(\HH\)-fixed roots \(\alpha,\beta\) therefore give field ratio \(1\). For odd \(b\), \(\omega\) exchanges the two \(w_B\)-extensions and the parent restricts as \(2\chi\).
For \(b=1\), the spin torus has order \(q+\eta_q(-1)\equiv2\bmod4\), with quadratic character \(-1\) on \(z_0\). A prime-field unit reflection has \((uu_0)^2=z_0\); thus \(\omega\) exchanges the extension scalars \(\pm i\), again giving a unique parent with field ratio \(1\).
For even \(|\lambda^\pm|\), use \(\pi_D\) of \cite[Proposition~7.25]{FeitMS}; for odd sizes, including \(3,1\), connected centralizers and coefficient \(1\) select \(\chi_{\lambda^+},\chi_{\lambda^-}\). Both \(w_B\)-extensions remain on the cover. Each plane contributes \(\varepsilon_\sigma\), giving field ratio \(\varepsilon_\sigma^{b_2}\), also for \(b=0<c\).

\hypertarget{work-D388}{}For an exchanged torus, first let \(c_2=m(m+1)/2>0\). When \(m\ge2\), \cite[(7.32), proof of Proposition~7.40, Step~1]{FeitMS} gives singleton lengths \(a,a+4\) and doubled lengths \(d_k\). Their grading exponents \(h(d)=(d^2-1)/8\) sum to \(1\bmod2\), since \(h(a+4)-h(a)=a+2\) is odd. Thus \(F_r(x_\sigma)x_\sigma^{-1}=z_0^{(1-\varepsilon_\sigma)/2}\). This central boundary preserves the induced finite character \(\Phi_{\rm tor}\) and gives field ratio \(\varepsilon_\sigma\). At \(m=1\), the lengths \(5,1\) give the same parity, and Lemma~\ref{spind:odd-quartic-stair-parent} distinguishes the Whittaker line at \(z_0\).
Choose \(\alpha_{\rm tor}\in\mu_{d_r}\) with \(\alpha_{\rm tor}^f=\kappa_{\rm tor}^{-1}\), where \(\kappa_{\rm tor}\in\mu_4\). This is possible because \((\mu_{d_r})^f=\mu_{4j}\). Since \(d_r\mid p-1\), \(\HH\) fixes this root, \(i\), and the model over \(\Q(i)\). If \(x_\sigma\) exchanges the \(w_B\)-extensions, \(\omega\) restores them before induction to \(P_{\rm pin}\). The normalized Pin volume \(U_\omega\) is \(\HH\)-fixed, so the field ratio remains \(\varepsilon_\sigma\).

For \(c_2=0\) and a negative torus, \(\operatorname{Spin}_4^-(q)=\mathrm{SL}_2(q^2)\). In the odd Weil model of Lemma~\ref{spinb:weil-rank-one}, \(P_r\delta_x=\delta_{x^r}\). A dilation \(D_h\), with \(h^2=b_\sigma\) in \(\F_{r^2}\), gives coefficient equivalence and \(h^r/h=\varepsilon_\sigma\). Since \(D_{-h}=-D_h\), \(P_rD_hP_r^{-1}=\varepsilon_\sigma D_h\); the root \(\alpha_{\rm tor}\) is \(\HH\)-fixed.
For the positive torus, take opposite-parity Weil models \(\Theta_1,\Theta_2\) on \(S_1^2\), with opposite central scalars. On \(E_{\rm bd}=\{(g_1,g_2)\in\widehat S_1^2:d(g_1)=d(g_2)\}\), the signs \(J_i\) and field maps \(B_i\) of Lemma~\ref{spind:odd-extracted-weil} give \(J_1\otimes J_2\). Each eigenspace restricts to a distinct two-element orbit under the simultaneous nonsquare diagonal, hence is irreducible. The relations \(B_iJ_i=J_iB_i\) and coefficient ratio \(\varepsilon_\sigma^{2f}=1\) preserve both eigenspaces; their field ratio is \(\varepsilon_\sigma\). Graph induction adds \(\Theta_2\boxtimes\Theta_1\) with the same ratio. This includes \(q=3\), when the odd Weil constituent has degree \(1\).

For unequal rows, take separate \(1\)-hook chains for \(\Lambda,\Lambda_0\), its \(j\)-cocore, by \cite[Lemma~7.21(i)]{FeitMS}; ordinary induction allows every intermediate weight \(w_x\). The cocharacter \(e_1+e_{x+1}\) gives exchanged lines \(U_+,U_-\) with torus character \(\eta_q\). Use the cuspidal Weil parent selected by Proposition~\ref{spind:odd-exchange-nondegenerate} and its determinant-cover source \(\Delta(A,t)=\omega_T(t)\Theta(t^{-1}A)\), \(t^2=\det A\), from Lemma~\ref{spind:four-space-source}, with \(\omega_T|_{\F_q^\times}=\eta_q\). Its scalar \(-1\) at \((-1,-I)\) permits descent with \(\Phi_R\) modulo \(\langle((-1,-I),z_0)\rangle\); its scalar \(\eta_q(-1)\) at \((-1,I)\) gives volume factor \(-\eta_q(-1)\). The same construction supplies \(B_C=J^kB\), \(B_C^f=J\), \(B_C^{2f}=1\), and coefficient multiplier \(\varepsilon_\sigma\).
The marked permutation of \cite[Proposition~7.22, Steps~1--4]{FeitMS} pairs \(\Lambda_x,\Lambda_{x-1}\) with coefficient \(1\), common central twist and row-order-preserving inverse. Induce \(B_C\otimes B_R\) on the flag cosets. At \(\mathrm I(2,2)\), use the \(e_1+e_3\) plane and inherited graph from \cite[(7.43), Proposition~7.47, Steps~1--2]{FeitMS}.

For half-defect \(h\ge2\), the \(x-h^2\) hooks give exponent \(h+b_2+x-h^2\equiv x+b_2\bmod2\). At \(h=1,0\), the nonsplit and split torus calculations both start at \(1\), so \(x-1\) hooks give the same exponent. For equal rows, \(x\) is even: if \(c>0\), start with pure-partition exponent \(b_2\), and each paired box contributes \(0\) by Lemma~\ref{spind:four-space-source} and \cite[Proposition~7.20]{FeitMS}; if \(c=0\), use the marked \(\mathrm I(2,2)\) endpoint. Thus the global and nonzero residual exponents are \(a+b_2,a_0+b_2\).

For \(e=2j\), use the line stabilizer cover \(P_A\), with \(B_A=\ker d_A\). Lemma~\ref{spinb:even-inertia} gives characters \(\phi_\eta^\pm\) of degree \(2^{w-1}\eta(1)\), for \(\eta\in\Irr(C_{2j}\wr\mathfrak S_w)\), exchanged by the nonsquare diagonal through their \(c_0\)-scalars. They induce the same \(\Phi_{A,\eta}\in\Irr(P_A)\). On \(B_A\langle b_A\rangle\), write \(\widehat\phi_\eta\) for an extension on which \(b_A^fv_A\) acts by \(1\). On a fixed branch the lemma gives coefficient character \(\xi_\sigma\), with \(\xi_\sigma|_{B_A}=1\) and \(\xi_\sigma(b_A)=\varepsilon_\sigma^{jw}\).

If \(\varepsilon_\sigma^{fjw}=-1\), then \(w\) is odd and \(F(\omega_A)=z_0^w\omega_A\) puts the active volume in \(P_A\setminus B_A\). It is \(F_r\)-fixed by \((-i_0)^{2j}E_l=(-1)^jE_l\), \(F_r(E_l)=E_l\), in Lemma~\ref{spinb:negative-lifts}. Conjugation by \(\omega_A\) changes the \(c_0\)-scalar, fixes the even rotations, permutations and \(b_A\), and contributes \(-1=\xi_\sigma(b_A)^f\) at \(b_A^fv_A\). Hence \(\widehat\phi_\eta^\sigma=\widehat\phi_\eta^{\omega_A}\xi_\sigma\). Otherwise \(\widehat\phi_\eta^\sigma=\widehat\phi_\eta\xi_\sigma\). Induction to \(P_A\) therefore gives finite ratio \(1\) and field ratio \(\varepsilon_\sigma^{jw}\) in both cases.

For \(R>0\), put \(h_0=|\operatorname{def}(\Lambda_0)|/2\), \(h=|\operatorname{def}(\Lambda)|/2\), \(t_A=w\bmod2\), \(t_R=h_0+c\bmod2\), and \(t=t_A+t_R=h+c\bmod2\). The \hyperlink{higher-staircase-field}{Pin lift construction} gives models \(R_A,R_R\), parity maps \(a_A,a_R\), and graded action \(R(xy)=R_A(x)U_A^{a_R(y)}\otimes R_R(y)\), with \(U_A=i^{2jw}R_A(\omega_A)\). The factor \(U_A\) supplies the sign \(-1\) when both parities are odd; the models agree at \(z_0\). For \(v=v_Av_R\), the coupled group \(\widetilde M\) is the common kernel of \(a_A+a_R\) and the boundary \(d_A+d_R+t_Ra_A+t_Aa_R\) for \(\operatorname{Int}(v)F_q\). It maps onto \(M\), since every \(g\in M\) preserves \(V^Q\) and permutes the active blocks.

Take line-stabilizer matrices \(B_A',B_R'\), converting \(R_R\) from Pin coordinates if necessary with the staircase roots \(\alpha,\beta\), and put \(L=t_A+t_R+t_At_R\bmod2\). The two conversions change the square at \(v\) by \((-1)^{t_A+t_R}\), while \(v_Rv_A=z_0^{t_At_R}v_Av_R\). Choose \(\beta_{AR}\in\mu_{4f_2}\) with \(\beta_{AR}^f=i^L\). Then \(B_{AR}=\beta_{AR}(B_A'\otimes B_R')\) has \(B_{AR}^{2f}=R(v)^{-2}\). The field action fixes \(U_A,U_R\), and \(a-a_0=jw\) gives local ratio \(\varepsilon_\sigma^{jw+a_0+b_2}=\varepsilon_\sigma^{a+b_2}\). If \(a_0=c=0\), use \(M=\ker d_A\cap\ker a_A\), \(t=w\bmod2\), with exponent \(jw=a\) and \(SU_A=(-1)^wU_AS\).

Suppose that \(\Lambda\) has equal rows and \(c>0\). The volume boundary of \(h_U\) is \(\omega\), and \(h_U\) fixes the finite parent \(\Phi\). Take \(\Phi\) on the smaller boundary group \(H_0\) and \(b_F\) with \(b_F^{2f}=v^{-2}\). Thus, the two extensions have matrices \(X_U\) at \(h_U\) and \(B\) at \(b_F\). Thus, with \(t_U=F_r(h_U)h_U^{-1}\) and semilinear intertwiner \(T_\sigma\) of \(\Phi\), Schur's lemma gives
\[
 BX_UB^{-1}=s\Phi(t_U)X_U,\;
 T_\sigma X_UT_\sigma^{-1}=k_\sigma X_U,\;
 T_\sigma BT_\sigma^{-1}=l_\sigma B.
\]
Since \(F_r(h_U^2)=(t_Uh_U)^2\), we have \(s^2=1\). By \(X_U^2=\Phi(h_U^2)\), we have \(k_\sigma^2=1\). The pure field extension has \(l_\sigma=\varepsilon_\sigma^{b_2}\). Map \(yh_U^\ell b_F^u\) to \(\Phi(y)X_U^\ell B^u\), with \(\ell\in\{0,1\}\). Thus, the next volume bit \(\ell'\) contributes the factor \(s^{u\ell'}\). The parent model is projective, with factor \(s^{u\ell'}\) and coefficient function \(k_\sigma^\ell l_\sigma^u\). These data are matched on the two sides below.

Given any \(\Delta_4\) in Lemma~\ref{spind:four-space-source}, take \(1\otimes X_U\) and \(B_4\otimes B\). Thus, each step gives \(s,k_\sigma,l_\sigma\). On the residue take \(h_U\) coupled to \(d_A'\) from Lemma~\ref{spind:fixed-colour-operator}. The graded action on \(xy\) is \(\rho_A(x)U_A^{a_R(y)}\otimes\rho_R(y)\), with residual parity \(a_R(y)\). Since \(a_A(d_A')=0\), its matrix has \(X_AU_A=U_AX_A\). Both \((d_A')^2\) and \(F_r(d_A')(d_A')^{-1}\) have parity \(0\). Since \(v_A\) fixes \(U_A\), the product form lift has square \(\rho_A(v_A)^2\otimes\rho_R(v_R)^2\). Equal rows give \(w\equiv0\bmod2\). Hence, \(t_A=0\). Thus, the Pin product correction is \(1\). The relation for \(B^{2f}\) and scalars \(s,k_\sigma,l_\sigma\) agree at both ends. If \(a=2\) and \(c>0\), the last four-space plane \(W_{\max}\) distinguishes the marked family of \citeby[Proposition~7.20, case~(5)]{FeitMS}.

If \(c=0\), the parent from \(\Delta_4\) by graph induction has multiplier \(1\) on \(h_4\) by Lemma~\ref{spind:four-space-source}. \(d_A'\) has multiplier \(1\) on \(B_A\) by Lemma~\ref{spind:fixed-colour-operator}. If \(\Lambda\) has unequal rows, the larger diagonal \(g\) exchanges \(\varphi_0,\varphi_1\). For these parents, if \(\Lambda_0\) has unequal rows, then \(P_0\ne P_1\) on the residue. If \(\Lambda_0\) has equal rows, Proposition~\ref{spind:exchanged-inverse} gives \(\eta\ne\eta\varepsilon_W\). Thus, the parents differ on \(B_A\). Since the smaller quotient twists fix \(\varphi_i\), their restrictions have inner product \(0\) by Lemma~\ref{spind:exchanged-parent}. Thus, the models for \(\varphi_1\) are conjugates of those for \(\varphi_0\) by \(g\).

For restriction to \(N,M\), take the cover \(\widehat H\) and set \(D=b_F^fv\). The global form lift \(w_G\) and the local \(v\) have parity \(t\). Thus, the argument of Lemma~\ref{spind:odd-pin-cover} gives \(x\) in the connected spin group with \(F_q(x)=w_G^{-1}xv\). Conjugation by \(x\) matches \(\omega\) and changes the field lift by \(k_F=xF_r(x)^{-1}\), rational and even. Thus, \(\nu_\sigma(k_F)=1\) for twists trivial there. Take \(b_F^{4f}=v^{-4}\) on \(\widehat H\). The Lang lift \(g\) of Lemma~\ref{spind:odd-pin-cover} is even with boundary \(\omega\). Its active part is in \(T_A\), with the residual part in \(\operatorname{Spin}(V_R)\) if present. Thus, \(gDg^{-1}=\omega^{-1}D\) and \(gD^2g^{-1}=z_0^{n+t}D^2\). Thus, \(z_0^{n+t}\) is the square ratio.

For the parents \(R_G,R_M\), put \(S=R(D)\), \(U=i^nR(\omega)\).
Their quotient self-twists, as in Proposition~\ref{spind:odd-exchange-mixed}, identify both restriction commutants with
\(C=K\langle S,U\mid S^2=U^2=1,\ SU=(-1)^tUS\rangle\), \(K=\Q^{\rm ab}\).
The matched \(D,\omega,\widehat H\)-relations give the same conjugation action on \(C\), including \(D\mapsto\omega^{-1}D\). Their coefficient functions agree by the exponent \(a+b_2\) and, where present, the matched \(s,k_\sigma,l_\sigma\).
Apply Lemma~\ref{red:common-endomorphism}. For \(t=0\), its idempotents \((1\pm S)(1\pm U)/4\) specify the pairing; for \(t=1\), \(C=M_2(K)\) removes the common multiplicity two. The centralizing operators at \(z_0,D,\omega\) are the same elements of \(C\), and the central kernel of \(\widehat H\) has equal scalars. The lemma therefore supplies an invariant extension of \(\chi\otimes\psi^\vee\) trivial on these pairs. A common section \(H\to\widehat H\) has defects in that kernel, so Corollary~\ref{exc:projective} gives \(\succeq_c\).
\end{proof}

\subsectionanchor{spind:exchanged-flags}

\begin{lemma}
\label{spind:rank-four-involution}\leavevmode\hypertarget{work-D687}{}
Let \(V_0\) be the orthogonal space of weight \(0\) in a proper Levi. If \(\dim V_0=8\), the flags at \(M_4\) give the marking for \(X_4\). The action on \(V_0\) comprises isometries, diagonals and fields.
Let \(X_4=\operatorname{Spin}_8^\epsilon(q)\), with \(q=r^f\) odd and \(p\ne r\) an odd divisor of \(|X_4|\). If \(d=\operatorname{ord}_p(q)\), we put \(M_4=N_{X_4}(\mathbf S_4)\) for a Sylow \(d\)-torus \(\mathbf S_4\). Then, on the natural overgroups of \(X_4,M_4\), the marked pairs \((\chi,\psi)\) in the eligible exchanged \(\mathrm I(2,2)\) series satisfy \(\succeq_c\). The centralizer label below \(\psi\) determines the rational class \([s]\).
\end{lemma}
\begin{proof}
In the frame of \citeby[proof of Proposition~7.41]{FeitMS}, we write \(\mathbf R_1,\ldots,\mathbf R_4\) for the four \(A_1\)-factors. Thus, the first \(\mathrm{SO}_4\) factor contains \(\mathbf R_1,\mathbf R_2\). In the cited action, \(A_{\rm fr}=\langle k,g\rangle\) acts through \(k=(12)(34)\), \(g=(13)(24)\) and \(kg=(14)(23)\). If \(\epsilon=-1\), the frame permutations \(F_{\rm fr}\) have cycle types \(2\,1^2\) and \(4\). Since only type \(4\) acts by \(\{1,2\}\) to \(\{3,4\}\), we find one exchanged \([s]\).

Let \(P_4\in\Syl_p(X_4)\) be the marked subgroup. If \(c=0\), Proposition~\ref{spind:exchanged-inverse} gives that \(4\mid d\), so \(d=4j\). By Proposition~\ref{spind:minus-four-cyclic}, \(d\in\{4,8\}\) with one negative block \(V_A\) of rank \(2j\). On this cycle, \(\mathbf S_4\) has rank \(\varphi(d)\), and
\(V_R=V^{P_4}\) has dimension \(8-4j\).
By \citeby[Theorems~3.2--3.3]{EnguehardMichel},
\(P_4=(\mathbf S_4^F)_p\) and \(N_{X_4}(P_4)\le M_4\).
Since \(P_4\) is characteristic in \(\mathbf S_4^F\), \(Q=P_4\)
and \(M_4=N_{X_4}(P_4)\).

In type \(4\), we have that the labels on \(\mathrm{SL}_2(q^4)\) are \(1,\operatorname{St}\). By \citeby[Proposition~7.41, Steps~1--2 and (7.43)]{FeitMS}, we choose the flag at \(e_1+e_3\). The Levi constituent \(\beta\) paired with \(\chi\) has multiplicity \(1\). Thus, by \citeby[Lemma~7.17]{FeitMS}, one \(1\)-hook gives \(\Lambda\) from the rank \(1\) nonsplit endpoint, with \(\operatorname{rank}\Lambda=2\). The \hyperlink{work-D388}{odd Weil parent} has ratio \(\varepsilon_\sigma\). Also, \(B_C=J^kB\) has \(B_C^f=J\) and ratio \(\varepsilon_\sigma\) by Lemma~\ref{spind:four-space-source}. Thus, \(B_{\rm gl}\) has ratio \(\varepsilon_\sigma^2=1\). In both orientations, \(S,U\) are the matrices of Proposition~\ref{spind:exchanged-multiplicity}.

Locally, \(w=1\) and \(a_0=2-j\). If \(d=4\), \(a_0=j=1\). Hence, Proposition~\ref{spind:exchanged-inverse} gives the split core \(\Lambda_0\), with the \(\Lambda_0\)-classes paired on \(E_{\rm bd}\) by the \hyperlink{work-D388}{torus calculation}. Hence, \(a_0=1\) and \(jw=1\) are the exponents. If \(d=8\), then \(a_0=0\), the local group is \(\ker d_A\cap\ker a_A\), and \(jw=2\). Thus, the local ratio is \(1\) in both cases. Put \(D=b_F^fv\) and let \(\omega\) be the volume element. With \(t=1\), the base orientation has \(R(D)^2=R(\omega)^2=1\) and \(R(D)R(\omega)=-R(\omega)R(D)\). Thus, both models split as \(E\otimes W_\chi,E\otimes W_\psi\), with \(\dim E=2\). The comparison on \(W_\chi,W_\psi\) is as in \textup{Proposition~\ref{spind:exchanged-multiplicity}}. Since \(b_F^{4f}=v^{-4}\) and \(n+t=5\), the diagonal gives \(D^2\mapsto z_0D^2\). Hence, the mixed functions for \((\chi,\psi)\) agree in both orientations.

With marked \(\psi\in\Irr(M_4)\), the scalar \(\psi(z_0)/\psi(1)=-1\) gives \(F^*(t)=-t\) by Lemma~\ref{spind:faithful-sign}. Since \(U_Q\le\ker\psi\) and \(v_2(q^{2j}+1)=1\), the \hyperref[spind:active-fourth]{condition on \(\xi\)} gives alternating \(x_i=\pm1\) on \(V_A\). Thus, for \(d\in\{4,8\}\), the residue has shape \(\mathrm I(2,2)\). Proposition~\ref{spind:exchanged-inverse} gives \(\Lambda\) from \((\Lambda_0,\eta)\). The primitive central idempotent at \(\Lambda\) gives \(\chi\) under restriction. Thus, the marking for \(\epsilon=-1\) is on \(M_4\) of Proposition~\ref{spind:minus-four-cyclic}.

If \(\epsilon=1\), \(k\) fixes both minus \(\mathrm{SO}_4\) factors, whereas \(g,kg\) exchange the factors. Since \(4\mid d\), the contributing degrees in \(\{2,4,4,6\}\) are \(4,4\). Thus, \(d=4\), \(w=2\) and \(P_4=Q\). For the \(k\)-series, the labels on \(\mathrm{SL}_2(q^2)\) are \(1,\operatorname{St}\), with central kernel \(\langle z_0\rangle\). The residual and linear scalars at \(-I\) are \(-\eta_q(-1)\) and \(\eta_q(-1)\), respectively. Thus, \(\omega\) acts by \(-1\) for both labels.

By Lemma~\ref{spind:four-common-torus}, \(T=C_{X_4}(P_4)\) is a maximal torus and \(M_4=N_{X_4}(P_4)=N_{X_4}(T)\). If the \(k\)-labels agree, the flag of \(e_1+e_3\) takes one \(1\)-hook on each \(\mathrm{SO}_4^-\) factor. Thus, \(J,H\) from \textup{Lemmas~\ref{spind:equal-principal} and \ref{spind:equal-rank-one}} satisfy \(J^2=H^2=1\). Their field operators satisfy \(JB_J=B_JJ\) and \(HB_H=B_HH\). If \(\sigma(\zeta_r)=\zeta_r^{b_\sigma}\), we have that both ratios are \(\eta_q(b_\sigma)\). Hence, \({}^{\sigma}(J\otimes H)=J\otimes H\). On the norm eigenspaces and their \(d_{\rm ns}\)-translates, the actions of \(F_r,\sigma\) agree. On the \(d_{\rm ns}\)-translate, the twist is \(\delta\nu\), with determinant \(\delta\) and norm \(\nu\).

If the labels are \(1,\operatorname{St}\) in either order, the cocharacter is \(2e_1\) or \(2e_3\) by \citeby[(7.43)]{FeitMS}. Thus, the singular line \(U\) has characters \(1,\eta_q\). Since both flags on the split \(\F_{q^2}\)-factor have multiplicity \(1\), the model on \(U\) is that of \textup{Proposition~\ref{spind:unequal-nondegenerate-parent}}. On \(U\), the characters \(1,\eta_q\) exclude the twists \(\nu,\delta\nu\), and the residual model excludes \(\delta\). Thus, both restrictions to \(\Omega(V_0)\) are irreducible. On \(U\), \(R(x)B=BR(x)\) for the inherited field matrix \(B\).

Put \(T_o=O_{2'}(T)\). Since \(v_2(q^2+1)=1\), \(T=T_o\times Z(X_4)\). In the \(k\)-sector, the conditions \(\theta(\omega)=-1\) and \(\theta|_{T_o}=1\) give the colours \(1,\eta\) with quadratic \(\eta\). Let \(L,M'\in\Irr(C_4)\) be the rotation characters, with \(\nu\) included in \(M'\). Then, with quadratic \(\varepsilon\), we put \(L^\dagger=L\varepsilon\). The actions on \((L,M')\) are
\(\delta:(L\varepsilon,M'\varepsilon),\; \nu:(M',L),\; d_{\rm ns}:(L,M'\varepsilon).\)
Indeed, a signed rotation changes \(\delta\), the norm \(\nu\) exchanges \(1,\eta\), and \(d_{\rm ns}\) shifts the rotation on \(\eta\).

The labels \(1,\operatorname{St}\) correspond to disjoint pairs \(\{L,L^\dagger\}\) in \(\Irr(C_4)\). Hence, for equal residues, \((L,L)\) has twist group \(\langle\nu\rangle\). The matrix \(J_T\) of the block exchange has \(J_T^2=-I\). Thus, \(S_T=i^{-1}J_T\) has square \(I\), and \(\HH\) fixes its coefficients since \(p\equiv1\bmod4\). In the other orientation, \((L,L^\dagger)\) has twist group \(\langle\delta\nu\rangle\). Hence, each equal residue gives \(2+2=4\) constituents. If the residues of \((L,M')\) differ, the twist group is \(\{1\}\). Thus, the orbit of \((L,M')\) and its \(d_{\rm ns}\)-translate give \(2\) constituents. The \(4+4+2=10\) constituents exhaust the \(k\)-sector.

On the source space, \(F_r\) fixes the cyclic complements \(C_4\) and the colours \(1,\eta\). The simultaneous rotation has scalar \(\zeta=L(c_1)M'(c_2)\in\mu_4\) for the cyclic generators \(c_1,c_2\). Since \(D=\operatorname{ord}_p(r)\) satisfies \(D/\gcd(D,f)=4\), we choose \(\alpha\in\mu_D\) with \(\alpha^f=\zeta^{-1}\). Thus, \(B_T=\alpha P_r\) has \(f\)-th power the inverse rotation. Since \(D\mid p-1\), \(\HH\) fixes the coefficients of \(B_T\). For equal residues, \(B_TS_T=S_TB_T\). Thus, on the inertia group in \(\ker\nu\), the ratio is \(1\) and the scalar at \(\omega\) is \(-1\). If \(\{L,L^\dagger\}\ne\{M',M'\varepsilon\}\), the full isometry inertia has ratio \(1\) and scalar \(-1\) at \(\omega\). By Lang conjugation with the lift \(v\), we pair the field operators \(B_T,B_{\rm gl}\). Hence, both have values \((1,-1)\), and conjugation by \(d_{\rm ns}\) gives the other orientation for \((\chi,\psi)\).

The triality \(\gamma_{\rm tr}\) permutes \(k,g,kg\) and their kernels \(Z_k,Z_g,Z_{kg}\) of order \(2\). Given a diagram representative \(d_0\), we choose \(x\) with \((P_4^{d_0})^x=P_4\). If \(d_0x\) and \(d_1y\) both act by \(Z_k\mapsto Z_\ell\), their quotient has diagram part in \(\operatorname{Stab}_{\mathfrak S_3}(Z_\ell)\) of order \(2\). Thus, the comparison for \(k\) defines the markings for \(g,kg\) up to natural action. \(\Irr(Z(X_4))\) is rational, so both markings are \(\HH\)-equivariant.

Since \(T=C_{X_4}(P_4)=T_o\times Z(X_4)\), each conjugation by \(d_0x\) fixes \(T_o\) and \(Z(X_4)\) setwise. The torus weight \(\theta\) satisfies \(\theta|_{T_o}=1\), so \(\theta|_{Z(X_4)}\) determines \(\theta\). If \(Z_k=\langle z_0\rangle\), the two negative cycles have labels \(\eta,1\). Thus, the sign spaces \(V^+(t),V^-(t)\) both have minus type and dimension \(4\). The label is \(k\), so Proposition~\ref{spind:four-rational-partition} gives \(g,kg\) for the conjugate weights. By conjugation, \(d_0x\) transports \(B_T,B_{\rm gl}\) and the mixed functions of \((\chi,\psi)\) with their centralizer scalars on \(X_4,M_4\). Since \(\operatorname{Stab}_{\mathfrak S_3}(Z_k)\) accounts for the choices of \(x\), the natural action on \(X_4\) relates the comparisons. Hence, \(V_0\) carries the indicated Levi action of \(X_4\).
\end{proof}

\begin{lemma}
\label{spind:rank-four-frame}\leavevmode\hypertarget{work-D688}{}
The exchanged shape \(\mathrm Q(a,c)\) with \(2a+c=4\) and \(a,c>0\) contributes only for \(X_4=\operatorname{Spin}_8^-(q)\) and \(d=4\). Hence, at \(X_4=\operatorname{Spin}_8^-(q)\) and \(d=4\), there is one eligible \([s]\). Let \(\mathbf S_4\) be its Sylow \(d\)-torus and \(L_4\) its central-node Levi. Thus, put \(K_4=C_{X_4}(\mathbf S_4)\) and \(M_4=N_{X_4}(\mathbf S_4)\).
On \(L_4\), put \(J_4=C_{L_4}(\mathbf S_4)\) and \(I_4=N_{L_4}(\mathbf S_4)\).
For \([s]_{J_4^*}\) and \([s]_{K_4^*}\), the series are \(\{\delta\}\) and \(\{\alpha_1,\alpha_{\mathrm{St}}\}\). Whenever \(u=1,\mathrm{St}\), we find \(\langle R_{J_4}^{K_4}(\delta),\alpha_u\rangle=1\).
\end{lemma}
\begin{proof}
Since \(2a+c=4\) with \(a,c>0\), \((a,c)=(1,2)\). If \(e\) is odd, the blocks of \(P\) lie in rank \(c=2\). Hence, \(ew\le2\) gives \(e=1\), but the residual sign rank is \(2>e\). If \(e\) is even, the blocks of \(P\) lie in rank \(2a=2\), so \((e,w,d)=(2,1,4)\). The residual space \(V_R\) has split rank \(2\). Since \(V_A\) is negative, the full space has \(\epsilon=-1\). \(Q=P\), so \(M_4=N_{X_4}(P)\).

By \citeby[Proposition~7.41]{FeitMS}, take the \(D_4\) frame with outer roots \(\beta_1=e_1-e_2\), \(\beta_2=e_1+e_2\), \(\beta_3=e_3+e_4\) and \(\mu=e_3-e_4\). The representative is \(x=\frac14\sum_i\beta_i\). With \(w_i=s_{\beta_i}\), the stabilizer is \(W_s=\langle s_\mu\rangle\times V\), with \(V=\langle w_1w_2,w_1w_3\rangle\) and \(J'=w_1w_2w_3=-s_\mu\).
With \(r_0=(q-1)/2\bmod2\), we let \(\gamma\) exchange \(\beta_a,\beta_b\). By \citeby[(7.42)]{FeitMS}, the rational structures are \(F_v=\operatorname{Int}(n_vn_{J'}^{r_0})\gamma F_q\) for \(v\in V/(\gamma-1)V\), with split root \(\mu\). Since \(p\mid q^2+1\), the \(p\)-part lies on the moving axes \(\beta_a,\beta_b\). Thus, for the signed transposition \(s_{ab}\) on \(\{\beta_a,\beta_b\}\), \(s_{ab}^2=-I\). Its sign product \(\nu_{\rm mov}(v)\) is nontrivial on \(V\) and trivial on \((\gamma-1)V\). Both signs change under \(J'\), so their product remains \(\nu_{\rm mov}(v)\). Thus, \(\nu_{\rm mov}(v)=-1\) selects one class in \(V/(\gamma-1)V\) of order \(2\). Take \(\mathbf S_4\) in the common maximal torus of \(L_4,X_4\).

Let \(\beta_{c'}\) be the fixed outer root. Since \(\alpha=(\mu-\sum_i\beta_i)/2\), the reflections \(w_i,s_\mu\) give all roots \((\pm\mu\pm\beta_1\pm\beta_2\pm\beta_3)/2\). Thus, the roots of \(\mathbf K_4^*\) are \(\pm\mu,\pm\beta_{c'}\), and those of \(\mathbf J_4^*\) are \(\pm\beta_{c'}\). An element of \(V\) fixing \(\beta_a,\beta_b\) pointwise is the identity. Therefore, \(C_{\mathbf K_4^*}(s)\) is connected with roots \(\pm\mu\), and \(C_{\mathbf J_4^*}(s)\) is a connected torus.
Thus, \(\mu\) defines the oriented rational parabolic \(P_\mu\le K_4\) with Levi \(J_4\). Hence, in the regular overgroup of \(K_4\), \citeby[Theorem~4.7.2]{GeckMalle} gives induction on the split \(\mu\)-factor. Its action on \(\mathbb P^1(\F_q)\) has character \(1+\mathrm{St}\), with the torus label on \(\beta_{c'}\) fixed. Since \(C_{\mathbf K_4^*}(s)\) and \(C_{\mathbf J_4^*}(s)\) are connected, both component stabilizers are \(1\). Hence, \(\langle R_{J_4}^{K_4}(\delta),\alpha_u\rangle=1\) for \(u=1,\mathrm{St}\), and the Jordan degrees give \(\alpha_{\mathrm{St}}(1)=q\alpha_1(1)\).
\end{proof}

\begin{proposition}
\label{spind:rank-four-flags}\leavevmode\hypertarget{work-D689}{}
With notation from {\rm Lemma~\ref{spind:rank-four-frame}}, let
\(u\in\{1,\mathrm{St}\}.\)
There is a correspondence \(f_u\) between the characters of \(X_4\) in the eligible row of label \(u\) and the characters of \(M_4\) over the orbit of \(\alpha_u\). The pairs \((\chi,f_u(\chi))\) satisfy \(\succeq_c\) on the marked triples.
\end{proposition}
\begin{proof}
At \(\mu\), write \(\mathbf L_4\) for the Levi subgroup. The roots \(\beta_1,\beta_2,\beta_3\) give three simply connected \(\mathrm{SL}_2\) factors. Since \(\mu=2\alpha+\sum_i\beta_i\), the frame lattice has index \(2\) and \(\mu(-1)=\prod_i\beta_i(-1)\). Thus, \(\mathbf L_4=(\mathrm{SL}_2^3\times\mathbb G_m)/\langle(-I,-I,-I,-1)\rangle\), with central cocharacter \(\mu\). The isomorphism \([g_1,g_2,g_3,t]\mapsto(tg_1,tg_2,tg_3)\) gives triples of equal determinant. Since \(F_v\) exchanges two \(\mathrm{SL}_2\) factors, Lang's theorem on \(\mathrm{PGL}_2^3\) conjugates \(F_v\) to its permutation-field part with \(\mu\) fixed. Thus, for \(k=\F_q\) and \(k_2=\F_{q^2}\), \(\widetilde L=\mathrm{GL}_2(k_2)\times\mathrm{GL}_2(k)\) and \(L_4=\{(A,B)\in\widetilde L:\det A=\det B\}\).
Put \(\pi_{\det}(A,B)=\det A/\det B\) and \(\widetilde I=N_{\widetilde L}(\mathbf S_4)\). On the nonsplit torus, \(\pi_{\det}\) is the norm \(N_{\F_{q^4}/k_2}\). Thus, both images are \(k_2^\times\). Hence, \(\widetilde I/I_4\cong\widetilde L/L_4\).

On \(\mathrm{GL}_2(k_2)\), the two eigenvalues have ratio \(-1\) by the pairing with the moving \(\beta_a\). Since \(p\mid q^2+1\), the split regular centralizer of order \((q^2-1)^2\) has order prime to \(p\). Thus, the eligible series on \(\mathrm{GL}_2(k_2)\) is nonsplit. Since \(p\nmid|\mathrm{GL}_2(k)|\), the inactive map is \(\lambda\mapsto\lambda\). For the eigenvalues \(a,-a\), a stabilizing twist multiplies by \(1\) or \(-1\). Thus, the stabilizer is \(\langle\eta_{k_2}\rangle\) with quadratic \(\eta_{k_2}\). Since \(k^\times\subseteq(k_2^\times)^2\), its restriction to \(k^\times\) is \(1\).
Let \(T_A=\F_{q^4}^\times\) be the active torus. For regular \(\vartheta\in\Irr(T_A)\), the local induction from \(T_A\) has orbit \(\{\vartheta,\vartheta^{q^2}\}\). Since \(\vartheta^{q^2}/\vartheta\) has order \(2\), it equals \(\eta_{k_2}\circ N_{\F_{q^4}/k_2}\). Thus, \(\eta_{k_2}\) swaps \(\vartheta,\vartheta^{q^2}\). Since \(N_{\F_{q^4}/k_2}\) is surjective, a twist fixing \(\vartheta\) is trivial. Hence, \(\langle\eta_{k_2}\rangle\) stabilizes exactly this orbit.

Since \(\operatorname{ord}_p(q^2)=2\) and the active orbit has size \(2\), the orbit fills rank \(2\). Thus, \textup{Proposition~\ref{lin:even-period-cochain}} gives the relative cochain \(c_{\rm rel}\) for field prime \(r\) and field degree \(2f\). Let \(u_F\) lift \(F_r\) in the torus normalizer. Then, \(c_{\rm rel}(j u_F^{2f})=c_{\rm rel}(j)\) and \(c_{\rm rel}|_{\langle\eta_{k_2}\rangle}=1\). Hence, \(\alpha_{\rm gl}=\alpha_{\rm loc}\) after normalization, with equal matrices at \(u_F^{2f}\). On \(\mathrm{GL}_2(k)\), both sides carry the representation of \(\lambda\) with identical actions. Since \(\pi_{\det}\) defines both quotients, \textup{Lemma~\ref{lem:fiber-transport}} pairs the \(S_{\det}\)-eigenspaces equivariantly. With the common normalization \(S_{\det}^2=I\), each of the eigenvalues \(\pm1\) gives one constituent of multiplicity \(1\). Both twists are \(\xi\circ\pi_{\det}\) under a lift change with \(\xi\in\Irr(k_2^\times)\). Thus, \(f_{L_4,I_4}\colon\beta\mapsto\nu\) pairs the individual constituents.

Let \(h\) stabilize the flags. Thus, \(h\) fixes the orientation of \(\mu\) and stabilizes \(\{\beta_a,\beta_b\}\). The transposition of \(\beta_a,\beta_b\) induces the \(k\)-field automorphism on \(\mathrm{GL}_2(k_2)\). On \(\widetilde L\), the parts of \(h\) are inner, diagonal and field. On \(\mu\), the scalar action is a given \(F_r\)-power. Hence, the lifts on \(\widetilde L,\widetilde I\) induce one action on \(k_2^\times\) through \(\pi_{\det}\). Given a common centralizer element \(z\), both parents act by \(\omega(z)\). Thus, the \(S_{\det}\)-comparison is equivariant under \((h,\sigma)\).

\hypertarget{work-D690}{}For fixed \(u\), the flag pairing \(f_{X_4,L_4}\colon\chi\mapsto\beta\) of \citeby[Proposition~7.41]{FeitMS} is given by \(\langle\chi,R_{L_4}^{X_4}\beta\rangle=1\). Compatible opposite flags form one rational \(C^\circ(s)^F\)-orbit by the same result. Thus, \(C^\circ(s)^F\) restores the flags, and \(L_4\) restores \(\mathbf S_4\) by conjugation.
Let \(I_\delta\le I_4\) be the inertia subgroup of \(\delta\). Then, \((M_4)_{\alpha_u}=K_4I_\delta\) and \(K_4\cap I_\delta=J_4\). Indeed, a dual normalizer element \(x\) fixing \([s]_{K_4^*}\) has \(kx\in C_{M_4^*}(s)\) for some \(k\in K_4^*\). Since \(kx\) fixes \(s\), it fixes the root pair \(\{\mu,-\mu\}\). If \((kx)(\mu)=-\mu\), we multiply by a rational representative \(\dot s_\mu\in C_{K_4^*}(s)\) of \(s_\mu\) from the split \(\mu\)-factor. The corrected element fixes \(\mu\), so it lies in \(L_4^*\) and normalizes \(\mathbf S_4^*\). Conversely, an element of \(I_4^*\) fixing \([s]_{J_4^*}\) fixes \([s]_{K_4^*}\). By \textup{Lemma~\ref{spind:orbit-inertia}}, Lang's theorem on \(\mathbf K_4,\mathbf J_4\) pairs rational relative cosets for \(X_4,X_4^*\). In the \(J_4\)-series, \(\delta\) is unique. Since \(I_\delta\) stabilizes the parabolic \(P_\mu\) and \(\alpha_{\mathrm{St}}(1)=q\alpha_1(1)\), it fixes both \(\alpha_u\).

Let \(U_\mu\) be the unipotent radical of \(P_\mu\). If \(x,y\) induce the same relative action, then \((x,y)\) acts on \(\mathcal B_\mu=\mathbb C[K_4/U_\mu]\) by \(gU_\mu\mapsto xgy^{-1}U_\mu\). By \textup{Lemma~\ref{spind:rank-four-frame}}, \(\alpha_u\otimes\delta^\vee\) occurs with multiplicity \(1\) over \(K_4\times J_4\). Thus, the isotypic summand \(\widehat\Theta_u\) extends to the inertia of \((\alpha_u,\delta)\). Since \(\mathcal B_\mu\) is rational, an action fixing \((\alpha_u,\delta)\) fixes the character of \(\widehat\Theta_u\). For diagonal \((z,z)\) centralizing \(K_4\), \(zgz^{-1}U_\mu=gU_\mu\). Similarly, let \(U\) be the radical of the \(X_4\)-parabolic. Then, \(\mathbb C[X_4/U]\) gives the paired extension at \((\chi,\beta)\). After the corrections in \(C^\circ(s)^F\) and \(L_4\), the actions stabilize \(U,U_\mu\) with the same inner factors. \(\mathbf S_4\) is fixed.

The quotient \(I_\delta/J_4\cong (K_4I_\delta)/K_4\) carries the common inverse-factor representation \(\mathcal Q_\nu\). Hence, Clifford induction with \(\mathcal Q_\nu\) at both ends gives the bijection \(f_{I_4,M_4}\) over the orbits of \(\delta,\alpha_u\). Since \(\alpha_{\mathrm{St}}(1)=q\alpha_1(1)\), the two \(M_4\)-orbits are disjoint. If \(s_1^g=s_2\) are eligible, a correction in \(C_{X_4^*}(s_2)\) puts the transporter in \(N_{X_4^*}(\mathbf S_4^*)\). Hence, the local orbit over \([s]\) is unique. Since \(p\) is odd and \(p\mid q^2+1\), the rank-one indices divide \([q(q^2-1)]^m\), and component indices divide \(2^m\) for some \(m\). Hence, \(p\nmid\chi(1)\) is equivalent to \(p\nmid f_u(\chi)(1)\).
Finally, we choose the models \(P_\beta,P_\nu\) at the shared characters \(\beta,\nu\). Thus, \(c_\beta,c_\nu\) cancel in the composition \(f_u=f_{I_4,M_4}\circ f_{L_4,I_4}\circ f_{X_4,L_4}\). Hence, the marked triples satisfy \(\succeq_c\).
\end{proof}

\subsectionanchor{spind:faithful-assembly}

\begin{lemma}
\label{spind:quartic-even-branches}\leavevmode\hypertarget{work-D686}{}
If \(2\mid m\), we let \(\mathrm U(m)\) be the shape with spectrum \(\{i,-i\}\) of {\rm \citeby[Lemmas~7.16 and~7.42]{FeitMS}}. The derived group \(C^\circ(s)_{\rm der}\) has type \(A_{m-1}\). Thus, the sign \(\kappa\) is \(1\) for \(\mathrm{GL}_m(q)\) and \(-1\) for \(\mathrm{GU}_m(q)\).
With \(m\ge4\) even, we let \(p\ne r\) be an odd prime dividing \(|X|\), where \(X=\operatorname{Spin}_{2m}^+(q)\) and \(q=r^f\) is odd. Put \(d=\operatorname{ord}_p(q)\), \(e=d/\gcd(d,2)\) and \(q^e\equiv\tau\pmod p\) for \(\tau\in\{1,-1\}\). Then, the shape \(\mathrm U(m)\) contributes precisely for odd \(e\) and \(\kappa=\tau\). For either \(\kappa\), the two spin constituents \(\chi_{\lambda,\pm}\) of each eligible partition \(\lambda\) have marked partners on \(M=N_X(\mathbf S)\) and satisfy \(\succeq_c\) on the natural overgroups of \(X,M\).
\end{lemma}
\begin{proof}
Since the space of \(\mathrm U(m)\) is split, put \(b=\lfloor m/e\rfloor\) and \(A=v_p(q^e-\tau)\). If \(e\) is odd and \(\kappa=\tau\), the \(A_{m-1}\)-factor has \(b\) blocks. The ambient count is also \(b\) since \(m=eb\) implies \(2\mid b\). Otherwise, \(\mathrm{GL}_m^\kappa(q)\) has period \(2e\), with \(\lfloor b/2\rfloor\) blocks. The ambient count is \(b\) unless \(m=eb,\ \tau=-1\) and \(b\) is odd. Then, the count is \(b-1\). Since \(p\mid |X|\), this exception has \(b\ge3\) and \(\lfloor b/2\rfloor<b-1\). Thus, \(uA+v_p(u!)\) strictly increases in \(u\) and excludes period \(2e\) on the Levi. For odd \(e\) and \(\kappa=\tau\), \(p\nmid[X^*:C_{X^*}(s)]\). Hence, \(\lambda\) is eligible exactly when \(p\nmid u_\lambda(1)\). By \citeby[proof of Lemma~7.16(iii)]{FeitMS}, the component group \(C_2\) exchanges the eigenspaces \(W_+,W_-\). On the factor of type \(A_{m-1}\) the action is \(A\mapsto A^{-\mathsf T}\) up to conjugation. By \citeby[Theorem~4.5.11]{GeckMalle}, this fixes \(\lambda\). Thus, \(\widetilde\chi_\lambda\) restricts to \(\chi_{\lambda,+}+\chi_{\lambda,-}\) on \(X\).

Write \(X=\mathbf X^F\) and take the isotropic halves \(W_+,W_-\). The prime-field Clifford lift \(j=j_m\) exchanges \(W_+,W_-\). By \textup{Section~\ref{spind:quartic-witness}}, \(F=F_q\) if \(\kappa=1\), and \(F=\operatorname{Int}(j)F_q\) if \(\kappa=-1\). Since \(m\) is even, \(j\in X\) in both cases. Let \(T=\F_q^\times\) for \(\kappa=1\) and \(T=\mu_{q+1}\) for \(\kappa=-1\). Put \(L=\{(A,z)\in\mathrm{GL}_m^\kappa(q)\times T:\det A=z^2\}\) and \(L^+=L\langle j\rangle\). Thus, \(|L^+/L|=2\). For quadratic \(\eta\in\Irr(T)\), set \(\delta=\eta(-1)\) and \(h_m=\binom m2\). Since \(j\) inverts \(z\) and \(j^2=z_0^{h_m}\), the character \((A,z)\mapsto\eta(z)\) has extensions \(\omega_\xi\) with \(\omega_\xi(j)=\xi\) and \(\xi^2=\delta^{h_m}\).
Given \(\lambda\vdash m\), \citebyresult[proof of Theorem~D]{RSST} gives the adjoint extension \(U_\lambda\) with field and diagram actions. Put \(\iota(A)=A^{-\mathsf T}\). If \(\kappa=-1\), then \(\iota=b_0^f\) with \(b_0\) the prime-field generator of order \(2f\). Thus, we choose \(U_\lambda\) of \textup{Lemma~\ref{spind:quartic-branches}}. The adjoint image of \(j\) is \(\iota\). Therefore, its representation on \(L^+\), multiplied by \(\omega_\xi\), affords \(\beta_{\lambda,\xi}\) over \((A,z)\mapsto\eta(z)u_\lambda(A)\).

Put \(H=\langle\widetilde L,j,F_r\rangle\) and \(A_0=XH=\widetilde X\rtimes\langle F_r\rangle\), so \(X\cap H=L^+\). For \(\kappa=-1\), \(d=2e\). Apply the even-rank construction in the proof of Proposition~\ref{spind:quartic-residual-extension} with \(R=X\) and label \(\lambda\). On \((X\times L^+)/\operatorname{diag}(\Z(X))\), its extension contains each \(\chi_{\lambda,\xi}\otimes\beta_{\lambda,\xi}^\vee\) with multiplicity \(1\); here \(b^f=(j,j)\), and a regular diagonal exchanges both signs. Its \(\HH\)-invariance therefore gives a mixed-invariant extension on each summand stabilizer. If \(y\in C_H(X)\), its field exponent lies in \(f\mathbb Z\). Correcting by \(b^f\) and its inner representative leaves a regular scalar, whose diagonal action in \(Y_t\) is trivial. The remaining relation is compatible because \(j^{-1}=j(j^2)^{-1}\), \(j^2\in\Z(X)\). Corollary~\ref{exc:projective} gives the comparison on \(X,L^+\).

For \(\kappa=1\), \(d=e\). Let \(P_\pm=LU_\pm\) be opposite parabolics and \(\beta=\beta_{\lambda,\xi}|_L\). A regular dual lift \(\widetilde s\) has full connected centralizer \(\widetilde{\mathbf L}^*\), with roots \(e_i-e_j\); hence both regular inductions of the unipotent translate \(\widetilde\beta\) are irreducible. Restriction, using \(\widetilde X=X\widetilde L\), gives flag modules \(\mathcal F_\pm\) of character \(\chi_{\lambda,+}+\chi_{\lambda,-}\). The inverse maps of Lemma~\ref{exc:six-four-rational-opposites} on the regular modules restrict to \(\widehat S_\pm=q^{-h_m/2}S_\pm\) on these modules, where \(S_\pm f(g)=\sum_{u\in U_\mp}f(ug)\). Their normalization is \(\HH\)-fixed: for even \(f\), \(\sqrt q\in\Q\); for odd \(f\), the odd order \(d\) gives \((r/p)=(q/p)=1\), so \(\HH\) fixes \(\sqrt q\).
Choose source matrices \(B_y\) for \(\beta\). The construction in that opposite-parabolic lemma gives \(T_y\) on \(\mathcal F_+\) with the same factors and mixed functions. With \(\pi\) denoting right translation by \(X\), the fibre-product representation is \(\mathcal T_\lambda(x,y)=\pi(xy^{-1})T_y\otimes B_y^\vee\). It is \(\HH\)-fixed and trivial at \((y,y)\) for \(y\in C_H(X)\): no argument changes, and the source scalar cancels.

Choose \(B_j\) from \(\beta_{\lambda,\xi}\). Then \(A_\xi=\pi(j^{-1})T_j\) commutes with \(\pi(X)\) and squares to \(1\), since \(B_j^2=\pi(j^2)=\delta^{h_m}I\). Its coset kernel is supported on \(P_+jP_+\), disjoint from \(P_+\), so \(\operatorname{tr}(A_\xi)=0\). Each eigenspace therefore affords one of the two constituents of \(\mathcal F_+\); on it \((1,j)\) acts by \(\pm B_j^\vee\), giving second factor \(\beta_{\lambda,\pm\xi}^\vee\). Corollary~\ref{exc:projective} again applies on each summand stabilizer. For both \(\kappa\), denote this comparison by \(f_{X,L^+}:\chi_{\lambda,\xi}\mapsto\beta_{\lambda,\xi}\).

Take \(h=m-eb\), the residual rank. Since \(2\nmid e\), choose a self-dual basis \(\mathcal B\) for the trace of \(\F_{q^e}/\F_q\) from \citeby[Theorem~5.6]{LinTrace}. If \(\kappa=-1\), we extend the basis to \(\F_{q^2}\). Thus, the multiplication matrix \(A_x\) satisfies \(A_x^{\mathsf T}=A_x\), so \(\iota(A_x)=A_x^{-1}\). Hence, the Sylow \(d\)-torus \(\mathbf S\) of \(\mathbf L\) is \(j\)-stable and is Sylow in \(\mathbf X\) by the block count. Put \(I=N_L(\mathbf S)\), \(I^+=I\langle j\rangle\), \(J=C_L(\mathbf S)\), \(K=C_X(\mathbf S)\) and \(M=N_X(\mathbf S)\).

The adjoint normalizer partner of \(U_\lambda\) is \(\widehat U_\lambda\) from \citeby[\S8.1 and proof of Theorem~D]{RSST}. Since equivariance holds for \(\HH\) and the quotient characters, \(U_\lambda,\widehat U_\lambda\) have equal coefficient ratios. \(\widehat U_\lambda\) is irreducible along \(I\to I_{\rm ad}\) by \hyperref[eq:spind-scalar-translate]{the scalar twist}. From \(\omega_\xi\), we obtain the twist
\phantomsection\label{eq:spind-quartic-intermediate}
\(\gamma_{\lambda,\xi}=\omega_\xi|_{I^+}\,\widehat U_\lambda|_{I^+},\; D_{\gamma_{\lambda,\xi}}(j)=\xi\,D_{\widehat U_\lambda}(\iota),\)
where \(D_\gamma\) denotes a representation of \(\gamma\). Since \(\iota^2=1\), the square on \(j\) is the scalar \(\delta^{h_m}\) of \(j^2\). Thus, the two choices of \(\xi\) give exactly the extensions to \(I^+\) of the translated partner on \(I\).

Let \(a=lF_r\) normalize \(\mathbf S\) with \(l\in L\), and put \(l_f=lF_r(l)\cdots F_r^{f-1}(l)\). Thus, \(a^f=l_fF_q\), with \(F_q\) acting on \(X\) as \(1\) for \(\kappa=1\) and \(\operatorname{Int}(j^{-1})\) for \(\kappa=-1\). If \(\kappa=-1\), the scalar \(c_\xi\) of \textup{Lemma~\ref{spind:quartic-branches}} has \(c_\xi^f=\xi^{-1}\). Thus, both matrices at \(a^f\) include the matrix of \(l_f\) and its scalar \(\eta(z(l_f))\). Conjugacy in \(L\) gives representatives that normalize \(\mathbf S\). If the product defect is \(i\in I^+\), the scalar twist gives \(\omega_\xi(i)\) for both factors. By \citeby[Theorem~D]{RSST}, \(U_\lambda,\widehat U_\lambda\) acquire one quotient character \(\zeta_\sigma\) under a coefficient action \(\sigma\). Even if \(\zeta_\sigma(\iota)\) cancels the change of \(\xi\), the correcting functions for \(\beta_{\lambda,\xi},\gamma_{\lambda,\xi}\) agree. Hence, \(f_{L^+,I^+}\colon\beta_{\lambda,\xi}\mapsto\gamma_{\lambda,\xi}\) gives the comparison on \(L^+,I^+\).

The \(e\)-core \(\rho\vdash h\) and numbered quotient of \(\lambda\) come from the local label. On \(J\), it lies over \(\gamma_0=\eta(z)u_\rho\), with \(u_\rho=1\) if \(h=0\). The coordinates of \(J\) satisfy \(\prod_{k=1}^b N_e(x_k)\det D=z^2\), with \(D\in\mathrm{GL}_h^\kappa(q)\) and \(N_e(x_k)\) the \(e\)-slot determinant. If \(h=0\), the factor \(D\) is trivial. Since \(p\mid |X|\), \(b>0\). Write \(U_A,U_A^\vee\) for the oriented isotropic halves on \(V_A\). Since \(e\) is odd, on each slot of \(U_A\) no weights form a pair \(\lambda,-\lambda\). The different slots in \(U_A\) give independent weights. Thus, \(g^*\in\mathbf K^*\) cannot exchange \(U_A,U_A^\vee\), since it fixes the weights on \(\mathbf S^*\). Hence, \(C_{\mathbf K^*}(s)\le\mathbf J^*\) and the signed induction \(\alpha=\mathcal R_{K,J}(\gamma_0)\) is irreducible.

Then, \(M_\alpha=KI^+\) and \(K\cap I^+=J\). Indeed, a stabilizer in \(M^*\) of \([s]_{K^*}\) admits a correction in \(K^*\) to fix \(s\). By \citeby[proof of Lemma~7.16(iii)]{FeitMS}, it fixes or exchanges \(W_+,W_-\). Oriented rotations and permutations give \(I/J\), while the exchange gives \(jJ\) on the primal torus. Since \(e\) is odd, \(jJ\) lies outside \(I/J\). By \textup{Lemma~\ref{spind:orbit-inertia}}, the primal quotient is \(KI^+/K\). Both actions fix \(\rho\) and \(\eta(z)\), so they fix \(\gamma_0,\alpha\).
Put \(V=N_H(\mathbf S)\), with \(H=\langle\widetilde L,j,F_r\rangle\). Then, \(V\cap X=I^+\) and \(V\cap K=J\). Since \(H\) normalizes the oriented Levi \(L\), conjugacy of Sylow tori gives \(H=LV\). Thus, \(N_{XH}(\mathbf S)=MV\). After correction in \(M\), both paths have representatives in \(V\).

For \(\kappa=-1\) and \(h\ge2\), the active slots have sign \((-1)^b\). Since \(m=eb+h\) is even, \(V_R\) has sign \((-1)^h\). By \textup{Lemma~\ref{spind:quartic-coordinate}}, we obtain the quotients \(C,B\) in residual rank \(h\). On the half determinant \(z\), oriented operations fix \(z\), whereas \(j\) gives \(z\mapsto z^{-1}\) and acts on \(V_R\) by \(j_h\). On \(C\), \(j_h\) acts as \(F_r^f\). By \textup{Proposition~\ref{spind:quartic-local-field}}, the fibre product \((KV)\times_{V/J}V\) has an extension above \(\alpha\otimes\gamma_0^\vee\), also for \(j\in X\). By \textup{Lemma~\ref{spind:quartic-central-change}}, the scalar change gives \(Y\). Thus, \(Y\) is fixed by \(\HH\) and trivial on the diagonal of \(C_V(X)\).
For \(\kappa=1\) and \(h\ge2\), \(K\cap P_\pm\) have Levi \(J\) and radicals of order \(q^{\binom h2}\). Since both inductions afford \(\alpha\), the sums of \textup{Lemma~\ref{spind:quartic-split}} on \(K\cap U_\pm\) give the extension on \((KV)\times_{V/J}V\). Indeed, \(V\) stabilizes \(\{K\cap U_+,K\cap U_-\}\) and \(\HH\) fixes \(\sqrt q\). Given \(h\in\{0,1\}\), the groups \(K=J\) are tori for both \(\kappa\), so the extension is \((x,y)\mapsto\gamma_0(xy^{-1})\).

Use the extension just constructed for \(K,J,V\) and the common multiplicity-module construction in the proofs of Propositions~\ref{spind:clifford-transfer} and~\ref{spind:relative-assembly}, via \(KI^+/K\cong I^+/J\). Use the same inverse-factor module \(E_{\lambda,\xi}\) over \(\alpha,\gamma_0\), with \(jJ\)-operator from \hyperref[eq:spind-quartic-intermediate]{\(\gamma_{\lambda,\xi}\)}. Changing \(\xi\) to \(-\xi\) twists both modules by the \(I^+/I\)-sign, so induction gives \(f_{I^+,M}\) for both branches with common mixed functions and centralizing scalars. Clifford theory exhausts \(\Irr(M\mid\alpha)\), and Lemma~\ref{spind:orbit-inertia} gives a unique orbit over \([s]_{X^*}\). The group \(I\) contains an ambient Sylow \(p\)-subgroup, with all \(b\) blocks and their permutation \(p\)-part; the Sylow subgroup of \(K\) lies in the active tori of \(J\). Since the determinant cover has \(2\)-power kernel and cokernel, \([M:KI^+]\) and the degree multiplier are \(p'\)-numbers.

Compose the three comparisons using one model at each shared character \(\beta_{\lambda,\xi},\gamma_{\lambda,\xi}\), as in the proof of Proposition~\ref{spind:relative-assembly}. Rescaling either model changes the adjacent cochains inversely. Thus \(f_{\mathrm U(m)}=f_{I^+,M}\circ f_{L^+,I^+}\circ f_{X,L^+}\) gives \(\succeq_c\), also when a mixed operation sends \(\xi\) to \(-\xi\). Odd powers fix \(s\), since \(s^2=1\); conjugation by the graph automorphism supplies the other \(\mathrm U(m)\) class. At \(m=4\), the ambient Levi stabilizer acts on \(X\) by field and diagonal automorphisms fixing \(s\).
\end{proof}

\begin{theorem}
\label{spind:faithful-sector}\leavevmode\hypertarget{work-D691}{}
Let \(X=\operatorname{Spin}_{2n}^{\epsilon}(q)\), with \(q\) odd, \(n\ge5\) and \(\epsilon=\pm1\). Let \(p\) be an odd prime with \(p\mid |X|\) and \(p\nmid q\). Thus, we put \(d=\operatorname{ord}_p(q)\), take the marked Sylow \(d\)-torus \(\mathbf S\), and set \(M=N_{\mathbf X}(\mathbf S)^F\). On the natural overgroups of \(X,M\), there is an equivariant bijection \(f_-\) between the characters in \(\Irr_{p'}(X)\) and \(\Irr_{p'}(M)\) with central sign \(-1\) at \(z_0\).
By {\rm Definition~\ref{def:inductive}}, each pair \((\chi,f_-(\chi))\) satisfies \(\succeq_c\) on its stabilizer.
\end{theorem}
\begin{proof}
Let \(\chi\) be in the domain of \(f_-\), with rational label \(s\) and natural lift \(t\). By \textup{Lemma~\ref{spind:faithful-sign}}, \(F^*(t)=-t\). Thus, the sign spaces \(V_+,V_-\) have equal dimension. If \(V_+=V_-=0\), \textup{Corollary~\ref{spind:sign-free-odd}} gives the comparison on \(M\). Given \(\mathrm U(m)\) with even \(m\), the labels are \(\gamma_{\lambda,\xi}\) of \hyperref[eq:spind-quartic-intermediate]{the construction on \(I^+\)}.
Suppose that \(V_\pm\ne0\). If \(t^4=1\), put \(2a=\dim V_+\) and \(c=\dim V_i\). By \citeby[Lemma~7.16]{FeitMS}, the shapes are \(\mathrm I(a,a)\) for \(c=0\) and \(\mathrm Q(a,c)\) for \(c>0\). In both shapes \(\Z(C_{\mathbf X^*}(s))^\circ=1\). If \(2\mid e\), \textup{Proposition~\ref{spind:exchanged-multiplicity}} gives \(\succeq_c\), with field actions in multiplicity dimension \(2\). If \(2\nmid e\), \textup{Proposition~\ref{spind:exchanged-inverse}} places the active blocks in \(V_i\oplus V_{-i}\), of half-rank \(c\). Since \(p\mid |X|\), the shape with \(c=0\) has no \(p'\)-degree character. If \(c>0\), then \(2\le 2a+c_0\le e\), so odd \(e\) is at least \(3\). By \textup{Proposition~\ref{spind:exchanged-inverse}}, the sign of \(V_A\) is the given one. Thus, at \(N_X(Q_0)\), \textup{Corollary~\ref{spind:odd-exchange-all}} gives \(\succeq_c\). Given a cuspidal label of rank \(a=h^2\) with \(2\mid h\), the exponent in \textup{Proposition~\ref{spind:odd-exchange-cuspidal}} is \(h/2\bmod2\) at \(\lambda\) and its core \(\rho\). Conversely, the rank and scalar of \(\psi\) give \([s]\) by \textup{Proposition~\ref{spind:exchanged-inverse}}.

Assume now that \(t^4\ne1\). By \citeby[Proposition~7.3, Step~1 and the proof of Lemma~7.16]{FeitMS}, the torus \(\mathbf Z_s=\Z(C_{\mathbf X^*}(s))^\circ\) gives the proper Levi \(\mathbf L^*=C_{\mathbf X^*}(\mathbf Z_s)\). Then, \(Y\) is the zero-weight space of \(\mathbf Z_s\), and \(t_Y=t|_Y\) has \(F^*(t_Y)=-t_Y\). If \(s\) is central on \(\mathbf L^*\) or \(\dim Y\le6\), \textup{Theorem~\ref{spind:uniform-low-residue}} gives the comparison. Otherwise, put \(\mathbf R=\operatorname{Spin}(Y)\) and \(R=\mathbf R^F\). Let \(f_R\) be the residual comparison on \(R\), and take \(H\) from \textup{Lemma~\ref{spind:shared-quotient}}. Since \(s\) is eligible, fix \(s\in C_{\mathbf X^*}(P^*)\) for the marked Sylow subgroup \(P^*\). Then, \(\mathbf Z_s\) centralizes the characteristic base \(Q^*\) of \(P^*\), so \(\mathbf Z_s\le C_{\mathbf X^*}(\mathbf S^*)\). Thus, on the common torus \(\mathbf T^*\), duality gives \(\mathbf S\le\mathbf L\) by \textup{Section~\ref{spind:local-transfer}}. By \textup{Lemma~\ref{spind:uniform-shared-quotient}}, \(R\times H\to L\) has kernel and cokernel of order \(2\). Thus, the degree condition passes to \(R,H\) at odd \(p\).

Suppose that \(j\in\mathrm{SO}(V)\) acts by \(t\mapsto -t\). Given any nonquartic reciprocal pair \(\{x,x^{-1}\}\), the map \(j\) gives its negative \(\{-x,-x^{-1}\}\). Thus, for nonzero weights \(\lambda\) of \(\mathbf Z_s\), Proposition~\ref{spind:uniform-fourth-power} gives balanced blocks \(U_\lambda\). On \(Y\), the nonsign spectrum lies in \(\{i,-i\}\), so \(t_Y\) has exchanged shape \(\mathrm I\) or \(\mathrm Q\). For the determinant cover \(H\), \textup{Proposition~\ref{spind:uniform-parent-descent}} gives \(\succeq_c\). Since \(C_{\mathbf A_0}(t|_{Y^\perp})\) is connected, Lang gives an \(F^*\)-fixed exchange by \textup{Lemma~\ref{spind:fibre}}. Thus, \(\{[s]\}\) is the fibre in \(\mathbf L^*\).
\hypertarget{work-D676}{}If \(t\) and \(-t\) are not conjugate in \(\mathrm{SO}(V)\), each pair has independent scalars. Hence, \(Y=V_+\oplus V_-\) and \(t_Y\) has shape \(\mathrm I(a,a)\). On \(H\), take \hyperref[eq:spind-scalar-translate]{the scalar comparison} with \(\alpha_c\). Since \(F^*\) exchanges its two scalar lifts, \(\alpha_c(z_0)=-1\) at both ends. By \textup{Corollary~\ref{spind:exchanged-discriminant}}, if \(V_+\) is split over \(\F_{q^2}\), the fibre is \(\{[s]\}\). Otherwise, take both \([s],[s^\sharp]\), distinct in \(X^*\).

For the projected Sylow torus \(\mathbf S_R\), we put \(I_R=N_{\mathbf R}(\mathbf S_R)^F\) and \(J_R=C_{\mathbf R}(\mathbf S_R)^F\). If \(p\nmid|R|\), then \(I_R=J_R=R\) and \(f_R\) is the identity. If \(p\mid|R|\) and \(\dim Y\ge10\), choose the above maps on \(R,I_R\) for \(\mathrm I,\mathrm Q\). By \textup{Proposition~\ref{spind:exchanged-inverse}}, we obtain the \(J_R\)-orbit. If \(\dim Y=8\), the shape \(\mathrm I\) follows from \textup{Lemma~\ref{spind:rank-four-involution}} and \(\mathrm Q\) follows from \textup{Lemma~\ref{spind:rank-four-frame}} and \textup{Proposition~\ref{spind:rank-four-flags}}. Given \(\mathrm Q\), choose \(\alpha_u\) on \(J_R\) for \(u=1,\mathrm{St}\). After restoration of \(\mathbf L\), the action on \(Y\) is by semilinear similitudes \(h\) with \(B(hv,hw)=c_h B(v,w)^{\varphi_h}\) for the form \(B\). Thus, they fix the vector kernel \(\langle z_0\rangle\), and \(f_R\) is equivariant even for split \(D_4\).

With \(L=\mathbf L^F\), we put \(K=C_{\mathbf X}(\mathbf S)^F\) and \(J=K\cap L\) and \(I=M\cap L\). In both paths, \(z_0\) acts by \(-1\) on both projected representations. Thus, \((z_0,z_0)\) acts trivially on the tensor \(V_R\otimes V_H\). By \textup{Lemma~\ref{spind:shared-quotient}}, \(J,I,L\) have a common quotient of order \(2\). By \textup{Proposition~\ref{spind:uniform-projected-middle}}, we obtain \(f_{L,I}:\beta\mapsto\nu\) on the projected fibre for \(\beta\in\Irr_{p'}(L)\) and \(\nu\in\Irr_{p'}(I)\). \(f_{L,I}\) is equivariant on the stabilizer \(A_\pi\) of the projected class \([\pi(s)]\), including block permutations in \(A_\pi\).

Given a singleton fibre \(\{[s_L]\}\), \textup{Lemma~\ref{spind:orbit-inertia}} gives one eligible \(M\)-orbit of \(K\)-series over \([s]\). Thus, a correction in \(M\) restores the chosen \(K\)-series. Since \((g,\sigma)\) returns the \(K\)-series, take its correction \((g',\sigma)\) from \textup{Section~\ref{spind:local-transfer}}. Thus, \((g',\sigma)\) restores \(\mathbf L\) and both induction marks. \(I\) aligns the \(J\)-constituent by a correction fixing \(\beta,\nu\). If the fibre is \(\{[s_L],[s_L^\sharp]\}\), we set \(W=(M\cap N_X(\mathbf L))/I\). By \textup{Proposition~\ref{spind:orbit-descent}}, \(W\) acts freely on \([s_L],[s_L^\sharp]\) and their \(W\)-orbits. Since \(f_{L,I}\) is equivariant, the \(W\)-coset returning \(\beta\) also returns \(\nu\). By \textup{Lemma~\ref{spind:sharp}}, \((s^\sharp)^{g,\sigma}=(s^{g,\sigma})^\sharp\). Thus, one \(W\)-coset serves both inductions even for \(e_{[s_L]}\ne e_{[s_L^\sharp]}\).

By \citeby[Proposition~7.3, Steps~1--2]{FeitMS}, the lift of \(\mathbf Z_s\) fixes \(V_\pm\) pointwise. Thus, the cocharacter \(\lambda_s\) gives a radical \(\mathbf U\) with Levi \(\mathbf L\), fixed by stabilizers of field degree \(0\). On \(\mathbf K=C_{\mathbf X}(\mathbf S)\), the same \(\lambda_s\) gives the stable radical \(\mathbf U\cap\mathbf K\) with Levi \(\mathbf J=\mathbf K\cap\mathbf L\). For the field lift \(\varphi\), take the \hyperref[spind:actual-wrap]{relations for \(\varphi\)}. Given a mixed action \((g,\sigma)\), take the change of \(\mathbf U\) from \textup{Section~\ref{spind:dual-transport}}. Hence, on \(\{[s]\}\), by \textup{Proposition~\ref{spind:relative-assembly}}, we obtain \(\succeq_c\) for the composition through \(f_{L,I}\). On \(\{[s],[s^\sharp]\}\), both classes have scalar \(-1\) at \(z_0\), so the composition gives \(\succeq_c\) by \textup{Proposition~\ref{spind:orbit-descent}}.
Finally, every \(\psi\in\Irr_{p'}(M)\) restricts to an eligible \(M\)-orbit of rational \(K\)-series. Since the \(K\)-constituents are \(M\)-conjugate, each torus pair \((\mathbf T^*,s)\) gives one ambient class \([s]_{X^*}\) for the orbit. The condition \(\psi(z_0)=-\psi(1)\) is the sign \(F^*(t)=-t\). The inverse on each fibre of \([s]\) gives the preimage of \(\psi\). Thus, the stated target is \(\operatorname{im}f_-\).
\end{proof}

\subsectionanchor{spind:odd-exchange-cover}
Let \(q=r^f\) be odd, with primes \(r,p\) and \(p\ne r,2\). Thus, in \citeby[Lemma~7.16]{FeitMS}, the shape \(Q(a,c)\) has sign factors of rank \(a\) and a factor of type \(A_{c-1}\). For the exchanged \(Q(a,c)\), take the labels of \(\mathrm{SO}_{2a}^{\eta}(q^2)\), with \(n=2a+c\ge5\). The series is faithful on \(\langle z_0\rangle\). Put \(N=\operatorname{Spin}_{2n}^{\epsilon}(q)\), and for \(P\in\Syl_p(N)\) let \(Q_0\) be its characteristic abelian base. Thus, \(M=N_N(Q_0)\) contains \(N_N(P)\), including when \(P\) has a permutation part.

Put \(e=\operatorname{ord}_p(q^2)\), with \(e\ge3\) odd, and \(d=\operatorname{ord}_p(q)\). Thus, we put \(t=1\) for \(d=e\) and \(t=-1\) for \(d=2e\). In the eligible domain, the \(A_{c-1}\)-factor has sign \(t=-\eta_q(-1)\), for quadratic \(\eta_q\in\Irr(\F_q^\times)\). Choose a primitive \(r\)-th root \(\zeta_r\) and write \(\sigma(\zeta_r)=\zeta_r^{b_\sigma}\) for \(\sigma\in\mathcal H_p\). Put \(\varepsilon_\sigma=(b_\sigma/r)=(-1)^{h_\sigma}\). Then,
\phantomsection\label{eq:odd-quartic-i}
\(\sigma(i)/i=\varepsilon_\sigma^f\).
Indeed, \(q^e\equiv t\pmod p\) and odd \(e\) give \((q/p)=t^{(p-1)/2}\). By quadratic reciprocity, \((p/r)^f=(t\eta_q(-1))^{(p-1)/2}=(-1)^{(p-1)/2}\). Thus, the \(p\)-power map gives \(\sigma(i)/i=\varepsilon_\sigma^f\) by iteration for each \(\sigma\).

\begin{lemma}
\label{spind:odd-pin-cover}\leavevmode\hypertarget{work-D208}{}
Take prime-field models of determinant \(1\) for \(N\) and the blocks \(V_A,V_R\). Suppose that the Pin lifts \(w,v=v_Av_R\) both have parity \(\tau=h+\tau_R\bmod2\), where \(h\) is the active rank. Let \(\omega\) be the prime-field volume with \(\omega^2=z_0^n\). Then, the common cover \(A\) of both parents has \(b^{4f}=v^{-4}\), \(D=b^fv\) and \(D^4=1\). The even representative \(j\) of the remaining diagonal normalizes \(Q_0\) and satisfies \(jDj^{-1}=\omega^{-1}D\) and \(jD^2j^{-1}=z_0^{c+\tau}D^2\).
\end{lemma}
\begin{proof}
In the algebraic Pin group, put \(F=\operatorname{Int}(v)F_q\), \(Z=\langle z_0,\omega\rangle\) and \(\partial_F(x)=F(x)x^{-1}\). Define \(K=\{x:\partial_F(x)\in Z\}\) and \(K_0=\{x\in K:\partial_F(x)\in\langle z_0\rangle\}\). Thus, \(F(\omega)=z_0^\tau\omega\), and every \(x\in K\) satisfies \(F^4(x)=x\). Hence, \(K\) is finite. On \(K_0\), the parity \(a(x)\) and exponent \(d(x)\) in \(\partial_F(x)=z_0^{d(x)}\) define \(\pi_{\rm bd}=(a,d):K_0\to\F_2^2\) with kernel \(N\). By Lang's theorem on \(\mathbf{Spin}\), we obtain the even boundaries \(1,z_0\). A rational reflection of norm \(1\) gives odd parity, so \(K_0/N\cong C_2^2\). The remaining coset has boundary in \(\omega\langle z_0\rangle\). Let \(A=\langle K,b\rangle\), with \(b\) acting by \(F_r\) and \(b^{4f}=v^{-4}\). Then, \(D\) acts by \(F\) and \(D^4=1\) in \(A\), whereas the base parent matrices have \(R(D)^2=I\).

Since \(wv^{-1}\in\mathbf{Spin}\), Lang's theorem gives \(x\in\mathbf{Spin}\) with \(F_q(x)=w^{-1}xv\) for the twisted Frobenius \(F\). Thus, \(c_x:y\mapsto xyx^{-1}\) is a rational isomorphism with \(c_x(\omega)=\omega\). The prime-field lifts differ by \(xF_r(x)^{-1}\). Since \(F_r(v)=v\) and \(F_r(w)=w\), \(xF_r(x)^{-1}\) is rational and even. \(c_x\) matches \(D\) and the relation for \(b^{4f}\). Thus, any twist \(\nu\) trivial on the finite Pin group \(K\) takes equal values on the two \(F_r\)-lifts.

On the blocks \(V_A,V_R\), write \(a_A,a_R\) for parities and \(d_A,d_R\) for boundary exponents. For homogeneous \(x,y\) on distinct blocks, by \citeby[Theorem~24.56]{MilneClifford}, \(xy=(-1)^{a(x)a(y)}yx\). Hence, membership in \(M\) has the conditions
\phantomsection\label{eq:odd-exchange-kernels}
\(a_A+a_R=0\) and \(d_A+d_R+\tau_Ra_A+h a_R=0\) in \(\F_2\). The boundary signs from \(v_A,v_R\) on opposite blocks give \(\tau_R a_A+h a_R\). Since an element of \(N_K(Q_0)\) stabilizes \(V_R\) and permutes the \(Q_0\)-blocks, the conditions characterize \(M\). Thus, \(B=N_K(Q_0)\langle b\rangle\) has \(N\cap B=M\).

Given any \(g\in A\), Sylow conjugacy in \(N\) restores \(P^g\) to \(P\). Hence, it also restores \(Q_0^g\) to \(Q_0\) by characteristicity. Thus, \(A=NB\). \(C_A(N)=\langle z_0,\omega,D\rangle\). Indeed, \(x\in C_A(N)\) has field exponent \(fu\) for some \(u\). Then, \(xD^{-u}\) acts linearly on the natural space \(V\) and centralizes \(N\). Thus, its image on \(V\) is scalar. \(\omega\) lifts the scalar \(-I\). Thus, \(C_A(N)\) fixes \(Q_0\) pointwise.
Since the active torus \(\mathbf T_A\) and residual group \(\mathbf{Spin}(V_R)\) centralize \(Q_0\), Lang's theorem there gives even \(j\) with \(\partial_F(j)=\omega\). Since \(F(j)=\omega j\), \(jDj^{-1}=\omega^{-1}D\). \(F(\omega)=z_0^\tau\omega\) and \(\omega^{-2}=z_0^n=z_0^c\) give \(jD^2j^{-1}=z_0^{c+\tau}D^2\).
\end{proof}

\begin{proposition}
\label{spind:odd-exchange-mixed}\leavevmode\hypertarget{work-D209}{}
On the cover \(A\) of {\rm Lemma~\ref{spind:odd-pin-cover}}, take parents \(R_G,R_M\) on \(K_0\langle b\rangle\) and \(B_0=(K_0\cap N_K(Q_0))\langle b\rangle\). Suppose that \(\HH\) fixes both finite restrictions. On \(b\), both coefficient ratios are \(\varepsilon_\sigma^E\), and the finite parts have ratio \(1\). For either \(R=R_G,R_M\), the independent twists have operators \(S=R(D)\) and \(U=i^nR(\omega)\). If \(j\) exchanges the orientations of \(R_G\) and of \(R_M\), the pairs \((\chi,\psi)\) in both orientations satisfy \(\succeq_c\).
\end{proposition}
\begin{proof}
The two finite quotients have order \(4\).
Their self-twists give bases \(1,S,U,SU\) of the two restriction
commutants by \citeby[Lemma~5.2 and Problem~5.3]{IsaacsCT}.
Identify both with
\(C=K\langle S,U\mid S^2=U^2=1,\ SU=(-1)^\tau US\rangle\),
where \(K=\Q^{\rm ab}\).
The \hyperref[eq:odd-exchange-kernels]{kernel conditions}
identify the quotient coordinates on the global and local parents.
Conjugation by \(g\) has signs \((-1)^{d(g)},(-1)^{a(g)}\) on
\(D,\omega\), respectively.
The \hyperref[eq:odd-quartic-i]{coefficient formula} gives the common
signs \(\varepsilon_\sigma^{Ef},\varepsilon_\sigma^{cf}\) there.
Together with the given coefficient ratio \(\varepsilon_\sigma^E\)
at \(b\), these identify the ordinary and mixed actions on \(C\)
and the full parent correcting functions.

Lemma~\ref{red:common-endomorphism} applies.
For \(\tau=0\), pair the \(D\)- and \(\omega\)-eigenspaces by their
eigenvalues, including \(D=1\), \(\omega=\kappa\) with
\(\kappa^2=(-1)^n\).
For \(\tau=1\), \(C=M_2(K)\) cancels the common multiplicity two.
In either case the balanced Hom space gives an invariant ordinary
extension of \(\chi\otimes\psi^\vee\).
By Lemma~\ref{spind:odd-pin-cover},
\(C_A(N)=\langle z_0,\omega,D\rangle\).
Their matrices are the same elements of \(C\) on both sides,
with \(z_0=-I\), so their diagonal action on that extension is trivial.
Corollary~\ref{exc:projective} gives \(\succeq_c\).

For the explicit correcting function when \(\tau=1\), take
\(Z_1=\operatorname{diag}(1,-1)\),
\(X_1=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
and \(\zeta=1\) for even \(n\), \(\zeta=-i\) for odd \(n\).
On the common multiplicity space use
\(L(a,d,u)=Z_1^a(\zeta X_1)^d\), with factor
\(\alpha(x,y)=(-1)^{d_xa_y+nd_xd_y}\).
The coefficient intertwiner
\(Z_1^{nfh_\sigma}X_1^{Efh_\sigma}\)
leaves the constituent ratio \(\varepsilon_\sigma^{E(u+fa)}\).
Multiplying by \(\alpha(g,y)/\alpha(y,g)\) gives
\phantomsection\label{eq:odd-exchange-ratio}
\(\mu_{g,\sigma}(y)=
 \varepsilon_\sigma^{E(u_y+fa_y)}(-1)^{d_ga_y+d_ya_g}\);
the two \(nd_gd_y\) terms cancel.
Finally transport both parents by \(j\) for the second orientation.
Lemma~\ref{spind:odd-pin-cover} retains the actual
\(jDj^{-1}\) and \(jD^2j^{-1}\), so the same comparison holds there.
\end{proof}

\subsectionanchor{spind:odd-exchange-stair}

\begin{lemma}
\label{spind:odd-quartic-square}\leavevmode\hypertarget{work-D201}{}
Given \(Q(1,c)\), the rational orthogonal torus has sign \(\eta=(-1)^{c+\tau}\), with \(\tau\in\F_2\). Thus, we compare the square \(w^2\) on the source with \(v_R^2\) on the residue.
Let \(\delta_m=(m,m-1,\ldots,1)\), with \(m\ge2\) and \(c=m(m+1)/2\). By {\rm \citeby[Proposition~7.35, Step~2]{FeitMS}}, let \(w\) be the selected lift. Thus, write \(w^2=z_0^{Q_w}\). If \(\eta=1\), then \(Q_w=\binom c2\bmod2\). If \(\eta=-1\), the orientations of \(w\) and \(\omega w\) give opposite values of \(Q_w\).
\end{lemma}
\begin{proof}
Put \(k=\lceil m/2\rceil\). By \citeby[(7.34) and Proposition~7.35, Step~2]{FeitMS}, the \(2\) singleton blocks accompany \(k-1\) doubled planes. Hence, diagonalization gives \(2k\) odd blocks of sizes \(2m-1\bmod4\). Their Clifford volumes \(e_i\) satisfy \(e_i^2=z_0^{m-1}\) and \(e_ie_j=z_0e_je_i\) for \(i\ne j\). For the determinant vector \(\Delta\), we put \(d=|\Delta|\) and \(w=e_\Delta\), the ordered volume product. Thus, \(\tau=d\bmod2\) and \(Q_w=\binom d2+(m-1)d\bmod2\). Since \((\omega w)^2=z_0^{c+\tau}w^2\), the orientations for \(\eta=-1\) have opposite bits. If \(\eta=1\), \(\tau=c=k\bmod2\).
Suppose that a doubled plane \(E\) has square determinant. Since \(E\) represents both classes, its bases admit \((0,0)\) and \((1,1)\). Thus, \(d\) varies by \(2\) on the fixed source. By \citeby[Proposition~7.35, Step~2]{FeitMS}, \(B_\Delta\) covers \(H_\Delta=\{u\in\F_2^{2k}: |u|\equiv0\bmod2,\ \Delta\cdot u=0\}\), with \(e_u^2=z_0^{|u|/2}\).

If \(2\mid k\), \(\tau=0\), and \citeby[Proposition~7.35, Step~2]{FeitMS} excludes constant \(\Delta\). Thus, the commutator radical on \(H_\Delta\) is \(\langle\mathbf1,\Delta\rangle\). For the scalar \(\xi_\Delta\) on \(e_\Delta\), \(\xi_\Delta^2=(-1)^{d/2}\). Let \(\sigma\) fix \(\zeta_r\) and act by \(i\mapsto -i\). Thus, \(\sigma\) fixes the additive character \(\theta\) and, since \(2\mid c\), the central character \(\omega_\chi\). The faithful character \(\vartheta_\Delta\) is zero off \(\Z(B_\Delta)\). Hence, \(\vartheta_\Delta^\sigma=\vartheta_\Delta\) exactly when \(\xi_\Delta\in\mathbb R\). Thus, the two bases give \(\chi^\sigma=\chi\) and \(\chi^\sigma\ne\chi\) by \citeby[Proposition~7.35, Step~2]{FeitMS}.

If \(2\nmid k\), \(d\) is odd. Thus, \(H_\Delta\) has nondegenerate commutator form and \(B_\Delta\) is extraspecial. Its unique faithful character \(\vartheta_\Delta\) has degree \(2^{k-1}\) and rational values. Let \(C_{\rm src}\) be the reductive source, with character \(\psi_{\rm src}\). If \(\eta_q(b)=-1\), we multiply the grading lift by \(\omega\) for the additive change by \(b\). Since \(F(\omega)=z_0\omega\), this lift is rational and fixes \(\vartheta_\Delta\). Thus, the bijection of \citeby[Proposition~7.35, Step~2]{FeitMS} gives \(\chi^\sigma=\chi\) under coefficients. By \citeby[Proposition~7.35]{FeitMS}, \(\psi_{\rm src}\) has values in \(\mathbb Q(\zeta_r)\). Since \(r\nmid |C_{\rm src}|\), it has values in \(\mathbb Q(\zeta_r)\cap\mathbb Q(\zeta_{|C_{\rm src}|})=\mathbb Q\). Hence, its invariant form \(B_{\rm src}\) is symmetric or alternating. Since \(\psi_{\rm src}|_{B_\Delta}\) is irreducible, its indicator is \(\nu(\psi_{\rm src})\) in both bases, given by \(B_{\rm src}\).
The indicator on \(B_\Delta\) is \(2^{-(k-1)}\sum_{u\in H_\Delta}(-1)^{|u|/2}=(-1)^{(k-d)/2}\). Indeed, the even-weight sum \(\operatorname{Re}(1+i)^{2k}=0\) since \(k\) is odd. The corresponding \(\Delta\)-weighted sum is \(\operatorname{Re}((1+i)^{2k-d}(1-i)^d)=2^k(-1)^{(k-d)/2}\). Their average gives the sum on \(H_\Delta\). Thus, the indicator of \(\vartheta_\Delta\) changes sign under \(d\mapsto d+2\), contrary to the fixed symmetry of \(B_{\rm src}\).
Consequently, each of the \(k-1\) planes has bits \(0,1\). If \(m=2\), there are no doubled planes. Since \(d\equiv k\bmod2\), exactly one singleton is nonsquare and \(d=k\). Substitution of \(m=2k-1\) and \(m=2k\) gives \(Q_w=\binom k2\) and \(Q_w=\binom{k+1}2\), respectively, modulo \(2\). Since the corresponding values of \(c\) are \(k(2k-1)\) and \(k(2k+1)\), both give \(Q_w=\binom c2\bmod2\).
\end{proof}

\begin{lemma}
\label{spind:odd-quartic-stair-parent}\leavevmode\hypertarget{work-D203}{}
For the staircase source of exchanged \(Q(1,c)\), the faithful Pin parent \(R\) has ratio \(\varepsilon_\sigma^{Q_w+1}\) on \(b\) and ratio \(1\) on the finite part. Sizes \(1,0\) give the same ratios. In each, \(Q_w=0\) at \(\eta=1\), and \(Q_w\in\{0,1\}\) at \(\eta=-1\).
\end{lemma}
\begin{proof}
Take \(u_0\) perpendicular to the natural space \(V\), with \(Q(u_0)=1\). Thus, the odd-spin lift \(w_B=wu_0^\tau\) has \(w_B^2=z_0^{Q_w+\tau}\), and the field generator has \(f\)-th power \(w_B^{-1}\). Given \(m\ge3\), \citeby[Proposition~7.35, Step~2]{FeitMS} gives \(B_0\) and its irreducible module \(V_{\rm src}|_{B_0}\). The matrix pairs \(Z_1,X_1\) of \textup{Proposition~\ref{spind:odd-exchange-mixed}} give \(B_0\)-matrices over \(\mathbb Q(i)\) with the given central scalars. Since \(\dim E_j\le2\) on the multiplicity spaces, the stabilizer \(C\) has \(r\nmid |C|\).

If \(\sigma\) fixes \(\zeta_r,i\), it fixes the additive source and \(V_{\rm src}|_{B_0}\). Thus, by \citeby[Proposition~7.35, Step~2]{FeitMS}, uniqueness gives the field \(\mathbb Q(\zeta_r,i)\) for the values on \(V_{\rm src}\). Since the restriction to \(C\) also has values in \(\mathbb Q(\zeta_{|C|})\), its values lie in \(\mathbb Q(i)\). If \(\sigma\) fixes \(\mathbb Q(i)\), both \(C\)-models have equal characters. An intertwiner \(T_\sigma\) centralizes the \(B_0\)-matrices, so it is scalar. Thus, \(\sigma\) fixes all matrices on \(C\). The pinned \(F_r\) fixes the additive character and \(B_0\)-matrices. Hence, the source is \(F_r\)-stable by \citeby[Proposition~7.35, Step~2]{FeitMS}. Since the \(B_0\)-source is irreducible, its intertwiner on \(C\) is scalar. Thus, take \(B_{\rm src}=I\) before field normalization. If \(m=2\), we choose the source line \(\ell_2\) from \citeby[Proposition~7.35, Step~2]{FeitMS} on the finite centre.

Let \(\kappa\) be the scalar of \(w_B\) on \(V_{\rm src}\). If \(\tau=1\), the graph extension at \(w_B\) fixes \(\psi_{\rm src}\) because the \(f\)-th field power acts by \(w_B^{-1}\). Put \(f_2=2^{v_2(f)}\) and, normalize the field map by \(\alpha\in\mu_{4f_2}\) with \(\alpha^f=\kappa^{-1}\). Thus, \(\kappa^2=(-1)^{Q_w+\tau}\). If \(2\mid f\), then \(t=-1\), \(q\equiv1\bmod4\) and \(v_2(\operatorname{ord}_p(r))=1+v_2(f)\). In particular, \(p\equiv1\bmod 2f_2\). Given a primitive \(\zeta\in\mu_{4f_2}\), the ratio is \(\zeta^p/\zeta=(-1)^{(p-1)/(2f_2)}=(r/p)=(p/r)\), by the \(2\)-part \(2f_2\) of \(\operatorname{ord}_p(r)\). Thus, on \(\alpha\) the sign has exponent \(Q_w+\tau\bmod2\). If \(f\) is odd, we choose \(\alpha\in\mu_4\). The \hyperref[eq:odd-quartic-i]{ratio on \(i\)} gives exponent \(Q_w+\tau\) including the scalar on \(w_B\).

For odd \(f\) with \(\tau=0\), a coefficient action with \(\zeta_r\mapsto\zeta_r,\ i\mapsto-i\) is corrected by \(e_u\) with \(|u|\equiv c\) and \(\Delta\cdot u=Q_w\bmod2\). The equations are independent if \(\Delta\) is nonconstant. If \(\Delta\in\{0,\mathbf1\}\), the formula for \(Q_w\) in \textup{Lemma~\ref{spind:odd-quartic-square}} gives consistency. If \(\tau=1\), the reductive source is rational, and \(\omega^{Q_w+\tau}\) corrects the graph scalar. Both \(e_u\) and \(\omega^{Q_w+\tau}\) are \(F_r\)-fixed. For the block sizes \(d_i\) of \citeby[(7.34)]{FeitMS}, the half-grading gives \(\sum_i(d_i^2-1)/8\equiv1\bmod2\). Thus, the additive ratio is \(\varepsilon_\sigma\). The finite corrections in induction are \(e_u,\omega^{Q_w+\tau}\). Hence, the odd-spin ratio is \(\varepsilon_\sigma^{Q_w+\tau+1}\). The Pin model multiplies by \(U\) on odd matrices. Thus, it adds \(\tau\) to the exponent, giving \(\varepsilon_\sigma^{Q_w+1}\).

For residual size \(1\), the Jordan blocks have sizes \(5,1\) and volumes with square \(1\). The Whittaker line \(\ell_1\) has multiplicity \(1\) in the overgroup \(\widetilde N\) with connected centre. Diagonal translates of \(\ell_1\) distinguish the spin constituents \(\chi\), with source lines indexed by \(\omega_\chi\). If \(\eta=1\), \(|\Delta|=1\). If \(\eta=-1\), \(|\Delta|\in\{0,2\}\). This gives the stated values of \(Q_w\). The half-grading exponent is \((5^2-1)/8\equiv1\bmod2\).

If the residual size is \(0\) and \(\eta=1\), the spin group is \(\mathrm{SL}_2(q)^2\). Take \(W_+,W_-\) of \textup{Lemma~\ref{spind:equal-rank-one}}. Thus, on \(W_+\boxtimes W_-\), \((-I,-I)\) acts by \(-1\). In trace coordinates, \(\ell_{\rm src}\) is spanned by \((\delta_1+\delta_{-1})\otimes(\delta_1-\delta_{-1})\). Thus, on \(U_1\), the weights for distinct classes in \(\F_q^\times/(\F_q^\times)^2\) are disjoint away from \(0\). A nonsquare diagonal \(h\) changes both classes. The graph \(\gamma\) swaps the factors of \(\mathrm{SL}_2(q)^2\). Thus, changing one class in \(W_+\boxtimes W_-\) gives the other parent. For sizes \(3,1\), both determinant vectors \(00,11\) have \(Q_w=0\).

If the residual size is \(0\) and \(\eta=-1\), take the odd Weil space of \(\mathrm{SL}_2(q^2)\) in either trace class. Choosing block \(3\) or \(1\) gives \(Q_w\in\{0,1\}\). On the point masses, \(P_r\delta_x=\delta_{x^r}\). Since \(a^2=b_\sigma\), dilation by \(a\) implements \(\sigma\). On the odd space \(W_-\), the dilations by \(a,-a\) differ by \(-1\). Hence, the commutator with \(P_r\) is \(\varepsilon_\sigma\). In \(\mu_{4f_2}\), choose \(\alpha\) with \(\alpha^f=i^{Q_w+1}\). Then, \((\alpha P_r)^{2f}=(-1)^{Q_w+1}\), the scalar on \(w_B^{-2}\). Since \(\tau=1\), the ratio on \(\alpha P_r\) has exponent \(Q_w\) before the Pin lift comparison. If \(R=e=3\), the core has size \(1\) and \(\eta=-1\), so the source has blocks \(5,1\).
\end{proof}

\hypertarget{higher-staircase-field}{}Let \(s\ge2\), with staircase \(\delta_m=(m,m-1,\ldots,1)\) of size \(b=m(m+1)/2\). Put \(n_b=2s^2+b\). Thus, the empty staircase has shape \(\mathrm I(s^2,s^2)\), and the exchanged form has \(\tau=s+b\bmod2\) by \citeby[(7.23)]{FeitMS}. Let \(d_i\) be the odd block sizes. Given \(E_j\), diagonalization gives determinant bits \(\Delta_i\in\F_2\). Thus, in the model of determinant \(1\), the prime-field unit volumes \(e_i\) give \(w=e_\Delta=\prod_{\Delta_i=1}e_i\) in increasing index order. Since \(d_i\) is odd, conjugation by \(w\) gives determinant bit \(\Delta_i\) on block \(i\). Thus, the marked form has Frobenius \(F=\operatorname{Int}(w)F_q\). \(w^2=z_0^{Q_b}\), where \(Q_b=\binom{|\Delta|}{2}+\sum_i\frac{d_i-1}{2}\Delta_i\bmod2\).

With the chosen \(\chi\), let \((U,\theta)\) be the source pair and \(e_\theta\) its isotypic projector. Thus, on \(W=e_\theta V_\chi\), \citeby[Proposition~7.30, Steps~3--5]{FeitMS} gives an irreducible module for \(U\rtimes C\) with multiplicity \(1\) in \(V_\chi\). \(W\) restricts irreducibly to \(B_\Delta=\{\pm e_v: |v|\equiv0,\ \Delta\cdot v=0\bmod2\}\). In the orbit of \(\chi\) under the regular overgroup, the \(N\)-orbit of \((U,\theta)\) and the \(B_\Delta\)-character determine \(\chi\). Step~4 includes \(m>2s\) since \(F\) exchanges the orthogonal factors. Since \(\dim E_j\le2\) for each plane or line, \(r\nmid|C|\). By Step~5, the \(C\)-character has values in \(\mathbb Q(\zeta_r,i)\cap\mathbb Q(\zeta_{|C|})\subseteq\mathbb Q(i)\). By \textup{Lemma~\ref{spind:odd-quartic-stair-parent}}, choose \(B_\Delta\)-matrices over \(\mathbb Q(i)\). Hence, if \(\sigma(i)=i\), a coefficient intertwiner centralizes \(B_\Delta\). By Schur, it is scalar. Thus, \(\rho_C\) is over \(\mathbb Q(i)\).
The map \(F_r\) fixes \(e_i\) and the absolute-trace character \(\theta\). The cuspidal labels and \(\delta_m\) are fixed. If \(\tau=0\), \citeby[(7.24)]{FeitMS} distinguishes the classes by \(\omega_\chi(\omega)\), where \(F_r(\omega)=\omega\). Thus, \(F_r\) fixes the regular orbit of \(\chi\) and its marked source \(W\), including the character on \(C\). The intertwiner \(B_{\rm st}\) centralizes \(B_\Delta\), so take \(B_{\rm st}=I\) on \(W\).

Given \(b'\in\F_r^\times\), the half-grading lift \(d_{b'}\) gives \(\theta\mapsto\theta^{b'}\). Since the block has dimension \(2u+1\), the weights \(u,u-1,\ldots,-u\) give spinor norm \((b')^{u(u+1)/2}\). The exponents have sum \(s\bmod2\). Indeed, in \citeby[(7.25)]{FeitMS}, leading pairs \((d,d-4)\) give \(1\bmod2\) each, as do pairs \(4j-1,4j-3\). In \citeby[(7.26)]{FeitMS}, the \(2s\) leading sizes give \(s\bmod2\), and doubled sizes give \(0\bmod2\). Thus, \(F_r(d_{b'})d_{b'}^{-1}=z_0^{\,s(1-(b'/r))/2}\). The grading torus \(\mathbf T_{\rm gr}\) centralizes the isometries on all blocks \(V_i\). Given a block lift \(g\), \([\widetilde{\mathbf T}_{\rm gr},g]\subseteq\langle z_0\rangle\). Since the spin lift \(\widetilde{\mathbf T}_{\rm gr}\) is connected, the commutator is \(1\). Hence, \(d_{b'}\) centralizes \(C,w\).

If \(\tau=1\), then \(F(\omega)=z_0\omega\). Thus, a power of \(\omega\) times \(d_{b'}\) lies in \(N\) and restores \(\theta\). Since \(B_\Delta\) is extraspecial, its faithful character \(\vartheta_\Delta\) is unique. By \citeby[Proposition~7.30, Step~5]{FeitMS}, \(\chi^\sigma\) lies in the regular orbit of \(\chi\). Thus, the source gives \(\chi^\sigma=\chi\). Hence, on \(C\), the values lie in \(\mathbb Q(\zeta_r)\cap\mathbb Q(\zeta_{|C|})=\mathbb Q\).
Take a perpendicular unit vector \(u_0\). On its line stabilizer, the lift \(w_B=wu_0^\tau\) has \(w_B^2=z_0^{Q_b+\tau}\) and \(w_B\) centralizes \(B_\Delta\). If \(\tau=0\), then \(w_B\in N\). If \(\tau=1\), its action on \(N\) is the inverse of \(F_r^f\), so it fixes \(\chi\). Hence, extend \(\chi\) to \(N\langle w_B\rangle\), with quotient of order \(2\). Thus, the scalar \(\kappa\) on \(W\) distinguishes the two choices, with \(\kappa^2=(-1)^{Q_b+\tau}\) in both cases. If \(f_2=2^{v_2(f)}\), choose \(\alpha\in\mu_{4f_2}\) with \(\alpha^f=\kappa^{-1}\). Then, on \(W\), the field relation is \(a^f=w_B^{-1}\). By \citeby[Lemma~5.2]{IsaacsCT}, \(\chi\) occurs with multiplicity \(1\) in the induction. Since \(a\) stabilizes \(V_\chi\), the induced operator extends \(\chi\).

For the finite parent \(\mathcal P\), take coordinates \((a,d)\) from \textup{Lemma~\ref{spind:odd-pin-cover}}. If \(\tau=0\), the odd graph gives a factor \(-1\) at \(\omega\). By \citeby[Proposition~7.30, Step~1]{FeitMS}, the even element \(j_0\) of boundary \(z_0\) acts freely on the \(\chi\)-orbit. Thus, \(|\chi^{\mathcal P}|=4\) for the orbit \(\chi^{\mathcal P}\). If \(\tau=1\), the boundary kernel is \(N\langle w_B\rangle\). Since \(\omega\) centralizes \(N\) and anticommutes with \(w_B\), the graph extensions are \(\omega\)-conjugate. Thus, induction from \(N\) or \(N\langle w_B\rangle\), respectively, gives the irreducible parent \(\Phi\). Its extension has \(a^{2f}=w_B^{-2}\). The diagonal \(j\) in \textup{Lemma~\ref{spind:odd-pin-cover}} of boundary \(\omega\) gives the other parent. Indeed, for \(\tau=0\), the orbit under \(\ker a\) has size \(2\) at fixed \(\omega\)-scalar. If \(\tau=1\), it fixes the constituent \(\chi\) in a regular orbit of size \(2\).

The additive change by \(d_{b_\sigma}\) contributes \(\varepsilon_\sigma^s\) by its commutator with \(F_r\). If \(f\) is even, the \hyperref[eq:odd-quartic-i]{formula for \(\sigma(i)\)} gives \(\sigma(i)=i\). If \(f\) is odd, we choose \(\alpha\in\mu_4\). For conjugation of \(i\) fixing \(\zeta_r\) at \(\tau=0\), a word \(e_v\) with \(|v|\equiv b,\ \Delta\cdot v=Q_b\bmod2\) restores the two scalars on \(\omega,w\). If \(\Delta\) is nonconstant, they are independent. At \(\Delta=0\), \(Q_b=0\), and at \(\Delta=\mathbf1\), \(Q_b=b\bmod2\). The classes of \(\omega,e_\Delta\) generate the radical on \(B_\Delta/\langle z_0\rangle\). Hence, their scalars recover the \(B_\Delta\)-character and the constituent \(\chi\) with source \(W\). If \(\tau=1\), the \(C\)-character is rational, and \(\omega^{Q_b+\tau}\) restores \(\kappa\). The words \(e_v,\omega^{Q_b+\tau}\) are \(F_r\)-fixed and lie in \(\mathcal P\), with \(e_vu_0\) for odd \(e_v\). Thus, they act on \(\Phi|_{\mathcal P}\). On \(a\), \textup{Lemma~\ref{spind:odd-quartic-stair-parent}} gives the remaining scalar \(\sigma(\alpha)/\alpha=\varepsilon_\sigma^{Q_b+\tau}\). Hence, the ratio on \(a\) is \(\varepsilon_\sigma^{s+Q_b+\tau}\).

Put \(V_\omega=i^{n_b}\Phi(\omega)\). Thus, for \(x\) of Pin parity \(a(x)\), the matrix is \(R(x)=\Phi(xu_0^{a(x)})V_\omega^{a(x)}\). The equation \(V_\omega\Phi(y)=(-1)^{a(y)}\Phi(y)V_\omega\) cancels the sign in \(\Phi(xu_0^{a(x)})\Phi(yu_0^{a(y)})\). Choose \(\beta\in\mu_{4f_2}\) with \(\beta^f=i^\tau\). Thus, \(\beta^{2f}=(-1)^\tau\) compensates the ratio between \(w^2\) and \(w_B^2\) in the field power. On \(D=a^fw\), the Pin matrix is \(i^\tau\Phi(a^fw_B)V_\omega^\tau\). Since \(\Phi(a^fw_B)^2=I\) and \(\Phi(a^fw_B)V_\omega\Phi(a^fw_B)^{-1}=(-1)^\tau V_\omega\), \(R(D)^2=I\). \(\sigma(\beta)/\beta=\varepsilon_\sigma^\tau\). If \(\sigma(i)/i=(-1)^j\), the operator \(V_\omega^{n_bj}\) corrects the finite intertwiner at \(V_\omega\). Since it centralizes \(a\), the finite ratio is \(1\) and the field exponent is \(E_b^0=s+Q_b\bmod2\).

\hypertarget{even-staircase-square}{}Let \(s\ge2\) be even and \(b=m(m+1)/2\), including \(m=0\). Thus, we put \(t_0=\lceil m/2\rceil\) and \(h_0=\max(t_0-s,0)\). By \citeby[(7.25)--(7.26)]{FeitMS}, the \(2s\) single Jordan blocks accompany \(h_0\) multiplicity planes. Thus, the blocks \(V_u\) are in increasing order. The vector \(x\in\F_2^{2s}\) records their determinant bits. In \(\widetilde N\), a nonsquare diagonal gives \(x\mapsto x+\mathbf1\) and fixes the determinants on \(E_j\). \(w\mapsto\omega w\) changes its square by \(z_0^{b+\tau}=z_0^s=1\). Thus, \(Q_b\) is determined by \(x\bmod\langle\mathbf1\rangle\) and the plane determinants.

If \(h_0>0\), suppose that a plane \(E\) has square determinant. On \(E\), the two represented classes give bits \(00\) and \(11\). With \(L=|\Delta|\), we put \(t=t_0\). Then, the \(2t\) odd blocks have sizes \(2m-1\bmod4\) and the change of basis gives \(L\mapsto L+2\), with \((U,\theta)\) and \(W\) fixed. If \(b\) is even, then \(\tau=0\), \(L\) is even, and \citeby[Proposition~7.30, Step~4]{FeitMS} gives nonconstant \(\Delta\) in both bases. On \(e_\Delta\), the scalar has square \((-1)^{L/2}\) for fixed \(\omega\)-scalar. An automorphism with \(\zeta_r\mapsto\zeta_r,\ i\mapsto-i\) fixes \(\theta\) and the central character because \(\omega^2=1\). Hence, by the source bijection, \(\chi^\sigma=\chi\) exactly when \(L/2\) is even. This contradicts \(L\mapsto L+2\).

If \(b\) is odd, then \(t,L\) are odd and \(\tau=1\). Thus, the rational \(C\)-character \(\psi_W\) has irreducible restriction to both \(B_\Delta\). Hence, its indicator on either \(B_\Delta\) equals \(\nu(\psi_W)\), the form symmetry on \(W\). If \(H=\{v:|v|\equiv0,\ \Delta\cdot v=0\bmod2\}\), \(e_v^2=z_0^{|v|/2}\). The indicator calculation in \textup{Lemma~\ref{spind:odd-quartic-square}} gives \(2^{1-t}\sum_{v\in H}(-1)^{|v|/2}=(-1)^{(t-L)/2}\). Indeed, average the real parts of \((1+i)^{2t}\) and \((1+i)^{2t-L}(1-i)^L\), with the first zero for odd \(t\). Thus, \(L\mapsto L+2\) changes the indicator on \(W\). Consequently, each plane \(E\) has nonsquare determinant.

To determine \(x\), read the class of \(\iota_A\) from \(\widetilde\chi\) over \(\chi\). Let \(I=\{0,\ldots,2s-1\}\), \(A_0=\{u\in I:2\mid u\}\) and \(j_u=u\bmod2\). Thus, for \(A\subset I\) with \(|A|=s\), we put \(B=I\setminus A\) and \(M_A=\mathbf1_{A\triangle A_0}\). Thus, index each increasing row from \(0\). When \(m<2s-1\), put \(f(u)=2u+\max(m-2s+1+u,0)\), \(U_A=f(A)\) and \(U_B=f(B)\).
Given \(m\ge2s-1\), we put \(T=\max(s,t_0)\), \(\delta=m-(2T-1)\in\{0,1\}\) and \(h=T-s\). Thus, the rows are
\[
 U_A=\{4i+\delta:0\le i<h\}\cup\{4h+\delta+3u:u\in A\},\;
 U_B=\{4i+1+\delta:0\le i<h\}\cup\{4h+\delta+3u:u\in B\}.
\]
The multiset \(U_A\sqcup U_B\) is independent of \(A\). Thus, \(A=A_0\) gives alternating entries. In type \(D\), \citebyresult[\S5.2, (5.3)]{SpinJLS} gives the rows \(U_{A,i}-2i,U_{B,i}-2i\). For \(u=2i,2i+1\), they are the special bipartition \(\pi_0\) of \citeby[(7.26)]{FeitMS}, with leading zeros allowed. Thus, \(A_0\) gives the constant local system. Changing \(A\) reassigns the intervals \(\{u\}\). Thus, prefix intervals still have length \(2\). By \citeby[\S\S3.4, 3.7 and Theorem~3.8]{StairShoji}, \(\iota_A\) has character \(M_A\) on \(V_u\) and trivial character on \(E_j\). Since \(2\mid|M_A|\), it descends to the component group \(A_{\widetilde{\mathbf N}}(X)\). The Springer fibre \(\mathcal B_X\) is independent of the cover.

Let \(x_{\rm ref}\) record Shoji's split representative. Normalize \(Y_A(x_{\rm ref})=1\). Thus, \citeby[Theorems~4.2 and~4.3(ii)]{StairShoji} gives ordinary \(F\) in split type, with \(\epsilon=1\), and the preferred Weyl extension for \(\epsilon=-1\). On the selected class, \(Y_A(x)=(-1)^{M_A\cdot(x-x_{\rm ref})}\). For the weighted Gelfand--Graev character \(\Gamma_A\), \(F\) fixes the component group \(A_{\widetilde{\mathbf N}}(X)\) by \citeby[Lemma~7.28]{FeitMS}. Since \citeby[Proposition~7.30, Steps~3--4]{FeitMS} gives one class \([x]\) of nonzero multiplicity, the ratio \(\mathcal R_A=\langle\Gamma_A,\widetilde\chi\rangle/\langle\Gamma_{A_0},\widetilde\chi\rangle\) is \(Y_A(x)\).

For \(\theta\) on \(U\), the opposite nilpotent is \(X\), with Springer map \(v\mapsto2(v-1)(v+1)^{-1}\). In the Fourier formula, \(-X\) gives the same forms since \(2\mid d_i-1\). On the derived Lie algebra, \(j_{\rm op}\) exchanges each hyperbolic pair \((v_i,v_i^\vee)\) over \(\overline{\F}_q\). Thus, \(j_{\rm op}\) centralizes split \(F_q\) and the last swap in \(F\). It inverts the diagonal torus \(\mathbf T\) and acts by \(\mathfrak g_\alpha\mapsto \mathfrak g_{-\alpha}\) as in \citeby[\S5]{Taylor}. The isometry \(j_{\rm op}\) leaves the forms \(B_i\) isometric. If its determinant is \(-1\), the reflection on \(V_u\) centralizes \((U,\theta)\) and corrects the determinant. Hence, \(x\) also labels the opposite nilpotent in \(\widetilde N\). A scalar \(a\) on the trace pairing contributes \(a^{d_i-1}\), a square since \(2\mid d_i-1\).

By \citeby[Proposition~3.11 and Corollary~3.14(i)]{SpinDLM}, for a principal \(\iota_A\), write \(\langle\Gamma_A,\widetilde\chi\rangle=c_A\langle E_A\otimes\operatorname{sgn},E_{\widetilde\chi}\rangle_{\mathcal W_s}\). \(\mathcal W_s\) is the dual centralizer coset, \(E_A\) is the Springer character on \(\mathcal W_s\), and \(c_A=|A_{\widetilde{\mathbf N}}(X)|\). Since odd \(r\) is very good for \(D\), it is acceptable by \citeby[Lemma~6.3(i)]{Taylor}. Thus, for \(\widetilde N\) with connected centre, \citeby[Corollary~13.6]{Taylor} applies at every \(q\). The expansion of \(\Gamma_A\) in \citeby[Theorem~11.13 and Lemma~11.16]{Taylor} has ordinary Deligne--Lusztig summands \(R_{\mathbf T}^\mathbf G\). Projection to the series of \(\widetilde\chi\) restricts Weyl functions to \(\mathcal W_s\) by \citeby[(3.12)]{SpinDLM}. Since the support of \(\iota'\) is larger, \citebyresult[Proposition~3.13]{SpinDLM} gives scalar product \(0\), and the diagonal coefficient is \(1\). Since \(c_A=c_{A_0}\), these factors cancel in \(\mathcal R_A\).

Put \(z=1\) in the linear form and \(z=-1\) in the unitary form. Thus, \(F_s\) exchanges the \(D_{s^2}\)-blocks and acts by \(z\) on the \(b\)-letter block. Since \(2\mid s\), the square \(F_s^2\) has split type on \(D_{s^2}\). In the coset \(\mathcal W_s\), take graph parts \(\gamma_1,\gamma_2\) modulo inner Weyl factors. Since \(\gamma_1\gamma_2=1\), we deduce that \(\gamma_1=\gamma_2\). Then, conjugation on one block by \(\gamma_1\) cancels both graph parts. Since \(E_A\) extends to \(W(B_{n_b})\), conjugation fixes the values of \(E_A\).

Let \(E\) be the character on \(V_E\) and let \(T_{\rm fl}\) be the tensor flip on \(V_E\otimes V_E\). Then, the trace at \((g_1,g_2)T_{\rm fl}\) is \(E(g_1g_2)\). The average over \(W(D_{s^2})\) has weight \(1+\epsilon_{\rm base}\) on \(W(B_{s^2})\), with \(\epsilon_{\rm base}(g)=\prod_i\epsilon_i(g)\). Thus, \(E\) has both orders \((A',B'),(B',A')\). A cycle of length \(a\) and sign \(\xi\) in \(g_1g_2\) gives length \(2a\) and sign \(\xi\). On the \(b\)-letter block, a cycle of length \(a\) acquires sign \(z^a\). Thus, for rows \(A',B'\), we put \(\alpha_i=A'_i-i,\ \gamma_i=B'_i-i\). For the ambient rows put \(\phi_i=U_{A,i}-2i,\ \psi_i=U_{B,i}-2i\). Thus, the signed characteristic map gives \(\langle E_A\otimes\operatorname{sgn},E_{\widetilde\chi}\rangle_{\mathcal W_s}\) by the coefficient of \(s_\phi(X)s_\psi(Y)\) in \(s_\alpha(X^2)s_\gamma(Y^2)s_{\delta_m}(X,zY)\), for each ordered extension. \(X^2=(x_i^2)_i\), and similarly for \(Y^2\). Since \(\delta_m=\delta_m^{\mathsf t}\), both scalar factors are independent of \(A\), so they cancel in \(\mathcal R_A\).

Denote the coefficient by \(\mathfrak c_{A;A',B'}(z)\). Take \(T=\max(s,t_0)\) variables in each alphabet and \(h=T-s\). Next, pad \(A'\) to \(A'^h=\{0,\ldots,h-1\}\cup(h+A')\), and set \(B'^h=\{0,\ldots,h-1\}\cup(h+B')\). The alternant extracts powers \(U_{A,i}-i,U_{B,i}-i\) from
\(\frac{\det(x_i^{2A'^h_j})\det(y_i^{2B'^h_j})s_{\delta_m}(X,zY)} {\prod_{i<j}(x_i+x_j)\prod_{i<j}(y_i+y_j)}.\)
If \(m<2s-1\), the least entry has target \(0\). If its variable is \(0\), its row must contain bead \(0\). Delete \(x_i\) or \(y_i\) and subtract \(1\) from each remaining bead \(u\). Thus, each determinant power falls by \(2\), with \(1\) restored by the row denominator. If \(f_N(u)=2u+\max(m-N+1+u,0)\), the new targets follow from \(f_N(u+1)-2=f_{N-1}(u)\). Each deletion has sign \(1\). Thus, continue to \(N=m+1\) variables.

At \(N=m+1\), or initially when \(m\ge2s-1\), the staircase alternant cancels the denominators \(D_X,D_Y\). Thus, the cross product is \(\prod_{i,j}(x_i+zy_j)\), with the sign from within \(Y\) and monomial \((\prod x_i\prod zy_j)^\delta\) for \(m=2T\). Order the variables by their targets \(U_A\sqcup U_B\). With padding, the first \(2h\) alternate between \(X,Y\), with powers \(0,0,2,2,\ldots,2h-2,2h-2\) in the determinants. A later \(u\) needs power \(2(h+u)\). Without padding, the powers are \(0,2,\ldots,2(N-1)\). Thus, the target at \(v\) after the common monomial is \(d(v)+c(v)\), where \(d(v)\) is its determinant power. If \(v\in X\), then \(c(v)\) counts earlier \(Y\) variables. If \(v\in Y\), then \(c(v)\) counts earlier \(X\) variables. Thus, a prefix \(P\) has target \(\sum_{v\in P}d(v)+c(P)\), where \(c(P)\) counts the cross factors internal to \(P\). The sum \(\sum_{v\in P}d(v)\) takes the smallest powers. Thus, at \(P\), the target places each bead in \(A\) or \(B\). The determinant order is fixed, and \(x_i+zy_j\) contributes its later variable. Hence, only \(A'=A\) contributes for ordered rows, with \(\mathfrak c_{A;A',B'}(1)=1\). Therefore, one ordered extension contributes on \(W(D_{s^2})\). Outside this family \(E\), the cuspidal coefficient is \(0\) by \citeby[Proposition~3.12]{SpinPan}.

If \(z=-1\), a \(Y\) variable contributes one sign per earlier \(X\), and the within-\(Y\) factors give one per earlier \(Y\). In the deletion case, we put \(L_0=2s-m-1\). Then, the exponent is \(\sum_{u\in B,\ u\ge L_0}(u-L_0)\). With padding, the \(A\)-dependent exponent is \(\sum_{u\in B}u\). The monomial and counts \(h,N\) give a common sign \(c_0\). Thus, we put \(\ell_u=\max(m-2s+1+u,0)\bmod2\). Hence, the relative unitary sign is \((-1)^{M_A\cdot z_m}\), where \(z_m=\ell\) if \(t_0\le s\) and \(z_m=j\) if \(t_0>s\). For \(m=2s-1,2s\), the vectors \(\ell,j\) agree modulo \(\mathbf1\) and \(M_A\cdot\mathbf1=0\).
Thus, \((\varnothing,I)\) moves the entries of \(A_0\) alongside \(I\setminus A_0\). By \citeby[(2.13), (3.13)]{SpinPan}, the Fourier sign is \((-1)^{j\cdot M_A}\). The Weyl sign transposes \(\phi,\psi\). In the \(s\)-bead rectangle, the row swap gives \(u\mapsto2s-1-u\). Thus, \(j\) becomes \(j+\mathbf1\) with \(M_A\cdot\mathbf1=0\). This is the factor over \(\F_{q^2}\), with flip \(T_{\rm fl}\).

Write \(\nu=0\) for \(q\equiv1\bmod4\) and \(\nu=1\) otherwise. Let \(\upsilon=1\) in the unitary form and \(\upsilon=0\) in the linear form, so \(\nu+\upsilon=1\). For split type, \citeby[(2.9.1)]{StairShoji} gives endpoint pairing \((-1)^{(d_i-1)/2+i}\) on odd block \(i\), indexed increasingly from \(0\). In \citeby[Lemma~7.23(iv)]{FeitMS}, the block of determinant \(1\) has pairing \(1\). Thus, the form on \(V_u\) is its endpoint pairing. Put \(a_u=(d_u-1)/2\bmod2\). If \(t_0\le s\), \(d_u=2u+1+2\max(m-2s+1+u,0)\), so \(a=j+\ell\) and \(x_{\rm ref}=\nu\ell\). If \(t_0>s\), the prefix has even length, so \(a_u=m-1\bmod2\) is constant and \(x_{\rm ref}=\nu j\bmod\langle\mathbf1\rangle\).

By \citeby[(7.24)]{FeitMS} and the discriminant in rank \(n_b\), the nonsplit form occurs when \(b\) is odd and \(\upsilon=1\). By \citeby[(2.10.1)]{StairShoji}, the twist is on \(V_{\min}\) of smallest odd size. If \(h=0\), it adds \(\mathbf e_0\) to \(x_{\rm ref}\) at \(u=0\). The least noncommon entry is in \(U_B\) for the preferred extension. Given \(U_{A,i}-i,U_{B,i}-i\), that entry has \(u=0\). Thus, on \(\mathcal W_s\) the two extensions have ratio \(-1\). Thus, the ratio for \(A,A_0\) gains \((-1)^{M_A(0)}\), cancelling the reference twist. If \(h>0\), the twist is on a plane \(E_j\) with component character \(1\). The least noncommon entry \(u_{\min}\) lies in the prefix of \(U_A,U_B\). Hence, its sign is independent of \(A\) and cancels in \(\mathcal R_A\).

Combining both evaluations of \(\mathcal R_A\) gives \(M_A\cdot x=M_A\cdot(\nu\ell+j+\upsilon\ell)\) for \(t_0\le s\), and \(M_A\cdot x=M_A\cdot(\nu j+j+\upsilon j)\) for \(t_0>s\). The vectors \(M_A\) span the even-weight subspace of \(\F_2^I\). Indeed, exchanging \(u\in A\) and \(v\notin A\) gives each \(\mathbf e_u+\mathbf e_v\). Since \(\nu+\upsilon=1\), the selected \(x\) is \(a\) modulo \(\mathbf1\) if \(t_0\le s\), and is \(0\) modulo \(\mathbf1\) otherwise.
Given \(t_0\le s\), \(a=j+\ell\) has weight \(s-t_0\) for odd \(m\) and \(s+t_0\) for even \(m\). Thus, the Clifford formula gives \(Q_b=\binom{|a|+1}{2}\bmod2\). If \(t_0>s\), each plane has bits \(0,1\). Hence, we find \(Q_b=\binom{t_0-s}{2}+(m-1)(t_0-s)\bmod2\). Since \(m=2t_0-1\) gives \(b=t_0(2t_0-1)\equiv t_0\bmod4\), and \(m=2t_0\) gives \(b=t_0(2t_0+1)\equiv-t_0\bmod4\), substitution in both cases gives \(Q_b=s/2+\binom b2\bmod2\).

\subsectionanchor{spind:odd-hc}

\begin{lemma}
\label{spind:odd-hc-permutation}\leavevmode\hypertarget{work-D212}{}
Let \(N\lhd A=NH\), with \(P=N\cap H\) and \(U\lhd H\) contained in \(P\). Put \(L=P/U\). Suppose that \(\chi\in\Irr(N)\) and \(\beta\in\Irr(L)\) satisfy
\(\langle\chi,\operatorname{Ind}_P^N\operatorname{Inf}_L^P\beta\rangle=1.\)
Suppose that \(\chi,\beta\) have equal stabilizers on \(H\) and in \(H\times\HH\). Thus, we choose models with factors \(\alpha\) and functions \(\mu_{g,\sigma}\) equal on \(J=A_\chi/N\) and scalars equal on \(C_A(N)\cap H\).
\end{lemma}
\begin{proof}
With \(J=A_\chi/N=H_\beta/P\), we put \(\Delta=A_\chi\times_J(H_\beta/U)\). Thus, \(\Delta\) acts on \(\mathcal V=\mathbb C[N/U]\) by \((a,hU)(nU)=anh^{-1}U\). Since \(aN=hN\), the image belongs to \(N/U\), and replacing \(h\) by \(hu\) for \(u\in U\) gives the same coset. At \(U\), we have that the stabilizer in \(N\times L\) is the graph of \(P\to L\). By \citeby[Lemma~5.2]{IsaacsCT}, we obtain multiplicity \(1\) for \(\chi\boxtimes\beta^\vee\) in \(\mathcal V\).
Given \((g,\sigma)\) in the mixed stabilizer, the source normalizer permutes \(N/U\), and \(\sigma\) fixes the matrices of \(\mathcal V\). Thus, the character at \(\chi\boxtimes\beta^\vee\) is invariant. If \(z\in C_A(N)\cap H\), \((z,zU)(nU)=nU\). By \textup{Proposition~\ref{exc:bridge}}, the extension on \(\Delta\) is invariant and acts by \((z,zU)\mapsto I\). Hence, \textup{Corollary~\ref{exc:projective}} gives equal \(\alpha,\mu_{g,\sigma}\) on \(J\) and equal scalars on \(C_A(N)\cap H\). For an inner field power \((a,hU)\), take the coset permutation \(nU\mapsto anh^{-1}U\). Thus, inflation from \(H_\beta/U\) gives the models on \(H_\beta\).
\end{proof}

\begin{lemma}
\label{spind:odd-boundary-pullback}\leavevmode\hypertarget{work-D214}{}
Let \(\mathbf Y=\operatorname{Spin}(V)\) be simply connected, with \(Z=\Z(\mathbf Y)\). Thus, take the connected central torus \(\mathbf T\) and its map \(\iota:Z\hookrightarrow\mathbf T\) for the regular inclusion. For \(F\) on both groups, we put \(\widehat Y=\{g:F(g)g^{-1}\in Z\}\) and \(T^\sharp=\{t:F(t)t^{-1}\in\iota(Z)\}\), with \(\partial_Y(g)=F(g)g^{-1}\) and \(\partial_T(t)=\iota^{-1}(F(t)t^{-1})\) in \(Z\). Thus, we put \(\Delta Z=\{(z,\iota(z)^{-1}):z\in Z\}\) and \(Y=\mathbf Y^F\). Then, the rational regular group \(\widetilde Y\) and its quotient satisfy
\(\widetilde Y=\{(g,t):\partial_Y(g)\partial_T(t)=1\}/\Delta Z,\; \widetilde Y/Y\cong T^\sharp/\iota(Z).\)
The elements of \(\Irr(\widetilde Y)\) are represented by pairs \((\Theta,\gamma)\in\Irr(\widehat Y)\times\Irr(T^\sharp)\) with central character \(\kappa_\Theta=\gamma\circ\iota\) on \(Z\). The equivalence twists both entries by \(\nu\circ\partial_Y,\nu\circ\partial_T\) for \(\nu\in\Irr(Z)\). For connected \(\mathbf L\supseteq Z\), the result holds on \(\mathbf L\) and on the normalizer of \(Q_0\).
\end{lemma}
\begin{proof}
Since \(Z\) is central, \(\partial_Y,\partial_T\) are homomorphisms.
By \citeby[Theorem~1]{LangFF}, both are onto \(Z\), with finite kernels
\(Y,\mathbf T^F\). In the central product, \((g,t)\Delta Z\) is \(F\)-fixed exactly when \(\partial_Y(g)\partial_T(t)=1\). Thus, we put \(E=\ker(\partial_Y\partial_T)\). Since \(E\to T^\sharp\) is onto with kernel \(Y\times1\), the quotient is \(T^\sharp/\iota(Z)\). \(t\) acts trivially on \(Q_0\).
The product \(\widehat Y\times T^\sharp\) equals \(E(1\times T^\sharp)\), with \(1\times T^\sharp\) central. Hence, restriction to \(E\) is irreducible. Conversely, for \(\vartheta\in\Irr(E)\), extend its scalar on \(1\times\mathbf T^F\) to \(\gamma\in\Irr(T^\sharp)\). This extends \(\vartheta\) to \(\widehat Y\times T^\sharp\). By \citeby[Corollary~6.17]{IsaacsCT}, the quotient \(Z\)
gives the extension twists \((\nu\circ\partial_Y,\nu\circ\partial_T)\). Descent to \(E/\Delta Z\) is equivalent to \(\kappa_\Theta=\gamma\circ\iota\). Since \(\partial_T\) is onto, twists on \((\Theta,\gamma)\) act freely. For connected \(\mathbf L\), \citeby[Theorem~1]{LangFF}
gives \(\partial_Y(\widehat Y\cap\mathbf L)=Z\). Given \(N_{\widehat Y}(Q_0)\), Sylow conjugacy and characteristicity give \(\widehat Y=Y N_{\widehat Y}(Q_0)\). Thus, the extension argument is on \(T^\sharp\).
Given \((g,\sigma)\) in the joint stabilizer, both sides take \(\gamma\) over \(\kappa_\Theta\). The tensor models on \(E\) descend to \(E/\Delta Z\) with the same scalars from \(\gamma\). A commutator with \((y,1)\) has torus coordinate \(1\), so a commutator in \(\Delta Z\) equals \(1\). Thus, for \((g,t)\in E\), the \(F\)-difference is \((\partial_Y(g),\iota(\partial_Y(g))^{-1})\). Hence, \(F=\delta F_0^f\) gives \(F_0^f=\delta^{-1}\) on \(E/\Delta Z\).
\end{proof}

Lemma~\ref{red:triples-above-normal} lifts the matched orbits on
\(Y,N_Y(Q_0)\) to \(\widehat Y,N_{\widehat Y}(Q_0)\).
It uses the same projective Clifford label on the common quotient
and preserves the central scalars and boundary-character twists,
including the joint returns on \(C_2^2\le Z\) from
Lemma~\ref{spind:odd-boundary-pullback}.

\begin{lemma}
\label{spind:odd-extracted-weil}\leavevmode\hypertarget{work-D218}{}
Let \(S_1=\mathrm{SL}_2(q)\), \(z=-I\) and \(\widehat S_1=\{g\in\mathrm{SL}_2(\overline{\F}_r):F_q(g)=z^{d(g)}g,\ d(g)\in\F_2\}\). Put \(\Theta=\operatorname{Ind}_{S_1}^{\widehat S_1}\chi_1\) for a quadratic pair \((\chi_1,\chi_2)\) of principal or cuspidal type. Then, \(\Theta\) has a prime-field operator \(B\). If \(z\) acts by \(-1\), \(B^f\) implements \((-1)^d\), with \(B^{2f}=1\) and coefficient ratio \(\varepsilon_\sigma\) on \(B\). If \(z\) acts by \(1\), then \(B^f=1\) and a separate involution \(J\) implements \((-1)^d\). The coefficient ratios on \(J,B\) are \(\eta_q(b_\sigma),1\).
\end{lemma}
\begin{proof}
An element of boundary \(z\) induces the nonsquare diagonal on \(S_1\) and exchanges the two constituents. Thus, \(\Theta\) is irreducible with restriction \(\chi_1+\chi_2\) to \(S_1\) and value \(0\) off \(S_1\). By \citeby[\S2.2, (2.1)]{SpinLZ}, \(\chi_1,\chi_2\) have additive classes in \(\F_q^\times/(\F_q^\times)^2\), which Galois permutes. Hence, \(\Theta\) is rational. On the group \(U_1\), choose the absolute-trace character \(\theta(x)\) of coefficient \(1\). In a parity space \(W_\pm\), the nonzero weights lie in one \(\F_q^\times/(\F_q^\times)^2\)-class, with one line per \(\{u,-u\}\). Thus, \(\theta\) occurs in exactly one of \(\chi_1,\chi_2\), with multiplicity \(1\). Hence, \(\Theta\) occurs with multiplicity \(1\) in \(\mathcal I_\theta=\{v:v(ug)=\theta(u)v(g)\}\). The operator \(Bv(g)=v(F_r^{-1}(g))\) fixes \(\mathcal I_\theta\) and its unique \(\Theta\)-summand \(V_\Theta\).

Choose \(s^2=b_\sigma\) in \(\F_{r^2}\), and put \(d_b=\operatorname{diag}(s,s^{-1})\). Then, \(F_r(d_b)=z^jd_b\) with \((-1)^j=\varepsilon_\sigma\). The map \(T_\sigma v(g)=\sigma(v(d_b^{-1}g))\) fixes \(\mathcal I_\theta\) setwise and centralizes right translations \(R_g\). Since \(\Theta\) is rational, it fixes \(V_\Theta\). Its commutator with \(B\) acts there by \(z^j\). \(B^f R_g B^{-f}=R_{z^{d(g)}g}\), and \(B^{2f}=1\). If \(z\) acts by \(-1\), the twist is \((-1)^d\) and the ratio is \(\varepsilon_\sigma\).
If \(z\) acts by \(1\), the factor \(z^{d(g)}\) is trivial on \(V_\Theta\), so \(B^f=1\). Put \(Jv(g)=(-1)^{d(g)}v(g)\). Since the boundary twist fixes \(\Theta\), the operator \(J\) fixes \(V_\Theta\). \(JB=BJ\) and the ratio of \(J\) under \(T_\sigma\) is \((-1)^{d(d_b)}=\eta_q(b_\sigma)\).
\end{proof}

Let \(\phi\) stabilize \(H\le G_0\) and satisfy \(\phi^f=\operatorname{Int}(v)\) for \(v\in H\). Take a source model \(\beta\) with intertwiner \(B_H^f=\beta(v)\), and let \(J_H^2=I\) with \(J_HB_H=B_HJ_H\). Suppose that \(J_H\) implements the restriction to \(H\) of a rational \(\phi\)-invariant quadratic character \(\nu\) of \(G_0\). On \(\mathcal V=\operatorname{Ind}_H^{G_0}\beta\), set \((B_VF)(g)=B_HF(\phi^{-1}g)\) and \((J_VF)(g)=\nu(g)J_HF(g)\). Set \((T_VF)(g)=T_H(F(g))\), where \(T_H\) is semilinear and centralizes \(\beta(H)\). Since \(\nu(h)^2=1\), the two factors cancel in \((J_VF)(hg)=\beta(h)(J_VF)(g)\). \((B_V^fF)(g)=\beta(v)F(v^{-1}gv)=F(gv)\). The commutators of \(T_H\) with \(B_H,J_H\) give the same scalars on \(T_V\) with \(B_V,J_V\). Thus, on a stable \(\mathcal V_0\) of multiplicity \(1\), the identities for \(B_V,J_V,T_V\) hold. If distinct base summands \(V_\xi\) have multiplicity \(1\) and form one parent orbit \(\Omega\), we have that their sum \(W\) is irreducible. Indeed, a nonzero \(W_0\le W\) contains \(V_\xi\) for some \(\xi\). Hence, it contains all summands for \(\Omega\).

\subsectionanchor{spind:odd-exchange-partitions}

\begin{lemma}
\label{spind:odd-exchange-degree}\leavevmode\hypertarget{work-D211}{}
Take \(q,p,e,t\) from {\rm Section~\ref{spind:odd-exchange-cover}}. Let \(\eta\) be the orthogonal sign over \(\F_{q^2}\), and let \(u_\lambda\) be the unipotent character of \(\mathrm{GL}_c^t(q)\) with label \(\lambda\vdash c\). Put \(\rho=\operatorname{core}_e(\lambda)\), \(c_0=|\rho|\) and \(c-c_0=ew\). Thus, its quotient character is \(\eta_\lambda\in\Irr(C_e\wr\mathfrak S_w)\).
For exchanged \(Q(a,c)\), take odd \(e\) and \(p\mid|N|\), and let \(t_A\) denote the type \(A\) sign. Then, the \(p'\)-degree domain \(\mathcal D\) has
\phantomsection\label{eq:odd-exchange-domain}
\(t_A=t,\allowbreak\; w>0,\allowbreak\; c_0=c\bmod e\), and \(p\nmid\eta_\lambda(1)\). For \(R=2a+c_0\), either \(R<e\) or \(R=e\) with \(\eta t^{c_0}=-t\). We fix \(c\bmod e\in\{0,\ldots,e-1\}\). Thus, on \(\mathcal D\) the orthogonal label is arbitrary in \(\mathrm{SO}_{2a}^\eta(q^2)\).
\end{lemma}
\begin{proof}
Put \(A_0=v_p(q^e-t)\). Thus, for \(k\) blocks of rank \(e\), the factors \(q^{2ej}-1\) and \(q^n-\epsilon\) give \(A_0k+v_p(k!)\) as in \textup{Lemma~\ref{spind:even-base}}. Thus, for \(R<e\), the residue contributes \(0\), and for \(R=e\) it contributes \(0\) precisely at sign \(-t\).
At odd \(e\), a block of \(\mathrm{SO}_{2a}^\eta(q^2)\) takes ambient rank \(2e\). \(t_A=-t\) gives period \(2e\). A rank-\(2e\) block has combined sign \(+1\), so it contributes \(1\) block to the centralizer and \(2\) to \(N\). Thus, \(v_p(|N|)\) is larger. If there are \(0\) blocks, the centralizer has \(p'\)-order and \(p\mid |N|\). Thus, all active blocks lie in \(\mathrm{GL}_c^t(q)\) at equal valuations, with \(t_A=t\) and \(v=\lfloor c/e\rfloor>0\). If \(r_c=c\bmod e\), the residue has rank \(2a+r_c\) and sign \(\eta t^{r_c}\). Thus, \(\mathrm{SO}_{2a}^\eta(q^2)\) and the residue have \(p'\)-order. Hence, only \(\mathrm{GL}_c^t(q)\) contributes the factorial \(v!\). Central and restriction indices are \(2\)-powers.
Given \(tq\), by \citeby{Green} and \citeby{TV} the valuation is \(A_0v+v_p(v!)\). Thus, for hooks \(h\) with \(e\mid h\), the quotient hooks \(h/e\) have product \(w!/\eta_\lambda(1)\) by \textup{Lemma~\ref{lem:signed-hook}}. Hence, \(v_p(u_\lambda(1))=A_0(v-w)+v_p(v!/w!)+v_p(\eta_\lambda(1))\). Since \(A_0>0\) and \(w\le v\), the valuation is \(0\) exactly when \(w=v\) and \(p\nmid\eta_\lambda(1)\). Thus, \(c_0=r_c\).
\end{proof}

\begin{proposition}
\label{spind:odd-quartic-domino}\leavevmode\hypertarget{work-D220}{}
Take exchanged \(Q(s^2,c)\) with cuspidal label \(\Lambda\). If \(s=1\), take either torus sign \(\eta\). Thus, on the staircase parent \(\Phi_R\), choose the boundary and volume operators \(S_R,U_R\). If \(\lambda\mapsto\mu\) is a downward \(2\)-hook step, the parent over \(\lambda\) has \(E_\lambda=E_\mu+1\bmod2\) and finite Pin ratio \(1\). For rank \(4\), the graph action on \(D_4\) is the natural involution \(\gamma\).
\end{proposition}
\begin{proof}
By \citeby[Proposition~7.25, Step~1]{FeitMS}, choose dual coordinates \(e_j,f_j\) on the \(i,-i\) eigenspaces and the plane \(W_{\rm dom}=\langle e_1,f_2\rangle\). For the unitary form, \(e_1,e_2\) are a hyperbolic pair, so \(W_{\rm dom}\) is rational. The cocharacter \(e_1-e_2\) lies in the coroot lattice \(Q^\vee\). The component groups \(A_{\mathbf L^*}(s),A_{\mathbf N^*}(s)\) are \(F\)-equivariantly isomorphic. Thus, by \citeby[Proposition~7.25, Step~2]{FeitMS}, on \(\widetilde s\) both self-twist groups coincide. For \(\mu\) and plane eigenvalues \(\{\zeta,-\zeta\}\), the restriction matrix \((m_{\chi,\beta})\) is a permutation matrix. For \((g,\sigma)\) and central twist \(\xi\), Step~3 gives a rational correction \(g'\) in the dual Levi with twist \(\xi\). Thus, \(g'\) and \(\sigma\) fix \(\lambda,\mu\) and their hook. Hence, the entry \(m_{\chi,\beta}=1\) matches the mixed stabilizers. For residual \(D_4\), choose the natural parabolic \(P_{W_{\rm dom}}\).

Let \(T\simeq\mathbb G_m\) be central in the Levi. Since \(i/i=1\), the semisimple element is trivial on \(T\). The algebraic Levi is \((\mathbb G_m\times\mathrm{SL}_2\times\operatorname{Spin}_{2(n-2)})/\langle(-1,-I,z_0)\rangle\). Thus, modulo \(T\), the derived factors share \((-I,z_0)\). Since \(T\) is connected, Lang gives \(L^F\to(L/T)^F\) onto. For the residual Pin parent \(P_R\) with boundary in \(\langle z_0\rangle\), the source group is \(L_{\rm src}=(\widehat S_1\times P_R)/\langle(-I,z_0)\rangle\). By \textup{Lemma~\ref{spind:odd-extracted-weil}}, the parity condition is \(a_R=0\), and rationality gives \(d(g)+d_R=0\). Indeed, the differences \((-I)^{d(g)},z_0^{d_R}\) match in the common kernel. Conversely, \(d(g)=d_R\) gives a point of \(L_{\rm src}\), and Lang's theorem on \(T\) lifts it rationally. The torus \(T\) fixes the residual space \(V_R\) pointwise. Hence, a scalar from \(T\) on the natural space must be \(+1\). Since \(T\) acts faithfully on \(W_{\rm dom}\), \(T\cap\Z(N)=1\). With active volume \(T(-1)\), the image of \(\omega\) is \(\omega_R\). Thus, the normalizations \(i^n,i^{n-2}\) have ratio \(-1\).

The pair for \(\widehat S_1\) is quadratic principal if \(q\equiv-1\bmod4\) and cuspidal if \(q\equiv1\bmod4\). Since \(-I\) and \(z_0\) both act by \(-1\) on their factors, \(\Theta\otimes\Phi_R\) descends to \(L_{\rm src}\). Take \(B\otimes B_R\) on the field generator, with \(2f\)-th power \(1\otimes\Phi_R(v_R^{-2})\). Thus, its rational Frobenius operator is \(B^f\otimes S_R\), and its volume operator is \(-I\otimes U_R\). Both have square \(1\) and commutator \((-1)^\tau\). Thus, by \textup{Lemma~\ref{spind:odd-extracted-weil}}, \(B\otimes B_R\) has ratio \(\varepsilon_\sigma^{1+E_\mu}\).

Induce \(\Theta\otimes\Phi_R\) through the parabolic normalizer and take \(V_\lambda\) at label \(\lambda\). If \(\tau=0\), the \(4\) source constituents have multiplicity \(1\), and the \(4\) partners form one parent orbit. If \(\tau=1\), the spin constituent has multiplicity \(2\), and the two boundary operators generate \(\mathrm M_2(\mathbb C)\) on its multiplicity space. Thus, \(V_\lambda\) is irreducible. By \textup{Lemma~\ref{spind:odd-hc-permutation}}, \(B\otimes B_R\) acts on each summand. If \(z\) is central, the diagonal \((z,z)\) acts by \(I\). A quotient twist \(\xi\) multiplies the coset at \(g\) by \(\xi(g)\). Thus, by \textup{Lemma~\ref{spind:odd-boundary-pullback}}, the operators on \(V_\lambda\) after descent are \(B^f\otimes S_R,-I\otimes U_R\). Thus, its field ratio is \(\varepsilon_\sigma^{1+E_\mu}\) for every \(2\)-hook successor \(\mu\) of \(\lambda\).
\end{proof}

\begin{proposition}
\label{spind:odd-exchange-cuspidal}\leavevmode\hypertarget{work-D222}{}
Let the exchanged series \(Q(s^2,c)\) have cuspidal orthogonal label \(\Lambda\), with either \(\eta\) allowed for \(s=1\). Suppose that \(\lambda\in{\rm \hyperref[eq:odd-exchange-domain]{\mathcal D}}\). With \(\rho=\operatorname{core}_e(\lambda)\), we put \(k=|\operatorname{core}_2(\lambda)|\) and \(l=|\operatorname{core}_2(\rho)|\).
 Then, we find a comparison \(f_{\rm cusp}\) with \(\succeq_c\) at \(M=N_N(Q_0)\). If \(2\mid s\), the chosen staircase exponents satisfy \(E_k^0-\binom k2\equiv E_l^0-\binom l2\equiv s/2\pmod2\).
\end{proposition}
\begin{proof}
By \textup{Proposition~\ref{spind:odd-quartic-domino}}, each \(2\)-hook adds \(1\) to the exponent \(E\). Thus, the \(k,l\) staircase parents have transfers of lengths \((c-k)/2,(c_0-l)/2\), respectively. For \(s=1,\eta=1\), \textup{Lemmas~\ref{spind:odd-quartic-square} and \ref{spind:odd-quartic-stair-parent}} give \(E_\lambda=1+\binom c2\bmod2\) because \(\binom{c+2}2-\binom c2\) is odd. Given \(s\ge2\), the \hyperlink{higher-staircase-field}{higher staircase calculation} gives \(E_k^0=s+Q_k\) and \(E_l^0=s+Q_l\) modulo \(2\).
If \(s\) is odd and \(\eta=-1\), we let \(w_0\) be a lift at staircase size \(b\), with parity \(\tau=s+b\bmod2\). On rank \(2s^2+b\), the volume \(\omega\) has \(\omega^2=z_0^b\) and \(w_0\omega w_0^{-1}=z_0^\tau\omega\). Thus, \((\omega w_0)^2=z_0^{b+\tau}w_0^2=z_0w_0^2\). Since \(\operatorname{Int}(\omega)|_N=1\), both lifts give \(F\) on \(N\). By \textup{Lemma~\ref{spind:odd-pin-cover}}, the diagonal \(j_\omega\) of boundary \(\omega\) acts by \(D^2\mapsto z_0D^2\). Hence, orientation by \(j_\omega\) changes \(Q_b\) by \(1\). The \(2\)-hook transfers add \((c-k)/2,(c_0-l)/2\) at both orientations. Thus, \(j_\omega\) changes each of \(E_\lambda,E_\rho\) by \(1\).

For the active parent, we put \(h=ew\) and \(K_h=h(h+1)/2\). Thus, with residual rank \(0\), take \textup{Proposition~\ref{spinb:siegel-positive}} for \(t=1\) and \textup{Proposition~\ref{spinb:odd-negative}} for \(t=-1\). The norm kernel has two characters \(\theta_{A,+},\theta_{A,-}\) above \(\eta_\lambda\in\Irr(C_e\wr\mathfrak S_w)\), differing at the product \(\prod_{l=1}^w r_l\) of block reflections \(r_l\). \(\sigma\) permutes the pair with sign \((\sigma(i)/i)^{K_h}\). The boundary \(g_0\) exchanges them with \(\eta_\lambda\) fixed. Indeed, \(g_0=(-i_0)^eE_1\) is a norm-one volume with \(g_0^2=z_0\). \(i_0^2=-1\) in \(\overline{\F}_r\) and \(E_1=\prod_{j=1}^e T_j(-1)\) on the first block. On \(\mathbf T_A\), the toral commutators of \(g_0\) equal those of the diagonals. Since \(F_r(E_1)=E_1\), \(F_r(g_0)=z_0^jg_0\), where \(j=(r-1)/2\bmod2\).

Let \(\Phi_{A,\eta_\lambda}\) be the induction across \(g_0\). The cosets \(1,g_0\) give the two source summands \(V_{A,0},V_{A,1}\). If \(V_{A,0}\) has field matrix \(B\), \(V_{A,1}\) has \((-1)^jB\), since \(z_0\) acts by \(-1\). In the linear case, \(q\equiv3\bmod4\) gives odd \(f\) and \(j=1\). By \textup{Proposition~\ref{spinb:faithful-field-inertia}}, the scalar on \(B\) is \(\HH\)-fixed. Thus, the coset exchange contributes \((\sigma(i)/i)^{K_h}=\varepsilon_\sigma^{K_h}\) on \(B\). If \(t=-1\) and \(2\mid f\), the two characters are fixed since \(\sigma(i)=i\) by \hyperref[eq:odd-quartic-i]{the ratio on \(i\)}. By \textup{Proposition~\ref{spinb:odd-negative}}, the field scalar \(\alpha\) on the source space has \(\sigma(\alpha)/\alpha=\varepsilon_\sigma^{K_h}\). For odd \(f\) in this case, \(q\equiv1\bmod4\) gives \(j=0\), so the cosets both have matrix \(B\) also under the exchange by \(\sigma\). The rotation and permutation lifts satisfy \(F_r(u_l)=u_l\) and \(F_r(\pi)=\pi\). Their quotient matrices lie in \(\mathbb Q(\zeta_{2e})\), fixed by \(\HH\). Thus, for both \(t\), the pair \(\{\theta_{A,+},\theta_{A,-}\}\) is coefficient-stable. Hence, \(\Phi_{A,\eta_\lambda}\) has finite ratio \(1\) and field ratio \(\varepsilon_\sigma^{K_h}\).

The graded product has scalar \(\omega_A=(-i_0)^h\prod_l E_l\). Choose the field action fixing \(\omega_A\). If \(r\equiv3\bmod4\) and \(h\) is odd, \(2\nmid w\). On the first block, set \(g=c_1^e\) for \(t=1\) by \textup{Proposition~\ref{spinb:siegel-positive}}, and \(g=u_1^e\) for \(t=-1\) by \textup{Lemma~\ref{spinb:negative-lifts}}. Thus, \(g\in N(\mathbf T_A)\) has \(F_r(g)=g\) and \(g\omega_Ag^{-1}=-\omega_A\). \([g,v_A]=1\), since \(2\mid w-1\) and \([u_l,u_m]=z_0\) on the negative blocks. Thus, replace \(b_A,v_A\) by \(gb_A,v_Ag^{-f}\). From \((gb_A)^fv_Ag^{-f}=b_A^fv_A\), we obtain the rational Frobenius. \(gb_A\) fixes \(\omega_A\), and since \(g\) acts in the finite part of \(\Phi_{A,\eta_\lambda}\), the ratio remains \(\varepsilon_\sigma^{K_h}\).

Let \(R_A,R_R\) act on \(V_A,V_R\), respectively, with \(U_A=i^hR_A(\omega_A)\). By \citeby[Theorem~24.56]{MilneClifford}, the graded product has \(R(xy)=R_A(x)U_A^{a_R(y)}\otimes R_R(y)\) on block elements \(x,y\). Thus, \(U_A\) gives the sign \((-1)^{a_A(x)a_R(y)}\). The kernel \(\langle(z_0,z_0)\rangle\) acts by \(I\). The matrix algebras generate \(\operatorname{End}(V_A\otimes V_R)\). Given \(M\), we apply \hyperref[eq:odd-exchange-kernels]{the equations on \(a_A,a_R,d_A,d_R\)}. Thus, we put \(h_1=h\bmod2\), \(h_2=\tau_R=\tau+h\bmod2\) and \(f_2=2^{v_2(f)}\). For the product field operator take \(\beta\in\mu_{4f_2}\) with \(\beta^f=i^{h_1+h_2+h_1h_2\bmod2}\). Then, \(\beta^{2f}\) compensates the sign in \(R(v)^2\), and \textup{Lemma~\ref{spind:odd-quartic-stair-parent}} gives ratio \(\varepsilon_\sigma^{h_1+h_2+h_1h_2}\). The single-block conversions contribute \(h_1,h_2\). Thus, since \(K_h+h\equiv\binom h2\bmod2\), the mixed contribution is \(h\tau_R\). The field ratios agree if
\phantomsection\label{eq:odd-core-exponent}
\(E_\lambda\equiv E_\rho+\binom h2+h\tau_R\pmod2\).
If the ratios agree for \(\varepsilon_\sigma=-1\), this congruence follows.

Substitute the transfers \(E_\lambda=E_k^0+(c-k)/2\) and \(E_\rho=E_l^0+(c_0-l)/2\) modulo \(2\). Thus, we need
\phantomsection\label{eq:exchanged-staircase-difference}
\(E_k^0-E_l^0\equiv\binom h2+h\tau_R+\frac{c_0-l}{2}-\frac{c-k}{2}\pmod2.\)
If \(s=1,\eta=1\), \(\tau_R=c_0\bmod2\). Thus, \(c=h+c_0\) gives \(\binom c2-\binom{c_0}2=\binom h2+hc_0\). If \(s\) is odd and \(\eta=-1\), we fix \(Q_l\) by the congruence. The diagonal \(j_\omega\) gives the other pair. If \(2\mid s\), the \hyperlink{even-staircase-square}{calculation of \(Q_b\)} gives \(E_b^0=s/2+\binom b2\bmod2\). Thus, the \(2\)-hook steps give \(E_\lambda=s/2+\binom c2\) and \(E_\rho=s/2+\binom{c_0}2\) modulo \(2\), by the parity change on adding \(2\). Since \(\tau_R=c_0\bmod2\), their difference is \(\binom h2+hc_0\bmod2\). Hence, both congruences hold for \(k,l\).

If \(\sigma(i)/i=(-1)^j\), we multiply the odd-spin tensor \(T_A\otimes T_R\) by \(U_A^{hj}\otimes U_R^{(h+R)j}\). This cancels the parity signs on \(R(xy)\) and fixes \(B_A,B_R\). Thus, the finite ratios are \(1\).
At \(\eta=1\), the source orbits of \(R_R^\pm\) differ, including \(l=0,1\) by \textup{Lemma~\ref{spind:odd-quartic-stair-parent}}. At \(\eta=-1\), take the two orientations under \(j_\omega\). Since each quotient twist fixes \(R_R^\pm\), Clifford theory gives disjoint restriction constituents \(\psi^\pm\). The diagonal \(j_\omega\) of boundary \(\omega\) conjugates the full models \(R^\pm\). Hence, \((\chi,\psi)\) satisfies \(\succeq_c\) on \(M\) by \textup{Lemma~\ref{spind:odd-pin-cover}} and \textup{Proposition~\ref{spind:odd-exchange-mixed}}. The scalars \(c_z\) agree on \(z_0,\omega,D\). The triple \((\rho,\eta_\lambda,\text{orientation})\) recovers the original label \(\lambda\). Since \(p\nmid\eta_\lambda(1)\) and the residue has \(p'\)-order, the local character lies in \(\Irr_{p'}(M)\).
\end{proof}
\subsection{Orthogonal symbols}
\label{spind:odd-exchange-symbols}

\begin{lemma}
\label{spind:odd-exchange-flag-removal}\leavevmode\hypertarget{work-D232}{}
Let \(\Lambda=(A,B)\) be in {\rm \hyperref[eq:odd-exchange-domain]{\(\mathcal D\)}}. We fix \(V_A,Q_0\) and the labels \(\lambda,\rho,\eta_\lambda\). Thus, {\rm Corollary~\ref{spind:odd-exchange-all}} treats both \(A\ne B\) and \(A=B\). For the residual spin group \(G_0\), the cohomological induction is via \(f_{G_0}\) from {\rm Section~\ref{spind:quartic-series}}. If \(\operatorname{rk}(G_0)\) is even, we choose \(\xi\in\Xi\), with \(|\Xi|=2\), from {\rm Lemma~\ref{spind:quartic-even-branches}}.
Write \(V=V_A\perp V_0\), with \(V_0=V^{Q_0}\) and \(\dim V_0=2R\). Let \(\mathcal F\) be a hook flag in \(V_0\), with parabolic \(P=LU\). Then, we find \(P_p=Q_0\rtimes P_{\rm perm}\in\Syl_p(P)\cap\Syl_p(N)\). If \(M=N_N(Q_0)\), we put \(L_M=N_L(Q_0)\), \(U_M=C_U(Q_0)\) and \(P_M=M\cap P\). Thus, we find \(P_M=L_MU_M\). Suppose that \(\chi\in\Irr(N)\) and \(\psi\in\Irr(M)\) have Levi sources \(\beta\in\Irr(L)\), \(\beta_M\in\Irr(L_M)\) with multiplicities
\(\langle\chi,\operatorname{Ind}_P^N\operatorname{Inf}_L^P\beta\rangle =\langle\psi,\operatorname{Ind}_{P_M}^M\operatorname{Inf}_{L_M}^{P_M}\beta_M\rangle=1.\)
Suppose that \((\chi,\beta),(\psi,\beta_M)\) are equivariant under mixed returns \((g,\sigma)\) and quotient twists \(\zeta\). Then, a central comparison \(\beta\longleftrightarrow\beta_M\) gives a central comparison \(\chi\longleftrightarrow\psi\).
\end{lemma}
\begin{proof}
Write \(V_A=\perp_j V_j\) and \(Q_0=\prod_jQ_j\), with \(Q_j\) cyclic on \(V_j\), trivial on \(V_l\) for \(l\ne j\), and \(V_j^{Q_j}=0\). Thus, \(V^{Q_0}=V_0\). The permutation Sylow subgroup \(P_{\rm perm}\) acts on the blocks \(V_j\). Since \(Q_0,P_{\rm perm}\le L\), by \textup{Lemma~\ref{spind:odd-exchange-degree}}, \(P_p=Q_0\rtimes P_{\rm perm}\in\Syl_p(N)\) with \(P_p\le P\). \(M(V_0)=V_0\). If \(ul\in N_P(Q_0)\), projection to \(L\) gives \(l\in L_M\), so \(u\in N_U(Q_0)\). Since \([u,Q_0]\le U\cap Q_0=1\), \(u\in U_M\). Conversely, \(L_MU_M\le N_P(Q_0)\), so \(P_M=L_MU_M\). Given \(F_i\in\mathcal F\), the inclusion \(F_i\le V_0\) gives \(\operatorname{Hom}_{Q_0}(F_i,V_A)=0\). An element of \(U_M\) stabilizes \(V_A\) and acts trivially on \(F_{\max}^\perp/F_{\max}\), so it is the identity on \(V_A\). Conversely, if \(u|_{V_A}=I\), \(u\in U_M\). Thus, \(U_M\) is the unipotent radical on \(V_0\).

Take the finite cover \(N\lhd A=NH\) for the source orbit \((\mathcal F,\beta)\). Then, \(N\cap H=P\), \(P\lhd H\) and \(U\lhd H\). Put \(H_Q=N_H(Q_0)\). Since \(P_p\in\Syl_p(P)\), for \(h\in H\) there is \(x\in P\) with \(P_p^{hx}=P_p\). Hence, \(Q_0^{hx}=Q_0\) by characteristicity. Thus, \(H=PH_Q\), \(A=NH_Q\), and \(N_A(Q_0)=MH_Q\). \(H_Q\cap P=P_M\). With \(\mathcal Q_{\rm src}=H/P\), the maps \(\iota_H,\iota_A,\iota_M\) on \(H_Q/P_M\) act by \(hP_M\mapsto \bigl(hP,hN,hM\bigr)\), respectively. Thus, \(\iota_H,\iota_A,\iota_M\) are onto. Since \(H_Q\cap P=H_Q\cap N=H_Q\cap M=P_M\), each kernel is \(1\).

Thus, for a mixed return \((a,\sigma)\) with \(a\in N_A(Q_0)\) and \(\sigma\in\HH\), we choose \(n\in N\) with \(an\in H\). By Sylow conjugacy in \(P\), we choose \(x\in P\) with \(anx\in H_Q\). Thus, \(nx\in N\cap N_A(Q_0)=M\). Put \(\beta_P=\operatorname{Inf}_L^P\beta\). Since \(x\in P\), \(\beta_P^x=\beta_P\). \(aN=anxN\) and \(aM=anxM\), so \(\iota_H\) compares both mixed actions on \(\mathcal Q_{\rm src}\). Given a flag \(\mathcal F^n\), the associated quadruple is \((P^n,L^n,U^n,\beta^n)\), and equivariance gives the pairing \((\chi^n,\beta^n)\).

On \(J\le\mathcal Q_{\rm src}\), take Levi models \(\mathcal P_L,\mathcal P_{L_M}\), with \(\alpha_{\mathcal P_L}=\alpha_{\mathcal P_{L_M}}=\alpha\) and \(m_{\mathcal P_L}(g,\sigma;j)=m_{\mathcal P_{L_M}}(g,\sigma;j)\) at each return and \(j\in J\). The maps \(\pi_N,\pi_M\) on \(A_\chi,N_A(Q_0)_\psi\) are induced by \(\iota_H\iota_A^{-1},\iota_H\iota_M^{-1}\), respectively. Thus, set \(\mathcal V=\mathbb C[N/U]\) and \(\mathcal W=\mathbb C[M/U_M]\). The multiplicity hypotheses give lines
\[
 \ell_{\chi,\beta}=\operatorname{Hom}_{N\times L}(V_\chi\otimes V_\beta^\vee,\mathcal V),\;
 \ell_{\psi,\beta_M}=\operatorname{Hom}_{M\times L_M}(V_\psi\otimes V_{\beta_M}^\vee,\mathcal W).
\]
Thus, \textup{Lemma~\ref{spind:odd-hc-permutation}} gives scalar corrections \(u_N,u_M:J\to\mathbb C^\times\) for the two ambient models. With \(\widetilde{\mathcal P}_N=(u_N\circ\pi_N)\mathcal P_N\) and \(\widetilde{\mathcal P}_M=(u_M\circ\pi_M)\mathcal P_M\), both factors are \(\alpha\). The mixed functions are \(m_{\mathcal P_L}=m_{\mathcal P_{L_M}}\) on \(J\).

Since \(C_A(N)\) fixes \((\mathcal F,\beta,Q_0)\), it lies in \(H_Q\). Given \(z\in C_A(N)\), the pairs \((z,zU),(z,zU_M)\) act by \(I\) on \(\mathcal V,\mathcal W\). By \textup{Lemma~\ref{spind:odd-hc-permutation}}, \(\kappa_N(z)=\kappa_L(z)=\kappa_{L_M}(z)=\kappa_M(z)\). In the regular gradings \(\mathcal V=\bigoplus_{\xi\in\mathcal I}\mathcal V_\xi\) and \(\mathcal W=\bigoplus_{\xi\in\mathcal I}\mathcal W_\xi\), the quotient-twist hypothesis pairs \(\mathcal V_\xi,\mathcal W_\xi\). Take the corrections \(u_N(j),u_M(j)\) on \(\mathcal V_\xi,\mathcal W_\xi\). Thus, \(\chi\longleftrightarrow\psi\) is a central comparison on \(N,M\).
\end{proof}

\begin{proposition}
\label{spind:odd-exchange-nondegenerate}\leavevmode\hypertarget{work-D235}{}
Let \(f_{\rm cusp}\) be as in {\rm Proposition~\ref{spind:odd-exchange-cuspidal}}. Given \(\Lambda\in{\rm \hyperref[eq:odd-exchange-domain]{\mathcal D}}\) with \(A\ne B\), we find a central comparison \(f_{\rm nd}\) at \(M=N_N(Q_0)\), including \(R=e\). \(f_{\rm nd}|_{\operatorname{Dom}(f_{\rm cusp})}=f_{\rm cusp}.\)
\end{proposition}
\begin{proof}
For a noncuspidal \(\Lambda=(A,B)\) of rank \(a\ge2\), choose a
\(1\)-hook \(h=(C,x)\) with nondegenerate successor \(\Lambda^-\) by
\citeby[Lemma~7.17(i)]{FeitMS}. This preserves the signed defect and type.
Over \(\F_{q^2}\), the hook replaces \((\Lambda,\Lambda)\) by
\((\Lambda^-,\Lambda^-)\), leaving \((\lambda,\rho,\eta_\lambda)\) unchanged.
Thus \(R^-=R-2<e\), including when \(R=e\), and the new labels lie in
\(\mathcal D\).

Use the rational opposite-plane flag with cocharacter \(e_1+e_{a+1}\)
from \citeby[Proposition~7.18, Step~1]{FeitMS}.
The eigenvalues \((1,-1)\) give \(\eta_q\) on \(T_{\rm hook}\).
Take the quadratic cuspidal source \(\tau_{\rm hook}\) from
Lemma~\ref{spind:odd-extracted-weil}. Its central scalar is
\(-\eta_q(-1)\); the residual scalar at \(z_0\) is \(-1\).
Consequently, the shared kernel in Lemma~\ref{spind:odd-boundary-pullback}
acts by \(\eta_q(-1)(-\eta_q(-1))(-1)=1\).
Tensor the comparison for \(\Lambda^-\) on both sides with the same
model of \(\eta_q\boxtimes\tau_{\rm hook}\), and descend through this kernel.
Both factor sets and mixed correcting functions are multiplied by the
same hook factors. The active factor is unchanged: even Clifford elements
on the hook space commute with \(\operatorname{Pin}(V_A)\)
\citebyparen[\S24.h]{MilneClifford}.

By \citeby[Proposition~7.18, Steps~2--4]{FeitMS}, the global and residual
branching matrices for this marked hook are the same permutation matrix,
and the rational opposite flags give the same component representatives
and central commutators. Apply the flag argument there to a composite
\((g,\sigma,\zeta)\): the unchanged labels move together, and the chosen
hook is retained. Its coefficient is \(1\) on both sides. Keep
\((\Lambda,h)\) in the marking, since different symbols may have the same
successor at rank \(2\). The local label
\((\Lambda,\rho,\eta_\lambda)\) then recovers the original packet, so the
full joint stabilizers agree. At residual rank \(4\), the Levi is
\(A_1^3\), with the graph action fixing the hook factor and exchanging
the two residual factors, as in the same construction.
Lemma~\ref{spind:odd-exchange-flag-removal} therefore lifts the residual
comparison to \(\Lambda\).

Iteration decreases \(a\) by one until the symbol is cuspidal or has
rank \(1\). By \citeby[Lemma~7.17 and its proof]{FeitMS}, a hook-free
endpoint has rank equal to the square of its half-defect; defect zero
ends at rank \(1\). Proposition~\ref{spind:odd-exchange-cuspidal} supplies
\(f_{\rm cusp}\) at every endpoint. Lifting along the marked chains and
taking their disjoint union gives \(f_{\rm nd}\), with the asserted
restriction to the cuspidal packets.
\end{proof}

\begin{lemma}
\label{spind:odd-exchange-pure-end}\leavevmode\hypertarget{work-D239}{}
Suppose that \(c=ew+c_0\), \(w>0\) and \(4+c_0<e\) in {\rm \hyperref[eq:odd-exchange-domain]{\(\mathcal D\)}}. Let \(Y=\operatorname{Spin}_{2c}^{t^c}(q)\) be the derived factor of \(L_4\). Given a pure quartic point \(s\in Y^*\), we find a central mixed comparison \(f_{\rm pure}\) at \(M_Y=N_Y(Q_0)\) for the eligible labels \(\lambda\vdash c\) in the faithful series \(\mathcal E(Y,s)\). \(f_{\rm pure}\) extends to \(\widehat Y,\widehat M\). If \(c\) is even, each geometric class \(s^{\mathbf Y^*}\) has two branches \(\chi_{\lambda,\xi}\). If \(c\) is odd, the branch is \(\chi_\lambda\).
\end{lemma}
\begin{proof}
Since the four-plane \(W_4\) lies in \(V^{Q_0}\), \(Q_0\le Y\). Write \(V_Y=(\perp_{j=1}^w V_j)\perp V_{\rm rem}\), with \(\dim V_j=2e\) and \(\dim V_{\rm rem}=2c_0\). With \(Y=\mathbf Y^F\), let \(\pi:\mathbf Y\to\mathrm{SO}(V_Y)\) have kernel \(\langle z_0\rangle\) of order \(2\). Thus, the Sylow \(d\)-torus \(\mathbf S\), with \(d=\operatorname{ord}_p(q)\), acts on the spaces \(V_j\). Write \(Q_0=\prod_{j=1}^wQ_j\), with independent cyclic groups \(Q_j\) of order \((q^e-t)_p\). Since \(c_0<e\), \(p\nmid|\operatorname{Spin}(V_{\rm rem})^F|\) and \(Q_0=(\mathbf S^F)_p\).

Let \(\vartheta_j\) generate \(\Irr(Q_j)\), so that the weights on \(V_j\) are \(\vartheta_j^{\pm q^k}\) for \(0\le k<e\). If \(\operatorname{ord}_p(q)=e\), odd \(e\) implies that the residues \(\pm q^k\bmod p\) are distinct. If \(\operatorname{ord}_p(q)=2e\), then \(q^e\equiv-1\bmod p\) also implies that there are \(2e\) distinct residues. \(\vartheta_j|_{Q_i}=1\) for \(i\ne j\). Hence, each weight \(\omega\) of \(\pi(\mathbf S)\) has \((V_Y)_{\omega|_{\pi(Q_0)}}=(V_Y)_\omega\), with \((V_Y)_0=V_{\rm rem}\). Thus, \(C_{\mathrm{SO}(V_Y)}(\pi(Q_0))=C_{\mathrm{SO}(V_Y)}(\pi(\mathbf S))\). Given \(g\in\pi^{-1}(C_{\mathrm{SO}(V_Y)}(\pi(Q_0)))\), the commutator \(x\mapsto[g,x]\) is a homomorphism \(Q_0\to\langle z_0\rangle\). Since \(p\) is odd, \([g,Q_0]=1\). Similarly, for \(g\in\pi^{-1}(C_{\mathrm{SO}(V_Y)}(\pi(\mathbf S)))\), the morphism \(x\mapsto[g,x]\) is trivial since \(\mathbf S\) is connected. Hence, \(\mathbf C=C_{\mathbf Y}(Q_0)=C_{\mathbf Y}(\mathbf S)\).
Since \(\mathbf S=Z^\circ(\mathbf C)_{\Phi_d}\), the largest torus of type \(\Phi_d\) in \(Z^\circ(\mathbf C)\), \(N_Y(Q_0)=N_Y(\mathbf S)=M_Y\). In the finite cover \(\mathcal A_Y\), a field or boundary representative \(a\) has \(a(Q_0)=Q_0\) exactly when \(a(\mathbf S)=\mathbf S\), by the formulas for \(Q_0,\mathbf S\). Thus, \(N_{\mathcal A_Y}(Q_0)=N_{\mathcal A_Y}(\mathbf S)\).

Since \(w>0\) and \(4+c_0<e\), \(c\ge e\ge5\). If \(c\) is odd, \textup{Proposition~\ref{spind:quartic-complete}} gives that \(\mathcal X_{M_Y}(s,\lambda)=\{\psi_\lambda\}\) for each eligible \(\lambda\). Thus, \(f_{\rm pure}(\chi_\lambda)=\psi_\lambda\). Let \(j_c\) be the Clifford lift of \(\bar j_c\), with \(\bar j_c(E_\pm)=E_\mp\) on the halves \(E_\pm\) of \(V_Y\). If \(c\) is odd, we choose \(j_c\) from \textup{Proposition~\ref{spind:quartic-complete}}. If \(c\) is even, choose \(j_c\) from \textup{Lemma~\ref{spind:quartic-even-branches}}. Since \(\det(\bar j_c)=(-1)^c\), the action \(\operatorname{Int}(j_c)|_Y\) is outer for odd \(c\).

If \(c\) is even, put \(T=\F_q^\times\) for \(t=1\) and \(T=\mu_{q+1}\) for \(t=-1\). For the quadratic \(\eta_T\in\Irr(T)\), set \(\delta=\eta_T(-1)\) and \(\Xi_c=\{\xi\in\mathbb C^\times:\xi^2=\delta^{\binom c2}\}\). By \textup{Lemma~\ref{spind:quartic-even-branches}}, the characters \(\gamma_{\lambda,\xi}\) give that \(f_{\rm pure}(\chi_{\lambda,\xi})=\psi_{\lambda,\xi}\) for \(\xi\in\Xi_c\). For the graph automorphism \(\tau\), \(f_{\rm pure}(\chi_{\lambda,\xi}^\tau)=\psi_{\lambda,\xi}^\tau\) on \((s^\tau)^{\mathbf Y^*}\). A field representative \(a=lF_r\) with \(l\in L_Y\) has \(a^f=l_fF_q\), where \(l_f=lF_r(l)\cdots F_r^{f-1}(l)\). Thus, \(F_q|_Y=1\) for \(t=1\) and \(F_q|_Y=\operatorname{Int}(j_c^{-1})\) for \(t=-1\), as in \textup{Lemma~\ref{spind:quartic-even-branches}}. Hence, both models \(\mathcal P,\mathcal P'\) carry the field power \(l_fF_q\).

Let \(\widehat Y\) be the boundary cover and put
\(\widehat M=N_{\widehat Y}(Q_0)\).
By Lemma~\ref{spind:odd-boundary-pullback},
\(\widehat Y=Y\widehat M\) and
\(\widehat Y/Y\cong\widehat M/M_Y\).
Apply Lemma~\ref{red:triples-above-normal} to \(f_{\rm pure}\),
and write \(\mathcal R_\Theta,\mathcal R_\Psi\) for its matched
Clifford models. They have the same mixed functions and central
scalars. A boundary character \(\nu\in\Irr(Z)\), with
\(Z=Z(\mathbf Y)\), tensors their common projective label by
\(\eta_\nu(gY)=\nu(\partial_Y(g))\) on both sides.
Thus, the pairing is equivariant for \((g,\sigma,\nu)\).

By \textup{Lemma~\ref{spind:odd-boundary-pullback}}, write \(E=\ker(\partial_Y\partial_T)\) in \(\widehat Y\times T^\sharp\), and \(E_M=E\cap(\widehat M\times T^\sharp)\). Put \(\Delta Z=\{(z,\iota(z)^{-1}):z\in Z\}\). Since \(\kappa_\Theta=\kappa_\Psi\) on \(Z\), we choose \(\gamma\in\Irr(T^\sharp)\) with \(\gamma\circ\iota=\kappa_\Theta\). Thus, the models \(\mathcal R_\Theta\boxtimes\gamma,\mathcal R_\Psi\boxtimes\gamma\) give the paired characters on \(E/\Delta Z,E_M/\Delta Z\). By \textup{Lemma~\ref{spind:odd-boundary-pullback}}, the common twist \(\nu(\partial_Y(g))\nu(\partial_T(t))=1\) on \(E\), and \(\Delta Z\) acts by \(1\) in both models. Hence, on \(E/\Delta Z,E_M/\Delta Z\), the paired characters have \(\kappa_\Theta=\kappa_\Psi\) and \(m_{\mathcal P}=m_{\mathcal P'}\).\qedhere
\end{proof}

\begin{proposition}
\label{spind:odd-exchange-degenerate}\leavevmode\hypertarget{work-D241}{}
Let \(\Lambda=(A,A)\) be a degenerate symbol in {\rm \hyperref[eq:odd-exchange-domain]{\(\mathcal D\)}}, with eligible \(\lambda\vdash c\). Then, a central comparison \(f_{\rm deg}\) exists at \(M=N_N(Q_0)\) for both characters \(D_\Lambda^+,D_\Lambda^-\), with rational flags \(\mathcal F_+,\mathcal F_-\).
\end{proposition}
\begin{proof}
Write \(\Lambda=(A,A)\) with partition \(\xi\vdash a/2\); then
\(a\) is even and \(\eta=1\). If \(R=e\), the integer
\(c_0=e-2a\) is odd, giving \(\eta t^{c_0}=t\), contrary to the
condition \(\eta t^{c_0}=-t\) in \(\mathcal D\). Hence \(R<e\).

For \(a\ge4\), remove a marked box from \(\xi\). The new symbol has
rank \(a-2\), with \(\eta^-=1\) and \(R^-=R-4<e\).
Use \citeby[Lemma~7.19 and Proposition~7.20, Step~2]{FeitMS} over
\(\F_{q^2}\). They give the rational four-space flag, cocharacter
\(e_1+e_2+e_{a+1}+e_{a+2}\), and an invertible permutation matrix \(B\)
on the two degenerate labels. The extracted factor \(G_{\rm ext}\) is
\(\mathrm{GL}_4(q)\), with dual factor \(\mathrm{GL}_2(q^2)\) labelled
by \(1\). Since \(e>2a+c_0\ge8\), its order is prime to \(p\).
The same \(B\) acts on the residual space, and the local matrix is
\(I_{V_A^{\rm rep}}\otimes B\). Keeping the removed box makes the inverse
unique. The cited flag construction gives
\(B\Pi_{\rm src}=\Pi_{\rm tar}B\) under each simultaneous action
\((g,\sigma,\zeta)\), including the two distinct rational forms for even
\(c\) and their identification for odd \(c\).

Tensor the comparison at
\(N^-=\operatorname{Spin}_{2(n-4)}^\epsilon(q)\) with the common external
model. Choose the same \(\gamma\in\Irr(T^\sharp)\) in the two central
products of Lemma~\ref{spind:odd-boundary-pullback}.
Their diagonal kernels act trivially, and tensoring multiplies both
factor sets and mixed functions by the same external factors.
Lemma~\ref{spind:odd-exchange-flag-removal} then lifts the comparison
through \(B\). Repeating this reduces to \(a=2\).

Here \(4+c_0<e\) and \(c\ge e\ge5\).
The flags \(\mathcal F_+,\mathcal F_-\) in
\citeby[Proposition~7.20, Step~3, case~(5)]{FeitMS} give a Levi \(L_4\)
with residual factor \(Y=\operatorname{Spin}_{2c}^{t^c}(q)\), where
\(t=1\) for \(q\equiv-1\pmod4\) and \(t=-1\) otherwise.
Use \(f_{\rm pure}\) from Lemma~\ref{spind:odd-exchange-pure-end} on
\(Y,N_Y(Q_0)\), in the rational class selected by the flag.
For even \(c\), retain both branches \(\xi_{\rm br}\in\Xi_c\), whose
operators at \(j_c\) have opposite signs; for odd \(c\), retain
\(\mathcal O_\lambda\). Tensor these models with the same external
rank-three model and \(\gamma\), then descend to
\(E/\Delta Z,E_M/\Delta Z\) by Lemma~\ref{spind:odd-boundary-pullback}.

The spin constituent sets at \(c\) and \(c_0\) need not have the same
size. Indeed, on the two degenerate choices \((x,y)\in\F_2^2\), the
component generators act by
\(\kappa_k(x,y)=(x+1,y+1)\) and
\(g_k(x,y)=(y,x+\bar k)\), for \(k=c,c_0\).
Their stabilizers have order \(2\) for even \(k\) and \(1\) for odd
\(k\), by \citeby[Proposition~7.20, Step~2]{FeitMS}.
Perform the comparison on the full local parent
\(\widehat\Psi_\lambda\) and its quotient space \(V_{\eta_\lambda}\),
using its ordinary model \(R_\lambda\) on
\(\widehat M_Y=N_{\widehat Y}(Q_0)\). For
\(g\in I_\lambda=(N_{\mathcal A_Y}(Q_0))_{\widehat\Psi_\lambda}\)
and \(x\in\widehat M_Y\), choose \(D_g\) with
\(D_gR_\lambda(x)D_g^{-1}=R_\lambda(gxg^{-1})\).
The matrices \(B_4,B_{4,0}\) of the cited case~(5), with local matrix
\(I_{V_A^{\rm rep}}\otimes B_{4,0}\), select
\(\mathcal F_\varepsilon\) with coefficient \(1\) and
\(\mathcal F_{-\varepsilon}\) with coefficient \(0\).

If \(c_0=0\), the residual Weyl group is
\(W(D_2)=\langle u_0,v_0\rangle\cong C_2^2\).
The two degenerate characters have values \((1,-1)\) and \((-1,1)\),
so restriction to \(\langle u_0\rangle,\langle v_0\rangle\) gives
\(B_{4,0}=I_2\); the graph involution exchanges both labels and flags.
Lift this involution locally as follows. Since \(w>0\), take a residual reflection
\(r_0\), an active inversion \(v_j\) with \(\det v_j=(-1)^e=-1\),
and \(h_j\in T_j\) whose spinor norm cancels that of \(r_0v_j\).
Such \(h_j\) exists by Section~\ref{sec:orthogonal-equal-active} for
either \(t\). Then \(r_0h_jv_j\in\Omega(V)\) normalizes
\(\pi(Q_0)\), and its spin lift belongs to \(M\): the inverse image
of \(\pi(Q_0)\) has a unique odd-order Sylow subgroup \(Q_0\).
If \(c_0=1\), use the Levi with roots
\(\Delta(D_5)\setminus\{\alpha_4,\alpha_5\}\), of derived type
\(A_3\), and residual torus \(\mathrm{SO}_2\), from the same case~(5).
Thus all flags, including these endpoints, transport with
\(B_4,B_{4,0}\). Lemma~\ref{spind:odd-exchange-flag-removal} gives
\(f_{\rm deg}\) and its inverse on \(M\).
\end{proof}

\begin{corollary}
\label{spind:odd-exchange-all}\leavevmode\hypertarget{work-D242}{}
Let \(q=r^f\) for an odd prime \(r\), with \(a,c\ge1\), \(n=2a+c\ge5\) and
\(N=\operatorname{Spin}_{2n}^\epsilon(q).\)
Suppose that \(p\) is an odd prime dividing \(|N|\) with \(p\ne r\) and \(e=\operatorname{ord}_p(q^2)\) odd. Then, for the exchanged series \(\mathcal E(N,s)\) of type \(Q(a,c)\), there is a central comparison \(f_{Q(a,c)}\) at \(M=N_N(Q_0)\) for the natural overgroups \(\mathcal A\) and every eligible \((\Lambda,\lambda)\) in {\rm \hyperref[eq:odd-exchange-domain]{\(\mathcal D\)}}.
\end{corollary}
\begin{proof}
By \textup{Lemma~\ref{spind:odd-exchange-degree}}, if \(e=1\), then \(c_0=0\) and \(R=2a>e\). Thus, whenever \(e=1\), \(\mathcal D=\varnothing\). Suppose that \(e\ge3\) is odd and \((\Lambda,\lambda)\in\mathcal D\). If \(\Lambda=(A,B)\) with \(A\ne B\), then we choose \(f_{\rm nd}\) from \textup{Proposition~\ref{spind:odd-exchange-nondegenerate}}. At the step \((C,x)\), the rank is \(a^-=a-1\) and both sides have labels \((\lambda,\rho,\eta_\lambda)\). Thus, the endpoint has \(H_1(\Lambda)=\varnothing\) or \(\operatorname{rk}(\Lambda)=1\). At rank \(1\), \textup{Lemma~\ref{spind:odd-quartic-stair-parent}} and \textup{Proposition~\ref{spind:odd-quartic-domino}} cover both signs \(\eta\in\{1,-1\}\). If the cuspidal endpoint has \(a=s_0^2\) with \(s_0\ge2\), then by \textup{Proposition~\ref{spind:odd-exchange-cuspidal}}, we obtain \(f_{\rm cusp}\) for \(\lambda\) and \(\rho=\operatorname{core}_e(\lambda)\). If \(\Lambda=(A,A)\), then by \textup{Proposition~\ref{spind:odd-exchange-degenerate}}, we obtain \(f_{\rm deg}\) from \(f_{\rm pure}\) at \(N_Y(Q_0)\), with \(a^-=a-2\) at each pair \((b,b)\) in \((\xi,\xi)\).

Thus, put \(f=f_{Q(a,c)}=f_{\rm nd}\cup f_{\rm deg}\), with \(\operatorname{Dom}(f_{\rm nd})\cap\operatorname{Dom}(f_{\rm deg})=\varnothing\). For the inverse \(g=g_{Q(a,c)}\), follow the recovery in \textup{Proposition~\ref{spind:exchanged-inverse}} on \(M\) with the constructed models of \(f\). The class of \(s_M\) determines \(a,c,\mathfrak c(s)\), where \(\mathfrak c(s)\) is the rational class of \(s\). The residual triple \((s_M,\Lambda_0,\eta_\lambda)\) determines \(\Lambda,\lambda\). The paired idempotents \(e^N_\varepsilon,e^M_\varepsilon\) select \(\chi_\varepsilon,\psi_\varepsilon\). If \(\Lambda=(A,A)\), the flag \(\mathcal F_\varepsilon\) also determines \(D_\Lambda^\varepsilon\). Thus, \(gf=\operatorname{id}_{\operatorname{Dom}(f)}\) and \(fg=\operatorname{id}_{\operatorname{Dom}(g)}\). Put \(\mathcal B=N_{\mathcal A}(Q_0)\). By \textup{Lemma~\ref{spind:odd-pin-cover}}, \(\mathcal A=N\mathcal B\) and \(N\cap\mathcal B=M\). \(f_{\rm nd},f_{\rm deg}\) give that \(\alpha_N=\alpha_M\) and \(m_N=m_M\).

With \(N=\mathbf N^F\), we put \(G_R=\mathbf G_R^F=\operatorname{Spin}_{2R}^{\eta t^{c_0}}(q)\). By \textup{Lemma~\ref{spind:odd-exchange-degree}}, \(p\nmid|G_R|\) also holds when \(R=e\) and \(\eta t^{c_0}=-t\). Thus, an \(F\)-stable torus \(\mathbf T\le\mathbf G_R\) of type \(\Phi_d\), with \(d=\operatorname{ord}_p(q)\), has \(|\mathbf T^F|=\Phi_d(q)^m\) with \(m=0\) since \(p\mid\Phi_d(q)\). Hence, \(\mathbf T=1\). Let \(\mathbf S\le\mathbf N\) be the Sylow \(d\)-torus on the active spaces \(V_j\). The weights \(\vartheta_j^{\pm q^k}\) of \(Q_0\) on \(V_j\) distinguish the weight spaces of \(\mathbf S\) as in \textup{Lemma~\ref{spind:odd-exchange-pure-end}}. Since \(\mathbf G_R\) has no \(\Phi_d\)-torus, \(\mathbf S=Z^\circ(C_{\mathbf N}(Q_0))_{\Phi_d}\). \(Q_0=(\mathbf S^F)_p\), so \(M=N_N(Q_0)=N_N(\mathbf S)\). Finally, for \(P_p\in\Syl_p(N)\) with characteristic base \(Q_0\), \(N_N(P_p)\le M\).\qedhere
\end{proof}

\subsectionanchor{spind:separate-partitions}
Suppose that \(F\) fixes the orthogonal factors of \(Q(s^2,c)\). Then, the spin kernel \(\langle z_0\rangle\) acts trivially. We fix \(O,\mathrm{SO},\Omega\) on the natural space. With \(q=r^f\) and \(r\) prime, we let \(\nu\) be the quadratic spinor norm on \(O\). If \(s\ge2\), the cuspidal factors have rational signs \(\eta_1=\eta_2=(-1)^s\). If \(s=1\), the torus signs \(\eta_1,\eta_2\) come from the rational class of \(Q(1,c)\). Thus, \(\eta_1\ne\eta_2\) is possible. Given \(\lambda\vdash c\), we put \(j_\lambda=(c-|\operatorname{core}_2(\lambda)|)/2\).

\begin{lemma}[The norm operator after deleting a two-hook]
\label{spind:separate-domino}\leavevmode\hypertarget{work-D226}{}
Let \(\zeta_r\) have order \(r\), and put \(\sigma(\zeta_r)=\zeta_r^{b_\sigma}\) with \(b_\sigma\in\F_r^\times\). If \(s\ge2\) or \(\eta_1=\eta_2\) at \(s=1\), then in \(\langle\det,\nu\rangle\) the twists fixing the parent of \(\lambda\) form \(\langle\nu\rangle\). Its field extension to \(O\rtimes\langle\phi\rangle\) is fixed by \(\sigma\). The normalized operator \(H_\lambda\) for \(\nu\) has coefficient ratio \(\eta_q(b_\sigma)^{s+j_\lambda}\). If \(s=1\) and \(\eta_1\ne\eta_2\), then the extension to \(O\rtimes\langle\phi\rangle\) is rational, and only \(1\in\langle\det,\nu\rangle\) fixes the parent for \(\lambda\).
\end{lemma}
\begin{proof}
\hypertarget{separate-staircase-source}{}Start with \(\lambda=\delta_m\), including \(\delta_0=\varnothing\). Put \(O=O(V)\), \(\Omega=\ker\det\cap\ker\nu\), and choose \(\chi\in\Irr(\Omega)\). For its nilpotent pair \((X,\gamma)\), take the absolute-trace character \(\theta=\theta_X\) on \(U\) from \cite[Lemma~7.27]{FeitMS}. Write \(C_O=C_O(X,\gamma)\), \(C=C_O\cap\Omega\), and \(W_\chi=e_\theta V_\chi\).

For equal labels, the source descriptions in \cite[Proposition~7.30, Step~3, and proof of Proposition~7.39, Steps~4--6]{FeitMS} give \(2s\) singleton odd sizes and \(h=\max(0,\lceil m/2\rceil-s)\) doubled sizes. For \(s=1,m\ge2\), use \cite[proof of Proposition~7.40, Steps~1--4]{FeitMS}. If \(h=0\), the source is a line and the singleton determinant classes are equal. If \(h>0\), the multiplicity planes \(E_j\) have rotation tori \(T_j\) with \(4\mid|T_j|\). Put \(T=\prod_jT_j\), choose \(\psi_j^2=\eta_j\) for the quadratic \(\eta_j\), and set \(T_0=T\cap\Omega=\ker\prod_j\eta_j\). The \(T_0\)-weights are \((\prod_j\psi_j^{\varepsilon_j})|_{T_0}\), modulo simultaneous sign reversal, each with multiplicity \(1\). The source is irreducible under \(C\), and its \(\Omega\)-orbit and character determine \(\chi\) in the packet.

Let \(u_i\) be minus identity on singleton \(i\). If \(h>0\) and \(\nu(u_i)\ne\nu(u_l)\), choose \(v\in T\) with \(\nu(v)=-1\). Then \(u_iu_lv\in C\) fixes every weight line. Full inversion \(j\in C\) fixes the line of \(\lambda_0=(\prod_j\psi_j)|_{T_0}\), since \(\lambda_0^2=1\), but their commutator has scalar \(\lambda_0(v^{\pm2})=\prod_j\eta_j(v)=-1\), a contradiction. Thus all \(\nu(u_i)\) agree, also for \(h=0\) by the source description. Scaling the form by a nonsquare reverses all these norms, so choose \(\nu(u_i)=1\).
Choose prime-field reflections \(r_j\) on \(E_j\) with norm \(1\), and put \(w_j=r_ju_1\), \(E=\langle u_iu_l\rangle\), \(W=\langle w_j\rangle\). The determinant and norm conditions give \(C=(T_0\rtimes W)\times E\). The commuting involutions \(w_j\) invert the respective tori; the stabilizer of \(\lambda_0\) in \(W\) is \(\langle\prod_jw_j\rangle\). Its line character has values \(\lambda_0\) on \(T_0\) and signs on this stabilizer and \(E\). Induction gives a rational signed-permutation model for \(W_\chi\); at \(h=0\), use its given linear character of \(E\).

Take singleton forms over \(\F_r\), and planes split over \(\F_r\) for \(q\equiv1\bmod4\), nonsplit for \(q\equiv-1\bmod4\) (when \(f\) is odd). Lemma~7.27(iv) of \cite{FeitMS} realizes the prescribed rational pair; conjugation by \(g\in O\) realizes its other \(\Omega\)-orbits and transports the field lift to \(\phi^g\). The map \(\phi\) fixes \(u_i,w_j,\theta\); its common odd power \(r\) or \(-r\) on \(T_j\) fixes every \(T_0\)-weight modulo simultaneous reversal. Hence its source matrix is \(B_C=1\). The element \(u_1\) centralizes \(C\); extend the source by value \(1\) there. Source uniqueness makes \(\chi\) invariant under \(\phi,u_1\). Normalize their intertwiners on \(W_\chi\). Its multiplicity \(1\), as in \cite[Lemma~7.26(b)]{FeitMS}, makes every scalar defect equal to its value on this space. Thus these matrices extend \(\chi\) to \((\ker\nu)\rtimes\langle\phi\rangle\).

For \(b=b_\sigma\), take the half-grading isometry \(D_b\) with entries \(b^{(d-1)/2-j}\), \(0\le j<d\), on each block of size \(d\), oriented so that \(\theta^{D_b}=\theta^\sigma\). It centralizes \(C_O,\phi\) and has
\(\nu(D_b)=\eta_q(b)^K\), \(K=\sum_d(d^2-1)/8\), counting multiplicities: a hyperbolic pair \(\operatorname{diag}(a,a^{-1})\) has norm class \(a\). Doubled sizes cancel modulo \(2\); the singleton pairs at distance \(4\) and \((4i-1,4i-3)\) in \cite[(7.25)--(7.26)]{FeitMS} each contribute \(1\), so \(K\equiv s\pmod2\). For \(s=1\), use \cite[(7.32)]{FeitMS}.
The rational source model gives \(\chi^\sigma=\chi^{D_b}\); normalization at \(u_1,\phi\) gives \(\widehat\chi^\sigma=\widehat\chi^{D_b}\). Induce \(\widehat\chi\) across the norm coset, which exchanges the two \(\Omega\)-characters. The resulting rational field extension of the \(O\)-parent has norm operator \(H_\lambda\), multiplication by \(\nu\) on its cosets. Consequently \(H_\lambda B_\lambda=B_\lambda H_\lambda\), with coefficient ratio \(\eta_q(b)^s\). The \(\det\)-twist changes the value at \(u_1\); neither \(\det\) nor \(\det\nu\) fixes this parent.

For \(s=1,\eta_1\ne\eta_2\), order the singletons so that \(\nu(u_1)=1\), \(\nu(u_2)=-1\). Their images generate \(O/\Omega\). The plane sources \(\operatorname{Ind}_{T_j}^{O(E_j)}\psi_j\) factor through \(D_8\) and are rational. Tensor them with the singleton signs. Every nonidentity quotient twist changes a sign at \(u_1,u_2\), so restriction to \(C\) is irreducible by Clifford theory; it is the source of \cite[proof of Proposition~7.40, Step~4]{FeitMS}. Equivalently, full inversion \(J\) and the operator \(P\) of \(u_1u_2v\), with \(\nu(v)=-1\), satisfy \(JP=-PJ\) on a weight space, with their given squares, while partial inversions permute the spaces. For \(h=0\), the source is a line. This extends the source to \(UC_O\) and, by the same multiplicity-one normalization, \(\chi\) to \(O=\Omega C_O\).
If \(f\) is odd, take these forms over \(\F_r\) and \(B_C=1\). If \(f\) is even, start with square singleton norms and split planes over \(\F_r\), then descend by \(u_2F_q\): scaling singleton \(2\) by \(x\), \(x^q=-x\), gives nonsquare \(x^2\) and \(\phi^f=u_2\). Choose value \(1\) at \(u_2\), and for \(B_C\) take the plane reflections if \(r\equiv3\bmod4\), otherwise \(1\). This rational matrix has \(B_C^f=1\), so the native field relation holds. The isometry \(D_b\) commutes with \(C_O,\phi\) and is inner in \(O\); hence the extension is rational. Since \(\nu(-I)=-1\), either central scalar is available: twist by \(\nu\) for odd \(f\), or by \(\nu\det^j\), chosen to be \(1\) at \(u_2,\phi\), for even \(f\).

At \(s=m=1\), the sizes are \(5,1\). The regular dual centralizer is a torus, so its character has multiplicity \(1\) at \(\theta\) by \cite[\S3.4]{GeckMalle}. Since \(u_1u_2=-I\), the diagonal stabilizer of the source orbit is trivial. The source-orbit/constituent correspondence of \cite[proof of Proposition~7.40, Step~1]{FeitMS} gives each \(\chi\) its marked line, with \(K=3\). At \(s=1,m=0\), use Lemma~\ref{spind:equal-rank-one} for equal labels and Lemma~\ref{spind:opposite-rank-one} otherwise.

For a two-hook \(\lambda\mapsto\mu\), Proposition~\ref{spind:odd-quartic-domino} and \cite[Proposition~7.25]{FeitMS} supply the marked mixed plane, weight \(1\) and coefficient \(1\). Both derived factors have \(z_0=1\), so the parent quotient is \(\mathrm{PGL}_2(q)\times O_R\), with spin image \(\det_R=1\), \(\nu_1\nu_R=1\). The extracted \(-I_4\) acts trivially, preserving the residual volume scalar. Use the quadratic principal parent for \(q\equiv1\bmod4\), cuspidal for \(q\equiv-1\bmod4\). Lemma~\ref{spind:odd-extracted-weil} gives its norm operator \(J\) with ratio \(\eta_q(b_\sigma)\) and fixed field operator \(B_1\).
If the residual twists form \(\langle\nu_R\rangle\), the tensor has only the twists \(1,\nu_1\nu_R\); its spin-image restriction consists of the two irreducible eigenspaces of \(J\otimes H_\mu\). The parabolic surjects onto \(O/\Omega\), so Mackey's formula identifies their inductions on \(\Omega\). The selected coefficient-one constituents are exchanged by the norm coset and give an irreducible \(O\)-parent with self-twists \(\langle\nu\rangle\). The marked flags in Proposition~\ref{spind:odd-quartic-domino} and the induced operators of Section~\ref{spind:odd-hc} preserve the actual field power and carry \(B_1\otimes B_\mu,J\otimes H_\mu\) to \(B_\lambda,H_\lambda\). Thus each hook adds \(1\) to the norm exponent and leaves the field ratio \(1\). The \(j_\lambda\) steps give \(s+j_\lambda\), including \(s=1\) with equal labels.
For unequal labels at \(s=1\), the residual twist group is trivial, so the tensor restriction is irreducible. Its selected multiplicity-one constituent retains field ratio \(1\) and the residual scalar at \(-I\). At rank \(4\), use both rational marked flags \(\mathcal F,\mathcal F^\tau\).\qedhere
\end{proof}

\begin{lemma}[The pure partition norm operator at an empty orthogonal residue]
\label{spind:separate-pure-norm}\leavevmode\hypertarget{work-D227}{}
Suppose that the orthogonal rank is \(0\) and the partition rank is \(c>0\). Let the \(\mathrm{SO}_{2c}(q)\)-character have connected dual centralizer \(C(s)\), with rational points \(\mathrm{GL}_c(q)\) for \(q\equiv1\bmod4\) and \(\mathrm{GU}_c(q)\) for \(q\equiv-1\bmod4\). Then, its orthogonal parent \(\Phi_\lambda^{\rm pure}\) has an involution \(H_\lambda\) for the norm character \(\nu\), with coefficient ratio \(\eta_q(b_\sigma)^{j_\lambda}\). The rational field extension has operator \(B_\lambda\) with \(B_\lambda H_\lambda=H_\lambda B_\lambda\). At \(-I\), we obtain scalar \((-1)^{c(q^2-1)/8}\).
\end{lemma}
\begin{proof}
Write \(O=O(V)\), \(G=\mathrm{SO}(V)\) and let \(s\) be the dual point for \(G\). Since the full orthogonal centralizer of \(s\) lies in \(G\), the \(O\)-conjugate \(G\)-series are distinct. Thus, \(\Phi_\lambda^{\rm pure}\) is induced from \(G\). Its twists by \(\det\) and \(\nu\) fix \(\Phi_\lambda^{\rm pure}\). Multiplication of \(s\) by \(-I\) fixes each \(G\)-class for even \(c\) and exchanges the two \(G\)-classes for odd \(c\).
First, let \(\lambda=\delta_m\), and put \(h=\lceil m/2\rceil\) and \(d_j=2m-1-4j\) for \(0\le j<h\). If \(m=1\), the source is \(\operatorname{Ind}_{T_0}^{O(E_0)}\psi_0\) for the quartic rotation character \(\psi_0\) of \(T_0\). If \(m\ge2\), \textup{Proposition~\ref{spind:exchanged-multiplicity}} gives Jordan size \(d_j\) with multiplicity \(2\) by truncated induction from \(\delta_m\). Since the Weyl label is \(\delta_m\) in both parities of \(c\), the calculation covers every \(c\). In the regular overgroup of \(G\), the component group on the \(h\) planes has order \(2^{h-1}\). Indeed, the plane determinants multiply to \(1\), and each plane scalar \(aI_{E_j}\) has determinant \(1\). The lowest degree coefficient for \(\delta_m\) has absolute value \(1\). Thus, \citeby[Lemma~7.28]{FeitMS} gives total multiplicity \(2^{h-1}\) at the pairs \((X,\gamma)\). Since the dual centralizer of \(s\) in \(G^*\) is connected, the character \(\widetilde\chi\) restricts irreducibly to \(G\).

On the \(h\) planes \(E_j\), take rotation tori \(T_j\), quartic characters \(\psi_j\), and \(T=\prod_jT_j\). Let \(W_\lambda\) be the \(\theta_X\)-space in one \(G\)-series. If \(z\in T\) is regular, then \(z_j\notin\{\pm1\}\) and \(z_i\ne z_j^{\pm1}\) for \(i\ne j\). The Gelfand--Graev average on \(C_G(z)\) gives \(\operatorname{Tr}(z|W_\lambda)\) by \cite[proof of Proposition~7.41, Step~5]{FeitMS}. When \(q\equiv1\bmod4\), take reference element \(+1\) in the signed permutation group. If \(q\equiv-1\bmod4\), take reference element \(-1\), in the Frobenius coset for odd \(c\), and in \(W(D_c)\) for even \(c\). Thus, on \(\prod_j\mathfrak S_{d_j}\) the split-rank exponent for \(q\equiv1\bmod4\) counts all cycles. If \(q\equiv-1\bmod4\), it counts even cycles. Thus, at \(w\in\prod_j\mathfrak S_{d_j}\), the factor is \(\operatorname{sgn}(w)\) times a common sign.

If \(l_j+k_j=d_j\), the coefficient up to sign is \([s_{\delta_m}]\prod_j e_{l_j}e_{k_j}\), with \(e_i\) the elementary symmetric function of degree \(i\). The parity of \(\sum_j k_j\) selects the \(G\)-class. By \cite[proof of Proposition~7.41, Step~5]{FeitMS}, vertical Pieri gives \(\{l_0,k_0\}=\{m,m-1\}\) and remaining shape \(\delta_{m-2}\). Thus, \(\{l_j,k_j\}=\{m-2j,m-2j-1\}\) and the coefficient is \(1\). On \(T\), the characters \(\prod_j\psi_j^{l_j-k_j}\) are distinct even for opposite tuples \((k_j,l_j)_j\). Hence, \(2^{h-1}\) occur for each parity of \(\sum_j k_j\).

Let \(F_T\) be the difference between \(\operatorname{Tr}(z|W_\lambda)\) and the signed sum of \(\prod_j\psi_j^{l_j-k_j}(z)\). Then, \(|\operatorname{supp}\widehat F_T|\le 2^h\) since \(\dim W_\lambda\le2^{h-1}\). Over \(\F_{q^b}\) with odd \(b\to\infty\), the exceptional tuples \(z_i=\pm1\) or \(z_i=z_j^{\pm1}\) have density tending to \(0\). By the Fourier bound in \cite[proof of Proposition~7.41, Step~5]{FeitMS}, if \(F_T\ne0\), then \(|\operatorname{supp}F_T|\,|\operatorname{supp}\widehat F_T|\ge|T|\). Thus, \(F_T=0\) for sufficiently large \(b\), with sign \(+1\) by nonnegative weight multiplicities.

For \(z\in T\) over \(\F_q\), apply \cite[Corollary~7.37 and Remark~7.38]{FeitMS} in the regular overgroup, whose centre is connected and whose simple factors are classical. They express \(F_T(z)\) as a quotient of linear combinations of \(b\)-th powers on \(b\equiv1\pmod M\), with denominator nonzero at \(1\). Take \(M\) divisible by \(4r\), the \(|T_j|\), and the relevant component and Weyl Frobenius orders, so the rational forms and the values of \(\theta_X,\psi_j\) on \(\F_q\) are preserved. The large-extension vanishing just proved and \cite[Lemma~7.31(ii)]{FeitMS} give \(F_T(z)=0\) at \(b=1\). The trace at \(z=1\) reaches the multiplicity \(2^{h-1}\). The two graph-conjugate \(G\)-series give opposite parities of \(\sum_j k_j\), exchanged by a reflection on \(E_j\). Thus, for \(C_O=T\rtimes C_2^h\), the \(\theta_X\)-space of \(\Phi_{\delta_m}^{\rm pure}\) affords \(\operatorname{Ind}_{T}^{C_O}(\prod_j\psi_j)\) with multiplicity \(1\) on \(UC_O\).

Choose reflections \(r_j\) over \(\F_r\) with \(\nu(r_j)=1\). Each \(r_j\) swaps the two weights \(\psi_j,\psi_j^{-1}\). Hence, the product \(J_C\) of the swaps implements \(\nu\), with \(J_C^2=1\) and entries in \(\Q\). Given \(q\equiv1\bmod4\), the field operator is \(J_C^{(r-1)/2}\) and its \(f\)-th power is \(1\) since \(q\equiv1\bmod4\). If \(q\equiv-1\bmod4\), the exponent on \(T\) is \(-r\equiv1\bmod4\), so the field operator is \(1\). Conjugation on \(i\) is represented by \(J_C\). The half-grading \(D_{b_\sigma}\) centralizes \(C_O\) and has norm \(1\) since each \(d_j\) occurs twice. The actions \(\sigma,\phi\) act by \(s\mapsto \pm s\) with \(\delta_m\) fixed. Thus, both fix \(\Phi_{\delta_m}^{\rm pure}\). On its multiplicity-one space \(W_\lambda\) for \(UC_O\), normalize the field operator and \(H_\lambda\) by \(J_C\) and its field counterpart on \(W_\lambda\). By Schur's lemma, the relations on \(W_\lambda\) give those on \(\Phi_{\delta_m}^{\rm pure}\). In particular, \(-I\) acts by \(\prod_j\psi_j(-1)=(-1)^{c(q^2-1)/8}\), since \(h\equiv c\bmod2\). If \(m=1\), these operators on \(E_0\) give the rank-one model.

If \(c\ge3\), take a two-hook step \(\lambda\mapsto\mu\). By \citeby[Proposition~7.25]{FeitMS}, the coefficient is \(1\) on each \(G\)-series after the graph action. Thus, \(\Phi_\lambda^{\rm pure}\) occurs with multiplicity \(1\). The induced operator \(H_\lambda\) comes from \(J\otimes H_\mu\) by \textup{Lemma~\ref{spind:separate-domino}}. Hence, the ratio for \(H_\lambda\) is the ratio for \(H_\mu\) times \(\eta_q(b_\sigma)\). Thus, induction on \(O\) gives the ratio for odd \(c\).
If \(\operatorname{core}_2(\lambda)=\varnothing\), the first positive rank is \(c=2\). Put \(A_1=\mathrm{PGL}_2(q)\), \(A_0=\mathrm{PSL}_2(q)\) and \(D_0=\{(x,y)\in A_1^2:\nu_1(x)=\nu_1(y)\}\). Then, \(D_0\cong\mathrm{SO}_4^+(q)/\langle-I\rangle\). Take the rank-one parent \(\Theta\) and put \(u=1\) for \(\lambda=(2)\) and \(u=\mathrm{St}\) for \(\lambda=(1,1)\). Since \(u\nu_1\ne u\), \citeby{Clifford1937} gives that \((\Theta\otimes u)|_{D_0}\) is irreducible. Let \(\xi_\pm\) be the constituents of \(\Theta|_{A_0}\). On \(A_0^2\), the constituents \(\xi_\pm\otimes u\) are distinct from \(u\otimes\xi_\pm\) because \(\xi_\pm\ne u|_{A_0}\). Thus, induction to \(D_0\rtimes C_2\) is irreducible. On \(\mathrm M_2(\F_q)\) with its determinant form, \(\gamma_{\rm ad}:X\mapsto\operatorname{adj}(X)\) exchanges the factors over \(\F_r\). \(\det(\gamma_{\rm ad})=-1\) and \(\nu(\gamma_{\rm ad})=1\). In each \(D_0\)-coset, choose \(J\) on \(\Theta\) and the flag operator on \(u\). Thus, the extension to \(\langle\phi\rangle\) is rational, \(H_\lambda\) has ratio \(\eta_q(b_\sigma)\), and \(-I\) acts by \(1\). This gives \(j_\lambda=1\) at \(c=2\). Each hyperbolic four-space gives \(c\mapsto c-2\), so the scalar at \(-I\) is constant. Finally, at \(c=0\), the residual group is \(1\).\qedhere
\end{proof}


\subsectionanchor{sec:orthogonal-equal-symbols}
Let \(q=r^f\) for an odd prime \(r\), and let \(\eta_q\) be the quadratic character of \(\F_q^\times\), with \(\delta=\eta_q(-1)\). In the separately rational type \(Q(a,c)\), both orthogonal factors have nondegenerate label \(\Lambda\). The remaining rank \(c\) has label \(\lambda\vdash c\) and \(n=2a+c\). If \(c=0\), we have that the type is \(I(a,a)\). Keep \(-I\) in \(O(V)\). At \(z_0\) the scalar is \(1\). Let \(\zeta_r\) have order \(r\). Thus, \(\sigma(\zeta_r)=\zeta_r^b\) defines \(b\in\F_r^\times\) and \(g_\sigma=\eta_q(b)\).

\begin{lemma}[The principal-series module on a paired hook]
\label{spind:equal-principal}\leavevmode\hypertarget{work-D250}{}
Suppose that the two occurrences of \(\Lambda\) both undergo the \(1\)-hook step at \(h\). Then, \(\Theta_{\rm pr}\) on the extracted \(\mathrm{GL}_2(q)\) has rational field operator \(B\) and normalized intertwiner \(J\) for \(\eta_q\circ\det\). \(J^2=I\), \(BJ=JB\), and \(J^\sigma=g_\sigma J\).
 The scalar at \(xI\) is \(\eta_q(x)\).
\end{lemma}
\begin{proof}
Take the functions \(F\) on \(\F_q^2\setminus\{0\}\) with \(F(xv)=\eta_q(x)F(v)\). Thus, in a basis indexed by \(\mathbb P^1(\F_q)\), we have that the action \((R(g)F)(v)=F(g^{-1}v)\) has signed permutation matrices. At \([v]\), its stabilizer acts by \(\eta_q\) on the first diagonal entry \(a_{11}\). Hence, the induced principal series \(\Theta_{\rm pr}\) has torus character \((\eta_q,1)\) for eigenvalues \(-1,1\) on the extracted plane. If \(w\ne1\) in the Weyl group, \(w\) moves \((\eta_q,1)\). By \citeby[Lemma~5.2 and Problem~5.6]{IsaacsCT}, \(\Theta_{\rm pr}\) has norm \(1\).

Put \(\eta_q(0)=0\). Define \((AF)(v)=\sum_{[w]\in\mathbb P^1(\F_q)}\eta_q(\det(v,w))F(w)\). Since scaling \(w\) by \(x\) contributes \(\eta_q(x)^2=1\), the operator \(A\) is well defined. Substitution \(w=gu\) gives that \(AR(g)=\eta_q(\det g)R(g)A\). The diagonal coefficient of \(A^2\) at \([v]\) is \(q\delta\), since each \([w]\ne[v]\) contributes \(\eta_q(-\det(v,w)^2)=\delta\). If \([z]\ne[v]\), we choose basis \(v,z\) and take \(w=v+tz\). Then, \(\det(v,w)\det(w,z)=t\det(v,z)^2\), so the contributions are \(\eta_q(t)\). The line \(w=z\) has coefficient \(0\). Thus, \(\sum_{t\in\F_q}\eta_q(t)=0\) gives that \(A^2=\delta q I\).

For the absolute-trace character of \(\F_q\), we let \(\gamma_q\) be the quadratic Gauss sum. By \citeby[Corollary~2.3]{ConradGauss}, \(\gamma_q^2=\delta q\). Changing the additive argument by \(b\) gives that \(\gamma_q^\sigma=g_\sigma\gamma_q\). Thus, \(J=A/\gamma_q\) has \(J^2=I\). Take \((BF)(v)=F(F_r^{-1}v)\), so \(B^f=I\). Since \(F_r\) permutes the lines and fixes \(\eta_q\), \(BA=AB\). Both \(B\) and \(R(g)\) are rational. Hence, \(BJ=JB\) and \(J^\sigma=g_\sigma J\), and \(R(xI)=\eta_q(x)I\).\qedhere
\end{proof}

\begin{lemma}[The two rank-one endpoints]
\label{spind:equal-rank-one}\leavevmode\hypertarget{work-D277}{}
Given \(I(1,1)\), suppose that \(\eta_1=\eta_2\). Then, the orthogonal parent \(\Phi\) has self-twist group \(\langle\nu\rangle\) in \(\langle\det,\nu\rangle\). Its field extension \(\widehat\Phi\) is Galois invariant, and \(H\) for \(\nu\) has coefficient ratio \(g_\sigma\). The scalar on \(-I_4\) is \(\delta\) in the split case and \(-\delta\) in the nonsplit case.
\end{lemma}
\begin{proof}
On \(\mathrm M_2(\F_q)\), put \(Q(X)=\det X\). Thus, the action \((x,y)X=xXy^{-1}\) gives \(\Omega=\Omega_4^+(q)\cong\mathrm{SL}_2(q)^2/\langle(-I,-I)\rangle\). By \citeby[\S2.2]{SpinLZ}, the Weil space \(W_\tau\) for parity \(\tau\in\{1,-1\}\) has dimension \((q+\tau)/2\), and \(h(a)\) acts by \(F(t)\mapsto\eta_q(a)F(at)\). Thus, the scalar of \(-I\) is \(\tau\delta\). The tensor \(W_\tau\otimes W_\tau\) has scalar \(1\) at \((-I,-I)\), so it is an \(\Omega\)-module. The image of \((-I,I)\) has scalar \(\tau\delta\).

Set \(gX=\operatorname{adj}(X)\), so \(g^2=1\) and \(g\) exchanges the two \(\mathrm{SL}_2(q)\)-factors. The negative space \(\ker(g+I)\) has orthogonal basis \(\operatorname{diag}(1,-1),E_{12}+E_{21},E_{12}-E_{21}\) of norms \(-1,-1,1\). Thus, \(\det(g)=-1\) and \(\nu(g)=1\). Put \(K=\ker\nu=\Omega\rtimes\langle g\rangle\) in \(O_4^+(q)\). Thus, the tensor extends to \(K\) by the flip at \(g\). On \(W_\tau\), let \(P\) act by \(F(t)\mapsto F(F_r^{-1}t)\). Under \(F_r\), we have that the additive character \(\theta\) satisfies \(\theta(t^r)=\theta(t)\), so the Fourier kernel \(\theta(tu)\) is fixed under simultaneous Frobenius. Also, \(\eta_q(a^r)=\eta_q(a)\). Thus, \(B_0=P\otimes P\) implements \(F_r\), fixes the flip and satisfies \(B_0^f=I\).

For \(b\) from \(\sigma\), take \(D_b=\operatorname{diag}(b,1)\) and \(d_b(X)=D_bXD_b^{-1}\). On \(\langle E_{12},E_{21}\rangle\), the action is \(\operatorname{diag}(b,b^{-1})\), so \(\det(d_b)=1\) and \(\nu(d_b)=\eta_q(b)\). \(d_b g=gd_b\) and \(F_r(d_b)=d_b\). By \citeby[\S2.2]{SpinLZ}, conjugation by \(D_b\) acts by \(u(t)\mapsto u(bt)\). Thus, \(\sigma\) conjugates the additive values of \(u(t)\). The diagonal operator at \(h(a)\) is fixed by \(\sigma\). On the Weyl generator \(w\), the Fourier argument gains \(b\) and the Gauss ratio is \(\eta_q(b)\), from \(h(b)\) in the conjugate of \(w\). Hence, the extension model \(\beta\) has \(\beta(x)^\sigma=\beta(d_bxd_b^{-1})\) for \(x\in K\) and for the field generator \(F_r\). Indeed, the matrices of \(g\) and \(B_0\) are rational.

Given \(t\ne0\), the trace of \(u(t)\) on \(W_\tau\) is \((\eta_q(t)\gamma_q+\tau)/2\), by the projection \((I+\tau P_{-})/2\), where \(P_{-}F(t)=F(-t)\). If \(a\in\F_q^\times\) has \(\eta_q(a)=-1\), the trace changes under \(t\mapsto at\). The difference on \((u(t),1)\) remains after scalar multiplication by \(\dim W_\tau\), including \(q=3\). Thus, the \(\nu=-1\) coset moves the tensor character on \(\Omega\). By \citeby{Clifford1937}, induction of \(\beta\) from \(K\) to \(O_4^+(q)\) is irreducible with two distinct \(\Omega\)-constituents of multiplicity \(1\). The \(\det\)-twist gives the flip at \(g\) with factor \(-1\). By Schur's lemma on \(\Omega\), this gives a different extension on \(K\). Since the other \(K\)-coset changes the \(\Omega\)-character, both \(\det\) and \(\det\nu\) move \(\Phi\).

On the induced functions \(F(kx)=\beta(k)F(x)\), we set \((HF)(x)=\nu(x)F(x)\) and \((BF)(x)=B_0F(F_r^{-1}x)\).
\((T_\sigma F)(x)=\sigma\bigl(F(d_b^{-1}x)\bigr)\).
Since \(\beta(x)^\sigma=\beta(d_bxd_b^{-1})\), the formula for \(T_\sigma\) acts on \(\operatorname{Ind}_K^{O_4^+(q)}\beta\). In particular, \(T_\sigma\) centralizes right translation and satisfies \(T_\sigma B=BT_\sigma\). \(T_\sigma H=g_\sigma HT_\sigma\) since \(\nu(d_b)=g_\sigma\). Thus, \(\widehat\Phi^\sigma=\widehat\Phi\) and the norm ratio is \(g_\sigma\).\qedhere
\end{proof}

\begin{proposition}[The parent of two equal nondegenerate symbols]
\label{spind:equal-global}\leavevmode\hypertarget{work-D279}{}
Let \(\Lambda\) have rank \(a\) and absolute defect \(2s\). Its parent \(\Phi_{\Lambda,\lambda}\) in the norm orientation extends with \(B,H\) satisfying \(T_\sigma H=g_\sigma^{a+j_\lambda}HT_\sigma\) and \(BH=HB\), where \(j_\lambda=(c-|\operatorname{core}_2(\lambda)|)/2\). Its quotient self-twists are \(1,\nu\). With \(r_q=(q-1)/2\bmod2\), we put \(l_2=(q^2-1)/8\bmod2\).
 Then, we obtain the central scalar \(\kappa_\Lambda(-I)=(-1)^{s+ar_q+cl_2}\).
\end{proposition}
\begin{proof}
By \citeby[Lemma~7.21(i)]{FeitMS}, paired \(1\)-hooks reduce the
nondegenerate symbol to rank \(1\) or to its cuspidal rank \(s^2\).
At rank \(1\), use Lemma~\ref{spind:equal-rank-one}; when \(c>0\),
use the \hyperlink{separate-staircase-source}{staircase source} in
Lemma~\ref{spind:separate-domino}, also for the two torus signs.
The latter construction supplies the cuspidal endpoints for \(s\ge2\)
and keeps the partition \(\lambda\).

For each upward hook, the Levi is \(L=\mathrm{GL}_2(q)\times O_R\),
with restrictions \(\det=\det_R\) and
\(\nu=(\eta_q\circ\det_{\mathrm{GL}_2})\nu_R\).
Tensor the residual parent with \(\Theta_{\rm pr}\) of
Lemma~\ref{spind:equal-principal}. The self-twists are \(1,\nu\),
with operator \(J\otimes H_R\); hence the restriction to
\(\ker\det\cap\ker\nu\) has two constituents of multiplicity one.
By \citeby[Proposition~7.22, Steps~1--3]{FeitMS}, the opposite flags
have coefficient \(1\), the same component stabilizers and central
commutators, and a permutation branching matrix \(\mathcal B_h\).
For \(I(2,2)\), the four \(A_1\)-labels are all \(1\) or all
\(\mathrm{St}\); use the graph-fixed flag at \(e_1+e_3\) from
\citeby[(7.43) and Proposition~7.47, Steps~1--2]{FeitMS}.
Taking the two matched constituents in their \(O(V)\)-orbit gives the
irreducible parent with norm operator \(H\).

Lemma~\ref{spind:odd-hc-permutation} carries the relations for
\(B,H\), including \(B^f\), through this multiplicity-one summand.
Each hook adds the factor \(g_\sigma\) from \(J\), and multiplies
the central scalar by \(\eta_q(-1)=(-1)^{r_q}\).
The initial norm exponent and central scalar are
\(1+j_\lambda,\;(-1)^{s+r_q+cl_2}\) at rank \(1\), and
\(s+j_\lambda,\;(-1)^{s+s^2r_q+cl_2}\) at cuspidal rank
\(s^2\), by the endpoint calculations and \citeby[(7.24)]{FeitMS}.
There are respectively \(a-1\) and \(a-s^2\) hooks.
Since \(s^2\equiv s\pmod2\), both give the exponent
\(a+j_\lambda\) and scalar \((-1)^{s+ar_q+cl_2}\), as required.
\end{proof}

If a similitude \(h_m\) has nonsquare multiplier \(m\), it acts by \(\nu\mapsto \nu\det\). Indeed, every reflection \(r_v\) contributes the factor \(\eta_q(m)\), and their determinants multiply to \(\det\). At rank \(1\), let \(\xi\) generate \(\F_q^\times\). Left multiplication by \(\operatorname{diag}(\xi,1)\) changes the additive class on \(W_\tau\) in the first factor by \(\xi\). Thus, the choices \((1,1)\) and \((\xi,1)\) give distinct \(O_4^+(q)\)-orbits. Under \(\mathcal B_h\), the image orbits are distinct. Put \(a'=\xi^{(1-r)/2}\) and \(L_{a'}X=\operatorname{diag}(a',a'^{-1})X\). Then, the conjugate field action is \(\operatorname{Int}(L_{a'})F_r\), since the ratio to \(\operatorname{diag}(\xi^{1-r},1)\) is central. In the field cover, \((L_{a'}F_r)^f=L_{(a')^{1+r+\cdots+r^{f-1}}}=-I_4\). Thus, the transported generator has \(f\)-th power scalar \(\kappa_\Lambda(-I)\).

\subsectionanchor{sec:orthogonal-symbol-quotients}
Let \(p\ne r\) be an odd prime. Put \(d=\operatorname{ord}_p(q)\), \(e=d/\gcd(d,2)\), \(t=(-1)^{d+1}\) and \(h_p=v_p(q^e-t)\). Thus, the block of rank \(e\) has torus order \(q^e-t\). Let \(m(a,\epsilon)\) count such blocks at rank \(a\) and sign \(\epsilon\). Then, \(m(a,\epsilon)=\lfloor a/e\rfloor\), with one fewer if \(a>0\), \(e\mid a\) and \(\epsilon\ne t^{a/e}\). Indeed, a residue of rank \(R>0\) has either sign. If \(R=0\), we have that its sign is \(+1\), so \(m(0,+1)=0\). By the orthogonal order formula \citebyparen{ExcCarter}, \(v_p(|\mathrm{SO}_{2a}^{\epsilon}(q)|)=m h_p+v_p(m!)\) for \(m=m(a,\epsilon)\). \(q^{2i}-1\) contributes \(h_p+v_p(i/e)\) when \(e\mid i\) for \(i<a\). Thus, the last contribution comes from \(q^a-\epsilon\) if \(e\mid a\) and \(\epsilon=t^{a/e}\).

\begin{lemma}[Two runner descriptions of the orthogonal degree]
\label{spind:equal-quotient-degree}\leavevmode\hypertarget{work-D265}{}
Let \(\Lambda\) be an ordered symbol of rank \(a\). Thus, packing the \(2e\) runners gives the core \(\Lambda_0\) of rank \(a_0\), with \(e\)-hooks for \(t=1\) and \(e\)-cohooks for \(t=-1\). Let \(u\) be the runner partition size and \(\eta_O\in\Irr(C_{2e}\wr\mathfrak S_u)\) its character. Then, \(a=a_0+eu\), and the unipotent degree \(u_\Lambda(1)\) satisfies
\(v_p(u_\Lambda(1))=(m-u)h_p+v_p(m!/u!)+v_p(\eta_O(1))\),
where \(m=m(a,\epsilon(\Lambda))=u+m(a_0,\epsilon(\Lambda_0))\).
If \(\Lambda\) is degenerate, the formula holds for \(u_\Lambda^+,u_\Lambda^-\).
\end{lemma}
\begin{proof}
Number the rows by \(0,1\). For \(0\le i<e\) and \(j\in\{0,1\}\), we let \(B_{ij}\) contain \(k\ge0\) if \(i+ek\) lies in row \(j\) for \(t=1\), and in row \(j+k\bmod2\) for \(t=-1\). If \(B=\{b_1>\cdots>b_l\}\), the partition has parts \(b_i-(l-i)\). A move \(k\mapsto k-1\) into a vacant place is an \(e\)-hook if \(t=1\) and an \(e\)-cohook if \(t=-1\). Thus, packing all \(B_{ij}\) takes \(u\) moves without changing their cardinalities, and \(a-a_0=eu\). If \(t=1\), each move leaves the defect of \(\Lambda\) fixed. If \(t=-1\) and \(\Lambda=(X,Y)\), each move changes \((|X|-|Y|)/2\) by \(1\) or \(-1\). For absolute defects \(2s,2s_0\), this gives \(s-s_0\equiv u\bmod2\). Hence, \(\epsilon(\Lambda)=t^u\epsilon(\Lambda_0)\), and the endpoint condition for \(m\) gives \(m(a,\epsilon(\Lambda))=u+m(a_0,\epsilon(\Lambda_0))\).

By \citeby[\S3.3]{SpinLMT}, at \(t=1\) the contributing factors have hook length \(eh\). If \(t=-1\), length \(eh\) gives a cohook for odd \(h\) and a hook for even \(h\). Thus, the pair lies on \(B_{ij}\) at distance \(h\), a hook length of its partition \(\lambda_{ij}\) by \textup{Lemma~\ref{lem:signed-hook}}. Hence, its valuation is \(h_p+v_p(h)\) by the valuation formula. Write \(H=\prod_{ij}\prod_{h\in\operatorname{Hook}(\lambda_{ij})}h\). The Specht hook formula gives degree \(|\lambda_{ij}|!/\prod_{h\in\operatorname{Hook}(\lambda_{ij})}h\) on \(\lambda_{ij}\). Thus, the Young subgroup index gives \(\eta_O(1)=u!/H\). Hence, the denominator has valuation \(u h_p+v_p(H)\). The other factors have valuation \(0\), including \(2\) at degenerate \(\Lambda\). Thus, subtracting from \(m h_p+v_p(m!)\) gives \(v_p(u_\Lambda(1))\). In particular, \(v_p(u_\Lambda(1))=0\) exactly when the core group has \(p'\)-order and \(p\nmid\eta_O(1)\).\qedhere
\end{proof}

A row exchange acts by \(B_{i0}\leftrightarrow B_{i1}\) for both choices of \(t\). If the packed rows agree, then \(|B_{i0}|=|B_{i1}|\) for every \(i\), since the two indicators at \(i+ek\) agree. Conversely, equal original \(B_{i0},B_{i1}\) give equal packed rows. With \(|B_{ij}|\) fixed, the beta-set formula gives \(B_{ij}\) from \(\lambda_{ij}\). Thus, for degenerate \(\Lambda_0\), the symbol \(\Lambda\) is degenerate exactly if \(\lambda_{i0}=\lambda_{i1}\) for all \(i\). Number the colours by \(i+ej\). Then, the twist trivial on \(\mathfrak S_u\) and equal to \(-1\) on each cyclic generator gives \(k\mapsto k+e\bmod2e\) on colours. Thus, for degenerate \(\Lambda_0\), fixed labels have \(\lambda_{i0}=\lambda_{i1}\) and give degenerate \(\Lambda\). If \(\Lambda_0=(X_0,Y_0)\) has \(X_0\ne Y_0\), recover \(\Lambda\) with that row order.

\begin{proposition}[The simultaneous orthogonal and partition cut]
\label{spind:equal-degree-domain}\leavevmode\hypertarget{work-D281-degree}{}
Suppose that \(p\mid|N|\). In separately rational type \(Q(a,c)\), the partition factor has sign \(\tau=\delta\), with \(\tau=1\) for the split form and \(\tau=-1\) for the unitary form. If \(e\) is odd and \(\tau=t\), put \(\rho=\operatorname{core}_e(\lambda)\), \(c_0=|\rho|\), \(c=c_0+ew\) and let \(\eta_A\) be the quotient character. Otherwise, put \(\rho=\lambda\), \(c_0=c\), \(w=0\) and \(\eta_A=1\). Take \(a_0,u,\eta_O\) from {\rm Lemma~\ref{spind:equal-quotient-degree}}, and let \(K=2u+w\) and \(R=2a_0+c_0\). \phantomsection\label{eq:spind-equal-cut}
Then, the degree is prime to \(p\) exactly when \(K>0\),
\(p\nmid\frac{K!}{u!^2 w!}\,\eta_O(1)^2\eta_A(1)\), and either \(R<e\) or \(R=e\) with \(\tau^{c_0}=-t\).
If the partition period is \(e\), we find \(R<e\).
\end{proposition}
\begin{proof}
Given \(\chi(1)\), the Jordan formula \citeby{ExcCarter} cancels the \(r'\)-orders in the numerators of \(u_\Lambda(1),u_\lambda(1)\). Since isogeny and component indices are \(2\)-powers, the numerator contributes \(v_p(|N|)\). For the orthogonal label \(\Lambda\), \textup{Lemma~\ref{spind:equal-quotient-degree}} gives denominator valuation \(u h_p+v_p(u!)-v_p(\eta_O(1))\).
Given \(\lambda\), put \(h=\operatorname{ord}_p(\tau q)\), so \(h=e\) if \(e\) is odd and \(\tau=t\), and \(h=2e\) otherwise. A hook of length \(hj\) has valuation \(h_p+v_p(j)\) since \(v_p((\tau q)^h-1)=h_p\). By \textup{Lemma~\ref{lem:signed-hook}}, the weight \(w'\), core size \(c'=c-hw'\), and quotient character \(\eta'\) give denominator valuation \(w'h_p+v_p(w'!)-v_p(\eta'(1))\). Thus, with ambient count \(m_*\), the valuation is
\((m_*-2u-w')h_p+v_p\!\left(\frac{m_*!}{u!^2 w'!}\right) +2v_p(\eta_O(1))+v_p(\eta'(1)).\)
If \(h=e\), the three factors give \(2u+w'\) blocks of rank \(e\) and sign \(t\). The orthogonal residual signs multiply to \(1\), and the partition contributes \(\tau^{c'}\). If \(h=2e\), each partition block has rank \(2e\) and sign \(\tau^{2e}=1=t^2\). Thus, the ambient count has \(m_*\ge2u+2w'\) if \(h=2e\) and \(m_*\ge2u+w'\) always. Hence, every valuation contribution is \(\ge0\). If \(h=2e\), a positive \(w'\) gives positive valuation. If \(w'=0\), the core is \(\lambda\) itself. Conversely, the stated bound on \(R\) gives \(c\le e<2e\), so \(w'=0\) in the period \(2e\) case.
In both surviving cases, \(m_*=K+m(R,\tau^{c_0})\). The cut for \(Q(a,c)\) holds on the residue exactly when \(m(R,\tau^{c_0})=0\). If \(h=e\) and \(R=e\), \(c_0\) is odd and \(\tau^{c_0}=t\), which contradicts the boundary condition. Thus, \(R<e\) if \(h=e\). Since \(p\) divides the ambient order, \(m_*=K>0\). Thus, the remaining valuation is \(v_p(K!/(u!^2 w!))+2v_p(\eta_O(1))+v_p(\eta_A(1))\).\qedhere
\end{proof}

\subsectionanchor{sec:orthogonal-equal-active}
In the \hyperref[eq:spind-equal-cut]{degree domain for \(Q(a,c)\)}, we put \(T=(C_{q^e-t})^K\), \(W_k=C_{2e}\wr\mathfrak S_k\) and \(O_A=T\rtimes W_K\) on the active space. If \(t=1\), we choose \(E\oplus E^\vee\) with \(E=\F_{q^e}\) and the trace pairing. The \(q\)-Frobenius on \(E\) and the swap of \(E,E^\vee\) centralize each other. Thus, their product \(R_i\) has order \(2e\) since \(e\) is odd. If \(t=-1\), take the signed \(e\)-cycle \(R_i\) in a common cyclic orientation.

Let \(\nu_A\) be the spinor norm on \(O_A\). On each torus coordinate \(T_i\), the restriction \(\nu_A|_{T_i}\) is quadratic. If \(t=1\), we have that the class \(\nu_A|_{E^\times}\) is given by \(N_{E/\F_q}\) in the hyperbolic model. If \(t=-1\), the covering torus has kernel \(\mu_2\). By Lang's theorem, we deduce that \(H^1(F,\widehat{\mathbf T}_i)=1\). Thus, the image of \(\widehat{\mathbf T}_i^F\) in \(T_i\) has index \(2\). Thus, \(\nu_A|_{T_i}\) is quadratic.
Given a block transposition \(s_{ij}\), we set \(\kappa=\nu_A(s_{ij})\). Its negative space \(\{(v,-v):v\in V_i\}\) has the form \(2Q\). Since \(\dim V_i=2e\), the determinant class of \(2Q\) is that of \(Q\). Thus, we find \(\kappa=\delta\) for split \(V_i\) with \(t=1\) and \(\kappa=-\delta^e\) for nonsplit \(V_i\) with \(t=-1\). If \(t=1\), the field permutation on \(E\) has determinant \((-1)^{e-1}=1\) in a normal basis \((b_i)_i\). The matrix \(C=(b_i^{q^j})_{j,i}\) has \(F_q(\det C)=\det C\) since the row cycle has sign \(+1\). Thus, the trace determinant \((\det C)^2\) is square in \(\F_q^\times\). The swap \(E\leftrightarrow E^\vee\) has norm \(\delta^e=\delta\). Hence, we find \(\nu_A(R_i)=\delta\) for \(t=1\). If \(t=-1\), we write \(d_R=\nu_A(R_i)\) for the chosen negative block.

\begin{lemma}[Two torus colours]
\label{spind:equal-two-colours}\leavevmode\hypertarget{work-D267}{}
If \(w=0\), we choose \(u\) trivial coordinates and \(u\) quadratic coordinates. With \(\alpha=\nu_A|_{W_u}\), its label pair is \(\eta_O,\eta_O\alpha\) on \(W_u\times W_u\). Then, the induced parent \(\Pi_A\) has a norm intertwiner \(J_A\) over \(K_0=\Q(\zeta_{2e})\) with \(J_A^2=\kappa^u I\) and
\(\Pi_A(-I)=\kappa^u I.\)
\(\Pi_A\) extends to \(b\) with \(b^f=v^{-1}\) by a scalar fixed by \(\mathcal H_p\).
\end{lemma}
\begin{proof}
Given the character \(\theta\) of \(T\), the inertia is \(I=T\rtimes(W_u\times W_u)\). Thus, extend \(\theta\) trivially on \(W_u\times W_u\) and tensor with \(\eta_O\boxtimes(\eta_O\alpha)\) to obtain \(\rho\). On the second \(W_u\), the matrices are those of \(\eta_O\) multiplied by \(\alpha\). In particular, \(\alpha\) on block permutations has value \(\kappa\) at a transposition. By \citeby{Clifford1937}, \(\Pi_A=\operatorname{Ind}_I^{O_A}\rho\) is irreducible. The labels on \(C_{2e}\) give a \(K_0\)-model with rational Specht matrices.

Let \(s_A\) exchange the two sets of \(u\) coordinates in order, and let \(F\) be the tensor flip. Thus, \(\theta^{s_A}=\theta\,\nu_A|_T\). On the complement the flip gives \(\alpha\) on both factors. Hence, for \(h\in I\), \(F\rho(s_A h s_A^{-1})=\nu_A(h)\rho(h)F\). In the induced model \(f(hx)=\rho(h)f(x)\), take \((J_Af)(x)=\nu_A(x)F f(s_Ax)\). Thus, by covariance, \(J_A\) acts on \(\Pi_A\). Right translation gives the twist by \(\nu_A\) and \(J_A^2=\nu_A(s_A)I=\kappa^u I\). Only quadratic colours contribute at \(-I\), each with value \((-1)^{(q^e-t)/2}=\kappa\), with \(e\) odd if \(t=1\). Thus, \(\Pi_A(-I)=\kappa^u I\).

If \(t=1\), we let \(v\) be the product of the field \(e\)-cycles \(c_i\). Each \(c_i\) has determinant \(1\), with hyperbolic lift \(\widetilde c_i\) over \(\F_r\). If \(t=-1\), we put \(v=\prod_{i=1}^{2u}R_i\). A Clifford lift of \(R_i\) is \((e_1+f_1)\widetilde c_i\) for a hyperbolic pair \(e_1,f_1\) and the lift \(\widetilde c_i\) of the \(e\)-cycle \(c_i\). Its parity is \(1\) and its norm is \((-1)^{e-1}\). Hence, the \(2u\) lifts give even parity and norm \(1\), with representatives over \(\F_r\). In the twisted form, take \(b^f=v^{-1}\). Since \(F_r\) fixes both colours and \(W_K\), begin with \(I\) on \(\Pi_A\) before the scalar for \(v^{-1}\).

Let \(z_O\) be the scalar on \(\eta_O\) of the product of the positive \(e\)-cycles if \(t=1\), or negative cycles \(R_i\) if \(t=-1\). This product is central in \(W_u\). Since \(v\) centralizes the coset representatives in \(W_K\), its scalar on \(\Pi_A\) is the product on \(W_u\times W_u\). Thus, \(\Pi_A(v)=z_v I\), where \(z_v=z_O^2\) for \(t=1\) and \(z_v=z_O^2d_R^u\) for \(t=-1\). Indeed, the second label includes \(\alpha\) on the cyclic element, which is \(1\) on odd-order cycles and \(d_R^u\) on the negative product.

Put \(D_r=\operatorname{ord}_p(r)\). Then, \(x\mapsto x^f\) on \(\mu_{D_r}\) has image of order \(D_r/\gcd(D_r,f)=d\). Since \(z_v\in\mu_e\) for \(t=1\) and \(z_v\in\mu_{2e}\) for \(t=-1\), choose \(\alpha_f\in\mu_{D_r}\) with \(\alpha_f^f=z_v^{-1}\). Thus, \(B_A=\alpha_f I\) represents the field generator, with \(B_AJ_A=J_AB_A\). Both \(D_r\) and \(2e\) divide \(p-1\), with \(2e\mid p-1\) for odd \(e=d\) since \(p\) is odd. Hence, \(\mathcal H_p\) fixes \(K_0\) and \(\alpha_f\).\qedhere
\end{proof}

\begin{lemma}[Three torus colours on the same normalizer]
\label{spind:equal-three-colours}\leavevmode\hypertarget{work-D269}{}
Suppose that \(w>0\), so \(e\) is odd and \(t=\delta\). Then, \(O_A\) has an irreducible parent \(\Pi_A\) of degree \(2^w\frac{K!}{u!^2w!}\eta_O(1)^2\eta_A(1)\), with norm involution \(J_A\) over \(K_0\). In the extension to \(b\), each \(\sigma\in\mathcal H_p\) has a semilinear operator \(T_\sigma\) with \(T_\sigma J_A=J_A T_\sigma\) and
\(T_\sigma B_A=B_A T_\sigma.\)
\end{lemma}
\begin{proof}
On a torus coordinate \(T_i\), let \(\psi\) have order \(4\). Give the sets of sizes \(u,u,w\) the colours \(1,\psi^2,\psi\), respectively. If \(t=1\), the generators of \(W_K\) have norm \(1\) by the calculation of \(\nu_A\) above. If \(t=-1\), we choose \(R_i\) with its first reflection of norm \(1\). The \(e\)-cycle has norm \(1\) for odd \(e\) and a transposition has norm \(-\delta^e=1\). Thus, \(\nu_A|_{W_K}=1\). Since \(R_i\) inverts \(\psi\), its stabilizing powers form \(\langle R_i^2\rangle\). Hence, the complement in the inertia \(I\) is \(W_u\times W_u\times(C_e\wr\mathfrak S_w)\). Extend \(\theta\) trivially on the complement of \(I\) and tensor with \(\eta_O\boxtimes\eta_O\boxtimes\eta_A\). By \citeby{Clifford1937}, the induction \(\Pi_A\) is irreducible, with index \([O_A:I]=2^wK!/(u!^2w!)\). If \(u=0\), the first two factors have degree \(1\).

Let \(s_A\) swap the two sets of size \(u\) and invert each of the \(w\) remaining coordinates. Thus, \(s_A\) normalizes \(I\) and acts by \(\theta\mapsto \theta\,\nu_A|_T\). The tensor flip \(F\) exchanges the two \(\eta_O\)-factors, and \(s_A\) centralizes \(C_e\wr\mathfrak S_w\). By \textup{Lemma~\ref{spind:equal-two-colours}}, \((J_A f)(x)=\nu_A(x)Ff(s_Ax)\), with \(J_A^2=I\) since \(\nu_A(s_A)=1\). Since the representatives and \(s_Ax\) lie in \(W_K\), the entries of \(J_A\) lie in \(K_0\).

With \(j=\prod_{i=1}^{K}R_i^e\), we put \(S=\Pi_A(j)\). Then, \(j\) centralizes \(W_K\) and inverts \(T\). Thus, \(S\) is over \(K_0\) and \(S^2=I\). Since \(\nu_A(j)=1\), \(SJ_A=J_AS\). Write \(\sigma(i)=(-1)^{a_\sigma}i\) with \(i=\sqrt{-1}\), and set \(a_r=(r-1)/2\bmod2\). On each torus weight, coefficient conjugation \(C_\sigma\) inverts the values precisely when \(a_\sigma=1\) on \(\psi\). The matrices on \(W_K\) are fixed by \(\sigma\). Thus, \(T_\sigma=S^{a_\sigma}C_\sigma\) centralizes \(\Pi_A\) semilinearly, and \(B_0=S^{a_r}\) implements the \(r\)-power map. Conjugation by \(j\) inverts every \(T_i\) and fixes all permutations in \(W_K\), including permutations of the \(w\) quartic positions. Hence, \(T_\sigma,B_0\) give the stated actions on \(\Pi_A\), with \(T_\sigma J_A=J_A T_\sigma\) and \(B_0J_A=J_AB_0\).

If \(t=1\), then \(q\equiv1\bmod4\) and \(fa_r\equiv0\bmod2\). Let \(z_O,z_A\) be the diagonal cycle scalars on \(\eta_O,\eta_A\). By \textup{Lemma~\ref{spind:equal-two-colours}}, \(\Pi_A(v)=z_O^2z_A I\). Thus, take \(B_A=\alpha_f B_0\), with \(\alpha_f\in\mu_{D_r}\) and \(\alpha_f^f=(z_O^2z_A)^{-1}\). Since \(B_0^f=I\), this gives \(B_A^f=\Pi_A(v^{-1})\).
If \(t=-1\), then \(q\equiv-1\bmod4\), so \(r\equiv-1\bmod4\) and \(f\) is odd. Put \(v=\prod_iR_i\), with \(z_O\) the diagonal \(R_i\)-scalar and \(z_A\) the diagonal \(R_i^2\)-scalar on the quotient modules. Then, \(vj^{-1}=\prod_iR_i^{1-e}\) fixes \(\theta\) and centralizes \(W_K\). Its scalar is \(\gamma=z_O^{2(1-e)}z_A^{(1-e)/2}=z_O^2z_A^{(1-e)/2}\in\mu_e\). Hence, \(\Pi_A(v)=\gamma S\). In \(\mu_{D_r}\), we choose \(\alpha_f\) with \(\alpha_f^f=\gamma^{-1}\), so \(B_A=\alpha_f S\) has \(B_A^f=\Pi_A(v^{-1})\) since \(f\) is odd. Both roots \(\alpha_f\) exist and are fixed by \(\mathcal H_p\) by \textup{Lemma~\ref{spind:equal-two-colours}}. Thus, \(T_\sigma B_A=B_A T_\sigma\).
For the negative field form, put \(b'=jb\) and \(v'=vj^{-f}\). Then, \((b')^f=(v')^{-1}\). Since \(e,f\) are odd, the lift of \(R_i^{1-ef}\) has parity \(0\) and norm \(1\). Thus, the lift in \(\operatorname{Spin}(V)\) is fixed by the adjusted \(F_r\). The central sign \(z_0\) acts trivially. On \(\Pi_A\), the operators at \(b',v'\) are \(SB_A=\alpha_f I\) and \(\gamma I\), so \((b')^f=(v')^{-1}\) also holds for odd \(K\).\qedhere
\end{proof}

\subsectionanchor{sec:orthogonal-equal-comparison}
\begin{theorem}[Equal symbols with nondegenerate hook or cohook core]
\label{spind:equal-comparison}\leavevmode\hypertarget{work-D281}{}
With \(N=\operatorname{Spin}_{2n}^\epsilon(q)\) and \(q=r^f\) odd, we let \(p\ne r\) be an odd prime dividing \(|N|\). Suppose that \(Q(a,c)\) is separately rational, with \(n=2a+c\ge5\), \(c\ge1\) and labels \((\Lambda,\Lambda,\lambda)\). Take the core \(\Lambda_0=(X_0,Y_0)\) of {\rm Lemma~\ref{spind:equal-quotient-degree}} with \(X_0\ne Y_0\). Then, in the {\rm \hyperref[eq:spind-equal-cut]{degree domain for \(Q(a,c)\)}}, the packet has the central \(\mathcal H_p\)-comparison of {\rm Definition~\ref{def:inductive}} at \(N_N(Q_0)\) for each natural overgroup \(\mathcal A\). The toral base \(Q_0\) is characteristic in \(P_p\). Both twists \(\nu,\nu\det\) occur. The core \(\Lambda_0\) and quotient \(\eta_O\) allow independent defects at \(\Lambda,\Lambda_0\), including defect \(0\).
\end{theorem}
\begin{proof}
Take the orientation of \(\nu\). Since \(\Lambda_0\) has unequal rows, its rank is \(a_0\ge1\) and \(\Lambda=(X,Y)\) has \(X\ne Y\) by \textup{Lemma~\ref{spind:equal-quotient-degree}}. Thus, the parents for \((\Lambda,\Lambda,\lambda)\) and \((\Lambda_0,\Lambda_0,\rho)\) come from \textup{Proposition~\ref{spind:equal-global}}, with \(\Theta_0\) on \(O_R\). If \(c_0=0\), take the \(I(a_0,a_0)\) parent with \(\rho=\varnothing\) and \(j_\rho=0\). If \(c_0=0\) and \(a_0=1\), we choose \(\Theta_0\) from \textup{Lemma~\ref{spind:equal-rank-one}}. If \(s_0^2\ge4\), take the cuspidal source of \(I(s_0^2,s_0^2)\) and its ordinary paired hooks.

The \(K>0\) active blocks have distinct signed \(Q_0\)-weights,
and \(V_R=V^{Q_0}\). Every isometry normalizing \(\pi(Q_0)\)
therefore preserves \(V_A,V_R\). Conversely, rotations and signed
permutations on \(V_A\), together with \(O_R\), normalize these weights.
Thus \(N_{O(V)}(\pi(Q_0))=O_A\times O_R\), with \(O_A\)
as in Section~\ref{sec:orthogonal-equal-active}.
The spin image is
\(\overline M=\ker(\det_A\det_R)\cap\ker(\nu_A\nu_R)\).
A torus rotation of norm \(-1\) and a signed reflection give
all four determinant--norm cosets.
The inverse image of \(\pi(Q_0)\) has central kernel
\(\langle z_0\rangle\) of order \(2\), so \(Q_0\) is its unique
Sylow \(p\)-subgroup. Hence
\(\overline M=\pi(N_N(Q_0))\).
Since \(Q_0\) is characteristic in \(P_p\in\Syl_p(N)\),
\(N_N(P_p)\le N_N(Q_0)\).
If \(w=0\), choose \(\Pi_A\) from \textup{Lemma~\ref{spind:equal-two-colours}}. If \(w>0\), we choose \(\Pi_A\) from \textup{Lemma~\ref{spind:equal-three-colours}}. Then, \(\Pi=\Pi_A\otimes\Theta_0\) is irreducible, with only \(1,\nu_A\nu_R\) fixing it in \(\langle\det_A\det_R,\nu_A\nu_R\rangle\). Indeed, a twist must fix \(\Pi_A,\Theta_0\) separately, and \(\Theta_0\) has group \(\langle\nu_R\rangle\). By \citeby{Clifford1937}, \(\langle\Pi|_{\overline M},\Pi|_{\overline M}\rangle=2\), with both constituents of multiplicity \(1\). An element of norm \(-1\) exchanges the eigenspaces of \(J\). Thus, each has finite inertia \(\ker(\nu_A\nu_R)\). The field matrix \(B_A\otimes B_R\) acts on \(\ker(J\mp I)\) since it centralizes \(J\).

First, suppose that \(w=0\), and take \(\zeta^2=\kappa^u\). For the residual involution \(H_0\), put \(J=(J_A\otimes H_0)/\zeta\). Since \(\rho=\lambda\), its residual ratio is \(g_\sigma^{a_0+j_\lambda}\), with extra factor \(\sigma(\zeta)/\zeta\). If \(t=1\), \(q\) has odd order modulo \(p\). Thus, \(\mathcal H_p\) fixes \(\sqrt q\) by \citeby[Lemma~2.3(d)]{RSST}. Since \(\gamma_q^2=\delta q\), the ratio on \(\sqrt\delta=\gamma_q/\sqrt q\) is \(g_\sigma\). Thus, \(\sigma(\zeta)/\zeta=g_\sigma^u=g_\sigma^{eu}\). If \(t=-1\) and \(e\) is odd, \(-q\) has odd order modulo \(p\). Hence, \(\mathcal H_p\) fixes \(\sqrt{-q}\) by \citeby[Lemma~2.3(d)]{RSST}, and the ratio on \(\sqrt{-\delta}=\gamma_q/\sqrt{-q}\) is \(g_\sigma\). If \(t=-1\) and \(e\) is even, \(4\mid p-1\) and \(\sqrt\kappa=i\) is fixed, while \(g_\sigma^e=1\). Therefore, \(\sigma(\zeta)/\zeta=g_\sigma^{eu}\) in each case and \(T_\sigma J=g_\sigma^{a+j_\lambda}JT_\sigma\), as for the global extension.

If \(t=1\), the absolute half-defects have \(s=s_0\). If \(t=-1\), by \textup{Lemma~\ref{spind:equal-quotient-degree}}, \(s-s_0\equiv u\bmod2\), so the cuspidal ranks \(s^2,s_0^2\) may differ. At \(-I\), \textup{Proposition~\ref{spind:equal-global}} gives ratio \((-1)^{s-s_0+eu r_q}\). It equals \(\delta^u\) for \(t=1\) and \((-\delta^e)^u\) for \(t=-1\). Thus, the active quadratic coordinates give \(\kappa^u\).
Suppose that \(w>0\). Then, \(t=\delta\) and \(e\) is odd. The preceding computation gives \(g_\sigma=1\) by \(\gamma_q^2=q\) if \(t=1\) and \(\gamma_q^2=-q\) if \(t=-1\). Hence, both \(g_\sigma^{j_\lambda}\) and \(g_\sigma^{j_\rho}\) are \(1\). Take \(J=J_A\otimes H_0\), so \(J^2=I\). By \textup{Lemma~\ref{spind:equal-three-colours}}, \(T_\sigma,B_A\) centralize \(J_A\). Since \(4\mid q^e-t\), the quadratic colours have scalar \(1\) at \(-I\). The quartic colours have scalar \((-1)^{w(q^e-t)/4}=(-1)^{(c-c_0)l_2}\), since \(q^e\equiv q\bmod8\) and \((q-t)/4\equiv l_2\bmod2\). The orthogonal scalar ratio is \(1\), by \(s=s_0,\delta=1\) if \(t=1\), and \(s-s_0\equiv u\bmod2\), odd \(e\) and \(\delta=-1\) if \(t=-1\). Thus, the central scalars agree at \(-I\) and \(z_0\).

Given \(\sigma\in\mathcal H_p\), choose \(d_\sigma\) in an active torus of norm \(g_\sigma^{a+j_\lambda}\), possible since \(K>0\) and \(\nu_A\) is quadratic there. Then, \(\det(d_\sigma)=1\). On the local extension, \(\sigma,d_\sigma\) both act by \(\ker(J-\varepsilon I)\mapsto \ker(J-\varepsilon g_\sigma^{a+j_\lambda}I)\). Since \(T_\sigma\) centralizes the field operator, \(\widehat\psi^\sigma=\widehat\psi^{\,d_\sigma}\) holds on \(\ker(\nu_A\nu_R)\langle b\rangle\). The global operator \(H\) gives \(\widehat\chi^\sigma=\widehat\chi^{\,d_\sigma}\) with ratio \(g_\sigma^{a+j_\lambda}\). Thus, \(\alpha_N=\alpha_M=1\) and \(m_N=m_M=1\) on these ordinary covers.

Only even \(f\) requires a change of the \(\F_r\)-form,
since odd extensions preserve square classes.
On a residual staircase source take a singleton reflection
\(g=u_i\) from Lemma~\ref{spind:separate-domino};
on a pure partition source take the plane reflection \(g=r_j\)
from Lemma~\ref{spind:separate-pure-norm}.
At rank \(1\), use \(gX=\operatorname{adj}(X)\) from
Lemma~\ref{spind:equal-rank-one}.
Extend \(g\) by the identity on the added hyperbolic spaces.
These source models give \(g\) over \(\F_r\), with
\(g^2=1\), \(\det(g)=-1\) and \(\nu(g)=1\).
It is supported on the residue and commutes with the active twist \(v\).
Consequently, if \(A_\phi,A_g\) are its field and reflection matrices,
\((A_\phi A_g)^f=A_\phi^f\); both \(J\)-eigenspaces are preserved
because \(\nu(g)=1\).

Choose the field lift \(b\) from
Lemmas~\ref{spind:equal-two-colours} and~\ref{spind:equal-three-colours},
using \(b'\) when \(t=-1,w>0\).
The spin lift of \(v\) is fixed by the adjusted \(F_r\).
As in Lemma~\ref{spind:odd-pin-cover}, Lang's theorem gives
\(x^{-1}F_q(x)=v\). Since \(F_r(v)=v\),
\(F_q(xF_r(x)^{-1})=xF_r(x)^{-1}\).
Thus the change of field model is inner on \(N\);
the ambiguity \(z_0\) acts trivially.
This preserves the actual power of \(b\), or of \(b'\).
The finite inertia is \(\ker\nu\). If \(h_m\) has nonsquare multiplier \(m\), its conjugate inertia is \(\ker(\nu\det)\). Thus, \(h_m\) gives a different orientation under every \(\sigma\). If \(m=a^2\), the isometry \(a^{-1}h_m\) is unique up to \(-I\). On the common cover, \(\widehat\chi,\widehat\psi\) have equal scalars at \(-I,z_0\). Since \(Q_0\) is characteristic in \(P_p\), Sylow conjugacy gives representatives in \(N_N(Q_0)\) for each returning coset \(\bar g\). Thus, restriction to these stabilizers yields \(\succeq_c\). The cores on \(O_R\) and quotients on \(O_A\) give \(\Lambda,\lambda\) and the rational class \(s_M\) by \textup{Proposition~\ref{spind:natural-fourth-parent}} and \textup{Lemma~\ref{spind:equal-quotient-degree}}.
Finally, \(\operatorname{Int}(h_m)\) transports both sides for nonsquare \(m\). At rank \(1\), the first Weil factor \(W_\tau\) changes additive class under \(h_m\), as after \textup{Proposition~\ref{spind:equal-global}}. Thus, \(\nu^{h_m}=\nu\det\). If the transported \(b\) changes by central scalar \(c'\), both models acquire \(c'\). Thus, \(m_N,m_M\) acquire \(\sigma(c')/c'\). Thus, the transported stabilizers give \(\succeq_c\).\qedhere
\end{proof}


\subsectionanchor{sec:orthogonal-equal-degenerate}
Let \(\varepsilon\) be the character of \(W_u\) with value \(-1\) on its cyclic generators and \(1\) on \(\mathfrak S_u\). The block transposition \(s_{ij}\) exchanges even-dimensional spaces, so \(\det_A(s_{ij})=1\). If \(t=1\), the generator \(R_i\) swaps \(E,E^\vee\) of odd dimension, so \(\det_A(R_i)=-1\). If \(t=-1\), \(\det_A(R_i)=-1\) from the reflection in \(R_i\). Thus, we find \(\det_A|_{W_u}=\varepsilon\). On \(C_e\wr\mathfrak S_w\), we have that the generators are \(R_i^2,s_{ij}\), so \(\det_A\) is trivial.

\begin{lemma}[Active determinant and norm operators]
\label{spind:equal-active-det}\leavevmode\hypertarget{work-D284}{}
Let \(\Pi_A\) be the parent of {\rm Lemmas~\ref{spind:equal-two-colours}--\ref{spind:equal-three-colours}}. Then, \(\Pi_A\det_A=\Pi_A\) exactly when \(\eta_O\varepsilon=\eta_O\). In this case, its determinant involution \(D_A\) is over \(K_0\) and satisfies \(D_AJ_A=(-1)^w J_AD_A\). If \(w>0\), the positive or unadjusted negative generator \(b\) has \(D_AB_A=(-1)^{wa_r}B_AD_A\), and
\(D_AT_\sigma=(-1)^{wa_\sigma}T_\sigma D_A.\)
If \(w=0\), both signs are \(1\).
\end{lemma}
\begin{proof}
The twist by \(\det_A\) fixes the torus weight \(\theta\) and multiplies the two \(W_u\)-labels by \(\varepsilon\). By \citeby{Clifford1937}, \(\Pi_A\det_A=\Pi_A\) if both labels are fixed. If \(w=0\), they are \(\eta_O,\eta_O\alpha\), while for \(w>0\) they are \(\eta_O,\eta_O\). Hence, the condition is \(\eta_O\varepsilon=\eta_O\).
If \(\eta_O\varepsilon=\eta_O\), the paired partitions satisfy \(\lambda_i=\lambda_{i+e}\) by \textup{Lemma~\ref{spind:equal-quotient-degree}}. Let \(w_0\) exchange their ordered coordinates, and \(F_0\) their Specht factors. Thus, \((Lf)(x)=\varepsilon(x)F_0 f(w_0x)\) implements \(\varepsilon\) on \(\eta_O\), since \(w_0\) acts on weights by \(\theta_i\mapsto\theta_i\varepsilon\). \(w_0^2=1\) and \(\varepsilon(w_0)=1\) give \(L^2=I\). The entries of \(L\) lie in \(K_0\), and that matrix also acts on \(\eta_O\alpha\) since \(\alpha\) is scalar. On \(\Pi_A\), put \((D_A f)(x)=\det_A(x)(L\otimes L\otimes1)f(x)\), with \(L\otimes L\) if \(w=0\). Since \(L\otimes L\) centralizes the flip in \(J_A\), the two composites at \(x\) differ by \(\det_A(s_A)=(-1)^w\). Indeed, \(s_A\) acts on each quartic \(T_i\) by inversion. If \(w>0\), the inversion \(j\) of all coordinates has \(\det_A(j)=(-1)^{2u+w}=(-1)^w\), so \(D_AS=(-1)^wSD_A\). Since \(C_\sigma\) fixes \(D_A\), the factors \(S^{a_r}\) and \(S^{a_\sigma}C_\sigma\) give the signs with \(B_A,T_\sigma\). If \(b'=jb\), its scalar matrix \(SB_A=\alpha_f I\) centralizes \(D_A\).\qedhere
\end{proof}

\begin{lemma}[The paired-box source]
\label{spind:equal-four-source}\leavevmode\hypertarget{work-D287}{}
The \(\mathrm{GL}_4(q)\)-module \(\tau\) induced from the two plane labels \((\eta_q\circ\det,1)\) is irreducible, with scalar \(1\) at \(aI_4\). Its rational norm involution \(J_4\) satisfies \(B_4J_4=J_4B_4\) for field operator \(B_4\).
\end{lemma}
\begin{proof}
For full-rank matrices \(A\in\mathrm M_{4,2}(\F_q)\), we choose functions with \(F(AM)=\eta_q(\det M)F(A)\). Then, \(R(g)F(A)=F(g^{-1}A)\) gives the induction on frames \([A]\) with rational matrices. If \(E,F'\) are distinct planes, we write \(E=\ell\oplus E_0\) with \(E\cap F'\le E_0\). Scaling \(\ell\) by a nonsquare while fixing \(E_0,F'\) and a complement to \(E+F'\) gives \(g\) in the common stabilizer with \(\eta_q(\det(g|_E))=-1\) and \(\eta_q(\det(g|_{F'}))=1\). Hence, only \(E=F'\) contributes. By \citeby[Lemma~5.2 and Problem~5.6]{IsaacsCT}, \(\dim\operatorname{End}_{\mathrm{GL}_4(q)}(\tau)=1\). \(aI_4\) acts by \(\eta_q(a^2)=1\).

Choose one frame \(B\) for each plane \([B]\), and put \((A_4F)(A)=\sum_{[B]}\eta_q(\det[A\ B])F(B)\). If the frame is changed by \(M\), the two factors have product multiplier \(\eta_q(\det M)^2=1\). Substitution \(B=gC\) gives \(A_4R(g)=\eta_q(\det g)R(g)A_4\). Since \(\tau\) is irreducible, \(A_4^2\) is scalar. Its diagonal at \([A]\) counts complementary planes. There are \(q^4\), given by graphs of linear maps \(\F_q^2\to\F_q^2\). Swapping the column blocks in \([A\ B]\) has sign \(+1\), so every complementary plane contributes \(1\). Thus, \(J_4=A_4/q^2\) is rational with \(J_4^2=I\). The action \(B_4F(A)=F(F_r^{-1}A)\) fixes the kernel \(\eta_q(\det[A\ B])\) under simultaneous Frobenius. Hence, \(B_4J_4=J_4B_4\).\qedhere
\end{proof}

\begin{proposition}[Both quotient twists on a degenerate parent]
\label{spind:equal-residual-det}\leavevmode\hypertarget{work-D290}{}
If \(s\) is separately rational, take \((\Lambda,\Lambda,\lambda)\), where \(\Lambda\) is degenerate and \(\lambda\vdash c\). On \(V_\pm\), take both characters \(D_\Lambda^+,D_\Lambda^-\). Then, the orthogonal parent \(\Theta\) has operators \(D,J\) for \(\det,\nu\) satisfying
\(D^2=J^2=I,\quad DJ=(-1)^cJD,\quad BJ=JB\).
\(T_\sigma D=(-1)^{c a_\sigma}DT_\sigma,\quad
T_\sigma J=g_\sigma^{j_\lambda}JT_\sigma,\quad BD=(-1)^\beta DB\).
In the split \(\F_r\)-form, \(\beta=c a_r\bmod2\). Otherwise, \(\beta=0\). At \(-I\), we obtain scalar \((-1)^{c l_2}\). These relations include rank \(c>0\) with pure partition. If \(\dim V=0\), its character is \(1\).
\end{proposition}
\begin{proof}
First, take orthogonal rank \(0\) with \(c>0\). By \textup{Lemma~\ref{spind:separate-pure-norm}}, the parent \(\Theta\) is induced from one of \(\chi^+,\chi^-\) on \(\mathrm{SO}\), exchanged by an isometry of determinant \(-1\). Let \(D\) have signs \(+1,-1\) on the two cosets. The eigenvalues \(i,-i\) of the dual point \(s\) each have multiplicity \(c\), so the eigenspace exchange \(j_c\) has determinant \((-1)^c\). Thus, the norm twist acts by \(s\mapsto -s\) and swaps the two \(\mathrm{SO}\)-classes if \(c\) is odd and fixes each if \(c\) is even. Hence, \(DJ=(-1)^cJD\). A coefficient action inverts \(i\) exactly for \(a_\sigma=1\) and fixes \(\lambda\), giving \(T_\sigma D=(-1)^{ca_\sigma}DT_\sigma\). By \textup{Lemma~\ref{spind:separate-pure-norm}}, \(J\) has ratio \(g_\sigma^{j_\lambda}\) and the scalar at \(-I\) is \((-1)^{c l_2}\). If the planes are split, \(r\)-power on the weights gives \(BD=(-1)^{ca_r}DB\). If \(T_i\) is nonsplit, its exponent is \(-r\equiv1\bmod4\), so \(BD=DB\).

Let \(O=O(V)\) and take the natural dual point \(s\) with centralizer \(C=O(V_+)\times O(V_-)\times C_0\), where \(C_0\) carries \(\lambda\), on the positive-dimensional factors. Let \(\xi\vdash h\) give the degenerate symbol on \(V_\pm\). Then, its character \(U_\xi\) on \(O(V_\pm)\) has special restriction \(D_\xi^++D_\xi^-\), and the graph exchanges \(D_\xi^+,D_\xi^-\). By \citeby[proof of Corollary~4.13]{SpinPan}, \(U_\xi\) is uniform, in the span of \(R_T\) from rational maximal tori \(T\). \(u_\lambda\) is uniform. Thus, by \citeby[\S6.1, (6.1) and (6.9)]{SpinPan}, \(\Theta\in\Irr(O)\) is the unique uniform character for \(u=U_\xi\otimes U_\xi\otimes u_\lambda\) over \(s\). If \(h=0\), it equals \(\Phi_\lambda^{\rm pure}\).

For a box \(\xi\mapsto\xi'\), choose singular planes in \(V_+,V_-\) with sum \(E\), \(\dim E=4\). Put \(L=\mathrm{GL}(E)\times O(E^\perp/E)\), and take \(V_L\) of character \(\tau\otimes\Theta_R\), where \(\tau\) is from Lemma~\ref{spind:equal-four-source} and \(\Theta_R\) has labels \((\xi',\xi',\lambda)\). The two eigenvalues on \(E\) each have multiplicity \(2\); hence the unipotent label \(u_L\) on \(C_L(s)\) is trivial on both \(\mathrm{GL}_2\)-factors. All these characters are uniform. Transitivity in their expansions \cite[\S6.1, (6.1), (6.9)]{SpinPan} gives
\(\langle\Theta,R_L^O(\tau\otimes\Theta_R)\rangle_O=\langle u,R_{C_L(s)}^Cu_L\rangle_C\).
The split-rank signs cancel between the two sides. For a disconnected factor use \(R_T^{C_1}=\operatorname{Ind}_{C_1^\circ}^{C_1}R_T^{C_1^\circ}\), as in \cite[(3.4)]{SpinPan}; thus the equality also covers a maximal plane.

The coefficient on \(C_0\) is \(1\). On either orthogonal factor, the principal-series coefficient is the restriction coefficient of the bipartition \((\xi,\xi)\) from \(W(B_{2h})\) to \(\mathfrak S_2\times W(B_{2h-2})\), by the Howlett--Lehrer comparison \cite[Theorem~3.2.7]{GeckMalle} and Clifford induction from \(\mathrm{SO}\). To obtain \((\xi',\xi')\), one box must be removed from each colour. Each removal has coefficient \(1\); on the two removed coordinates the module is \(\operatorname{Ind}_{\mathfrak S_1^2}^{\mathfrak S_2}1=1+\operatorname{sgn}\). Thus the trivial \(\mathfrak S_2\)-label has coefficient \(1\). This includes \(h=1\), with \(W(B_0)=1\), and their product is \(1\).
If \(c=0\), the last Levi is \(\mathrm{GL}_4(q)\). Its cocharacter \((e_1\pm e_2)+(e_3\pm e_4)\) has one \(\mathrm{St}\)-label per \(A_1\)-pair, by \cite[(7.43), Proposition~7.47, Steps~1--2]{FeitMS}. The two plane families \(\mathcal F_\pm\) have sign products \(\pm1\).

Thus, \(\Theta\) has multiplicity \(1\) in \(R_L^OV_L\). On each torus \(T\), \(\det|_T=1\) and \(\nu|_T\) corresponds to \(-I\) by \citeby[\S8.2]{SpinPan}. Hence, \(\nu\) acts by \(s\mapsto -s\), acts by \(V_+\leftrightarrow V_-\) and inverts \(i,-i\) with \(\lambda\) fixed. If the quartic space \(V_{\rm q}\) is split, an isometry exchanges \(E_+,E_-\). If it is nonsplit, the map \(x\mapsto x^q\) in an orthogonal Hermitian basis inverts \(i\) and fixes the form \(Q\). Thus, the uniform character correspondence gives \(\Theta\nu=\Theta\). \(U_\xi,u_\lambda\) have rational Weyl coefficients. \(s^{2j+1}\) fix the sign labels and give \(i\mapsto\pm i\). Hence, \(\Theta^\sigma=\Theta\) and \(\Theta^\phi=\Theta\) for the marked actions. Thus, on \(R_L^OV_L\), the operators stabilize the \(\Theta\)-summand.

On \(L\), the characters \(\det,\nu\) restrict to \(\det_R,(\eta_q\circ\det_{\mathrm{GL}_4})\nu_R\). Thus, take \(1\otimes D_R,J_4\otimes J_R\). Given a quotient twist \(\zeta\) with operator \(A_L\), the induced operator is \(f(x)\mapsto\zeta(x)A_L f(x)\). Squares and commutators are those of \(A_L\). Since \(J_4\) is rational with \(J_4B_4=B_4J_4\) by \textup{Lemma~\ref{spind:equal-four-source}}, and \(\tau(-I_4)=\tau(1)\), the relations on \(\Theta_R\) give those on \(\Theta\) at \(\xi\mapsto\xi'\). If \(\dim V_R=0\), take its identity operator. Then, \(D\) acts by \(f(x)\mapsto\det(x)f(x)\) on the cosets of \(\mathrm{SO}(V)\), distinguishing the two plane families \(\mathcal F_\pm\).

Finally, for \(h>0\), the quotient \(O/\Omega\) has characters \(1,\det,\nu,\det\nu\). By \citeby{Clifford1937}, the endomorphism algebra of \(\Theta|_\Omega\) has basis \(1,D,J,DJ\), of dimension \(4\). If \(c\) is even, the algebra is \(\mathbb C^4\) with four constituents of multiplicity \(1\). If \(c\) is odd, it is \(\mathrm M_2(\mathbb C)\) and one constituent has multiplicity \(2\). Inflation along \(\operatorname{Spin}(V)\to\Omega\) has the same projected \(s\), and the sign branching selects \(D_\xi^+,D_\xi^-\). Thus, \(B,J\) act on the multiplicity space for \(\Theta|_\Omega\).\qedhere
\end{proof}

\begin{corollary}[Nondegenerate original symbols with arbitrary core]
\label{spind:equal-all-nondegenerate}\leavevmode\hypertarget{work-D291}{}
For equal nondegenerate symbols \(\Lambda\), the comparison of {\rm Theorem~\ref{spind:equal-comparison}} holds for \(Q(a,c)\) in the {\rm \hyperref[eq:spind-equal-cut]{degree domain}} for every \(\Lambda_0\).
\end{corollary}
\begin{proof}
Suppose that \(\Lambda_0\) is degenerate. Since \(\Lambda\) is nondegenerate, \textup{Lemma~\ref{spind:equal-quotient-degree}} gives \(\eta_O\ne\eta_O\varepsilon\). By \textup{Lemma~\ref{spind:equal-active-det}}, \(\Pi_A\det_A\ne\Pi_A\). Since \(\Pi_A\nu_A=\Pi_A\), the twist \(\det_A\nu_A\) also moves \(\Pi_A\). Thus, on the product \(\Pi_A\otimes\Theta_R\), only \(1,\nu_A\nu_R\) are self-twists, also when \(\Theta_R\) has all four. If \(V_R=0\), we set \(\Theta_R=1\). By \citeby{Clifford1937}, restriction to \(\overline M=\ker(\det_A\det_R)\cap\ker(\nu_A\nu_R)\) gives two constituents of multiplicity \(1\).

The core has \(s_0=0\) and even \(a_0\). If \(a_0=0<c_0\), \textup{Lemma~\ref{spind:separate-pure-norm}} gives the field extension at \(\rho\), with norm exponent \(j_\rho\) and volume scalar \((-1)^{c_0 l_2}\). If \(V_R=0\), both signs are \(1\). If \(a_0>0\), \textup{Proposition~\ref{spind:equal-residual-det}} gives those scalars since \(a_0+j_\rho\equiv j_\rho\bmod2\). Thus, on \(\ker\nu\), \textup{Theorem~\ref{spind:equal-comparison}} gives ratio \(g_\sigma^{a+j_\lambda}\) with the same square normalization for \(J\). The field correction \(g\) has \(\nu(g)=1\), so it centralizes the residual operator \(J_R\) also for equal rows of \(\Lambda_0\).

The two orientations have inertias \(\ker\nu,\ker(\nu\det)\), also if \(V_R=0\). Since \(O/\Omega\) is abelian and \(\ker\nu\ne\ker(\nu\det)\), the orbits \(\mathcal O_1,\mathcal O_2\) differ. Finally, order \((\eta_O,\eta_O\varepsilon)\) at \(\Lambda_0\). Changing their order twists \(\Pi_A\) by \(\det_A\), while \(\Theta_R\det_R=\Theta_R\) if \(V_R\ne0\). Thus, we have \((\det_A\det_R)|_{\overline M}=1\). The order names the eigenspaces of \(J\), and \(\mathcal H_p\) fixes their labels since it fixes \(K_0\).\qedhere
\end{proof}

\subsectionanchor{sec:orthogonal-equal-similitudes}
If \(\Lambda\) is degenerate, by \textup{Proposition~\ref{spind:equal-residual-det}}, we obtain \(D,J\) on the global parent. By \textup{Lemma~\ref{spind:equal-quotient-degree}}, \(\eta_O\varepsilon=\eta_O\) and \(2\mid u\) by paired partitions. Put \(D=D_A\otimes D_R\) and \(J=J_A\otimes J_R\) locally with \(D^2=J^2=I\), with \(D=D_A,\ J=J_A\) if \(V_R=0\). Thus, \(DJ=(-1)^{w+c_0}JD=(-1)^cJD\), since \(e\) is odd when \(w>0\). The coefficient sign on \(D\) is \((-1)^{(w+c_0)a_\sigma}=(-1)^{ca_\sigma}\). If \(w=0\), then \(2\mid u\) and \(\rho=\lambda\) give the global sign on \(J\). If \(w>0\), we find \(g_\sigma=1\). For split \(\F_r\)-form, the field sign on \(D\) is \((-1)^{ca_r}\). In nonsplit type, \(b'\) acts by a scalar on \(\Pi_A\) when \(w>0\), and the sign on \(D_R\) is \(1\). Thus, the signs on \(D,J\) agree. A nonsquare multiplier can fix \(\Theta\) and gives \(\nu\mapsto\nu\det\). Hence, compare the action on \(\mathbb C\langle D,J\rangle\).

\begin{lemma}[Similitudes of a multiplicity plane]
\label{spind:equal-similitude-plane}\leavevmode\hypertarget{work-D295}{}
Let \(V_b\) be a plane with multiplier \(\mu\), split for \(q\equiv1\bmod4\) and nonsplit for \(q\equiv-1\bmod4\). Then, its quartic parent extends to \(V(x)\) on \(\langle\mathrm{GO}(V_b),\phi\rangle\) with scalar character \(\lambda_b\). There are characters \(\alpha_\sigma\) of \(\F_q^\times\) and a scalar \(k(h)\) for proper torus elements \(h\). With \(m=\mu(h)\) and \((-1)^{a(m)}=\eta_q(m)\), we have \(hDh^{-1}=D\) and \(hJh^{-1}=k(h)D^{a(m)}J\), where \(k(h)^2=\eta_q(m)\).
\(T_\sigma V(x)=\alpha_\sigma(\mu(x))V(x)T_\sigma\), with \(\lambda_b^\sigma/\lambda_b=\alpha_\sigma^2\) and \(\lambda_b(-1)=(-1)^{l_2}\).
If \(V_b\) is split, we set \(h=(m,1)\).
\end{lemma}
\begin{proof}
If \(V_b\) is split, the proper torus is \(C=\F_q^\times\times\F_q^\times\) with \(\mu(a,b)=ab\). The norm-one reflection swaps \(a,b\). Choose \(\psi\) of order \(4\) on \(\F_q^\times\). If \(r\equiv1\bmod4\), set \(\xi=1\). Otherwise, \(f\) is even and \(8\mid q-1\), so choose \(\xi\) of order \(8\) with \(\xi^{r-1}=\psi^{-1}\) since \(r-1\equiv2\bmod4\). Induce \(\theta(a,b)=\xi(a)\xi(b)\psi(b)^{-1}\) from \(C\). The weights on \((t,t^{-1})\) are \(\psi,\psi^{-1}\), so the induction is irreducible on \(O(V_b)\) by \citeby{Clifford1937}. On its weight coordinates, take
\(D=\left(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\right),\qquad J=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right).\)
If \(h=(m,1)\), the diagonal ratio is \(k(h)=\psi(m)\). Thus, \(hJh^{-1}=k(h)D^{a(m)}J\) since \(k(h)^2=\eta_q(m)\). The scalar character on \(zI=(z,z)\) is \(\lambda_b=\xi^2\psi^{-1}\). \(h^2=(m,m)(m,m^{-1})\), with scalar part \(mI\).
The \(r\)-power action swaps the weights of \(\theta\) exactly for \(a_r=1\), by the choice of \(\xi\). Thus, its matrix \(J^{a_r}\) has \(f\)-th power \(I\). Put \(\alpha_\sigma=(\xi^\sigma/\xi)\psi^{a_\sigma}\). The ratio of \(\theta^\sigma\) to the weight after \(a_\sigma\) swaps is \(\alpha_\sigma(ab)\). Thus, \(T_\sigma=J^{a_\sigma}C_\sigma\) gives the multiplier and centralizes \(J^{a_r}\).

If \(V_b\) is nonsplit, we set \(C=\F_{q^2}^\times\), with reflection \(a\mapsto a^q\) and \(\mu(a)=a^{q+1}\). Induce \(\theta\) of order \(8\) across the reflection. Since \(v_2(q-1)=1\), the restriction to \(\ker\mu\) has order \(4\). For multiplication by \(a\), the ratio is \(k(h)=\theta(a^{1-q})\). Its square on a generator of \(C\) is \(-1\), so \(k(h)^2=\eta_q(a^{q+1})\). Hence, \(h\) has the stated action on \(D,J\) and \(\lambda_b=\theta|_{\F_q^\times}\).
The field action on \(C\) is \(a\mapsto a^{rq}\). Since \(r\equiv-1\bmod4\) and \(f\) is odd, we have \(rq\equiv1\bmod8\). Thus, \(\theta\) is fixed and the operator is \(I\). If \(\sigma(\zeta_8)=\zeta_8^{b_{\sigma,8}}\), we put \(k_\sigma=(b_{\sigma,8}-q^{a_\sigma})/4\bmod2\) and \(\alpha_\sigma=\eta_q^{k_\sigma}\). Since \(b_{\sigma,8}\equiv q^{a_\sigma}\bmod4\) and \(\theta^4=\eta_q\circ\mu\) on a generator of \(C\), the operator \(T_\sigma=J^{a_\sigma}C_\sigma\) gives the multiplier. Also, \(h^2=\mu(h)I\cdot(a/a^q)\) in \(C\).
Thus, \(\mu(zI)=z^2\) gives \(\lambda_b^\sigma/\lambda_b=\alpha_\sigma^2\). If \(V_b\) is split, \(\xi^2(-1)\psi(-1)^{-1}=(-1)^{(q-1)/4}=(-1)^{l_2}\). If it is nonsplit, \(\theta(-1)=(-1)^{(q^2-1)/8}\).\qedhere
\end{proof}

\begin{proposition}[The common multiplier on the source and the normalizer]
\label{spind:equal-similitude-source}\leavevmode\hypertarget{work-D299}{}
Take \(\Theta\) from {\rm Proposition~\ref{spind:equal-residual-det}} and its local parent \(\Pi_A\otimes\Theta_R\). Put \(\mathcal G=\langle\mathrm{GO}(V),\phi\rangle\) and \(\mathcal L=N_{\mathcal G}(\overline Q_0)\), with \(\overline Q_0\) the image of \(Q_0\). Then, the parents extend to \(\mathcal G,\mathcal L\) respectively, with scalar character \(\lambda_b^c\) and multiplier \(\alpha_\sigma^c\) on \(\mathcal L\). For a proper \(h\in\mathcal L\) of multiplier \(m\) generating \(\F_q^\times\), orient \(D\) so that both actions are \(D\mapsto D\) and \(J\mapsto k(h)^cD^{a(m)}J\), with \(k(h)\) from {\rm Lemma~\ref{spind:equal-similitude-plane}}.
\end{proposition}
\begin{proof}
First consider the pure staircase source of Lemma~\ref{spind:separate-pure-norm}. Its planes \(E_j\) have odd lengths \(d_j=2m-1-4j\), with \(\sum_jd_j=c\). Tensor the models \(\theta^{d_j}\) of Lemma~\ref{spind:equal-similitude-plane} over their common multiplier. Their scalar, coefficient multiplier and \(J\)-factor are \(\lambda_b^c,\alpha_\sigma^c,k(h)^c\), and \(\bigotimes_jD_j^{a(\mu)}=D^{a(\mu)}\). These similitudes centralize \((X,\gamma),\theta_X,D_{b_\sigma}\), so multiplicity-one normalization on \(W_\lambda\) transfers all relations to the pure parent. Its invariance under proper similitudes follows from uniformity, proved below.

For empty two-core start at \(c=2\). On \(\mathrm M_2(\F_q)\), use \((A\times A)\rtimes\langle{\rm swap}\rangle\), \(A=\mathrm{PGL}_2(q)\), and the irreducible induction of \(\Theta_1\otimes u\), where \(\Theta_1\) is the quadratic parent of Lemma~\ref{spind:odd-extracted-weil}, and \(u=1,\mathrm{St}\) for \((2),(1,1)\). The labels differ, so Clifford theory applies. The left--right action realizes \(\mathrm{GO}_4^+(q)/Z\), and restriction gives the pure parent. Inflation followed by the twist \(\lambda_b\circ\mu\) gives \(\lambda_b^2,\alpha_\sigma^2\). Let \(D\) distinguish the swap cosets and \(J\) act on \(\Theta_1\) in each. A nonsquare multiplier changes the sign of \(J\) on one coset; orient \(D\) so that \(J\mapsto-DJ=k(h)^2DJ\).

For an upward two-hook or paired box, use \(V=E\oplus W\oplus E^\vee\), \(d=\dim E\). Its similitude Levi consists of \(\operatorname{diag}(mA,h_W,A^{-\mathsf T})\), with \(\mu(h_W)=m\); for \(W=0\), retain the coordinate \(m\). The source matrix is
\(\rho_d(A)\otimes R_W(h_W)\lambda_b(m)^j\), with \(j=1\) for a two-hook, \(j=0\) for a paired box.
At \(zI\), \(m=z^2\), \(A=z^{-1}I_d\) and \(\rho_d(A)=I\), so the scalar and multiplier gain exponents \(2j\). The field operators on \(\rho_2,\rho_4\) come from Lemmas~\ref{spind:odd-extracted-weil} and~\ref{spind:equal-four-source}; \(\lambda_b^\phi=\lambda_b\) gives the Levi field action.
Inflate across the radical and induce. The multiplier is surjective, so Mackey's formula gives the usual induced module on \(O(V)\). A Levi similitude acts by \(f(x)\mapsto H_hf(h^{-1}xh)\). Set \(D=-D_R\) for a two-hook, \(D=D_R\) for a paired box. The identity \(\nu(h^{-1}xh)=\nu(x)\det(x)^{a(m)}\) gives the \(J\)-action; the first case adds \((-1)^{a(m)}=k(h)^2\). At \(I(2,2)\), take \(D_R=1\).

Proposition~\ref{spind:equal-residual-det} makes these parents uniform; Lemma~\ref{spind:separate-pure-norm} and that proposition give multiplicity \(1\) in the inductions. For a rational maximal torus \(\mathbf T\le\mathrm{SO}(V)\), let \(\mathbf Z\) be the scalar torus. The multiplier kernel on \(\mathbf T\mathbf Z\) is the connected \(\mathbf T\), so Lang's theorem gives \(\mu((\mathbf T\mathbf Z)^F)=\F_q^\times\). Dividing a proper similitude by a representative of its multiplier in this torus gives a proper isometry. It therefore fixes every torus-pair character up to \(\mathrm{SO}\)-conjugacy, and hence fixes \(\Theta\). The multiplicity-one \(\Theta\)-space is consequently \(\mathrm{GO}(V),\phi,\sigma\)-stable. This gives the required extension and multiplier \(\alpha_\sigma^c\), also when \(\Theta|_\Omega\) has multiplicity \(2\); the residue has exponent \(c_0\).

Let \(m\) generate \(\F_q^\times\). On a positive active block take \(h=(mI,I)\); on a negative block take multiplication by \(a\in\F_{q^{2e}}^\times\) with \(a^{1+q^e}=m\), using identical choices on like blocks. For odd \(e\), choose \(a\in\F_{q^2}\) with \(a^{1+q}=m\). The element \(h\) centralizes the tori and permutations and has \(hR_ih^{-1}=t_iR_i\), where norm covariance gives \(\eta_T(t_i)=\eta_q(m)\). Thus a nonsquare multiplier twists the second quadratic colour by \(\varepsilon\). Lemma~\ref{spind:equal-active-det} implements this by \(1\otimes L\), centralizing \(L\otimes L\) and sending the flip \(F\) to \((L\otimes L)F\). Hence \(D_A\) is fixed and the norm operator gains \(D_A^{a(m)}\).

For colour inertia \(I\le O_A\), use \(\langle I,h\rangle/I\) of order \(q-1\). The matrix \(1\otimes L\) has \((q-1)\)-st power \(I\). Since \(u\) is even, the equal quadratic values on \(h^{q-1}\), \(h^2/(mI)\) and \(zI\) multiply to \(1\). Thus this orthogonal factor is defined over \(K_0\) and has scalar factor \(1\).
On split slots pull back the plane character by \(N_{\F_{q^e}/\F_q}\). On negative slots use \(N_{\F_{q^{2e}}/\F_{q^2}}\); for odd \(e\), its restriction to \(a\in\F_{q^2}\) is \(\theta(a)^e\), with multiplier \(a^{q+1}\). Both give exponent \(e\). The two corrections on \(R_i^2\) are inverse in the split case; in the negative case their exponent lies in \((1+q)\mathbb Z\subseteq4\mathbb Z\). Thus they fix \(\eta_A\). Tensoring the quartic plane models and \(1\otimes L\) gives scalar and coefficient exponents \(ew\) and \(J_A\)-factor \(k(h)^{ew}\), with the required relation at \(h^{q-1}\).

Induce from \(\langle I,h\rangle\). Use \(B_A,T_\sigma\) from Lemmas~\ref{spind:equal-two-colours} and~\ref{spind:equal-three-colours}. Their corrections at \(h\) have equal \(\eta_T\)-values on the \(u\) like blocks, hence product \(1\); simultaneous inversion has \(\varepsilon\)-value \((-1)^{eu}=1\) and centralizes \(L\). On a quartic slot the split action, or \(a\mapsto a^{rq}\), gives exponent \(e\) by Lemma~\ref{spind:equal-similitude-plane}. The resulting exponent is \(ew\), and \(B_A^f\) retains its actual value at \(v^{-1}\) or \((v')^{-1}\).
The linear part of \(\mathcal L\) fixes \(W=V^{\overline Q_0}\) and \(W^\perp\). By the distinct kernels in \(\overline Q_0\), it is the product over \(\mu\) of the active normalizer and \(\mathrm{GO}(W)\). Thus, choose \(\Pi_A\otimes\Theta_R\) if \(W\ne0\) and \(\Pi_A\) if \(W=0\). Their exponents add to \(ew+c_0=c\). Since \(\overline Q_0\) is characteristic in \(P_p\), Sylow conjugacy gives \(\mathcal G=\Omega\mathcal L\). Hence, \(\mathcal L/(\mathcal L\cap\Omega)\cong\mathcal G/\Omega\).

By \textup{Theorem~\ref{spind:equal-comparison}}, the spin transporter for \(v\) or \(v'\) gives the field correction in \(\Omega\). If \(f\) is odd, isometry over \(\F_q\) gives isometry over \(\F_r\) by discriminant descent. If \(f\) is even, \(q\equiv1\bmod4\). Over \(\F_r\), both forms are hyperbolic from \(E_j\), the determinant form on \(\mathrm M_2\) and the added blocks \(E\oplus E^\vee\). Similarly, the active form before \(v\) is hyperbolic. If \(t=1\), we choose the hyperbolic model for \(E\). If \(t=-1\), then \(w=0\) and the \(2u\) blocks give the lift \(v\) of \textup{Lemma~\ref{spind:equal-two-colours}}. Thus, the \(\F_r\)-forms are isometric. The correction in \(\Omega\) fixes \(D,J\) and has multiplier \(1\). Hence, the field generators in \(\mathcal G\) have the powers \(b^f,(b')^f\).

Finally, choose \(h\in\mathcal L\). Any global proper representative of \(m\) differs from \(h\) by a proper isometry \(t_0\). Thus, replacing it fixes \(D\) and changes the coefficient of \(J\) by \(\nu(t_0)\). Since \(m\) is nonsquare, \(D\mapsto-D\) adjusts the factor \(\nu(t_0)\) while the signs of \(B,T_\sigma\) are fixed. Hence, the actions at \(h\) agree on \(\mathcal G/\Omega\). For either \(R\), \(R(h)^2=\lambda_b(m)^cR((mI)^{-1}h^2)\) since \((mI)^{-1}h^2\) lies in \(\mathrm{SO}(V)\). Thus, both scalars are \(\lambda_b(m)^c\).\qedhere
\end{proof}

\begin{theorem}[Separately rational \(Q(a,c)\) with equal symbols]
\label{spind:equal-all}\leavevmode\hypertarget{work-D301}{}
With \(N=\operatorname{Spin}_{2n}^\epsilon(q)\) and \(q\) odd, we let \(p\nmid q\) be an odd prime dividing \(|N|\). In separately rational type \(Q(a,c)\) with \(n=2a+c\ge5\) and \(c\ge1\), take equal symbols \(\Lambda,\Lambda\) in the {\rm \hyperref[eq:spind-equal-cut]{degree domain}}. Then, \(\succeq_c\) gives the central \(\mathcal H_p\)-comparison at \(N_N(Q_0)\) on the natural overgroups. For degenerate \(\Lambda\), it includes the labels \(D_\Lambda^+,D_\Lambda^-\) and their component orbits.
\end{theorem}
\begin{proof}
If \(\Lambda\) is nondegenerate, apply
Corollary~\ref{spind:equal-all-nondegenerate}.
For degenerate \(\Lambda\), identify both restriction commutants with
\(C=K\langle D,J\mid D^2=J^2=1,\ DJ=(-1)^cJD\rangle\),
where \(K=\Q^{\rm ab}\).
The constructions of \(B,T_\sigma\) give the same actions on \(D,J\).
By Proposition~\ref{spind:equal-similitude-source}, the ordinary
parents extend to \(\mathcal G,\mathcal L\), with common quotient
\(\mathcal G/\Omega\cong\mathcal L/(\mathcal L\cap\Omega)\).
Their coefficient multipliers are both
\(\alpha_\sigma(\mu(x))^c\).
On a proper similitude \(h\), both actions fix \(D\) and send
\(J\) to \(k(h)^cD^{a(\mu(h))}J\), with the same scalar
\(\lambda_b(m)^c\) in the square relation.
Together with the isometry and field generators, these give
identical ordinary and mixed actions on \(C\).

Lemma~\ref{red:common-endomorphism} now applies to the two parents.
For even \(c\), its four primitive central idempotents
\((1\pm D)(1\pm J)/4\) pair the constituents by their signs.
For odd \(c\), \(C=M_2(K)\), and the balanced Hom space pairs
the unique constituents while cancelling their multiplicity two.
In both cases it gives an ordinary extension of
\(\chi\otimes\psi^\vee\), fixed by every mixed stabilizer.

If \(gF_r^j\) centralizes \(\Omega\), evaluate its action on a split
root group \(I+tA\). At \(t=1\) conjugation fixes \(A\), and then
\(t^{r^j}=t\) for all \(t\in\F_q\), so \(F_r^j=1\).
Absolute irreducibility of the natural \(\Omega\)-module implies
\(C_{\mathcal G}(\Omega)=\{zI\}\).
At \(zI\), both parents have scalar \(\lambda_b(z)^c\);
the diagonal pair therefore acts trivially on the balanced Hom space.
Corollary~\ref{exc:projective} gives \(\succeq_c\) on the Sylow
stabilizers. Inflation to \(N\) has kernel containing
\(\langle z_0\rangle\) and retains the scalar \(\lambda_b(z)^c\).
Finally, Lemma~\ref{spind:equal-quotient-degree} recovers \(\Lambda\)
from its core and quotient; for even \(c\), the idempotent signs
determine the individual constituent.
\end{proof}


\subsectionanchor{spind:unequal-degree-section}
In separately rational type \(Q(a,c)\), let \(V_i\) have symbol \(\Lambda_i\) of rank \(a\) and orthogonal types \(\epsilon_i\), for \(i\in\{+,-\}\). The eigenvalues mark \(V_+,V_-\), with separate types \(\epsilon_+,\epsilon_-\). Take \(d,e,t,h_p\) and \(\tau=\eta_q(-1)\) as in \textup{Proposition~\ref{spind:equal-degree-domain}}. Thus, packing \(\Lambda_i\) by \textup{Lemma~\ref{spind:equal-quotient-degree}} gives core rank \(b_i\), weight \(u_i\) and wreath character \(\eta_i\), with \(a=b_i+eu_i\). Take \((\rho,c_0,w,\eta_A)\) from \textup{Proposition~\ref{spind:equal-degree-domain}}, including \(w=0\) in period \(2e\). Thus, we put \(k=u_++u_-+w\), \(R=b_++b_-+c_0\) and \(\epsilon_{i0}=\epsilon_i t^{u_i}\).

\begin{proposition}[The unequal-symbol degree domain and its boundary]
\label{spind:unequal-cut}\leavevmode\hypertarget{work-D313}{}
Suppose that \(p\) is odd, \(p\nmid q\) and \(p\mid|N|\). \phantomsection\label{eq:spind-unequal-cut}
Then, the degree is prime to \(p\) exactly when \(k>0\),
\(p\nmid\frac{k!}{u_+!u_-!w!}\eta_+(1)\eta_-(1)\eta_A(1)\), and either \(R<e\) or \(R=e\) with \(\epsilon_{+0}\epsilon_{-0}\tau^{c_0}=-t\).
If \(\epsilon_+=\epsilon_-\), we find \(b_+=b_-\) and \(u_+=u_-\). If the types are opposite and \(b_+\ne b_-\), \(\{b_+,b_-\}=\{0,e\}\), \(c_0=0\) and \(|u_+-u_-|=1\).
\end{proposition}
\begin{proof}
By \textup{Proposition~\ref{spind:equal-degree-domain}}, the denominator at \(\Lambda_i\) has valuation \(u_i h_p+v_p(u_i!)-v_p(\eta_i(1))\). If the partition period is \(2e\), each move takes rank \(2e\) for one denominator factor. Thus, \(p'\)-degree gives \(2e\)-weight \(0\). The ambient count is \(k+m(R,\epsilon_{+0}\epsilon_{-0}\tau^{c_0})\). Hence, \(v_p(\chi(1))=0\) exactly when \(m(R,\epsilon_{+0}\epsilon_{-0}\tau^{c_0})=0\) and \(p\nmid\frac{k!}{u_+!u_-!w!}\eta_+(1)\eta_-(1)\eta_A(1)\). Since \(p\mid|N|\), we require \(k>0\). Thus, the conditions give \(v_p(\chi(1))=0\) in both directions.

Since \(a=b_i+eu_i\), \(b_+-b_-=e(u_--u_+)\). If the ranks differ, then \(e\le|b_+-b_-|\le R\le e\). Thus, \(\{b_+,b_-\}=\{0,e\}\), \(c_0=0\) and \(|u_+-u_-|=1\). The sum \(u_++u_-\) is odd, so the sign at \(R=e\) is \(\epsilon_+\epsilon_-t\). Hence, the boundary requires \(\epsilon_+\epsilon_-=-1\). Since \(c\ge1\) and \(c_0=0\), the partition is active, so \(e\) is odd and \(\tau=t\). If the types agree, then \(k=2u+w\) and \(R=2b+c_0\), with boundary sign \(\tau^{c_0}=-t\). Thus, with \(w>0\), \textup{Proposition~\ref{spind:equal-degree-domain}} gives \(R<e\).\qedhere
\end{proof}

\begin{lemma}[The signed defect on alternating runners]
\label{spind:unequal-checkerboard}\leavevmode\hypertarget{work-D312}{}
If \(t=-1\), order the rows \(\Lambda=(X,Y)\) and put
\(h(\Lambda)=(|X|-|Y|)/2.\)
On \(B_{ij}\) of {\rm Lemma~\ref{spind:equal-quotient-degree}}, we let \(m_{ij}\) be the bead count and \(\nu_{ij}\) the quotient partition. Put \(C(\nu)=\sum_{(l,b)\in\nu}(-1)^{l+b}\) with indices \(l,b\ge1\). Then,
\(h(\Lambda)-h(\Lambda_0)=\sum_{i,j}(-1)^{j+m_{ij}}C(\operatorname{core}_2\nu_{ij}).\)
\end{lemma}
\begin{proof}
Take a runner of length \(m\). Thus, its descending heights are \(\nu_l+m-l\), including \(\nu_l=0\). At bead \(l\), the contributions to \(|X|-|Y|\) before and after packing are \((-1)^{j+\nu_l+m-l}\) and \((-1)^{j+m-l}\). Thus, half their difference is \(0\) for even \(\nu_l\) and \(-(-1)^{j+m-l}\) for odd \(\nu_l\). The row sum in \(C(\nu)\) at \(l\) is \(0\) or \((-1)^{l+1}\), respectively. Hence, the contribution to \(h(\Lambda)-h(\Lambda_0)\) is \((-1)^{j+m}C(\nu)\). Each rim domino contributes \(0\), so \(C(\nu)=C(\operatorname{core}_2\nu)\). For \((v,\ldots,1)\), the odd rows give \(C=(-1)^{v+1}\lceil v/2\rceil\). \(h(\Lambda)-h(\Lambda_0)\) has parity \(u\) and absolute value at most \(u\).
Under a common shift, residues \(i<e-1\) advance by \(1\). At the wrap from \(i=e-1\) to \(i=0\), the runner index changes to \(1-j\) and its beta set becomes \(\{0\}\cup(B+1)\). Thus, \(m\) increases by \(1\) and \(j+m\bmod2\) and the partition are fixed. Now \(X\leftrightarrow Y\) gives \((h(\Lambda),h(\Lambda_0))\mapsto(-h(\Lambda),-h(\Lambda_0))\). Hence, shifts and row swaps fix \(|h(\Lambda)|,|h(\Lambda_0)|\).\qedhere
\end{proof}

If \(|h(\Lambda_+)|=|h(\Lambda_-)|\), the residual values \(|h(\Lambda_{i0})|\) can differ. For lengths \(m+h,m-h\), the initial intervals attain minimum rank \(h^2\). If \(b_+=b_-=b\), \(b\le\lfloor e/2\rfloor\). Thus, if \(\epsilon_{i0}=1\) and \(b<4\), only \(h=0\) occurs. If \(\epsilon_{i0}=-1\) and \(b<9\), only \(|h|=1\) occurs. Hence, at equal type \(\epsilon_{+0}=\epsilon_{-0}\), nondegenerate cores have \(|h(\Lambda_{+0})|=|h(\Lambda_{-0})|\) if \(e\le7\), or if \(e\le17\) with \(\epsilon_{+0}=\epsilon_{-0}=-1\).

\subsectionanchor{spind:unequal-sources-section}
If \(\Lambda\) is degenerate, a corner box \(b\) gives the partition \(\xi'=\xi\setminus\{b\}\) and an isotropic plane \(E\). If \(\Lambda\) is nondegenerate, a one-hook replaces \(x\in D\) by \(x-1\notin D\) in its row \(D\), with \(\dim E=1\). Thus, \(L_E=\mathrm{GL}(E)\times\mathrm O(E^\perp/E)\), with \(\dim(E^\perp/E)=\dim V-2\dim E\). In both cases, \(\epsilon\) on \(E\) remains fixed through induction, also if \(a_+=a_-\).

\begin{proposition}[Two distinct degenerate partitions]
\label{spind:unequal-degenerate-parent}\leavevmode\hypertarget{work-D305}{}
Take distinct nonempty partitions \(\xi_+,\xi_-\) on the degenerate symbols, and let \(\lambda\vdash c\) label the quartic factor. If \(c=0\), the series is \(I(2|\xi_+|,2|\xi_-|)\). Then, the full parent \(\chi\) has self-twists \(1,\det\) in \(\langle\det,\nu\rangle\). Its determinant operator \(D\) satisfies \(T_\sigma D=(-1)^{ca_\sigma}DT_\sigma\) and \(BD=(-1)^\beta DB\), with \(\beta=ca_r\bmod2\) for split \(\F_r\)-form and \(\beta=0\) otherwise. A proper \(h\) has \(hDh^{-1}=D\). The scalar and multiplier characters are \(\lambda_b^c,\alpha_\sigma^c\) from {\rm Lemma~\ref{spind:equal-similitude-plane}}.
\end{proposition}
\begin{proof}
Put \(\xi_*=\xi_+\cap\xi_-\), which contains the box \((1,1)\). A maximal box \(b\) outside \(\xi_*\) has no successor in \(\xi_*\) since \(\xi_*\) is an order ideal. Thus, iterate \(\xi_i'\mapsto\xi_i'\setminus\{b\}\) until both diagrams are \(\xi_*\). At each shape \(\xi_i'\) in the sequence, the ranks are \(2|\xi_i'|\). If \(\xi'_+=\xi'_-\), both are contained in \(\xi_*\). Thus, the first equal pair is \((\xi_*,\xi_*)\), with operators from \textup{Proposition~\ref{spind:equal-similitude-source}} also for \(c=0\).
For the upward step, choose \(E\) with \(\dim E=2\). With \(W=E^\perp/E\), we put \(L=\mathrm{GL}(E)\times O(W)\). If the eigenvalue on \(E\) is \(+1\), then \(\gamma=1\) on \(\mathrm{GL}(E)\). If it is \(-1\), \(\gamma=\eta_q\circ\det\). Thus, \(\gamma(aI_2)=1\) and \(\gamma\) is rational. On the similitude factor \(\operatorname{diag}(mI_2,I_2)\), extend by \(1\). Thus, at \(zI\) the factors have \(m=z^2\) and \(A=z^{-1}I_2\). The restrictions of \(\det,\nu\) are \(\det_R,(\eta_q\circ\det)\nu_R\). The residual parent \(\Theta_R\) is fixed by \(\det_R\). If a twist contains \(\nu\), then it changes \(\gamma\) at \(\det(g)\) nonsquare. Hence, by \citeby{Clifford1937}, the restriction to \(\ker\det\cap\ker\nu\) has norm \(2\), with multiplicity-one eigenspaces of \(1\otimes D_R\).

By \textup{Proposition~\ref{spind:equal-residual-det}}, \(U_{\xi_+},U_{\xi_-}\) are uniform, as are \(\Theta_R,\chi\). Thus, on \(L\) its torus calculation gives coefficients in \(C_L(t)\). On \(\mathrm{GL}_2\), the label at \(\epsilon\in\{1,-1\}\) is \(1\). For its two residual signs, \citeby[Lemma~7.19]{FeitMS} gives \(a_++a_-=1\). Since every other factor has coefficient \(\langle\theta,\theta\rangle=1\) at the fixed character \(\theta\), the summand \(\chi\) occurs with multiplicity \(1\), also with ranks \(a_+\ne a_-\). Its dual label records \(\epsilon\) on the changed factor. The twist \(\nu\) acts by \(t\mapsto -t\) and exchanges \(\xi_+,\xi_-\). Since these labels differ, \(\chi\nu\ne\chi\), and uniformity gives \(\chi\det=\chi\). Thus, by \citeby{Clifford1937}, \(\chi|_{\ker\det\cap\ker\nu}\) has two constituents of multiplicity \(1\).
By \textup{Propositions~\ref{spind:equal-residual-det} and~\ref{spind:equal-similitude-source}}, \(\chi\) is fixed by \(h,\phi,\sigma\). On that summand, \(D\) is the induced operator \(f(x)\mapsto\det(x)D_R f(x)\). Thus, its relations with \(B,T_\sigma,h\) are those of \(D_R\). Since \(\gamma\) is rational and \(\gamma(zI_2)=1\), the characters remain \(\lambda_b^c,\alpha_\sigma^c\). At \(-I\), the scalar is \(\lambda_b(-1)^c=(-1)^{cl_2}\).\qedhere
\end{proof}

\begin{proposition}[Two different nondegenerate symbols with a common endpoint]
\label{spind:unequal-nondegenerate-parent}\leavevmode\hypertarget{work-D308}{}
For separately rational \(V_+,V_-\), take distinct symbols \(\Lambda_+\ne\Lambda_-\), both nondegenerate with absolute defect \(2s\). Then, each parent \(\Phi_i\) restricts irreducibly to \(\Omega\) and has field extension fixed by \(\mathcal H_p\). If proper \(h\) has nonsquare \(\mu(h)\), it exchanges \(\Phi_1|_\Omega,\Phi_2|_\Omega\). If both spaces have rank \(a\), their scalar at \(-I\) is \((-1)^{s+a r_q+c l_2}\).
\end{proposition}
\begin{proof}
By \textup{Proposition~\ref{spind:equal-global}}, the descent on \(\Lambda_i\) stays nondegenerate. Its endpoint has rank \(s^2\) if \(s>0\) and is split of rank \(1\) if \(s=0\). Descend on \(V_+\) and then on \(V_-\) to the first equal pair \(\Lambda_+=\Lambda_-\) of rank \(b\). Thus, the two parents are \(\Phi,\Phi^h\) from \textup{Proposition~\ref{spind:equal-global}} and proper similitude \(h\). Their \(\mathrm{SO}\)-restrictions are irreducible since \(\Phi\det\ne\Phi\) and \(\Phi^h\det\ne\Phi^h\). If the restrictions to \(\mathrm{SO}\) agreed, \citeby{Clifford1937} would give \(\Phi^h\in\{\Phi,\Phi\det\}\). But their self-twist groups are \(\langle\nu_R\rangle,\langle\det_R\nu_R\rangle\). Thus, \(\Phi|_{\mathrm{SO}}\ne\Phi^h|_{\mathrm{SO}}\).

At an upward hook, let \(W\) be the complement of the restored
plane \(E\oplus E^\vee\), put \(K=\mathrm{SO}(V)\), and take
\(L=\mathrm{GL}_1(q)\times\mathrm{SO}(W)\).
For the eigenvalue \(\epsilon\) on \(E\), set \(\gamma=1\) if
\(\epsilon=1\) and \(\gamma=\eta_q\) otherwise.
The Levi sources are \(\beta_j=\gamma\boxtimes\theta_j\).
Let \(P\le O(V)\) be the stabilizer of \(E\).
Put \(J=\mathrm{GSO}(V)\), with line Levi \(J_L\).
Then \(J=KJ_L\) and \(J/K\cong J_L/L\cong\F_q^\times\).

The regular parents \(\rho,\psi\) have hook coefficient \(1\),
with the quartic label unchanged, by
\cite[Proposition~7.22, Steps~1--3]{FeitMS}.
The paired reflections on the two residual sign spaces give the same
quadratic quotient twist \(\xi_2\) before and after the hook,
by \cite[Lemma~7.19(i) and Proposition~7.22, Step~2]{FeitMS}.
Only \(1,\xi_2\) fix both parent labels, each contributing \(1\).
Thus \(\rho|_K=\varphi_1+\varphi_2\),
\(\psi|_L=\beta_1+\beta_2\), and
\(\sum_\xi\langle\rho\xi,R_{J_L}^J\psi\rangle=2\).
By \cite[Lemma~7.18(a)]{FeitMS}, the matrix
\((\langle\varphi_i,R_L^K\beta_j\rangle)_{i,j}\) is a permutation
matrix. Indexing by \(\beta_j\) makes it \(I_2\), so the residual
orientation and \(\epsilon\) determine the target \(\varphi_j\).

On \(K\), a nonidentity twist of \(K/\Omega\) acts by \(t\mapsto -t\). Then, the sign labels \((\Lambda_+,\Lambda_-)\) are exchanged. Since \(\Lambda_+\ne\Lambda_-\) at each step, the twist of \(\varphi_i\) lies outside their packet. Thus, by \citeby{Clifford1937}, \(\varphi_1|_\Omega,\varphi_2|_\Omega\) are irreducible and distinct.
On \(O(V)\), induce from \(P\) with source \(\gamma\boxtimes\Phi_{W,j}\), where \(\Phi_{W,j}\) is the residual isometry parent over \(\theta_j\). Since \(P\) contains \(g_W\) on \(W\) of determinant \(-1\), \citeby[Problem~5.2]{IsaacsCT} gives \(R_L^K\beta_j\) on \(K\). On quartic eigenvalues \(i,-i\), inversion fixes \(\lambda\). A reflection \(r_i\) on \(V_i\) corrects the determinant, and \(\Lambda_i\) is graph invariant. Thus, \(\varphi_1,\varphi_2\) are stable under \(O(V),\phi,\sigma\) by \cite[Proposition~7.22, Step~4]{FeitMS}. Since \(R_L^K\beta_j\) has only \(\varphi_j\) of this pair with multiplicity \(1\), the operators act on the \(\varphi_j\)-space. Choose \(\phi\) fixing \(E,W\). On the induction it acts by \(f(x)\mapsto B_W f(\phi^{-1}x)\), with the field power of \(B_W\) and of \(\phi\) on the argument. \(\gamma\) is rational, so \(T_\sigma\) acts on that space. Since proper \(h\in J_L\) of nonsquare multiplier exchanges \(\beta_1,\beta_2\), it exchanges \(\varphi_1,\varphi_2\).
If both original ranks are \(a\), there are \(a-b\) negative lines with scalar \(\delta\) at \(-I\). The positive lines have scalar \(1\). Thus, \(\delta^{a-b}(-1)^{s+b r_q+c l_2}=(-1)^{s+a r_q+c l_2}\) in both orientations, since \(h\) fixes \(-I\).\qedhere
\end{proof}

\subsectionanchor{spind:unequal-comparison-section}
If \(\epsilon_+=\epsilon_-\), by \textup{Proposition~\ref{spind:unequal-cut}}, \(b_+=b_-=b\) and \(u_+=u_-=u\). On \(T\) of \textup{Section~\ref{sec:orthogonal-equal-active}}, take \(1,\eta_T,\psi\) on \(u,u,w\) coordinates. Give the inertia weight \(\theta\) the complement labels \(\eta_+,\eta_-\alpha,\eta_A\), where \(\alpha=\nu_A|_{W_u}\). If \(w>0\), we find \(\alpha=1\). If \(w=0\), we have that the \(\eta_A\)-factor is trivial. Write \(\Pi\) for the induction. The twist \(\nu_A\) swaps \(1,\eta_T\) and acts by \(\psi\mapsto \psi^{-1}\). Thus, in the order \(1,\eta_T\), \(\nu_A\) acts by \((\eta_+,\eta_-\alpha)\mapsto (\eta_-,\eta_+\alpha)\). Hence, \(\Pi\nu_A=\Pi\) exactly when \(\eta_+=\eta_-\). The twist \(\det_A\) fixes the colours and takes \(\eta_i\mapsto\eta_i\varepsilon\), so \(\Pi\det_A=\Pi\) exactly when both \(\eta_i\varepsilon=\eta_i\).

\begin{lemma}[The field power for independent cyclic labels]
\label{spind:unequal-field-power}\leavevmode\hypertarget{work-D314}{}
The parent \(\Pi\) extends to \(b\) with \(B_A^f=\Pi(v^{-1})\), and \(\mathcal H_p\) fixes this extension. If \(t=-1\) and \(w>0\), we let \(z_+,z_-\) be the \(R_i\)-scalars on \(\eta_+,\eta_-\) and \(z_A\) the \(R_i^2\)-scalar on \(\eta_A\), on the diagonal cycles of \(W_K\). Then, for \(j=\prod_i R_i^e\) and \(S=\Pi(j)\), we have \(\Pi(v)=\gamma S\), where
\(\gamma=(z_+z_-)^{1-e}z_A^{(1-e)/2}\in\mu_e.\)
\end{lemma}
\begin{proof}
If \(t=1\), take \(z_+,z_-\) for the positive \(e\)-cycles of \(\eta_\pm\). By \textup{Lemma~\ref{spind:equal-two-colours}}, \(\alpha\) is trivial on the \(e\)-cycles. Hence, whenever \(w=0\), \(\Pi(v)=z_+z_-I\). If \(w>0\), write \(z_A\) for the positive diagonal \(e\)-cycle scalar on \(\eta_A\). Then, \(\Pi(v)=z_+z_-z_A I\). If \(t=-1\) and \(w=0\), the value of \(\alpha\) is \(d_R^u\) with \(d_R=\nu_A(R_i)\), so \(\Pi(v)=z_+z_-d_R^u I\). If \(w=0\), the field map fixes \(\theta\), and the complement matrices lie in \(K_0=\Q(\zeta_{2e})\).

If \(t=-1\) and \(w>0\), \(e\) is odd and \(vj^{-1}=\prod_i R_i^{1-e}\) fixes \(\theta\) and centralizes \(W_K\). Its scalars on \(\eta_+,\eta_-,\eta_A\) are \(z_+^{1-e},z_-^{1-e},z_A^{(1-e)/2}\). Thus, all cosets in \(W_K\) give the product \(\gamma\). Since \(1-e\) is even, \(\gamma\in\mu_e\). If \(z_+=z_-=z_O\), \((z_O^2)^{1-e}=z_O^2\). If \(\eta_i\varepsilon=\eta_i\), colours \(j,j+e\) have equal sizes by \textup{Lemma~\ref{spind:equal-quotient-degree}}. Thus, \(z_i^e=(-1)^{u/2}\) for odd \(e\). Therefore, if both labels are fixed, \((z_+z_-)^e=1\). For unrestricted labels the exponent is \(1-e\).

By \textup{Lemma~\ref{spind:equal-two-colours}}, the \(f\)-th power on \(\mu_{\operatorname{ord}_p(r)}\) has image \(\mu_d\), and both groups are fixed by \(\mathcal H_p\). If \(t=-1,w>0\), take \(\xi^f=\gamma^{-1}\) in \(\mu_{\operatorname{ord}_p(r)}\). Then, \(r\equiv-1\bmod4\) and \(f\) is odd, so \(B_A=\xi S\) gives \(B_A^f=\Pi(v^{-1})\). If \(t=1,w>0\), we set \(B_A=\xi S^{a_r}\) with \(\xi^f=(z_+z_-z_A)^{-1}\) and \(S^{fa_r}=I\). If \(w=0\), take the scalar root alone. If \(w>0\), \textup{Lemma~\ref{spind:equal-three-colours}} gives \(T_\sigma=S^{a_\sigma}C_\sigma\) on \(T,W_K\), centralizing \(\Pi,B_A\). If \(t=-1,w>0\), \(jb\) acts by \(\xi I\) with carried element \(vj^{-f}\) by \textup{Lemma~\ref{spind:equal-three-colours}}. Thus, the lift of \(jb\) has kernel \(\langle z_0\rangle\).\qedhere
\end{proof}

\begin{theorem}[Two degenerate symbols with independent partitions]
\label{spind:unequal-two-degenerate}\leavevmode\hypertarget{work-D307}{}
Take \(N,p,Q(a,c)\) from {\rm Theorem~\ref{spind:equal-all}}, with degenerate \(\Lambda_+,\Lambda_-\). Then, \(\succeq_c\) holds for \(\mathcal H_p\) at \(N_N(Q_0)\) on the {\rm \hyperref[eq:spind-unequal-cut]{degree domain}} for all \(\xi_+,\xi_-\) and both special orthogonal labels \(D_{\xi_i}^\pm\).
\end{theorem}
\begin{proof}
If \(\xi_+=\xi_-\), we apply \textup{Theorem~\ref{spind:equal-all}}. If \(\xi_+\ne\xi_-\), both cores are degenerate and \(\eta_i\varepsilon=\eta_i\). Thus, the paired sizes give \(2\mid u\). Also \(b_+-b_-\in2e\mathbb Z\) and \(|b_+-b_-|\le e\) give \(b_+=b_-=b\).
If \(b>0\), we choose \(\Theta_R\) from \textup{Proposition~\ref{spind:equal-residual-det}} when \(\Lambda_{+0}=\Lambda_{-0}\), and from \textup{Proposition~\ref{spind:unequal-degenerate-parent}} otherwise. If \(b=0<c_0\), set \(\Theta_R=\Phi_\rho^{\rm pure}\). If \(b=c_0=0\), we set \(\Theta_R=1\). Then, \(\Theta_R\det_R=\Theta_R\), and \(\Theta_R\nu_R=\Theta_R\) exactly when \(\Lambda_{+0}=\Lambda_{-0}\), including \(b=0\). Thus, \((\Pi\otimes\Theta_R)\nu=\Pi\otimes\Theta_R\) would give \(\Lambda_{+0}=\Lambda_{-0}\) and \(\eta_+=\eta_-\). Since \(\eta_i\varepsilon=\eta_i\), inverse packing would give \(\Lambda_+=\Lambda_-\). Hence, the self-twist group of \(\Pi\otimes\Theta_R\) is \(\langle\det_A\det_R\rangle\). By Clifford theory \citebyparen{Clifford1937}, the restriction to \(\overline M\) has eigenspaces \(\ker(D-I),\ker(D+I)\) of multiplicity \(1\).

Next, on the active source, \(D_A\) has operator \(L_+\otimes L_-\), with \(L_i\) from \textup{Lemma~\ref{spind:equal-active-det}} for \(\eta_i\). The proper nonsquare \(h\) acts by \(1\otimes L_-\) and the quartic factors for \(\eta_A\) in \textup{Proposition~\ref{spind:equal-similitude-source}}. Thus, \(h\) fixes \(L_+\otimes L_-\). Since \(2\mid u\), the quadratic contribution to \(h^2\) is \(1\). Hence, the active extension of \(\Pi\) has characters \(\lambda_b^{ew},\alpha_\sigma^{ew}\). The inversion \(j\) gives signs \((-1)^{wa_r},(-1)^{wa_\sigma}\) on \(D_A\) before adjustment. If \(w=0\), both are \(1\). For \(jb\), the field sign is \(1\). Thus, \(B_A\) is the operator of \textup{Lemma~\ref{spind:unequal-field-power}}.

On \(\Pi\otimes\Theta_R\), the exponent is \(ew+c_0=c\), and the \(D\)-signs are as in \textup{Proposition~\ref{spind:unequal-degenerate-parent}}. Since \(2\mid u\), the quadratic scalar at \(-I\) is \(1\). The scalars at \(-I\) for \(\eta_A,\Theta_R\) are \((-1)^{(c-c_0)l_2},(-1)^{c_0l_2}\). Thus, the scalars at \(-I,z_0\) agree. Pair the constituents on \(\ker(D-I),\ker(D+I)\) by their signs in \(\{1,-1\}\). Mixed returns permute the \(D\)-signs identically on both sides. On \(\ker(D\mp I)\), we restrict to its inertia in \(\mathcal G\). Thus, the common coset correction gives \(\alpha_\sigma^c\) on each sign's inertia.

Take \(\mathcal L\le\mathcal G\) from \textup{Proposition~\ref{spind:equal-similitude-source}}. The spaces \(V_\pm\) are split. \textup{Proposition~\ref{spind:unequal-degenerate-parent}} adds split \(4\)-spaces over \(\F_r\). Thus, \textup{Theorem~\ref{spind:equal-all}} gives field operators on \(V_\pm\) and the centralizer in \(\mathcal G/\Omega\). Given \(\psi\in\Irr(B_Q^0)\), we choose \(\widehat\psi\in\Irr(B_Q)\) above \(\psi\). By Clifford theory \citebyparen{Clifford1937}, the possible \(\widehat\psi\) form an orbit under \(\Irr(B_Q/B_Q^0)\). The twist \(\det\) fixes \(\eta_i\), and \(\nu\) acts by \((\Lambda_{+0},\eta_+)\leftrightarrow(\Lambda_{-0},\eta_-)\). Hence, inverse packing recovers \(\Lambda_+,\Lambda_-\) up to \(t\mapsto-t\). The \(D\)-sign determines the constituent at \(N_N(Q_0)\).\qedhere
\end{proof}

\begin{theorem}[Distinct nondegenerate symbols with common ordinary endpoints]
\label{spind:unequal-common-endpoint}\leavevmode\hypertarget{work-D316}{}
In type \(Q(a,c)\), suppose that \(\Lambda_+\ne\Lambda_-\) are nondegenerate of absolute defect \(2s\). Suppose that the cores \(\Lambda_{+0},\Lambda_{-0}\) are nondegenerate of absolute defect \(2s_0\). On the {\rm \hyperref[eq:spind-unequal-cut]{degree domain for \(Q(a,c)\)}}, both orientations give an \(\mathcal H_p\)-comparison \(\succeq_c\) at \(N_N(Q_0)\) onto the ordinary packet of \(B_Q^0\). Its characters are restrictions to \(\overline M\) of the full parents on \(B_Q\) with ordered symbols \(\Lambda_+,\Lambda_-\). If \(t=1\), then \(s_0=s\). If \(t=-1\), then \(s_0\) may differ from \(s\).
\end{theorem}
\begin{proof}
Since \(\epsilon_+=\epsilon_-\), \textup{Proposition~\ref{spind:unequal-cut}} gives \(b_+=b_-=b\) and \(u_+=u_-=u\). If \(\Lambda_{+0}\ne\Lambda_{-0}\), choose \(\Theta_R\) from \textup{Proposition~\ref{spind:unequal-nondegenerate-parent}}. Otherwise, we choose \(\Theta_R\) on \(Q\) or \(I\) in norm orientation by \textup{Proposition~\ref{spind:equal-global}}. Thus, \(\Theta_R\det_R\ne\Theta_R\) and \(\Theta_R\det_R\nu_R\ne\Theta_R\). A norm self-twist of \(\Pi\otimes\Theta_R\) would give \(\Lambda_{+0}=\Lambda_{-0}\) and \(\eta_+=\eta_-\). Since inverse packing would give \(\Lambda_+=\Lambda_-\), the self-twist group of \(\Pi\otimes\Theta_R\) is trivial. Hence, by \citeby{Clifford1937}, \((\Pi\otimes\Theta_R)|_{\overline M}\) is irreducible. By \textup{Lemma~\ref{spind:unequal-field-power}}, \(B_A\) is the field operator on \(\Pi\). Thus, on the inertia under \(O(V)\) and \(\phi\), the tensor extension of \(\Pi\otimes\Theta_R\) restricts to an extension of \((\Pi\otimes\Theta_R)|_{\overline M}\).

At \(-I\), the scalar ratio for \(O(V),O_R\) is \((-1)^{s-s_0+(a-b)r_q+(c-c_0)l_2}\). If \(t=1\), the orthogonal factor is \(\delta^u\), since \(s=s_0\), \(a-b=eu\) and \(e\) is odd. If \(t=-1\), \textup{Lemma~\ref{spind:unequal-checkerboard}} gives \(s-s_0\equiv u\bmod2\), so the factor is \((-\delta^e)^u\). Thus, the quadratic coordinates of \(\Pi\) give the orthogonal factor at \(-I\). If \(w>0\), the quartic coordinates give \((-1)^{(c-c_0)l_2}\). \(z_0\) acts by \(1\) in both models.

If \(\Lambda_{+0}\ne\Lambda_{-0}\), the residual orientations have distinct \(\Omega_R\)-restrictions. If \(\Lambda_{+0}=\Lambda_{-0}\), the residual self-twist groups of \(\Theta_R\) differ. Thus, no twist by \(\Irr(B_Q/\overline M)\) pairs the two tensor parents on \(B_Q\). Hence, their restrictions to \(\overline M\) are distinct. By \textup{Proposition~\ref{spind:unequal-nondegenerate-parent}}, \(h\in N_{GO(V)}(Q_0)\) has nonsquare multiplier and exchanges \(\Lambda_-,\Lambda_-^{\rm tr}\). Since \(\mathcal H_p\) fixes both ordinary extensions, \(h\sigma\) exchanges them for every \(\sigma\in\mathcal H_p\).

Take \(E=\langle O(V),\phi\rangle\) with the prime-field semilinear isometry \(\phi\), and put \(E_0=N_E(\overline Q_0)\). Since \(\overline Q_0\) is characteristic in the Sylow \(p\)-subgroup of \(\Omega\), Sylow conjugacy gives \(E=\Omega E_0\). Thus, \(E/\Omega\cong E_0/\overline M\) with \(\overline M=E_0\cap\Omega\). Let \(b_A\) be the lift of \textup{Lemma~\ref{spind:unequal-field-power}} and \(b_R\) the lift on \(V_R\). Match the forms over \(\F_q\). Since \(b_A\oplus b_R\) and the global lift induce \(\phi\) on scalars in \(\F_q\), their quotient lies in \(O(V)\). Thus, the extensions on \(O(V)\) and \(B_Q\) evaluate on \(b_A\oplus b_R\) with its power in \(E\). On the ordinary covers, \(\alpha_N=\alpha_M=1\) and \(m_N=m_M=1\). For the induced automorphisms of \(N\), take a common section of \(E/\Omega\). \(\{\pm I\}\) acts by the volume character and \(z_0\) acts by \(1\). Hence, the descended factors for \(\succeq_c\) coincide.

Write \(B_Q=O_A\times O_R\) and \(B_Q^0=\overline M\) as in \textup{Proposition~\ref{spind:toral-natural-normalizer}}. Let \(\psi\in\Irr_{p'}(B_Q^0)\) have the chosen labels at \(B_Q^0\). By Clifford theory \citebyparen{Clifford1937}, any \(\widehat\psi\in\Irr(B_Q)\) above \(\psi\) has \(p'\)-degree since \([B_Q:B_Q^0]\) is a power of \(2\). By Proposition~\ref{spind:natural-fourth-parent}, the test on \(\widehat\psi\) reads the torus weights of \(\Pi\) and the label of \(\Theta_R\). The inverse bijection on \(B_Q\) gives the ordered cores \(\Lambda_{+0},\Lambda_{-0}\) from \(\Theta_R\). Then, over \(\Lambda_{\pm0}\), unpack \(\eta_\pm\) after dividing the negative label by \(\alpha\). If \(w>0\), unpack the quartic quotient over \(\rho\). Thus, the tests for \(Q(a,c)\) give the \hyperref[eq:spind-unequal-cut]{stated degree domain}.

Fix \(\Theta_R\) and order \(\Lambda_\pm\) by the cores \(\Lambda_{\pm0}\). Since each \(\Lambda_{\pm0}\) has distinct rows, the order of \(\Lambda_\pm\) is unique. Over \(SO(V_R)\), the two \(O_R\)-extensions differ by \(\det_R\). Since \(V_R\) has square Gram determinant, \(\det_R\) extends over \(\phi\) by \textup{Section~\ref{spind:rational-stabilizers}}. Thus, both orders on \(O_R\) extend over \(\phi\). In \textup{Lemma~\ref{spind:unequal-field-power}}, \(\eta_+,\eta_-,\eta_A\) give the scalars \(z_+,z_-,z_A\). By \citeby[Corollary~8.3]{SpinPan} and \textup{Section~\ref{spind:rational-stabilizers}}, \(h\) transposes \(\Lambda_-,\Lambda_{-0}\) and gives \(j\mapsto j+e\) on the negative cyclic labels. \(h\) fixes \(\eta_A\). Thus, the full-parent inverse at \(B_Q\) has both orientations of \(\Theta_R\).

By Clifford theory \citebyparen{Clifford1937}, the lifts of \(\psi\) form an orbit under \(\{1,\det,\nu,\det\nu\}\). On the inverse labels, \(\det\) transposes the rows of \(\Lambda_+,\Lambda_-\) and \(\nu\) gives \((\Lambda_+,\Lambda_-)\mapsto(\Lambda_-,\Lambda_+)\). Since the \(\Omega\)-restrictions are irreducible and distinct, \(\psi\) determines the reconstructed character independently of \(\widehat\psi\). The packed parent restricts to \(\psi\). Thus, the comparison is bijective at \(N_N(Q_0)\).\qedhere
\end{proof}

\subsectionanchor{spind:mixed-core-flags-section}
In \textup{Proposition~\ref{spind:unequal-nondegenerate-parent}}, suppose that \(\Lambda_+,\Lambda_-\) have equal absolute defect \(2s\) and are nondegenerate. The core \(\Lambda_{-0}\) is degenerate and \(\Lambda_{+0}\) is nondegenerate. In the balanced case \(t=-1\), both cores are split of rank \(b>0\) with \(2\mid b\). Thus, we put \(\Lambda_{\pm0}\) on \(V_\pm\) for the dual involution \(t\). For \(-t\), the sign spaces are \(V_+,V_-\). Thus, the two orientations of the \(\operatorname{SO}(V)\)-parent differ by \(\nu\), which is trivial on \(\Omega(V)\). Hence, we keep the order \(V_-,V_+\) until restriction to \(\Omega(V)\).
Over \(\F_q\), we write \(J=\operatorname{GSO}(V),\allowbreak\; K=\operatorname{SO}(V),\allowbreak\; X=\Omega(V),\allowbreak\; O=O(V)\) and \(E=\operatorname{GO}(V)\). By \textup{Section~\ref{spind:rational-stabilizers}}, the regular parent on \(J\) and the ordered parent on \(O\) have equal restrictions to \(K\). Thus, in the flag with partition \(2\xi\), the \hyperref[eq:orthogonal-folded-multiplicity]{folded formula at \(2\xi\)} gives their common constituent on \(X\).

\begin{proposition}[The oriented constituent in the doubled-partition flag]
\label{spind:mixed-oriented-flag}\leavevmode\hypertarget{work-D331}{}
Let \(V_+\) be split of rank \(b\ge2\) with nondegenerate unipotent label \(H\). Suppose that \(H\) on the adjoint group extends to \(\operatorname{GO}(V_+)\langle F\rangle\) trivially on scalars and \(\mathcal H_p\) fixes that extension. For each \(\xi\ne\varnothing\) degenerate on \(V_-\), the natural parent extends to \(E\langle F\rangle\), is trivial on scalars \(zI\) and restricts irreducibly to \(X\). If the graph extension of \(H\) has values in \(\Q\), so does the extension on \(O\).
\end{proposition}
\begin{proof}
On the orthogonal quotient \(V_+\), we choose the extension \(\widehat H\) of \(H\). On the linear factor take \((\eta_q\circ\det)U_{2\xi}\). After induction to \(E\langle F\rangle\), we obtain a module \(Y\). By Witt transitivity of \(O\) on the flags, \(Y|_O=F_{2\xi}(h)\) with \(h=\widehat H|_{O(V_+)}\). By the \hyperref[eq:orthogonal-folded-multiplicity]{folded formula at \(2\xi\)}, the constituent \(\chi_B\) on \(X\) has multiplicity \(1\). Its \(K\)-parent is the common restriction from \(J\) by \textup{Section~\ref{spind:rational-stabilizers}}. Since \(E\langle F\rangle\) fixes \(\chi_B\), the unique constituent of \(Y\) above \(\chi_B\) is its extension by \citeby[proof of Lemma~3.12]{FeitMS}. At \(zI\), the quadratic value is \(\eta_q(z^{2|\xi|})=1\), and \(U_{2\xi}\) is unipotent. Thus, \(zI\) acts trivially on \(Y\).

On \(J\), the \(\chi_B\)-space affords a regular parent \(\varphi\). By \textup{Section~\ref{spind:rational-stabilizers}}, the other parent is \(\varphi(\eta_q\circ m)\). Since \(F\) fixes \(\eta_q\), the value at semilinear \(g\) is \(\eta_q(m(g))\). This character is trivial on \(O\) and on scalars \(zI\), for which \(m(zI)=z^2\). Thus, multiplier twists of \(\widehat H\) trivial on scalars are characters of \(\F_q^\times/(\F_q^\times)^2\). The field extension of \(U_{2\xi}\) is rational. Hence, the \(\chi_B\)-space in \(Y\) is \(\mathcal H_p\)-invariant. If \(h\) has values in \(\Q\), the sole parent of \(\chi_B\) in \(Y|_O\) has values in \(\Q\).

For the residual labels used below, \(b\) is even. At \(b=2\), take \(H=1\) or \(\mathrm{St}\). The latter is realized on the top reduced homology over \(\Q\) of the building of \(\mathrm{SO}(V_+)\). Similitudes and \(F\) permute its isotropic flags, while \(zI\) fixes every simplex. Hence both choices extend rationally to \(\mathrm{GO}(V_+)\langle F\rangle\), trivially on scalars. For even \(b\ge4\) and \(t=-1\), use the graph and field operators on split adjoint \(D_b\) from \cite[\S\S7--8]{RSST}. Nondegeneracy makes \(H\) graph-invariant; inflate its extension to \(\mathrm{GO}(V_+)\langle F\rangle\). By \cite[Theorem~3]{SpinDuMa}, the graph extension is rational. The field extension is therefore \(\mathcal H_p\)-invariant, with rational character on \(O(V_+)\).\qedhere
\end{proof}


\subsectionanchor{spind:mixed-core-split-section}

\begin{proposition}[The opposite operators on the similitude group]
\label{spind:mixed-split-opposites}\leavevmode\hypertarget{work-D334}{}
Let \(q\equiv1\bmod4\) and \(V=T\oplus W\oplus T'\), with dual singular spaces \(T,T'\) of dimension \(l>0\). Take the hyperbolic pairs over \(\F_r\). Thus, on \(W\), we choose \(\Theta_R\) from {\rm Proposition~\ref{spind:mixed-oriented-flag}}, with \(\Theta_R(zI)=\Theta_R(1)\). Its field extension is \(\mathcal H_p\)-invariant. Take \(E,J,K,X\) from {\rm Section~\ref{spind:mixed-core-flags-section}}. Thus, in the stabilizer \(P\) of \(T\), the Levi coordinates on \(T,W,T'\) are \(g,y,\mu(y)g^{-\mathsf T}\).
Let \(U\) be unipotent for \(\mathrm{GL}_l(q)\) and take \(\psi,\xi,\lambda_b,\alpha_\sigma\) from {\rm Lemma~\ref{spind:equal-similitude-plane}}. With \(\Theta_R\) from {\rm Proposition~\ref{spind:mixed-oriented-flag}}, the quartic parent on \(E\) restricts irreducibly to \(X\). Its scalar character is \(\lambda_b^l\). Thus, its field extension has correction \(\alpha_\sigma(\mu(\,\cdot\,))^l\) on \(E\) and value \(1\) at the field generator \(\phi\).
\end{proposition}
\begin{proof}
On the Levi of \(P\), take the two sources
\[
 \beta_+(g,y)=\psi(\det g)(\xi\psi^{-1})(\mu(y))^l U(g)\otimes\Theta_R(y),
 \enspace
 \beta_-(g,y)=\psi(\det g)^{-1}\xi(\mu(y))^l U(g)\otimes\Theta_R(y).
\]
After inflation to \(P\), we write \(I_\pm=\operatorname{Ind}_P^E\beta_\pm\). Since \(\mu(zI)=z^2\), the scalar factors of \(\beta_\pm(zI)\) are \(\lambda_b(z)^l=(\xi^2\psi^{-1})(z)^l\). Both \(U,\Theta_R\) act trivially on \(zI\).

The Levi on \(W\) gives \(\mu,\det\), and \(\mathrm{GL}_l(q)\) gives \(\nu\). Thus, \(J,K,X\) each have one orbit on \(E/P\). The dual element \(s_J\) has ordered spaces for \(i,-i\) and ordered sign spaces on \(W\). Hence, the dual Levi contains \(C_{J^*}(s_J)^\circ\). By \citeby[\S4.7]{GeckMalle}, the relevant irreducibles are \(I_\pm|_J\). On \(i,-i\), the connected factor maps trivially into \(\langle z_0\rangle\). Thus, among \(J/K\)-twists only the dual scalar \(-1\) keeps the series of \(I_\pm|_J\). By \textup{Section~\ref{spind:rational-stabilizers}}, \(-1\) exchanges the degenerate choices on \(W\). On \(K\), the twist by \(\nu\) exchanges the symbols on \(W_+,W_-\), of distinct degeneracy. Hence, by \citeby{Clifford1937}, \(I_\pm|_K,I_\pm|_X\) are irreducible.

Let \(w\) exchange \(T,T'\) in the chosen coordinates and fix \(W\) pointwise. Then, \(w^2=1\) over \(\F_r\). On the Levi, \(g\) goes to \(\mu(y)g^{-\mathsf T}\), with determinant \(\mu(y)^l(\det g)^{-1}\). Thus, conjugation by \(w\) exchanges the scalar factors of \(\beta_\pm\). Take \(S_U\) for inverse transpose \(\gamma\), with \(S_U^2=I\) and the field operator \(F_U\). If \(U\) has partition \(\lambda\), the rational flag module for \(\lambda\) has \(K_{\lambda\lambda}=1\). Thus, \(U\) and \(F_U\) have a model over \(\Q\). By \citeby[proof of Theorem~D]{RSST}, the adjoint type \(A\) character extends across \(\langle\gamma,\phi\rangle\). Thus, \(S_U F_U=F_U S_U\), independently of their scalar choices. If \(l=1\), set \(S_U=I\). If \(l=2\), take the inverse transpose representative in \(\mathrm{PGL}_2(r)\). If \(l>2\), the pinned graph correction for \(S_U\) is over \(\F_r\), with central square acting trivially on \(U\). If \(r\equiv3\bmod4\), \(q\) is a square. Hence, on \(\mathrm{PGL}_l(q)\), \citeby[Theorem~3]{SpinDuMa} gives a rational graph extension \(\widehat U\). Induce \(U\) over \(\Q\) to the graph group \(A\). Thus, the central idempotent \(e_{\widehat U}\) projects onto a summand of type \(\widehat U\). Thus, \(S_U\) is rational when \(r\equiv3\bmod4\).

Write \(U_P\) for the unipotent radical of \(P\). In left-covariant induction define \(A_\pm:I_\pm\to I_\mp\) by \((A_\pm f)(x)=\sum_{v\in U_P}(S_U\otimes1)f(wvx)\). Hence, conjugation by \(w\) on the Levi and reindexing \(U_P\) give covariance under \(P\). Thus, \(A_\pm\) intertwine right translations. By \citeby[Corollary~1.6]{IsaacsCT}, \(A_\mp A_\pm\) are scalar. Evaluate at \(1\) on a function supported on \(P\). Since \(wU_Pw^{-1}\cap P=1\), the condition \(wv'wv\in P\) gives \(v'=1\). Hence, \(S_U^2=1\) gives \(A_\mp A_\pm=|U_P|I=q^M I\), where the radical \(U_P\) has \(l\dim W\) cross coordinates and \(l(l-1)/2\) skew coordinates, so \(M=l\dim W+l(l-1)/2\). Thus, the operator \(B\) on \(I_+\oplus I_-\) with blocks \(q^{-M/2}A_\pm\) satisfies \(B^2=I\).

Put \(a_r=(r-1)/2\bmod2\). On \(I_+\oplus I_-\), let \(F\) act by inverse Frobenius on \(x\) and by the field operators of \(U,\Theta_R\) on values. Then, \(F^f=I\), and \(F\) exchanges \(I_\pm\) when \(a_r=1\) by \(\xi^{r-1}=\psi^{-1}\). Since \(F(w)=w\), \(F(U_P)=U_P\) and \(S_U F_U=F_U S_U\), \(BF=FB\). Hence, \(\Phi=B^{a_r}F\) acts on \(I_+\), and \(\Phi^f=I\) since \(2\mid a_rf\).
Given \(\sigma\in\mathcal H_p\), we let \(\sigma(i)=i^{(-1)^{a_\sigma}}\) and put \(\alpha_\sigma=(\xi^\sigma/\xi)\psi^{a_\sigma}\). Thus, coefficient action on \(\beta_\pm\) exchanges the sources when \(a_\sigma=1\) and contributes \(\alpha_\sigma^l\circ\mu\). Take \(C\) given by coefficient action on \(U,\Theta_R\) and multiplication by \(\alpha_\sigma(\mu(x))^{-l}\) on the argument \(x\). The scalar corrects covariance at \(P\), and \(CR(y)=\alpha_\sigma(\mu(y))^lR(y)C\) for right translation \(R(y)\). Since \(\alpha_\sigma\) is fixed by the \(r\)-power map, \(CF=FC\). If \(a_r=1\), \(q^{M/2}\) and \(S_U\) are rational and \(\mu(wv)=1\) for \(v\in U_P\). Hence, \(CB=BC\) when \(a_r=1\). Thus, \(B^{a_\sigma}C\) acts on \(I_+\), satisfies \(B^{a_\sigma}C\,\Phi=\Phi\,B^{a_\sigma}C\) and has correction \(\alpha_\sigma^l\circ\mu\) on \(E\). If \(a_r=0\), this follows from \(CF=FC\) and \(BF=FB\) with \(\Phi=F\).\qedhere
\end{proof}

\subsectionanchor{spind:mixed-core-unitary-section}

\begin{lemma}[The two improper-coset extensions]
\label{spind:mixed-unitary-sign}\leavevmode\hypertarget{work-D343}{}
Let \(q\equiv3\bmod4\), so \(r\equiv3\bmod4\) and \(2\nmid f\). On the Hermitian space \(V_4\) of dimension \(l\) over \(\F_{q^2}\), take the trace form. Then, \(t\) acts on \(V_4\) by multiplication by \(i\). Thus, Frobenius exchanges the geometric \(i,-i\) eigenspaces. Thus, on the separate factor \(W\), take the same degenerate choice on \(W_-\).
On \(W\), take the parent \(\Theta_R\) of {\rm Proposition~\ref{spind:mixed-oriented-flag}}. For \(V_4\) and any unitary partition \(\rho\), the oriented character \(\chi_K\) restricts irreducibly to \(X\). Both extensions to \(O\) have values in \(\Q\) and are \(J\)-invariant. With prime-field generator \(\phi\), each extends rationally to \(O\langle\phi\rangle\). At the natural volume \(\omega\), the scalar is \((-1)^{l l_2}\).
\end{lemma}
\begin{proof}
The dual unitary factor for \(J\) is connected, so its map into \(\langle z_0\rangle\) is trivial. The possible nontrivial \(J/K\)-twist exchanges the degenerate choices on \(W_-\) by \textup{Section~\ref{spind:rational-stabilizers}}. On \(K\), the \(\nu\)-twist exchanges the sign spaces of \(W\), with distinct symbols. Thus, \(\chi_K\) and \(\chi_K|_X\) are irreducible by \citeby{Clifford1937}. Next, choose \(s\) to be a graph reflection on \(W_+\) with \(s|_{V_4}=I\). Its Clifford lift centralizes \(\operatorname{vol}(W_-)\) and the even lift on \(V_4\). The nondegenerate symbol on \(W_+\) is \(s\)-invariant. \(\phi(s)=s\) since \(s\) is over \(\F_r\). Hence, the \(J\)-parent is \(s\)-invariant and extends to \(E\) across \(E/J\) of order \(2\). Its restriction to \(O\) is an extension of \(\chi_K\) invariant under \(J\). Its determinant twist on \(O\) is also \(J\)-invariant.

An odd coefficient power gives \(t\mapsto t\) or \(t^{-1}\). Coordinate conjugation on \(V_4\) inverts multiplication by \(i\) and has determinant \((-1)^l\). If \(l\) is odd, compose it with \(s\) to get determinant \(1\). This isometry fixes the labels on \(W\) and the partition on \(V_4\). The lift \(\widetilde t\) to the dual of \(J\) may acquire a central scalar \(z\). Thus, the multiplier twist for \(z\) is trivial on \(K\). By \citeby[Theorem~1.1]{SpinSFTV} on \(J\), the character \(\chi_K\) takes values in \(\Q\). The prime-field model of \(V_4\) and \(W\) gives \(\chi_K^\phi=\chi_K\).

In \(\mathbf K\), we let \(\mathbf L\) stabilize the opposite geometric \(l\)-spaces \(T,T'\) in \(V_4\). Let \(\mathbf U\) be the unipotent radical at \(T\). Then, the Levi \(\mathbf L\) is rational and \(M=\mathbf L^{F_q}=\mathrm U_l(q)\times\mathrm{SO}(W)\). The reflection \(s\) normalizes \(\mathbf U,M\), and \(\phi(s)=s\) and \(s^2=1\). Hence, \(M\rtimes\langle s\rangle=\mathrm U_l(q)\times O(W)\). Take \(\widehat\Theta_R\) on \(O(W)\) from \textup{Proposition~\ref{spind:mixed-oriented-flag}} with values in \(\Q\). On \(\mathrm U_l(q)\), twist the unipotent character for \(\rho\) by the quartic determinant character \(\tau\). Thus, the tensor \(\widehat\beta\) has values in \(\Q(i)\).

On the Deligne--Lusztig variety \(Y_{\mathbf U}\), we have \(k(ym)=(ky)m\) for \(k\in K\), \(m\in M\) and \(y\in Y_{\mathbf U}\). After conjugation by \(s\), we obtain an involution of \(Y_{\mathbf U}\) that induces \(s\) on both actions. Hence, on \(H_c^j(Y_{\mathbf U})\otimes_M\widehat\beta|_M\), pair this involution with \(s\) on \(\widehat\beta\). This gives a virtual \(O\)-character \(Z\) by the alternating sum. To evaluate \(Z(xs^\epsilon)\), apply the averaging idempotent for \(M\). Thus, each product has one \(\widehat\beta\)-trace on \(Ms^\epsilon\) and one Lefschetz number on \(Y_{\mathbf U}\). Since the action is by \((K\times M)\rtimes\langle s\rangle\), the Lefschetz number on \(Y_{\mathbf U}\) is integral by \citeby[Proposition~3.3]{ExcDLTrace}. Consequently, \(Z\) has values in \(\Q(i)\) by \citeby[proof of Proposition~4.16]{FeitMS}. By Wonenburger's factorization theorem, \(g\in O\) is conjugate to \(g^{-1}\) in \(O\). Thus, \(Z(g)\in\Q(i)\cap\mathbb R=\Q\).

The restriction \(Z|_K\) is the signed Lusztig induction of \(\widehat\beta|_M\). Since \(i,-i\) are distinct, the dual centralizer of \(t\) fixes \(T,T'\) individually. Its paired odd reflections on \(W\) lie in the Levi factor \(\mathrm{SO}(W)\). Thus, \(C_{\mathbf K^*}(t)\le\mathbf L^*\), and \citeby[Theorem~3.3.22]{GeckMalle} gives \(Z|_K=\pm\chi\) for \(\chi\in\Irr(K)\). On the Levi of \(J\), lift both factors with multiplier \(\mu\). The character \(\tau\) of \(\ker N_{\F_{q^2}/\F_q}\) extends to \(\F_{q^2}^\times\). Since \(N(\F_{q^2}^\times)=\F_q^\times\), the similitudes of \(V_4\) are generated by scalars and \(\mathrm U_l(q)\). Thus, the unipotent character inflates from \(\mathrm{PU}_l(q)\). Tensor with the parent on \(\operatorname{GSO}(W)\). By Jordan decomposition on \(J\), we obtain the marked labels on \(W\) and partition \(\rho\) on \(V_4\). By \citeby[Corollary~3.3.25]{GeckMalle}, the signed induction \(Z|_K\) has the \(J\)-Levi labels. The \(J\)-parent restricts irreducibly to \(K\), so \(\chi=\chi_K\).

Since \(Z|_K=\pm\chi_K\), Proposition~\ref{exc:bridge} gives a rational extension of \(\chi_K\) to \(O\). Its determinant twist is rational as well. Since \(f\) is odd, both extensions are \(\phi\)-invariant. On \(O\langle\phi\rangle\), \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses} gives unique real extensions over \(O\), with values in \(\Q\).
Take the split torus coordinates on \(W_+,W_-\) with characters \(1,\eta_q\), and \(l\) anisotropic coordinates of order \(q+1\) on \(V_4\). By \citeby[Proposition~2.7(i)]{SpinSFT}, the scalar on \(\omega\) is the torus value at \(-I\). Since the rank of \(W_-\) is even, its value is \(1\). Hence, the quartic coordinates give \((-1)^{l(q+1)/4}=(-1)^{l l_2}\).\qedhere
\end{proof}


\subsectionanchor{spind:independent-endpoints-section}
Let \(2s_+,2s_-\) be the absolute defects of \(\Lambda_+,\Lambda_-\). On the negative space \(W_-\) of rank \(b\), the quadratic torus character at \(-I\) is \((-1)^{b r_q+s_-}\). Indeed, each split plane gives \(\delta=(-1)^{r_q}\), and an anisotropic plane gives \((-1)^{r_q+1}\). Thus, we choose \(s_-\bmod2\) anisotropic planes in \(W_-\). On \(W_+\), at \(-I\), we obtain scalar \(1\). Hence, with \(l\) quartic coordinates, the scalar at \(\omega\) is \phantomsection\label{eq:spind-independent-volume}\((-1)^{b r_q+s_-+l l_2}\). By \textup{Lemma~\ref{spind:mixed-unitary-sign}}, the torus value at \(-I\) gives this scalar also for \(s_+\ne s_-\).


\subsectionanchor{spind:same-type-field-section}

\begin{lemma}[Transport of the endpoint field character]
\label{spind:common-field-character}\leavevmode\hypertarget{work-D354}{}
Let \(C_f\) be a field quotient with \(2\mid f\).
Let \(U_*\in\Irr(\widehat G_*)\) extend the rational field-stable \(\theta_*\in\Irr(G_*)\), with \(\widehat G_*/G_*\cong C_f\). Thus, for \(\sigma\in\mathcal H_p\), we put \(U_*^\sigma=U_*k_\sigma\) with \(k_\sigma\in\Irr(C_f)\). Next, for a line or plane \(L_i\), take the marked induction \(R_i\) with rational field-stable linear label \(\lambda_i\). Suppose that \(\chi_i\) is stable of multiplicity \(1\) and \(\chi_i^\sigma=\chi_i\). Then, its field extension \(U_i\) satisfies \(U_i^\sigma=U_i k_\sigma\) with \(k_\sigma\) inflated from \(C_f\). The split quartic induction \(R_{\rm sp}\) of {\rm Proposition~\ref{spind:mixed-split-opposites}} also gives \(k_\sigma\).

Suppose that \(f\) is even and \(\chi_1,\chi_2\) are full isometry parents over \(s_i\) with \(s_i^4=1\) as in {\rm Proposition~\ref{spind:natural-fourth-parent}}. For ordered rows \(X,Y\), take signed defect \(|X|-|Y|\). If \(d_{1,+}=d_{2,+}\) and \(d_{1,-}=d_{2,-}\), \(\chi_1,\chi_2\) have extensions \(U_1,U_2\) with the same \(k_\sigma\) on \(C_f\), for any quartic partitions \(\lambda_1,\lambda_2\). If \(2\mid d=\operatorname{ord}_p(q)\), each \(\chi_i\) has an extension \(\widehat\chi_i\) fixed by \(\mathcal H_p\) for any signed defects \(d_{i,+},d_{i,-}\).
\end{lemma}
\begin{proof}
By Clifford theory \citebyparen{Clifford1937}, the extensions of \(\theta_*\) are \(U_*\lambda\) for \(\lambda\in\Irr(C_f)\), so \(k_\sigma\) is unique.
Induction commutes with Galois transport and with tensoring by \(k_\sigma\) inflated from \(C_f\).
Thus, Corollary~\ref{red:twisted-extraction} gives \(U_i^\sigma=U_i k_\sigma\) on every stable multiplicity-one constituent.

For \(\gamma\in\{1,\eta_q\}\), use the line induction
\(U_\gamma\) and its adjoint \(D_\gamma\) from
Section~\ref{spind:line}.
Proposition~\ref{spind:onehook} supplies every multiplicity-one
successor; Lemma~\ref{spind:marking-reverse-hook} includes the first
split plane and preserves the field extension on the selected summand.

\hypertarget{spind-full-isometry-field}{}Let \(\Theta\in\Irr(O(V))\)
be rational-valued and let \(\phi\) be an \(r\)-semilinear isometry.
Such an isometry exists since the quadratic form \(Q^{(r)}\)
has the dimension and discriminant of \(Q\).
For \(x=su=us\), choose \(j\) prime to \(|x|\) with
\(j\equiv r\pmod{|s|}\) and \(j\equiv1\pmod{|u|}\).
Then \(\phi x\phi^{-1}\) and \(x^j\) have the same elementary
divisors. On the \(\pm1\)-primary spaces their forms have the same
dimensions and discriminants, since \(r\) is odd.
By \cite[\S2.6, pp.~38--39]{SpinWall}, they are conjugate in
\(O(V)\). Rationality gives
\(\Theta(\phi x\phi^{-1})=\Theta(x^j)=\Theta(x)\).
Thus \(\Theta^\phi=\Theta\), including nonsplit forms and
\(\phi^f\ne1\).

At signed defect \(d_0\), subtract \(0,1,\ldots\) from the increasing rows \(X,Y\) to get \(\lambda_X,\lambda_Y\). Thus, \(\lambda_X=\lambda_Y=\varnothing\) at the smallest symbol \(\Lambda_{d_0}\), of rank \(d_0^2/4\). Simultaneous shifts give all representatives of \(\Lambda_{d_0}\). Hence, \(d_+,d_-\) give one parent \(\Theta_*\) on the smallest sign spaces \(W_*\), with quartic rank \(0\). By \textup{Lemma~\ref{spind:involution-residual-rational}}, \(\Theta_*\) is rational. Hence, \(\Theta_*^\phi=\Theta_*\). Take \(U_*\) on the field group of \(W_*\). If \(W_*=0\), take \(U_*=1\). Given \(\epsilon\in\{+,-\}\), let \(\lambda_{\epsilon,1},\lambda_{\epsilon,2}\) be the row partitions of \(\Lambda_\epsilon\). Thus, recover \(\Lambda_\epsilon\) by line induction. At step \(i\), the character \(\Theta_i\) is rational and \(\Theta_i^\phi=\Theta_i\). By \textup{Proposition~\ref{spind:onehook}}, its multiplicity is \(1\). For the added plane \(H\), we extend \(\phi_W\) by coordinate Frobenius on \(H\). If \(\phi_W^f=a\), \(\phi_{W\oplus H}^f=a\oplus1_H\). Thus, for either form of \(W\), both paths carry \(k_\sigma\) from \(U_*\).

\hypertarget{spind-fourth-cusp-field}{}Suppose now that \(d\) is even, and put \(S_*=\mathrm{SO}(W_*)\).
With zero factors omitted, the minimal sign symbols are the cuspidal endpoints of Lemma~\ref{spind:marking-cusp-field}.
If \(W_*\ne0\), at least one defect is nonzero, so transposition by \(\det\) moves \(\Theta_*\).
Thus, \(\chi_*=\Theta_*|_{S_*}\) is irreducible by Clifford theory and cuspidal by that lemma.
We construct \(U_*\) with \(k_\sigma=1\).

If \(\dim W_*>2\), then \(s^2=1\) and \(s\) is quasi-isolated by \citeby[\S10.1]{SpinSFT}. Given \(S_*\), take the generalized Gelfand--Graev character \(\Gamma\) from \citeby[proof of Theorem~10.8]{SpinSFT}, with \(\langle\Gamma,\chi_*\rangle=1\). By \citeby[proof of Proposition~10.4]{SpinSFT}, each part \(\lambda_j\) is odd. Hence, the nilpotent element \(X\) has an even grading. Let \(P_X\) be its parabolic and \(U\) the radical with weights at least \(2\). Take a nontrivial additive character \(\psi\) of \(\F_r\) and put \(c(u)=2(u-1)(u+1)^{-1}\). Thus, the linear character is \(\theta_X(u)=\psi(\operatorname{Tr}_{q/r}\operatorname{tr}(Xc(u)))\). By the multiplicity in \(\Gamma=\operatorname{Ind}_U^{S_*}\theta_X\), the space \(\mathcal L=\operatorname{Hom}_U(\theta_X,\Theta_*)\) has dimension \(1\). 

Write the graded orthogonal space as \(W_*=\bigoplus_h(V_h\otimes M_h)\), where \(V_h\) has basis \(x_0,\ldots,x_{2h}\), shift \(Xx_j=x_{j+1}\), \(Xx_{2h}=0\), and antidiagonal form \((-1)^j\).
Choose a diagonal reference form on \(M_h\) over \(\F_r\).
Represent its actual discriminant over \(\F_q\) by \(\epsilon_h=1\) or the sign change on one reference vector \(e_h\); in the latter case, a fixed vector \(ze_h\) satisfies \(z^q=-z\), with \(z^2\) nonsquare in \(\F_q\).
Dimension and discriminant identify these models with the actual multiplicity spaces, including repeated block lengths and a single sign space.
The resulting full isometry transports the construction to \(W_*\), since \(\chi_*\) extends to \(O(W_*)\).

With \(w=\prod_h\epsilon_h\), let \(b\) act by coordinate \(r\)-Frobenius. Thus, \(bw=wb\) and \(bX=Xb\). \(b\) fixes \(\psi\circ\operatorname{Tr}_{q/r}\). On the \(wF_q\)-fixed space, \(b^f=w^{-1}\), and \(w^{-1}\) acts on \(\mathcal L\) by \(\omega\in\{1,-1\}\). Put \(k=\operatorname{ord}_p(r)\). Since \(d=k/\gcd(k,f)\) is even, \((\mu_k)^f=\mu_d\) contains \(\omega\). In \(\mu_k\), we choose \(A\) with \(A^f=\omega\). In any extension of \(\Theta_*\), the \(b\)-eigenvalue on \(\mathcal L\) has \(f\)-th power \(\omega\). Thus, a twist from \(\Irr(C_f)\) gives the eigenvalue \(A\).

For \(\sigma(\zeta_r)=\zeta_r^a\), \(a\in\F_r^\times\), the isometry \(g_a:x_j\mapsto a^{j-h}x_j\) commutes with \(b,w\) and satisfies \(g_aXg_a^{-1}=aX\).
Hence, it carries \(\mathcal L\) to the line for \(\theta_X^\sigma\), where the \(b\)-eigenvalue is still \(A\).
Since \(A^\sigma=A\), comparison with \(U_*^\sigma=U_*k_\sigma\) gives \(k_\sigma(b)=1\).
For an anisotropic plane, use its norm model \(\F_{q^2}\) and \(b:z\mapsto z^r\), with \(b^f:z\mapsto z^q\).
The rational linear parent extends a torus character \(\xi^2=1\); normalize its \(b\)-value to an \(f\)-th root of \(\Theta_*(b^f)\in\{1,-1\}\) in \(\mu_k\).
This gives the same fixed extension. At \(W_*=0\), take \(U_*=1\).
The ordinary-hook paths therefore give fixed extensions of \(\Theta_\Lambda\), including equal rows.

Now add a quartic partition \(\rho\) of size \(l>0\).
Since \(f\) is even, \(i\in\F_q\).
Take the two sources
\(Z_\pm\boxtimes Y\), where
\(Z_\pm=(\psi^{\pm1}\circ\det)U_\rho\), \(|\psi|=4\), and
\(Y\) is the full-isometry parent on the residual space \(W\).
Their inductions from the stabilizer of a singular \(l\)-space
are the parents constructed in the proof of
Lemma~\ref{spind:rational-fourth-parents}.
For \(W=0\), use its two special-orthogonal classes and induce
to \(O(V)\); for \(W\ne0\), the residual reflection gives the
full-isometry parent. The ordered sign labels stay those of \(Y\).

Use the opposite operators of Proposition~\ref{spind:mixed-split-opposites}, acting trivially on \(W\), with \(B^2=1\) and \(BF=FB\). Write \(R\) for the group action on the induction.
For \(\phi_W^f=a_W\), their field operator satisfies \(F^f=R(a_W)\).
Put \(\Phi=B^{a_r}F\), \(C'=B^{a_\sigma}C\), with the exponents from that proof.
On \(O(V)\), the similitude multiplier is \(1\), so the residual relation is \(CF=k_\sigma(F_r)FC\).
If \(a_r=1\), the exchange normalization is rational and \(CB=BC\); if \(a_r=0\), no such commutation is needed.
Thus, \(C'\Phi=k_\sigma(F_r)\Phi C'\).
Since \(f\) is even, \(\Phi^f=R(a_W)\), retaining the actual field power and the same \(k_\sigma\).
An inner isometry correction has \(k_\sigma(g)=1\), so it preserves both conclusions.
\qedhere
\end{proof}


\subsectionanchor{spind:opposite-types-section}
\begin{lemma}[The split and anisotropic rank-one pair]
\label{spind:opposite-rank-one}\leavevmode\hypertarget{work-D357}{}
Write \(S\) for the spin image. Given \(I(1,1)\) of opposite types, we let \(\chi_1,\chi_2\in\Irr(S)\) be the two orientations. Then, each \(\chi_i\) has a rational isometry model \(M_i\) and a rational field model with \(a^f=\gamma\). The graph \(\gamma\) has order \(2\) on the minus space \(V_-\) of dimension \(4\). Thus, for the negative split plane \(P_{\rm sp}\), the scalar at \(-I\) is \(\delta\). On the anisotropic plane \(P_{\rm an}\), it is \((-1)^{(q+1)/2}\).
\end{lemma}
\begin{proof}
Put \(k=\F_{q^2}\) and take the Hermitian \(2\times2\) matrix model \(H\) of \(V_-\) with form \(\det H\). Then, \(S=\mathrm{PSL}_2(k)\) acts by \(H\mapsto xHx^{q,\mathsf T}\). Over \(k\), take the rational function space \(\mathcal R\) of \textup{Lemma~\ref{spind:equal-principal}} with the quadratic character \(\eta_k\). Write \(\pi\) for the action on \(\mathcal R\). Since \(\eta_k(-1)=1\), its restriction to \(\mathrm{SL}_2(k)\) factors through \(S\). A singular line \(L\) is spanned by \(vv^{q,\mathsf T}\). The stabilizer acts on \(L\) with scalar \(\operatorname{N}_{k/\F_q}(b)\) at diagonal entry \(b\). Thus, its quadratic character is \(\eta_k(b)\), the source for negative split \(L\).

For the unnormalized kernel \(A\) over \(k\), by \textup{Lemma~\ref{spind:equal-principal}}, \(A^2=q^2I\) and \(A\pi(g)=\pi(g)A\) for \(g\in\mathrm{SL}_2(k)\). Since \(A\) has zero diagonal, the rational eigenspaces \(E_\pm=\ker(A\mp qI)\) have dimension \((q^2+1)/2\). Let \(B_k\) be a Borel subgroup of \(\mathrm{SL}_2(k)\), with Weyl representative \(w\). Since \(\eta_k^{-1}=\eta_k\), \citeby[Problem~5.6]{IsaacsCT} gives contribution \(1\) from each of \(B_k,B_kwB_k\). Thus, \(\dim\operatorname{End}_{S}(\mathcal R)=2\) and \(E_+,E_-\) give distinct irreducibles. The \(r\)-power permutation \(a\) satisfies \(aA=Aa\). Given \(x\) of nonsquare determinant in \(k^\times\), the determinant rule gives \(\pi(x)A=-A\pi(x)\).

Thus, the transpose \(\gamma\) of \(H\) induces the \(q\)-field action on \(\mathrm{PSL}_2(k)\). \(\det(\gamma|_{V_-})=-1\), and \(-I\) represents the nontrivial \(\mathrm{SO}/\Omega\) coset. Hence, the orders give
\(O_4^-(q)=\bigl(\mathrm{PSL}_2(k)\rtimes\langle\gamma\rangle\bigr)\times\langle-I\rangle.\)
On \(E_\pm\), take the \(r\)-power permutation for \(a\) and \(a^f\) for \(\gamma\). For the ordered negative plane \(P_-\), let \(\eta_{T_-}\) be quadratic on its torus \(T_-\). Thus, at the volume, choose \(\eta_{T_-}(-1)=\delta\) or \((-1)^{(q+1)/2}\) for \(P_{\rm sp}\) or \(P_{\rm an}\), respectively. Thus, \(E_\pm\) have isometry models with \(a^f=\gamma\). The nonsquare determinant of \(x\) has nonsquare norm multiplier over \(\F_q\). Thus, \(\pi(x)E_+=E_-\). At equal ranks \(P_{\rm sp},P_{\rm an}\) have distinct types over \(\F_q\).\qedhere
\end{proof}\begin{theorem}[All pairs of nondegenerate original symbols]
\label{spind:unequal-every-nondegenerate}\leavevmode\hypertarget{work-D363}{}
Let \(N=\mathrm{Spin}_{2n}^{\epsilon}(q)\) for odd \(q\), with \(n=2a+c\ge5\) and \(c\ge1\). Let \(p\) be odd with \(p\nmid q\) and \(p\mid|N|\). Suppose that \(\chi\) has separately rational form \(Q(a,c)\) with \(z_0\in\ker\chi\). Suppose that the original symbols \(\Lambda_+,\Lambda_-\) are nondegenerate. On the {\rm \hyperref[eq:spind-unequal-cut]{degree domain \(\mathcal D_{\rm uneq}\)}}, we have that the \(\mathcal H_p\)-comparison \(\succeq_c\) holds at \(N_N(Q_0)\) for either period \(\epsilon_{\rm tor}\), every \(f\) and every admissible pair \(C_+,C_-\).
\end{theorem}
\begin{proof}
Write \(q=r^f\) with \(r\) prime and \(d=\operatorname{ord}_p(q)\). If \(\Lambda_+=\Lambda_-\), we apply \textup{Theorem~\ref{spind:equal-all}}. Suppose that \(\Lambda_+\ne\Lambda_-\) as unordered symbols. By \textup{Proposition~\ref{spind:natural-fourth-parent}}, \(I\) pairs parents on \(O(V)\) with parents on \(B_Q=O_A\times O_R\). On \((\Lambda_+,\Lambda_-)\), the twist by \(\varepsilon_{\det}\) gives \((\Lambda_+^{\mathsf t},\Lambda_-^{\mathsf t})\) and the twist by \(\varepsilon_{\rm sp}\) gives \((\Lambda_-,\Lambda_+)\) by \citeby[Corollaries~8.13 and~8.14]{SpinPan}. Thus, \(\Theta\) is moved by \(\varepsilon_{\det},\varepsilon_{\rm sp},\varepsilon_{\det}\varepsilon_{\rm sp}\). By \citeby{Clifford1937}, the restrictions \(\chi_G,\chi_B\) to \(\Omega(V),B_Q^0=B_Q\cap\Omega(V)\) are irreducible. Hence, the inverse \(I\) descends to \(\chi_G,\chi_B\).
By \citeby[Corollary~8.3]{SpinPan}, a nonsquare similitude \(g\) gives \((\Lambda_+,\Lambda_-)\mapsto(\Lambda_+,\Lambda_-^{\mathsf t})\). On the negative torus weight \(\omega_-\), the action \(h\) shifts each cyclic label by \(e\), and \(h\) acts on \(C_-\) as in \textup{Section~\ref{spind:rational-stabilizers}}. Since \(\Lambda_\pm^{\mathsf t}\ne\Lambda_\pm\), the action of \(g\) moves both \(\chi_G,\chi_B\). Thus, this includes \(W_-=0\) or \(W_+=0\) and \(u_+\ne u_-\).

Let \(\Theta\) be a full isometry parent on \(W\), taking \(\Theta=1\) if \(W=0\). Otherwise, Lemma~\ref{spind:rational-fourth-parents} gives \(\Q(\Theta)=\Q\). By \textup{Lemma~\ref{spind:common-field-character}}, \(\Theta^\phi=\Theta\) for each semilinear isometry \(\phi\) that induces \(r\)-Frobenius. Since \(C_f\) is cyclic, \(\Theta\) extends by \citeby[Corollary~11.22]{IsaacsCT}. If \(2\nmid f\), \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses} gives the unique real extension \(U_{\rm real}\) with values in \(\Q\).

The active counts \(u_+,u_-,w\) include the boundary \(\mathcal B_{\rm uneq}\) of \textup{Proposition~\ref{spind:unequal-cut}}. Thus, on \(T=\prod_iT_i\), take the ordered weight \(\vartheta\) of multiplicities \(u_+,u_-,w\). On \(V_i^+\), choose \(K_i\) and its trace dual \(K_i^\vee\). On \(V_j^-\), we choose \(L_j/K_j\) quadratic with \(Q_j(x)=\operatorname{Tr}_{K_j/\F_q}(\operatorname{N}_{L_j/K_j}(x))\). Then, we let \(b:x\mapsto x^r\) on the field coordinates. Thus, rotations \(\rho_i\), split inversions \(\iota_i\) and block permutations \(\varpi\) satisfy \(b\rho_i=\rho_i b\), \(b\iota_i=\iota_i b\) and \(b\varpi=\varpi b\). On \(V_i\), the power \(b^f\) is the \(q\)-rotation \(r_{q,i}\) of order \(d=e\) or \(d=2e\). In \(O_A\), we find stabilizer \(I_{\rm rel}=T\rtimes W_\vartheta\) for \(\vartheta\). The sign colours have cycles \(C_{2e}\) and the quartic inertia has cycles \(C_e\). The block permutations in \(W_\vartheta\) fix the colours.

If \(b\) inverts the quartic weight \(\vartheta_4\), we choose \(j\) to invert each quartic coordinate \(T_i\) and act trivially on \(T_+,T_-\). Otherwise, we set \(j=1\). Thus, \(jb\) fixes \(\vartheta\) and \((jb)x=x(jb)\) for \(x\in W_\vartheta\). The power \((jb)^f\) lies in \(Z(W_\vartheta)\) with order dividing \(d\). Indeed, in positive period \(r_{q,i}\) has order \(e\). If \(j\ne1\) in that period, \(r\equiv3\bmod4\) and \(q\equiv1\bmod4\). Hence, \(j^f=1\). If \(t=-1\), the quartic inversion is \(\iota_{\rm quart}=r_{q,\rm quart}^{\,e}\). Write \(\rho((jb)^f)=sI\) for the relative representation \(\rho\), including the complement character \(\varepsilon_{\rm sp}\) on the negative colour. Since \(s\in\mu_d\), the \(f\)-power map from \(\mu_{\operatorname{ord}_p(r)}\) gives \(\xi\) with \(\xi^f=s\). Thus, we extend \(\rho\) to \(\widehat\rho\) with \(\widehat\rho(jb)=\xi I\). Induction from \(\langle I_{\rm rel},jb\rangle\) to \(\langle O_A,b\rangle\) gives \(\widehat\Pi_{\rm act}|_{O_A}=\Pi_{\rm act}\), irreducible on \(O_A\) by the inertia construction. Since \(2e,\operatorname{ord}_p(r)\mid p-1\), the relative labels \(\eta\) and \(\xi\) are fixed by \(\mathcal H_p\). If \(\sigma\in\mathcal H_p\) inverts \(\vartheta_4\), take the quartic inversion \(j_\sigma\), and otherwise take \(j_\sigma=1\). Then, \(\vartheta^\sigma=\vartheta^{j_\sigma}\). \(j_\sigma\) centralizes \(jb\) and \(W_\vartheta\). Thus, \(\widehat\rho^\sigma\simeq\widehat\rho^{j_\sigma}\). Hence, \(\widehat\Pi_{\rm act}^\sigma=\widehat\Pi_{\rm act}\) on \(\langle O_A,b\rangle\).

Let \(U_G,U_R\) extend \(\Theta_G,\Theta_R\) to the semilinear groups \(\widehat G,\widehat R\). The action on \(\F_q\) gives an isomorphism \(C_G\cong C_R\). If \(f\) is odd, take the rational extensions \(U_G,U_R\) as above. If \(f\) is even and \(\epsilon_{\rm tor}=+\), packing moves beads within \(X\), so \(d_{G,+}=d_{R,+}\) and \(d_{G,-}=d_{R,-}\). Thus, by \textup{Lemma~\ref{spind:common-field-character}}, one \(\Theta_*\) gives \(U_G,U_R\) with transition \(k_\sigma\), including \(\lambda_G\ne\lambda_R\). In negative period \(d=2e\), the same lemma gives \(\mathcal H_p\)-fixed extensions on both groups. Hence,
\hypertarget{spind-relative-field-twist}{}%
\(U_G^\sigma=U_G k_\sigma,\; U_R^\sigma=U_R k_\sigma
       \;(\sigma\in\mathcal H_p)\),
with one \(k_\sigma\in\Irr(C_f)\). Since \(\widehat\Pi_{\rm act}\) is fixed by \(\mathcal H_p\), its tensor with \(U_R\) has transition \(k_\sigma\) on the local field cosets \(\mathcal C_{\rm fld}\). Given an isometry \(h\), the lift \(h\phi\) inherits the formulas since \(k_\sigma(h)=1\).

Take the cover \(E\) of \(\Omega(V)\) from \textup{Theorem~\ref{spind:unequal-common-endpoint}}. Thus, for \(E_0=N_E(\overline Q_0)\), Sylow conjugacy gives \(E_0/B_Q^0\cong E/\Omega(V)\). The nonsquare multiplier \(\mu(g)\) exchanges orientation \(o\) with \(o'\). Field actions \(\phi\) and coefficient actions \(\sigma\in\mathcal H_p\) fix the restrictions \(\chi_G,\chi_B\). Thus, the return group of branch \(\mathfrak b\) is represented in \(E\). If \(\mu(x)=z^2\), \(z^{-1}x\) is an isometry determined up to \(\{\pm I\}\). By \textup{Proposition~\ref{spind:natural-fourth-parent}}, the scalar \(\epsilon_{-I}\) agrees at \(-I\), including the active torus contribution for \(\epsilon_{\rm tor}\). \(\chi_{\rm gl},\chi_{\rm loc}\) are trivial on \(z_0\). Thus, a common section \(s\) gives \(\alpha_G=\alpha_R\), \(c_G=c_R\) and \(\mu_{G,\sigma}=\mu_{R,\sigma}\), with transition \(k_\sigma\) on field cosets. Conjugation by \(g\) gives these identities for \(o'\).\qedhere
\end{proof}

\subsectionanchor{spind:mixed-original-multiplier-section}
Suppose that \(\mathfrak s_-\) is degenerate and \(\mathfrak s_+\) is nondegenerate. Given \(s_{\rm lift}\), we fix the ordering \(o\) on both sides. Thus, its packet \(\mathcal P(s_{\rm lift})\) includes the degenerate choices. Let \(P,M\) be independent quotient modules for \(1,\eta_q\). Then, packing \(\mathfrak s_-\) gives a degenerate core \(C_-\), with \(M\varepsilon=M\) and \(2\mid u_-\). Thus, a similitude \(g\) of nonsquare multiplier \(\mu(g)\) can stabilize \(\chi\). On the common section \(s\), keep the transition of \(\widetilde\chi\) at \(g\).

\begin{lemma}[A common multiplier on independent active blocks]
\label{spind:mixed-original-active}\leavevmode\hypertarget{work-D368}{}
Take the complement labels \(P,M\alpha,\eta_A\) of {\rm Section~\ref{spind:unequal-comparison-section}} with weights \(u_+,u_-\). Then, \(\widetilde\chi\) extends to the full cover \(\widehat J\) for similitudes and fields. On \(zI\), the scalar character is \(\lambda_b^{ew}\), and the Galois transition is \((\alpha_\sigma\circ\mu)^{ew}\). Both characters have value \(1\) at the field generator \(b\) and are trivial if \(w=0\).
\end{lemma}
\begin{proof}
On \(M\), take the \(K_0\)-rational involution \(L_M\) of \textup{Lemma~\ref{spind:equal-active-det}}. Since \(\alpha\) is scalar, including permutation sign \(\operatorname{sgn}\), \(L_M\) implements \(\varepsilon\) on \(M\alpha\) as well. On \(P\), take the identity \(1_P\).
If \(t=1\), set \(h_m=\operatorname{diag}(mI_e,I_e)\) on each positive block \(V_i\). Given \(m,m'\in\F_q^\times\), \(h_mh_{m'}=h_{mm'}\). The generator \(R_i\) acquires the torus correction \(t_i(m)\), with quadratic value \(\eta_q(m)=(-1)^{a(m)}\). Thus, on \(P\otimes M\), put \(D_m=1\otimes L_M^{a(m)}\). For a block permutation \(\pi\) stabilizing the colours, let \(T_\pi\) be its operator. Then, \(D_mD_{m'}=D_{mm'}\) and \(D_mT_\pi=T_\pi D_m\). The scalar \(zI\) differs from \(h_{z^2}\) by \(t_z\) of quadratic value \(\eta_q(z)^{eu_-}=1\). Let \(j\) invert all coordinates. Then, \(jh_mj^{-1}\) differs from \(h_m\) by a torus scalar \(t_{j,m}\) of total quadratic value \(1\) since \(2\mid u_-\). \(a(m^r)=a(m)\). Thus, the orthogonal corrections \(\kappa_{\rm orth}\) are trivial on \(\widehat J\). For the quartic coordinates \(V_{\rm quart}\), we choose \(V_{\rm plane}\) from \textup{Lemma~\ref{spind:equal-similitude-plane}} through the norm \(N_i\) on each \(e\)-block. Hence, \(\lambda_b,\alpha_\sigma\) gain exponent \(ew\). The diagonal cycle scalar is \(z_+z_-z_A\), with \(z_A=1\) if \(w=0\).

On a negative \(2e\)-space \(V_i\), set \(L=\F_{q^{2e}}\) and \(T_1=\ker\operatorname{N}_{L/\F_{q^e}}\). Define the cyclic group \(C=\{x\in L^\times:x^{q^e+1}\in\F_q^\times\}\) of order \((q-1)(q^e+1)\). Thus, \(m=x^{q^e+1}\) maps \(C\) onto \(\F_q^\times\) with kernel \(T_1\). A negative generator \(R_i\) acts on torus scalars by \(q\)-power or \(q^{-1}\)-power. Its quadratic commutator value is \(\eta_{T_1}(x^{1-q})=\eta_q(m)\). Indeed, for a generator \(x\) of \(C\), \(x^{q-1}\) generates \(T_1\) and \(m\) generates \(\F_q^\times\). Thus, the value holds for every \(x\in C\) and either orientation of \(R_i\). On \(P\otimes M\), take \(1\otimes L_M^{a(m)}\). For the diagonal action of \(x\in T_1\), the torus value is \(\eta_{T_1}(x)^{u_-}=1\). Hence, the representation \(\rho\) extends to the product with \(C\), and its induction extends \(\widetilde\chi\) since \(C\) gives every multiplier. On \(zI\) the scalar is \(1\), with \(\mu(zI)=z^2\). If \(w=0\), the scalar field operator \(B_A\) of \textup{Lemma~\ref{spind:unequal-field-power}} implements the \(r\)-power map on \(C\). Its cycle commutator \(\kappa\) is trivial on \(T_1\), including even \(e\).

If \(t=-1\) and \(w>0\), \(e\) is odd and \(q\equiv3\bmod4\). The diagonal subgroup \(\F_{q^2}^\times\le L^\times\) gives every \(m=x^{q+1}\). Thus, on \(V_{\rm quart}\), we choose \(\theta(x)^{ew}\) from \textup{Lemma~\ref{spind:equal-similitude-plane}}. On \(M\), take the same \(L_M^{a(m)}\). Given \(x\in T_1\cap\F_{q^2}^\times\), the quartic block norm to \(\F_{q^2}\) is \(x^e\). Thus, \(\theta(x)^{ew}\) gives the given torus weight. Since \(R_i^2\) centralizes \(\F_{q^2}\), the partition label \(\eta_A\) is unrestricted. The field operator \(\Phi_A\) acts by \(rq\)-power on \(\F_{q^2}\), fixing \(\theta\) since \(rq\equiv1\bmod8\). By \textup{Lemma~\ref{spind:unequal-field-power}}, \(\xi\) has the given power for independent \(\eta_i\).
For the semilinear correction \(j^{a_\sigma}\), the action of \(j\) on \(\F_{q^2}\) is \(q\)-power. Thus, the quartic ratio is \(\alpha_\sigma(m)^{ew}\). Given a complement representative \(v\), \(xv=vtx\) for \(t\in T\). The semilinear identity holds on \(t\). Hence, the transition \((\alpha_\sigma\circ\mu)^{ew}\) holds on the whole induction \(\widetilde\chi\). On \(zI\) the scalar character is \(\lambda_b^{ew}\).\qedhere
\end{proof}

\begin{proposition}[The unitary extension on all similitudes]
\label{spind:mixed-unitary-multiplier}\leavevmode\hypertarget{work-D366}{}
Suppose that \(q\equiv3\bmod4\) and \(J_W=\operatorname{GO}(W)\). Let the mixed involution extension \(\Theta_W\in\Irr(J_W)\) have \(\Q(\Theta_W)=\Q\), \(Z_{\rm sc}\le\ker\Theta_W\) and \(\Theta_W^\phi=\Theta_W\) for the field actions \(\phi\). Suppose that \(\Theta_W|_{X_W}\) is irreducible for the spin image \(X_W\). Then, for a unitary quartic partition \(\lambda\) with \(l>0\), we have that the extension \(\widetilde R\) is defined on \(\widehat J\) for similitudes and fields. On \(zI\), its scalar character is \(\lambda_b^l\), and its transition is \((\alpha_\sigma\circ\mu)^l\) on all of \(\widehat J\).
\end{proposition}
\begin{proof}
Let \(V_1,V_2\) be the geometric quartic spaces and \(L_{\rm qs}\) their proper-similitude Levi. Thus, for \((g,y)\in L_{\rm qs}\) with \(\mu(g)=\mu(y)\), we put \(\beta(g,y)=\theta(\det_{\F_{q^2}}g)U(g)\otimes\Theta_W(y)\) with \(\theta\) of order \(8\). As in \textup{Lemma~\ref{spind:mixed-unitary-sign}}, \(U\) is inflated from \(\mathrm{PGU}_l(q)\). Its partition \(\lambda\) is fixed by \(\gamma,\phi\), and \(\Q(U)=\Q\). Since \(\beta|_{L_{\rm iso}}\) is irreducible on the isometry Levi \(L_{\rm iso}\), \(\beta\) is irreducible. The dual centralizer \(\mathbf C^*\) in \(J^*\) fixes each of \(V_1,V_2\) setwise. Thus, \(\mathbf C^*\le\mathbf L^*\), and signed induction gives one irreducible \(R\) on \(J\) by \citeby[Theorem~3.3.22]{GeckMalle}. The dual centralizer for \(K\) also fixes both spaces setwise, so \(\mathbf C_K^*\le\mathbf L_K^*\). By \citeby[Corollary~3.3.25]{GeckMalle}, \(R|_K\) is the oriented constituent for \((\Lambda_+,\Lambda_-)\). The twist by \(\nu_K\) gives \((\Lambda_-,\Lambda_+)\), so \(R|_X\) is irreducible by \citeby{Clifford1937}. \(r_W\) normalizes \(P_{\rm qs}\) and fixes \(\beta\) by the extension on \(W\). Hence, \(R\) extends to \(E\). For either form of \(W\), \textup{Lemma~\ref{spind:mixed-unitary-sign}} gives that \(R_+|_O,R_-|_O\) are rational and distinct.

Let \(b_\sigma\) be the exponent of \(\sigma\) on \(\mu_8\) and put \(j=a_\sigma\). Then, by \textup{Lemma~\ref{spind:equal-similitude-plane}}, \(\theta^{b_\sigma}=\theta^{q^j}(\alpha_\sigma\circ\operatorname N_{q^2/q})\). On the unitary similitude \(g\), \(\operatorname N_{q^2/q}(\det_{\F_{q^2}}g)=\mu(g)^l\). On an orthonormal Hermitian basis, \(w\) acts by \(q\)-conjugation. If \(l\) is odd, \(w\) also reflects \(W\). Thus, \(w\in K\) acts by \(\det\mapsto\det^q\) and fixes \(U\). Its action on \(\Theta_W\) is inner on \(O(W)\). Hence, on \(L_{\rm qs}\) \(\beta^\sigma=\beta^{w^j}(\alpha_\sigma\circ\mu)^l\).

For the geometric parabolic \(\mathbf P\), \(w(\mathbf P)=F_q(\mathbf P)\). The map \(g\mathbf U\mapsto F_q(g)F_q(\mathbf U)\) is a universal homeomorphism. Since \(F_q\) fixes \(J,L_{\rm qs}\), it gives the bimodule isomorphism \(\mathcal B_{\mathbf U}\cong\mathcal B_{F_q(\mathbf U)}\). Thus, the signed induction \(\mathcal I\) of \(\beta^{w^j}\) gives \(R\). By \textup{Lemma~\ref{spind:mixed-unitary-sign}}, integral traces give \(\mathcal I(\gamma^\sigma)=\mathcal I(\gamma)^\sigma\) for a class function \(\gamma\) on \(L_{\rm qs}\). Now put \(\lambda_\sigma=\alpha_\sigma\circ\mu\). On \(Y_{\mathbf U}\), the relation \(g^{-1}F_q(g)\in\mathbf U F_q(\mathbf U)\) gives \(\mu(g)\in\F_q^\times\). Thus, a nonzero trace of \((x,y)\) requires \(\mu(x)=\mu(y)\), by the action \(g\mapsto xgy^{-1}\) on multiplier components. Hence, \(\mathcal I(\beta(\lambda_\sigma|_{L_{\rm qs}})^l)=\mathcal I(\beta)\lambda_\sigma^l\), so \(R^\sigma=R\lambda_\sigma^l\) on \(J\). For either \(E\)-extension \(R_\pm\), this identity on \(O\) follows from rationality and \(\lambda_\sigma|_O=1\). The nontrivial quotient character \(\delta\in\Irr(E/J)\) has \(\delta|_O\ne1\). Thus, the identities on \(J,O\) determine the transition on \(E\). On the induction bimodule \(\mathcal B\), the left and right actions of \(zI\) coincide. Hence, its scalar on \(R\) is \(\lambda_b^l(z)\).

On \(\theta\), the prime-field action is the \(r\)- or \(rq\)-power map. Since \(f\) is odd, \(r\equiv q\bmod8\) and \(rq\equiv1\bmod8\). Thus, the field powers act by \(\theta\mapsto \theta^q\) or \(\theta\), and the preceding parabolic argument fixes \(R\). Let \(a\) be the field lift, with \(a^f\in E\). Since \(E\langle a\rangle/E\) has odd order \(f\), each \(E\)-extension of \(R\) is \(a\)-stable. Put \(A_\sigma=(\alpha_\sigma\circ\mu)^l\) with \(A_\sigma(a)=1\). This is well-defined since \(\alpha_\sigma^2=1\), \(\alpha_\sigma^a=\alpha_\sigma\) and \(\mu(a^f)=1\).

Fix \(\widehat R\in\Irr(E)\) above \(R\) and let \(\mathcal T\) be its extensions to \(E\langle a\rangle\). Write \(c\) for complex conjugation and put \(\tau(Z)=Z^cA_{\rm conj}^{-1}\) on \(\mathcal T\). Thus, the identity on \(E\) gives \(\tau(\mathcal T)=\mathcal T\) and \(\tau^2=1\). \(\tau(Z\xi)=\tau(Z)\xi^{-1}\) for \(\xi\in\Irr(E\langle a\rangle/E)\). Since \(f\) is odd, a unique \(Y\in\mathcal T\) satisfies \(\tau(Y)=Y\). \(c\sigma=\sigma c\) and \(A_\sigma\) is rational. Thus, \(\tau(Y^\sigma A_\sigma^{-1})=Y^\sigma A_\sigma^{-1}\), and uniqueness gives \(Y^\sigma=Y A_\sigma\) on \(E\langle a\rangle\). Thus, \(\widetilde R=Y\) has \(\xi_{\rm fld}=1\), and \(Y|_E\) may have nonreal values.\qedhere
\end{proof}

\subsectionanchor{spind:separate-quartic-assembly-section}
\begin{lemma}[Gluing a specified field extension]
\label{spind:mixed-glue-similitude}\leavevmode\hypertarget{work-D369}{}
Let \(E\) be a similitude group with isometries \(O\lhd E\). Suppose that \(\widehat E=E\langle a\rangle\) has cyclic quotient \(\widehat E/E\) of order \(f\), with \(a^f\in O\). Put \(B=O\langle a\rangle\). Let \(U\in\Irr(E)\) be rational and \(U^a=U\), with \(U|_O\) irreducible. Then, each extension \(V\) of \(U|_O\) to \(B\) gives a unique extension \(\widehat U\) of \(U\) to \(\widehat E\) with \(\widehat U|_B=V\). If \(V^\sigma=Vk_\sigma\) for \(k_\sigma\in\Irr(B/O)\), then \(\widehat U^\sigma=\widehat U k_\sigma\) under \(B/O\cong\widehat E/E\).
\end{lemma}
\begin{proof}
By Clifford theory \citebyparen{Clifford1937}, \(U\) extends to \(U_0\) over \(\widehat E\). Put \(V_0=U_0|_B\). Since \(a^f\in O\) and \(aE\) has order \(f\), the map \(B/O\to\widehat E/E\) is an isomorphism. Specifically, \(a^iO\mapsto a^iE\) for \(0\le i<f\). Hence, the unique \(\lambda\in\Irr(B/O)\) with \(V_0\lambda=V\) gives \(\widehat U=U_0\lambda\) by inflation. Since \(U^\sigma=U\), both \(\widehat U^\sigma,\widehat U k_\sigma\) extend \(U\) and restrict to \(Vk_\sigma\). Thus, uniqueness gives \(\widehat U^\sigma=\widehat U k_\sigma\).\qedhere
\end{proof}

\hypertarget{spind-mixed-nonsplit-flag}{}For the involution \(s\), we let \(W\) be positive. Next, we choose \(h\in\Irr(\mathrm O(W))\) with nondegenerate unipotent symbol \(\Lambda\). With \(K_W=\mathrm{SO}(W)\), we write \(J_W=\mathrm{GSO}(W)\) and \(E_W=\mathrm{GO}(W)\). Since \(\Lambda\) is nondegenerate, \(h|_{K_W}\) is irreducible. By the regular inclusion \(\iota\) of \citeby[\S2.2]{SpinDuMa}, its unique unipotent lift is \(H_0\) on \(J_W\). The quotient \(J_W/K_W\) is cyclic. Thus, \(\lambda\ne1\) as a multiplier character gives \(H_0\lambda\notin\mathcal E_1\). On a scalar \(zI\), \(H_0(zI)=H_0(1)\) as for \(R_T^{J_W}(1)\). Since graph and field actions fix \(\mathcal E_1,h|_{K_W}\), they fix \(H_0\). \(h\) is rational by \textup{Lemma~\ref{spind:involution-residual-rational}} and \(\mathcal E_1\) is Galois-stable. Hence, we find \(\Q(H_0)=\Q\).

Extend \(H_0\) across \(E_W/J_W\) of order \(2\). The two extensions \(U_\pm\) differ by the sign \(\varepsilon\) with \(\varepsilon|_{\mathrm O(W)}=\det\). Thus, one \(U\) has \(U|_{\mathrm O(W)}=h\). Field invariance of \(h\) follows from \textup{Lemma~\ref{spind:common-field-character}}. Hence, uniqueness of \(U\) gives \(U^\phi=U\) and \(\Q(U)=\Q\). Given a plane \(W\), \(h|_{K_W}=1\), so \(U=1\) or \(\varepsilon\). If \(W=0\), we set \(U=1\). Thus, for \(B=\mathrm O(W)\langle a\rangle\) and a chosen extension \(V\) of \(h\), by \textup{Lemma~\ref{spind:mixed-glue-similitude}}, we obtain \(\widehat U|_B=V\) with its transition \(k_\sigma\).

Put the degenerate symbol \((\lambda,\lambda)\) on the negative space, with \(b=2|\lambda|>0\). Thus, the involution space is \(H^b\perp W\), with \(H^b\) hyperbolic. Let \(P_L\) stabilize the marked singular \(b\)-space \(L\). On the ordinary Levi \(L_P\), the three blocks are \(g,y,\mu(y)g^{-\mathsf T}\) for \(g\in\mathrm{GL}_b(q)\), \(y\in E_W\). The field lift \(a_W\) extends by coordinate Frobenius on \(H^b\). Thus, \(P_L\) meets every multiplier and field coset \(C\) for either form of \(W\). Induce \(\Xi=((\eta_q\circ\det)U_{2\lambda})\boxtimes\widehat U\) from \(P_L\). The partial flag module \(\mathcal F_{2\lambda}\) over \(\Q\) contains \(U_{2\lambda}\) with multiplicity \(1\). Thus, \(U_{2\lambda}\) has a field extension over \(\Q\). Since \(U_{2\lambda},H_0\) are trivial on scalars and \(\eta_q(z)^b=1\), \(zI\) acts trivially on \(\Xi\).

Put \(B=\mathrm O(H^b\perp W)\), \(J=\Omega(H^b\perp W)\) and \(\Delta=\det|_B\). For the ordered parent \(\Theta\) with label \(h\), put \(\chi=\Theta|_J\), irreducible by the \hyperref[eq:orthogonal-folded-multiplicity]{folded formula on \(J\)}. Next, for each partition \(\tau\) of \(b\), replace \(2\lambda\) by \(\tau\) in \(\Xi\). By Witt transitivity, induction restricts on \(B\) to \(F_\tau(h)\) of \textup{Section~\ref{spind:mixed}}. Thus, each semilinear similarity \(g\) fixes \(F_\tau(h)\). Since \(U_\tau,h\) are rational, \(F_\tau(h)\) has values in \(\Q\).

Let \(u=g\sigma\) with \(\sigma\in\mathcal H_p\). Then, \(\Delta^u=\Delta\). The torus pairing \(\mathcal T\) before the \hyperref[eq:orthogonal-folded-multiplicity]{folded formula on \(B\)} gives \(\langle F_\tau(h),(\Theta+\Theta\Delta)^u\rangle_B=\langle F_\tau(h),\Theta+\Theta\Delta\rangle_B=[s_\tau]s_\lambda^2\). Since the coefficient is \(1\) at \(\tau=2\lambda\), choose the member \(\Psi\) occurring in \(F_{2\lambda}(h)\). By \citeby[(6.11), (6.14) and Theorem~8.12]{SpinPan}, quadratic-line induction fixes \(h\) up to row order. Thus, for \(\Lambda_-\), the split principal-series label is \((\mu,\omega)\). On \(\mathfrak S_b\), the character of \(W(B_b)\) for \((\mu,\omega)\) restricts to the induced product of \(S^\mu,S^\omega\). For equal rows, take the sum \(\psi_++\psi_-\) of the two connected characters. Thus, \(\langle F_\tau(h),\Psi+\Psi\Delta\rangle_B=[s_\tau]s_\mu s_\omega\). Since \(\{\Psi,\Psi\Delta\}\) is the transformed pair, \(s_\mu s_\omega=s_\lambda^2\). By \textup{Section~\ref{spind:rational-stabilizers}}, this Schur product gives \(\mu=\omega=\lambda\). Hence, the ordered parents are \(\Theta,\Theta\Delta\) and \(\chi^u=\chi\), also for nonsquare \(\mu(g)\). The folded coefficient is \(1\) at \(\tau=2\lambda\). Thus, in the semilinear flag module \(\mathcal F\), \(V_\chi=e_\chi\mathcal F\) gives the extension to \(\mathcal G\), with scalar \(1\) and transition \(k_\sigma\) by restriction of the flag intertwiners. On \(V_\chi\), the \(f\)-th power is the action of \(a^f\), including improper \(a^f\).

\begin{proposition}[One degenerate and one nondegenerate original symbol]
\label{spind:mixed-original-all}\leavevmode\hypertarget{work-D370}{}
Let \(N=\mathrm{Spin}_{2n}^{\epsilon}(q)\) for odd \(q\), with \(n=2a+c\ge5\), \(c\ge1\), and let \(p\) be odd with \(p\nmid q\) and \(p\mid|N|\). Suppose that the packet \(\mathcal P\) has separately rational form \(Q(a,c)\) and is trivial on \(z_0\). On the {\rm \hyperref[eq:spind-unequal-cut]{degree domain \(\mathcal D_{\rm uneq}\)}}, suppose that \(\mathfrak s_-\) is the unique degenerate symbol. Then, \(\mathcal P\) satisfies \(\succeq_c\) for \(\mathcal H_p\) at \(N_N(Q_0)\). On the common cover \(E\), both scalar characters are \(\lambda_b^c\), with coefficient transition \((\alpha_\sigma\circ\mu)^c k_\sigma\) for \(\sigma\in\mathcal H_p\). \(k_\sigma\) is inflated from \(C_f\), with \(k_\sigma=1\) for \(\epsilon_{\rm tor}=-\) or a unitary quartic block \(V_{\rm unit}\).
\end{proposition}
\begin{proof}
Choose the isometry and field extensions \(U_G,U_R\) of the positive labels \(h_G,h_R\). If \(\epsilon_{\rm tor}=+\), each hook step fixes \(r_1-r_2\) for the ordered row lengths \(r_1,r_2\). Thus, \(h_G,h_R\) share the signed defect \(d\) and transition \(k_\sigma\) by \textup{Lemma~\ref{spind:common-field-character}}. If \(d=0\), the endpoint is \(1\) of rank \(0\) with \(k_\sigma=1\). If \(\epsilon_{\rm tor}=-\) and \(f\) is even, the lemma gives invariant \(U_G,U_R\). If \(f\) is odd, take the unique real \(U_{\rm real}\) in either period. Thus, the \hyperlink{spind-mixed-nonsplit-flag}{module \(\mathcal F\)} and \textup{Lemma~\ref{spind:mixed-glue-similitude}} give extensions to \(\widehat J_G,\widehat J_R\) after adjoining \(\mathfrak s_-\).

For the quartic partition \(\lambda\) of size \(l\) on \(\Theta\), take \(I_\pm\) from \textup{Proposition~\ref{spind:mixed-split-opposites}} in split form \(V_{\rm sp}\). On the residual factor \(V_R\), the opposite operator \(B_{\rm opp}\) acts by \(1\). Since \(B_{\rm opp}F=FB_{\rm opp}\), the field correction is \(k_\sigma\), with multiplier \((\alpha_\sigma\circ\mu)^l\). Since \(B_{\rm opp}^{a_rf}=I\), the power \(\widetilde F^f\) represents \(g\) when \(F^f=g\). For unitary \(V_{\rm unit}\), \(q\equiv3\bmod4\) and \(f\) is odd. Thus, \(\mathcal F\) gives the rational ordinary extension \(U_{\rm mix}\) of \textup{Proposition~\ref{spind:mixed-unitary-multiplier}}. The character \(\beta\) and spin-image character \(\chi\) are rational. Hence, \((s_{\rm mix},k_{\rm mix})=(1,1)\). Thus, either form has scalar \(\lambda_b^l\), with \(l=c\) globally.

For the local parent, set \(l=c_0\). The core \(C_-\) has equal rows. If \(C_+\) is nondegenerate, the construction gives \(U_R\). If \(b_-=0<b_+\), \textup{Proposition~\ref{spind:unequal-cut}} gives \(c_0=0\) and \(U_+\) gives \(\chi_{\rm src}\). A sole nonempty \(C_-\) would have rank \(e\) odd, whereas equal rows \((\kappa,\kappa)\) give even rank. Thus, for degenerate \(C_+,C_-\), \(b_+=b_-\) also at \(\mathcal B\). If \(\lambda_+\ne\lambda_-\), choose \(U_R\) from \textup{Proposition~\ref{spind:unequal-degenerate-parent}}. If \(\lambda_+=\lambda_-\), apply \textup{Proposition~\ref{spind:equal-similitude-source}}. Include the pure quartic \(\mathcal R_{\rm quart}\) and the empty case \(\mathcal R_0\). In these cases with degenerate \(C_+\), its transition is \(1\). Thus, the global \(k_\sigma\) is \(1\) by signed defect \(0\) in positive period.

With \(X=\Omega(V)\), we write \(\mathcal G\) for the semilinear similarities of \(V\). Next, we put \(\mathcal L=N_{\mathcal G}(\bar Q_0)\). By \textup{Proposition~\ref{spind:equal-similitude-source}}, the fixed space \(V_R\) and coordinate kernels on \(V_R^\perp\) give two actions sharing \(\mu,\phi\). Thus, on \(\mathcal L\), tensor \(U_R\) with \(U_A\) from \textup{Lemma~\ref{spind:mixed-original-active}}. Its active exponents \(a_{\rm sc},a_\mu\) are \(ew\), with field correction \(1\). Since \(c=c_0+ew\), the tensor has scalar \(\lambda_b^c\) and transition \((\alpha_\sigma\circ\mu)^c k_\sigma\). \(\alpha_\sigma\) is field-invariant, so \(\alpha_\sigma\circ\mu\) is a character on \(\mathcal L\).

Let \(R_G,R_L\) be the representations of \(\mathcal G,\mathcal L\), with \(\chi_G=R_G|_X\) and \(\chi_L=R_L|_{N_X(\bar Q_0)}\). On \(\Theta_G\), determinant transposes \(\mathfrak s_+\), and \(\nu_{\rm sp}\) acts by \((\mathfrak s_-,\mathfrak s_+)\mapsto (\mathfrak s_+,\mathfrak s_-)\), with degeneracy orders exchanged. Thus, \(\Theta_G\) has trivial quotient self-twists, and \(\Theta_L\) does too by \textup{Proposition~\ref{spind:natural-fourth-parent}}. Hence, by \citeby{Clifford1937}, \(\chi_G,\chi_L\) are irreducible. Since \(R_G,R_L\) extend \(\chi_G,\chi_L\), ordinary actions fix both characters. \(A_\sigma=(\alpha_\sigma\circ\mu)^c k_\sigma\) is trivial on \(X,N_X(\bar Q_0)\). Thus, the actions of \(\mathcal H_p\) and \(g\sigma\) also fix the respective characters.

In \(\Syl_p(N)\), choose \(P\) with characteristic toral base \(Q_0\). Put \(M=N_N(Q_0)\), \(\Gamma=\Aut(N)_P\), and let \(\bar x\) be the natural image of \(x\in N\). For \(n\ge5\), the semilinear similarities on \(X\) map onto \(\Gamma\)
with kernel \(Z=\F_q^\times I\) by \textup{Theorem~\ref{spind:equal-all}}. Since \(\gamma\in\Gamma\) normalizes \(\bar Q_0\), we choose \(s(\gamma)\in\mathcal L\) with \(s(1)=1\). Put \(L(x,\gamma)=\bar x s(\gamma)\) on \(N\rtimes\Gamma\). Then, \(L(M\rtimes\Gamma)\subseteq\mathcal L\). Thus, \(R_G\circ L\) and \(R_L\circ L\) have the common factor set
\((\gamma,\delta)\longmapsto \lambda_b\bigl(s(\gamma)s(\delta)s(\gamma\delta)^{-1}\bigr)^c,\)
where \(zI\in Z\) corresponds to \(z\in\F_q^\times\). If \((x,\gamma)\) centralizes \(N\), \(\gamma=\operatorname{Inn}(x^{-1})\). Hence, \(x\in N_N(P)\le M\) and \(L(x,\gamma)\in Z\). Thus, both scalars are \(\lambda_b(L(x,\gamma))^c\). Given \(u,v\in M\rtimes\Gamma\), define \(d(v,u)\in Z\) by \(L(vuv^{-1})=d(v,u)L(v)L(u)L(v)^{-1}\). After conjugation by \(R_\bullet(L(v))\), we obtain the inner action \(\operatorname{Inn}(v)\). Thus, after coefficient action by \(\sigma\), the correcting function at \(u\) is \(\sigma(\lambda_b(d(v,u))^c)A_\sigma(L(u))\) in both models. Since \(R_G,R_L\) are trivial on \(z_0\), this gives \(\succeq_c\).\qedhere
\end{proof}

For \(q=3,p=13,e=d=3\), we set \(\mathfrak s_-=(\{e\},\{e\})\), \(\mathfrak s_+=(\{2e\},\{0\})\) and \(\lambda=(1)\). Thus, \(C_+=C_-=\varnothing\), \(u_+=u_-=2\) and the quotient degrees are \(2,1\). \(w=0,k=4,R=1\) and the multinomial is \(6\). The \(13\)-power map on \(\mu_8\) has exponent \(5\) and fixes \(i\). Thus, \(\alpha_\sigma=\eta_3^{(5-1)/4}=\eta_3\) and \(\chi^\sigma=\chi\). Given a nonsquare similitude \(g\), we have that the transition is \(\eta_3(\mu(g))=-1\) in rank \(13\).

\begin{corollary}[Separately rational quartic packets]
\label{spind:unequal-all-packets}\leavevmode\hypertarget{work-D371}{}
Let \(N=\mathrm{Spin}_{2n}^\epsilon(q)\) for odd \(q\), with \(n=2a+c\ge5\), \(c\ge1\), and \(p\) odd with \(p\nmid q\) and \(p\mid|N|\). Suppose that \(\mathcal P\) has separately rational form \(Q(a,c)\) and is trivial on \(z_0\). On the {\rm \hyperref[eq:spind-unequal-cut]{degree domain \(\mathcal D_{\rm uneq}\)}}, the comparison \(\succeq_c\) for \(\mathcal H_p\) at \(N_N(Q_0)\) holds for every pair \(\mathfrak s_+,\mathfrak s_-\), each eligible \(\lambda\), both periods \(\epsilon_{\rm tor}\) and every field degree \(f\).
\end{corollary}
\begin{proof}
If \(\mathfrak s_+=\mathfrak s_-\), \textup{Theorem~\ref{spind:equal-all}} applies. For distinct degenerate \(\mathfrak s_\pm\), we apply \textup{Theorem~\ref{spind:unequal-two-degenerate}}. If \(\mathfrak s_\pm\) are nondegenerate, \textup{Theorem~\ref{spind:unequal-every-nondegenerate}} gives \(\Phi\). Otherwise, by \citeby[Corollary~8.14]{SpinPan}, \(\nu\) allows the order with \(\mathfrak s_-\) degenerate. Then, \textup{Proposition~\ref{spind:mixed-original-all}} gives the comparison \(\Phi\). Hence, each \(\Phi\) gives its comparison at \(N_N(Q_0)\). The corresponding projective representations on \(N\) and \(N_N(Q_0)\) have central character \(\lambda_{\rm sc}\) on the spin centre.\qedhere
\end{proof}
\subsection{Even characteristic and triality}
\label{spind:even-char}
Let \(X=\mathbf X^F\) have type \(D_n\) or \({}^2D_n\) over \(\F_q\), with \(q=2^f\).
Write \(\epsilon=1\) for \(D_n\) and \(\epsilon=-1\) for \({}^2D_n\), and take an odd prime \(p\mid|X|\).
By \citeby[Lemma~8.1]{FeitMS}, the central isogenies from \(\mathbf G_{\rm sc}\) to \(\mathbf G_{\rm so}\) and \(\mathbf G_{\rm ad}\)
are bijective on \(\overline{\F}_q\)-points. Since both maps are \(F\)-equivariant, they induce bijections on \(\F_q\)-points.
On the natural module \(V\), by \citeby[Theorem~11.43 and the following paragraph]{ClassicalGeometry}, the Dickson invariant \(D(g)=\operatorname{rk}(g-1)\bmod 2\) has kernel \(\mathrm{SO}(V)\) on \(\mathrm O(V)\).
Take the primal torus \(\mathbf T\) and its dual \(\mathbf T^*\).

\begin{lemma}[A common Sylow-torus normalizer]\label{spind:even-base}
With \(d=\operatorname{ord}_p(q)\), we put \(e=d/\gcd(d,2)\). Next, we set \(t=1\) for odd \(d\) and \(t=-1\) for even \(d\). Write \(n=ew+c\) with \(0\le c<e\), and \(a=v_p(q^e-t)\). Then, the block count \(b\), residual rank \(c_0\) and sign \(\epsilon_0\) satisfy
\((b,c_0,\epsilon_0)=(w,c,\epsilon t^{-w})\) when \(c>0\) or \(\epsilon=t^w\).
Otherwise, \((b,c_0,\epsilon_0)=(w-1,e,-t)\) when \(c=0\) and \(\epsilon=-t^w\).
There is \(P=Q\rtimes U\in\Syl_p(X)\) with \(Q=(C_{p^a})^b\) characteristic in \(P\) and \(U\in\Syl_p(\mathfrak S_b)\). For the corresponding Sylow \(d\)-torus \(\mathbf S\), we put \(M=\N_{\mathbf X}(\mathbf S)^F\). Then, \(M=\N_X(Q)\), with \(\N_X(P)\le M\) and \(M\) stable under \(\Aut(X)_P\). If \(X\) is simple, \(M<X\). In \(K=\Cen_{\mathbf X}(\mathbf S)^F\), the Sylow \(p\)-subgroup \(Q\) is central.
\end{lemma}
\begin{proof}
By \citeby[p.~165]{ClassicalGeometry}, \(|X|_{2'}=(q^n-\epsilon)\prod_{j=1}^{n-1}(q^{2j}-1)\). By \citeby[Lemma~4.1]{EnguehardMichel} at \(x=q^{2e}\), \(v_p(q^{2j}-1)=a+v_p(j/e)\) if \(e\mid j\), and \(0\) otherwise by the order of \(q^2\) modulo \(p\). If \(c=0\) and \(\epsilon=t^w\), then \(q^n+\epsilon\) is prime to \(p\), so the same formula gives \(v_p(q^n-\epsilon)=a+v_p(w)\). In the other cases \(p\nmid q^n-\epsilon\). Thus, \(v_p(|X|)=ba+v_p(b!)\). By \citeby[\S4.4]{MalleSemisimpleSubnormalisers}, choose isometric \(2e\)-spaces \(V_i\) of type \(t\), with tori \(T_i\) of order \(q^e-t\). The residual space \(V_0\) has sign \(\epsilon_0\), with isometry group of \(p'\)-order. At \(c_0=e\), its last odd factor is \(q^e+t\). Since \(p\) is odd, the isometries from \(U\) and the \(p\)-parts of \(T_i\) lie in \(\ker D\). Thus, \(P\le X\) has order \(|X|_p\).
By Lemma~\ref{spinb:charbase}, \(Q\) is the largest abelian subgroup
of \(P=Q\rtimes U\). Its uniqueness makes \(Q\) characteristic in \(P\).

By \citeby[\S4.4]{MalleSemisimpleSubnormalisers}, \(K=\prod_i T_i\times\mathrm{SO}(V_0)^F\), with unique Sylow \(p\)-subgroup \(Q\). Since \(\operatorname{ord}_{p^a}(q)=d\), the Frobenius orbit of a primitive \(p^a\)-root and its inverses give \(2e\) distinct weights on each \(V_i\). Thus, \(Q\) separates the same weight spaces as \(\mathbf S\), with \(V_0\) the fixed space. Consequently, \(\Cen_{\mathbf X}(Q)=\Cen_{\mathbf X}(\mathbf S)\), and \(\mathbf S\) is the connected central \(d\)-part of this group. Hence, \(M=\N_X(Q)\). Since \(Q\) is characteristic in \(P\), \(\N_X(P)\le M\) and \(\Aut(X)_P\le\Aut(X)_Q\). Finally, \(Q\ne1\), so simplicity gives \(M<X\).\qedhere
\end{proof}

\begin{proposition}[Transfer of nonidentity series]
\label{spind:even-central}\leavevmode\hypertarget{work-D667}{}
Suppose that \(n\ge5\) or the rational type is \({}^2D_4\). Let \(s\ne1\) be eligible semisimple in \(\mathbf X^{*F}\). Then, on \(\mathcal E(X,s)\), the \(p'\)-characters admit \(\succeq_c\) with the characters of \(M\) over \(\mathcal O_s\).
\end{proposition}
\begin{proof}
If \(\mathcal E(X,s)\) contains a character of \(p'\)-degree, its Jordan degree formula \citebyparen[Proposition~11.5.6]{ExcDM} gives \(p\nmid[\mathbf X^{*F}:\Cen_{\mathbf X^{*F}}(s)]\). Conjugate \(s\) so that it centralizes \(P^*\), hence also \(Q^*\). By \textup{Lemma~\ref{spind:even-base}}, \(s\) lies in \(\mathbf K^*=\Cen_{\mathbf X^*}(\mathbf S^*)\). By \citeby[Lemma~8.1(i)--(ii)]{FeitMS}, the connected proper Levi \(\mathbf L^*=\Cen_{\mathbf X^*}(s)\) has the form \(\mathrm{SO}(V_1)\times\prod_{\{x,x^{-1}\},\ x\ne1}\mathrm{GL}(V_x)\), with nondegenerate \(V_1\).
\(\mathbf J^*=\Cen_{\mathbf K^*}(s)=\mathbf L^*\cap\mathbf K^*=\Cen_{\mathbf L^*}(\mathbf S^*)\).
Since \(\mathbf L^*=\Cen_{\mathbf X^*}(\Z(\mathbf L^*)^\circ)\), the intersection is the centralizer in \(\mathbf K^*\)
of \(\Z(\mathbf L^*)^\circ\le\mathbf T^*\). Thus, \(\mathbf J^*\) is a Levi subgroup of \(\mathbf K^*\).
Dualize on \(\mathbf T,\mathbf T^*\) and put \(L=\mathbf L^F\), \(J=\Cen_{\mathbf L}(\mathbf S)^F\), and \(I=\N_{\mathbf L}(\mathbf S)^F\).
By \citeby[Theorem~B$\prime$ and Remark~10.12]{ExcBRJordan} in characteristic \(0\),
signed induction pairs \(\mathcal E(L,s)\) with \(\mathcal E(X,s)\) and \(\mathcal E(J,s)\) with \(\mathcal E(K,s)\).
The degree ratios are \([X:L]_{2'}\) and \([K:J]_{2'}\).
Since \(P^*\le\mathbf L^{*F}\) and \(Q^*\le\mathbf J^{*F}\), both ratios are prime to \(p\).

As in \citeby[proof of Proposition~7.7]{SpinMa}, the \(M^*\)-stabilizer of the \(K^*\)-class of \(s\) is \(K^*(\mathbf L^{*F}\cap M^*)\). Under rational Weyl duality on \(\mathbf T,\mathbf T^*\), its image in \(M^*/K^*\) corresponds to \(I/J\le M/K\) (see \textup{Lemma~\ref{spind:orbit-inertia}}). Thus, \(\operatorname{Stab}_M(\mathcal E(K,s))=KI\) and \(K\cap I=J\). Since \(I\le L\) fixes the radical for \(\mathbf L\), it fixes its intersection with \(\mathbf K\). The signed induction map on \(\mathcal E(J,s)\) is \(I\)-equivariant. Hence, paired \(\gamma\in\mathcal E(J,s)\) and \(\alpha\in\mathcal E(K,s)\) satisfy \(M_\alpha=K I_\gamma\). The Euler character \(e_\gamma\) and determinant \(\delta_\gamma\) of \textup{Proposition~\ref{spind:clifford-transfer}} give \(\Phi_{\rm loc}\), with multiplicity \(1\). Thus, we apply that proposition to \(\mathbf L^*,\mathbf J^*\) and their rational relative normalizers. \(\mathbf U\) is fixed by \(I_\gamma\). \([M:I]/[K:J]_2\) is a \(p\)-unit. Given a nonabelian factor \(K_i\), its character \(\chi_i\) enters via the signed correspondent \(\psi_i\) on \(J\).

Next, let \(\lambda_s\in\Irr(L)\) correspond to \(s\in Z(\mathbf L^*)^{F}\). On each linear or unitary block \(V_i\), its factor \(\lambda_i\) comes from the determinant. On \(V_1\), it is \(1\). Now, choose a rational maximal torus \(\mathbf T\) common to \(\mathbf J,\mathbf L\). By \citeby[(11.5)]{ExcBRJordan}, both torus characters for \(s\) coincide on \(\mathbf T^F\). Thus, the linear character for \(J\) is \(\lambda_s|_J\). By \citeby[\S11.5]{ExcBRJordan}, \(\mathcal E(L,s)=\lambda_s\mathcal E(L,1)\) and \(\mathcal E(J,s)=(\lambda_s|_J)\mathcal E(J,1)\). For active classical \(L_i\), take adjoint extensions by \citeby[Theorem~D and its proof]{RSST}. Since \(\ker\pi\) has \(2\)-power order, \(\pi\) is bijective on points. For linear \(L_i\), the unipotent character \(\chi_i\) inflates from \(\overline L_i\) and is trivial on scalars \(zI\). If \(h\) factors form an \(F\)-cycle, the factor for \(F^h\) has period \(d/\gcd(d,h)\). Indeed, eigenvectors extend through the \(h\)-cycle. Thus, for an \(F\)-eigenvalue \(\zeta\), the \(F^h\)-eigenvalue is \(\zeta^h\). Thus, the projected torus \(\overline{\mathbf S}\) has the corresponding multiplicity and normalizer \(\overline N\). On inactive \(L_i\), take the identity. Thus, on \(\overline N\), the \(d\)-Harish--Chandra labels lie over \(\mathcal E(J,1)\), and \(J\) has central Sylow \(d\)-torus.

On isomorphic \(L_i\), take identical models \(\mathcal V_i\), with positional permutations on \(\bigotimes_i\mathcal V_i\). Given an orbit of transported labels \(\eta\), we choose \(\eta_0\) and conjugate to the stabilizer \(I_{\eta_0}\). Thus, for factor actions \(\rho_i\), the product \(\prod_i(f_i\circ\rho_i)\) agrees on both sides. On \(D\), we multiply the paired extension by \((x,y)\mapsto\lambda_s(xy^{-1})\). Thus, \(\omega_s\) is multiplicative on \(I_{\rm ord}\) and carries the coefficient power on \(s\). On \(\Delta C\), it is \(1\). Thus, \(\omega_s\) gives the middle mixed comparison for \(\mathcal O_s\).

\hypertarget{work-D692}{}For the varieties \(\mathcal X,\mathcal Y\), the radical \(\mathbf U\) must be fixed by ordinary \(g\) as in \textup{Proposition~\ref{spind:relative-assembly}}. By \citeby[Lemma~8.1 and Proposition~8.2]{FeitMS}, the cocharacter \(\nu^*\) has weight \(0\) on \(V_1\) and opposite weights on each pair \(V_x,V_{x^{-1}}\).
Thus, the dual cocharacter \(\nu\) gives a radical \(\mathbf U\) fixed by the ordinary representatives \(g\). Inner corrections in \(L\) fix \(\mathbf U\). On \(\mathbf K\), the restricted \(\nu\) gives \(\mathbf U\cap\mathbf K\) with Levi \(\mathbf J\). On \(J\), the argument takes the central element \(s\).

For the field action take \(F=\delta^\iota F_2^f\), with diagram involution \(\delta\). Thus, \(\langle\delta\rangle\) gives the rational graph group, and \(\pi\) gives diagonal quotient \(1\). Thus, in the integer extension, \((\delta^\iota,f)\) induces \(F\). For degree \(f/h\), choose the field lift \(\varphi\). By \textup{Section~\ref{spind:dual-transport}}, its power is \(\varphi^h=K_{a_0^h}F\), for finite generator \(a_0\) and degree-zero correction \(K_{a_0^h}\). Thus, in \(\varphi^h=K_{a_0^h}F\), the actions and degrees agree, including \(\delta\) if \(\iota=1\). On \(L,J\), the commutators agree. For \((g,\sigma)\), \(g\) moves the radicals and \(\sigma\) acts on coefficients. Since \(\Cen_{\mathbf X^*}(s)=\mathbf L^*\) and \(\Cen_{\mathbf K^*}(s)=\mathbf J^*\), \citeby[Theorem~7.2]{BDR} gives bimodule isomorphisms on \(\mathcal E(L,s),\mathcal E(J,s)\). On \(\mathbf U,g(\mathbf U)\) and their intersections with \(\mathbf K\), apply \textup{Lemma~\ref{exc:e7-radical}} on \(\mathcal X,\mathcal Y\). By \citeby[Lemma~3.1]{SpinRuhDerived}, this gives diagonal equivariance on \(\mathcal X,\mathcal Y\) in the finite product models. Choose \(\ell\), a cohomology prime away from \(2\) and the group orders for \(\mathcal X,\mathcal Y\). Thus, the paired extension over \(K,J\) has determinant \(\delta_\gamma\). Composing with \(\omega_s\) gives the mixed comparison at \(s\).
By \citeby[Proposition~7.7 and proof of Theorem~7.8]{SpinMa}, each \(\psi\in\Irr_{p'}(M)\) lies over a series \(\mathcal E(K,t)\) for which \(t\in K^*\) centralizes a Sylow \(p\)-subgroup of \(M^*\). By \textup{Lemma~\ref{spind:even-base}}, \(\mathbf S\) is a Sylow \(d\)-torus, and \(X\) has type \(D_n\) or \({}^2D_n\), outside the exceptions of \citeby[Theorem~5.14]{SpinMa}. Since \(P^*\in\Syl_p(M^*)\), choose \(s\) in the \(M^*\)-orbit of \(t\) with \(s\in\Cen_{K^*}(P^*)\). By \citeby[Proposition~5.11]{SpinMa}, the \(X^*\)-class of \(s\) determines the \(M^*\)-orbit of its \(K^*\)-class. Hence, the local images partition \(\Irr_{p'}(M)\). At \(s=1\), take the unipotent map into \(M\).\qedhere
\end{proof}

\noindent\hypertarget{work-D470}{}
Take \(d=4\) for the plus form of rank \(6\). Thus, the two negative \(2\)-cycles have complement \(V_0\) of plus type and dimension \(4\). In type \(D_2=A_1\sqcup A_1\), the split covering has kernel \(\mu_2\). Since its geometric kernel is trivial, \(\mathrm{SO}(V_0)^F\simeq H_1\times H_2\), where \(H_j=\mathrm{SL}_2(q)\). Let \((s_1,s_2)\) be the residual dual pair. At \(s_j=1\), the unipotent labels of \(H_j\) are \(1,\mathrm{St}\). At \(s_j\ne1\), its dual centralizer is the torus \(\mathbf C_j\). By \citeby[Theorem~11.8]{ExcBRJordan}, the label on \(\mathbf C_j^F\) is \(1\). Thus, \((s_1,s_2)\) gives the residual component in \(\mathbf J^{*F}\).

On \(V_0\), the diagram operation \(\delta\) may exchange factors \(H_1,H_2\), Levis \(L_1,L_2\) and their labels. If \(\delta\) admits a correction returning \(\gamma\), \textup{Proposition~\ref{spind:clifford-transfer}} gives paired operators above \(\gamma,\alpha\). Indeed, \(I_\gamma/J\) has one projective action \(\rho\) in the paired bases. Thus, on \(I_\gamma/J\), each constituent has equal signs at \(\gamma,\alpha\). If \(\delta\) has no correction at \(\gamma\), induce from each stabilizer. This includes \(s_j=1\) at exactly one \(j\), with field or coefficient action \(u\). Thus, cosets correspond by \((\gamma^u,\alpha^u)\).

\subsectionanchor{spind:even-d4}
Let \(X=\Omega_8^+(q)\), with \(q=2^f>2\) and diagram group
\(\mathfrak S_3\). The degrees \(2,4,4,6\) give
\(d\in\{1,2,3,4,6\}\). At \(d=3,6\), exactly one degree is divisible by \(d\).
Since \(d\mid p-1\), we have \(p\nmid|W(D_4)|=2^6 3\).
By Lemma~\ref{red:toral-cyclic-centralizer}, \(P\) is cyclic and \(\N_X(P[p])=\N_X(P)\).
By Corollary~\ref{red:simple-cyclic-normalizer}, \(\imn(X,p)\) holds on \(\N_X(P)\).
At \(d=1,2,4\), \(K=T\) is a maximal torus. Next, for \(d=1,2\), its rational Weyl type is \(1,-1\), respectively. At \(d=4\), we have that the Weyl element \(w=w_1w_2\) has negative two-cycles \(w_1,w_2\). Let \(H_s\) stabilize \(s\) with field component \(1\). When a common radical \(\mathbf U\) is fixed by \(H_s\), the proof of \textup{Proposition~\ref{spind:even-central}} constructs \(\Phi_s\) from \(L\) and the stabilizer of \(\lambda_s|_T\). By \textup{Section~\ref{spind:dual-transport}}, we lift \(H_s\) with integer degrees in type \(D_4\). A pinned diagram automorphism \(\sigma\) satisfies \(\sigma F=F\sigma\), since \(F=F_2^f\) has diagram component \(1\).

\begin{lemma}[A fixed cocharacter]
\label{spind:even-alcove}
Given \(d\in\{1,2,4\}\), we let \(s\ne1\) be eligible in \(T^*\). Then, \(H_s\) fixes a cocharacter \(\nu\) with \(\mathbf L(\nu)=\mathbf L\), except possibly when \(d=1,2\) and \(s\) is the order \(3\) class of {\rm Lemma~\ref{spind:even-three}}.
\end{lemma}
\begin{proof}
At \(d=4\), \(|s|\) divides \(q^2+1\) and \(\gcd(|s|,6)=1\). In \(W(D_4)\rtimes\mathfrak S_3\), we write \(H\) for the stabilizer of \(s\). Thus, \(|H|\) divides \(1152\). The torus map \(v\mapsto\prod_{h\in H}h(v)\) has image in \(((\mathbf T^*)^H)^\circ\) and acts by \(s\mapsto s^{|H|}\). Thus, \(s\in((\mathbf T^*)^H)^\circ\) since \(\gcd(|s|,|H|)=1\). Let \(E_0\) be the \(H\)-fixed cocharacter space. If \(\alpha(s)=1\), the reflection \(r_\alpha\) is in \(H\) and \(\alpha|_{E_0}=0\). Conversely, \(\alpha|_{E_0}=0\) gives \(\alpha(s)=1\). Hence, for generic integral \(\nu\in E_0\), the parabolic \(\mathbf P(\nu)\) has dual Levi \(\Cen_{\mathbf X^*}(s)\). In particular, \(\mathbf L(\nu)\) is rational.

At \(d=1,2\), we write \(s=x_s+\Lambda\) with \(\Lambda=\mathbb Z^4+\mathbb Z(1/2,1/2,1/2,1/2)\) and \(s\) of odd order. Let \(\Phi_{\rm aux}\) have short roots \(\pm e_i\pm e_j\) and long roots \(\pm2e_i,(\pm1,\pm1,\pm1,\pm1)\). Thus, \(\Phi_{\rm aux}\) has type \(F_4\), with coroot lattice \(\Lambda\) and Weyl group \(W(D_4)\rtimes\mathfrak S_3\). In a closed alcove, choose \(x_s\). By \citeby[Propositions~3.11 and~3.13(a)]{BonnafeQuasi}, \(H=\langle r_\alpha\mid \alpha(x_s)\in\mathbb Z\rangle\) in the finite Weyl group. Thus, \(E_0\) is tangent to the face containing \(x_s\). If \(E_0\ne0\), take the Levi \(\mathbf L_{\rm aux}\) with roots zero on \(E_0\). The integral roots at \(x_s\) span \(E_0^\perp\), so \(\Cen_{\mathbf L_{\rm aux}}(s)\) has full semisimple rank in \(\mathbf L_{\rm aux}\). The adjoint factors of \(\mathbf L_{\rm aux}\) have types \(A,B,C\). By \citeby[Theorem~5.1 and Table~II]{BonnafeQuasi}, the image of \(s\) has order \(1\) or \(2\) in each factor. Thus, in \(\mathbf L_{\rm aux}\), \(s\) is central. The short roots of \(\mathbf L_{\rm aux}\) are exactly the \(D_4\) roots with \(\alpha(s)=1\). Hence, a generic integral \(\nu\in E_0\) gives \(\mathbf L(\nu)=\mathbf L\). Finally, \(H_s\) fixes \(\nu\), and an inner correction in \(\mathbf L\) fixes \(\mathbf U(\nu)\).
If \(E_0=0\), \citeby[Theorem~5.1 and Table~I]{BonnafeQuasi} gives \(|s|=3\) for the nonidentity isolated class of \(F_4\) in characteristic \(2\). Next, for \(\Phi_{\rm aux}\), the simple roots are \(e_2-e_3,e_3-e_4,2e_4,e_1-e_2-e_3-e_4\). The highest root \(2e_1\) has coefficients \(2,4,3,2\). Thus, the vertex at the coefficient \(3\) is \(x_s=(1/2,1/6,1/6,1/6)\), and \(x_s+\Lambda=(0,-1/3,-1/3,-1/3)+\Lambda\).\qedhere
\end{proof}

\begin{lemma}[The class of order three]\label{spind:even-three}
At the vertex \(s\) of {\rm Lemma~\ref{spind:even-alcove}}, the three pairs \((\chi_i,\phi_i)\) satisfy \(\succeq_c\) for the mixed actions of \(\mathcal H_p\) and \(\Aut(X)_P\) with graph and field automorphisms.
\end{lemma}
\begin{proof}
Put \(t=1\) at \(d=1\) and \(t=-1\) at \(d=2\). On \(T^*\), Frobenius acts by \(tq\), so \(s\in T^*\) is rational exactly when \(3\mid q-t\). In \(W(D_4)\), the last three coordinates of \(s\) have stabilizer \(\mathfrak S_3\). Indeed, \(\Lambda\cap\frac13\mathbb Z^4=\mathbb Z^4\), and even sign parity fixes coordinate \(1\). Hence, the \(W(D_4)\)-orbit has size \(192/6=32\). The integral short roots are \(\pm(e_i-e_j)\) for \(2\le i<j\le4\). By \citeby[Theorem~5.1(b) and Table~I]{BonnafeQuasi}, the centralizer in \(F_4\) has type \(A_2\widetilde A_2\). Thus, \(|H|=36\). The diagram image has order \(36/6=6\), so the extended orbit equals \(W(D_4)s\). Since \(-1\in W(D_4)\) and \(|s|=3\), coefficient powers of \(s\) leave \(\mathcal E(X,s)\) invariant.

By \citeby[Lemma~8.1(ii)]{FeitMS}, the two factors of \(L\) are \(G_3(t)\) and a torus of order \(q-t\). Put \(G_3(1)=\mathrm{GL}_3(q)\) and \(G_3(-1)=\mathrm{GU}_3(q)\). By \citeby[Theorem~14]{Green} and \citeby[Theorem~5.1]{TV}, the unipotent degrees of \(G_3(t)\) are \(1,q(q+t),q^3\). Thus, \citeby[Proposition~11.5.6]{ExcDM} gives \(\chi_i(1)\) by multiplication by \([X:L]_{2'}\). For \(I=M_{\lambda_s|_T}\), \citeby[(11.5)]{ExcBRJordan} gives \(I/T=C_{W(D_4)}(s)\). Hence, \([M:I]=32\). The local degrees of \(\phi_i=\operatorname{Ind}_I^M((\lambda_s|_I)\eta_i)\) are \(32,64,32\), where \(\eta_i\) runs through \(\Irr(I/T)=\Irr(\mathfrak S_3)\) via inflation and \(\lambda_s\) is the linear character of \(L\) for \(s\). Thus, the stabilizers fix each \(\chi_i\) by its degree. On \(I\), a restorer of \(\lambda_s|_T\) fixes \(\lambda_s\) after correction in \(M\). The action on \(I/T\cong\mathfrak S_3\) is inner, so each \(\eta_i\) is fixed. By \citeby[Lemma~4.1]{EnguehardMichel}, \(v_3(|X|)=v_3(|L|)=4v_3(q-t)+1\), so \(3\nmid\chi_i(1)\phi_i(1)\). Since \(p\mid q-t\) and \(s\) is eligible, the factors \(1,q(q+t),q^3\) and the index \(32\) are \(p\)-units, as is \([X:L]_{2'}\).

Let \(\Pi\) act on \(X\) by left \(X\), right \(M\) and \(\Aut(X)_P\), as in \textup{Section~\ref{red:cyclic-block}}. Since \(Z(X)=1\), the base is \(B_0=X\times M\), and Sylow conjugacy gives \(\Pi/B_0\cong\Out(X)\). Set \(\psi=\chi\otimes\phi^\vee\) for one pair \((\chi,\phi)\). Let \(\Pi_2\) be the preimage of \(C_2\times\langle F_2\rangle\), with diagram subgroup \(C_2\). Thus, \(H_2=\langle r_{2e_1},\mathfrak S_3\rangle\le H\), where \(\mathfrak S_3\) permutes coordinates \(2,3,4\). Hence, \(H_2\) fixes \(\nu=(0,1,1,1)\), whose zero roots in \(D_4\) form \(A_2\). With \(\mathbf U=\mathbf U(\nu)\), the construction of \textup{Proposition~\ref{spind:even-central}} gives \(E_2\) on \(\Pi_2\). If \(\sigma\in\mathcal H_p\) acts by \(s\mapsto s^{-1}\), the rational lift of \(-1\) in \(M\) restores \(s\) with diagram component \(1\). Thus, the mixed stabilizer of \(\psi\) fixes \(E_2\).

Let \(\Pi_3/B_0\in\Syl_3(\Pi/B_0)\). Since \(X=[X,X]\), \(\det\psi|_X=1\). On \(T\), inversion by the lift of \(-1\) gives \((\det\psi|_T)^2=1\). Since \(|T|\) is odd, \(\det\psi\) factors through \(M/T=W(D_4)\). Thus, \((\det\psi)^2=1\) since \(W(D_4)\) is generated by involutions. As \(\Pi_3/B_0\) is a \(3\)-group and \(3\nmid\psi(1)\), \citeby[Corollary~6.28]{IsaacsCT} gives the unique extension \(E_3\) with determinant of \(3'\)-order. Thus, the Galois stabilizer of \(\psi\) fixes \(E_3\), including when \(3\mid f\).

Put \(h=[\Pi:\Pi_3]\), so \(3\nmid h\) and \([\Pi:\Pi_2]=3\). Take \(c_2,c_3\in\mathbb Z\) with \(3c_2+hc_3=1\). In \textup{Section~\ref{red:cyclic-block}}, the virtual character is \(\Xi=c_2\operatorname{Ind}_{\Pi_2}^{\Pi}(E_2)+c_3\operatorname{Ind}_{\Pi_3}^{\Pi}(E_3)\). By \citeby[Problem~5.6]{IsaacsCT}, \(\Xi|_{B_0}=(3c_2+hc_3)\psi=\psi\). Since \(E_j^\sigma=E_j\) for \(\sigma\) fixing \(\psi\), we have \(\Xi^\sigma=\Xi\). On the fibre product \(B_I\) of \textup{Section~\ref{red:cyclic-block}}, we fix \(\Xi\circ\pi_I\) for \(\pi_I:B_I\to\Pi\). Consequently, \textup{Corollary~\ref{exc:projective}} gives paired models of \(\chi,\phi\), with equal scalars on the kernel \(\ker\pi_I\).\qedhere
\end{proof}

\begin{proof}[Proof of Theorem~\ref{spind:even-family}]
\hypertarget{work-D693}{}
By \citeby[proof of Corollary~8.7]{FeitMS}, \(X\) is the universal cover of \(X/Z(X)\), except at \(D_4(2)\). At \(D_4(2)\), \citeby[Theorem~1.1]{JohDefining} covers \(p=2\), and \citeby[Lemma~4.1(2)]{RSF} covers odd \(p\). If \(n\ge5\) or \(X\) has type \({}^2D_4\), \textup{Lemma~\ref{spind:even-base}} gives \(M\). Then, for \(s\ne1\), \textup{Proposition~\ref{spind:even-central}} gives the maps on \(\mathcal E(X,s)\). At \(s=1\), \citebyresult[Theorem~D]{RSST} gives the comparison on \(M\).

In split type \(D_4\), the periods \(d=3,6\) have the cyclic comparison on \(\N_X(P)\). Next, for \(d=1,2,4\), \textup{Lemma~\ref{spind:even-alcove}} gives the ordinary radical \(\mathbf U\), except at the vertex \(s\) of \textup{Lemma~\ref{spind:even-three}}. At that vertex, \(\Xi\) gives \(\succeq_c\) for diagram group \(\mathfrak S_3\). Otherwise, on the stabilizer of \((\chi,\phi)\), construct \(\Phi_s\) as in \textup{Proposition~\ref{spind:even-central}}. The Levi \(\mathbf L\) has factors of types \(A_1,A_2,A_3\), with \(H_s\) permuting isomorphic factors. \citeby[Theorem~D]{RSST} treats \(\mathcal E(X,1)\) over \(1_T\). Thus, for each \(p\) we choose a single \(M\). Hence, the orbits \(\mathcal O_s\) partition \(\Irr_{p'}(M)\) by \textup{Proposition~\ref{spind:even-central}}.\qedhere
\end{proof}

\subsectionanchor{spind:twelfth}

Let \(S={}^3D_4(q)\), with \(q=s^f\) for a prime \(s\). The Schur multiplier of \(S\) is trivial. By \citeby[\S9.2]{FeitMS}, \(\Out(S)\) is cyclic of order \(3f\), generated by the prime field Frobenius \(\phi\). Next, set \(F=\tau F_s^f\), with diagram triality \(\tau\). In odd characteristic, the central kernel \(Z\) of the simply connected isogeny \(\pi\) is a Klein four group. Thus, \(F\) permutes the three elements of \(Z\setminus\{1\}\) cyclically. In characteristic \(2\), \(Z\) has only the point \(1\). Hence, \(Z^F=1\) and \(z\mapsto z^{-1}F(z)\) is onto \(Z\) on geometric points. By \citeby[Proposition~1.4.13]{GeckMalle}, \(\pi:\mathbf G_{\rm sc}^F\to\mathbf G_{\rm ad}^F\) is an isomorphism, with \(\pi(\mathbf T^F)=(\pi\mathbf T)^F\) on rational tori.
By \citeby[Theorem~3.1 and Table~I]{BabaiPalfySaxl}, choose \(T=\mathbf T^F\) cyclic of order \(m=\Phi_{12}(q)=q^4-q^2+1\). \(\gcd(m,|S:T|)=1\) by \citeby[proof of Theorem~3.1]{BabaiPalfySaxl}. Thus, \(P=T_p\in\Syl_p(S)\) for \(p\mid m\). By \citeby[Lemma~3.3]{BabaiPalfySaxl}, each prime \(r\mid m\) has \(\operatorname{ord}_r(q)=12\).

\begin{lemma}\label{spind:regular}
Each \(x\in T\setminus\{1\}\) has geometric centralizer \(\mathbf T\) in \(\mathbf G_{\rm sc}\). Similarly, each \(x^*\in T^*\setminus\{1\}\) has geometric centralizer \(\mathbf T^*\) in \(\mathbf G_{\rm ad}\). In particular, \(\N_S(P)=\N_S(\mathbf T)\) and \(\Cen_S(P)=T\).
\end{lemma}
\begin{proof}
By \citeby[Theorem~3.1]{BabaiPalfySaxl}, \(C_S(x)=T\) when \(x\ne1\).
By \citeby[Theorem~14.16(a)]{MalleTesterman},
\(\mathbf C=C_{\mathbf G_{\rm sc}}(x)\) is connected. If \(\mathbf C>\mathbf T\),
the Borel radical gives \(s\mid|\mathbf C^F|\)
by \citeby[Corollary~21.12 and Proposition~23.8]{MalleTesterman}.
Since \(|\mathbf C^F|=|T|\), \(\mathbf C=\mathbf T\).
Each \(x^*\in T^*\setminus\{1\}\) has a unique odd-order lift \(x\) by
\citeby[Theorems~3.8 and~3.12]{IsaacsFGT}. Thus, \(x\) is \(F\)-fixed
and lifts of \(C_{\mathbf G_{\rm ad}}(x^*)\) fix \(x\).
Consequently, \(C_{\mathbf G_{\rm ad}}(x^*)=\pi(\mathbf T)=\mathbf T^*\).
\(C_{\mathbf G_{\rm sc}}(P)=\mathbf T\)
and \(C_S(P)=T\). Since \(P\) is characteristic in \(T\), \(\N_S(P)=\N_S(\mathbf T)\).
\qedhere
\end{proof}

\begin{proposition}\label{spind:primitivecor}
At \(p\mid\Phi_{12}(q)\), the nonunipotent \(\chi\in\Irr_{p'}(S)\) correspond bijectively to the \(\psi\in\Irr_{p'}(M)\) above \(\theta\ne1_T\), with \(M=\N_S(P)\). The pairs \((\chi,\psi)\) satisfy \(\succeq_c\). Thus, with {\rm \citeby[Theorem~D]{RSST}} on \(M\), \(\imn(S,p)\) holds.
\end{proposition}
\begin{proof}
Let \(\chi\in\mathcal E(S,x)\cap\Irr_{p'}(S)\) with \(x\ne1\).
By \citeby[Proposition~11.5.6]{ExcDM}, \([\mathbf G_{\rm ad}^F:C_{\mathbf G_{\rm ad}}(x)^F]\) is prime to \(p\).
Thus, some conjugate of \(x\) centralizes \(P^*\).
By Lemma~\ref{spind:regular}, take \(x\in T^*\) with \(\Cen_{\mathbf G_{\rm ad}}(x)=\mathbf T^*\).
For the dual weight \(\theta\), \citeby[Theorem~4.3]{SpinDM} gives \(\chi=\varepsilon R_{\mathbf T}^S(\theta)\)
of degree \(|S:T|_{s'}\). By \citeby[Table~3, torus~6]{SpinGS}, \(M/T\cong C_4\).
Since \(\Cen_{\mathbf G_{\rm ad}}(x)=\mathbf T^*\), the stabilizer of \(\theta\) in \(M/T\) is trivial.
By \citeby[Theorem~6.11]{IsaacsCT}, \(\psi=\operatorname{Ind}_T^M\theta\) is the unique irreducible above \(\theta\), with \(\psi(1)=4\).
Thus, \(\chi\mapsto\psi\) is indexed by the \(M/T\)-orbits of nontrivial \(\theta\).
By \citeby[Lemma~2.23]{SpinRuhDerived}, \(R_{\mathbf T}^S\) is equivariant under \(\Gamma=\Aut(S)_P\).
By \citeby[Corollary~3.3.14]{GeckMalle}, \(R_{\mathbf T}^S(\theta)^\sigma=R_{\mathbf T}^S(\theta^\sigma)\).
Ordinary induction is equivariant under \(\Gamma\times\HH\), and \(\varepsilon\) depends only on \(\mathbf T\). Thus, \(\chi\mapsto\psi\) is equivariant.
By \citeby[Theorem~D and its proof]{RSST}, the unipotent \(p'\)-characters match inflations of \(\Irr_{p'}(M/T)\),
since \(1_T\) is the sole unipotent character of \(T\).

Set \(A=\Aut(S)\). If the image of \(\phi^k\) in \(A/S\) fixes \(\chi\), \(\phi^k\) fixes the geometric class of \(x\). Thus, for a conjugate \(x_0\in\mathbf T_0^*\) in the pinned torus, some \(w\in W(D_4)\) satisfies \(w(x_0)=x_0^{s^k}\), up to replacing \(\phi^k\) by its inverse. Given a prime \(r\mid |x|\), \(\operatorname{ord}_r(s)\mid k|w|\). Since \(\operatorname{ord}_r(s^f)=12\), \(v_2(\operatorname{ord}_r(s))=v_2(f)+2\). A signed permutation \(w\) with \(8\mid |w|\) has a negative \(4\)-cycle. But \(W(D_4)\) has even sign parity. Hence, \(v_2(|w|)\le2\), so \(2^{v_2(f)}\mid k\) and \([A_\chi:S]\) is odd.

By \citeby[\S5, torus~6]{SpinGS}, \(-1\in M/T\) acts on \(T\) by inversion. Thus, \(\theta^{-1}\) lies in the orbit of \(\theta\), so \(\chi\) and \(\psi\) are real. Put \(B=\N_A(P)\). By \citeby[Lemma~1.13]{IsaacsFGT}, \(A=SB\) and \(S\cap B=M\). Thus, by equivariance, \(B_\psi=B_\chi\) and \(B_\psi/M\cong A_\chi/S\). By \citeby[Lemma~2.1]{NTRationalClasses}, we obtain unique real extensions \(\widehat\chi,\widehat\psi\) on \(A_\chi,B_\psi\). \(\sigma(\bar z)=\overline{\sigma(z)}\) on \(\mathbb Q(\zeta_{|A|})\), so each mixed return of \((\chi,\psi)\) fixes \(\widehat\chi,\widehat\psi\). Hence, both associated models have \(\alpha=\mu_{a,\sigma}=1\). For \(\succeq_c\) in \textup{Definition~\ref{def:inductive}}, let \(m_0:S\rtimes B\to A\) act by \((x,b)\mapsto xb\). We compose the two models with \(m_0\) on \(S\rtimes B_\chi\) and \(M\rtimes B_\psi\), respectively. Since \(\Cen_A(S)=1\), \(\Cen_{S\rtimes B}(S)=\ker m_0\le M\rtimes B\). On \(\ker m_0\), both models are trivial. Finally, \(M<S\) because \(1<T<S\) and \(S\) is simple, while \(B\) normalizes \(M=\N_S(P)\). Thus, the pair has \(\succeq_c\) on the universal cover \(S\).\qedhere
\end{proof}

\subsectionanchor{spind:subfield}

\begin{proposition}\label{spind:globalfield}
Suppose that \(S={}^3D_4(q)\) with \(q=s^f\), \(F=\tau F_s^f\), and \(d\in\{1,2,3,6\}\).
Put \(A=S\rtimes E\), where \(E=\langle\phi\rangle\) has order \(3f\).
Each nonunipotent \(\chi\in\Irr(S)\) has an extension \(\widetilde\chi\) to \(A_\chi\)
fixed by \((A\times\HH)_\chi\).
\end{proposition}
\begin{proof}
By \citeby[Proposition~9.17(i)--(iii)]{FeitMS}, isolated-series characters extend to \(A\) over \(\mathbb Q\). Thus, the extension is fixed by \((A\times\HH)_\chi\). For a nonisolated series, \citeby[Theorem~1]{SpinVG} gives that \(x\) and \(x^{-1}\) are conjugate in \(S\), so \(\chi\) is real.
If \(2\nmid[A_\chi:S]\), \citeby[Lemma~2.1]{NTRationalClasses} gives a unique real extension \(\widetilde\chi\),
so \((A\times\HH)_\chi\) fixes it. Otherwise, \(f\) is even and \(j=\phi^{3f/2}\in A_\chi\).
Put \(F_0=\tau^2F_s^{f/2}\). Since \(\tau^3=1\), \(F_0^2=F\). Since \(\tau|_S=\phi^{-f}\),
\(F_0|_S=\phi^{-3f/2}=j\). Thus, in the adjoint form \(S=\mathbf G_{\rm ad}^{F_0^2}\) and \(S^j=\mathbf G_{\rm ad}^{F_0}\).
By \citeby[Proposition~5.4.2]{ExcKaw}, the nonunipotent \(\chi=\chi^j\) has multiplicity \(1\) in \(\operatorname{Ind}_{S^j}^S 1_{S^j}\).
Since \(j\in E\) and \(E\) is abelian, \(E\) normalizes \(S^j\). Hence, the permutation module \(\mathcal V=\mathbb Q[S/S^j]\) affords a rational character of \(A\).
By \citeby[proof of Lemma~3.12]{FeitMS}, the unique constituent of \(\mathcal V|_{A_\chi}\) above \(\chi\) is an extension \(\widetilde\chi\).
Since \(A/S\) is abelian, \(A_\chi\lhd A\). Thus, the character of \(\mathcal V|_{A_\chi}\) is \(A\times\HH\)-invariant.
Thus, each return to \(\chi\) fixes its unique constituent \(\widetilde\chi\).\qedhere
\end{proof}

\subsectionanchor{spind:remaining}

Let \(p\) be odd with \(p\nmid q\) and \(p\mid |S|\). Thus, outside \textup{Proposition~\ref{spind:primitivecor}}, \(d\in\{1,2,3,6\}\) from \(|S|\). Let \(\mathbf G\) be the simply connected \(D_4\) group with pinned split torus \(\mathbf T_0\), and put \(W=W(D_4)\). Given any \(d\), we work with \(F'=\operatorname{Int}(n)\tau F_s^f\) and \(S=\mathbf G^{F'}\). \(F_s\) will fix the complement \(V\) of \(T=\mathbf T_0^{F'}\) pointwise.
At \(d=1,2\), put \(\mathbf S_d=(\mathbf T_0^\tau)^\circ\). Given a regular dominant integral cocharacter \(\lambda\), the sum \(\nu=\lambda+\tau\lambda+\tau^2\lambda\) is regular and belongs to \(Y(\mathbf S_d)\). Hence, \(\Cen_{\mathbf G}(\mathbf S_d)=\mathbf T_0\). In the pinned subgroup \(G_2(s)\), take the complement \(V\) of the split torus by \citeby[Theorem~1.1 and \S3]{SpinGS}. Thus, \(V\) is fixed pointwise by \(\tau\) and \(F_s\), with Weyl image \(W^\tau=W(G_2)\). The central involution \(v\in V\) lifts \(-1\in W^\tau\), since \(-1\) acts on \(Y(\mathbf S_d)\otimes\mathbb Q\) as the longest element. Let \(n=1\) at \(d=1\) and \(n=v\) at \(d=2\). On \(Y(\mathbf S_d)\), the scalars of \(F'\) are \(q\) at \(d=1\) and \(-q\) at \(d=2\). Thus, \(\mathbf S_d\) is the Sylow \(d\)-torus, by the multiplicity \(2\) of \(\Phi_d\) in \(|S|\). By \citeby[Table~3, tori~1 and~7]{SpinGS}, the relative Weyl group is \(W^\tau\). The chosen lifts in \(V\) give \(M=\N_{\mathbf G}(\mathbf S_d)^{F'}=T\rtimes V\).

Next, at \(d=3,6\), take tori \(4,5\) of \citeby[\S5 and Table~3]{SpinGS}. The central root in \citeby[\S5]{SpinGS} is \(r_2\), and \(r_{12}=r_1+2r_2+r_3+r_4\). Let \(n_i\) lift the reflection in \(r_i\), and set \(n_0=n_1n_3n_4n_{12}\) above \(-1\). Thus, with \(\operatorname{Int}(n)(g)=ngn^{-1}\), choose \(n=(n_{12}n_2)^{-1}\) at \(d=3\) and \(n=(n_0n_{12}n_2)^{-1}\) at \(d=6\). Put \(w=n\mathbf T_0\in W\). The automorphism \(\tau\) fixes the root groups at \(\pm r_2,\pm r_{12}\), where its signs have order dividing \(2\). Thus, \(\tau(n_2)=n_2\) and \(\tau(n_{12})=n_{12}\). \([n_i,n_j]=1\) for distinct \(i,j\in\{1,3,4\}\), so \(\tau(n_0)=n_0\). Hence, \(\tau(n)=n\), and \(F_s(n)=n\) by the prime field definition of \(n_i\). By \citeby[Table~3]{SpinGS}, the order polynomial of \(T\) is \(\Phi_d^2\), with \(\mathbf S_d=\mathbf T_0\) and \(M/T=C_W(w\tau)\cong\operatorname{SL}_2(3)\).

In the Tits group \(\widehat W\), put \(D=\ker(\widehat W\to W)\) and \(h=\operatorname{Int}(n)\tau\).
By \citeby[\S2]{SpinGS}, \(D=\mathbf T_0[2]\) for odd \(s\) and \(D=1\) for \(s=2\).
Since \(\det(1-w\tau)=\Phi_d(1)^2\) is odd, \(D^h=1\).
For odd \(s\), \citeby[\S5, tori~4 and~5]{SpinGS} gives a complement in \(\widehat W^h\).
Thus, \(V=\widehat W^h\) maps isomorphically onto \(C_W(w\tau)\).
If \(s=2\), the same isomorphism follows from \(D=1\).
In either case, \(M=T\rtimes V\), and \(n\in V\) since \(\tau(n)=n\).
The Tits lifts lie over \(\F_s\), so \(F_s|_V=1\).

By \citeby[Theorem~3.2(2)]{EnguehardMichel}, \(M\) contains \(P\in\Syl_p(S)\). By \citeby[Theorem~3.3]{EnguehardMichel}, \(\mathbf S_d\) is the unique Sylow \(d\)-torus normalized by \(P\), including \(p=3\). Hence, \(\Gamma=\Aut(S)_P\) stabilizes \(\mathbf S_d\). If \(B=\N_A(\mathbf S_d)\), where \(A=\Aut(S)\), the Frattini argument \citebyparen[Lemma~1.13]{IsaacsFGT} gives \(B=M\Gamma\). The group \(M<S\) is solvable, since \(T\) is abelian and \(V\) is dihedral of order \(12\) or \(\operatorname{SL}_2(3)\).

Given \(\theta\in\Irr(T)\), we put \(\theta^+(tv)=\theta(t)\) on \(T\rtimes V_\theta\). The formula is equivariant for \(V\), \(\HH\) and \(F_s\), since \(F_s\) fixes each \(v\in V\). If \(x^{-1}F(x)=n\) transfers \(F'\) to \(F\), then \(F_s(n)=n\) gives \(F_s(x)x^{-1}\in\mathbf G^F\). Thus, \(F_s\) induces \(\phi S\in A/S\) after conjugation by \(x\). In a regular overgroup, \(\widetilde S=S\times Z_{\rm add}\), since \(S\to\mathbf G_{\rm ad}^{F'}\) is an isomorphism. On \(T\times Z_{\rm add}\), the extension of \(\theta\otimes\lambda\) is \(\theta^+\otimes\lambda\). Thus, \citebyresult[Theorem~B]{RSST} gives the equivariant bijection on \(\Irr_{p'}(S)\) and \(\Irr_{p'}(M)\) over \(1_{Z_{\rm add}}\). In the bijection, the rational label \(s^*\) is dual to the weight \(\theta\). In particular, \(\mathcal E(S,1)\cap\Irr_{p'}(S)\) corresponds to \(1_T\), and \citeby[Theorem~D]{RSST} gives \(\succeq_c\) there.

Write \(v\in V\) for the lift of \(-1\) also at \(d=3,6\).
Since \(\tau(n)=F_s(n)=n\), \((F')^3=\operatorname{Int}(n^3)F_s^{3f}\).
Thus, on \(S\) we have \(F_s^{3f}=\operatorname{Int}(b^{-1})\), with \(b=n^3\).
By the Weyl representatives above and \(V\cong M/T\), \(b=1\) for \(d=1,3\) and \(b=v\) for \(d=2,6\).
In particular, \(b\) is central in \(V\), and \(F_s^{6f}=1\) on \(T\).
Let \(u\) have order \(6f\) and act as \(F_s\) on \(T\).
Put \(B^\sharp=T\rtimes(V\times\langle u\rangle)\), with homomorphism to \(B\) given by
\((t,w,u^i)\mapsto\operatorname{Int}(tw)F_s^i\).
The image contains \(M\) and maps onto \(A/S\) of order \(3f\), so the kernel has order \(2\).
Thus, \(k_0=(b,u^{3f})\) generates the kernel since \(F_s^{3f}=\operatorname{Int}(b^{-1})\).

Fix \(\theta\ne1_T\) and let \(L=V_\theta\) and \(\eta\in\Irr(L)\). Then, we find \(\psi=\operatorname{Ind}_{T\rtimes L}^M(\theta^+\eta)\) by \citeby{Clifford1937}, with \(\eta\) inflated from \(L\). Put \(K=\N_V(L)_\eta\). At \(d=3,6\), the unique involution \(v\in V\cong\operatorname{SL}_2(3)\) inverts \(T\). Since \(|T|=\Phi_d(q)^2\) is odd, we deduce that \(v\notin L\), so \(|L|=1\) or \(3\). If \(|L|=3\), then \(\N_V(L)=L\times\langle v\rangle\) by the quotient \(V/\langle v\rangle\cong A_4\), and we extend \(\eta\) trivially on \(v\). At \(L=1\), take \(1_K\). Thus, the extension \(\eta_0\) has values in \(\mathbb Q(\zeta_3)\), fixed by \(\HH\) since \(p\equiv1\bmod3\).

At \(d=1,2\), we write \(V=\mathfrak S_3\times\langle v\rangle\). Thus, for the dual label \(s^*\) of \(\theta\), we put \(\Phi_{s^*}=\{\alpha\mid\alpha(s^*)=1\}\) in the simply connected model \(\mathbf G_{\rm sc}\). By connectedness of \(\Cen_{\mathbf G_{\rm sc}}(s^*)\), the full Weyl stabilizer is \(W(\Phi_{s^*})\). Since \(\tau(s^*)\) generates \(\langle s^*\rangle\), we deduce that the positive roots \(\Phi_{s^*}\cap\Phi^+\) are stable under \(\tau\). By Steinberg (Mem.\ AMS \textbf{80} (1968), 1.32), \(L=W(\Phi_{s^*})^\tau\) is a Weyl group. Hence, \(\eta\in\Irr(L)\) of degree \(1\) takes values in \(\{1,-1\}\). Since \([K,K]\le A_3\times1\), we have that the sign \(\eta\) is trivial on \(L\cap[K,K]\). The \(2\)-part of \(K/[K,K]\) has exponent at most \(2\), so \(\eta\) extends to a sign \(\eta_0\) of \(K\). If \(\eta\) is nonlinear, then \(L\) projects onto \(\mathfrak S_3\), since a cyclic subgroup of \(\mathfrak S_3\) has abelian preimage in \(V\). Thus, \(V=L\) or \(V=L\times\langle v\rangle\). In either case \(L\cong\mathfrak S_3\) or \(\mathfrak S_3\times C_2\), so \(\eta\) is rational valued. Hence, we set \(\eta_0=\eta\) when \(K=L\), or extend trivially on \(v\) otherwise. Choose \(\eta_0\) for representatives of the \(V\)-orbits of \((L,\eta)\). This gives a \(V\)-equivariant choice since the stabilizer \(K\) acts on \(\Irr(K)\) by inner automorphisms.

Let \(J=\operatorname{Stab}_{V\times\langle u\rangle}(\theta,\eta)\).
If \((w,u^i)\in J\), then \(w\in K\), since \(u^i\) fixes \(V\) and acts on \(\theta\) by a coprime power.
Let \(\rho_0\) afford \(\eta_0\). On \(T\rtimes J\), put
\(\rho(t(w,u^i))=\theta(t)\rho_0(w)c_0^i\).
If \(\rho_0(b)=I\), set \(c_0=1\). Otherwise, \(d=2\), \(b=v\), and \(\rho_0(b)=-I\).
Take \(c_0\) of order \(2^{v_2(f)+1}\), so \(c_0^{3f}=-1\).
Since \(s^f\equiv-1\bmod p\), \(v_2(\operatorname{ord}_p(s))=v_2(f)+1\), so \(c_0\) has order dividing \(p-1\).
Hence, \(\HH\) fixes \(c_0\). Since \(k_0\) acts trivially on \(T,V\), \(k_0\in J\).
Thus, \(c_0^{6f}=1\) and \(\rho(k_0)=\rho_0(b)c_0^{3f}=I\), so \(\rho\) descends to the image of \(T\rtimes J\) in \(B\).

By \citeby[Theorem~6.11]{IsaacsCT}, the inertia of \(\psi\) in \(B^\sharp\) is \(I^\sharp=M(T\rtimes J)\).
Since \((T\rtimes J)\cap M=T\rtimes L\), \citeby[Problem~5.2]{IsaacsCT} gives
\(\bigl(\operatorname{Ind}_{T\rtimes J}^{I^\sharp}\operatorname{tr}\rho\bigr)|_M=\psi\).
Thus, on \(B_\psi\) this induction gives the extension \(\widetilde\psi\).
For a mixed return of \(\psi\), conjugation by some \(w\in V\) restores \((\theta,\eta)\) by Clifford correspondence.
Since \(\eta_0\) is chosen \(V\)-equivariantly and is \(\HH\)-invariant, the corrected return fixes \(\eta_0\).
\(\HH\) fixes \(c_0\), whose choice depends on \(\rho_0(b)\) with \(b\in\Z(V)\).
Thus, the corrected return fixes \(\operatorname{tr}\rho\). Since \(w\in M\), the original return fixes \(\widetilde\psi\).
By Proposition~\ref{spind:globalfield}, the global extension \(\widetilde\chi\) is mixed invariant on \(A_\chi\).
Thus, both associated models have \(\alpha=\mu_{a,\sigma}=1\).
By the multiplication map \(m_0:S\rtimes\Gamma\to A\) as in Proposition~\ref{spind:primitivecor}, the pair satisfies \(\succeq_c\).

\begingroup
\setlength{\emergencystretch}{3em}

\subsection{Split rank-four Levi series}
\label{spind:quadratic-levis}

\hypertarget{work-D735}{}
\begin{lemma}\label{spind:balanceddegree}
Take the factor \(L\) over \(\F_Q\) from {\rm Section~\ref{spind:levitransfer}}. Next, on the \(2b\)-space, we have that the eigenvalues \(s,-s\) have multiplicity \(b\) each. We allow \(F\) to act as \(1\) or \((s,-s)\) on \(\{s,-s\}\), and compare degrees at odd \(\ell\nmid Q\).
Let \(u=\epsilon Q\) with \(\epsilon=1\) for \(\mathrm{GL}\) and \(\epsilon=-1\) for \(\mathrm{GU}\), and set \(d=\operatorname{ord}_\ell(u)\). Suppose that \(\ell\mid|L|\). If \(F(s)=-s\), then \(\ell\nmid\chi(1)\) gives \(d=2e\). If \(d=2e\), the Jordan character \(\mu\) of \(\mathrm{GL}_b(Q^2)\) has \(\ell'\)-degree exactly when \(\chi\) does. If \(F\) fixes \(s,-s\), write \(b=dk+c\), with \(0\le c<d\). Let \(C^*\) be the dual centralizer. Then, \(|L^*:C^*|\) is an \(\ell\)-unit exactly when \(2c<d\) and \(\ell\nmid\binom{2k}{k}\).
\end{lemma}
\begin{proof}
Put \(a=v_\ell(u^d-1)\) and \(L(j)=ja+v_\ell(j!)\). By \citeby[Lemma~5.2]{SpinMa}, \(v_\ell(u^{di}-1)=a+v_\ell(i)\) for \(i\ge1\). Thus, the order product \(\prod_{i=1}^m(u^i-1)\) has valuation \(L(\lfloor m/d\rfloor)\). If \(F(s)=-s\), the dual centralizer is \(C^*=\mathrm{GL}_b(Q^2)\). If \(2\nmid d\), \(\operatorname{ord}_\ell(Q^2)=d\) and \(v_\ell((Q^2)^d-1)=a\), since \(u^d+1\) is an \(\ell\)-unit. Hence, \(|L|\) and \(|C^*|\) have valuations \(L(\lfloor2b/d\rfloor)\) and \(L(\lfloor b/d\rfloor)\), respectively. Since \(\ell\mid|L|\), \(\lfloor2b/d\rfloor>\lfloor b/d\rfloor\). Thus, \(\ell\mid\chi(1)\) by Jordan degrees \citebyparen[Proposition~11.5.6]{ExcDM}. At \(d=2e\), \(\operatorname{ord}_\ell(Q^2)=e\) and \((Q^2)^e=u^d\). Consequently, both orders have valuation \(L(\lfloor b/e\rfloor)\), and \(v_\ell(\chi(1))=v_\ell(\mu(1))\).
If \(F\) fixes \(s,-s\), the two factors of \(C^*\) have order valuation \(L(k)\) each. Thus, \(v_\ell(|L^*:C^*|)=L(2k+\lfloor2c/d\rfloor)-2L(k)\). If \(2c<d\), this is \(v_\ell\binom{2k}{k}\). Otherwise, the valuation increases by \(a+v_\ell(2k+1)>0\). Finally, when \(v_\ell(|L^*:C^*|)=0\), \(\ell\nmid\chi(1)\) exactly when \(\ell\nmid\mu_1(1)\mu_2(1)\) for the Jordan factors \(\mu_1,\mu_2\).\qedhere
\end{proof}

\hypertarget{work-D734}{}

\hypertarget{work-D736}{}\hypertarget{work-D737}{}\hypertarget{work-D738}{}



\subsectionanchor{spind:opposite}
With \(Q=p^f\) odd, we let \(\ell\ne p\) be odd. 

\hypertarget{work-D739}{}\hypertarget{work-D740}{}
\begin{proposition}[Separately rational linear labels]\label{spind:linear-opposite}
Let \(G=\mathrm{GL}_{2b}(Q)\) have an eligible dual label \(s_0\) with rational eigenvalues \(a,-a\), each of multiplicity \(b\). Then, the sources on \(L,\mathcal N\) give induced models \(\rho_G,\rho_M\) with equal mixed factors on \(G\) and its torus normalizer \(M\). This includes a determinant self twist \(\delta\) of \((\rho_G,\rho_M)\).
\end{proposition}
\begin{proof}
After a common determinant twist the two weights are \(1,\eta\),
where \(\eta\) is quadratic on \(\F_Q^\times\).
Put \(d=\operatorname{ord}_\ell(Q)\) and write \(b=dk+c\), with \(0\le c<d\).
Lemma~\ref{spind:balanceddegree} gives \(2c<d\),
\(\ell\nmid\binom{2k}{k}\), and \(\ell'\)-degree unipotent sources
on the two \(b\)-spaces. Thus the induced global and local labels
are exactly the linear core--quotient pair of Section~\ref{sec:typeA}.
For \(b\ge2\), their common factors are those of
Proposition~\ref{lin:odd-d-parity} when \(d\) is odd and
Proposition~\ref{lin:even-period-cochain} when \(d\) is even.
In the even case the cochain is \(1\) on pure determinant self twists
and is constant on cosets of the native inner field power.
Hence the normalization preserves both the self-twist operators and
that actual power, as in the proof of Proposition~\ref{lin:genericfamilies}.

At \(b=1\), use the rank-two construction in the proof of
Proposition~\ref{spind:uniform-parent-descent}; it gives this same parent
map and includes the actual field and graph centralizer kernels.
For a trivial Sylow projection, use the identity comparison.

The opposite global radicals have order \(Q^{b^2}\); the local
radicals are the maps between the two residual \(c\)-spaces and have
order \(Q^{c^2}\). Their averages have normalizers
\(R_G=Q^{b^2/2}\) and \(R_M=Q^{c^2/2}\).
Lemma~\ref{lin:hcsort} gives inverse opposite averages.
If \(d\) is even, \(b-c=dk\) is even and \(R_G/R_M\in\Q\).
If \(d\) is odd, \cite[Lemma~2.3(d)]{RSST} fixes \(\sqrt Q\).
Thus \(R_G/R_M\) is \(\mathcal H_\ell\)-fixed in either case,
so these averages give the same coefficient factor in both models.
The swap of the two \(b\)-spaces has determinant \((-1)^b\),
which gives the same value for every determinant correction.
Finally, restoring the original weights by \(\kappa\circ\det\)
contributes \(\kappa(\det g)\) at each matched inner correction.
The full mixed factors therefore agree, including the determinant self twist.
\end{proof}

\hypertarget{work-D741}{}\hypertarget{work-D742}{}



\subsectionanchor{spind:determinant-cover}
Let \(Q=p^f\) be odd and \(\ell\ne p\) be prime with \(\ell>2\). On the balanced factor \(G\) of rank \(2b\) in \textup{Section~\ref{spind:levitransfer}}, we let \(F\) be Frobenius. Thus, we find \(F(\xi)=\xi'\) on the linear weights, and \(F(\xi)=\xi\), \(F(\xi')=\xi'\) for \(G\) unitary. Keep \(M\) and the labels \(\lambda_{\rm core},\boldsymbol\nu\) of \textup{Lemma~\ref{spind:balanceddegree}} for characters of \(\ell'\)-degree. If the Sylow \(\ell\)-subgroup has trivial projection on \(G\), we pair each \(\chi\) with \(\chi\). With \(D=\det(G)\), we let \(\eta,\eta_Q\) be quadratic on \(D,\F_Q^\times\), respectively. Next, we put \(\sigma(\zeta_p)=\zeta_p^a\) for \(\sigma\in\mathcal H_\ell\) and \(a\in\F_p^\times\). On finitely many roots \(\zeta\) of \(\ell'\)-order, we choose \(j\) with \(\sigma(\zeta)=\zeta^{\ell^j}\).

\hypertarget{work-D746}{}
\begin{proposition}\label{spind:rational-unitary-mixed}
Suppose that the unitary weights \(\xi,\xi'\) satisfy
\(\xi^{-Q}=\xi\) and \((\xi')^{-Q}=\xi'\).
 Then, the normalized character \(\chi\) and its local correspondent \(\psi\) have equal factors for \((F,\delta,\sigma)\), with field lift \(F\), determinant character \(\delta\) and \(\sigma\in\mathcal H_\ell\). If \(\lambda\ne\mu\), we fix \(K_\chi\) and \(A_{u_J}\) from {\rm Propositions~\ref{prop:unitary-centralizer-line} and~\ref{prop:unitary-mixed-field}}, respectively.
\end{proposition}
\begin{proof}
Put \(d_A=\operatorname{ord}_\ell(-Q)\).
By Lemma~\ref{spind:balanceddegree}, the eligible pair is the unitary
core--quotient pair for this \(d_A\), with the original partitions
\(\lambda,\mu\). If the Sylow projection is trivial, the local group
is the residual group itself and the source map is the identity.
Otherwise, for \(2b\ge4\), apply Lemma~\ref{uni:common-operators}.
It gives common factors on the full stabilizer of field, determinant
and coefficient actions, retaining the matrices at the actual field period.
The proof of Proposition~\ref{spind:uniform-parent-descent} explains the
same change to the marked lifts on \(G,M\).
The inverse transpose is the \(Q\)-power map up to an inner conjugation
by the Hermitian Gram matrix, so it is included in these operators.
For \(\lambda\ne\mu\), the source matrices remain those of
Propositions~\ref{prop:unitary-centralizer-line} and~\ref{prop:unitary-mixed-field};
the common normalization is the one in Lemma~\ref{uni:relativecochain}.

For \(b=1\), the rank-two construction in the proof of
Proposition~\ref{spind:uniform-parent-descent} gives the labelled parent
map with all determinant translations and native centralizer scalars.

In every dimension, the normalized weights are \(1,\eta\).
The nontrivial determinant self twist fixes a parent exactly when
\(\lambda=\mu\), and the same criterion holds locally because the
core and ordered quotient recover the partitions.
For equal partitions, the common self-twist operators have the same
square and mixed conjugations. A common scalar normalization and
Lemma~\ref{red:common-endomorphism} therefore pair their eigenspaces.
For unequal partitions the restrictions are irreducible by
\hyperref[lem:detfiber]{the cyclic-quotient formulas}.
Changing a marked lift \(u\) to \(gu\) replaces its power by
\(g\,{}^ug\cdots{}^{u^{k-1}}g\,u^k\) at exponent \(k\).
The source covariance and equal determinant values give the same
matrix corrections in both models. Finally, a common determinant
twist restores the original two weights and their common central character.
\end{proof}

Proposition~\ref{spind:uniform-parent-descent} covers the four source
configurations on \(G,M\), including exchanged degree-two orbits.
It preserves the determinant self-twist algebra and actual field powers.
Thus the transfer in Section~\ref{spind:levitransfer} has common factors
\(c_G(y,z)=c_M(y,z)\) and mixed functions
\(\mu^G_{g,\sigma}(y)=\mu^M_{g,\sigma}(y)\) on the common quotient \(J\).

\endgroup

\subsectionanchor{spind:split-four-identity}

\begin{proposition}[The torus character of the identity class]
\label{spind:four-identity-domain}\leavevmode\hypertarget{work-D400}{}
Let \(X=\operatorname{Spin}_8^+(q)\), with \(q=r^f\) odd. By {\rm \citeby[proof of Proposition~7.41]{FeitMS}}, the four \(A_1\)-factors in \(\mathrm I(2,2)\) have Frobenius permutation \(v\) in the group \(V\) of double transpositions. At \(v=1\), each \(A_1\)-factor is split over \(\F_q\). Triality permutes the three classes \(v\ne1\) as in {\rm Lemma~\ref{spind:rank-four-involution}}.
Let \(p\ne r\) be an odd divisor of \(|X|\), and write \(\mathcal E_1\) for the series with \(v=1\). Then, \(\mathcal E_1\) has characters of \(p'\)-degree exactly when \(p\ge5\) and \(q\equiv t\bmod p\), with \(t\in\{1,-1\}\). In that case, \(P\in\Syl_p(X)\) lies in a torus \(T_t\) of type \(tI\), and \(\N_X(P)=\N_X(T_t)\). Thus, on \(N=X/\Z(X)\), the weight is \(\theta_t=(\eta_{q-t}\circ l)|_{T_{N,t}}\), with \(l=e_1+e_2\). Its stabilizer is \(W_\theta=W_c\rtimes V\), with \(W_c\simeq C_2^4\) and \(V\simeq C_2^2\). The pinned group \(\mathfrak S_3\) fixes \(\theta_t\) and acts faithfully on \(V\setminus\{1\}\).
\end{proposition}
\begin{proof}
By the Jordan degree formula \citebyparen[Proposition~11.5.6]{ExcDM}, the \(p\)-part of \(\chi(1)\) for \(\chi\in\mathcal E_1\) is \(|X^*:C_{X^*}(l/2)|_p\). Indeed, the four split factors \(A_1(q)\) have unipotent degrees \(1,q\), with central and component indices of \(2\)-power order. Thus, if \(p\nmid q^2-1\), then \(p\mid\chi(1)\) for every \(\chi\in\mathcal E_1\). If \(p\mid q^2-1\), the index away from \(2,r\) is \((q^2+1)^2(q^4+q^2+1)\), by cancellation of \((q^2-1)^4\) in \((q^2-1)(q^4-1)^2(q^6-1)\). At \(q\equiv\pm1\bmod p\), \(q^2+1\equiv2\bmod p\) and \(q^4+q^2+1\equiv3\bmod p\). Hence, \(p\nmid\chi(1)\) exactly when \(p\ge5\).
Since \(|W(D_4)|=192\) and \(|T_t|=(q-t)^4\), \(P\in\Syl_p(T_t)\) is Sylow in \(X\). Given any root \(\alpha\), we find a cocharacter \(\nu\) with \(\langle\alpha,\nu\rangle=\pm1\). Thus, \(\alpha\) is nontrivial on \(P\), and the algebraic torus \(\mathbf T\) is \(\Cen_{\mathbf X}(P)^\circ\). Consequently, \(\N_X(P)\le\N_X(T_t)\). \(\N_X(T_t)\le\N_X(P)\) follows since \(P\) is the unique Sylow \(p\)-subgroup of \(T_t\).

Let \(Q_{\rm rt}\) be the root lattice and \(P_{\rm wt}\) the weight lattice. On \(T_{{\rm ad},t}\), we put \(\widetilde\theta_t=\eta_{q-t}\circ l\), with \(\eta_{q-t}\) quadratic on \(\mu_{q-t}\). Thus, the restriction is \(\theta_t=\widetilde\theta_t|_{T_{N,t}}\), where \(T_{N,t}=T_t\Z(X)/\Z(X)\). The split Borel has \(\theta_+\) for both choices of \(t\), dual to \(l/2\bmod P_{\rm wt}\). If \(t=-1\), the torus changes by \(-I=s_{l_1}s_{l_2}s_{l_3}s_{l_4}\in W_c\). Hence, it leaves \(v=1\). \(l\in Q_{\rm rt}\) gives the trivial character on \(\Z(X)\).

Thus, \(W_\theta\) is the stabilizer of \(l/2\bmod P_{\rm wt}\). By \citeby[proof of Proposition~7.41]{FeitMS}, \(W_\theta=W_c\rtimes V\), with \(W_c=\langle s_{l_i}\mid 1\le i\le4\rangle\) for \(l_1=e_1-e_2,\allowbreak\; l_2=l,\allowbreak\; l_3=e_3-e_4\) and \(l_4=e_3+e_4\). The generators \(k,g\) act on the roots by \((12)(34)\) and \((13)(24)\). The cited triality action fixes \(l_2\) and permutes \(l_1,l_3,l_4\) as \(\mathfrak S_3\). Hence, it acts faithfully on \(V\setminus\{1\}\).
\end{proof}

\begin{lemma}[The endomorphism algebras and their diagonal actions]
\label{spind:four-identity-algebras}\leavevmode\hypertarget{work-D401}{}
Put \(Y_G=\operatorname{Ind}_{B_N}^N\theta_+\), with \(\theta_+\) inflated to \(B_N\). Let \(Y_M=\operatorname{Ind}_{T_{N,t}}^{M_N}\theta_t\), where \(M_N=\N_X(P)/\Z(X)\).
Then, both endomorphism algebras over \(\Q\) are isomorphic to \(\Q[W_c\rtimes V]\). The isomorphisms match the actions of \(\mathfrak S_3\), the field \(F_r\) and the adjoint diagonal quotient \(D_{\rm ad}\).
\end{lemma}
\begin{proof}
The modules \(Y_G,Y_M\) are over \(\Q\). The adjoint inductions \(\widetilde Y_G,\widetilde Y_M\) have source characters \(\widetilde\theta_+,\widetilde\theta_t\), respectively. Thus, Lang's theorem for \(\mathbf T\) \citeby[\S4.2]{ExcDM} gives \(T_{{\rm ad},t}\twoheadrightarrow D_{\rm ad}\). Hence, restriction of functions gives \(Y_G,Y_M\).
In the split model \(Y_G\), we write \(T_s^\theta\) for the Bruhat operator from \(\theta\) to \({}^s\theta\) with representative \(n_s\). The rank-one relations give \((T_s^\theta)^2=(q-1)T_s^\theta+q\) if \(\theta\circ h_s=1\). In the quadratic case \(\theta\circ h_s\ne1\), the open-cell sum \(\sum_{u\in\F_q^\times}\theta(h_s(u))\) is \(0\). Thus, \(T_s^{{}^s\theta}T_s^\theta=q\theta(n_s^2)\) on \(\theta\), with \(n_s^2=h_s(-1)\), cf. \citeby[\S3]{LusztigYun}. Any reduced expression for \(w\) gives the operator \(T_w\).

Next, the sign change \(k\) inverts the roots \(e_2\pm e_i\) for \(i=3,4\). By the pinned \(\mathfrak S_3\)-action, every \(v\in V\setminus\{1\}\) has \(\ell(v)=4\), with all inversions outside \(\{\pm l_i\}\). Thus, we put \(U_1=1\) and \(U_v=q^{-2}T_v\) for \(v\ne1\). Given \(v,v'\ne1\), braid moves leave \((\ell(v)+\ell(v')-\ell(vv'))/2\) opposite crossings. This number is \(4\) if \(v=v'\), and \(2\) otherwise. Since \(V\) fixes the chamber of \(W_c\), each deleted crossing is outside \(\{\pm l_i\}\) and has coroot sign \((-1)^{(q-1)/2}\). Hence, the signs have product \(1\), and the powers of \(q\) give \(U_vU_{v'}=U_{vv'}\).

Given \(i\in\{1,3,4\}\), we put \(H_i=T_{s_i}\), where \(s_i=s_{l_i}\). Define \(H_2=U_vH_iU_v^{-1}\) for \(v(i)=2\). If \(i,vi\in\{1,3,4\}\), length addition in \(vs_i=s_{vi}v\) gives \(U_vH_i=H_{vi}U_v\). Consequently, \(H_2\) is independent of \(i\), and \(\mathfrak S_3\) permutes the \(H_i\) as the \(l_i\). Each pair \(\{i,j\}\) has a \(V\)-translate in \(\{1,3,4\}\). Thus, \([H_i,H_j]=0\) and \((H_i-q)(H_i+1)=0\). In \(\prod_{i\in I}H_i\,U_v\), each wall \(l_i\) for \(i\in I\) has multiplicity \(1\). Consequently, each deleted wall \(\alpha\) lies outside \(\{\pm l_i\}\) and contributes \(q\theta(h_\alpha(-1))\ne0\). Thus, distinct \((I,v)\) give distinct Bruhat cosets \(B_N(\prod_{i\in I}s_i)vB_N\). \citeby[Lemma~5.2 and Problem~5.6]{IsaacsCT} gives \(\dim_{\Q}\operatorname{End}_N(Y_G)=|W_\theta|\). Thus, \(h_i=(2H_i-(q-1))/(q+1)\) and \(U_v\) give the group algebra \(\Q[W_c\rtimes V]\).

\hypertarget{work-D402}{}
Given \(Y_M\), we put \(F_t=\operatorname{Int}(n_t)F_q\), with \(n_+=1\) and \(n_-=n_0\), the positive Tits lift of \(-I\). The longest braid relation gives \(n_0n_s=n_sn_0\) for each simple \(s\), so \(F_t(n_s)=n_s\). On \(Y_M\), we let \(L_v u(x)=u(n_v x)\) for the positive Tits lift \(n_v\) of \(v\in V\). Each opposite crossing has sign \((-1)^{(q-t)/2}\). Thus, \(L_vL_{v'}=L_{vv'}\), since the crossing count is \(2\) or \(4\) when \(v,v'\ne1\). Since \(\theta_t(h_{s_i}(-1))=1\), the outer operators \(L_{n_{s_i}}\) square to \(1\) and satisfy \(L_{n_{s_i}}L_{n_{s_j}}=L_{n_{s_j}}L_{n_{s_i}}\). Define \(h_2=L_vh_iL_v^{-1}\) when \(v(i)=2\). Consequently, the \(W_\theta\)-cosets give a basis indexed by \((I,v)\). In both algebras the generators are \(h_i,L_v\), taking \(L_v=U_v\) on \(Y_G\). \(F_r\) fixes both sets, and \(\mathfrak S_3\) permutes their indices identically.

Given \(a\in T_{{\rm ad},t}\), choose a spin lift \(a'\) and put \(z=F_t(a')(a')^{-1}\in\Z(X)\). On the operator for \(w\in W_\theta\), the scalar from \(a\) is the quadratic value on \((l-wl)(a)\). Thus, for \(\lambda_w=(l-wl)/2\in P_{\rm wt}\), the scalar is \(\lambda_w(z)\). Indeed, the exponent on \(\lambda_w(a')\) is \(q-1\) for \(t=1\), and \(-(q+1)\) for \(t=-1\). Hence, inversion has no effect on \(\lambda_w(z)\in\{\pm1\}\). Given \(s_i\), we have \(\lambda_{s_i}\in Q_{\rm rt}\). The classes for \(k,g\) are \(e_2\) and \((e_1+e_2-e_3-e_4)/2\bmod Q_{\rm rt}\). Thus, they generate \(P_{\rm wt}/Q_{\rm rt}\cong C_2^2\). Consequently, the quotient \(D_{\rm ad}\) fixes \(h_i\) and multiplies \(L_v\) by the characters of \(V\), with boundary \(z\) on \(Y_G,Y_M\).
\end{proof}

\begin{lemma}[The field operator on the inverted torus]
\label{spind:four-identity-field}\leavevmode\hypertarget{work-D403}{}
If \(t=-1\), the module \(Y_M\) of {\rm Lemma~\ref{spind:four-identity-algebras}} admits a field operator \(B\) with \(\HH\)-fixed coefficients and
\([B,\mathfrak S_3]=1.\)
On \(\widetilde Y_M\), it has \(B^f=R(n_0^{-1})\).
\end{lemma}
\begin{proof}
First, let \(\mathbf H\) be generated by \(\mathrm{SL}_2\) at \(e_2-e_3\) and the diagonal \(\mathrm{SL}_2\) on the outer roots \(l_1,l_3,l_4\). The subgroup \(\mathbf H\) is connected, defined over \(\F_r\) and fixed pointwise by \(\mathfrak S_3\). It contains \(n_0\). Indeed, for the central simple reflection \(s_0\), we have that the element \(c=s_0s_1s_3s_4\) has \(c^3=-I\). The word for \(c^3\) has length \(12=|\Phi^+|\), so its Tits lift is \(n_0\in\mathbf H\). By Lang's theorem \citebyparen[Theorem~4.2.9]{ExcDM}, \(g\in\mathbf H\) with \(g^{-1}F_q(g)=n_0\). After conjugation by \(g\), we obtain the split field lift \(gF_r(g)^{-1}F_r\), whose factor \(gF_r(g)^{-1}\) is \(F_q\)-fixed since \(F_r(n_0)=n_0\).

Write \(R(h)u(x)=u(xh)\) and \(B_0u(x)=u(F_r^{-1}x)\). On the \(F_t\)-fixed group, \(F_q=\operatorname{Int}(n_0^{-1})\), so \(B_0^f=L_{n_0}R(n_0^{-1})\), where \(L_{n_0}u(x)=u(n_0x)\). Since \(n_0\) fixes \(\widetilde\theta_t\), the adjoint module \(\widetilde Y_M\) has the operator \(L_{n_0}\). \(L_{n_0}^2=1\) on \(\widetilde Y_M\), and \(L_{n_0}\) satisfies \(L_{n_0}D=DL_{n_0}\) for \(D\in\{R(h),h_i,L_v,B_0\}\cup\mathfrak S_3\). With \(e_\pm=(1\pm L_{n_0})/2\), we put \(D=\operatorname{ord}_p(r)\). Since \(q\equiv-1\bmod p\), \(D/\gcd(D,f)=2\). Thus, a primitive \(\alpha\in\mu_D\) has \(\alpha^f=-1\), and \(\HH\) fixes \(\alpha\) because \(D\mid p-1\). Consequently, \(B=(e_++\alpha e_-)B_0\) has \(B^f=(e_+-e_-)B_0^f=R(n_0^{-1})\). Since \(e_\pm\) are central in \(\operatorname{End}_{M_N}(Y_M)\), \(B\) and \(B_0\) give equal actions on \(\operatorname{End}_{M_N}(Y_M)\).
\end{proof}

\begin{proposition}[The sixteen branches under full triality]
\label{spind:four-identity-all}\leavevmode\hypertarget{work-D404}{}
Let \(p\) and \(\mathcal E_1\) satisfy {\rm Proposition~\ref{spind:four-identity-domain}}. Then, \(\mathcal E_1\) corresponds to the characters of \(\N_X(P)\) over the Weyl orbit of \(\theta_t\) with trivial central character on \(\Z(X)\). On pairs \((\chi,\psi)\), {\rm Definition~\ref{def:inductive}} holds for \(D_{\rm ad},F_r,\mathfrak S_3\).
\end{proposition}
\begin{proof}
In \(\Q[W_c\rtimes V]\), we index the weights of \(W_c\) by \(I\subseteq\{1,2,3,4\}\). Its trivial extension to \(V_I=\operatorname{Stab}_V(I)\) gives the source for each \(\xi\in\Irr(V_I)\). By Clifford theory \citebyparen{Clifford1937}, we obtain \(L_{I,\xi}\), with signed permutations in the \(V/V_I\)-basis. For \(|I|=0,4\), there are eight modules of dimension \(1\). For \(|I|=1,3\), we find two of dimension \(4\). \(|I|=2\) gives three \(V\)-orbits with \(|V_I|=2\). Hence, we obtain \(6\) modules of dimension \(2\).

On \(N\), the Borel induction \(Y_G\) is torus Lusztig induction at \(l/2\). Thus, every constituent is in \(\mathcal E_1\). By \citeby[proof of Proposition~7.41, Step~2]{FeitMS}, the \(V\)-orbit of a label \(I\) contributes \(|V_I|\) constituents. Thus, \(\mathcal E_1\) has \(8+2+6=16\) characters, all in \(Y_G\). On \(M_N\), the constituents of \(Y_M\) lie over \(W(D_4)\theta_t\) and exhaust that set. Since \([W(D_4):W_\theta]=3\), their degrees are \(3,6,12\), all prime to \(p\).

By \textup{Lemma~\ref{spind:four-identity-algebras}}, a primitive central idempotent \(e\) of \(\Q[W_c\rtimes V]\) gives the paired summands \(eY_G,eY_M\). Thus, \(eY_G\) is \(\chi\)-isotypic and \(eY_M\) is \(\psi\)-isotypic. On \(\widetilde Y_G,\widetilde Y_M\), the adjoint actions are over \(\Q\), as are \(F_r,\mathfrak S_3\) in the split models. At \(t=-1\), \textup{Lemma~\ref{spind:four-identity-field}} gives \(B\) with \(\HH\)-fixed entries. Thus, on \(\widetilde Y_G,\widetilde Y_M\), the parent maps act identically on \(e\) and are fixed by \(\HH\). Since \(e\) is over \(\Q\), the pairs \(\chi,\psi\) have equal stabilizers for \(D_{\rm ad},F_r,\mathfrak S_3,\HH\).

Put \(C=K[W_c\rtimes V]\), with \(K=\Q^{\rm ab}\).
The matched actions on \(C\), established in
Lemma~\ref{spind:four-identity-algebras}, identify the two restriction
commutants. The adjoint parent models are ordinary; their field and
diagram operators are fixed by \(\HH\), including the normalized
\(B\) for \(t=-1\). Thus the common coefficient multiplier is \(1\).
Lemma~\ref{red:common-endomorphism} gives on
\(\operatorname{Hom}_C(eY_M,eY_G)\) an invariant ordinary extension
of \(\chi\otimes\psi^\vee\).
The inflated actions factor through \(\Aut(N)\), where
\(C_{\Aut(N)}(N)=1\); centralizing pairs therefore act trivially.
Every outer coset has a Sylow-restoring representative.
At \(t=-1\), the retained normalization \(B^f=R(n_0^{-1})\)
also matches the inner field power.
Consequently Corollary~\ref{exc:projective} gives
\hyperref[eq:triple]{\(\succeq_c\)}.
\end{proof}

\subsectionanchor{spind:split-four-quartic}

\begin{lemma}[The rational class and its degree cut]
\label{spind:four-quartic-domain}\leavevmode\hypertarget{work-D405}{}
In {\rm Section~\ref{spind:split-four-identity}}, we fix \(X,N,q=r^f\). By {\rm \citeby[Proposition~7.41]{FeitMS}}, we set \(\alpha=-e_1-e_4\), \(\beta_1=e_1-e_2\), \(\beta_2=e_1+e_2\) and \(\beta_3=e_3+e_4\). Next, we put \(l=\sum_i\beta_i\), \(x=l/4\bmod P_{\rm wt}\) and \(\mu=2\alpha+l\). Thus, the roots integral on \(x\) are \(\{\pm\mu\}\). The cocharacter \(\mu\) defines a Levi \(\mathbf L\) with roots \(\{\pm\beta_i\}_{i=1}^3\). Put \(w_i=s_{\beta_i}\), \(J=w_1w_2w_3\) and \(V=\langle w_1w_2,w_1w_3\rangle\).
Let \(p\ne r\) be an odd divisor of \(|X|\), and put \(t=\eta_q(-1)\). Then, the split \(\mathrm Q(1,2)\) series has characters of \(p'\)-degree exactly when \(p\ge5\), \(p\mid q-t\) and the rational class has component \(v=1\) in \(V\). Consequently, both labels \(1,\mathrm{St}\) contribute at \(\mu\).
\end{lemma}
\begin{proof}
Put \(a=(q-1)/2\bmod2\). By \citeby[(7.42) and Proposition~7.41]{FeitMS}, the rationalizing Weyl element is \(vJ^a\), with \(v\in V\), and \(\mu\) remains split. Thus, for the signs \(t_i\) of \(vJ^a\) on \(\beta_i\), the centralizer order away from \(2,r\) is \((q^2-1)\prod_{i=1}^3(q-t_i)\). By Jordan degrees \citebyparen[Proposition~11.5.6]{ExcDM}, we must have \(p\mid q-t'\) for some \(t'=\pm1\). Next, we put \(A=v_p(q-t')\). The valuations of \(|X|\) and the centralizer order are \(4A+v_p(4!)\) and \(A(1+|\{i:t_i=t'\}|)\), respectively. Hence, \(p'\)-degree requires \(p\ge5\) and \(t_i=t'\) for each \(i\). Since \(v\in\langle w_1w_2,w_1w_3\rangle\), \(v=1\) and \(t'=(-1)^a=t\). Conversely, the two valuations equal \(4A\), and \(1,q\) are prime to \(p\).
\end{proof}

\begin{lemma}[Four simultaneous eigenspaces in each global label]
\label{spind:four-quartic-global}\leavevmode\hypertarget{work-D406}{}
For each label \(\nu\in\{1,\mathrm{St}\}\) at \(\mu\), the four constituents are eigenspaces for \(J_I\), for even \(I\subseteq\{1,2,3\}\). We have \(J_IJ_{I'}=J_{I'}J_I\) for even \(I,I'\subseteq\{1,2,3\}\). \(F_r,\sigma\) fix \(J_I\), and \(\gamma\in\mathfrak S_3\) acts by \(J_I\mapsto J_{\gamma I}\). A diagonal with boundary \(z\) multiplies \(J_I\) by \(\lambda_I(z)\), with
\(\lambda_I=\tfrac12\sum_{i\in I}\beta_i.\)
\end{lemma}
\begin{proof}
Let \(\mathbf L_{\rm ad}\) be the adjoint Levi for \(\mu\). Its map to \(\mathrm{PGL}_2^3\) has connected torus kernel since \(\alpha,\beta_1,\beta_2,\beta_3\) form a character lattice basis for \(\mathbf L_{\rm ad}\). By Lang's theorem \citebyparen[Lemma~4.2.13(i)]{ExcDM}, we obtain \(L_{\rm ad}\twoheadrightarrow\mathrm{PGL}_2(q)^3\). On each factor, we choose \(\pi\) from \textup{Lemma~\ref{spind:odd-extracted-weil}} with central scalar \(1\). Thus, for \(q\equiv1\bmod4\), the pair on \(\mathrm{SL}_2(q)\) is quadratic principal. Given \(q\equiv3\bmod4\), it is quadratic cuspidal. In dual \(\mathrm{SL}_2\), the eigenvalues are \(i,-i\). Consequently, the quartic weight on \(\mathrm{PGL}_2(q)\) gives the quadratic weight on \(\mathrm{SL}_2(q)\). With central label \(1\), the three factors give \(x=l/4\).

Next, on \(L_{\rm ad}\), take the pullback of \(\pi^{\boxtimes3}\). Write \(d_i\) for the quadratic determinant of factor \(i\). Then, the image of \(L\) consists of \(d_1=d_2=d_3\), since the coroots \(\beta_i^\vee\) have even pairings with \(\beta_j\) and \(\alpha^\vee\) has pairings \((-1,-1,-1)\). The image contains \(\mathrm{PSL}_2(q)^3\). On factor \(i\), we put \(J_i\) as in \textup{Lemma~\ref{spind:odd-extracted-weil}}. Thus, \(J_i^2=F_r^f=1\) and \([F_r,J_i]=1\) on \(\pi\). The coefficient factor on \(J_i\) is \(\eta_q(b_\sigma)\), so \(J_I=\prod_{i\in I}J_i\) is fixed for even \(I\). Thus, the four quotient characters \(\delta_I=\prod_{i\in I}d_i\) fix \(\pi^{\boxtimes3}\). By reciprocity, the four \(J_I\) span the commutant on \(L\). The permutation \(\gamma\in\mathfrak S_3\) acts by \(J_I\mapsto J_{\gamma I}\) and satisfies \(\gamma F_r=F_r\gamma,\ \gamma\sigma=\sigma\gamma\).

By \citeby[proof of Proposition~7.41]{FeitMS}, induction from \(L_{\rm ad}\) has two constituents \(\widetilde\rho_1,\widetilde\rho_{\mathrm{St}}\), each with multiplicity \(1\). By Jordan degrees, \(\widetilde\rho_{\mathrm{St}}(1)=q\widetilde\rho_1(1)\). Thus, both summands \(\widetilde\rho_\nu\) are invariant. Extend \(J_I\) by \(f(x)\mapsto\delta_I(x)J_I f(x)\), with \(\delta_I\) on \(D_{\rm ad}\). For the diagonal with boundary \(z\), \(\delta_I=\lambda_I(z)\) by \textup{Lemma~\ref{spind:four-identity-algebras}}, with \(\lambda_I=\tfrac12\sum_{i\in I}\beta_i\). The four classes \(\lambda_I\bmod Q_{\rm rt}\) give all characters of \(D_{\rm ad}\). Thus, \(D_{\rm ad}\) is transitive on the lifted \(J_I\)-eigencharacters. By \citeby[proof of Proposition~7.41]{FeitMS}, \(\widetilde\rho_\nu|_N\) has four distinct constituents of multiplicity \(1\), so the \(J_I\)-eigenspaces give the four \(\chi\).
\end{proof}

\begin{proposition}[The eight quartic constituents on the torus normalizer]
\label{spind:four-quartic-all}\leavevmode\hypertarget{work-D407}{}
Under {\rm Lemma~\ref{spind:four-quartic-domain}}, the eight characters at \(x=l/4\) correspond to \(\Irr(M_N\mid W(D_4)\theta)\), with \(\theta\) on \(T_{N,t}\). Moreover, {\rm Definition~\ref{def:inductive}} holds on the pairs \((\chi,\psi)\) for \(\mathfrak S_3\) and the coefficient action, including \(\sigma(i)=-i\).
\end{proposition}
\begin{proof}
Let \(\widetilde\theta=\xi_t\circ l\) on \(T_{{\rm ad},t}\), with \(\xi_t\) of order \(4\) on \(\mu_{q-t}\), and put \(\theta=\widetilde\theta|_{T_{N,t}}\). By \citeby[Proposition~7.41 and (7.42)]{FeitMS}, \(J\) exchanges the two choices of \(\xi_t\). If \(t=-1\), the torus of type \(-I=Js_\mu\) differs from \(J\) by the connected reflection \(s_\mu\), so the torus has \(v=1\). By \citeby[Proposition~7.41]{FeitMS}, the stabilizer of \(x\) is \(W_\theta=\langle s_\mu\rangle\times V\). Since \(\lambda_I\notin Q_{\rm rt}\) for nonempty even \(I\), the stabilizer of \(\widetilde\theta\) is \(\langle s_\mu\rangle\).

Take Chevalley lifts \(m_i,m_\mu\) for \(\beta_i,\mu\) with \(m_im_\mu=m_\mu m_i\). Given \(m_\mu\), take \(e_\mu=[e_\alpha,(\prod_i\operatorname{ad}e_{\beta_i})e_\alpha]\) and its normalized negative root vector \(e_{-\mu}\). Since \(D_iD_j=D_jD_i\) for \(D_i=\operatorname{ad}e_{\beta_i}\) and string constants are \(\pm1\), the vectors \(e_{\pm\mu}\) are fixed by \(\mathfrak S_3\). Thus, \(m_\mu\) is diagram fixed. On \(T_{{\rm ad},t}\), all lifts are rational since \([n_0,m_i]=[n_0,m_\mu]=1\). The pairings \(\langle l,\beta_i^\vee\rangle=2\) and \(\langle l,\mu^\vee\rangle=0\) give \(\widetilde\theta(m_i^2)=\widetilde\theta(m_\mu^2)=1\). Hence, on \(Y(\theta)=\operatorname{Ind}_{T_{N,t}}^{M_N}\theta\), the products \(L_{m_\mu}^{\varepsilon}L_{m_I}\) for \(\varepsilon=0,1\) give the basis indexed by \(W_\theta\). On the adjoint model, the stabilizer \(\langle s_\mu\rangle\) gives the two irreducible parents \(\widetilde\tau_\pm\), with \(L_{m_\mu}=\pm1\). Each \(\widetilde\tau_\pm\) has four eigenspaces for \(L_{m_I}\) on \(M_N\). A diagonal with boundary \(z\) fixes \(L_{m_\mu}\). Since \(l-w_Il=2\sum_{i\in I}\beta_i\) for \(w_I=\prod_{i\in I}w_i\), its scalar on \(L_{m_I}\) is \(\lambda_I(z)\) by \textup{Lemma~\ref{spind:four-identity-algebras}}, for \(t=1,-1\).

On the two induced spaces \(Y(\widetilde\theta^{\pm1})\), we put \(m_J=m_1m_2m_3\). Then, \(L_{m_J}\) exchanges the two spaces, with \(L_{m_J}^2=1\) and \(F_r,\mathfrak S_3\) fixing \(L_{m_J}\). Write \(C_\sigma\) for coefficient action and \(B_0\) for inverse field pullback. With \(a_r=[r\equiv3\bmod4]\), put \(u_\sigma=[\sigma(i)=-i]\). Thus, \(B_1=L_{m_J}^{a_r}B_0\) and \(T_\sigma=L_{m_J}^{u_\sigma}C_\sigma\) act on \(Y(\widetilde\theta)\). \(T_\sigma\) satisfies \(T_\sigma D=DT_\sigma\) for \(D\in\{R(g),B_1,L_{m_I},L_{m_\mu}\}\cup\mathfrak S_3\). If \(t=1\), then \(2\mid fa_r\) and we set \(B=B_1\), with \(B^f=1\). If \(t=-1\), then \(a_r=1\) and \(2\nmid f\). Thus, \(B_1^f=C R(n_0^{-1})\) by \textup{Lemma~\ref{spind:four-identity-field}}, with \(C=L_{m_J}L_{n_0}\). Both factors invert \(\widetilde\theta\), and \(L_{m_J}L_{n_0}=L_{n_0}L_{m_J}\). \(L_{m_J}^2=L_{n_0}^2=1\). Consequently, \(C^2=1\) on \(Y(\widetilde\theta)\), and \(C\) satisfies \(CD=DC\) for \(D\in\{B_1,T_\sigma,L_{m_I},L_{m_\mu}\}\cup\mathfrak S_3\). Thus, \(B=CB_1\) has \(B^f=R(n_0^{-1})\). By \textup{Lemma~\ref{spind:four-identity-field}}, conjugation by \(g\) gives the marked field on \(M_N\).

\hypertarget{work-D408}{}
Pair \((\widetilde\rho_1,\widetilde\tau_+)\) and \((\widetilde\rho_{\mathrm{St}},\widetilde\tau_-)\) by matching the \(J_I\)-eigencharacters of
Lemma~\ref{spind:four-quartic-global} with the \(L_{m_I}\)-eigencharacters. Thus, the diagonal scalars \(\lambda_I(z)\), the permutations of \(I\) and the actions of \(B,T_\sigma\) give equal mixed stabilizers of \((\chi,\psi)\). The multiplicities in \(\widetilde\rho_\nu|_N,\widetilde\tau_\pm|_{M_N}\) are \(1\). Thus, on \(I_\chi,I_\psi\), restriction gives ordinary extensions of \(\chi,\psi\). On \(I_\psi\), the extensions are equivariant for \(T_\sigma\), and on \(I_\chi\) for the global coefficient maps. Hence, \(\mu_{y,\sigma}=\mu'_{y,\sigma}=1\). On \(\Z(X)\) both models have scalar \(1\). By \textup{Proposition~\ref{spind:four-identity-all}}, the scalar on \(\Cen_{X\rtimes D}(X)\) is \(1\). The local degree is \(\psi(1)=[W(D_4):W_\theta]=24\) for each of the eight \(\psi\), and \(p\nmid24\). Finally, \(\langle l,\alpha^\vee\rangle=-3\) gives \(\operatorname{ord}(\theta)=4\). Thus, the orbit \(W(D_4)\theta\) is disjoint from the quadratic orbit \(W(D_4)\theta_t\).
\end{proof}

\subsectionanchor{spind:four-vector-classes}

\begin{lemma}[The degree cut on the vector representative]
\label{spind:four-vector-domain}\leavevmode\hypertarget{work-D409}{}
Let \(X=\operatorname{Spin}_8^+(q)\). By {\rm \citeby[Lemma~7.38(ii)]{FeitMS}}, \(\mathrm I(1,3)\) and the two \(\mathrm U(4)\) classes form one \(\mathfrak S_3\)-orbit. First, compare the vector class \(\mathrm I(1,3)\), then its two translates of type \(\mathrm U(4)\). Hence, for the characteristic toral base \(Q\) of \(P\) in {\rm Section~\ref{spind:exchanged-symbols}}, we compare on \(M=\N_X(Q)\) even when \(Q<P\).
In \(X=\operatorname{Spin}_8^+(q)\), we let \(V_-,V_+\) be the eigenspaces of dimensions \(2,6\) for the vector class \(s\). Next, we write \(t\in\{\pm1\}\) for their common sign. Then, for \(d=\operatorname{ord}_p(q)\), the eligible pairs \((t,d)\) are \((+,1),(+,3),(-,2),(-,6)\). Set \(e=1\) at \(d=1,2\) and \(e=3\) at \(d=3,6\). If \(e=1\) and \(p\ge5\), every partition \(\lambda\vdash4\) gives \(p'\)-degree. If \(e=3\) or \(p=3\), the partitions are \((4),(2,2),(1^4)\). Each \(\lambda\) gives constituents \(\chi_1,\chi_2\).
\end{lemma}
\begin{proof}
By \citeby[Proposition~7.40]{FeitMS}, the signs of \(V_-,V_+\) multiply to \(+1\). Thus, both signs are \(t\). Jordan degrees \citeby[Proposition~11.5.6]{ExcDM} give the index \((q^4-1)(q^3+t)/(q-t)\) away from \(2,r\), since the centralizer order contributes \((q-t)(q^3-t)(q^2-1)(q^4-1)\). If \(p\mid q-t\), then \((q^4-1)/(q-t)\equiv4t\bmod p\) and \(q^3+t\equiv2t\bmod p\). Thus, \(p\) does not divide the index. If \(d=3,6\) and \(q^3\equiv t\bmod p\), \(p\nmid(q^4-1)(q^3+t)\). With \(-t\) in place of \(t\), the index has positive \(p\)-valuation in either case. At \(d=4\), the factor \(q^4-1\) gives positive valuation for both signs \(t\). Finally, \(d\) divides one of \(2,4,6\), so the list is exhaustive.

With \(u=tq\), we let \(\chi_\lambda\) be a constituent at \(\lambda\). If \(e=1\), the hook degree formula gives \(v_p(\chi_\lambda(1))=v_p(f^\lambda)\), with \(f^\lambda=4!/\prod_{h\in\operatorname{Hook}(\lambda)}h\). Indeed, for each hook \(h\), \(v_p(u^h-1)=v_p(u-1)+v_p(h)\), giving \(4v_p(u-1)\) in each product. If \(p=3\), \(f^{(3,1)}=f^{(2,1,1)}=3\), so these diagrams are excluded. If \(e=3\), the only numerator factor divisible by \(p\) is \(u^3-1\). Thus, the hook set contains \(3\) exactly for \((4),(2,2),(1^4)\), and \(p\ge7\) since \(d\mid p-1\). The order-two component fixes \(\lambda\), so \citeby[Proposition~7.40]{FeitMS} gives \(\chi_1,\chi_2\).
\end{proof}

\begin{lemma}[The marked global lines and the two orientations]
\label{spind:four-vector-global}\leavevmode\hypertarget{work-D410}{}
Given any allowed \(\lambda\), a similitude \(h\) of nonsquare multiplier exchanges \(\chi_1,\chi_2\). Isometries, field maps and \(\HH\) fix \(\chi_1,\chi_2\) individually. The scalar at \(z_0\) is \(1\), and the scalar at \(-I\) on \(\Omega\) is \(t\eta_q(-1)\). Consequently, \(\chi_i\) has an extension \(\widetilde\chi_i\) to its isometry and field inertia \(I_i\), fixed by \(\HH\).
\end{lemma}
\begin{proof}
First, for \(\eta_1=\eta_2\), take the parent \(\Phi\) and field operator \(B\) on \(O_4^+(q)\) from \textup{Lemma~\ref{spind:equal-rank-one}}. Restore the hyperbolic planes \(E_j\oplus E_j^\vee\) for \(j=1,2\) in \(V_+\), in that order. Thus, on each \(\mathrm{GL}(E_j)\), the extracted character is \(1\). At \(E_1\) the rank-two label is \(1\) or \(\mathrm{St}\). If \(t=+\), both rank-one flags give coefficient \(1\). Similarly, for \(t=-\), the flag over \(\F_{q^2}\) gives coefficient \(1\). Thus, the unequal ranks at \(E_1\) distinguish the factor of \(L_1\).

By \citeby[proof of Proposition~7.40]{FeitMS}, take the labels at \(E_2\). Thus, for \(t=+\), the \(W(D_2)\)-label is \(1\boxtimes1\) for \(\lambda=(4),(3,1),(2,2)\), and \(\mathrm{sgn}\boxtimes\mathrm{sgn}\) for \(\lambda=(2,1,1),(1^4)\). Similarly, for \(t=-\), restrict \(W(B_2)\) to \(W(B_1)\) and choose one sign in dimension \(2\). Thus, the branches at ranks \(2,3\) pair with multiplicity \(1\). Both centralizers have component \(k\). The opposite flags at \(E_2\) form one orbit under \(C^\circ(s)^{F_q}\).

On the line Levi \(L_j\), the character \(\nu\) restricts to \(\eta_q\) on \(\mathrm{GL}(E_j)\), whereas the extracted character is \(1\). Hence, the twists \(\nu,\det\nu\) move the parent \(\Phi_j\). Also, \(\Phi_j\det\ne\Phi_j\), by \textup{Lemma~\ref{spind:equal-rank-one}} at \(E_1\) and irreducible restriction at \(E_2\). Thus, on \(L_j\), \textup{Proposition~\ref{spind:unequal-nondegenerate-parent}} gives multiplicity \(1\) for the marked branch \(\chi_i\). Thus, \(R(g),F_r,T_\sigma\) act on \(V_{\chi_i}\). Over \(\Omega_4^+(q)\), the parent twist groups are \(\langle\nu\rangle,\langle\det\nu\rangle\). Consequently, at \(E_1\), the restrictions differ. At \(E_2\), the pairing gives \(\chi_1\ne\chi_2\). The nonsquare similitude \(h\) gives \(\widehat\chi_1^h=\widehat\chi_2\) on the chosen extensions. Finally, on \(\mathrm{GL}(E_j)\) the scalar at \(-I\) is \(1\), so \(-I\) acts on each final branch by \(t\eta_q(-1)\).
\end{proof}

\begin{proposition}[The two local branches and their geometric orbit]
\label{spind:four-vector-all}\leavevmode\hypertarget{work-D411}{}
For the vector forms \((t,d)\) and allowed labels \(\lambda\) of
{\rm Lemma~\ref{spind:four-vector-domain}}, each form gives one orbit
of weights on \(T\cap\Omega\) in \(M=\N_X(Q)\). Given any allowed \(\lambda\), we find two \(p'\)-degree characters \(\psi_1,\psi_2\) over that orbit. The pairing \(\chi_i\leftrightarrow\psi_i\) from {\rm Lemma~\ref{spind:four-vector-global}} extends to the \(\mathfrak S_3\)-orbit and satisfies \(\succeq_c\) on all three classes.
\end{proposition}
\begin{proof}
At \(e=1\), we put \(H=T\rtimes(C_2\wr\mathfrak S_4)\), with \(T=(C_{q-t})^4\), and \(H_0=H\cap\Omega=\ker\det\cap\ker\nu\). The torus planes \(V_i\) are the reciprocal weight pairs of \(Q\). Thus, \(M\) is the spin preimage of \(H_0\), since \(Q\) is the \(p\)-part of \(T\). Put \(\theta=\eta_1\otimes1\otimes1\otimes1\) on \(T\), with \(\eta_1\) quadratic on \(V_1\). Extend \(\theta\) trivially on \(C_2\times W(B_3)\). On the first \(C_2\) take sign \(+1\). On \(W(B_3)=W(D_3)\times\langle-I_3\rangle\), we choose \(S^\lambda\) on \(W(D_3)\cong\mathfrak S_4\) and sign \(+1\) on \(-I_3\). Then, the induced \(\rho_\lambda\) has degree \(4f^\lambda\) by \citeby{Clifford1937}.

On \(T\), the twist \(\nu\) takes \(\theta\) to \(1\otimes\eta_2\otimes\eta_3\otimes\eta_4\). The twist \(\det\) acts by \((\epsilon_1,\epsilon_3)\mapsto(-\epsilon_1,-\epsilon_3)\). Hence, \(\rho_\lambda|_{H_0}\) is irreducible by reciprocity. Let \(h\) be a similitude of nonsquare multiplier \(m\). On a split plane \(V_i\), take \(\operatorname{diag}(m,1)\), whose torus correction at inversion is \(m\). Next, on a nonsplit \(V_i\), take multiplication by \(a\) with \(a^{q+1}=m\). Its correction \(a/a^q\) has quadratic value \(\eta_q(m)=-1\). Thus, on \(V_1\), the sign \(\epsilon_1\) changes. On \(V_2,V_3,V_4\), the weights \(1\) give trivial corrections and the maps \(h|_{V_i}\) are \(\mathfrak S_{\{2,3,4\}}\)-equivariant. Thus, the restrictions have signs \((+1,+1)\) and \((-1,+1)\) modulo simultaneous sign change. Conversely, \(\theta|_{T\cap H_0}\) has lifts \(\theta,\theta\nu|_T\). Since \(\det\) acts by \((\epsilon_1,\epsilon_3)\mapsto(-\epsilon_1,-\epsilon_3)\), the lift \(\theta\) gives two restrictions at each \(\lambda\), of degree \(4f^\lambda\).

\hypertarget{work-D412}{}
At \(e=3\), the active space \(V_A\) has three reciprocal pairs of nontrivial \(Q\)-weights, and \(V_R=V^Q\) is the residual plane. Thus, \(\Cen_{\mathbf X}(Q)^\circ\) is a torus and \(H=(C_{q^3-t}\rtimes C_6)\times(C_{q-t}\rtimes C_2)\). The weight \(\theta\) is trivial on \(C_{q^3-t}\) and quadratic on \(C_{q-t}\). Write \(j\bmod6\) for the \(C_6\)-label and \(\epsilon\) for the residual \(C_2\)-sign. The twist \(\det\) takes \((j,\epsilon)\) to \((j+3,-\epsilon)\), since the \(C_6\)-generator inverts three coordinates. On \(C_{q^3-t}\), the twist \(\nu\) is nontrivial, by the norm onto \(\F_q^\times\) for \(t=+\) and the quadratic spinor norm for \(t=-\). Hence, each parent restricts irreducibly to \(H_0\).

Take a common nonsquare multiplier \(m\). For split \(V_A=U\oplus U^\vee\), we put \(h|_U=mI\) and \(h|_{U^\vee}=I\). Similarly, on the nonsplit \(V_A\), take multiplication by \(a\in\F_{q^6}\) with \(\N_{\F_{q^6}/\F_{q^3}}(a)=m\). Thus, both maps centralize \(C_{q^3-t}\), and the weight \(1\) gives trivial corrections on \(C_6\). With \(h|_{V_R}\) as above, the similitude changes only \(\epsilon\). Pair \(j=0,1,2\) with \(\lambda=(4),(2,2),(1^4)\), respectively, and take \(\epsilon=\pm1\). Since the two lifts differ by \(\nu|_T\), the relation \((j,\epsilon)\sim(j+3,-\epsilon)\) gives precisely these six restrictions. \(6\mid p-1\), so the roots \(\zeta_6^j\) are fixed by \(\HH\).

\hypertarget{work-D413}{}
For the torus \(T\), we set \(F_v=\operatorname{Int}(v)F_q\) on the split model. With \(c=(234)\), let \(\epsilon_{\rm all}\) invert the four planes. If \(e=1\), we set \(v=1\) at \(t=+\) and \(v=\epsilon_{\rm all}\) at \(t=-\). If \(e=3\), we set \(v=c\) at \(t=+\) and \(v=c\epsilon_{\rm all}\) at \(t=-\). Thus, \(v\) lifts to spin over \(\F_r\): the inversions lift by products of \(e_i+f_i\), with even length and norm \(1\). Also, \(c\) has determinant \(1\) on the isotropic half \(U\). The signed complements are over \(\F_r\). By Lang's theorem \citebyparen[Theorem~4.2.9]{ExcDM}, we choose \(g^{-1}F_q(g)=v\). Consequently, the field lift is \(gF_r(g)^{-1}F_r\), with \(f\)-th power \(gv^{-1}g^{-1}\).

On the local model \(\rho_\lambda\), the field \(F_r\) fixes \(\theta\) and the matrices on the complement \(C\) in \(H=T\rtimes C\). Thus, its matrix is \(1\). Since \(v^{-1}\) is central in the complement at \(e=1,3\) and fixes \(\theta\), its scalar is \(\zeta\in\mu_d\). The natural \(v\) has order dividing \(d\). Next, put \(D=\operatorname{ord}_p(r)\). Since \(D/\gcd(D,f)=d\), we choose \(\alpha\in\mu_D\) with \(\alpha^f=\zeta\). Thus, the field matrix \(\alpha I\) has the marked \(f\)-th power, and \(\HH\) fixes it since \(D\mid p-1\). The matrices of \(S^\lambda\) and the labels \(\zeta_6^j\) are also \(\HH\)-fixed. Finally, the scalar at \(-I\) is \((-1)^{(q-t)/2}=t\eta_q(-1)\), and the scalar at \(z_0\) is \(1\).

\hypertarget{work-D414}{}
Thus, the graph \(\gamma\) and field \(F_r\) give extensions of \(\chi_i,\psi_i\), fixed by \(\HH\). A nonsquare \(h\) acts by \((\chi_1,\psi_1)\mapsto(\chi_2,\psi_2)\). In the natural overgroup, an element \(gF_r^j\) centralizing \(\Omega\) has \(j=0\bmod f\), since \(F_r^j\) is outer for \(0<j<f\). By Schur's lemma on \(V\), \(g\in\{\pm I\}\). Hence, the scalars at \(-I,z_0\) coincide on \(\chi_i,\psi_i\). Pullback to \(X\) gives ordinary extensions, with \(\mu_{y,\sigma}=\mu'_{y,\sigma}=1\).

The quadratic weight on \(T\cap\Omega\) has point \(x_{\rm v}=e_1/2\bmod P_{\rm wt}\), since \((qw-1)x_{\rm v}=(qt-1)e_1/2\) for the Weyl element \(w\) on the singleton. If \(e=1\), the four points \(e_i/2\) are rationally conjugate. If \(e=3\), \(w\) cycles the active \(e_i\), so \(x_{\rm v}\) is the only rational point in \(W(D_4)x_{\rm v}\). By \citeby[Lemma~7.38]{FeitMS}, its translates are \(x_-=(1,1,1,-1)/4\) and \(x_+=(1,1,1,1)/4\). Even signed permutations and the shift \(\tfrac12(1,1,1,1)\) fix sign parity modulo \(\Z^4\). Thus, \(W(D_4)x_-,W(D_4)x_+,W(D_4)x_{\rm v}\) are pairwise disjoint. Since \(2x_-,2x_+,2x_{\rm v}\in P_{\rm wt}\), \(\HH\) fixes each of \(x_-,x_+,x_{\rm v}\). By \citeby[Lemma~7.38(iii)]{FeitMS}, the \(\mathfrak S_3\)-stabilizer of \(x_{\rm v}\) is the natural graph group \(C_2\). By Sylow conjugacy, we choose lifts \(a\) with \(P^a=P\). Hence, \(Q^a=Q\). Any two lifts with equal \(x_{\rm v}^a\) differ by the compared stabilizer of \(x_{\rm v}\). Thus, each pair \((\chi_i^a,\psi_i^a)\) has equal mixed factors.
\end{proof}

\begin{corollary}[Nonidentity quasi-isolated series in split rank four]
\label{spind:four-nonidentity}
With \(X=\operatorname{Spin}_8^+(q)\) and \(q\) odd, we let \(p\ne r\) be odd. Then, the \(p'\)-parts of the series \(\mathcal E(X,s)\) for nonidentity quasi-isolated \(s\) correspond to disjoint subsets of \(\Irr(\N_X(Q))\). The pairs satisfy \(\succeq_c\) equivariantly for \(\mathfrak S_3,\HH\).
\end{corollary}
\begin{proof}
By \citeby[Lemma~7.38]{FeitMS}, the types are \(\mathrm I(2,2),\mathrm Q(1,2),\mathrm I(1,3),\mathrm U(4)\). Thus, at \(d=1,2\), the comparison for \(\mathrm I(2,2)\) is in \textup{Proposition~\ref{spind:four-identity-all}}. At \(d=4\), \textup{Lemma~\ref{spind:rank-four-involution}} gives ten branches at \(k\), with central character \(\lambda\). Since \(\ker\lambda=\langle z_0\rangle\), its stabilizer in \(\mathfrak S_3\) is the natural graph group \(C_2\). The comparison at \(k\) covers \(C_2\), \(D_{\rm ad}\) and \(F_r\) with mixed returns. \(\HH\) fixes \(\lambda\), so a mixed return fixes \(\ker\lambda\). Given a second kernel \(Z_1\), transport the models by a lift \(a\) with \(\langle z_0\rangle^a=Z_1\) and \(P^a=P\). Two such lifts differ by a \(\lambda\)-stabilizer. Hence, on \(\Z(X)\), distinct \(\lambda\) give disjoint images.

By \textup{Proposition~\ref{spind:four-quartic-all}}, the \(\mathrm Q(1,2)\) orbit at \(d=1,2\) has weight of order \(4\). Thus, at \(d=3,6\), only the orbits of \(x_{\rm v},x_-,x_+\) occur, by \textup{Proposition~\ref{spind:four-vector-all}}. At \(d=1,2\), the quadratic point for \(\mathrm I(2,2)\) is \(x_2=(e_1+e_2)/2\). The point \(x_2\) has two half-integral coordinates modulo \(P_{\rm wt}\), so \(W(D_4)x_2\) is disjoint from the orbits of \(x_{\rm v},x_-,x_+\). The \(\mathrm I(2,2)\) identity-component and \(\mathrm Q(1,2)\) comparisons have \(Q=P\) for the eligible \(p\). Thus, the disjoint images lie in \(\Irr(M)\), with \(M=\N_X(Q)\).
\end{proof}

\subsectionanchor{spind:four-rational-fibres}

\begin{lemma}[Recovering the Sylow torus from its finite base]
\label{spind:four-common-torus}\leavevmode\hypertarget{work-D415}{}
With \(X=\operatorname{Spin}_8^+(q)\) and \(q=r^f\) odd, we let \(p\ne r\) be an odd divisor of \(|X|\). Thus, we put \(d=\operatorname{ord}_p(q)\). Write \(X=\mathbf X^F\) and \(X^*=(\mathbf X^*)^{F^*}\). Next, we fix \(P\in\Syl_p(X)\) and a Sylow \(d\)-torus \(\mathbf S\) normalized by \(P\).
There is a characteristic abelian \(Q\le P\) such that \(\mathbf T=\Cen_{\mathbf X}(Q)=\Cen_{\mathbf X}(\mathbf S)\) is a maximal torus and \(M=\N_X(Q)=\N_{\mathbf X}(\mathbf T)^F=\N_{\mathbf X}(\mathbf S)^F\). \(Q\in\Syl_p(T)\) for \(T=\mathbf T^F\). On \(X^*\), the relations hold with \(Q^*,\mathbf T^*,\mathbf S^*,M^*\).
\end{lemma}
\begin{proof}
Thus, the degrees \(2,4,4,6\) give \(d\in\{1,2,3,4,6\}\). With \(c=(234)\), we let \(\varepsilon_i\) change the sign of \(e_i\). Then, choose \(w=I,-I,c,-c,(12)(34)\varepsilon_2\varepsilon_4\) for \(d=1,2,3,6,4\), respectively. The torus \(\mathbf T\) of type \(w\) contains a Sylow \(d\)-torus \(\mathbf S\). Next, for \(d=1,2\), we have that the space \(\ker\Phi_d(w)\) is all of \(\mathbb C^4\). If \(d\in\{3,6\}\), take \((0,1,\omega,\omega^2)\) with \(\omega\) a primitive cube root. Similarly, for \(d=4\), take \((a,ia,b,ib)\) with independent \(a,b\). Thus, each \(\ker\Phi_d(w)\) contains a vector on which all \(e_i\pm e_j\) are nonzero, so \(\Cen_{\mathbf X}(\mathbf S)=\mathbf T\).

By \citeby[Theorems~3.2 and~3.3]{EnguehardMichel}, \(Q=(\mathbf S^F)_p=T_p\) is normal in \(P\), with \(P/Q\in\Syl_p(W_d)\) for \(W_d=M/T\). At \(d=3,6\), only degree \(6\) contributes to \(|X|_p\), and at \(d=4\) the two contributions have degree \(4\). Thus, \(Q=P\) for these \(d\). At \(d=1,2\), \(|Q|=(q-t)_p^4\) for \(t=1,-1\), respectively, and \(|P/Q|=(4!)_p\). If \(p\ne3\), \(Q=P\). If \(p=3\), put \(a=v_3(q-t)\), so \(Q=(C_{3^a})^4\). The cycle \(c=(234)\) acts on \(Q\) with a lift of order \(3\), giving \(P=Q\rtimes C_3\). Thus, \(Q\) is characteristic in \(P\) by Lemma~\ref{spinb:charbase}.

On cocharacters modulo \(p\), \(Q[p]=\ker(qw-1)\). At \(d=1,2\), this kernel is \(\F_p^4\). At \(d=3,6\), it has the line \(\F_p(0,1,\omega,\omega^2)\) from the indicated cube root in \(\F_p\). At \(d=4\), the tuples are \((a,ia,b,ib)\) over \(\F_p\). Thus, \((e_i\pm e_j)|_{Q[p]}\ne0\). The nonzero restrictions \(e_i|_{Q[p]}\) are distinct modulo sign, and \(\#\{i:e_i|_{Q[p]}=0\}\le1\). Hence, even parity gives \(C_{W(D_4)}(Q[p])=1\). By \citeby[Theorem~14.2]{MalleTesterman}, \(C_{\mathbf X}(Q[p])^\circ=\mathbf T\). The component group embeds in \(C_{W(D_4)}(Q[p])\), so \(C_{\mathbf X}(Q[p])=C_{\mathbf X}(Q)=\mathbf T\).
The dual argument gives \(C_{\mathbf X^*}(Q^*)=\mathbf T^*\) for \(Q^*=((\mathbf S^*)^{F^*})_p\).
From \(\Cen_{\mathbf X}(Q)=\Cen_{\mathbf X}(\mathbf S)=\mathbf T\), we obtain \(\N_X(Q),\N_X(\mathbf S)\le\N_X(\mathbf T)\). Conversely, \(\N_X(\mathbf T)\) normalizes \(Q=T_p\) and the unique \(\Phi_d\)-subtorus \(\mathbf S\) of maximal dimension in \(\mathbf T\). Thus, all three normalizers equal \(M\). By \citeby[Theorem~3.3]{EnguehardMichel}, \(\N_X(P)\le M\). \(Q\) is characteristic in \(P\), so \(\Aut(X)_P\) stabilizes \(M\). Since \(Q\nleq\Z(X)\), \(M<X\).
\end{proof}

\begin{proposition}[Rational classes and characters of the normalizer]
\label{spind:four-rational-partition}\leavevmode\hypertarget{work-D416}{}
Let \(X=\operatorname{Spin}_8^\pm(q)\) with \(q\) odd, and let \(p\) be an odd prime dividing \(|X|\) with \(p\nmid q\).
For \(P\in\Syl_p(X)\), take the Sylow \(d\)-torus \(\mathbf S\) normalized by \(P\), with \(d=\operatorname{ord}_p(q)\).
Suppose \(\mathbf T=\Cen_{\mathbf X}(\mathbf S)\) is a maximal torus, and put \(T=\mathbf T^F\), \(M=\N_X(\mathbf S)\).
Put \(W_d=M/T\). Then, the \(W_d\)-orbits of \(p'\)-length in \(\Irr(T)\) correspond to the rational classes \([s]\) of \(p'\)-index in \(X^*\). For \(\theta_s\) in the orbit, let
\(W_{d,s}=\operatorname{Stab}_{W_d}(\theta_s).\)
Consequently, we find \(\big|\mathcal E(X,s)\cap\Irr_{p'}(X)\big|=\big|\Irr_{p'}(W_{d,s})\big|=\big|\Irr_{p'}(M\mid W_d\theta_s)\big|\). The partition into these subsets is \(\Aut(X)_P\times\HH\)-equivariant.
\end{proposition}
\begin{proof}
By \citeby[Theorem~3.3]{EnguehardMichel}, \(\mathbf S\) is unique, so \(M\) is \(\Aut(X)_P\)-stable. \(\Cen_{\mathbf X}(\mathbf S)=\mathbf T\) gives \(M=\N_X(\mathbf T)\). Take the dual \(\mathbf S^*,\mathbf T^*\) and \(M^*=\N_{X^*}(\mathbf S^*)\).
Apply \citeby[Theorem~7.5 and proof of Theorem~7.8]{SpinMa}. Since \(\Cen_{\mathbf X^*}(\mathbf S^*)=\mathbf T^*\), the unipotent label is \(1_{T^*}\).
The semisimple labels are the classes \(s^{M^*}\) of \(p'\)-size with \(s\in T^*\). By \citeby[Theorem~5.9 and Proposition~5.11]{SpinMa}, these correspond to the \(X^*\)-classes of \(p'\)-size.
By torus duality, \(s^{M^*}\) corresponds to \(W_d\theta_s\), with stabilizer \(W_{d,s}\). By \citeby[proof of Theorem~7.8]{SpinMa}, both \(p'\)-degree sets have labels in \(\Irr_{p'}(W_{d,s})\).
Given a field or diagram map \(a\), torus duality gives \(\theta_s^a=\theta_{s^a}\), with \(s^a\) the dual image. Diagonals fix \([s]\). If \(\sigma\in\HH\) acts with exponent \(u\), \(\theta_s^\sigma=\theta_s^u\) and \(\mathcal E(X,s)^\sigma=\mathcal E(X,s^u)\), by \citeby[Lemma~3.2]{SVJordan}.
\end{proof}

By \citeby[Theorem~D and its proof]{RSST}, the comparison at \(s=1\) is over \(1_T\). Thus, inflation from \(W_d\) gives its image \(\Irr_{p'}(M\mid1_T)\). At \(d=4\), the quadratic character of \(C_{q^2+1}\) on one cycle has lift \((-1,-1,1,1)\). Thus, \(\dim V_-=\dim V_+=4\), as in class \(k\) of \textup{Lemma~\ref{spind:rank-four-involution}}. \(\mathfrak S_3\cdot k\) gives the other two classes. If \(d\in\{1,2,3,6\}\), by \textup{Corollary~\ref{spind:four-nonidentity}}, the remaining rational forms \([s]\) have local subsets over \(W_d\theta_s\).


\subsectionanchor{spind:four-split-assembly}


\subsectionanchor{spind:four-period-four}

\begin{lemma}[The Levi at the odd part]
\label{spind:four-period-four-levi}\leavevmode\hypertarget{work-D430}{}
Let \(X=\operatorname{Spin}_8^+(q)\) for \(q\) odd and \(d=\operatorname{ord}_p(q)=4\). Then, by {\rm Proposition~\ref{spind:four-rational-partition}}, \(p\ge5\), \(P=Q\le T\) and \(M=\N_X(P)\). The torus \(\mathbf T\) has two negative cycles of length \(2\), so \(p\mid|T^*|\) and we allow \(p\mid |s|\).
Write \(s=ju\) with \(j\) of \(2\)-power order and \(u\) of odd order. If \(u\ne1\), \(\mathbf L^*=\Cen_{\mathbf X^*}(u)\) is a connected proper Levi containing \(\Cen_{\mathbf X^*}(s)\). Either \(\mathbf L^*=\mathbf T^*\) or its roots are \(\{\pm\alpha,\pm\beta\}\) with \(\alpha\perp\beta\). \(F^*\) acts by \(\{\pm\alpha\}\mapsto \{\pm\beta\}\). For the dual Levi \(\mathbf L\), we have \(I=\operatorname{Stab}_M(\theta_s)=\N_{\mathbf L}(\mathbf T)^F\). Thus, \(|I/T|=1\) if \(\mathbf L=\mathbf T\), and \(|I/T|=2\) otherwise.
\end{lemma}
\begin{proof}
Put \(h=(q^2+1)/2\), so \(\gcd(h,2(q^2-1))=1\). The isogenies \(\mathbf T\to\mathbf T_{\rm SO}\to\mathbf T^*\) have \(2\)-power kernels. Thus, \(u\) has a unique lift \(u_0\) of odd order in \(\mathbf T_{\rm SO}^F\). A coordinate \(a\ne1\) of \(u_0\) has eigenvalues \(\Omega(a)=\{a,a^q,a^{-1},a^{-q}\}\), where \(|\Omega(a)|=4\) since \(q^2\equiv-1\bmod |a|\). By \citeby[Proposition~11.2.1(iii) and Remark~11.2.2(i)]{ExcDM}, the group \(\Cen_{\mathbf X^*}(u)/\Cen_{\mathbf X^*}(u)^\circ\) embeds in \(\Z(\mathbf X)\) and has exponent dividing \(|u|\). Hence, \(\mathbf L^*\) is connected.

Write \(a_1,a_2\) for the two coordinates of \(u_0\). The roots of \(\mathbf L^*\) are \(\gamma\in D_4\) with \(\gamma(u)=1\) by \citeby[Proposition~3.5.1]{ExcDM}. If \(a_1,a_2\ne1\) and \(\Omega(a_1)\ne\Omega(a_2)\), all eigenvalues of \(u_0\) are distinct, so \(\mathbf L^*=\mathbf T^*\). If \(a_i=1\), the \(1\)-eigenspace of \(u_0\) gives \(\mathrm{SO}_4\) in the natural group, with roots \(\pm(e_k-e_l),\pm(e_k+e_l)\) on the \(i\)-th cycle. The signed cycle \((e_k,e_l)\mapsto(e_l,-e_k)\) acts by \(e_k-e_l\mapsto e_k+e_l\) and \(e_k+e_l\) to \(-(e_k-e_l)\). If \(\Omega(a_1)=\Omega(a_2)\) with \(a_1,a_2\ne1\), their reciprocal eigenvalues give two \(\mathrm{GL}_2\) factors in \(\mathrm{SO}_8\). Frobenius exchanges \(\{a_1,a_1^{-1}\}\) and \(\{a_1^q,a_1^{-q}\}\). Thus, both cases give \(A_1^2\), and the signed action \(q^{-2}(F^*)^2\) is \(-1\) on the roots \(\pm\alpha,\pm\beta\). Their real span meets \(D_4\) in exactly \(\{\pm\alpha,\pm\beta\}\). Consequently, \(\Cen_{\mathbf X^*}(\Z(\mathbf L^*)^\circ)=\mathbf L^*\), a Levi. Since \(u\in\langle s\rangle\), we have \(\Cen_{\mathbf X^*}(s)\le\mathbf L^*\). An automorphism with \(s\mapsto s'\) acts by \(u\mapsto s'_{2'}\). If \(\langle s'\rangle=\langle s\rangle\), we have \(\langle s'_{2'}\rangle=\langle u\rangle\), so \(\mathbf L^*=\Cen_{\mathbf X^*}(s'_{2'})\).

\hypertarget{work-D431}{}The subgroup of rotations in \(W^F=M/T\) consists of \((i_1,i_2)\in(\mathbb Z/4)^2\) with \(i_1+i_2\) even. The block exchange \((1\ 2)\) doubles its order, so \(|W^F|=16\). The \(i_k\)-th rotation acts by \(a_k\mapsto a_k^{q^{i_k}}\). Thus, different orbits \(\Omega(a_1),\Omega(a_2)\) for \(a_1,a_2\ne1\) give \(W^F_u=1\). If \(a_i=1\) and \(a_{3-i}\ne1\), \(i_{3-i}=0\) and \(i_i\in\{0,2\}\). If \(a_2=a_1^{q^j}\ne1\), exactly one exchange fixes \(u\), with opposite rotation exponents \(j,-j\). \(T_2=\Z(X)\) since \(|T|=(q^2+1)^2\). Thus, \(W^F\) fixes every \(2\)-power order character of \(T\), so \(W^F_s=W^F_u\). By Lang's theorem for \(\mathbf T\) \citebyparen[Theorem~4.2.9]{ExcDM}, \(\N_{\mathbf L}(\mathbf T)^F/T=W(\mathbf L,\mathbf T)^F\). This quotient is contained in \(W^F_s\) and has order \(1\) for \(\mathbf L=\mathbf T\), or \(2\) for \(A_1^2\). Hence, \(\N_{\mathbf L}(\mathbf T)^F=I\).
\end{proof}

\begin{proposition}[The two rank-one branches]
\label{spind:four-period-four-rank-one}\leavevmode\hypertarget{work-D432}{}
Suppose that \(u\ne1\) and put \(L=\mathbf L^F\). There is a bijection from \(\mathcal E(L,s)\cap\Irr_{p'}(L)\) to \(\Irr(I\mid\theta_s)\) with the \(\succeq_c\) relation for automorphisms of \(L,T\). Thus, \(\varepsilon_X\varepsilon_L R_{\mathbf L}^{\mathbf X}\) and \(\operatorname{Ind}_I^M\) give a bijection from \(\mathcal E(X,s)\) to \(\Irr(M\mid W^F\theta_s)\), jointly equivariant on the orbit of \([s]\) under \(\Aut(X)_P\times\HH\).
\end{proposition}
\begin{proof}
If \(L=I=T\), we put \(\beta=\rho=\theta_s\). Otherwise, we put \(R=[\mathbf L,\mathbf L]^F\) and \(T_R=T\cap R\). The simply connected factors of \([\mathbf L,\mathbf L]\) are exchanged by \(F\). Thus, \(R\cong\mathrm{SL}_2(q^2)\) and \(q^{-2}F^2=-1\) on either root torus. In particular, \(T_R\) is nonsplit and \(|T_R|=q^2+1=2h\). By Lang's theorem on \([\mathbf L,\mathbf L]\) and its torus \(\mathbf T\cap[\mathbf L,\mathbf L]\) \citebyparen[Lemma~4.2.13]{ExcDM}, \(L=TR\). Since \(T_2=\Z(X)\), the image of \(T\) lies in the odd subgroup of \(T_{R,\rm ad}\), where \(|T_{R,\rm ad}|=2h\). The image of \(T_R\) has order \(h\), so \(C=\Cen_T(R)\) gives \(T=CT_R\) and \(L=CR\). Also, \(C\cap R=\Z(R)=\langle z_R\rangle\) and \(I=C\N_R(T_R)\). Since \(z_R\in T_2\), we have \(z_R\in\Z(X)\).

With \(\kappa=\theta_s|_C\), we write \(\lambda=\theta_s|_{T_R}\). As \(I\) fixes \(\theta_s\), \(\lambda=\lambda^{-1}\), so \(\lambda\) is \(1\) or the quadratic character \(\epsilon\) of \(T_R\). \(\epsilon(z_R)=-1\) since \(h\) is odd. Let \(U_R=\N_R(T_R)\) and \(P_R\in\Syl_p(T_R)\). Since \(\Cen_R(P_R)=T_R\), we have \(U_R=\N_R(P_R)\). If \(\lambda=1\), the global rank-one constituents are \(1_R,\mathrm{St}_R\) and the local pair over \(1_{T_R}\) is \(1_{U_R},\operatorname{sgn}_{U_R/T_R}\). If \(\lambda=\epsilon\), the pair \(\eta_+,\eta_-\) of odd Weil characters has degree \((q^2-1)/2\). Its local characters \(\rho_+,\rho_-\) extend \(\epsilon\), with \(\rho_\pm(n)=\pm i\) for \(n\in U_R\setminus T_R\), since \(n^2=z_R\).

By \citeby[Theorem~4.2]{Tapp}, the bijection at \(p\mid q^2+1\) pairs \(1_R,\mathrm{St}_R\) with \(1_{U_R},\operatorname{sgn}_{U_R/T_R}\), respectively, and pairs \(\{\eta_+,\eta_-\}\) with \(\{\rho_+,\rho_-\}\). Thus, each pair satisfies \(\succeq_c\) at \(\Aut(R)_{P_R}\). At \(q=3\), \citeby[Theorem~4.4]{Tapp} gives these pairs for \(R=6.A_6/K\cong\mathrm{SL}_2(9)\), with \(K=\Z(6.A_6)_3\). Since \(K\) is characteristic, \(\Aut(6.A_6)\cong\Aut(R)\). The associated matrices \(\mathcal P,\mathcal P'\) are constant on \(K\)-cosets, since \(\mathcal P|_K=\mathcal P'|_K=1\). Thus, the factors \(\alpha,\alpha'\), mixed functions \(\mu_{a,\sigma},\mu'_{a,\sigma}\) and centralizing scalars factor through \(6.A_6\to R\), giving \(\succeq_c\) on \(R,U_R\).

Given a pair \((\xi,\xi')\) of characters of \(R,U_R\) just described, we let \(D\) be the common stabilizer of \((\kappa,\xi)\) and \((\kappa,\xi')\) in \(\Aut(L)_T\). Since \(D\) fixes \(T_R\), its image on \(R\) lies in \(\Aut(R)_{P_R}\). Both rank-one representations have scalar \(\kappa(z)\) at \(z\in C\cap R\). Thus, from the rank-one models \(\mathcal P_R,\mathcal P'_R\), define \(\mathcal P_L(cx,a)=\kappa(c)\mathcal P_R(x,a|_R)\) and \(\mathcal P_I(cy,a)=\kappa(c)\mathcal P'_R(y,a|_R)\), for \(c\in C,\allowbreak\; x\in R,\allowbreak\; y\in U_R\) and \(a\in D\) respectively. Since \(\kappa^a=\kappa\), their factor sets agree on \(D\times D\). At a mixed return \((b,\sigma)\), we have \(\kappa^{(b,\sigma)}=\kappa\), so \(\mu_{b,\sigma}=\mu'_{b,\sigma}\). If \((cx,a)\in\Cen_{L\rtimes D}(L)\), \(a=\operatorname{Int}(x)^{-1}\), so \(x\in U_R\) since \(a(T_R)=T_R\). Thus, both scalars are \(\kappa(c)\omega_R(x,a|_R)\) with \(\omega_R\) from the comparison on \(R,U_R\). Consequently, the tensor \(\mathcal T(l,i;a)=\mathcal P_L(l,a)\otimes\mathcal P_I(i,a)^\vee\) is a representation on \((L\times I)\rtimes D\) with \(\mathcal T^{(b,\sigma)}\cong\mathcal T\). At \(((i^{-1},i^{-1}),\operatorname{Int}(i))\) the two scalars cancel, giving \(\mathcal T(i^{-1},i^{-1};\operatorname{Int}(i))=1\). If \(L=I=T\), we set \(\mathcal T(l,i;a)=\theta_s(l)\theta_s(i)^{-1}\) for \(a\in\Aut(T)_{\theta_s}\).

\hypertarget{work-D433}{}If \(L\ne T\), the constituents of \(R_{\mathbf T}^{\mathbf L}(\theta_s)\) lie over \(\kappa\). By \citeby[Proposition~11.3.10]{ExcDM}, \(R_{\mathbf T}^{\mathbf L}(\theta_s)|_R=R_{\mathbf T\cap[\mathbf L,\mathbf L]}^{[\mathbf L,\mathbf L]}(\lambda)\). Thus, \(\xi,\xi'\) with \(\kappa\) give \((\beta,\rho)\) on \(L,I\). In either case, \(\beta(1)\in\{1,q^2,(q^2-1)/2\}\), so \(p\nmid\beta(1)\). Since \(\Cen_{\mathbf X^*}(s)\le\mathbf L^*\), we obtain the bijection \(\chi=\varepsilon_X\varepsilon_L R_{\mathbf L}^{\mathbf X}(\beta)\) by \citeby[Theorem~11.4.3]{ExcDM}, with \(\chi(1)=|X:L|_{r'}\beta(1)\) by \citeby[Proposition~10.2.9]{ExcDM}, where \(r=\operatorname{char}\F_q\). As \(P\le T\le L\), we have \(p\nmid |X:L|\). By \textup{Proposition~\ref{spind:four-rational-partition}}, \(|\mathcal E(X,s)\cap\Irr_{p'}(X)|=1\) for \(\mathbf L=\mathbf T\) and \(2\) otherwise. By Clifford correspondence \citebyparen[Theorem~6.11]{IsaacsCT}, \(\phi=\operatorname{Ind}_I^M\rho\) with \(\phi(1)=[M:I]\rho(1)\) and \(\phi\in\Irr(M\mid W^F\theta_s)\).
Since \((a,\sigma)\) fixes \([s]\), we choose \(m\in M\) with \((\theta_s^{(a,\sigma)})^m=\theta_s\). Two choices differ by \(i\in I\), whose inner action fixes \(\Irr(L),\Irr(I)\). \(\sigma\) replaces \(s\) by \(s^k\) with \(\langle s^k\rangle=\langle s\rangle\), so \(\Cen_{\mathbf X^*}(u^k)=\mathbf L^*\). By equivariance of \(R_{\mathbf L}^{\mathbf X}\) on the series and of \(\operatorname{Ind}_I^M\), the pair associated with \((\beta^{(a,\sigma)},\rho^{(a,\sigma)})\) is \((\chi^{(a,\sigma)},\phi^{(a,\sigma)})\). Thus, the map is equivariant on \([s]^{\Aut(X)_P\times\HH}\).\hypertarget{work-D434}{}
\end{proof}

\subsectionanchor{spind:four-levi-transfer}
\begin{lemma}[An invariant parabolic]
\label{spind:four-fixed-radical}\leavevmode\hypertarget{work-D435}{}
Let \(u\in\mathbf T^*\) in type \(D_4\), with \(\gcd(|u|,6)=1\), and suppose that \(\mathbf L^*=\Cen_{\mathbf X^*}(u)\) is a Levi. Then, its dual \(\mathbf L\) is a Levi of a parabolic
\(\mathbf P_{\mathbf L}=\mathbf L\mathbf U.\)
Every element of \(\mathbf L\) normalizes \(\mathbf U\). Each automorphism of \(\mathbf X\) with field degree \(0\) that fixes \(\mathbf T\) and \(u\) normalizes \(\mathbf U\).
\end{lemma}
\begin{proof}
With \(K=(W(D_4)\rtimes\mathfrak S_3)_u\), we put \(\mathbf D=((\mathbf T^*)^K)^\circ\). The morphism \(N_K(t)=\prod_{g\in K}g(t)\) from \(\mathbf T^*\) has connected image in \(\mathbf D\). Since \(|K|\mid192\cdot6\) and \(\gcd(|u|,6)=1\), we choose \(c|K|\equiv1\bmod|u|\). Thus, \(N_K(u^c)=u\), so \(u\in\mathbf D\).
If \(\alpha(u)=1\), \(s_\alpha\in K\) and \(\alpha|_{\mathbf D}=1\). Conversely, if \(\alpha(u)\ne1\), then \(\alpha|_{\mathbf D}\ne1\). Thus, we obtain a vector in \(Y(\mathbf D)\otimes\mathbb Q\) whose zero roots are precisely \(\Phi(\mathbf L^*,\mathbf T^*)\). Since \(D_4\) is simply laced, the invariant pairing \((\cdot,\cdot)\) gives \(Y(\mathbf T^*)\otimes\mathbb Q\cong Y(\mathbf T)\otimes\mathbb Q\). Thus, choose \(\lambda\in Y(\mathbf T)\) with \(K\le\operatorname{Stab}(\lambda)\) and \(\langle\alpha,\lambda\rangle=0\) exactly at the roots of \(\mathbf L\). By \citeby[Theorems~13.33 and~25.1]{MilneClifford}, \(P(\lambda)\) has Levi \(\mathbf L=C_{\mathbf X}(\lambda(\mathbb G_m))\) and radical \(\mathbf U=U(\lambda)\). The toral components act trivially on \(Y(\mathbf T)\) and \(K\) fixes \(\lambda\). Thus, the indicated automorphisms fix \(U(\lambda)\), and \(\mathbf L\) normalizes it.
\end{proof}

From the pairs \((\beta,\rho)\) in \textup{Proposition~\ref{spind:four-period-four-rank-one}}, we now obtain \(\succeq_c\) on \(X,M\).
The odd part \(u\) of \(s\) has centralizer \(\mathbf L^*\).
By \textup{Lemma~\ref{spind:four-fixed-radical}}, choose the radical \(\mathbf U\) of \(\mathbf P_{\mathbf L}\).
Thus, a field-free return \(a\) fixing \(\mathbf T,u\) satisfies \(a(\mathbf U)=\mathbf U\) and \(a(V^{\mathbf U})=V^{\mathbf U}\) on a module \(V\) with this action.
Let \(I=M_{\theta_s}\le L\) and \((\beta,\rho)\in\mathcal E(L,s)\times\Irr(I\mid\theta_s)\). Write \(\chi=\varepsilon_X\varepsilon_L R_{\mathbf L}^{\mathbf X}(\beta)\) and \(\phi=\operatorname{Ind}_I^M\rho\). Assume that \(\Cen_{\mathbf X^*}(s)\le\mathbf L^*\) and \(\mathbf L\) is the Levi for every generator \(s'\) of \(\langle s\rangle\). Thus, by \citeby[Theorem~11.4.3]{ExcDM}, we obtain \(\mathcal E(L,s)\cong\mathcal E(X,s)\) via signed induction. Assume that \(\mathcal E(X,s)\) and \(\Irr(M\mid M\theta_s)\) have the equivariance of \textup{Proposition~\ref{spind:four-period-four-rank-one}}.
Put \(\Delta=\Aut(X)_P\), \(D_0=\Delta_\chi=\Delta_\phi\), \(A=X\rtimes D_0\) and \(B=M\rtimes D_0\). Let \(B'=B_{\theta_s}\) and \(H=LB'\). Since \(D_0\) fixes the \(M\)-orbit of \(\theta_s\), we have \(B=MB'\) and \(B'\cap M=I\). \(B'\) fixes \(\beta\) since \(\chi=\varepsilon_X\varepsilon_L R_{\mathbf L}^{\mathbf X}(\beta)\) determines \(\beta\). Hence, \(B'\) fixes \(\rho\) as well by Clifford correspondence \citebyparen[Theorem~6.11]{IsaacsCT}. Hence, \(H\) is a subgroup. We have \(A=XH\), \(H\cap X=L\), and the projections give \(H/L\cong B'/I\cong B/M\cong A/X\cong D_0\). If \((x^{-1},\operatorname{Int}(x))\in\Cen_A(X)\), then \(\operatorname{Int}(x)\in D_0\), so \(x\in M\). Thus, \(\Cen_A(X)\le B'\), since it acts trivially on \(\theta_s\). Let \(H_1=\ker(d_F:H\to\mathbb Z/f)\), where \(q=r^f\).

\begin{proposition}[Transfer from the Levi]
\label{spind:four-marked-transfer}\leavevmode\hypertarget{work-D436}{}
Suppose that \(H_1\) normalizes the radical \(\mathbf U\) of a parabolic with Levi \(\mathbf L\). Suppose that \(\beta\boxtimes\rho^\vee\) has an extension \(V\) to \(H\times_{D_0}B'\), with \(V^{(b,\sigma)}\cong V\) at each return to \((\beta,\rho,\theta_s)\). Assume that
\(\{(z,z)\mid z\in\Cen_A(X)\}\le\ker(V).\)
Then, the models on \(A,B\) give \(\succeq_c\) at \((\chi,\phi)\).
\end{proposition}
\begin{proof}
For \(y\in H_1\), its field-degree-zero lift \(K_y\) lies in \(\mathbf X_{\rm ad}^F\rtimes\mathfrak S_3\). This algebraic action is faithful on \(X\), so
\(K_z=1\) for \(z\in C_A(X)\), \(K_l=\operatorname{Int}(l)\) for \(l\in L\), and \(K_yF=FK_y\).
If \(|H/H_1|=m>1\), choose \(a\in B'\) of degree \(f/m\), with lift
\(\psi=\operatorname{Int}(t)\gamma F_r^{f/m}\), \(t\in\mathbf X_{\rm ad}^F\), \(\gamma\) pinned. It stabilizes \(\mathbf L\), because \(a\) fixes \(\theta_s\).
For \(v=a^m\), uniqueness of degree-zero lifts gives
\(\psi^m=K_vF\) and \(\psi K_y=K_{aya^{-1}}\psi\).
For \(m=1\), use \(a=v=1\), \(\psi=F\).

\hypertarget{work-D437}{}
Apply the cyclic-product construction of Section~\ref{spind:dual-transport}, with these lifts. It uses only the displayed lift identities and faithfulness, which hold here for the full \(\mathfrak S_3\), without a commuting-diagram assumption.
Explicitly, set
\(\tau(x_0,\ldots,x_{m-1})=(x_1,\ldots,x_{m-1},K_v(x_0))\) and
\(F'=\tau^{-1}\operatorname{diag}(\psi)\).
Then \(x\mapsto(x,\psi x,\ldots,\psi^{m-1}x)\) identifies \(X,L\) with the corresponding \(F'\)-fixed groups. The actions are
\(D(y)_i=K_{a^iya^{-i}}\), \(D(a)=\tau\), as in \citeby[Lemma~4.19]{FeitMS}.
Thus \(A\times_{D_0}H\) acts on \(Y_{\mathbf U^m}^{F'}\), with base action by left \(X\) and inverse right \(L\) translations; the diagonal \(C_A(X)\) acts trivially.
Choose an auxiliary cohomology prime \(\ell_0\nmid r|X||L||A||H||s|\).
The Euler character \(\Xi_{\mathbf U}\) is integer-valued by \citeby[Proposition~3.3]{ExcDLTrace}, and has coefficient \(\pm1\) at \(\vartheta=\chi\boxtimes\beta^\vee\), since \(C_{\mathbf X^*}(s)\le\mathbf L^*\), by \citeby[proof of Lemma~4.19, Step~3]{FeitMS}. The full ordinary series is retained even when \(p\mid|s|\).

\hypertarget{work-D438}{}
At a mixed stabilizer element, correct by \(M\) so that \((b,\sigma)\) fixes \(\theta_s\). Then \(b\) normalizes \(B',H,H_1,\mathbf L\).
For its lift \(Z=\operatorname{Int}(t_b)\gamma_bF_r^j\), \(0\le j<f\), put
\(h_i=a^iba^{-i}b^{-1}\in H_1\) and \(Z_i=K_{h_i}Z\).
The same degree-and-action comparison as in Section~\ref{spind:dual-transport} gives
\(Z_i=\psi^iZ\psi^{-i}\),
\(Z_i\psi=\psi Z_{i-1}\), and the wrap identity
\(ZK_v^{-1}\psi=K_v^{-1}\psi Z_{m-1}\).
Consequently \(\mathcal Z=\prod_iZ_i\) commutes with \(F'\) and intertwines the finite \(D(H)\)-actions, including \(\tau\), by conjugation with \(b\).
Since \(H_1\) fixes \(\mathbf U\) and \(b\) normalizes \(H_1\), it also fixes \(Z\mathbf U\). Thus \(\mathcal Z\) is a universal homeomorphism between the two product varieties, giving
\(\Xi_{Z\mathbf U}(bgb^{-1},bhb^{-1})=\Xi_{\mathbf U}(g,h)\).
Both radicals are stable under the finite diagonal actions. Lemma~\ref{exc:e7-radical}, using \citeby[Corollary~6.5 and Remark~6.7]{BDR}, identifies their \(\vartheta\)-parts. Their dimensions agree and the Tate twist is trivial on the finite groups. The same comparison holds for every coprime power \(s^k\), because its centralizer equals that of \(s\).
Since \(\Xi_{\mathbf U}\) is integer-valued, its \(\vartheta\)-part is therefore fixed by \((b,\sigma)\).
Proposition~\ref{exc:bridge} gives an invariant extension \(V_1\) of \(\vartheta\), with the diagonal \(C_A(X)\) in its kernel.

\hypertarget{work-D439}{}
Choose an associated model \(\mathcal P_\rho\) on \(B'\), with finite-order factor \(\alpha\) inflated from \(D_0\), by \citeby[Corollary~1.2]{NSV}.
Apply Corollary~\ref{exc:projective} first to the given tensor extension \(V\), then to \(V_1\), using the same middle model \(\mathcal P_\beta\). It gives models \(\mathcal P_\beta,\mathcal P_\chi\) with factor \(\alpha\) and
\(\mu_\chi=\mu_\beta=\mu_\rho\). Their centralizing scalars agree because both tensor extensions kill the diagonal \(C_A(X)\).
Induce \(\mathcal P_\rho\) from \(B'\) to \(B\) on the finite central extension defined by \(\alpha\). Since \(B=MB'\), the resulting \(\mathcal P_\phi\) restricts to \(\phi=\operatorname{Ind}_I^M\rho\).
The common mixed function is inflated from \(D_0\), hence constant on the induction summands; thus \(\mu_\phi=\mu_\rho\). Another correction differs by \(m\in M\), with intertwiner \(\mathcal P_\phi(m)\). Each \(z\in C_A(X)\) commutes with all representatives \(m\), so induction retains its common scalar.
These models give \(\succeq_c\) on \(X\rtimes\Delta_{\chi^\HH},M\rtimes\Delta_{\chi^\HH}\).
\end{proof}

\begin{theorem}[Cyclotomic order four]
\label{spind:four-period-four-all}
Let \(X=\operatorname{Spin}_8^+(q)\) for \(q\) odd, \(P\in\Syl_p(X)\), and
\(\operatorname{ord}_p(q)=4.\)
Then, we find an \(\Aut(X)_P\times\HH\)-equivariant bijection from \(\Irr_{p'}(X)\) to \(\Irr_{p'}(\N_X(P))\) with the \(\succeq_c\) relation at each pair \((\chi,\phi)\).
\end{theorem}
\begin{proof}
Given \(u\ne1\), we have \(|u|\mid(q^2+1)/2\) and \(\gcd(|u|,6)=1\). By \textup{Lemmas~\ref{spind:four-period-four-levi} and~\ref{spind:four-fixed-radical}}, \(\mathbf L\) has a parabolic radical \(\mathbf U\) stable under \(H_1=L(B'\cap H_1)\), since \(B'\cap H_1\) fixes \(u\). With \(D\) as in \textup{Proposition~\ref{spind:four-period-four-rank-one}}, each \((lb,b)\in H\times_{D_0}B'\) has \(l\in L\) uniquely determined. \(f(lb,b)=((l,1),\operatorname{Int}(b)|_L)\) defines a homomorphism to \((L\times I)\rtimes D\). At \(b=i\in I\), the tensor \(\mathcal T\) in \textup{Proposition~\ref{spind:four-period-four-rank-one}} has \(((i^{-1},i^{-1}),\operatorname{Int}(i))\) in its kernel. Thus, \(V=\mathcal T\circ f\) extends \(\beta\boxtimes\rho^\vee\) from \(L\times I\). \(V^{(b,\sigma)}\cong V\) at each corrected return, and \((z,z)\) lies in \(\ker(V)\) since \(\operatorname{Int}(z)|_L=1\) for \(z\in\Cen_A(X)\). By \textup{Proposition~\ref{spind:four-marked-transfer}}, we obtain \(\succeq_c\) on \(A,B\).
If \(u=1\), \(s\in T^*_2\). If \(s=1\), \citebyresult[Theorem~D]{RSST} gives \(\succeq_c\) on \(\mathcal E(X,1)\). By \textup{Corollary~\ref{spind:four-nonidentity}}, we obtain \(\succeq_c\) for the three nonidentity elements \(s\in T^*_2\). Consequently, by \textup{Proposition~\ref{spind:four-rational-partition}}, the union over \([s]\) gives the equivariant map \(\Irr_{p'}(X)\to\Irr_{p'}(M)\) with \(\succeq_c\) at each pair \((\chi,\phi)\).
\end{proof}

\subsectionanchor{spind:four-negative-alcove}

\begin{lemma}[The Levi from the fixed space]
\label{spind:four-negative-space}\leavevmode\hypertarget{work-D441}{}
With \(q=r^f\) odd, we let \(p\) be an odd divisor of \(q+1\). On the torus \(\mathbf T\) of Weyl type \(-1\), the action of \(F\) on \(Y(\mathbf T)\) is \(-q\). Consequently, each rational subspace of \(Y(\mathbf T)\otimes\mathbb Q\) gives an \(F\)-stable subtorus \(\mathbf T_E\). We determine the Levi at \(s\in T^*\) from \(E\) below.
Let \(K=(W(D_4)\rtimes\mathfrak S_3)_s\) for \(s\in T^*\), and let \(E=(\mathbb Q^4)^K\). If \(E\ne0\), then the subtorus \(\mathbf T_E^*\) with rational cocharacters \(E\) gives a proper \(F^*\)-stable Levi \(\mathbf L^*=\Cen_{\mathbf X^*}(\mathbf T_E^*)\) containing \(\Cen_{\mathbf X^*}(s)\). Its dual \(\mathbf L\) has a parabolic radical \(\mathbf U\) normalized by the field degree \(0\) stabilizer of \(\theta_s\). Each mixed return to \(\theta_s\) normalizes \(\mathbf L\).
\end{lemma}
\begin{proof}
Write \(s=x+\Lambda\), where \(\Lambda=\mathbb Z^4+\mathbb Z(\tfrac12,\tfrac12,\tfrac12,\tfrac12)\) is the adjoint lattice \(Y(\mathbf T^*)\). Thus, fix \(x\) with denominator coprime to \(r\), via the isomorphism of prime-to-\(r\) roots of unity with \((\mathbb Q/\mathbb Z)_{r'}\). Let \(\Xi\) be the root system \(F_4\) with short roots \(\pm e_i\pm e_j\) and long roots \(\pm2e_i\) and \((\pm1,\pm1,\pm1,\pm1)\). The long roots have coroots \(\pm e_i\) and \((\pm1,\pm1,\pm1,\pm1)/2\). The short coroots \(\pm e_i\pm e_j\) lie in \(\mathbb Z^4\). Thus, the coroot lattice is \(\Lambda\). Since \(W(\Xi)\) permutes \(\{\pm e_i\pm e_j\mid i<j\}\) and has order \(1152\), it is \(W(D_4)\rtimes\mathfrak S_3\). Given \(w\in K\), the translation \(x-wx\in\Lambda\) gives the unique lift of \(w\) in the point stabilizer \((\Lambda\rtimes W(\Xi))_x\). Thus, \((\Lambda\rtimes W(\Xi))_x\cong K\). By Humphreys, \S4.8, the walls \(\langle\alpha,x\rangle\in\mathbb Z\) give the generators, so \(K\) is generated by \(s_\alpha\) for \(\alpha\in\Xi\) with \(\langle\alpha,x\rangle\in\mathbb Z\).

For \(\alpha\) a root of \(\Cen_{\mathbf X^*}(s)^\circ\), we have \(s_\alpha\in K\), so \(\alpha|_E=0\). In \(E\setminus\{0\}\), choose \(y\) with \(\alpha(y)\ne0\) whenever \(\alpha|_E\ne0\). Consequently, \(\Phi(\mathbf L^*,\mathbf T^*)=\{\alpha\in D_4\mid \alpha(y)=0\}\), so \(\mathbf L^*\) is proper. \(K\cap W(D_4)\) fixes \(y\). The chamber stabilizer theorem (Humphreys, \S1.12) gives \(W(D_4)_y=W(\mathbf L^*,\mathbf T^*)\). By \citeby[Proposition~3.5.1]{ExcDM}, the full \(\Cen_{\mathbf X^*}(s)\) is generated by \(\Cen_{\mathbf X^*}(s)^\circ\) and representatives of \(K\cap W(D_4)\) in \(\N_{\mathbf X^*}(\mathbf T^*)\). Hence, \(\Cen_{\mathbf X^*}(s)\le\mathbf L^*\). Since \(F^*\) acts by \(-q\) on \(Y(\mathbf T^*)\), the torus \(\mathbf T_E^*\) and \(\mathbf L^*\) are \(F^*\)-stable.

Let \(y_0\in Y(\mathbf T)\otimes\mathbb Q\) correspond to \(y\) under the invariant form. Choose \(\lambda=n y_0\in Y(\mathbf T)\) with \(n>0\). Thus, the roots with \(\langle\alpha,\lambda\rangle>0\) give \(\mathbf U\), as in \textup{Lemma~\ref{spind:four-fixed-radical}}. The field degree \(0\) stabilizer acts on the lattice through \(K\), so it normalizes \(\mathbf U\). A mixed return replaces \(s\) by \(g(s)^a=s\), where \(g\in W(\Xi)\) and \(\gcd(a,|s|)=1\). Thus, \(W(\Xi)_{g(s)}=W(\Xi)_s=K\), so \(gKg^{-1}=K\) and \(g(E)=E\). Consequently, the mixed return normalizes \(\mathbf L\).
\end{proof}

\begin{lemma}[The vertex of order three]
\label{spind:four-negative-vertex}\leavevmode\hypertarget{work-D442}{}
If \(E=0\), then up to \(\mathfrak S_3\) the class of \(s\) is \([1]\), one of the quasi-isolated \([s]\ne[1]\) in {\rm Corollary~\ref{spind:four-nonidentity}}, or \([x_3']\) for \(x_3'=(0,-1/3,-1/3,-1/3)\). The last orbit has length \(32\) and occurs if and only if \(3\mid q+1\). Its centralizer in \(\mathbf X^*\) is connected of semisimple type \(A_2\).
\end{lemma}
\begin{proof}
By the affine stabilizer description for \(\Xi\), \(E=0\) exactly at a vertex \(x_i\) of the closed alcove \(\overline{\mathcal A}\). Take \((\alpha_1,\alpha_2,\alpha_3,\alpha_4)=(e_2-e_3,e_3-e_4,2e_4,e_1-e_2-e_3-e_4)\). Then, \(2e_1\) is highest with coefficients \((2,4,3,2)\). The vertex \(x_0\) is \(0\). The vertices \(x_1,\ldots,x_4\) on \(\langle 2e_1,x\rangle=1\) are
\((\tfrac12,\tfrac12,0,0),\ (\tfrac12,\tfrac14,\tfrac14,0),\ (\tfrac12,\tfrac16,\tfrac16,\tfrac16),\ (\tfrac12,0,0,0).\)
Thus, \(x_1,x_2,x_4\) give the eigenvalue types \(I(2,2),Q(1,2),I(1,3)\), respectively \citebyparen[Lemma~7.38(i)]{FeitMS}. The triality orbit of \(I(1,3)\) contains both classes of type \(U(4)\) \citebyparen[Lemma~7.38(ii)]{FeitMS}. Their rational classes \([s]\) are listed in \textup{Corollary~\ref{spind:four-nonidentity}}.

If \(x_3'=x_3-(\tfrac12,\tfrac12,\tfrac12,\tfrac12)\), we have that the short roots \(\alpha\) with \(\alpha(x_3')\in\mathbb Z\) are \(e_i-e_j\) for distinct \(i,j\in\{2,3,4\}\). The long roots \(\alpha\) with \(\alpha(x_3')\in\mathbb Z\) are \(\pm2e_1\) and \((\pm1,t,t,t)\) for \(t=\pm1\). Thus, the subsystem is \(A_2\times A_2\), so \(|K|=36\). Given \(w\in K\cap W(D_4)\), the shift \(x_3'-wx_3'\) has denominator dividing \(3\). Since it lies in \(\Lambda\), it is integral. Thus, \(w\) fixes coordinate \(1\) and permutes coordinates \(2,3,4\) without changing signs, including at \(1\) by even parity. Hence, \(K\cap W(D_4)=\mathfrak S_{\{2,3,4\}}\) is the Weyl group of \(\Cen_{\mathbf X^*}(s)^\circ\). By \citeby[Proposition~3.5.2]{ExcDM}, \(\Cen_{\mathbf X^*}(s)=\Cen_{\mathbf X^*}(s)^\circ\). The image of \(K\) in \(\mathfrak S_3\) has order \(36/6=6\), so the full orbit is one \(W(D_4)\)-orbit of length \(192/6=32\). Since \(s\) has order \(3\), \(F^*(s)=s^{-q}=s\) if and only if \(3\mid q+1\). In particular, the length \(32\) is prime to every odd \(p\mid q+1\).
\end{proof}

\begin{proposition}[Series with a central \(s\) in type \(A_1^k\)]
\label{spind:four-negative-orthogonal}\leavevmode\hypertarget{work-D440}{}
Suppose that \(v=s_{6'}\ne1\) and \(\Cen_{\mathbf X^*}(v)\) is a proper Levi \(\mathbf L^*\), or that \(E\ne0\) and \(\mathbf L^*=\Cen_{\mathbf X^*}(\mathbf T_E^*)\) as in {\rm Lemma~\ref{spind:four-negative-space}}. Assume that \(s\in\Z(\mathbf L^*)\) and the roots of \(\mathbf L^*\) have type \(A_1^k\), with \(k\ge0\). Then, \(W(D_4)\theta_s\) contributes to \(\Irr_{p'}(M)\) exactly when \(p\ge5\). In that case all \(2^k\) pairs satisfy \(\succeq_c\) by {\rm Proposition~\ref{spind:four-marked-transfer}}.
\end{proposition}
\begin{proof}
By \textup{Lemma~\ref{spind:four-fixed-radical}} for \(v\), or \textup{Lemma~\ref{spind:four-negative-space}} for \(s\), the field degree \(0\) stabilizer of \(\theta_s\) fixes \(\mathbf U\). Thus, \(H_1=L(B'\cap H_1)\) normalizes \(\mathbf U\). In either case \(\Cen_{\mathbf X^*}(s)\le\mathbf L^*\), since \(v\in\langle s\rangle\) in the first. From \(s\in\Z(\mathbf L^*)\), \(\Cen_{\mathbf X^*}(s)=\mathbf L^*\). Since the torus twist \(-1\) is central in \(W(D_4)\), we have \(W(D_4)^F=W(D_4)\). Thus, \(I=M_{\theta_s}=\N_{\mathbf L}(\mathbf T)^F\) and \(I/T\cong(C_2)^k\). Since \([M:I]=192/2^k\), \textup{Proposition~\ref{spind:four-rational-partition}} gives no \(p'\)-degree characters at \(p=3\). Given \(p\ge5\), we have \(p\nmid[M:I]\) and \(P=Q\le T\).

Each root pair in \(A_1^k\) is \(F\)-stable, so \([\mathbf L,\mathbf L]^F=\prod_jR_j\) with \(R_j\cong\mathrm{SL}_2(q)\) and nonsplit \(T_j=R_j\cap T\). By Lang's theorem \citebyparen[Lemma~4.2.13]{ExcDM}, \(L=T\prod_j R_j\). Since \(s\in\Z(\mathbf L^*)\), by \citeby[Proposition~11.4.8]{ExcDM}, we obtain the extension \(\lambda\) of \(\theta_s\) with \(\prod_j R_j\le\ker(\lambda)\), uniquely determined by \(L=T\prod_j R_j\). Thus, the labels on \(L\) are \(\beta_J=\lambda\,\mathrm{St}_J\) for \(J\subseteq\{1,\ldots,k\}\). \(S_J\) has augmentation factor \(\mathbb Q[\mathbb P^1(\F_q)]_0\) for \(j\in J\) and constant factor \(\mathbb Q\) for \(j\notin J\). Thus, \(S_J\) affords \(\mathrm{St}_J\) by \citeby[\S7.4]{ExcDM}. Locally, put \(\rho_J=\lambda|_I\,\epsilon_J\), where \(\epsilon_J=\prod_{j\in J}\epsilon_j\) and \(\epsilon_j\) is the Weyl sign at \(R_j\) \citebyparen[Theorems~4.2 and~4.4]{Tapp}. Restriction to \(\prod_j R_j\) and to \(I/T\) distinguish the respective \(2^k\) labels after the twist by \(\lambda^{-1}\). The signed induction of \(\beta_J\) has degree \(|X:L|_{r'}q^{|J|}\), which is prime to \(p\) since \(P\le L\). Consequently, \(2^k=|\mathcal E(X,s)\cap\Irr_{p'}(X)|\) by \textup{Proposition~\ref{spind:four-rational-partition}}.

For the ordinary stabilizers \(H,B'\) of \textup{Proposition~\ref{spind:four-marked-transfer}}, both \(\lambda\) and \(J\) are fixed. Thus, \(H\) acts on \(S_J\) by its actions on \(\mathbb P^1(\F_q)\) and on the factors \(R_j\). Let \(V_J=\bigoplus_{j\in J}\Omega_1(P\cap R_j)\), where \(\Omega_1(P\cap R_j)\cong\F_p\) consists of elements of order dividing \(p\). Put \(\eta_J(b)=\iota(\det(b|_{V_J}))\) for \(b\in B'\), where \(\iota:\F_p^\times\to\mu_{p-1}\) is an isomorphism. Since \(s_{\alpha_j}\) inverts just the line \(\Omega_1(P\cap R_j)\), \(\eta_J|_I=\epsilon_J\). \(\HH\) fixes \(\mu_{p-1}\) pointwise. Consequently, \(V(lb,b)=\lambda(l)S_J(lb)\eta_J(b)^{-1}\) is a representation of \(H\times_{D_0}B'\), since \(B'\) fixes \(\lambda\). At \((x,i)\in L\times I\) we have \(l=xi^{-1}\), giving the character \(\beta_J\boxtimes\rho_J^\vee\). \(z\in\Cen_A(X)\) acts trivially on \(S_J,V_J\), so \((z,z)\) acts as \(1\). A return \((a,\sigma)\) fixing \(\theta_s\) and the selected pair fixes \(J\), acts by \(\lambda\mapsto \lambda^{(a,\sigma)}=\lambda\), and gives conjugate actions on \(S_J,V_J\). The action on \(S_J\) is over \(\mathbb Q\) and the values of \(\eta_J\) are in \(\mu_{p-1}\). Thus, the character \(\operatorname{tr}V\) of this representation is fixed by \((a,\sigma)\), including permutations of \(J\). By \textup{Proposition~\ref{spind:four-marked-transfer}}, we obtain \(\succeq_c\).
\end{proof}

\hypertarget{work-D443}{}If \(q=67^{2j+1}\) and \(p=17\), we choose a coordinate \(a\) of order \(17\). The coordinates \((a,a,a^2,a^3)\) give one root pair, while \((a,a^2,a^3,a^4)\) give a regular \(s\). Thus, we find \(v=s\) in both cases. If \(q=89^{2j+1}\), \(p=5\) and \(x=(1,1,2,3)/9\), we have \(v=1\) and \(s\in T^*\) since \(9\mid q+1\). The short roots \(\alpha\) with \(\alpha(x)\in\mathbb Z\) are \(\pm(e_1-e_2)\). \(2e_i(x)\notin\mathbb Z\) and a sign vector has value \(k/9\) with \(k\) odd and \(|k|\le7\). Hence, \(K=\langle s_{e_1-e_2}\rangle\), \(\mathbf L^*\) has type \(A_1\), and \(s\in\Z(\mathbf L^*)\) gives \([M:I]=96\).

\subsectionanchor{spind:four-negative-central}
\begin{proposition}[The central unitary series]\label{spind:four-negative-unitary}
\leavevmode\hypertarget{work-D444}{}
Suppose that \(\Cen_{\mathbf X^*}(s)=\mathbf L^*<\mathbf X^*\) is a Levi of type \(A_{m-1}\) with \(m\in\{3,4\}\) on the torus of type \(-1\). The partition \(\mu\vdash m\) gives the pair \((\beta_\mu,\rho_\mu)\) on \(L,I\), where \(\beta_\mu=\lambda_s U_\mu\) and \(\rho_\mu=\lambda_s|_I\operatorname{Inf}_{I/T}^I S^\mu\). The induced pair \((\chi,\phi)\) has \(p'\)-degree exactly when \(p\nmid (192/m!)\dim S^\mu\). If an inertia subgroup admits \(\mathbf U\) as in {\rm Proposition~\ref{spind:four-marked-transfer}}, we have \(\succeq_c\) at \((\chi,\phi)\).
\end{proposition}
\begin{proof}
With \(\mathbf R=[\mathbf L,\mathbf L]\), we put \(T_R=(\mathbf T\cap\mathbf R)^F\). The Levi \(\mathbf L\) has simply connected \(\mathbf R\) of type \(A_{m-1}\). Since \(F|_{Y(\mathbf T\cap\mathbf R)}=-q\), we have \(F=\operatorname{Int}(t)\gamma F_q\) on \(\mathbf R\), with \(t\) in the adjoint torus and \(\gamma(g)=(g^{-1})^t\). By Lang's theorem \citebyparen[Theorem~4.2.9]{ExcDM}, we choose \(x\) in the adjoint torus with \(t=x(\gamma F_q)(x)^{-1}\). Thus, \(F\operatorname{Int}(x)=\operatorname{Int}(x)\gamma F_q\), and \(R=\mathbf R^F\cong\mathrm{SU}_m(q)\). By Lang's theorem, \(L=TR\). Since \(s\in\Z(\mathbf L^*)\), by \citeby[Proposition~11.4.8]{ExcDM}, we obtain the unique extension \(\lambda_s\) of \(\theta_s\) trivial on \(R\), and \(\mathcal E(L,s)=\lambda_s\mathcal E(L,1)\). Given \(\mu\vdash m\), let \(U_{\mu,\mathrm{ad}}\in\mathcal E(\mathrm{PGU}_m(q),1)\) correspond to \(\mu\). Then, \(U_\mu=U_{\mu,\mathrm{ad}}\circ c_R\) for the adjoint map \(c_R:L\to\mathrm{PGU}_m(q)\). The partition on restriction to \(R\) is \(\mu\) by \citeby[proof of Theorem~D]{RSST}. Since \(-1\) is central in \(W(D_4)\), the relative Weyl group is \(W(D_4)\). Thus, \(\Cen_{\mathbf X^*}(s)=\mathbf L^*\) gives \(I=\N_{\mathbf L}(\mathbf T)^F\) and \(I/T\cong\mathfrak S_m\), so we choose the Specht module \(S^\mu\) on \(I/T\).

Let \(a=v_p(q+1)\). Since \(p\) is odd, \(v_p(q^i-(-1)^i)=a+v_p(i)\) for \(i\ge1\). The order formulas and \(L=TR\) give \(v_p(|X|)=4a+v_p(192)\) and \(v_p(|L|)=4a+v_p(m!)\). By the hook formula for \(\mathrm{SU}_m(q)\) \citebyparen[\S13.8]{ExcCarter}, the factors \(q^i-(-1)^i\) and \(q^{h(\square)}-(-1)^{h(\square)}\) give \(v_p(U_\mu(1))=v_p(\dim S^\mu)\). Hence, the factors \(|X:L|_{r'}\) and \([M:I]=192/m!\) in the two inductions give \(v_p(\chi(1))=v_p(\phi(1))\). By \citeby[Theorem~11.4.3]{ExcDM}, we obtain \(\mathcal E(L,s)\to\mathcal E(X,s)\) by signed induction, and \citeby[Theorem~6.11]{IsaacsCT} gives \(\Irr(I\mid\theta_s)\to\Irr(M\mid W(D_4)\theta_s)\) by \(\operatorname{Ind}_I^M\).

Let \(\widehat U_\mu\) be the matrix representation on \(\mathrm{PGU}_m(q)\rtimes\langle F_r\rangle\) with \((\operatorname{tr}\widehat U_\mu)|_{\mathrm{PGU}_m(q)}=U_{\mu,\mathrm{ad}}\). In the model with Hermitian matrix \(I_m\), the graph map \(\gamma\) equals \(F_q\). Since \(p\mid q+1\), we have \(\operatorname{ord}_p(-q)=1\). The proof of \citeby[Proposition~8.5]{RSST} gives \(\widehat U_\mu\) with values in \(\mathbb Q_p\), by the choice at \(1_{T_R}\). Thus, the character of \(\widehat U_\mu\) is \(\HH\)-fixed. The group \(\mathrm{PGU}_m(q)\rtimes\langle F_r\rangle\) acts by projective semilinear maps on \(\F_{q^2}^m\). Its stabilizer of \(T_R\) permutes the weight lines \(\langle e_i\rangle\). Whenever \(i\ne j\), a diagonal element with \(t_i=a_0\), \(t_j=1\) and \(t_k=a_0^{-1}\) for \(k\notin\{i,j\}\) separates the two coordinate characters, where \(a_0\ne1\) and \(a_0^{q+1}=1\). Thus, the action \(\pi\) on these lines restricts to \(I\to I/T\) on \(I\).

For the groups \(H,B'\) of \textup{Proposition~\ref{spind:four-marked-transfer}}, take the representation
\[
 V(lb,b)=\lambda_s(l)\,\widehat U_\mu(\operatorname{Int}(lb)|_R)
           \otimes S^\mu(\pi(\operatorname{Int}(b)|_R))^\vee
           \; ((lb,b)\in H\times_{D_0}B').
\]
Since \(B'\) fixes \(\lambda_s\), \(V\) is multiplicative. At \((x,i)\in L\times I\) we have \(l=xi^{-1}\), so the restriction is \(\beta_\mu\boxtimes\rho_\mu^\vee\). At \((z,z)\) with \(z\in\Cen_A(X)\), we have \(l=1\) and \(\operatorname{Int}(z)|_R=1\), so \(V(z,z)=1\). A mixed return \((a,\sigma)\) gives \(\lambda_s^{(a,\sigma)}=\lambda_s\) by uniqueness. On \(\mathrm{PGU}_m(q)\rtimes\langle F_r\rangle\), conjugation by \(a|_R\) intertwines the matrices via \(\widehat U_\mu(a|_R)\). \(a|_R\) acts on the lines by \(\pi(a|_R)\). Since \(S^\mu\) is rational and \(\widehat U_\mu\) is \(\HH\)-fixed, we have \(V^{(a,\sigma)}\cong V\). By \textup{Proposition~\ref{spind:four-marked-transfer}}, we obtain \(\succeq_c\) on this inertia group.
\end{proof}

\begin{proposition}[Triality at the vertex of order three]
\label{spind:four-negative-three}\leavevmode\hypertarget{work-D445}{}
If \(3\mid q+1\), then all three pairs \((\chi,\phi)\) over \(s\) of {\rm Lemma~\ref{spind:four-negative-vertex}} satisfy \(\succeq_c\) for every odd \(p\mid q+1\), on the full inertia in \(\Aut(X)_P\times\HH\).
\end{proposition}
\begin{proof}
Take \(s=(0,1/3,1/3,1/3)+\Lambda\) and \(\mathbf L^*=\Cen_{\mathbf X^*}(s)\), with roots \(e_i-e_j\) for distinct \(i,j\in\{2,3,4\}\). The three degrees on \(X\) are \(|X:L|_{r'}\) times \(1,q(q-1),q^3\) by \citeby[\S13.8]{ExcCarter}. Their partners on \(M\) have degrees \(32,64,32\) by \textup{Proposition~\ref{spind:four-negative-unitary}}. Thus, each pair satisfies \(\gcd(3p,\chi(1)\phi(1))=1\).
Since the orbit of \(s\) is stable under triality and \(-1\) acts by \(s\mapsto s^{-1}\), the series \(\mathcal E(X,s)\) is stable under \(\Delta=\Aut(X)_P\) and under \(\HH\). The degree \(\chi(1)\) determines \(\chi\) in \(\mathcal E(X,s)\). Since \(\theta_s^{(a,\sigma)}\) lies in \(W(D_4)\theta_s\), choose \(b\in M\) with \((\theta_s^{(a,\sigma)})^b=\theta_s\). Thus, \((\lambda_s^{(a,\sigma)})^b=\lambda_s\), and the automorphism of \(I/T\cong\mathfrak S_3\) is inner. Hence, both \(\Delta\) and \(\HH\) fix \(\phi\). Since \(\lambda_s^3=1\) and \(\Z(X)\) is a \(2\)-group, the characters on \(L,I\) over \(\lambda_s\) have scalar \(1\) at \(\Z(X)\). Thus, their inductions also have scalar \(1\) there, and \(\vartheta=\chi\boxtimes\phi^\vee\) is a character of \(K_0=(X\times M)/\operatorname{diag}\Z(X)\).

As in \textup{Section~\ref{red:cyclic-block}}, let \(\Pi\) act on \(X\) by left \(X\), inverse right \(M\) and \(\Delta\). Thus, the map \(\pi_0:(X\times M)\rtimes\Delta\to\Pi\) is given by \(\pi_0((x,m),a)(t)=xa(t)m^{-1}\). Its kernel consists of \(((x^{-1},x^{-1}),\operatorname{Int}(x))\) for \(\operatorname{Int}(x)\in\Delta\) and \(x\in\N_X(P)\). Thus, \(\Pi/K_0\cong\Out(X)\) because \(\Delta\) surjects onto \(\Out(X)\) by Sylow conjugacy. Write \(\Pi_2\) for the preimage of \(\langle\overline s_{2e_1}\rangle\) under \(\Pi\to\mathfrak S_3\), and \(\Delta_2\) for the corresponding subgroup of \(\Delta\). Since \(s_{2e_1}\) has graph image \(\overline s_{2e_1}\) of order \(2\), we have \([\Pi:\Pi_2]=3\). Over \(\Pi_2\), the stabilizer of \(s\) in the extended Weyl group is \(\langle s_{2e_1}\rangle\times\mathfrak S_{\{2,3,4\}}\) by \textup{Lemma~\ref{spind:four-negative-vertex}}. It fixes \(y=(0,1,1,1)\), whose zero \(D_4\)-roots are precisely \(\Phi(\mathbf L^*,\mathbf T^*)\). Thus, the cocharacter defined by \(y\) gives \(\mathbf U\) for the field degree \(0\) group over \(\Pi_2\).

By \textup{Propositions~\ref{spind:four-negative-unitary} and~\ref{spind:four-marked-transfer}}, the pair over \(\Delta_2\) satisfies \(\succeq_c\). Thus, \(\mathcal P_\chi\otimes\mathcal P_\phi^\vee\) is ordinary on \((X\times M)\rtimes\Delta_2\), since its factors cancel. Given \(z\in\Cen_{X\rtimes\Delta_2}(X)\), the scalars at \(z\) agree, so the tensor descends through \(\pi_0\) and affords an extension \(\vartheta_2\) on \(\Pi_2\). \(\mu_{\chi,\sigma}=\mu_{\phi,\sigma}\) gives \(\vartheta_2^\sigma=\vartheta_2\) for \(\sigma\in\HH\). If \(\sigma\) inverts \(s\), we choose a lift \(n\in M\) of \(-1\), so \((\theta_s^\sigma)^n=\theta_s\). Since the graph image of \(n\) is \(1\), the correction is \(\operatorname{Int}(n)\) on \(\Pi_2\).

\hypertarget{work-D446}{}Let \(\Pi_3/K_0\in\Syl_3(\Pi/K_0)\). Since a lift of \(-1\) inverts \(T\), the image of \(T\) in \(M/[M,M]\) has exponent dividing \(2\). \(M/T=W(D_4)\) is generated by involutions, so \(3\nmid|M/[M,M]|\). As \(X=[X,X]\), we have \(3\nmid |K_0/[K_0,K_0]|\). Hence, \(\gcd(\vartheta(1)|\det\vartheta|,3)=1\). By \citeby[Corollary~8.16]{IsaacsCT}, we find a unique extension \(\vartheta_3\) of \(\vartheta\) to \(\Pi_3\) with \(3\nmid|\det\vartheta_3|\). Thus, \(\vartheta_3^\sigma=\vartheta_3\) for \(\sigma\in\HH\), since \(\vartheta^\sigma=\vartheta\) and \(|(\det\vartheta_3)^\sigma|=|\det\vartheta_3|\).

Since \(d=[\Pi:\Pi_3]\) is prime to \(3\), we choose \(a,b\in\mathbb Z\) with \(3a+db=1\). Then, the virtual character \(\Xi=a\operatorname{Ind}_{\Pi_2}^\Pi\vartheta_2+b\operatorname{Ind}_{\Pi_3}^\Pi\vartheta_3\) is \(\HH\)-fixed, with \(\Xi|_{K_0}=\vartheta\) by invariance of \(\vartheta\). By \textup{Proposition~\ref{exc:bridge}}, we obtain an \(\HH\)-fixed extension of \(\vartheta\) to \(\Pi\). Consequently, the inflation along \(\pi_0\) is trivial on \(\ker(\pi_0)\). The associated factors \(\mathcal P_\chi,\mathcal P_\phi\) give \(\succeq_c\) over \(\Delta\), by the extraction in \textup{Proposition~\ref{spind:four-marked-transfer}}.
\end{proof}

\subsectionanchor{spind:four-negative-residual}
\begin{lemma}[The remaining configurations]\label{spind:four-negative-rows}
\leavevmode\hypertarget{work-D447}{}
Given \(E\ne0\), let \(\mathbf L^*\) be the Levi in {\rm Lemma~\ref{spind:four-negative-space}}. Then, \(s^2\in\Z(\mathbf L^*)\). If \(s\notin\Z(\mathbf L^*)\), the table lists \(W(D_4)_s\) and its types. The counts \((a,b)\) record \(+1,-1\) in the natural torus \(T_\Psi\). The last column gives \(\phi(1)\) on \(M\).
\[
\begin{array}{c|c|c|c|c|l}
 \text{type in }F_4&(a,b)&\mathbf L^*_{\rm ss}
 &\Phi(\Cen(s)^\circ)&W(D_4)_s&\text{degrees on }M\\ \hline
 B_2&(0,2)& A_1^2&\varnothing&C_2&96,96\\
 B_3&(1,2)& A_1^3&A_1&C_2^2&48,48,48,48\\
 B_3&(0,3)& A_1^3&\varnothing&C_2^2&48,48,48,48\\
 C_3&\{1,2\}& A_3&A_1^2&D_8&24,24,24,24,48
\end{array}
\]
\(|D_8|=8\), and \(3\mid[W(D_4):W(D_4)_s]\) in each case.
\end{lemma}
\begin{proof}
Let \(\Psi=\{\alpha\in\Xi\mid\alpha|_E=0\}\) in the root system \(\Xi=F_4\) of \textup{Lemma~\ref{spind:four-negative-space}}. The roots \(\alpha\) with \(\alpha(x)\in\mathbb Z\) span \(E^\perp\), since their reflections generate \(K\). Thus, they span \(\Psi\) over \(\mathbb Q\), and the short roots of \(\Psi\) are \(\Phi(\mathbf L^*,\mathbf T^*)\). In \(F_4\), a proper \(\Psi\) has type \(\prod_i A_{j_i}\) or \(B_2,B_3,C_3\). Given a factor \(A_j\), the roots \(e_i-e_l\) are integral when \(a_i=a_l\), so all \(a_i\) coincide at rank \(j\). Given \(B_j,C_j\), the reciprocal eigenvalue pair \((a_0,a_0^{-1})\) of multiplicity \(t\), with \(a_0\ne\pm1\), contributes rank \(t-1\) on \(t\) coordinates \citebyparen[\S3.5]{ExcDM}. Hence, rank \(j\) requires \(a_i\in\{1,-1\}\) for all \(i\). In all cases the roots of \(\Psi\) take value \(1\) on \(s^2\). Consequently, \(s^2\in\Z(\mathbf L^*)\), and \(s\in\Z(\mathbf L^*)\) if \(|s|\) is odd.

\hypertarget{work-D448}{}If \(s\notin\Z(\mathbf L^*)\), then \(W_s=W(D_4)_s\le W(\mathbf L^*)\) because \(W_s\) fixes \(E\) pointwise. In \(B_k\), the short roots of \(\Psi\) have type \(A_1^k\). At signs \((a,b)\), the integral subsystem is \(B_aD_b\) since \(e_i\) is integral at \(a_i=1\) and \(e_i\pm e_j\) at \(a_i=a_j\). Thus, \(b\ge2\), since \(b=0\) gives central \(s\) and \(b=1\) has rank \(k-1\). The intersection \(W(B_aD_b)\cap W(A_1^k)\) has the sign group \(C_2^a\times C_2^{b-1}\), with even parity on the \(b\) negative coordinates. Hence, \(W_s\cong C_2^{k-1}\). In \(C_3\), the short roots of \(\Psi\) have type \(D_3=A_3\), and nonconstant signs have counts \(\{1,2\}\). Thus, the integral roots have type \(C_1C_2\) and their short roots have type \(D_1D_2=A_1^2\). The intersection with \(W(D_3)\) has the even sign changes \(C_2^2\) and the swap \((i\ j)\) with \(a_i=a_j\). Consequently, \(W_s\cong C_2^2\rtimes C_2=D_8\), with \((i\ j)\) exchanging two involutions in \(C_2^2\). The degrees of \(W_s\) are all \(1\) for the \(B_k\) cases, and \(1,1,1,1,2\) for \(D_8\). Thus, multiplication by \(192/|W_s|\) gives the table by \textup{Proposition~\ref{spind:four-rational-partition}}.
\end{proof}

At \(p=3\), no row contributes to \(\Irr_{p'}(M)\). If \(s\in\Z(\mathbf L^*)\) and \(E\ne0\), then the Levi has type \(A_1^k,A_2\) or \(A_3\), covered by \textup{Propositions~\ref{spind:four-negative-orthogonal} and~\ref{spind:four-negative-unitary}}. For \(E=0\), \textup{Lemma~\ref{spind:four-negative-vertex}} lists \([s]\), and \textup{Proposition~\ref{spind:four-negative-three}} treats \(|s|=3\). Thus, each admissible \(s\) at \(p=3\) is covered, and for odd \(p\mid q+1\) this includes all \(s\) of odd order.
Suppose now that \(p\ge5\) and \(s\notin\Z(\mathbf L^*)\). The simple roots of \(\mathbf L^*\) extend to a basis \(\Delta\) of \(X(\mathbf T^*)\), since \(\mathbf X^*\) is adjoint. Let \(t\in\mathbf T^*\) have \(\alpha(t)=\alpha(s)\) on the roots of \(\mathbf L^*\) in \(\Delta\), and \(\alpha(t)=1\) on the others. Thus, we find \(t^2=1\) by \(s^2\in\Z(\mathbf L^*)\), so \(t^{F^*}=t^{-q}=t\). \(st^{-1}\in\Z(\mathbf L^*)^{F^*}\) gives a linear twist \(\lambda_{st^{-1}}\) by \citeby[Proposition~11.4.8]{ExcDM}. Since a return may change \(\Delta\setminus\Phi(\mathbf L^*)\), we keep \(\theta_s|_{\Z(\mathbf L)^F}\) for the mixed comparison.

\begin{lemma}[The diagonal quotient]\label{spind:four-negative-diagonal}
\leavevmode\hypertarget{work-D449}{}
For the \(B_k\) cases let \(C=\Z(\mathbf L)^F\), \(R=\prod_{j=1}^kR_j\) with \(R_j=\mathrm{SL}_2(q)\), and \(T_R=T\cap R\). With \(N=\N_{\mathbf L}(\mathbf T)^F\), we set \(N_R=N\cap R\).
 Then, we find \(L/(RC)\cong N/(N_RC)\cong T/(T_RC)\cong C_2\). Thus, \(L/(RC)\setminus\{1\}\) induces a nonsquare diagonal on every \(R_j\).
\end{lemma}
\begin{proof}
Choose a \(D_4\) base with outer nodes \(\alpha_j\) for the Levi \(\mathbf L\). Since \(Y(\mathbf T)=\bigoplus_{i=0}^3\mathbb Z\alpha_i^\vee\), write \(T\cong C_{q+1}^4\) with coordinates \(t_i\). At the middle node take \(t_0\). Then, \(\alpha_j(t)=t_j^2t_0^{-1}\), so \([\alpha_j(t)]=[t_0]\) in \(C_{q+1}/C_{q+1}^2\) for every selected \(j\). For square \(\alpha_j(t)\), we choose an element of \(T_R\) with those values. Since \(C=\bigcap_j\ker\alpha_j\) in \(T\), we have \(T_RC=\ker(t\mapsto[t_0])\). \(L=RT\) by Lang's theorem \citebyparen[Lemma~4.2.13]{ExcDM}, and \(N=N_RT\) since \(\N_{R_j}(T\cap R_j)\) gives the \(j\)-th reflection in \(N/T\cong C_2^k\). Consequently, both quotients are isomorphic to \(T/(T_RC)\), and \([t_0]\ne1\) gives the nonsquare diagonal on each \(R_j\).
\end{proof}

\begin{proposition}[The three orthogonal cases]
\label{spind:four-negative-residual-orthogonal}
\leavevmode\hypertarget{work-D450}{}
Suppose that \(p\ge5\) and \(s\) lies in a \(B_k\) case of {\rm Lemma~\ref{spind:four-negative-rows}}. Then, all \(2^{k-1}\) pairs over \(s\) satisfy \(\succeq_c\) on \(X,M\).
\end{proposition}
\begin{proof}
With \(\xi=\theta_s|_C\), put \(D=RC\) and \(D_N=N_RC\). Choose \(t_d\in T\setminus T_RC\). With \(T_j=T\cap R_j\), we put \(U_j=\N_{R_j}(T_j)\). Thus, torus duality gives \(\theta_s|_{T_j}=1\) at \(+1\) and \(\theta_s|_{T_j}=\epsilon_j\) at \(-1\), with \(\epsilon_j\) quadratic. At \(+1\), pair \(1,\mathrm{St}\) with \(1,\operatorname{sgn}\) of \(U_j/T_j\). At \(-1\), pair the Weil characters \(\eta_{j,+},\eta_{j,-}\) of degree \((q-1)/2\) with the extensions \(\epsilon_{j,+},\epsilon_{j,-}\) of \(\epsilon_j\). By \citeby[Theorem~4.2 and proof of Theorem~4.4 at \(q=9\)]{Tapp}, we obtain \(\succeq_c\) for each \(R_j,U_j\). Write \(\alpha=\boxtimes_j\alpha_j\) and \(\delta=\boxtimes_j\delta_j\) for the products. Their scalars at \(C\cap R\) are \(\xi|_{C\cap R}\), so their products with \(\xi\) define \(\alpha\xi,\delta\xi\) on \(D,D_N\). By \textup{Lemma~\ref{spind:four-negative-diagonal}}, the nonidentity coset exchanges \(\eta_{j,+},\eta_{j,-}\) and \(\epsilon_{j,+},\epsilon_{j,-}\) at \(-1\). It fixes \(1,\mathrm{St}\) and \(1,\operatorname{sgn}\) at \(+1\). Since \(b\ge2\), the inertia groups in \(L,N\) are \(D,D_N\). Hence, \(\beta=\operatorname{Ind}_D^L(\alpha\xi)\) and \(\nu=\operatorname{Ind}_{D_N}^N(\delta\xi)\) are irreducible by \citeby[Theorem~6.11]{IsaacsCT}. Their labels are \(T/(T_RC)\)-orbits.
The restriction of \(R_{\mathbf T}^{\mathbf L}(\theta_s)\) to \(R\) is \(R_{\mathbf T\cap[\mathbf L,\mathbf L]}^{[\mathbf L,\mathbf L]}(\theta_s|_{T_R})\) by \citeby[Proposition~11.3.10]{ExcDM}, with scalar \(\xi\) on \(C\). By \citeby[\S12.5]{ExcDM}, the factor at \(T_j\) is \(1-\mathrm{St}\) or \(-\eta_{j,+}-\eta_{j,-}\). Since the diagonal coset fixes \(\theta_s|_{T_R}\), the coefficients at \(\alpha\) and \(\alpha^{t_d}\) agree. Thus, \(\beta\) occurs in \(R_{\mathbf T}^{\mathbf L}(\theta_s)\), so \(\beta\in\mathcal E(L,s)\).

Since \(N=TD_N\) and \(T\cap D_N=CT_R\), Mackey restriction gives \(\nu|_T=\operatorname{Ind}_{CT_R}^T(\theta_s|_{CT_R})\). The two extensions of \(\theta_s|_{CT_R}\) are the \(W(\mathbf L)\)-orbit of \(\theta_s\), since \([W(\mathbf L):W_s]=2\). Therefore, \(\nu=\operatorname{Ind}_I^N\rho\) for the Clifford correspondent \(\rho\) at \(I=M_{\theta_s}\). Consequently, \(\phi=\operatorname{Ind}_N^M\nu=\operatorname{Ind}_I^M\rho\) is irreducible. The degrees of \(\phi\) from \textup{Lemma~\ref{spind:four-negative-rows}} are prime to \(p\ge5\). Also, \(\chi(1)=|X:L|_{r'}\,2\alpha(1)\) is prime to \(p\), since \(P\le L\) and the factors of \(\alpha(1)\) are \(1,q,(q-1)/2\). Thus, the \(2^{k-1}\) pairs exhaust \(\mathcal E(X,s)\cap\Irr_{p'}(X)\) and \(\Irr_{p'}(M\mid W(D_4)\theta_s)\) by \textup{Proposition~\ref{spind:four-rational-partition}}. \((a,\sigma)\) acts by \(\xi\mapsto \xi^{(a,\sigma)}\) and \((\alpha,\delta)\) to the paired orbits of \((\alpha^{(a,\sigma)},\delta^{(a,\sigma)})\).
\hypertarget{work-D451}{}In the notation of \textup{Proposition~\ref{spind:four-marked-transfer}}, put \(V=NB'\), \(H=LV=LB'\) and \(O=B/M\). Then, \(V/N\cong H/L\cong O\). Let \(V_0=V_\alpha\), so \(V_0=V_\delta\) by the pairing at \(R,N_R\). The coset \(t_d T_RC\) exchanges \(\alpha,\alpha^{t_d}\) and \(\delta,\delta^{t_d}\) simultaneously. Thus, \(V=NV_0\), \(V_0\cap N=D_N\), and \(H_0=DV_0\) gives \(H=LH_0\) and \(H_0\cap L=D\). In particular, \(H_0/D\cong V_0/D_N\cong O\).

By \citeby[Theorem~3.2 and Lemmas~2.5--2.7]{NSV}, we have matched models \(\mathcal P_\alpha,\mathcal P_\delta\) on the stabilizers of \(\alpha,\delta\). Thus, for equal labels, a permutation \(\pi\) of the factors \(R_j\) acts on both tensor spaces by \(\pi\). For distinct labels in \(\{\eta_{j,+},\eta_{j,-}\}\), we choose \(d_j\) with \(\eta_{j,-}^{d_j}=\eta_{j,+}\). Then, transport the model by \(d_j^{-1}\). Thus, the ordinary tensor \(W=\mathcal P_\alpha\otimes\mathcal P_\delta^\vee\) is trivial on \(((n^{-1},n^{-1}),\operatorname{Int}(n))\) for \(n\in N_R\). On \(H_0\times_O V_0\) put
\[
       V_\xi(dv,v)=\xi(c)\,W\big((r_0,1),\operatorname{Int}(v)|_R\big),
       \; d=cr_0,\ c\in C,\ r_0\in R .
\]
Since \(\alpha,\delta\) have scalar \(\xi\) on \(C\cap R\), \(V_\xi\) is independent of the expression \(d=cr_0\). \(V_0\) fixes \(\xi\), so \(V_\xi\) is a representation. At \(v=c'n\in D_N\), the diagonal inner pair at \(n\in N_R\) acts trivially. Hence, \(V_\xi\) restricts to \((\alpha\xi)\boxtimes(\delta\xi)^\vee\). At \(z\in\Cen_A(X)\) we have \(d=1\) and \(\operatorname{Int}(z)|_R=1\), so \(V_\xi(z,z)=1\). \(W^{(a,\sigma)}\cong W\) and \(\xi^{(a,\sigma)}=\xi\) at a return to \((\alpha\xi,\delta\xi)\), so \(V_\xi^{(a,\sigma)}\cong V_\xi\).

By \textup{Proposition~\ref{spind:four-marked-transfer}}, the tensor \(V_\xi\) gives associated models on \(H_0,V_0\) with common factor set \(\gamma\) on \(O\). Induce both models on the cover \(\widetilde O\) defined by \(\gamma\). Thus, restriction to \(L,N\) affords \(\beta,\nu\) by \(H=LH_0\) and \(V=NV_0\). At a return to \((\beta,\nu)\), one element \(t\in T\) corrects both product labels. Consequently, \(\mu_\beta=\mu_\nu\) on \(O\) by induction. \(z\in\Cen_A(X)\) has \(zt=tz\) for each representative \(t\in T\), so both induced scalars at \(z\) equal the scalar on \(V_0\). Since \(H=LB'\), by \textup{Lemma~\ref{spind:four-negative-space}}, we obtain \(\mathbf U\) for \(H_1\). Thus, the extension on \(A\times_O H\) in \textup{Proposition~\ref{spind:four-marked-transfer}} pairs \(\chi\) with \(\beta\). Thus, composition with \((\beta,\nu)\) gives the models of \((\chi,\nu)\). Finally, \(V\cap M=N\) and \(B=MV\), so induction from \(V\) to \(B\) has base character \(\phi=\operatorname{Ind}_N^M\nu\). By \textup{Proposition~\ref{spind:four-marked-transfer}}, we obtain \(\succeq_c\) at \((\chi,\phi)\).
\end{proof}

\subsectionanchor{spind:four-negative-determinant}

\begin{lemma}[The five restrictions]
\label{spind:four-negative-five}\leavevmode\hypertarget{work-D452}{}
For the \(C_3\) case of {\rm Lemma~\ref{spind:four-negative-rows}}, we have \(p\ge5\) with \(p\mid q+1\). Thus, we put \(C_0=\mu_{q+1}\) and \(G=\mathrm{GU}_4(q)\), with Hermitian matrix \(I_4\). Let \(T_G\) be its diagonal torus and \(N_G=\N_G(T_G)\). Moreover, {\rm Lemma~\ref{uni:common-operators}} gives matched operators on \(G,N_G\).
In the \(C_3\) case, \(L\) and \(N\) are the kernels of \(u(g,z)=\det(g)z^{-2}\) on \(G\times C_0\) and \(N_G\times C_0\), respectively. The labels \((\lambda,\mu)\) with \(\lambda,\mu\vdash2\) restrict to five irreducibles on \(L\) and on \(N\). The five degrees on \(N\) are \(3,3,3,3,6\) and the induced degrees on \(M\) are \(24,24,24,24,48\).
\end{lemma}
\begin{proof}
Choose the Levi roots \(e_i-e_j\) up to triality, with \(Y(\mathbf T)=\{y\in\mathbb Z^4\mid\sum_i y_i\in2\mathbb Z\}\). Thus, \(y\mapsto(y,\sum_i y_i/2)\) gives the diagonal cocharacters of \(\{(g,z)\in\mathrm{GL}_4\times\mathbb G_m\mid\det(g)=z^2\}\). The difference coroots have last coordinate \(0\). Consequently, \((g,z)\mapsto((F_q(g)^{-1})^t,z^{-q})\) acts by \(-q\) on \(Y(\mathbf T)\). Lang's theorem on \(\mathbf T_{\rm ad}\) \citeby[Theorem~4.2.9]{ExcDM} conjugates this Frobenius to \(F\). Thus, fixed points give \(L=\ker(u|_{G\times C_0})\) and \(N=\ker(u|_{N_G\times C_0})\). Both maps \(u\) are onto \(C_0\) by diagonal matrices. In particular, \(\det(g)=d^2\) gives \(z=d,-d\).

Take a lift of \(\theta_s\) to \(T_G\times C_0\). Thus, the blocks \(\{1,2\},\{3,4\}\) in \textup{Lemma~\ref{spind:four-negative-rows}} give the lift \((a,a,a\epsilon,a\epsilon,\kappa)\), with quadratic \(\epsilon\in\Irr(C_0)\). Its other lifts are \((a\delta,a\delta,a\epsilon\delta,a\epsilon\delta,\kappa\delta^{-2})\), where \(\delta\in\Irr(C_0)\). The dual centralizer in \(G^*\) has factors \(\mathrm{GU}_2(q)\times\mathrm{GU}_2(q)\). By \textup{Section~\ref{uni:degreecoverage}}, the labels \((\lambda,\mu)\) with \(\lambda,\mu\vdash2\) give paired characters \(\widetilde\chi_{\lambda,\mu},\widetilde\phi_{\lambda,\mu}\). On \(N_G\) the degree is \(\binom42=6\), and on \(G\) it is prime to \(p\ge5\) by \citeby[\S13.8]{ExcCarter}. Thus, on \(G\times C_0,N_G\times C_0\), the labels are \(\widetilde\chi_{\lambda,\mu}\boxtimes\kappa,\widetilde\phi_{\lambda,\mu}\boxtimes\kappa\).

A self-twist by \(\delta\circ u\) has \(\delta^2=1\) since it fixes \(\kappa\). If \(\delta=\epsilon\), the action on labels is \((\lambda,\mu)\mapsto(\mu,\lambda)\). Thus, for \(\lambda\ne\mu\) the twist orbit has size \(2\) and stabilizer \(1\). If \(\lambda=\mu\), the stabilizer is \(\langle\epsilon\rangle\). By \citeby[Corollaries~6.17 and~11.22]{IsaacsCT}, restrictions to \(L,N\) have multiplicity one. Thus, \((\lambda,\mu)\) and \((\mu,\lambda)\) for \(\lambda\ne\mu\) give one common constituent on \(L\) and one on \(N\). Each \((\lambda,\lambda)\) gives two constituents by \citeby[Lemma~11.3.9]{ExcDM}.

Since \(u(T_G\times C_0)=C_0\) and \(\mathrm{SL}_4\times1\le\mathbf L\), \citeby[Proposition~11.3.10]{ExcDM} gives \(R_{\mathbf T}^{\mathbf L}(\theta_s)\) by restriction. Each \(\mathrm{GU}_2(q)\) factor has coefficients \(1,-1\) by \citeby[\S12.5]{ExcDM}. Thus, \((\lambda,\mu)\) and \((\mu,\lambda)\) have equal coefficients \(\varepsilon_\lambda\varepsilon_\mu=\varepsilon_\mu\varepsilon_\lambda\), so their common restriction \(\beta\) occurs in \(R_{\mathbf T}^{\mathbf L}(\theta_s)\). The orbit of \((\lambda,\lambda)\) meets the four labels in \(\{(\lambda,\lambda)\}\), so both constituents occur. On \(N\), the torus weights lie in \(W(\mathbf L)\theta_s\) since \(W(\mathbf L)=\mathfrak S_4\) acts on the coordinates. \(I=M_{\theta_s}\le N\), so each constituent \(\nu\) has \(\operatorname{Ind}_N^M\nu=\operatorname{Ind}_I^M\rho\in\Irr(M)\) by Clifford correspondence. We have \([M:N]=192/24=8\). Thus, the degrees \(3,3,3,3,6\) on \(N\) give \(24,24,24,24,48\) on \(M\). Since \(P\le L\) and \(p\ge5\), we have \(\chi(1)_p=\phi(1)_p=1\). Thus, the five pairs exhaust \(\mathcal E(X,s)\cap\Irr_{p'}(X)\) and \(\Irr_{p'}(M\mid W(D_4)\theta_s)\) by \textup{Proposition~\ref{spind:four-rational-partition}}.
\end{proof}

\begin{lemma}[The action on the parent groups]
\label{spind:four-negative-parent-action}\leavevmode\hypertarget{work-D453}{}
Let \(b\) act on \(\mathbf L,\mathbf T\) with field degree \(j\). Write \(e\in\{1,-1\}\) for its diagram sign on \(A_3\) and \(e_c\in\{1,-1\}\) for its sign on \(\Z(\mathbf L)^\circ\) after composition with \(F_r^{-j}\). Thus, we put \(k=r^j(e_c-e)/2\), \(v=e_c r^j\) and \(h=j\) for \(e=1\) or \(h=j+f\) for \(e=-1\), where \(q=r^f\). Then, with \(n\in N_G\) and \(F_r\) entrywise Frobenius, the parent action is \phantomsection\label{spind:four-parent-shear}\((g,z)\mapsto(z^k nF_r^h(g)n^{-1},z^v)\). Its restriction \(b|_L\) determines \(b\) on the products, with \(u(b(g,z))=u(g,z)^{r^h}\).
\end{lemma}
\begin{proof}
Since \(b\) stabilizes \(\mathbf T\), the adjoint part \(b_0\) normalizes the diagonal torus of \(\mathrm{SL}_4\). By Lang's theorem on \(\Z(\mathrm{GL}_4)\) \citebyparen[Theorem~4.2.9]{ExcDM}, we obtain a rational lift \(n\in N_G\). On \(\mathrm{SU}_4(q)\), inverse transpose equals \(F_q\), so the exponent on matrices is \(h\). The connected centre is parametrized by \((tI,t^2)\). The field and graph maps give \(tI\mapsto t^{e r^j}I\), and \(b\) acts on \(t\) by \(v=e_c r^j\). Thus, \(2k+e r^j=v\). Since the maps agree on \([\mathbf L,\mathbf L]\) and \(\Z(\mathbf L)^\circ\), they agree on \(\mathbf L\). Since \(r^h\equiv e r^j\bmod(q+1)\), the contribution from \(z\) to \(u\) has exponent \(4k-2v=-2e r^j\). Consequently, \(u(b(g,z))=u(g,z)^{r^h}\).

The parent group has \(k,v\bmod(q+1)\), \(h\bmod 2f\), and \(n\) modulo \(\Z(G)\). Indeed, for \(b_1 b_2\), the new exponents are \(k_1v_2+r^{h_1}k_2,\ v_1v_2,\ h_1+h_2\), with monomial matrix \(n_1 F_r^{h_1}(n_2)\). Since \(v\) is a unit and \(F_r^h\) is invertible, so is \(b\). If \(b|_L=1\), \(\operatorname{Int}(n)F_r^h\) fixes \(\mathrm{SU}_4(q)\) pointwise. By the unitary automorphism description \citebyparen[Theorem~2.5.1]{GLS3}, \(F_r\) has order \(2f\) modulo the inner-diagonal group. Thus, \(h=0\bmod2f\), and \(n\in\Z(G)\) since the module \(\F_{q^2}^4\) is irreducible. Since every \(z\in C_0\) occurs in \(L\), the formula on \(L\) now gives \(v=1\) and \(k=0\bmod(q+1)\). Hence, the restriction to \(L\) determines the parent action. In particular, \((g_0,z_0)\in N\) acts with \(n=g_0,\ h=k=0,\ v=1\).
\end{proof}

\begin{proposition}[Descent to the two kernels]
\label{spind:four-negative-shear}\leavevmode\hypertarget{work-D454}{}
The five pairs in {\rm Lemma~\ref{spind:four-negative-five}} satisfy \(\succeq_c\) on the \(C_3\) case.
\end{proposition}
\begin{proof}
Since \(\operatorname{ord}_p(-q)=1\), we choose the paired models \(P_1,P_2\) for the four diagonal coordinates of \(G,N_G\) from \textup{Lemma~\ref{uni:common-operators}}. Write \(\omega\) for their common scalar character on \(\Z(G)\). Thus, the product models are \(P_i\otimes\kappa\). Write \(a_u\) for the generator in \textup{Lemma~\ref{uni:common-operators}}, with \(a_u^{2f}=a_0\). \(a_u\) has field degree \(1\) on \(\F_{q^2}^4\). Thus, \(F_r^h a_u^{-h}=m_h\in N_G\), and the action of \(nF_r^h\) is represented by \(nm_h a_u^h\).

For \((b,\sigma)\) and the compensating character \(\delta\circ u\), we choose \(A_{i,(\delta,h,\sigma)}\) from \textup{Lemma~\ref{uni:common-operators}} and put \(D_{i,b}=P_i(nm_h)A_{i,(\delta,h,\sigma)}\). Thus, the covariance on \((g,1)\) is the determinant identity at \(h\) from that lemma. On \((1,z)\), the \hyperref[spind:four-parent-shear]{parent action} gives \(\sigma(\kappa(z))=\delta(z^{-2r^h})^{-1}\omega(z^k)\kappa(z^v)\). Thus, the stabilizers modulo \(\Irr(C_0)\circ u\) coincide for \(P_i\otimes\kappa\), \(i=1,2\).
Given \(D_{i,b}D_{i,b'}\), moving \(P_i(n'm_{h'})\) through \(A_{i,(\delta,h,\sigma)}\) gives a scalar \(\delta(\det(a_u^h n'm_{h'}a_u^{-h}))^{-1}\). This scalar is common to \(i=1,2\). The monomial lifts for \(b,b'\) multiply to the lift at \(bb'\) times \(cI\), with scalar \(\omega(c)\). \(m_{h+2f}=m_h a_0^{-1}\), so reduction of \(h\) chooses the matrices \(P_i(a_0)\) through \textup{Lemma~\ref{uni:relativecochain}}. Thus, \(\alpha_1(b,b')=\alpha_2(b,b')\) for the semilinear factors, including \(k\ne0\). The factor \(\kappa\) enters through the condition on \((1,z)\).

Let \(D_{\rm tw}\le\Irr(C_0)\) be the self-twist group. Since \(\alpha_1=\alpha_2\), the factors cancel on \(V_1\otimes V_2^\vee\). If \(D_{\rm tw}=\langle\epsilon\rangle\), let \(J_i\) be the operator at \(\epsilon\) on the space \(V_i\). Since \(J_1^2=J_2^2\) as scalars, normalize both to \(J_i^2=1\). Put \(V_i^\pm=\ker(J_i\mp1)\). By \textup{Lemma~\ref{spind:four-negative-five}}, \(V_i^+,V_i^-\) afford the two constituents, since \((g,z)\) with \((\epsilon\circ u)(g,z)=-1\) exchanges \(V_i^+,V_i^-\). Thus, \(\ker(J_1\otimes J_2^\vee-1)=\bigoplus_{\pm} V_1^\pm\otimes(V_2^\pm)^\vee\). At \((b,\sigma)\), the common factors give \(D_{i,b}J_iD_{i,b}^{-1}=c_bJ_i\) with \(c_b\in\{1,-1\}\) independent of \(i\). Thus, \(D_{1,b},D_{2,b}\) transport the two signs together. If \(D_{\rm tw}=1\), we find only the tensor \(V_1\otimes V_2^\vee\). \(\delta\circ u=1\) on \(L,N\), so each orbit under \(\Irr(C_0)\) has constant restrictions to \(L,N\).

Fix one pair \((\beta,\nu)\) on \(L,N\) with tensor space \(V_{\beta,\nu}\). Thus, put \(V=NB'\), \(H=LV\) and \(O=B/M\) as in \textup{Proposition~\ref{spind:four-negative-residual-orthogonal}}. Given \(b\in V\), we choose \(\delta\) restoring \(P_1\otimes\kappa\) by cyclic Clifford theory. Thus, \(\delta\) also restores \(P_2\otimes\kappa\) by the scalar condition at \((1,z)\). Any ambiguity lies in \(D_{\rm tw}\), which acts trivially on \(V_{\beta,\nu}\). \(n\mapsto cn\) has common scalar \(\omega(c)\), which cancels. Thus, the operators \(D_b\) on the chosen tensor satisfy \(D_bD_c=D_{bc}\). At \(b=(g_b,z_b)\in N\), set \(n=g_b\) and \(\delta=1\) by \textup{Lemma~\ref{spind:four-negative-parent-action}}. The two scalars \(\kappa(z_b)\) cancel, and \(D_b=\beta(b)\otimes\nu(b)^\vee\). Consequently, \((lb,b)\mapsto(\beta(l)\otimes1)D_b\) extends \(\beta\boxtimes\nu^\vee\) to \(H\times_O V\). Given \(z\in\Cen_A(X)\), we have \(z|_L=1\), so the parent action is \(1\) and \(D_z=1\). At \((b,\sigma)\), the common factors \(\alpha_1=\alpha_2\) give invariance of \(\beta\boxtimes\nu^\vee\) and its extension. This includes \((\lambda,\mu)\mapsto(\mu,\lambda)\) via \(\delta=\epsilon\) for unequal labels.
Since \(H=LB'\), \textup{Lemma~\ref{spind:four-negative-space}} gives \(\mathbf U\) for \(H_1\). Thus, the extension on \(A\times_O H\) from \textup{Proposition~\ref{spind:four-marked-transfer}} gives the comparison between \(\chi,\beta\). Compose with \((\beta,\nu)\) and induce from \(V\) to \(B\) as in \textup{Proposition~\ref{spind:four-negative-residual-orthogonal}}. Consequently, \(\phi=\operatorname{Ind}_N^M\nu\) is paired with \(\chi\) and satisfies \(\succeq_c\).
\end{proof}

\begin{theorem}[Odd split rank four]
\label{spind:four-odd-family}\leavevmode\hypertarget{work-D455}{}
Let \(S=\mathrm P\Omega_8^+(q)\) for \(q\) odd. Then, the universal cover \(X\) satisfies \(\imn(S,p)\) for each \(p\mid|S|\). For odd \(p\nmid q\), we set \(M=\N_X(Q)\) from {\rm Lemma~\ref{spind:four-common-torus}}.
\end{theorem}
\begin{proof}
Let \(d=\operatorname{ord}_p(q)\) for odd \(p\nmid q\). Thus, at \(d=2\), \textup{Proposition~\ref{spind:four-rational-partition}} partitions both sets over \([s]\). If \(E=0\), apply \citeby[Theorem~D]{RSST} at \(s=1\), \textup{Corollary~\ref{spind:four-nonidentity}} at the other quasi-isolated \(s\), and \textup{Proposition~\ref{spind:four-negative-three}} at \(|s|=3\). For \(E\ne0\) and \(s\in\Z(\mathbf L^*)\), take \textup{Propositions~\ref{spind:four-negative-orthogonal} and~\ref{spind:four-negative-unitary}} at \(\mathbf L^*\). Otherwise, by \textup{Lemma~\ref{spind:four-negative-rows}}, we obtain \(B_k\) or \(C_3\). Thus, \textup{Propositions~\ref{spind:four-negative-residual-orthogonal} and~\ref{spind:four-negative-shear}} give \(\succeq_c\). Consequently, the maps on \([s]\) extend over \([s]^{\Aut(X)_P\times\HH}\) and give the equivariant bijection at \(d=2\). At \(d=1\), Lemma~\ref{spind:four-common-torus} identifies \(Q=T_p\), \(C_{\mathbf X}(Q)=\mathbf T\) and \(M=N_X(\mathbf T)\) for the split torus \(T=\mathbf T^F\). Theorem~\ref{exc:split-pinned-triple} in split type \(D_4\) gives the comparison, including \(p=3\) and the full triality, diagonal, field and coefficient actions. At \(d=4\), apply Theorem~\ref{spind:four-period-four-all}. At \(d=3,6\), exactly one degree among \(2,4,4,6\) is divisible by \(d\), and \(p\ge7\). Lemma~\ref{red:toral-cyclic-centralizer} gives cyclic \(P\) with \(N_X(P[p])=N_X(P)\), so Proposition~\ref{exc:e7-cyclic} applies. By \textup{Lemma~\ref{spind:four-common-torus}}, \(d\in\{1,2,3,4,6\}\).
\hypertarget{work-D456}{}At \(p\mid q\), apply \citeby[Theorem~1.3]{RuDef}. At \(p=2\), apply \citeby[Theorem~A(3)]{RSFtwo}. If \(S\) has an exceptional multiplier, apply \citeby[Lemma~4.1(2)]{RSF}.
\end{proof}

\subsection{Rank-four minus forms}
\label{spind:minus-four-tori}

\begin{proposition}[Cyclic Sylow subgroups]
\label{spind:minus-four-cyclic}\leavevmode\hypertarget{work-D471}{}
Put \(X=\operatorname{Spin}_8^-(q)\), \(q=r^f\) odd, and \(S=\mathrm P\Omega_8^-(q)\). Thus, \(\Z(X)=\langle z_0\rangle\) is the kernel of \(X\to\mathrm{SO}_8^-(q)\) and has order \(2\). For odd \(p\mid|X|\) with \(p\ne r\), put \(d=\operatorname{ord}_p(q)\). The rational Frobenius is \(F=\gamma F_r^f\), where \(\gamma\) is the natural graph involution. Thus, \(F_r^f|_X=\gamma|_X\).
If \(d\in\{3,4,6,8\}\) and \(P\in\Syl_p(X)\), then \(X,\N_X(P)\) satisfy {\rm Proposition~\ref{exc:e7-cyclic}}. Thus, the comparison covers \(\Irr_{p'}(X)\) and \(\Irr_{p'}(\N_X(P))\).
\end{proposition}
\begin{proof}
The order formula gives multiplicity \(1\) for \(\Phi_d(q)\) at \(d=3,4,6,8\). As \(d\mid p-1\), \(p\ge5\) and \(p\nmid |W(D_4)|\). By \citeby[Theorem~25.14]{MalleTesterman}, \(P=(\mathbf S^F)_p\) is cyclic for a Sylow \(d\)-torus \(\mathbf S\). By \citeby[Proposition~2.2 and its proof]{MalleSemisimpleSubnormalisers}, \(\N_X(P)=\N_X(\mathbf S)\) and \(C_{\mathbf X}(P[p])=C_{\mathbf X}(\mathbf S)\). Thus, \(P\) is the unique Sylow \(p\)-subgroup of \(C_X(P[p])\), giving \(\N_X(P[p])=\N_X(P)\). By Proposition~\ref{exc:e7-cyclic}, the pairs for \(X,\N_X(P)\) satisfy \(\succeq_c\).
\end{proof}

\begin{lemma}[The toral normalizers]
\label{spind:minus-four-orbits}\leavevmode\hypertarget{work-D472}{}
Given \(d\in\{1,2\}\), we put \(t=1\) or \(t=-1\), respectively. Let \(\mathbf T\) have three rational planes of sign \(t\) and one of sign \(-t\). A plane of sign \(e\) has torus order \(q-e\), so \(T=\mathbf T^F\) has order \((q-t)^3(q+t)\).
In \(\Syl_p(T)\), we fix \(Q\) with \(Q\le P\in\Syl_p(X)\). Then, \(Q\) is characteristic in \(P\), and \(M=\N_X(Q)=\N_{\mathbf X}(\mathbf T)^F\) contains \(\N_X(P)\). \(W=M/T\cong W(B_3)\). The \(W\)-orbits on \(\Irr(T)\) of \(p'\)-length correspond to the rational classes \([s]\) of \(p'\)-index in \(X^*\). The quasi-isolated orbits \([s]\ne[1]\) on \(T^*\) are as follows.
\[
\begin{array}{l|c|c}
 \text{natural lift type} & \text{planes} & \text{length}\\ \hline
 I(1,3)&\text{distinguished singleton}&1\\
 I(1,3)&\text{active singleton}&3\\
 I(2,2)&\text{two active sign planes}&3\\
 Q(1,2)&\text{two active quartic planes},\; tq\equiv1\pmod4&12
\end{array}
\]
\end{lemma}
\begin{proof}
The Sylow \(d\)-torus \(\mathbf S\) has cocharacter space spanned by \(e_1,e_2,e_3\). Thus, no \(D_4\) root is zero on \(Y(\mathbf S)\), so \(\Cen_{\mathbf X}(\mathbf S)=\mathbf T\). The rational Weyl elements act by \((\pi,\epsilon_1,\epsilon_2,\epsilon_3)\), with \(\pi\in\mathfrak S_3\) and \(\epsilon_i=\pm1\). The fourth coordinate has sign \(\epsilon_1\epsilon_2\epsilon_3\) by even parity. Hence, on \(\mathbf T\), Lang's theorem \citeby[Theorem~4.2.9]{ExcDM} gives \(W\cong W(B_3)\), of order \(48\).
By \citeby[Theorem~3.2]{EnguehardMichel}, \(P/Q\in\Syl_p(W)\) and \(Q=T_p\cong(C_{p^a})^3\) for \(a=v_p(q-t)\). Thus, \(P=Q\) for \(p\ge5\), whereas \(P/Q\cong C_3\) for \(p=3\). At \(p=3\), let \(c\) cycle the three planes. Its order-\(3\) lift, through the kernel of order \(2\), gives \(P=Q\rtimes C_3\). By Lemma~\ref{spinb:charbase}, \(Q\) is characteristic in \(P\). In the natural torus coordinates, \(Q[p]\) consists of tuples \((a_1,a_2,a_3,0)\) over \(\F_p\). Thus, \((e_i\pm e_j)|_{Q[p]}\ne0\) for every root, and \(C_{W(D_4)}(Q[p])=1\). As in Lemma~\ref{spind:four-common-torus}, this gives \(C_{\mathbf X}(Q[p])=C_{\mathbf X}(Q)=\mathbf T\). Since \(Q=T_p\), we have \(\N_X(Q)=\N_{\mathbf X}(\mathbf T)^F\). From \(\Cen_{\mathbf X}(\mathbf S)=\mathbf T\), we obtain \(M=\N_X(\mathbf S)\). By \citeby[Theorem~3.3]{EnguehardMichel}, \(M\) contains \(\N_X(P)\), and \(M<X\) since \(Q\nleq\Z(X)\).

By Proposition~\ref{spind:four-rational-partition}, the \(p'\)-length orbits \(W\theta_s\) correspond to the rational \(p'\)-index classes \([s]\). Over \(W\theta_s\), both sets have size \(\big|\Irr_{p'}(W_s)\big|\) for \(W_s=\operatorname{Stab}_W(\theta_s)\).
Write \(s=[(z_1,z_2,z_3,y)]\) modulo negation. Thus, \(F^*\) has exponents \((tq,tq,tq,-tq)\). For sign lifts in \citeby[Lemma~7.38]{FeitMS}, choose \(y=1\). The first three cases have \(3,1,2\) negative active entries, giving lengths \(\binom33,\binom31,\binom32\). In type \(Q(1,2)\), the sign entries give \(F^*(\widetilde s)=\widetilde s\) for the lift \(\widetilde s\). Thus, the two entries in \(\{i,-i\}\) must both be active with \(tq\equiv1\bmod4\). The active sign position has \(3\) choices, and each quartic entry has \(2\) since inversion at \(y=\pm1\) corrects parity. Hence, \(|W\theta_s|=12\) and \(|W_s|=4\). In type \(U(4)\), all entries lie in \(\{i,-i\}\). Since the exponents \(tq,-tq\) give opposite signs, \(F^*(\widetilde s)\notin\{\widetilde s,-\widetilde s\}\). Thus, this torus has no \(U(4)\) point. At \(p=3\), only the distinguished singleton has \(p'\)-length.
\end{proof}

\begin{proposition}[Connected Levi series]
\label{spind:minus-four-connected}\leavevmode\hypertarget{work-D473}{}
Let \(s\ne1\) be admissible on \(T^*\), and suppose its lift \(\widetilde s\) has at most one of \(1,-1\) as an eigenvalue. Then, \(\Cen_{\mathbf X^*}(s)\) is a connected proper Levi \(\mathbf L^*\). The comparison on \(\mathcal E(X,s)\cap\Irr_{p'}(X)\) and \(\Irr_{p'}(M\mid W\theta_s)\) satisfies \(\succeq_c\) by the unipotent comparison on \(L\). At \(p=3\) the sole exception among admissible \(s\ne1\) is \([(-1,-1,-1,1)]\).
\end{proposition}
\begin{proof}
\hypertarget{work-D483}{}Put \(k=tq\). Thus, a rational lift \(\widetilde s=(z_1,z_2,z_3,y)\) satisfies \(z_i^{k-1}=c\) and \(y^{k+1}=c\), with \(c\in\{1,-1\}\). Both solution sets are invariant under \(u\mapsto u^{-1}\) and \(u\mapsto-u\). If \(u\) lies in both, \(u^2=1\). Thus, for \(y\ne\pm1\), the pair \(\{y,y^{-1}\}\) cannot equal \(\{-z_i,-z_i^{-1}\}\). If \(\widetilde s\) is conjugate to \(-\widetilde s\), \(\{y,y^{-1}\}=\{-y,-y^{-1}\}\), so \(y=\pm i\). If \(y=\pm i\), every active pair differs from \(\{i,-i\}\). Consequently, each active class \(\{u,u^{-1}\}\) would be paired with \(\{-u,-u^{-1}\}\) of multiplicity \(m_u=m_{-u}\), contrary to \(\sum_{\{u,u^{-1}\}}m_u=3\) on the active coordinates. If \(y=\pm1\), conjugacy to \(-\widetilde s\) requires both eigenvalues \(1,-1\). Thus, \(\widetilde s\) is not conjugate to \(-\widetilde s\) under the hypothesis. In particular, \(c=-1\) excludes \(1,-1\).

By \citeby[Proposition~3.5.1]{ExcDM}, the root factors on \(V_u,V_{u^{-1}}\) are \(\mathrm{GL}(V_u)\), with \(\mathrm{SO}(V_{\epsilon})\) for the sign \(\epsilon\in\{1,-1\}\) if present. Since the determinants on \(V_u,V_{u^{-1}}\) cancel, the centralizer in \(\mathrm{SO}_8\) is connected. Any extra component in \(\mathbf X^*\) requires \(g\widetilde s g^{-1}=-\widetilde s\). Thus, \(\Cen_{\mathbf X^*}(s)\) is connected. Choose a cocharacter \(\nu^*\) of weights \(m_u,-m_u\) on \(V_u,V_{u^{-1}}\), with distinct \(m_u>0\) over reciprocal pairs, and weight \(0\) on \(V_{\pm1}\). Then, \(\Cen_{\mathbf X^*}(s)=\Cen_{\mathbf X^*}(\nu^*(\mathbb G_m))\) by the zero roots of \(\nu^*\). Thus, \(\mathbf L^*=\Cen_{\mathbf X^*}(s)\) is a proper \(F^*\)-stable Levi. At field degree \(0\), a restorer of \(s\) fixes \(\widetilde s\), so it gives \(V_u\mapsto V_u\) and fixes \(\nu^*\). Hence, the primal cocharacter \(\nu\) gives a stable radical \(\mathbf U\). Replacing \(s\) by a generator \(s^j\) of \(\langle s\rangle\) gives \(\Cen(s^j)=\Cen(s)=\mathbf L^*\).

Since \(s\in\Z(\mathbf L^*)\), we choose \(\lambda_s\in\Irr(L)\) with \(\mathcal E(L,s)=\lambda_s\mathcal E(L,1)\) by \citeby[Proposition~11.4.8]{ExcDM}. From \(\Cen_{\mathbf X^*}(s)=\mathbf L^*\), \(I=M_{\theta_s}=\N_{\mathbf L}(\mathbf T)^F\). Since \(\mathbf S\le\mathbf L\) and \(\Cen_{\mathbf L}(\mathbf S)=\mathbf T\), it is a regular Sylow \(d\)-torus of \(\mathbf L\). \(p\nmid[X:L]\) because a representative of \([s]\) centralizes \(P^*\). The factors are of type \(A\) on \(V_u,V_{u^{-1}}\), and type \(D_m\) with \(m\le3\) on \(V_{\pm1}\). Thus, on each derived factor \(R_i\), choose the \(p'\)-degree pairs of \citeby[Theorem~D and its proof]{RSST}. Then, on \(L,I\), \textup{Proposition~\ref{spind:even-central}} gives the unipotent pairs \((\beta_0,\rho_0)\) via the adjoint models of \(R_i\) and permutation of the tensor factors \(R_i\). Consequently, \(\beta=\lambda_s\beta_0\) and \(\rho=\lambda_s|_I\rho_0\) give the pairs over \(s\). At a marked return \((b,\sigma)\), uniqueness gives \(\lambda_s^{(b,\sigma)}=\lambda_s\).
Thus, \(\mathbf U\) gives the hypothesis in \textup{Proposition~\ref{spind:four-marked-transfer}}. If \(|H/H_1|=m\), the \hyperref[spind:actual-wrap]{identity \(\varphi^m=K_{a^m}F\)} gives \(\varphi^m=K_{a^m}\gamma F_r^f\). Thus, the last map is \(K_{a^m}^{-1}\varphi\), giving \((F')^m=\operatorname{diag}(\gamma F_r^f)\) as in the transfer. \citeby[Corollary~6.5 and Remark~6.7]{BDR} compares \(\mathbf U\) with its translate on \(\mathcal E(L,s)\). Consequently, \(\succeq_c\) holds for the triples over \(X\) and \(M\).
Finally, we let \(p=3\). Since \([W:W_s]\) is prime to \(3\), conjugate a Sylow \(3\)-subgroup of \(W_s\) to the unsigned cycle \((123)\). Since \((123)^3=1\), it fixes \(\widetilde s\) and gives \(\widetilde s=(x,x,x,y)\). Both signs occur only for \(x=-y=\pm1\), the distinguished singleton. If \(x=y=\pm1\) then \(s=1\), which is treated by \citeby[Theorem~D]{RSST}.
\end{proof}

\subsectionanchor{spind:minus-four-singletons}
Let \(C_n\) be a cyclic torus with \(2\mid n\), and let \(\eta_n\) be its quadratic character. Also, on \(\mathbb F_q^\times\), we write \(\eta_q^{\rm fld}\) for its quadratic character. Let \(B=\mathbf B^F\) be the pinned Borel of \(X\), with torus \(T_B\). For either \(t\), each singleton class \([s]\) has a representative on \(T_B^*\). Indeed, the \((-1)\)-eigenspace \(V_-\) has type \(+\) or \(-\). Isometries on \(V_-,V_+\) conjugate the decompositions, and on \(V_+\) one can correct the determinant to \(1\). Thus, the rational type of \(V_-\) gives the class \([s]\) on both tori.

\begin{lemma}[Rational extensions]
\label{spind:minus-four-singleton-global}\leavevmode\hypertarget{work-D474}{}
Each rational series \(\mathcal E(X,s)\) of type \(I(1,3)\) consists of five pairs \(\{\chi,\chi^d\}\) for the nonidentity diagonal class \(d\) of \(S\). Each \(\chi\) has a rational extension to \(S\rtimes\langle F_r\rangle\), with \(\langle F_r\rangle\) the field and graph subgroup on \(S\).
\end{lemma}
\begin{proof}
Let \(\theta\in\Irr(T_B)\) be quadratic at the marked plane \(V_i\). Thus, torus duality for \(\pi:X\to\mathrm{SO}_8^-(q)\) gives \(\theta(z_0)=1\). Inflate \(\theta\) to \(B\) and write \(Y_\theta=\operatorname{Ind}_B^X\theta\) over \(\mathbb Q\). In \(W(B_3)\), put \(a=(12)\), \(b=(23)\), and let \(u\) invert planes \(3,4\). The absolute nodes \(\alpha_3,\alpha_4\) for \(u\) are orthogonal and \(F\) exchanges them. Thus, the Hecke values \(q_a,q_b,q_u\) are \(q,q,q^2\) on trivial coroot characters. Given \(u\), the pinned representative \(n_u\) is \(n_{\alpha_3}n_{\alpha_4}\).

In the presentation of \citeby[\S\S6.1--6.2]{ExcDM}, let \(T_h\) be the operator over \(\mathbb Q\). Thus, for \(\theta\circ h^\vee\ne1\), the composition \(T_h(h\theta)T_h(\theta)\) is \(q_h\theta(n_h^2)\) times the identity. With \(i=3,4\), the short coroot on \(\mathbb F_{q^2}^\times\) has coordinates \(z^{q+1}\) and \(z^{1-q}\), onto \(\mathbb F_q^\times\) and \(C_{q+1}\), respectively. Hence, \(\theta\circ u^\vee\) is quadratic and has value \(1\) at \(-1\). Thus, \(U=q^{-1}T_u\) squares to \(1\) for \(i\in\{3,4\}\).

At \(i=4\), the generators \(T_b,T_a,UT_bU\) satisfy the type \(A_3\) relations. Indeed, the braid on \(b,u\) gives \(T_b(UT_bU)=(UT_bU)T_b\), and \(U\) exchanges \(T_b,UT_bU\). Thus, \(\mathcal H_q(A_3)\rtimes\langle U\rangle\) maps onto \(\operatorname{End}_{\mathbb Q X}(Y_\theta)\), and both have dimension \(48\) by the double cosets \(Bn_wB\). Given \(\lambda\vdash4\), we put \(c(\lambda)=\sum_{(i,j)\in\lambda}(j-i)\). By \citeby[proof of Lemma~4.4, (4.2)]{FeitMS}, on \(S_q^\lambda\) the operator \(A_\lambda=q^{-(6+c(\lambda))/2}T_{w_0}\) has square \(1\). \(A_\lambda T_b A_\lambda^{-1}=UT_bU\) by the longest word \(w_0\). Since \(c(\lambda)\in\{6,2,0,-2,-6\}\), each \(U\mapsto\pm A_\lambda\) gives a rational module above \(S_q^\lambda\).

At \(i=1\), the stabilizer is \(W(B_2)\times\langle w\rangle\), where \(w=abuba\) inverts planes \(1,4\). Since \(\theta\circ b^\vee=\theta\circ u^\vee=1\), the generators \(T_b,T_u\) have values \(q,q^2\). The maps \(T_a,T_b\) from \(i=1\) to \(i=3\) are invertible by the nonzero scalars \(q_h\theta'(n_h^2)\) on the respective torus characters \(\theta'\). Thus, conjugation of \(q^{-1}T_u\) by the composition from \(i=1\) to \(i=3\) gives an involution \(V\) proportional to \(T_w\) over \(\mathbb Q\), since \(\ell(w)=5\). \(w\) fixes the positive simple roots of \(W(B_2)\). Thus, \(\ell(wh)=\ell(hw)=\ell(w)+1\) and \(wh=hw\) for \(h=b,u\), so \(VT_h=T_hV\). The double cosets \(Bn_xB\) give dimension \(16\), and the generators give \(\operatorname{End}_{\mathbb Q X}(Y_\theta)\cong\mathcal H_{q,q^2}(B_2)\otimes\mathbb Q[C_2]\).

The roots \(q,-1\) and \(q^2,-1\) of the relations for \(T_b,T_u\) give four rational linear modules \(\eta\). By Tits deformation \citebyparen[\S6.2]{ExcDM}, the remaining block \(A_{\mathbb C}\) has degree \(2\), so \(A_{\mathbb Q}\) is central simple of dimension \(4\). At least one of \(T_b,T_u\) acts nonscalarly on \(A_{\mathbb Q}\). Since the roots \(x_1,x_2\) for \(T_h\) are distinct in \(\mathbb Q\), \((T_h-x_1)/(x_2-x_1)\) is an idempotent on \(A_{\mathbb Q}\) different from \(0,1\). Thus, \(A_{\mathbb Q}\cong\mathrm M_2(\mathbb Q)\), and the factor \(\mathbb Q[C_2]\) doubles the number of blocks to \(10\).

By \citeby[Lemma~7.39 and the proof of Proposition~7.40]{FeitMS}, each label \(\lambda\vdash4\) gives a pair \(\{\chi,\chi^d\}\) on \(S\) via the regular overgroup \(\widetilde X\). Thus, the ten constituents of \(Y_\theta\) exhaust \(\mathcal E(X,s)\). On \(Y_\theta\), the field map \(F_r\) permutes the summands of \(T_h\) and fixes the pinned representatives \(n_h\). Therefore, the image \(eY_\theta\) of each rational primitive idempotent \(e\) is \(F_r\)-stable. Since \(F_r^{2f}=1\) on \(S\), the image \(eY_\theta\) is a rational module for \(S\rtimes\langle F_r\rangle\). \(d\) exchanges the constituents over each \(\lambda\), whereas \(F_r\) fixes each \(\chi\). Thus, the outer stabilizer of \(\chi\) is \(\langle\overline F_r\rangle\), including the graph action \(F_r^f\).
\end{proof}

\begin{lemma}[Field automorphisms]
\label{spind:minus-four-local-field}\leavevmode\hypertarget{work-D475}{}
For either \(t\), the local torus on \(S\) admits a coordinate field automorphism \(f_t\) of order \(2f\) fixing the permutations \(\mathfrak S_3\) and the plane swaps \(s_{v_i}\) in the orthogonal normalizer. \(\overline f_t=\overline F_r\) in \(\Out(S)\).
\end{lemma}
\begin{proof}
On the split algebraic group, set \(F=\gamma F_r^f\). If \(t=1\), \(F_r\) acts on rotation entries by \(z\mapsto z^r\) and fixes the orthogonal complement representatives \(n_w\) over \(\mathbb F_r\). Instead, for \(t=-1\), let \(n\in\mathbf X\) lift \(-I_4\in W(D_4)\). More precisely, let \(\pi(n)=s_{v_1}s_{v_2}s_{v_3}s_{v_4}\), where each \(v_i\) is in hyperbolic plane \(i\) and has norm \(\kappa\in\mathbb F_r^\times\). Their product has determinant \(1\) and spinor norm \(\kappa^4\) modulo squares, so \(n\) can be chosen over \(\mathbb F_r\). The four reflections \(s_{v_i}\) lie on distinct planes and \(\pi(n)\) satisfies \(\pi(n)\gamma=\gamma\pi(n)\). Thus, for \(F'=\operatorname{Int}(n)F\), the signs are \((-,-,-,+)\). The permutations \(\mathfrak S_3\) on \(1,2,3\) and the swaps \(s_{v_i}\) are fixed by \(F'\) and \(F_r\). \(\pi(nF(n))=1\), so \(F_r^{2f}=1\) on the natural \(F'\)-fixed group.
By Lang--Steinberg \citebyparen[Theorem~4.2.9]{ExcDM}, take \(g\) with \(g^{-1}F(g)=n\). Then, \(\operatorname{Int}(g):\mathbf X^{F'}\overset{\sim}{\longrightarrow}\mathbf X^F\), and \(F_r\) becomes \(f_t=\operatorname{Int}(gF_r(g)^{-1})F_r\). As \(F_r(n)=n\), \(F(gF_r(g)^{-1})=gF_r(g)^{-1}\). Hence, \(\overline f_t=\overline F_r\) in \(\Out(S)\), so \(\overline f_t\) has order \(2f\). Since \(f_t^{2f}=1\), \(|\langle f_t\rangle|=2f\).
\end{proof}

\begin{proposition}[Characters in the singleton series]
\label{spind:minus-four-singleton-all}
The distinguished mark \(i=4\) gives six \(p'\)-characters at \(p=3\) and ten at \(p\ge5\). In contrast, the active mark \(i=1\) gives zero at \(p=3\) and ten at \(p\ge5\). The corresponding triples on \(X,M\) satisfy \(\succeq_c\).
\end{proposition}
\begin{proof}
In \(\mathrm O_8^-(q)\), we choose the rotation torus \(T_O\). Then, its normalizer \(N_O=T_O\rtimes(W(B_3)\times C_2)\) has the final \(C_2\) inverting plane \(4\). Let \(N_0=N_O\cap\Omega_8^-(q)=\pi(M)\). Then, the quotient characters are \(\delta=\det\) and the quadratic spinor norm \(\nu\). On one plane inversion \(\delta=-1\), and on \(T_O\) \(\nu|_{T_O}=\prod_{i=1}^4\eta_{q-t_i}\), where \(t_i\) is the plane sign. Thus, \(N_O/N_0\cong C_2^2\). Also, \(\pi(T)=T_O\cap\Omega_8^-(q)\) because \(\pi^{-1}(\mathbf T_O)=\mathbf T\), where \(\mathbf T_O=\pi(\mathbf T)\).

Write \(\theta_i\) for the quadratic character on plane \(i\), inflated to \(T_O\). The two lifts of \(\theta_i|_{\pi(T)}\) are \(\theta_i\) and \(\theta_i\nu|_{T_O}\). They have \(1,3\) marked planes, respectively. Thus, the two \(N_O\)-orbits on \(\Irr(T_O)\) are distinct. Let \(W_i\) be the complement stabilizer of \(\theta_i\), and write \(\widetilde\theta_i\) for its extension trivial on \(W_i\). By \citeby[Theorem~6.11]{IsaacsCT}, above \(\theta_i\) the characters are \(\alpha_\eta=\operatorname{Ind}_{T_O\rtimes W_i}^{N_O}(\widetilde\theta_i\otimes\eta)\) for \(\eta\in\Irr(W_i)\). At \(i=4\), \(W_i\cong\mathfrak S_4\times C_2\times C_2\) since \(W(B_3)=W(D_3)\times\langle-I_3\rangle\). At \(i=1\), \(W_i\cong C_2\times W(B_2)\times C_2\). Hence, each \(W_i\) has twenty rational characters \(\eta\).

The determinant \(\delta\) is nontrivial on the final \(C_2\) of both \(W_i\), so \(\delta\) fixes no \(\alpha_\eta\). \(\nu,\delta\nu\) change the \(T_O\)-orbit to that of \(\theta_i\nu|_{T_O}\). Thus, each \(\alpha_\eta|_{N_0}\) is irreducible by \citeby[Corollary~6.17]{IsaacsCT}. \(\alpha_\eta|_{N_0}=\alpha_{\eta'}|_{N_0}\) exactly for \(\alpha_{\eta'}\in\{\alpha_\eta,\alpha_\eta\delta\}\) by Clifford theory on \(N_O/N_0\). Conversely, a character of \(N_0\) above \(\theta_i|_{\pi(T)}\) lies below a character of \(N_O\) above \(\theta_i\) or \(\theta_i\nu|_{T_O}\). Thus, the character or its \(\nu\)-twist is above \(\theta_i\). Hence, the count on \(N_0\) is \(20/2=10\) for each \(i\).

Choose nonsquare \(m\in\mathbb F_q^\times\) and let \(g_m\) have multiplier \(m\) on \(V_i\) for each \(i\), with equal matrices on \(1,2,3\). On a split plane, \(\operatorname{diag}(m,1)\) changes the swap by a rotation \(m\), of quadratic value \(\eta_q^{\rm fld}(m)\). Similarly, on a nonsplit plane \(V_i\), multiplication by \(z\) of norm \(m\) changes the swap by \(z/z^q\), with \((z/z^q)^{(q+1)/2}=m^{-(q-1)/2}\). Thus, on plane \(i\) the rotation has value \(-1\) under \(\theta_i\), and the other rotations have value \(1\). The operator \(g_m\) gives a factor \(-1\) at \(w_i\in W_i\), the inversion of plane \(i\). In contrast, for \(i=1\), the character \(\delta\) has \(\delta(w_4)=-1\). If \(i=4\), \(\delta(-I_3)=-1\). Therefore, \(g_m\) gives five diagonal pairs on \(N_0\). By \textup{Lemma~\ref{spind:minus-four-local-field}}, \(f_t\) fixes \(\theta_i,W_i\) and the chosen coset representatives in \(W(B_3)\times C_2\). Thus, on the rational model \(Y_{\alpha_\eta}\), the operator for \(f_t\) is \(1\) and has \(2f\)-th power \(1\). Consequently, each \(\alpha_\eta|_{N_0}\) extends rationally to \(N_0\rtimes\langle f_t\rangle\).

At \(i=4\), the six-space \(V_+\) has sign \(t\), so set \(x=tq\equiv1\bmod p\). By \citeby[\S\S11.3,~13.8]{ExcCarter}, the \(p\)-part of the degree for \(\lambda\) is that of \(\prod_{j=1}^4(x^j-1)/\prod_{h\in\mathcal H(\lambda)}(x^h-1)\), with hook multiset \(\mathcal H(\lambda)\). Indeed, the centralizer index \([X^*:\Cen_{X^*}(s)]\) and the component factor \(2\) are prime to \(p\). Thus, \(v_p\) is that of \(4!/\prod_{h\in\mathcal H(\lambda)}h=\dim S^\lambda\), as on the local \(\mathfrak S_4\). At \(p=3\), the partitions \((4),(2,2),(1^4)\) remain, each with both signs. At \(p\ge5\), every \(\lambda\vdash4\) remains. The orbit of \(i=1\) has length \(3\). Thus, for \(p=3\), the orbit contributes no \(p'\)-character by \textup{Lemma~\ref{spind:minus-four-orbits}}. At \(p\ge5\), \(V_+\) has sign \(-t\), so \(x=-tq\equiv-1\bmod p\). Each \(\lambda\vdash4\) has two even hooks in \(\mathcal H(\lambda)\), matching the numerator exponents \(2,4\). Thus, \(v_p\) of the degree is zero, as \(p\ge5\) and all exponents are at most \(4\). Also, on \(N_0\), the degrees from \(W(B_2)\) are \(1,2\) and the orbit length is \(3\).

Pair the orbits \(\{\chi,\chi^d\}\) and \(\{\rho,\rho^d\}\) bijectively, with \(\chi\mapsto\rho\) and \(\chi^d\mapsto\rho^d\) for the class \(d\) of \(g_m\). By the two lemmas, the extensions \(\widehat\chi,\widehat\rho\) have values in \(\mathbb Q\) and \(\overline F_r=\overline f_t\) in \(\Out(S)\). The spinor norm \(\nu(-I)=-1\) in \(\mathrm{SO}_8^-(q)\) gives \(S\cong\Omega_8^-(q)\). In \(\Aut(S)_{\pi(Q)}\), the inner part is \(N_0=\N_S(\pi(Q))\). Since \(d\) exchanges \(\rho,\rho^d\), the stabilizer of \(\rho\) in \(\Aut(S)_{\pi(Q)}\) is \(N_0\rtimes\langle f_t\rangle\). Consequently, we consider the extension representations \(\mathcal P,\mathcal P'\) via the respective maps to \(\Aut(S)\). Their ordinary factor sets are \(1\), and the \(\HH\) twist functions are \(1\) since \(\mathcal P,\mathcal P'\) are rational. \(\mathcal P,\mathcal P'\) are trivial on the kernel containing \(z_0\). Thus, the triples satisfy \hyperref[eq:triple]{\(\succeq_c\)}.
\end{proof}

\hypertarget{work-D476}{}Together, \textup{Propositions~\ref{spind:minus-four-connected} and~\ref{spind:minus-four-singleton-all}} cover \(p=3\). Thus, only \(p\ge5\) dividing \(q^2-1\) remains.
\subsectionanchor{spind:minus-four-mixed-planes}
Suppose that \(p\ge5\) and \(p\mid q-t\). In \textup{Lemma~\ref{spind:minus-four-orbits}}, the \(I(2,2)\) orbit has a lift \(\widetilde s=(-1,-1,1,1)\). The eigenspaces \(V_-,V_+\) have types \(+,-\), since \(t\cdot t=1\) on \(V_-\) and \(t\cdot(-t)=-1\) on \(V_+\). Thus, for both choices of \(t\), the root permutation on \(A_1^4\) is a transposition \(\tau\), which determines \([s]\) by \citeby[proof of Proposition~7.41]{FeitMS}. In contrast, the second \([s']\) has a \(4\)-cycle on \(A_1^4\) and is absent from \(T^*\).

\begin{lemma}[Rational extensions for \(I(2,2)\)]
\label{spind:minus-four-mixed-global}\leavevmode\hypertarget{work-D477}{}
In \(\mathcal E(S,s)\), the nonidentity diagonal class \(d\) fixes two \(\chi\) and gives four pairs \(\{\chi,\chi^d\}\). If \(\chi^d=\chi\), the character \(\chi\) extends rationally to \(D\rtimes\langle F_r\rangle\), where
\(D=\operatorname{InnDiag}(S).\)
Otherwise, \(\chi\) extends rationally to \(S\rtimes\langle F_r\rangle\).
\end{lemma}
\begin{proof}
Since \(\tau\) exchanges the factors on \(V_+\), its labels are \(1,\mathrm{St}\) over \(\F_{q^2}\). By \citeby[proof of Proposition~7.41, Step~2]{FeitMS}, the equal pairs \((1,1),(\mathrm{St},\mathrm{St})\) on \(V_-\) each have two constituents \(\chi,\chi^d\), whereas \(\{1,\mathrm{St}\}\) has one. Thus, we count \(2(2+2+1)=10\) characters. Their degrees are prime to \(p\) by \citeby[Proposition~11.5.6]{ExcDM}, since \([X^*:\Cen_{X^*}(s)]\) is prime to \(p\), the connected labels have degrees \(1,q,q^2\), and the rational component has order \(2\).

\hypertarget{work-D478}{}Set \(S=\mathrm{SO}_8^-(q)/\{\pm I\}\) by \textup{Proposition~\ref{spind:minus-four-singleton-all}}. Then, \(D=\mathrm{GO}_8^-(q)^\circ/Z\), with scalar subgroup \(Z\), and \(D/S\) has order \(2\) with character \(\eta_q^{\rm fld}\circ\mu\). Let \(B_D\) be its pinned Borel, and write \(z_i,\mu/z_i\) on each split plane \(i\). The character \(\theta_D=\eta_q^{\rm fld}(z_1/z_2)\) on \(B_D\) is trivial on \(Z\) and the unipotent radical. \(\theta_D^{F_r}=\theta_D\). Since \(B_D\) maps onto \(D/S\), the rational induced module \(Y_D=\operatorname{Ind}_{B_D}^D\theta_D\) restricts to \(Y_\theta=\operatorname{Ind}_{B_D\cap S}^S\theta\), where \(\theta=\theta_D|_{B_D\cap S}\). Thus, \(Y_\theta\) has rational operators for \(D\) and \(F_r\).

Take \(a,b,u\) as in \textup{Lemma~\ref{spind:minus-four-singleton-global}}. On \(\theta\) with marks \(1,2\), we put \(A=T_a\) and \(C=T_u\). Since \(\theta\circ a^\vee=\theta\circ u^\vee=1\), their quadratic relations have values \(q,q^2\). The operator \(T_b\) to the character \(\theta^b\) with marks \(1,3\) is invertible by the scalar \(q\theta(n_b^2)\) in \textup{Lemma~\ref{spind:minus-four-singleton-global}}. Thus, \(V=T_b^{-1}(q^{-1}T_u)T_b\) is an involution proportional over \(\mathbb Q\) to \(T_w\), where \(w=bub\). Put \(A'=VAV\). The words \(awaw,wawa\) have length \(8\) and invert planes \(1,2\). Thus, the braid gives \(AA'=A'A\). \(wu=uw\) has length \(4\) and \(au=ua\). Hence, \(A,A',C\) give the joint eigenvalues \((q\text{ or }-1,q\text{ or }-1,q^2\text{ or }-1)\), and \(V\) exchanges \(A,A'\).

The elements \(1,a,w,aw,wa,awa,waw,awaw\) have lengths \(0,1,3,4,4,5,7,8\), and multiplication by \(u\) adds \(1\) to each length since they fix \(e_3\). Thus, the words \(x,xu\) in this list give all \(16\) double cosets for the stabilizer \(W_\theta\). By the Bruhat presentation \citebyparen[\S\S6.1--6.2]{ExcDM}, \(\operatorname{End}_{\mathbb QS}(Y_\theta)\cong\mathbb Q^{\,8}\rtimes\langle V\rangle\). The eight factors \(\mathbb Q\) correspond to the eigenvalues of \(A,A',C\), and \(V\) swaps the first two coordinates. \(F_r\) fixes \(A,A',C,V\) since \(F_r(n_x)=n_x\). Conjugation by \(D\) fixes \(A,C\) and acts on \(V\) by the character \(\eta_q^{\rm fld}(\mu/z_2^2)=\eta_q^{\rm fld}(\mu)\) from the action of \(w\) on \(\theta_D\). Hence, \(D\) also fixes \(A'\).

Write \(e_{\mathbf a}\) for the joint idempotent at \(\mathbf a=(a_1,a_2,a_3)\) for \(A,A',C\). If \(a_1\ne a_2\), \(e_{\mathbf a}\) is primitive in a block \(\mathrm M_2(\mathbb Q)\) and its image is stable under \(D,F_r\). The two choices of \(a_3\) give two blocks. If \(a_1=a_2\), \(e_{\mathbf a}(1\pm V)/2\) are rational primitive idempotents for \(\mathbf a\). They are fixed by \(F_r\) and exchanged by \(d\). Thus, the ten constituents \(\chi\) of \(Y_\theta\) have rational extensions. By \citeby[\S11.3]{ExcDM}, each \(\chi\) lies in \(\mathcal E(S,s)\), so these exhaust \(\mathcal E(S,s)\).
\end{proof}

\begin{proposition}[Comparison at \(M\)]
\label{spind:minus-four-mixed-local}\leavevmode\hypertarget{work-D479}{}
Every \(\chi\) of {\rm Lemma~\ref{spind:minus-four-mixed-global}} has a corresponding \(p'\)-character on \(M\) with \(\succeq_c\) for either \(t=1\) or \(t=-1\).
\end{proposition}
\begin{proof}
Let \(T_S=T_{\mathrm{SO}}/\{\pm I\}\) and \(M_S\) be the image of \(M\) on \(S\). Then, the signed swaps \(w\in W(B_3)\) with parity correction on \(V_4\) give \(M_S=T_S\rtimes W(B_3)\). Indeed, on the algebraic torus \(\mathbf T_{\mathrm{SO}}/\{\pm I\}\), each \(w\ne1\) still acts nontrivially. In \(N_D(T_S)=T_D\rtimes W(B_3)\), put \(\theta_{D,t}=\eta_{q-t}(z_1/z_2)\) on the similitude torus \(T_D\). At \(t=-1\), both \(z_i^{q+1}\) equal \(\mu\), so \(z_1/z_2\) has norm \(1\). Thus, \(\theta_{D,t}\) is defined for both \(t\), is trivial at each scalar \(zI\) and restricts to \(\theta_t=\eta_{q-t}(z_1)\eta_{q-t}(z_2)\) on \(T_S\). \(\theta_{D,t}^{f_t}=\theta_{D,t}\). The image of \(T_D\) in \(D/S\) has order \(2\). Hence, on \(M_S\), we obtain \(\operatorname{Ind}_{T_S}^{M_S}\theta_t\) as the restriction of \(\operatorname{Ind}_{T_D}^{N_D(T_S)}\theta_{D,t}\).

The endomorphism algebra of \(\operatorname{Ind}_{T_S}^{M_S}\theta_t\) is \(\mathbb Q[W_{\theta_t}]\), since \(\theta_t\) extends trivially to \(T_S\rtimes W_{\theta_t}\). Thus, \(|W_{\theta_t}|=16\) as above. With \(A=a\), we put \(V=w\) and \(C=u\) and \(A'=waw\). On \(V\), the diagonal acts by the character \(\eta_{q-t}(\mu/z_2^2)=\eta_q^{\rm fld}(\mu)\). Indeed, for \(t=-1\), \(\mu/z_2^2=z_2^{q-1}\) and \((z_2^{q-1})^{(q+1)/2}=\mu^{(q-1)/2}\). \(D\) acts trivially on \(A,A',C\) through the normalizer \(N_D(T_S)\). Match \(q,-1\) and \(q^2,-1\) with \(1,-1\) on \(A,A',C\). If \(a_1=a_2\), keep the sign of \(V\). Otherwise, the block is indexed by \(a_3\). Thus, the rational idempotents match under \(d,F_r\) on \(Y_\theta\) and \(d,f_t\) on \(\operatorname{Ind}_{T_S}^{M_S}\theta_t\). By \citeby[Theorem~6.11]{IsaacsCT}, the degrees \(\rho(1)\) are \(3\cdot1\) or \(3\cdot2\), so \(p\ge5\) divides none.

By \textup{Lemma~\ref{spind:minus-four-local-field}}, \(f_t\) and \(F_r\) have equal images in \(\Out(S)\). The coordinate map \(f_t\) acts on \(T_D\rtimes W(B_3)\) with \(2f\)-th power \(1\) by the description of \(F'\) on similitudes, since \(\pi(nF(n))=1\). Thus, if \(\rho^d=\rho\), then the local idempotent \(e_{\mathbf a}\) gives a rational extension of \(\rho\) to \(N_D(T_S)\rtimes\langle f_t\rangle\). Otherwise, it gives one to \(M_S\rtimes\langle f_t\rangle\). Indeed, the inner part of \(\Aut(S)_{\pi(Q)}\) is \(M_S\). By \textup{Proposition~\ref{spind:minus-four-singleton-all}}, compose the rational representations \(\mathcal P,\mathcal P'\) with the maps to \(\Aut(S)\). Thus, both ordinary factors and \(\HH\)-twist functions are \(1\), and \(\mathcal P,\mathcal P'\) are trivial on the centralizer kernel \(K\ge\langle z_0\rangle\). Consequently, the triples satisfy \(\succeq_c\).
\end{proof}


\subsectionanchor{spind:minus-four-quartic}

\begin{lemma}[The Levi for the quartic class]
\label{spind:minus-four-quartic-levi}\leavevmode\hypertarget{work-D480}{}
Suppose that \(4\mid q-t\) and \(p\ge5\) divides \(q-t\). For the orbit of length \(12\) in {\rm Lemma~\ref{spind:minus-four-orbits}}, the connected centralizer \(\Cen_{\mathbf X^*}^\circ(s)\) has semisimple type \(A_1\). Thus, each label \(\nu\in\{1,\mathrm{St}\}\) occurs with two orientations \(\beta_+,\beta_-\) of the source.
The standard Levi \(\mathbf L\) has simple roots \(\Delta\setminus\{\alpha\}\), with \(\alpha\) the central node of \(D_4\). Thus, on \(A_1^3\) the adjoint group has rational image \(\mathrm{PGL}_2(q^2)\times\mathrm{PGL}_2(q)\). The image of \(L=\mathbf L^F\) is \(\mathrm{PSL}_2(q^2)\times\mathrm{PGL}_2(q)\). The class has \(v=1\) in {\rm \citeby[(7.42)]{FeitMS}}.
\end{lemma}
\begin{proof}
Place the distinguished plane \(V_2\) at coordinate \(2\) with eigenvalue \(1\). Then, by \citeby[Proposition~7.41]{FeitMS}, take \(\beta_1=e_1-e_2,\allowbreak\; \beta_2=e_1+e_2,\allowbreak\; \beta_3=e_3+e_4\), and \(\mu_0=e_3-e_4\). The point \(x=(\beta_1+\beta_2+\beta_3)/4\) gives \(\widetilde s=(-1,1,i,i)\). The graph \(\gamma\) changes the sign of \(e_2\), so it exchanges \(\beta_1,\beta_2\) and fixes \(\mu_0,\beta_3\). Thus, \(\mathbf L\) is the Levi for \(\mu_0\) in the cited construction.

Write \(J=-s_{\mu_0}\) for \(s_{\beta_1}s_{\beta_2}s_{\beta_3}\) and \(e=(q-1)/2\bmod2\). The torus twists for \(t=1,-1\) are \(\gamma,s_{\mu_0}J\gamma\), respectively. Since \(4\mid q-t\), their ratios with \(J^e\gamma\) are \(1,s_{\mu_0}\), respectively. The reflection \(s_{\mu_0}\) and the torus \(\mathbf T^*\) have representatives in \(\Cen_{\mathbf X^*}^\circ(s)\). Thus, \(v=1\) in \citeby[(7.42)]{FeitMS} by Lang--Steinberg \citeby[\S4.2]{ExcDM} in \(\Cen_{\mathbf X^*}^\circ(s)\).
Since \(n_J^e\in\mathbf L\), by Lang--Steinberg in \(\mathbf L\) we choose the model \(F=\gamma F_q\) on \(\mathbf L\). The map \(\mathbf L_{\rm ad}\to\mathrm{PGL}_2^3\) has connected torus kernel, since \(\alpha,\beta_1,\beta_2,\beta_3\) form the basis of \(X^*(\mathbf T_{\rm ad})\). Thus, \(L_{\rm ad}\) maps onto \(\mathrm{PGL}_2(q^2)\times\mathrm{PGL}_2(q)\), since \(\gamma\) exchanges the factors at \(\beta_1,\beta_2\) and fixes \(\beta_3\). The group \([\mathbf L,\mathbf L]^F\) gives \(\mathrm{PSL}_2(q^2)\times\mathrm{PSL}_2(q)\). In simple coroot coordinates let \(c_0\in\mathbb F_q^\times\) be the central coordinate, and \(c_i\) the coordinates at \(\beta_i^\vee\). Then, the root values are \(c_i^2/c_0\), with \(c_2=c_1^q\) and \(c_3\in\mathbb F_q^\times\). The denominator \(c_0\) is a square in \(\mathbb F_{q^2}\) and takes both values of \(\eta_q^{\rm fld}(c_0)\). Consequently, the image of \(L\) is \(\mathrm{PSL}_2(q^2)\times\mathrm{PGL}_2(q)\). In the pinned model, \(F_r\) has order \(2f\) on \(\mathrm{PGL}_2(q^2)\) and \(f\) on \(\mathrm{PGL}_2(q)\).
\end{proof}

\begin{proposition}[Characters in the quartic series]
\label{spind:minus-four-quartic-all}\leavevmode\hypertarget{work-D481}{}
Given any \(t\), the quartic orbit gives four \(p'\)-characters on \(X\) and four on \(M\). On either set, \(d\) has two orbits \(\{\chi,\chi^d\}\), and the paired triples satisfy \(\succeq_c\).
\end{proposition}
\begin{proof}
Use the Levi quotient and its rational image from
Lemma~\ref{spind:minus-four-quartic-levi}.
On \(A=\mathrm{PGL}_2(q^2)\) and \(B=\mathrm{PGL}_2(q)\), take the parents \(\Theta_A,\Theta_B\) of \textup{Lemma~\ref{spind:odd-extracted-weil}} with central sign \(+1\). The trace-zero dual elements \(s_A,s_B\) have eigenvalues \(i,-i\). The class \(s_A\) is split since \(q^2\equiv1\bmod4\), and the type of \(s_B\) is split exactly when \(q\equiv1\bmod4\). The tuple of \(\operatorname{diag}(i,-i)\) at \(\beta_1,\beta_2,\beta_3\) maps to \(x\) by \(\beta_1^\vee,\beta_2^\vee,\beta_3^\vee\) and is fixed by \(\operatorname{Int}(n_J^e)\gamma F_q\). In the pinned model, \(\Cen_{\mathrm{SL}_2}(s_A)\) and \(\Cen_{\mathrm{SL}_2}(s_B)\) are connected tori \(\mathbf T_A,\mathbf T_B\). Thus, by \citeby[Proposition~4.2.14(ii)]{ExcDM}, each of \(s_A,s_B\) gives one rational class. From \(\Theta_A\boxtimes\Theta_B\), we obtain the source at \(v=1\) via the quotient \(L_{\rm ad}\to A\times B\). In particular, the kernel, including \(z_0\) on \(L\), acts trivially.

On \(L\), \(\Theta_A\) has two constituents on \(\mathrm{PSL}_2(q^2)\), while \(\Theta_B\) remains irreducible on \(B\). In \textup{Lemma~\ref{spind:odd-extracted-weil}}, the involution \(J_A\) satisfies \(J_A\,B_A=B_A\,J_A\). Under a Galois automorphism \(\sigma\) acting on the \(r\)-th roots by \(b_\sigma\), its scalar ratio is \(\eta_{q^2-1}(b_\sigma)=1\) since \(b_\sigma\in\mathbb F_r^\times\). Thus, the two \(J_A\)-eigenspaces give rational-valued extensions \(\widehat\beta_\pm\). The field operators satisfy \(B_B^f=1\) and \(B_A^{2f}=1\), so \(B_A\otimes B_B\) gives the extension on \(\langle F_r\rangle\) of order \(2f\). A nonsquare diagonal on \(A\) exchanges the \(J_A\)-eigenspaces.

For \(\nu\in\{1,\mathrm{St}\}\), \citeby[Proposition~7.41]{FeitMS} pairs each \(\beta_\pm\) with one \(\chi_{\nu,\pm}\) of Harish--Chandra multiplicity \(1\). The labels \(1,\mathrm{St}\) have distinct degrees \(1,q\), so they are fixed by \(F_r,\sigma\) and \(d\). By \citeby[Lemma~3.12]{FeitMS}, induction from \(\widehat\beta_\pm\) gives the \(\sigma\)-fixed field extension \(\widehat\chi_{\nu,\pm}\). \(d\) exchanges \(\chi_{\nu,+},\chi_{\nu,-}\). Consequently, \([X^*:\Cen_{X^*}(s)]\), \(q\) and \(2\) are prime to \(p\), and the Jordan formula \citeby[Proposition~11.5.6]{ExcDM} gives \(p\nmid\chi_{\nu,\pm}(1)\).

\hypertarget{work-D482}{}On \(T_S\), set \(\widetilde s=(-1,i,i,1)\) with the distinguished plane at coordinate \(4\). Then, we set \(\theta(z)=\eta_{q-t}(z_1)\xi(z_2z_3)\), where \(\operatorname{ord}(\xi)=4\) and \(\xi^2=\eta_{q-t}\). Since \(4\mid q-t\), \(\theta(-I)=1\). In the complement \(W(B_3)\), the stabilizer of \(\theta\) is \(\langle a,v\rangle\cong C_2^2\), where \(a=(23)\) and \(v\) inverts planes \(1,4\). Thus, we obtain four extensions \(\theta_{\varepsilon,\delta}\) with values \(\varepsilon,\delta\) on \(a,v\), and their inductions have degree \(12\) by \citeby[Theorem~6.11]{IsaacsCT}. The element \(j\) inverting planes \(2,3\) centralizes \(\langle a,v\rangle\) and takes \(\theta\) to \(\theta^{-1}\).

Let \(P_0=f_t\), as in \textup{Lemma~\ref{spind:minus-four-local-field}}. Put \(h=0\) if \(r\equiv1\bmod4\) and \(h=1\) otherwise. Thus, \(\theta^{P_0}=\theta^{j^h}\), so the inertia group in \(M_S\rtimes\langle P_0\rangle\) is generated by \(T_S\rtimes\langle a,v\rangle\) and \(j^hP_0\). The latter fixes \(a,v\), has \(2f\)-th power \(1\) and has order \(2f\) modulo \(M_S\). Then, give \(j^hP_0\) value \(1\) in the extension of \(\theta_{\varepsilon,\delta}\). For Galois inversion of \(i\), the element \(j\) acts by \(\theta^\sigma\mapsto \theta\) and fixes all three generators \(a,v,j^hP_0\). Thus, \(\widehat\rho_{\varepsilon,\delta}^\sigma=\widehat\rho_{\varepsilon,\delta}\) for either image of \(i\). A common nonsquare multiplier \(m\) acts on \(v\) by the sign \(\eta_q^{\rm fld}(m)=-1\) on the marked plane \(1\), as in \textup{Proposition~\ref{spind:minus-four-singleton-all}}. Its matrices on \(V_2,V_3\) are identical, so it centralizes \(a\). Consequently, \(\varepsilon\) matches \(1,\mathrm{St}\), and \(d\) matches \(\delta=\pm1\) with \(\chi_{\nu,+},\chi_{\nu,-}\). By \textup{Proposition~\ref{spind:minus-four-singleton-all}}, the extensions \(\widehat\chi_{\nu,\pm},\widehat\rho_{\varepsilon,\delta}\) give \(\succeq_c\) via the maps to \(\Aut(S)\).
\end{proof}


\subsectionanchor{spind:minus-four-natural}
By \textup{Proposition~\ref{spind:minus-four-connected}}, the remaining classes \([s]\) have both eigenvalues \(1,-1\) and \(p\ge5\). Let \(m\) count the planes with eigenvalues in \(\{1,-1\}\). The case \(m=4\) has only the sign eigenvalues \(\pm1\). Exclude those classes and \([s_{\rm q}]\) of \textup{Proposition~\ref{spind:minus-four-quartic-all}}. Thus, we find \(m\in\{2,3\}\). Since only plane \(4\) has type \(-t\), some sign plane has type \(t\). On that plane, \(x=\pm1\) satisfies \(F(x)=x\), so the common sign is \(+1\).

\begin{lemma}[The natural Levi]
\label{spind:minus-four-natural-levi}\leavevmode\hypertarget{work-D484}{}
With \(G_0=\mathrm{SO}_8^-(q)\), we put \(T_0=\mathbf T_0^F\) and \(M_0=\N_{\mathbf G_0}(\mathbf T_0)^F\). The series \(\mathcal E(X,s)\) and the local orbit \(M\theta_s\) factor through \(S\). Their lifts to \(G_0,M_0\) are unique with scalar \(1\) at \(-I\). The proper \(F\)-stable Levi \(\mathbf L\) has \(L=\mathrm{SO}(Y)^F\times\prod_i L_i\), with \(\dim Y=2m\) and \(L_i\) linear or unitary for a pair \(\{x_i,x_i^{-1}\}\). \(\Cen_{\mathbf G_0^*}(s_0)\le\mathbf L^*\) for the lift \(s_0\), and \((M_0)_{\theta_0}\le N=\N_{\mathbf L}(\mathbf T_0)^F\) for the lifted weight \(\theta_0\).
\end{lemma}
\begin{proof}
A rational lift of \(s\) to \(T_0^*\) corresponds to a character \(\vartheta\) of \(T_0\) with \(\theta_s=\vartheta\circ\pi\). Thus, \(\theta_s(z_0)=1\), and \(z_0\) acts trivially on \(\mathcal E(X,s)\) by \citeby[\S11.3]{ExcDM}. Since \(\nu(-I)=-1\) for the spinor norm, \(G_0=\Omega_8^-(q)\times\langle-I\rangle\). \(\langle-I\rangle\) is a direct factor of \(T_0,M_0\). The two lifts of \(\theta_s\) differ by \(\nu|_{T_0}\). Hence, only \(\theta_0\) has \(\theta_0(-I)=1\), selecting \(s_0\) from the lifts \(\{\widetilde s,-\widetilde s\}\). Field, graph and similitude maps fix \(-I\), and Galois fixes \(1\). Thus, a map \(b\) carries \(\theta_0\) to the lift of \(\theta_s^b\) with scalar \(1\). By \citeby[Proposition~11.3.10]{ExcDM}, \(R_T^X(\theta_s)=(R_{T_0}^{G_0}(\theta_0))\circ\pi\). Thus, \(\mathcal E(G_0,s_0)\) gives the unique lifts of \(\mathcal E(X,s)\) trivial on \(-I\). Also, the weight orbit \(M_0\theta_0\) gives the lifts on \(M_0\) by \citeby[Theorem~6.11]{IsaacsCT}.

Given any nonsign pair \(\{x,x^{-1}\}\), let \(E_x,E_{x^{-1}}\) be the dual eigenspaces. On \(E_x\), we choose distinct positive cocharacter weights \(a_x\). Then, the weights on \(E_{x^{-1}}\) and \(Y=E_1\oplus E_{-1}\) are \(-a_x,0\), respectively. Write \(\lambda\) for this cocharacter. If \(x\) occurs on planes of both types \(t,-t\), then \(x^{q-t}=x^{q+t}=1\) implies \(x^2=1\). Thus, for each nonsign pair \(\{x,x^{-1}\}\), Frobenius fixes or swaps \(E_x,E_{x^{-1}}\). Consequently, \(\mathbf L^*=\Cen_{\mathbf G_0^*}(\lambda(\mathbb G_m))\) is \(F\)-stable, and \(L_i\) is linear or unitary as \(F\) fixes or exchanges \(E_x,E_{x^{-1}}\). Given an element of \(\Cen_{\mathbf G_0^*}(s_0)\), the determinants on \(E_x,E_{x^{-1}}\) are reciprocal, so the determinant on \(Y\) is \(1\). Hence, \(\Cen_{\mathbf G_0^*}(s_0)\le\mathbf L^*\), also for disconnected \(\Cen_{\mathbf G_0^*}(s_0)\). The Weyl image of \((M_0)_{\theta_0}\) fixes \(s_0\). Thus, \((M_0)_{\theta_0}\) fixes each \(E_x\) setwise and lies in \(N\).

An ordinary restorer \(b\) of field degree \(0\) fixes \(s_0\), also when \(b\) includes the graph \(\gamma\). Thus, \(b\) gives \(b(E_x)=E_x\) for every \(x\), fixes \(\lambda\) and normalizes the radical \(\mathbf U_\lambda\). In a mixed return to \(\theta_0\), the coefficient exponent is prime to \(|s_0|\). Consequently, the nonsign pairs \(\{x,x^{-1}\}\) may be permuted, and \(Y\) remains stable. Given \(s_i\in\Z(L_i^*)\), the linear character \(\lambda_{s_i}\) of \citeby[Proposition~11.4.8]{ExcDM} twists the unipotent comparison on \(L_i,\N_{L_i}(T_0\cap L_i)\). Finally, if the \(m\) planes in \(Y\) have signs \(t_1,\ldots,t_m\), then the sign of \(Y\) is \(\prod_j t_j\).
\end{proof}

\begin{proposition}[Characters on the four-space]
\label{spind:minus-four-natural-four}\leavevmode\hypertarget{work-D485}{}
With \(m=2\), we put \(H=\mathrm{SO}(Y)^F\) and \(N_H=\N_H(T_0\cap H)\). The two characters \(\chi\) over the character label on \(H\) and their partners \(\rho\) on \(N_H\) satisfy \(\succeq_c\) for the induced actions on \(Y\). The degrees \((\chi(1),\rho(1))\) are \(((q^2+1)/2,1)\) for \(Y^-\) and \(((q+t)^2/2,2)\) for \(Y^+\). The scalar at \(-I_Y\) on both models is \(\eta_{q-t_i}(-1)\) for the marked plane of type \(t_i\).
\end{proposition}
\begin{proof}
If \(Y\) has type \(-\), its planes have signs \(t,-t\). The spinor norm gives \(H=\Omega_4^-(q)\times\langle-I_Y\rangle\). In type \(D_2\) \citebyparen[\S4.3]{ExcDM}, \(F\) swaps the absolute factors \(A_1,A_1\), and \(F^2\) is trivial on the Weyl group \(W(D_2)\) for this torus. Thus, \(\operatorname{Spin}_4^-(q)=\mathrm{SL}_2(q^2)\), with inverse-image torus of order \(q^2-1\). The maps from \(\mathbb F_{q^2}^\times\) to the planes are \(z\mapsto z^{q+1}\) and \(z\mapsto z^{1-q}\), up to inversion in the targets \(C_{q-1},C_{q+1}\). Thus, the lifted weight is \(\eta_{q^2-1}\), of value \(1\) at \(-1\). By \citeby[Theorem~4.1 and its proof]{Tapp}, the two Weil characters \(\chi_\pm\) on \(\mathrm{SL}_2(q^2)\) pair with the extensions \(\rho_\pm\) of \(\eta_{q^2-1}\) to \(\N_{\mathrm{SL}_2(q^2)}(C_{q^2-1})\). Both pairs have scalar \(1\) on the kernel \(\langle-I\rangle\) of the map \(\pi_Y:\mathrm{SL}_2(q^2)\to\Omega_4^-(q)\). \(C_{q^2-1}\) is the full inverse image under \(\pi_Y\) of the torus in \(\Omega_4^-(q)\), so \(\pi_Y\) maps \(\N_{\mathrm{SL}_2(q^2)}(C_{q^2-1})\) onto \(N_H\cap\Omega_4^-(q)\).
On \(\langle-I_Y\rangle\), both models have scalar \(\eta_{q-t_i}(-1)\). An induced automorphism \(b\) fixes \(-I_Y\) and gives \(b([H,H])=[H,H]=\Omega_4^-(q)\). Hence, \(b\) fixes each direct factor of \(H\) setwise. Tensor the comparison for \(\Omega_4^-(q)\) with the common linear character \(\omega\) of \(\langle-I_Y\rangle\). Since \(b\) fixes \(\omega\) and \(\omega^\sigma=\omega\), the tensor has the original functions \(\mu_{(b,\sigma)}\) and scalar \(\omega(-I_Y)\).

\hypertarget{work-D486}{}If \(Y\) has type \(+\), each plane has sign \(t\). With \(R=\mathrm{SL}_2(q)^2\), we write \(K=\Omega_4^+(q)=R/\langle(-I,-I)\rangle\). The roots \(e_1-e_2,e_1+e_2\) give rank-one tori \(T_1,T_2\) of order \(q-t\). Thus, for \(m(z_1,z_2)=z_1z_2\) or \(z_1/z_2\), we have \(\theta_H\circ m=\eta_{q-t}\boxtimes\eta_{q-t}\). On each \(\mathrm{SL}_2(q)\), the Weil characters \(\chi_\pm\) of degree \((q+t)/2\) match the extensions \(\rho_\pm\) by \citeby[Theorems~4.1, 4.2 and proof of Theorem~4.4]{Tapp}, including \(q=9,p=5\). The scalars at \(-I\) match for both signs \(\pm\). All four pairs are trivial on \(\langle(-I,-I)\rangle\) and give pairs on \(K,N_K=K\cap N_H\).

On \(Y=\mathrm M_2(\mathbb F_q)\), the simultaneous conjugation \(y\mapsto d_0 y d_0^{-1}\) for nonsquare \(\det(d_0)\) represents the other coset of \(H/K\). Choose the projective actions of \(d_0\) in the adjoint tori of \(T_1,T_2\) in \(R\), so the coset has a representative \(d\in N_H\). Thus, \(d\) exchanges the signs of \(\chi_\pm\) and \(\rho_\pm\) in both positions \(1,2\). Given a product pair \((\alpha,\delta)\) on \(K,N_K\), the \(d\)-orbits have order \(2\). Hence, by \citeby[Theorem~6.11]{IsaacsCT}, the inductions \(\chi=\operatorname{Ind}_K^H\alpha\) and \(\rho=\operatorname{Ind}_{N_K}^{N_H}\delta\) are irreducible. Each has scalar \(t\eta_q^{\rm fld}(-1)=\eta_{q-t}(-1)\) at \(-I_Y\). By \citeby[Proposition~11.3.10 and \S12.5]{ExcDM}, the torus induction \(R_{\mathbf T_H}^{\mathbf H}(\theta_H)\) on restriction to \(R\) is, up to sign, \(\sum_{\varepsilon,\varepsilon'}\chi_\varepsilon\boxtimes\chi_{\varepsilon'}\). Thus, the two induced \(\chi\) give the series for \(\theta_H\). On \(N_H\), the weight \(\theta_H\) has orbit length \(2\) and stabilizer quotient of order \(2\). Consequently, the two induced \(\rho\) exhaust the orbit of \(\theta_H\).

\hypertarget{work-D487}{}The models for \((\alpha,\delta)\) are tensors by \citeby[Theorem~3.2 and Lemmas~2.5--2.7]{NSV}, as for \(R\) in \textup{Proposition~\ref{spind:four-negative-residual-orthogonal}}. Then, in each \(R_j\), transport the \(+\) models by the nonsquare diagonal \(d_j\) to the \(-\) models. On tensor spaces \(V_1\otimes V_2,W_1\otimes W_2\), a swap acts by \(v_1\otimes v_2\mapsto v_2\otimes v_1\) and by \(w_1\otimes w_2\mapsto w_2\otimes w_1\), with the rank-one operators \(P_j(b),P'_j(b)\) at the signs \(\varepsilon,\varepsilon'\). Thus, the swap can have \(\varepsilon\ne\varepsilon'\). For \((b,\sigma)\) in the mixed stabilizer, the tensor isomorphism \(C_1\otimes C_2\) intertwines the two actions of \((12)\). The kernel \(\langle(-I,-I)\rangle\) acts trivially on \(\alpha,\delta\).

Let \(B\) be the local ordinary stabilizer of \(\rho\) over \(N_H\), and \(B_0=B_\delta\). Then, \(B\) permutes \(\delta,\delta^d\), and correction by \(d\) restores \(\delta\) and \(\alpha\) together. Thus, \(B=N_HB_0\) and \(B_0\cap N_H=N_K\), giving \(O=B/N_H\cong B_0/N_K\). In the global overgroup put \(A_0=KB_0\), so \(A_0/K\cong O\). On \(A_0\times_O B_0\), the operator at \((kb,b)\) with \(k\in K\) is \((\mathcal P_\alpha(k)\otimes 1)W(b)\), with \(\mathcal P_\alpha(k)\) the ordinary matrix and \(W(b)\) the matched tensor operator. Since \((-I,-I)\) acts trivially on \(\alpha\), the matrix \(\mathcal P_\alpha(k)\) is independent of the lift to \(R\). At \(b\in N_K\) the inner relation at \(b\) gives the ordinary matrices on \(\alpha,\delta\). By \textup{Proposition~\ref{spind:four-negative-residual-orthogonal}}, the models on \(A_0,B_0\) induce models of \(\chi,\rho\) on the common cover \(\widetilde O\). Thus, \(\mu\) is also the mixed function on \(O\). At a centralizer element \(z\), on each summand indexed by \(N_H/N_K\) the two scalars at \(z\) coincide. Consequently, \(\chi,\rho\) satisfy \(\succeq_c\) for the induced actions on \(Y\).
\end{proof}


\subsectionanchor{spind:minus-four-exterior}

\begin{lemma}[The six-dimensional quotient]
\label{spind:minus-four-six-quotient}\leavevmode\hypertarget{work-D488}{}
For \(m=3\) in {\rm Lemma~\ref{spind:minus-four-natural-levi}}, we write \(H=\mathrm{SO}_6^\epsilon(q)\) for the form of sign \(\epsilon\) and \(N_H=\N_H(T_0\cap H)\). The dual class for \(H\) determines the scalar at \(-I_Y\).
Take \((G,C)=(\mathrm{GL}_4(q),\mathbb F_q^\times)\) for \(\epsilon=+\) and \((\mathrm{GU}_4(q),\mu_{q+1})\) for \(\epsilon=-\). On \(E=G\times C\), we put \(u(g,z)=\det(g)/z^2\), \(K=\ker u\) and \(Z_1=\{(cI,c^2):c\in C\}\). Then, \(H=K/Z_1\), with \(-I_Y\) represented by \((I,-1)\). For the parent torus \(\mathbf T_G\), we put \(N_G=\N_{\mathbf G}(\mathbf T_G)^F\). Thus, we find \(N_H=(K\cap(N_G\times C))/Z_1\). The plane signs \(t,t,t\) and \(t,t,-t\) give parent cycle types \(1^4,2^2\), respectively.
\end{lemma}
\begin{proof}
Put \(\varphi(g,z)=z^{-1}\bigwedge^2g\) [Taylor, \emph{Geometry of the Classical Groups}, \((12.19)\)] on the algebraic kernel \(\mathbf K\). Thus, \(\varphi\) maps onto \(\mathrm{SO}(\bigwedge^2\overline{\mathbb F}_r^4)\), with connected kernel \(\mathbf Z_1=\{(cI,c^2)\}\). If \(\epsilon=-\), the Frobenius on \(\mathbf K\) is \((g,z)\mapsto((g^{(q)})^{-T},z^{-q})\). By Taylor, Lemma~\(12.27\), the map corresponds under \(\varphi\) to the diagram twist of \(F_q\) on \(D_3\). Therefore, Lang--Steinberg \citeby[\S4.2]{ExcDM} for \(\mathbf Z_1\) gives \(H=K/Z_1\), and \(\varphi(I,-1)=-I_Y\). \(k\in K\) normalizes \(\mathbf T_K=\varphi^{-1}(\mathbf T_0\cap\mathbf H)\) exactly when \(\varphi(k)\) normalizes \(\mathbf T_0\cap\mathbf H\). Thus, \(\N_K(\mathbf T_K)=K\cap(N_G\times C)\) gives \(N_H\) after quotienting by \(Z_1\). On \(T_G\), \(\det:T_G\to C\) is onto since each cycle torus \(T_j\) maps by its norm to \(C\). Thus, \(u\) induces \(E/K\cong C\) and \((N_G\times C)/(K\cap(N_G\times C))\cong C\).

For plane signs \(t,t,t\), we have \(\epsilon=t\), \(d'=\operatorname{ord}_p(\epsilon q)=1\) and normalized Frobenius eigenvalues \(1,1,1\). In contrast, for signs \(t,t,-t\), we have \(\epsilon=-t\), \(d'=2\) and eigenvalues \(-1,-1,1\) after dividing Frobenius by \(\epsilon q\). Thus, in \(\mathfrak S_4\), an involution \(w\) with this spectrum corresponds to \((12)(34)\). Thus, the cycle type in \(A_3\) is \(1^4\) or \(2^2\), on all \(4\) positions of \(T_G\).
\end{proof}

\begin{proposition}[Characters on the six-space]
\label{spind:minus-four-six-series}\leavevmode\hypertarget{work-D489}{}
The dual class for \(G\) has eigenvalues \(a,a,-a,-a\). If \(a,-a\) are rational, the series on \(H,N_H\) have five characters each. When \(F^*\) swaps \(a,-a\), the counts on \(H,N_H\) are both \(4\). Every degree is prime to \(p\), and the pairs have scalar \(\kappa(-1)\) at \(-I_Y\) for the torus extension \(\theta_G\boxtimes\kappa\).
\end{proposition}
\begin{proof}
Use \(H=K/Z_1\) and its torus normalizer from
Lemma~\ref{spind:minus-four-six-quotient}.
Lift the weight of \(H\) to \(\mathbf T_K^F\) and extend it to \(\theta_G\boxtimes\kappa\) on \(T_G\times C\). Two extensions differ by \(\delta\circ u\) for \(\delta\in\Irr(C)\). At complementary pairs \(\{i,j\},\{k,l\}\), the exterior-square weights are \(z_i z_j/z\) and \(z_k z_l/z\). They are inverse since \(\det(g)=z^2\). For the eigenvalues \(\varepsilon_i\in\{1,-1\}\) on the three planes \(Y_i\), two \(\varepsilon_i\) agree and \(\varepsilon_k\) differs. Thus, the roots of value \(1\) form \(A_1^2\). Thus, in \(A_3\), the four entries are \(a,a,b,b\). The projective point has order \(2\), so \(b/a=-1\). \(\kappa(-1)\) is the scalar at \(-I_Y\).

At \(d'=1\), both entries \(a,-a\) are rational. At \(d'=2\), if \(F^*\) fixes the entries \(a,-a\), each \(2\)-cycle is constant, one with \(a\) and one with \(-a\). Otherwise, each cycle contains \(a,-a\). Thus, \(C_2\wr\mathfrak S_2\) gives one rational \(W_G\)-orbit in \(T_G^*\) in each case. Its labels are \((\lambda,\mu)\), with \(\lambda,\mu\vdash2\) for the two rational entries, or \(\lambda\vdash2\) for the degree \(2\) orbit.
At \(d'=1\), the hook formula \citeby[\S13.8]{ExcCarter} gives \(p\nmid\chi_G(1)\) since \(p>4\). At \(d'=2\), put \(x=\epsilon q\). Then, \(x^2-1,x^4-1\) are the numerator factors with positive \(p\)-valuation. With rational entries each partition \(\lambda,\mu\vdash2\) has one even hook \(h\), while the degree \(2\) orbit gives two even exponents \(2h\). Thus, each even exponent \(k\) contributes \(v_p(x^2-1)\), since \(k\in\{2,4\}\) and \(p\ge5\). Hence, the numerator and denominator contribute \(2v_p(x^2-1)\) each. Also, the local Weyl groups \(\mathfrak S_4\) and \(C_2\wr\mathfrak S_2\) have \(p'\)-order.

The twist \(\delta\circ u\) acts by \(\delta\det\) on \(G\) and \(\delta^{-2}\) on \(C\). Thus, any self-twist has \(\delta^2=1\). For rational entries \(a,-a\), the quadratic twist acts by \((\lambda,\mu)\mapsto (\mu,\lambda)\). By \citeby[Corollaries~6.17 and~11.22]{IsaacsCT}, a parent \((\lambda,\lambda)\) gives two constituents, and \(\{(\lambda,\mu),(\mu,\lambda)\}\) with \(\lambda\ne\mu\) gives one. For the degree \(2\) orbit, the quadratic twist fixes both \(\lambda\vdash2\), so each gives two constituents on \(K\). The local determinant twist also gives \((\lambda,\mu)\mapsto (\mu,\lambda)\) or fixes \(\lambda\), respectively. Hence, the counts on \(H,N_H\) are \(5,4\), with all degrees prime to \(p\).

The dual map of \(\mathbf K\hookrightarrow\mathbf E\) has connected central kernel \(\mathbf C^*\). By \citeby[Lemma~4.2.13(i)]{ExcDM}, the lifts of \([s_H]\) form one \((\mathbf C^*)^F\)-orbit of rational classes, with \(s_H\) the dual element for \(K\). By \citeby[Proposition~11.3.10]{ExcDM}, the restrictions from \(\mathcal E(E,\widetilde s_H)\) exhaust \(\mathcal E(K,s_H)\), up to the twists \(\delta\circ u\). At \((cI,c^2)\) each parent has scalar \(\omega(c)\kappa(c^2)=1\), since the weight comes from \(H\) and \(\omega\) is the scalar character on \(G\). Thus, each restriction descends through \(Z_1\). Locally, \(\mathbf T_K\) and its image in \(\mathbf H\) have equal Weyl groups by \(\varphi\). Given \(N_H\theta_H\), twist the parent by \(\delta\circ u\) to give weight \(\theta_G\boxtimes\kappa\) on \(T_G\times C\). Consequently, the scalar at \(-I_Y\) is \(\kappa(-1)\), fixed by \(\delta^{-2}\).
\end{proof}

\begin{proposition}[Comparison on the six-space]
\label{spind:minus-four-six-transfer}\leavevmode\hypertarget{work-D490}{}
For the induced actions on \(H,N_H\), the pairs \((\beta,\nu)\) of {\rm Proposition~\ref{spind:minus-four-six-series}} satisfy \(\succeq_c\) with scalar \(\kappa(-1)\) at \(-I_Y\).
\end{proposition}
\begin{proof}
By \citeby[Theorem~2.5.1]{GLS3}, write an action in type \(A_3\) as \(\operatorname{Int}(\bar n)\gamma^e F_r^h\), with \(\bar n\) in the adjoint group. Thus, on \(G\), we choose \(\gamma(g)=g^{-T}\) in standard coordinates. On \(C\) the power is \(k=(-1)^er^h\). Thus, \(u\) changes by the \(k\)-th power and \(\mathbf Z_1\) is stable. The duality identity for \(\varphi\) gives the induced action on \(H=K/Z_1\). Choose \(\gamma^e F_r^h\) in the coordinates of \(T_G\). Then, the adjoint correction \(\bar n\) lifts to \(n\in N_G\) by Lang--Steinberg in \(\Z(\mathbf G)\). Changing \(n\) to \(cn\) contributes \(\omega(c)\) on both parent models.

In \(\Out(H')\) for the simple quotient \(H'\) of \([H,H]\), the class of \(\gamma^e F_r^h\) determines \(e,h\) up to the unitary relation \(F_q=\gamma\). That relation holds on \(G\) and \(C\). Thus, a lift acting as \(1\) on \(H\) has \(\gamma^e F_r^h=1\) in the parent action and \(n\) scalar. The lift then acts as \(1\) on \(E\). The coordinate change to \(T_G\) conjugates each lift \(u_0\) and its powers \(u_0^j\). In particular, \((g,z)\in K\cap(N_G\times C)\) induces \(\operatorname{Int}(g)\) on \(E\).

If \(G=\mathrm{GL}_4(q)\), take \textup{Proposition~\ref{lin:odd-d-parity}} at \(d'=1\), and the cochain of \textup{Proposition~\ref{lin:even-period-cochain}} at \(d'=2\). If \(G=\mathrm{GU}_4(q)\), we choose the models \(P_i\) from \textup{Lemma~\ref{uni:common-operators}}, with normalization at \(a_u^{2f}\). Thus, the factors for \(P_1,P_2\) satisfy \(\alpha_1=\alpha_2\) at returns with a determinant twist \(\delta\). If \(u_0\) is a field lift and \(g\in N_G\), \((g u_0)^m=(\prod_{j=0}^{m-1}u_0^jgu_0^{-j})u_0^m\). Both determinant corrections evaluate at \((g u_0)^m u_0^{-m}\) as in \textup{Section~\ref{spind:levi-parent-tensors}}.

Tensor the models \(P_i\) with \(\kappa\). Then, at a return \((b,\sigma)\), choose the correction \(\delta\circ u\). On \(G\times1\), the covariance of \(P_i\) has the determinant correction \(\delta\) on the inner matrix \(g\). On \(1\times C\), the covariance of \(\kappa\) is the comparison with \(\kappa\delta^{-2}\), common to \(i=1,2\). Thus, at \(u(e_1)=u(e_2)\) the two twists cancel, and \(\alpha_1/\alpha_2=1\).
By \textup{Proposition~\ref{spind:four-negative-shear}}, we choose \(V_1\otimes V_2^\vee\) when the self-twist group is \(1\). Otherwise, for the nontrivial quadratic \(\delta\) take \(J_i\) normalized by a common scalar to \(J_i^2=1\). Each \(V_i^\pm=\ker(J_i\mp1)\) affords one constituent, and an element \(g_0\) with \(\delta(u(g_0))=-1\) swaps \(V_i^+,V_i^-\). Thus, for each sign take \(V_1^\pm\otimes(V_2^\pm)^\vee\) in \(\ker(J_1\otimes J_2^\vee-1)\). At a return \((b,\sigma)\), the operators \(J_1,J_2\) change by a common scalar \(c_{b,\sigma}\). Thus, the summands have signs \((+,+)\) or \((-,-)\).

Given a selected pair \((\beta,\nu)\), we write \(D_b\) for the paired operator at \(\delta\circ u\). Another correction \(\delta'\) differs by a self-twist \(\delta'/\delta\), trivial on \(V_\beta\otimes V_\nu^\vee\). Hence, \(D_bD_c=D_{bc}\) on this space. At \((xb,b)\), with \(x\in H\), the fibre product matrix is \((\mathcal P_\beta(x)\otimes1)D_b\), where \(\mathcal P_\beta(x)\) is the ordinary matrix for \(x\). At an inner endpoint \((g,z)\), the two factors \(\kappa(z)\) cancel in \(D_b\), and \(Z_1\) acts trivially. Therefore, the restriction is \(\beta\boxtimes\nu^\vee\) on \(H\times N_H\). For \(b\) acting as \(1\) on \(H\), the lift and correction are both \(1\). For \((b,\sigma)\) in the mixed stabilizer, the paired operator \(D_{b,\sigma}\) intertwines the extension with its \((b,\sigma)\)-translate. Consequently, the fibre product gives \(\succeq_c\) with scalar \(\kappa(-1)\) on each side at \(-I_Y\).
\end{proof}

\begin{theorem}[Odd minus rank four]
\label{spind:minus-four-odd-family}\leavevmode\hypertarget{work-D491}{}
Let \(q\) be an odd prime power, \(S=\mathrm P\Omega_8^-(q)\), and \(p\mid |S|\). Then, the universal cover \(X\) satisfies \(\imn(S,p)\). At odd \(p\) with \(d=1,2\), take \(M=\N_X(Q)\) from {\rm Lemma~\ref{spind:minus-four-orbits}}. Instead, at \(d=3,4,6,8\), take \(M=\N_X(P)\).
\end{theorem}
\begin{proof}
For the non-quasi-isolated \([s]\) with both eigenvalues \(1,-1\), set \(L=\mathrm{SO}(Y)^F\times\prod_i L_i\) from \textup{Lemma~\ref{spind:minus-four-natural-levi}}. Then, on \(\mathrm{SO}(Y)^F\), the comparison is \textup{Proposition~\ref{spind:minus-four-natural-four}} for \(\dim Y=4\) and \textup{Proposition~\ref{spind:minus-four-six-transfer}} for \(\dim Y=6\). \(L_i\) is a torus, \(\mathrm{GL}_j(q)\) or \(\mathrm{GU}_j(q)\) with \(j\le2\). On \(L_i\), apply \citeby[Theorem~D]{RSST} on \(\mathcal E(L_i,1)\) with the twist \(\lambda_{s_i}\) of \textup{Lemma~\ref{spind:minus-four-natural-levi}}. At \((b,\sigma)\), the permutation \(\tau\) of the \(L_i\) acts on \(V\) by \citeby[proofs of Theorems~2.7 and~3.2]{NSV}, with the comparison above on \(Y\). \(V^{(b,\sigma)}\cong V\). On each side the scalar at \(-I\) is \(\theta_0(-I)=1\).

With \(I=(M_0)_{\theta_0}\), write \(N=\N_L(T_0)\). Then, \(I=N_{\theta_0}\) by \textup{Lemma~\ref{spind:minus-four-natural-levi}}. Let \(\beta\in\mathcal E(L,s_0)\) be paired with \(\nu\in\Irr(N)\). By \citeby[Theorem~6.11]{IsaacsCT}, the \(\theta_0\)-space of \(\nu\) affords \(\rho\in\Irr(I\mid\theta_0)\). Thus, \(\nu=\operatorname{Ind}_I^N\rho\) and \(\phi=\operatorname{Ind}_I^{M_0}\rho\). By \citeby[Theorem~11.4.3]{ExcDM}, signed induction \(\chi=\pm R_{\mathbf L}^{\mathbf G_0}(\beta)\) gives the bijection with \(\mathcal E(G_0,s_0)\), since \(\Cen_{\mathbf G_0^*}(s_0)\le\mathbf L^*\). The index \([G_0:L]\) is prime to \(p\) since \(T_0\) contains a Sylow \(p\)-subgroup for \(p\ge5\). \([M_0:I]\) divides \(48\). Hence, \(p\nmid\chi(1)\phi(1)\).

At a mixed return \((b,\sigma)\) to \((\chi,\phi)\), the weights of \(\phi\) lie in \(M_0\theta_0\), with scalar \(1\) at \(-I\). Choose \(m_0\in M_0\) so that \(\theta_0^{(m_0b,\sigma)}=\theta_0\). By \textup{Lemma~\ref{spind:minus-four-natural-levi}}, the corrected action \(m_0b\) gives \((m_0b)(\mathbf L)=\mathbf L\), since the coefficient exponent \(k\) satisfies \(\gcd(k,|s_0|)=1\). Thus, the reciprocal pairs \(\{x,x^{-1}\}\) are permuted. By signed induction on \(\mathcal E(L,s_0)\) and Clifford theory at \(\theta_0\) \(\beta^{(m_0b,\sigma)}=\beta\) and \(\rho^{(m_0b,\sigma)}=\rho\). Any other correction \(m'_0\) differs by \(m'_0m_0^{-1}\in I\), with ordinary matrices on \(\beta,\rho\).

In \textup{Proposition~\ref{spind:four-marked-transfer}}, we let \(B'\) be the local ordinary stabilizer of \(\theta_0\) and put \(H'=LB'\). Then, \(B'\cap M_0=I\), and \(H'/L\cong B'/I\cong A/G_0\) for the ambient stabilizer \(A\). Let \(e_{\theta_0^{-1}}\) project the \(\nu^\vee\)-factor of \(V\) onto the weight \(\theta_0^{-1}\). Then, \(e_{\theta_0^{-1}}\) satisfies \(e_{\theta_0^{-1}}\,B'=B'\,e_{\theta_0^{-1}}\) and is fixed by \((m_0b,\sigma)\). Thus, the module \(e_{\theta_0^{-1}}V\) gives the ordinary extension of \(\beta\boxtimes\rho^\vee\) with the paired diagonal scalars on \(\Cen_A(G_0)\).

By \textup{Lemma~\ref{spind:minus-four-natural-levi}}, each \(b\in H'_1\) of field degree \(0\) normalizes \(\mathbf U_\lambda\), also if its diagram part is \(\gamma\) for \(F=\gamma F_r^f\). If \(a\) generates \(H'/H'_1\) of order \(h>1\), its lift \(\varphi\) has \(\varphi^h=K_{a^h}F\) by the \hyperref[spind:actual-wrap]{field-lift relations}. At \(h=1\), set \(\varphi=F\). The diagram group is \(\langle\gamma\rangle\), with \(F_r^f=\gamma\) on \(G_0\), so \(K_b\) is unique at degree \(h\). Thus, for \(z\in\Cen_A(G_0)\), we have \(K_z=1\). By \textup{Proposition~\ref{spind:four-marked-transfer}}, the radical comparison on \(\mathcal E(L,s_0)\) and induction from \(I\) give \(\succeq_c\) at \(\chi,\phi\). Their scalar \(1\) at \(-I\) gives pairs on \(S\), so inflation gives \(\succeq_c\) on \(X,M\).

At \(d=1,2\), \textup{Lemma~\ref{spind:minus-four-orbits}} gives the admissible classes \([s]\ne[1]\). The argument for \(s_0\) gives the remaining pairs \((\chi,\phi)\) after \textup{Propositions~\ref{spind:minus-four-connected}, \ref{spind:minus-four-singleton-all}, \ref{spind:minus-four-mixed-local} and~\ref{spind:minus-four-quartic-all}}. At \(s=1\) the comparison on \(M\) is \citebyparen[Theorem~D]{RSST}. At \(p=3\), the sole admissible quasi-isolated \([s]\ne[1]\) is \(I(1,3)\) on plane \(4\). Thus, on each orbit of \(\Delta\times\HH\), transport the corresponding pairs. At \(d=3,4,6,8\), we apply \textup{Proposition~\ref{spind:minus-four-cyclic}}. At \(p=r\), apply \citeby[Theorem~1.3]{RuDef}. At \(p=2\), apply \citeby[Theorem~A(3)]{RSFtwo}.
\end{proof}


\subsection{Levi subgroups}

\subsectionanchor{spind:levi-fourth-power}

\begin{proposition}[Fourth powers in \(\mathbf L^*\)]
\label{spind:uniform-fourth-power}\leavevmode\hypertarget{work-D534}{}
Let \(\mathbf G\) be simply connected of type \(D_n\) with \(n\ge5\).
Keep \(F,q,p,s,\mathbf S\) from {\rm Section~\ref{spind:local-transfer}}.
In particular, \(\mathbf L^*=\Cen_{\mathbf G^*}(\mathbf Z_s)\) for
the torus \(\mathbf Z_s\) of {\rm \citeby[Proposition~7.3, Step~1]{FeitMS}}.
\(s^4\in\mathbf Z_s\). The lift of \(\mathbf L^*\) in \(\mathrm{SO}_{2n}\)
is \(\prod_i\mathrm{GL}(U_i)\times\mathrm{SO}(Y)\),
with \(\dim Y\) even. For the lift \(t\) of \(s\), \(t|_{U_i}=xI\) or \(t|_{U_i}=x\operatorname{diag}(I_b,-I_b)\).
Also, \(\operatorname{Spec}(t|_Y)\subseteq\{1,-1,i,-i\}\),
with \(i^2=-1\). If \(\operatorname{Spec}(t|_Y)\) lies in
\(\{1,-1\}\) or in \(\{i,-i\}\), we find \(s^2\in\Z(\mathbf L^*)\).
\end{proposition}
\begin{proof}
Let \(t\) lift \(s\) to \(\mathrm{SO}_{2n}\) and put
\(V_\xi=\ker(t-\xi I)\). By \citeby[Proposition~7.3, Step~1]{FeitMS},
the lift of \(\mathbf Z_s\) acts trivially on \(V_1\oplus V_{-1}\).
Put \(\mathbf A_0=\prod_{[\xi]}\mathbb G_m\), with
\([\xi]=\{\xi,\xi^{-1}\}\) for \(\xi\ne\pm1\).
The \([\xi]\)-coordinate of \(\mathbf A_0\) acts by \(a\) on \(V_\xi\)
and \(a^{-1}\) on \(V_{\xi^{-1}}\).
By \citeby[Proposition~7.3, Step~1]{FeitMS}, we obtain the lift
of \(\mathbf Z_s\) as \(\mathbf A_0\) or \((\mathbf A_0^j)^\circ\).
In the fixed torus case, \(jtj^{-1}=-t\), with \(j\)
above a component of \(\Cen_{\mathbf G^*}(s)\) or above the corrected graph action \(\gamma_s\).

Since \(t^4=1\) on \(V_1\oplus V_{-1}\), \(t^4\in\mathbf A_0\). In the fixed torus case, \(j\) acts by
\([\xi]\mapsto[-\xi]\). For the orbit \(\{[\xi],[-\xi]\}\)
of size \(2\), the fixed torus is \(\{(a,a):a\in\mathbb G_m\}\)
on \(V_\xi,V_{-\xi}\). Thus, \((\xi^4,(-\xi)^4)\) is fixed.
Only \([i]\) has orbit size \(1\), and \(j\) inverts the
\(\mathbb G_m\) on \([i]\). Since \(i^4=1\), \(t^4\in(\mathbf A_0^j)^\circ\).
Consequently, \(s^4\in\mathbf Z_s\) also when \(F^*(t)=-t\).
Let \(U_i\) have weight \(\omega_i\ne1\) for the lift of
\(\mathbf Z_s\). Then, \(U_i^\vee\) has weight \(\omega_i^{-1}\).
Thus, \(\mathrm{GL}(U_i)\) acts on \(U_i\) and dually on \(U_i^\vee\).
If \(U_i=V_\xi\), \(t|_{U_i}=\xi I\). Otherwise,
\(U_i=V_\xi\oplus V_{-\xi}\), with
\(\dim V_\xi=\dim V_{-\xi}=b\) by \(j\). Hence,
\(t|_{U_i}=\xi\operatorname{diag}(I_b,-I_b)\).
The zero-weight space is \(Y=V_1\oplus V_{-1}\), with
\(V_i\oplus V_{-i}\) adjoined when \(j\) inverts \([i]\).
If \(V_1,V_{-1},V_i\) are all nonzero in \(Y\), then
\(jV_1=V_{-1}\), giving type \(Q(a,c)\) with
\(2a=\dim V_1=\dim V_{-1}\) and \(c=\dim V_i\).
If \(Y=V_1\oplus V_{-1}\) and \(V_1,V_{-1}\ne0\), \(t|_Y\) has type \(I\). If \(Y=V_i\oplus V_{-i}\),
its rank \(\dim V_i\) may be odd. Thus, \(t^2\) is scalar
on each \(U_i\), and \(t^2|_Y\) is scalar unless \(Y\)
contains both a sign eigenspace and \(V_i\).
\end{proof}

Write \(s=s_2s_{\mathrm{odd}}\) for the \(2\)-part and odd part.
Since \(s_{\mathrm{odd}}\in\langle s^4\rangle\), \(s_{\mathrm{odd}}\in\mathbf Z_s^{F^*}\).
By \citeby[Proposition~11.4.8]{ExcDM}, \(s_{\mathrm{odd}}\)
gives a linear character \(\lambda\) of \(L\). Its character on \(J=\Cen_{\mathbf L}(\mathbf S)^F\) is
\(\lambda|_J\). Thus, for \(\lambda\) the torus formula of
\citeby[Proposition~11.4.8]{ExcDM} gives
\(\lambda^{-1}\mathcal E(L,s)=\mathcal E(L,s_2)\) and
\((\lambda|_J)^{-1}\mathcal E(J,s)=\mathcal E(J,s_2)\).
The normalizer \(I=\N_{\mathbf L}(\mathbf S)^F\) has the
corresponding twist \((\lambda|_I)^{-1}\). On the fibre
product for \(L,I\), the paired twists give \(\lambda^{-1}(x)\)
at the inner difference \(x\in L\). A joint return
\((a,\sigma)\) fixing the corrected \(s\) fixes \(s_{\mathrm{odd}}\)
and so the linear character \(\lambda\). Thus, the twists by \(\lambda^{-1}\) are equivariant for \((a,\sigma)\). Consequently, the comparison
on \(L,I\) may be made at \(s_2\), whose image in
\(\mathbf L^*/\Z(\mathbf L^*)\) has order dividing \(4\).
The signed inductions
\hyperref[spind:signed-arrows]{\(\mathcal R_{G,L},\mathcal R_{K,J}\)}
are over \(s\).

\begin{lemma}[A regular inclusion for toral \(Y\)]
\label{spind:uniform-toral-cover}\leavevmode\hypertarget{work-D535}{}
Suppose that \(\dim Y\in\{0,2\}\), and for \(\dim Y=2\) treat
\(\mathrm{SO}(Y)\) as the block \(\mathrm{GL}_1\).
For blocks \(U_i\), \(1\le i\le k\), put \(m_i=\dim U_i,\allowbreak\; D_0=\ker(\prod_i:\mu_2^k\to\mu_2),\allowbreak\; \mathbf Z'=\mathbb G_m^k/D_0\) and \(\mathbf A=\mathbb G_m^k\).
Then, \(\mathbf L\) has a regular inclusion in
\(\mathbf E=(\prod_i\mathrm{GL}(U_i))\times\mathbf Z'\) with
\(\mathbf L=\ker u\), for the map
\(u(g,[z])=(\det(g_i)/z_i^2)_i\in\mathbf A\).
\(u\) is equivariant for \(F\), permutations of
\(U_i\) and duality \(U_i\leftrightarrow U_i^\vee\). For \(I=\N_{\mathbf L}(\mathbf S)^F\) and
\(I_E=\N_{\mathbf E}(\mathbf S)^F\), it gives
\(E/L\cong\mathbf A^F\cong I_E/I\).
\end{lemma}
\begin{proof}
For the natural diagonal torus of \(\mathrm{SO}_{2n}\), the spin
cocharacter lattice is \(\{a\in\mathbb Z^n:\sum_j a_j\in2\mathbb Z\}\).
Thus, on each block \(U_i\), put
\(\mathbf B_i=\{(g_i,z_i):\det(g_i)=z_i^2\}\).
A block cocharacter \(a_i\) has exponent
\(\frac12\sum_j a_{ij}\) on \(z_i\). \(z_i^2,\prod_i z_i\) generate \(X(\mathbf Z')\).
Thus, the quotient by \(D_0\) admits \(a\) exactly when
\(\sum_{i,j}a_{ij}\) is even. Also, the block coroots \(e_j-e_l\) coincide.
By \citeby[\S1.3]{GeckMalle}, \(\mathbf L\cong(\prod_i\mathbf B_i)/D_0=\ker u\).
\(\mathbf L,\mathbf E\) both have derived group
\(\prod_i\mathrm{SL}(U_i)\), and \(\Z(\mathbf E)\) is connected.
Thus, \(\mathbf L\hookrightarrow\mathbf E\) is regular.

Permuting \(U_i\) permutes \(z_i\).
On a dual block, both \(z_i\) and \(\det(g_i)\) are inverted.
Thus, \(u\) is equivariant for signed permutations on \(\mathbf A\),
and \(D_0\) is invariant. A field map \(F_r^a\) raises
\(z_i,\det(g_i)\) to \(r^a\). Inner conjugation in
\(\mathrm{GL}(U_i)\) fixes \(z_i\) and \(\det(g_i)\).
Two lifts on \(\mathbf L\) of a natural action on
\(\mathrm{SO}_{2n}\) differ by a map \(\mathbf L\to\mu_2\).
Since \(\mathbf L\) is connected, its image is \(\{1\}\).
Consequently, an \(F\)-orbit of \(h\) blocks \(U_i\) with
orientation sign \(v\) gives \(\mathrm{GL}_{m_i}^v(q^h)\).
If \(v=-1\), this group is \(\mathrm{GU}_{m_i}(q^h)\), even
if \(F(U_i)\ne U_i\).
By Lang's theorem \citeby[\S4.2]{ExcDM} on \(\mathbf L\), \(u(E)=\mathbf A^F\). Take an \(F\)-stable maximal torus
\(\mathbf T_L\) of \(\Cen_{\mathbf L}(\mathbf S)\).
Then, \(\mathbf T_E=\mathbf T_L\Z(\mathbf E)^\circ\)
maps onto \(\mathbf A\) with kernel \(\mathbf T_L\).
Thus, \(u(\mathbf T_E^F)=\mathbf A^F\) by Lang's theorem
on \(\mathbf T_L\). Since \(\mathbf T_E^F\le I_E\), \(I_E/I\cong\mathbf A^F\).

Write \(\mathbf S_i\) for the projection of \(\mathbf S\) to the
\(i\)-th natural block. Every element of \(I_E\) normalizes
each \(\mathbf S_i\). Conversely, \(g_i\in\N_{\mathrm{GL}(U_i)}(\mathbf S_i)\)
normalizes the block centralizer of \(\mathbf S_i\).
Thus, the product of the \(g_i\) normalizes
\(\Cen_{\mathbf L}(\mathbf S)\) by its block root groups. \(\mathbf S\)
is the Sylow \(d\)-torus of \(\Z(\Cen_{\mathbf L}(\mathbf S))^\circ\).
Thus, \(I_E\) is the product of \(\mathbf Z'^F\) and
the block normalizers of \(\mathbf S_i\). If \(\mathbf C_i\) is a central \(d\)-torus on \(U_i\),
the normalizer and centralizer of \(\mathbf S_i\mathbf C_i\)
are those of \(\mathbf S_i\).
On an \(F\)-orbit of length \(h\), the period is \(d_h=\operatorname{ord}_p(q^h)\) and the signed
block length is \(e_h=\operatorname{ord}_p(vq^h)\).
\end{proof}

\begin{lemma}[Quadratic twists]
\label{spind:uniform-one-twist}\leavevmode\hypertarget{work-D536}{}
A character \(\Theta\in\Irr(E)\) or \(\Theta\in\Irr(I_E)\)
has quotient self-twists only in \(\{1,\eta\}\), where
\(\eta=\boxtimes_j\eta_j\) and \(\eta_j\) is quadratic on the
\(j\)-th factor of \(\mathbf A^F\). Thus, \(\Theta|_L\) or
\(\Theta|_I\) has \(h_0\in\{1,2\}\) constituents of degree
\(\Theta(1)/h_0\) and multiplicity \(1\). In particular, \(\Theta\) has \(p'\)-degree
if any constituent has \(p'\)-degree.
\end{lemma}
\begin{proof}
The isogeny \(\beta:\mathbf Z'\to\mathbf A\), \([z]\mapsto(z_i^2)_i\),
has kernel \(\mu_2^k/D_0\cong\mu_2\) via \((\delta_i)\mapsto\prod_i\delta_i\).
By Lang's theorem \citebyparen[Propositions~4.2.10 and~4.2.11]{ExcDM}, \(\mathbf A^F/\beta(\mathbf Z'^F)\cong H^1(F,\mu_2)=C_2\).
For an orbit of length \(h\) and sign \(v\), its rational
determinant coordinate is \(a\in\mu_{q^h-v}\).
A lift of \(a\) has first coordinate \(z\) with \(z^2=a\).
Transport by \(F^h\) gives the ratio \(z^{vq^h-1}\).
Thus, the connecting map on \(a\) is \(a^{(q^h-v)/2}\),
because \(z^{vq^h-1}\) has order dividing \(2\).
The product of the signs \(a^{(q^h-v)/2}\) gives \(\eta\). Since
\(\mathbf Z'^F\) acts by scalars in \(\Theta\), a self-twist
is trivial on \(\beta(\mathbf Z'^F)\).
Write \((H,N)=(E,L)\) or \((I_E,I)\).
By \citeby[Lemma~5.2]{IsaacsCT}, the squared norm
\(\langle\Theta|_N,\Theta|_N\rangle\) is
\(|\{\alpha\in\Irr(H/N):\Theta\alpha=\Theta\}|\).
\citeby{Clifford1937} gives that this norm is \(e^2h_0\)
for \(h_0\) constituents of multiplicity \(e\).
Thus, \(e=1\), \(h_0\in\{1,2\}\), and each constituent has
degree \(\Theta(1)/h_0\). Since \(p\nmid h_0\), its \(p\)-part
is \(\Theta(1)_p\).

By \citeby[Proposition~11.4.8]{ExcDM}, the twist by \(\eta_j\)
acts on block eigenvalues by \(x\mapsto-x\). Thus, a scalar
block has \(\Theta_j\eta_j\ne\Theta_j\).
On a balanced block, we let \(F_v\) be the signed Frobenius on
\(\{x,-x\}\). If \(F_v\) fixes each eigenvalue, then \(\eta\)
swaps the partition labels \(\lambda_+,\lambda_-\).
Thus, \(\Theta_j\eta_j=\Theta_j\) exactly when
\(\lambda_+=\lambda_-\). If \(F_v(x)=-x\), the single
partition on the orbit \(\{x,-x\}\) is fixed by \(\eta\).
Consequently, \(\Theta\eta=\Theta\) requires
\(\Theta_j\eta_j=\Theta_j\) on every rational block \(j\).
In particular, \(\mathrm{SO}(Y)\) treated as \(\mathrm{GL}_1\)
gives \(\Theta\eta\ne\Theta\) when \(\dim Y=2\).
\end{proof}

\subsectionanchor{spind:levi-parent-tensors}

\begin{lemma}[Series in the covering groups]
\label{spind:uniform-parent-domain}\leavevmode\hypertarget{work-D537}{}
Take \(\mathbf L\le\mathbf E\) from
{\rm Lemma~\ref{spind:uniform-toral-cover}} and put
\(\mathbf J=\Cen_{\mathbf L}(\mathbf S)\),
\(\mathbf J_E=\Cen_{\mathbf E}(\mathbf S)\).
On a rational block, we write \(A=\mathrm{GL}_m^v(Q)\) with
\(Q=q^h\), \(v=1\) for the linear group and \(v=-1\) for the
unitary group \(\mathrm{GU}_m(Q)\). Let \(\mathbf S_A\)
be the projection of \(\mathbf S\) to \(A\) and put
\(N_A=\N_A(\mathbf S_A)\).
Given \(s\in J^*\), one rational lift \(\widetilde s\) in
\(\mathbf J_E^*\) gives the series on \(E\) and the eligible
local orbit on \(I_E\). A change of \(\widetilde s\)
twists both series by \(\delta\in\Irr(E/L)\cong\Irr(I_E/I)\).
On a block \(A=\mathrm{GL}_m^v(Q)\) with
\(\operatorname{ord}_p(vQ)=1\), the two balanced eigenvalues
\(x,-x\) of an eligible block lie in \(\mu_{Q-v}\).
\end{lemma}
\begin{proof}
Let \(\pi:\mathbf E^*\to\mathbf L^*\) have central torus
kernel \(Z\). Then, \(\mathbf J_E^*=\pi^{-1}(\mathbf J^*)\),
and Lang's theorem \citeby[\S4.2]{ExcDM} gives surjections
\(E^*\to L^*\) and \(J_E^*\to J^*\).
If \(\pi(\widetilde s')=s^g\) with \(g\in J^*\), choose a
rational lift \(\widetilde g\in J_E^*\) of \(g\).
Thus, \(\widetilde s'{}^{\widetilde g^{-1}}=\widetilde s z\)
for \(z\in Z^{F^*}\), dual to \(\delta\in\Irr(E/L)\).
By \citeby[Proposition~11.3.10]{ExcDM}, the constituents of
\(\widetilde\chi|_L\) for \(\widetilde\chi\in\mathcal E(E,\widetilde s)\)
lie in \(\mathcal E(L,s)\). Similarly,
\(\mathcal E(J_E,\widetilde s)\) restricts to \(\mathcal E(J,s)\).
By \citeby[Proposition~11.4.8]{ExcDM}, multiplication by \(z\)
gives the twists by \(\delta\) on \(E\) and by \(\delta|_{J_E}\)
on \(J_E\).

For a parent \(\widetilde\nu\in\Irr(I_E)\) above the marked
orbit on \(I\), we choose a constituent \(\widetilde\gamma\)
on \(J_E\) above \(\mathcal E(J,s)\).
Thus, the twist by \(\delta\) puts \(\widetilde\gamma\) in
\(\mathcal E(J_E,\widetilde s)\). On \(A,N_A\), \(\widetilde s\)
determines the active labels \(x\) and residual cores \(\rho_x\).
Its eligible \(J_E^*\)-classes form one \(I_E^*\)-orbit
by \textup{Lemma~\ref{spind:orbit-inertia}}. In each \(A\),
the residual factor \(A_R\) has \(p'\)-order, and \(Q_A\)
is the toral base. Thus, \(\mathbf Z'^F\) adds \((\mathbf Z'^F)_p\) to the base
and has classes \(\{z\}\).

Now let \(m=2b\) and \(d_A=\operatorname{ord}_p(vQ)=1\).
Put \(a=v_p(Q-v)>0\). If the signed Frobenius \(F_v\)
exchanges \(x,-x\), their centralizer in \(A^*\) is
\(C=\mathrm{GL}_b(Q^2)\). By the order formulas and
\(v_p(Q^2-1)=a\), \(v_p(|A|)=2ba+v_p((2b)!)\) and \(v_p(|C|)=ba+v_p(b!)\).
Hence, \(p\mid[A^*:C]\), so \(\widetilde\chi(1)\) is
divisible by \(p\) by \citeby[\S11.5]{ExcDM}.
A parent \(\widetilde\chi\) of a \(p'\)-constituent
has \(p'\)-degree by \textup{Lemma~\ref{spind:uniform-one-twist}}.
Consequently, \(F_v\) fixes \(x,-x\) separately.
\end{proof}

\begin{proposition}[Restriction to \(L\) and \(I\)]
\label{spind:uniform-parent-descent}\leavevmode\hypertarget{work-D538}{}
For parents above \([s]_{J^*}\), we have that the comparisons on \(A,N_A\)
give pairs \((\beta,\nu)\) of \(p'\)-constituents on \(L,I\).
The tensor extension for \((\beta,\nu)\) in
{\rm Proposition~\ref{spind:relative-assembly}} exists
even when \(V|_L\) has \(2\) constituents.
\end{proposition}
\begin{proof}
Write \(Q=r^a\). Lemma~\ref{spind:uniform-toral-cover} identifies the active blocks with those of length \(d_A=\operatorname{ord}_p(vQ)\) in Section~\ref{sec:typeA}. Take its parent pair \((\rho,\tau)\) on \(A,N_A\), or the identity if \(p\nmid|A|\) or \(m=1\).
The core and ordered quotients recover every \(\lambda_x\), including \(|[x]|=2\). At \(d_A=1\), the Jordan index being a \(p\)-unit forces \(C_{A^*}(\widetilde s_A)\) to contain a conjugate of \((C_p)^m\); its weight spaces make \(\widetilde s_A\) diagonal, with eigenvalues in \(\mu_{Q-v}\). Thus \(N_A\) is the monomial parent normalizer, with the quotient sign of Section~\ref{sec:typeA}. For \(m=2\), the slots have lengths \(1,1\) at \(d_A=1\) and \(2\) at \(d_A=2\). In unitary type the degree cut is Proposition~\ref{uni:degree}.
For a colour of degree \(e\) and scalar character \(\omega_x\), an active slot has scalar \(\omega_x^{d_A/e}\), so the total exponent on either parent is
\(|\operatorname{core}(\lambda_x)|+(d_A/e)\sum_j|\lambda_x^{(j)}|=|\lambda_x|\).
The inverse labels are equivariant under field, diagram and coefficient actions. A determinant twist \(\delta\) multiplies \(x\) by the same dual scalar on both sides; hence the restoring twists agree.

For \(m=2\), put \(A_0=[A,A]\), \(Z_0=Z(A)\), and let \(D_2\) be the matrix overgroup generated by \(A\) and the standard field and graph maps. The torus bijections of \cite[Theorems~4.1--4.2]{Tapp} give the same \(A_0\)-orbits as these parent labels. At \(Q=9\), use \cite[Theorem~4.4]{Tapp} after the central quotient of order \(3\), as in \cite[Lemma~2.4]{NSV}.
Since \([A:A_0Z_0]=2\), \cite[Theorem~2.9]{NSV} and Lemma~\ref{exc:central-torus-lift} lift this to a comparison \(F_0\) on \(A,N_A\), preserving central characters and determinant translations by Lemma~\ref{red:triples-above-normal}.
Above a fixed \(A_0\)-orbit and central character, the parent fibre has at most two points, differing by the quadratic determinant character \(\eta_A\). Thus \(F_0(\rho)=\tau\eta_A^\epsilon\), and \(\epsilon\) on a two-point fibre is constant under marked actions, coefficients and determinant translations.
Extend \(\eta_A\) by \(1\) on the field and graph generators of \(D_2\). This rational extension is trivial on \(C_{D_2}(A_0)\): its generators are scalars and rank-one centralizing lifts \(h_0^{-1}\nu_0\), with \(\nu_0|_{A_0}=\operatorname{Int}(h_0)\), \(h_0\in A_0\). Twisting the local model by its \(\epsilon\)-th power gives the labelled partner \(\tau\), preserving factors, mixed functions and centralizer scalars. The common Clifford quotient labels retain the multiplication constants for determinant-restoring operations, hence the self-twist algebra and native field powers.

For \(m\ge3\), linear type has equal factors by Proposition~\ref{lin:odd-d-parity} for odd \(d_A\), and Proposition~\ref{lin:even-period-cochain} otherwise. The latter cochain satisfies \(c(\delta)=1\) on pure determinant self-twists.
The field lift \(u\) has \(u^a\in N_A\), with the actual matrices \(\rho(u^a),\tau(u^a)\), by Proposition~\ref{lin:genericfamilies}.
In unitary type, Lemma~\ref{uni:common-operators} gives equal factors and the matrices at \(u^{2a}\). For a Hermitian matrix \(H\),
\(g^{\mathsf T}HF_Q(g)=H\) gives \(g^{-\mathsf T}=HF_Q(g)H^{-1}\).
Here \(c(u^{2a})=1\), \(c(ju^{2a})=c(j)\). If \(c(\delta)\ne1\), pair the eigenspaces of the normalized self-twist operators.
For any correcting \(g\in N_A\), the identity
\((gu)^k=g\,{}^ug\cdots{}^{u^{k-1}}g\,u^k\)
retains the same determinant evaluation \(\delta(\det g_0)^{\pm1}\) on both models. Thus corrected field lifts have matching powers too.

Take product parents \(V,V'\) on \(E,I_E\) with common character \(\kappa\) on \(\mathbf Z'^F\). A twist \(\delta\circ u\), for \(\delta\in\Irr(\mathbf A^F)\), has factors \(\delta_i\circ\det\) and central-torus value \(\delta((z_i^{-2})_i)\), equal on both sides. Lemma~\ref{spind:uniform-parent-domain} gives the required domain above \([s]_{J^*}\).
The marked operations permute factors, exchange \(U_i,U_i^\vee\), and send \(z_i\) to \(z_j^{\pm r^a}\), by Lemma~\ref{spind:uniform-toral-cover}.
Lang's theorem \citebyparen[\S4.2]{ExcDM} lifts \(\bar g\in(\mathbf A_v/Z(\mathbf A_v))^{F_v}\) to \(g\in A\), and to \(N_A\) if it fixes \(\mathbf S_A\). Two lifts differ by \(zI\), which has the same scalar on \(\rho,\tau\). These scalar identities transfer the checked inner powers to \(V,V'\); \(F\) is the identity on \(E,L\).
Choose base pairs in each factor orbit and transports \(H_i\) along \(h_i:0\to i\). For \(b:i\to j\), use \(H_jD_*(h_j^{-1}bh_i)H_i^{-1}\), followed by the factor permutation. Intermediate \(H_i\)'s cancel, and the common factors cancel on the tensor with the dual model, also under coefficient transport.

The quotients \(E/L\cong I_E/I\) are finite abelian.
The parent labels have the same self-twist group, of order at most
\(2\) by Lemma~\ref{spind:uniform-one-twist}; the preceding operators
have equal factors on the full simultaneous stabilizer, including
all determinant-restoring characters. Lemma~\ref{lem:fiber-transport}
pairs the individual constituents and gives invariant ordinary
extensions of their tensors with the dual partners.
Restorations differing by a self twist act identically on its
balanced Hom space. A redundant lift from \(I_E\) acts trivially
after diagonal correction by the common inner-operator and
native-power identities above. A centralizing lift has the same
scalar on both parents, so its diagonal also acts trivially.
Thus the extensions descend to the actual marked fibre products
and give Proposition~\ref{spind:relative-assembly}.
The numbers and multiplicities of restriction constituents are
powers of \(2\), so their \(p\)-parts equal those of the parents.
\end{proof}

\begin{corollary}[Proper Levi with \(\dim Y\le2\)]
\label{spind:uniform-toral-series}\leavevmode\hypertarget{work-D539}{}
For \(\epsilon\in\{1,-1\}\) and \(n\ge5\), a proper-Levi series with
\(\dim Y\le2\) has the central mixed comparison at
\(\N_{\mathbf G}(\mathbf S)^F\) for each eligible odd
nondefining prime \(p\). In particular, this includes lifts
\(t\) with no eigenvalue in \(\{1,-1,i,-i\}\).
\end{corollary}
\begin{proof}
For \([s]_{J^*}\), \textup{Proposition~\ref{spind:uniform-parent-descent}}
gives the comparison on \(L,I\).
Both eigenspaces at \(\widetilde s\) lie over
\([s]_{L^*}\) and the local orbit of \([s]_{J^*}\)
by \textup{Lemma~\ref{spind:uniform-parent-domain}}.
The eligible \(K\)-series form one \(D\)-orbit by
\textup{Lemma~\ref{spind:orbit-inertia}}. Thus, corrections in
\(D,K\) return \(\mathbf L\) and both induction marks,
with stabilizer \(KV^\#\) from
Section~\ref{spind:local-transfer}. Then, the correction
in \(I\) fixes the chosen constituent \(\gamma\) on \(J\).
A corrected field-free return \(a\) fixes \(\mathbf Z_s\)
pointwise by \citeby[Proposition~7.3, Steps~1--2]{FeitMS}.
Thus, choose a cocharacter \(\mu\) of \(\Z(\mathbf L)^\circ\)
with \(\langle\alpha,\mu\rangle\ne0\) for roots \(\alpha\)
outside \(\mathbf L\). The radicals \(\mathbf U,\mathbf U\cap\mathbf K\)
defined by \(\mu\) are stable under \(a\).
Moreover, Section~\ref{spind:dual-transport} compares
\(\mathbf U,\mathbf U\cap\mathbf K\) under field returns.
Consequently, on \(G,D\) the comparison follows from
\textup{Proposition~\ref{spind:relative-assembly}}.
If \(t\) has no eigenvalue in \(\{1,-1,i,-i\}\), then \(Y=0\)
by \textup{Proposition~\ref{spind:uniform-fourth-power}}.
If \(V_1=V_{-1}=0\) and \(\dim V_i=1\), then \(\dim Y\le2\).
Thus, for odd \(n\) and \(\dim V_i=\dim V_{-i}=n\),
\textup{Proposition~\ref{spind:quartic-complete}} covers \(V=V_i\oplus V_{-i}\).
\end{proof}

\subsectionanchor{spind:levi-shared-centre}

\begin{lemma}[The centre of the spin Levi]
\label{spind:uniform-centre}\leavevmode\hypertarget{work-D540}{}
Let \(Y\) have weight \(0\) in
{\rm Proposition~\ref{spind:uniform-fourth-power}}, with
\(\dim Y=2m\ge4\) and rational sign \(\epsilon_Y\).
Write \(m_i=\dim U_i\) for the linear blocks.
Since \(\mathbf L\) is proper, some \(U_i\ne0\).
Let \(\langle z_0\rangle\) be the kernel of
\(\operatorname{Spin}(Y)\to\mathrm{SO}(Y)\), also the kernel of
\(\operatorname{Spin}_{2n}\to\mathrm{SO}_{2n}\).
If some \(m_i\) is odd, we find \(\pi_0\Z(\mathbf L)\cong C_2\).
If all \(m_i\) are even, \(\pi_0\Z(\mathbf L)\) is \(C_4\)
for odd \(m\) and \(C_2\times C_2\) for even \(m\).
Given a regular injection \(\mathbf L\hookrightarrow\mathbf E\),
we put \(\mathbf Z_E=\Z(\mathbf E)\). Then,
\(E/(L\mathbf Z_E^F)\cong H^1(F,\Z(\mathbf L))\)
has order at most \(4\). Its order is \(2\) if some \(m_i\)
is odd or if \(\epsilon_Y\eta_q(-1)^m=-1\), with
\(\eta_q\) the quadratic character of \(\mathbb F_q^\times\).
\(I_E/(I\mathbf Z_E^F)\cong E/(L\mathbf Z_E^F)\).
\end{lemma}
\begin{proof}
For the determinant covers \(\mathbf B_i\) of
\textup{Lemma~\ref{spind:uniform-toral-cover}}, put
\(D_1=\ker(\prod_{i=0}^k:\mu_2^{k+1}\to\mu_2)\).
Then, \(\mathbf L=(\operatorname{Spin}(Y)\times
\prod_i\mathbf B_i)/D_1\), with \(\delta_0=-1\) denoting
\(z_0\). Indeed, for orthogonal summands \(X_i,X_j\), the even
Clifford algebras we have \(xy=yx\) for \(x\in\operatorname{Cl}^0(X_i)\), \(y\in\operatorname{Cl}^0(X_j)\) by \citeby[Theorem~24.56]{MilneClifford}.
The signs \((\delta_0,\ldots,\delta_k)\) multiply to
\(\prod_{i=0}^k\delta_i\) in \(\operatorname{Spin}_{2n}\).
Thus, multiplication has kernel \(D_1\).
By \textup{Lemma~\ref{spind:uniform-toral-cover}}, the quotient is \(\mathbf L\).
\(F\) acts on \(\operatorname{Spin}(Y)\) and
permutes or dualizes the factors \(\mathbf B_i\).

The preimage of \(\{\pm I_Y\}\times\prod_i\mathbb G_m\)
in \(\mathbf L\) is \(\Z(\mathbf L)\) by central isogeny.
Above \(+I_Y\), put \(a_iI\) on \(U_i\). Then, the equation
is \(z^2=\prod_i a_i^{m_i}\).
Thus, if \(m_i\) is odd for some \(i\), the group over
\(+I_Y\) is connected. Otherwise, \(z_0\) represents
the other component over \(+I_Y\).
Choose a rational orthogonal basis \(e_1,\ldots,e_{2m}\)
of \((Y,Q_Y)\), put \(d_Y=\prod_j Q_Y(e_j)\) and
\(v=e_1\cdots e_{2m}/\sqrt{d_Y}\) in the Clifford algebra.
By \citeby[Theorem~24.56 and \S24.i]{MilneClifford},
\(v^2=z_0^m\) and \(F(v)=\eta_q(d_Y)v\).
Since \(\eta_q(d_Y)=\epsilon_Y\eta_q(-1)^m\),
the component relations are \(z_0^2=1\), \(v^2=z_0^m\),
and \(F(v)v^{-1}=z_0^c\) with
\((-1)^c=\epsilon_Y\eta_q(-1)^m\).
Consequently, \(\pi_0\Z(\mathbf L)\) has order \(2\) or \(4\),
with relations as stated, and its \(F\)-coinvariants
have order \(2\) or \(4\) by the value of \(F(v)v^{-1}\).

The central product \(\mathbf E=\mathbf L\mathbf Z_E\)
has intersection \(\mathbf L\cap\mathbf Z_E=\Z(\mathbf L)\).
Thus, the rational quotient is \(H^1(F,\Z(\mathbf L))\)
by Lang's theorem \citeby[\S4.2]{ExcDM} on \(\mathbf L,\mathbf Z_E\).
By Lang's theorem on \(\Z(\mathbf L)^\circ\), we obtain the
\(F\)-coinvariants of \(\pi_0\Z(\mathbf L)\).
Given \(I_E\), the torus \(\mathbf T_L\mathbf Z_E\le\Cen_{\mathbf E}(\mathbf S)\) gives all classes in \(E/L\)
by \textup{Lemma~\ref{spind:uniform-toral-cover}} and Lang's
theorem on \(\mathbf T_L\).
Since \(\mathbf Z_E^F\le I_E\), the quotient is
\(I_E/(I\mathbf Z_E^F)\cong E/(L\mathbf Z_E^F)\).
\end{proof}

\begin{lemma}[Regular inclusion for type \(A\) factors]
\label{spind:uniform-a-embedding}\leavevmode\hypertarget{work-D541}{}
Suppose that \(\mathbf R=[\mathbf L,\mathbf L]\) has only
type \(A\) components. Then, \(\mathbf L\) has a regular
inclusion in \(\mathbf E\) with the ambient actions
on \(\mathbf L\). The parents on \(E\) are
tensors of characters of \(\mathrm{GL}_{d_j}^v(q^h)\) with a
compatible character \(\kappa\) on \(\Z(\mathbf E)^F\).
\(I_E\) has parents given by the normalizers
\(N_A\) and compatible \(\kappa\).
In particular, the construction includes \(\dim Y=4,6\)
for either sign \(\epsilon_Y\).
\end{lemma}
\begin{proof}
With \(\mathbf R=\prod_j\mathrm{SL}_{d_j}\), write \(\mathbf C=\Z(\mathbf L)^\circ\). Put
\(K_0=\{(z,z^{-1}):z\in\mathbf R\cap\mathbf C\}\) and
\(\mathbf P_0=(\prod_j\mathrm{GL}_{d_j})\times\mathbf C\).
Then, \(\mathbf L=(\mathbf R\times\mathbf C)/K_0\) embeds in
\(\mathbf E=\mathbf P_0/K_0\). Its derived group is
\(\mathbf R\), the image of \(\Z(\mathbf P_0)\) is the
connected centre \(\mathbf Z_E\), and
\(\mathbf E/\mathbf L\cong\prod_j\mathbb G_m\) via the
determinants. Thus, by \citeby[\S1.7]{GeckMalle},
\(\mathbf L\hookrightarrow\mathbf E\) is regular.
On \(\mathrm{SL}_{d_j}\), fix a pinning.
Thus, conjugation by \(g\) on \(\mathrm{SL}_{d_j}\) extends
by \(g\) on \(\mathrm{GL}_{d_j}\).
On \(\mathrm{GL}(U_i)\), take inverse transpose when
\(U_i\mapsto U_i^\vee\), by
\textup{Lemma~\ref{spind:uniform-toral-cover}}.
On \(\operatorname{Spin}(Y)\), a diagram involution
has the map \(g\mapsto Jg^{-\mathsf T}J^{-1}\) on \(\mathrm{GL}_{d_j}\),
with the signed antidiagonal \(J\) of the pinning.
On \(\mathbf R\), permutations and field actions
extend to \(\prod_j\mathrm{GL}_{d_j}\). On
\(\mathbf C\) take the action from \(\mathbf L\).
Since the actions agree on \(\mathbf R\cap\mathbf C\),
they fix \(K_0\) and descend to \(\mathbf E\).
In particular, the extension of \(F\) to \(\mathbf E\)
acts as the identity on \(E=\mathbf E^F\).
If \(\dim Y=4\), the two \(A_1\) factors may be exchanged
by \(F\), yielding one rational factor over \(q^2\).
An inner action on \(A_1\) is represented in \(\mathrm{PGL}_2\).
If \(\dim Y=6\), \(\operatorname{Spin}(Y)\) has type \(D_3=A_3\),
so the graph gives \(\mathrm{GU}_4(q)\).

Let \(\pi:\mathbf P_0\to\mathbf E\) be the quotient.
For \(e\in E\), a lift \(g\in\mathbf P_0\) has
\(g^{-1}F(g)\in K_0\). By Lang's theorem
\citeby[\S4.2]{ExcDM} on \(\Z(\mathbf P_0)\), there is central
\(z\) with \(gz\in\mathbf P_0^F\) and \(\pi(z)\in\mathbf Z_E^F\).
Thus, \(E=\pi(\mathbf P_0^F)\mathbf Z_E^F\), and
\(\pi(\mathbf P_0^F)\cap\mathbf Z_E^F=\pi(\Z(\mathbf P_0)^F)\).
The intersection formula follows from
\(\pi^{-1}(\mathbf Z_E)=\Z(\mathbf P_0)\).
Consequently, a tensor character \(\Theta\) on \(\mathbf P_0^F\)
trivial on \(K_0^F\) extends with \(\kappa\in\Irr(\mathbf Z_E^F)\)
when their scalars agree on \(\pi(\Z(\mathbf P_0)^F)\).
The character of \(E\) has degree \(\Theta(1)\).
For \(\mathbf S_0=(\pi^{-1}\mathbf S)^\circ\), the
central correction gives
\(I_E=\pi(\N_{\mathbf P_0}(\mathbf S_0)^F)\mathbf Z_E^F\).
By \textup{Lemma~\ref{spind:uniform-toral-cover}}, the tori
\(\mathbf S_A\) give the factors \(N_A,\Cen_A(\mathbf S_A)\).
A central \(d\)-torus \(\mathbf C_A\) in \(A\) gives
\(\N_A(\mathbf S_A\mathbf C_A)=N_A\) and
\(\Cen_A(\mathbf S_A\mathbf C_A)=\Cen_A(\mathbf S_A)\). Thus, on \(I_E\)
the scalars for \(\Theta,\kappa\) must again agree on \(\pi(\Z(\mathbf P_0)^F)\).
\(I_E/I\cong(\mathbf E/\mathbf L)^F\) by
\textup{Lemma~\ref{spind:uniform-centre}}.
\end{proof}

\begin{proposition}[Descent for type \(A\) factors]
\label{spind:uniform-a-descent}\leavevmode\hypertarget{work-D542}{}
For \(\mathbf L\hookrightarrow\mathbf E\) as in
{\rm Lemma~\ref{spind:uniform-a-embedding}}, the operators on \(A,N_A\)
give the middle mixed comparison on \(L,I\) above \([s]_{J^*}\).
They pair individual constituents of \(V|_L,V'|_I\)
also when the group \(D\) of self-twists has order \(4\).
\end{proposition}
\begin{proof}
A quotient self-twist is trivial on \(\mathbf Z_E^F\), so Lemmas~\ref{spind:uniform-centre} and~\ref{spind:uniform-one-twist} give \(|D|\in\{1,2,4\}\), with \(|D|\le2\) for \(\dim Y\le2\).
If the restriction has \(h\) constituents of multiplicity \(e\), Clifford theory gives \(e^2h=|D|\). Thus \(e,h\) are powers of \(2\), and a \(p'\)-constituent has a \(p'\)-degree parent \(\Theta\); every matrix factor \(\Theta_j\) is then of \(p'\)-degree.
Use Section~\ref{sec:typeA} on each \(A,N_A\), or the identity for \(p\nmid|A|\). At \(d_A=1\), the \((C_p)^m\)-argument of Lemma~\ref{spind:uniform-parent-domain} puts all eigenvalues in \(\mu_{Q-v}\), also for the \(A_1,A_3\) factors.

For \(\pi^*:\mathbf E^*\to\mathbf P_0^*\), two rational lifts with conjugate images differ up to rational conjugacy by \(z\in(\ker\pi^*)^{F^*}\). Indeed, a geometric lift \(\widetilde g\) of the conjugator has central Frobenius cocycle, so \(s_1^{\widetilde g}\) is rational; Steinberg's theorem \citebyparen[\S2.2]{GeckMalle} gives connected centralizers in \(\mathbf E^*,\mathbf J_E^*\), and Lang's theorem supplies rational conjugacy.
These translations are dual to characters \(\delta\) of \(E/\pi(\mathbf P_0^F)\), determined by \(\delta|_{\mathbf Z_E^F}\) by Lemma~\ref{spind:uniform-a-embedding}. Hence the common central character \(\kappa\) fixes the lift on \(E,I_E\).
The connected torus kernel of \(\mathbf E^*\to\mathbf L^*\) gives one \(\Irr(E/L)\)-orbit of lifts of \(s\), as in Lemma~\ref{spind:uniform-parent-domain}.

Tensor the type \(A\) models with the common character on \(\mathbf C^F\). Their scalar tests agree on \(K_0^F\) and \(\pi(Z(\mathbf P_0)^F)\), and Proposition~\ref{spind:uniform-parent-descent} gives equal factors on the simultaneous stabilizer \(H\), including factor permutations. Thus \(V,V'\) have the same self-twist group \(D\).
Write \(y=y_0z\in I_E\) using Lemma~\ref{spind:uniform-a-embedding}, where \(y_0\) comes from the natural normalizers and \(z\in\mathbf Z_E^F\). Two choices differ on \(\pi(Z(\mathbf P_0)^F)\), with common scalars.

Apply Lemma~\ref{lem:fiber-transport} to
\(E/L\cong I_E/I\), with these common factors on the full
restoring stabilizer. It pairs the individual constituents and
contracts their common multiplicity module, including \(|D|=4\).
Restorations differing by \(\delta\in D\) act identically on the
balanced Hom space. Redundant choices of \(y_0,z\) have equal scalars
by the preceding tests. The invariant tensor extensions therefore
descend to the marked overgroups, with matching mixed functions
and centralizing scalars.
\end{proof}

\begin{theorem}[Orthogonal residue of rank at most three]
\label{spind:uniform-low-residue}\leavevmode\hypertarget{work-D543}{}
Let \(n\ge5\), with \(q,p\) odd and \(p\nmid q\).
If \(\epsilon=\pm1\), we choose an eligible \(\mathcal E(G,s)\)
with \(\mathbf L\) from {\rm \citeby[Proposition~7.3]{FeitMS}}.
If \(s\in\Z(\mathbf L^*)\) or \(\dim Y\le6\), \(\mathcal E(G,s)\) has the central mixed comparison
at \(\N_{\mathbf G}(\mathbf S)^F\).
\end{theorem}
\begin{proof}
Given \(s\in\Z(\mathbf L^*)\), the
\hyperref[eq:spind-scalar-translate]{scalar twist by \(\lambda_s\)}
has \(B=L\). Thus, \(\lambda_s|_J\) is dual to \(s\) and selects \(\mathcal E(J,s)\).
For \(\dim Y\le2\), the comparison is
\textup{Corollary~\ref{spind:uniform-toral-series}}.
For \(\dim Y=4,6\), \textup{Proposition~\ref{spind:uniform-a-descent}}
pairs constituents with common \(\mathcal A\)-label \(\lambda\).
Thus, with radicals \(\mathbf U,\mathbf U\cap\mathbf K\)
of \textup{Corollary~\ref{spind:uniform-toral-series}},
\(\succeq_c\) holds on \(G,D\) by
\textup{Proposition~\ref{spind:relative-assembly}}. Consequently, for the remaining \(s\notin\Z(\mathbf L^*)\),
the space \(Y\) has rank \(4\le m<n\) and the blocks
\(U_i\) have the forms of
\textup{Proposition~\ref{spind:uniform-fourth-power}}
at \(s\).
\end{proof}

\subsection{Scalar periods}
\label{spind:uniform-shared-involution}

\begin{lemma}[The quotient on rational groups]
\label{spind:uniform-shared-quotient}\leavevmode\hypertarget{work-D550}{}
Let \(Y\) be the space of weight \(0\) in
{\rm Proposition~\ref{spind:uniform-fourth-power}}, of rank \(m\ge4\).
\(V=Y\perp V_A\) with \(V_A=\bigoplus_i(U_i\oplus U_i^\vee)\ne0\).
Put \(\mathbf R=\operatorname{Spin}(Y)\). Let \(\mathbf H\)
be the spin preimage of \(\prod_i\mathrm{GL}(U_i)\) on \(V_A\).
By {\rm Lemma~\ref{spind:uniform-toral-cover}},
\(\mathbf H\) has spin kernel \(\langle z_0\rangle\)
for every number of \(F\)-orbits of \(U_i\).
Write \(R,H,L\) for rational points and \(I=\N_{\mathbf L}(\mathbf S)^F\).
The multiplication \(\pi:\mathbf R\times\mathbf H\to\mathbf L\)
is an \(F\)-equivariant central isogeny with kernel
\(\langle(z_0,z_0)\rangle\). Let \(\mathbf S_i\) be the projections
of \((\pi^{-1}\mathbf S)^\circ\), for \(i=\mathbf R,\mathbf H\),
and put \(I_i=\N_i(\mathbf S_i)^F\).
Then, for \(B=\pi(R\times H)\), \(B_I=\pi(I_{\mathbf R}\times I_{\mathbf H})\),
\(B_I=I\cap B\) and \(I/B_I\cong L/B\cong C_2\).
For \(J=\Cen_{\mathbf L}(\mathbf S)^F\), we have that the quotient
\(J/(J\cap B)\) has the same representatives as \(I/B_I\).
\end{lemma}
\begin{proof}
On \(Y\perp V_A\), by \textup{Lemma~\ref{spind:shared-quotient}}, we obtain \(\pi\), \(\mathbf S_i\) and the three quotients of order \(2\).
The marked actions on \(Y,V_A\) act on \(\pi\).
The representatives lie in \(\mathbf T_L^F\) for
a rational maximal torus \(\mathbf T_L\) containing \(\mathbf S\).
Since \(|\ker\pi|=|L/B|=2\), for \(P_R\in\Syl_p(R),\;P_H\in\Syl_p(H)\) \(\pi(P_R\times P_H)\in\Syl_p(L)\) when \(p\) is odd. Specifically, \(\pi(P_R\times P_H)\) has order \(|R|_p|H|_p=|L|_p\).
\end{proof}

\hypertarget{work-D551}{}By \textup{Lemma~\ref{spind:fibre}}, the dual map
\(\pi^*\) has kernel \(\langle k\rangle\) for \(k=[(1_Y,-1_A)]\).
The torus correction for \(\pi^*\) holds for \(\mathbf J^*=\Cen_{\mathbf L^*}(\mathbf S^*)\).
Indeed, for a conjugator \(\bar g\) of \(\pi^*(s)\), take
a rational maximal torus \(\overline{\mathbf T}\) containing
\(\pi^*(s)\). Lang on \((\pi^*)^{-1}(\overline{\mathbf T})\)
gives all boundary values on \(\overline{\mathbf T}^{F^*}\).
Thus, the fibres in \(L^*,J^*\) have classes \([s],[ks]\).
By torus duality \(k\) corresponds to
\(\lambda\ne1\) on \(L/B\).
By \citeby[Proposition~11.4.8]{ExcDM}, translation \(s\mapsto ks\)
corresponds to the tensor product with \(\lambda\).
By \textup{Lemma~\ref{spind:uniform-shared-quotient}},
\(\lambda\) gives the nontrivial characters on \(I/B_I\)
and \(J/(J\cap B)\).
\hypertarget{work-D552}{}If all \(U_i\) are balanced, then
\([s]=[ks]\) by \textup{Lemma~\ref{spind:fibre}}.
For scalar \(U_i\), suppose \(Y=V_+\perp V_-\) and \(F^*(y)=y\)
for the lift \(y\) on \(Y\). If the ranks and types of
\(V_+,V_-\) agree, a rational isometry \(g\) exchanges them.
Compose \(g\) with a reflection in \(V_+\) if \(\det g=-1\).
Thus, \(g\in\mathrm{SO}(Y)^F\) exchanges the eigenspaces of \(y\),
and \(g\perp1_{V_A}\) conjugates \(s\) to \(ks\).

\begin{proposition}[Comparison over the projected series]
\label{spind:uniform-projected-middle}\leavevmode\hypertarget{work-D553}{}
Consider the spin central isogeny construction of {\rm Lemma~\ref{spind:uniform-shared-quotient}}, with \(\pi^*(s)=(s_R,s_H)\), \(B=\pi(R\times H)\) and \(B_I=\pi(I_{\mathbf R}\times I_{\mathbf H})\).
Assume \(B_I=I\cap B\), \(L=BI\), and \(L/B\cong C_2\), with quotient representatives in \(T_L=\mathbf T_L^F\) for an \(F\)-stable maximal torus \(\mathbf T_L\supseteq\mathbf S\).
Let \(\Gamma_{\rm norm}\) be the induced marked normalizer action on the factors, including \(I\)-conjugation, block permutations and transport of \([\pi^*(s)]\).
Suppose \(f_R,f_H\) are \(\Gamma_{\rm norm}\times\mathcal H_p\)-equivariant central mixed comparisons on the projected series of \(R,I_{\mathbf R}\) and \(H,I_{\mathbf H}\), preserving central characters and the marked \(J_R,J_H\)-orbits.
Then their tensor comparison lifts over \(\{[s],[ks]\}\) to a \(\lambda\)-equivariant comparison \(f_{L,I}\) on \(L,I\).
If \([s]=[ks]\) or \(\lambda|_{\Z(\mathbf L)^F}\ne1\), it pairs each series \(\mathcal E(L,s)\) separately.
For independent blocks, the {\rm \hyperref[eq:spind-scalar-translate]{scalar-twist map \(f_c\)}} supplies \(f_H\); for balanced blocks, use {\rm Proposition~\ref{spind:uniform-parent-descent}}.
\end{proposition}
\begin{proof}
Tensor the paired models of \(f_R,f_H\).
Pair \(R,H\) characters with equal scalar at \(z_0\).
Thus, \((z_0,z_0)\) acts by \(1\) and the tensors give
characters on \(B,B_I\).
At \(z_0\) the scalars match.
On \(A\), the simultaneous stabilizer, apply \(\succeq_c\)
through the maps to \(\Aut(R),\Aut(H)\) by \citeby[Theorem~2.9]{NSV}.
Thus, the common factors are \(\alpha_R\alpha_H\) and
the common functions are \(\mu_R\mu_H\).
Given a conjugation by \(u\in I_i\), the matrix at \(u\)
is multiplied by a common scalar \(c_u\).
Thus, the tensor at \(\pi(r,h)\in B_I\)
has the inner action of \((r,h)\).
The ambiguity \((z_0,z_0)\) acts by \(1\).

Take \(w\in T_L\) representing the nontrivial coset of \(I/B_I\).
Let \((r,h)\) lift \(w\) to \(\pi^{-1}(\mathbf T_L)\).
Then, \(F(r,h)=(z_0r,z_0h)\), so \(r^2\in I_{\mathbf R}\),
\(h^2\in I_{\mathbf H}\) and \(w^2=\pi(r^2,h^2)\).
Thus, the square relation for \(w\) matches on \(B,B_I\).
Write \(\widehat L=L\widehat I\) for the marked overgroups, with \(L\cap\widehat I=I\).
Since \(L=BI\), we have \(\widehat L=B\widehat I\) and \(B\cap\widehat I=B_I\).
Apply Lemma~\ref{red:triples-above-normal} to the tensor comparison just obtained, with
\((X,M,N,N')=(B,B_I,L,I)\).
It gives the full mixed comparison above every paired \((\beta_0,\nu_0)\), including both extensions of an invariant pair and the characters induced from a moving pair.
The map commutes with \(\lambda\), which exchanges those extensions and fixes the induced pairs; the relative degrees on the two sides agree and belong to \(\{1,2\}\).

By \citeby[Proposition~4.6]{SpinSFTV}, for
\(\chi\in\mathcal E(L,s)\), every constituent of \(\chi\circ\pi\)
lies in \(\mathcal E(R\times H,\pi^*(s))\).
Conversely, a character \(\chi\) over
\(\mathcal E(R\times H,\pi^*(s))\) has label \([s]\) or \([ks]\),
since the series on \(R\times H\) are disjoint.
For \(\psi\in\Irr(I)\), the formula on \(J\)
projects the labels of \(\psi|_J\).
The corrections in \(I_{\mathbf R}\times I_{\mathbf H}\)
map to \(B_I\). For an odd Sylow subgroup \(\overline P^*\)
centralizing \(\pi^*(s)\), we choose a lift \(P^*\).
Then, \([s,x]\in\mu_2\) for \(x\in P^*\) defines a homomorphism
\(P^*\to\mu_2\). Hence, \([s,P^*]=1\).
Consequently, the eligible orbits in \(J^*\) correspond to
\([s],[ks]\) by \textup{Lemma~\ref{spind:orbit-inertia}},
including for nonabelian \(J\).

\hypertarget{work-D554}{}If \([s]=[ks]\), there is one class. Otherwise, suppose
\(z\in\Z(\mathbf L)^F\) has \(\lambda(z)=-1\).
Then, we may take \(w=z\).
The scalar \(c\) of \(z^2\) matches on \(B,B_I\).
Thus, at \(z\) take \(c^{1/2}\) in both extensions
of \((\beta_0,\nu_0)\).
The series \(\mathcal E(L,s)\) and \(\mathcal E(L,ks)\)
have opposite scalars at \(z\).
The scalars at \(z\) agree on the corresponding
series in \(L,J\) by torus duality.
Since \(z\in\Z(I)\), induction to \(I\) gives the same two values on \(z\). Thus, they distinguish \([s],[ks]\).

Suppose \(-I_Y\) has nonsquare spinor norm and \(m_i\) is odd
for some \(U_i\). On its \(F\)-orbit, the scalar torus
\(\mathbf C_A\) has spin parity \(\sum_i m_i a_i\bmod2\)
on a cocharacter \((a_i)\).
Thus, the inverse image of \(\mathbf C_A\) in \(\mathbf H\)
is connected. By Lang's theorem, choose \(a\in\mathbf C_A^F\)
with boundary \(\partial(a)\ne1\) in \(H^1(F,\mu_2)\).
On \(Y\) we have \(\partial(-I_Y)\ne1\).
Thus, for lifts \(\tilde y,\tilde a\) of \(-I_Y,a\) we have
\(F(\tilde y,\tilde a)=(z_0\tilde y,z_0\tilde a)\).
Then, \(z=\pi(\tilde y,\tilde a)\) is rational and central
in \(\mathbf L\), since \((-I_Y,a)\) is central downstairs.
\(z\notin B\) by the nontrivial common defect.
Consequently, \(\lambda(z)=-1\).
\end{proof}


\subsectionanchor{spind:uniform-scalar-plane-fixed}


\subsectionanchor{spind:six-scalar-unequal}

\begin{lemma}[Field extension in split type \(D\)]
\label{spind:six-scalar-field}\leavevmode\hypertarget{work-D566}{}
Let \(q=r^f\) be odd and let \(p\nmid q\) be an odd prime.
Assume that \(d=\operatorname{ord}_p(q)\) is even.
Suppose that \(\rho\) is unipotent on \(G_{\rm ad}\) of split type \(D\) and rank at least \(4\), and that
\(\rho^\tau=\rho\) for the natural graph involution \(\tau\).
Then, \(\rho\) has an ordinary \(\HH\)-invariant extension to
\(G_{\rm ad}\rtimes\langle\tau,F_r\rangle\).
\end{lemma}
\begin{proof}
By \citeby[proof of Proposition~7.2, Step~2 and (7.1)]{FeitMS}, an extension
\(\widehat\rho_\alpha\) has rational values on
\(G_{\rm ad}\rtimes\langle\tau\rangle\).
If \(\sigma(i)=i\), its coefficient ratio at \(F_r\) is
\(\sigma(\alpha)/\alpha\), where \(\alpha^f=\omega\in\{1,-1\}\).
Put \(k=\operatorname{ord}_p(r)\), so \(k/\gcd(k,f)=d\).
If \(f\) is even, \(4\mid k\mid p-1\). Thus, \(\sigma(i)=i\)
for \(\sigma\in\HH\). \((\mu_k)^f=\mu_d\) contains
\(\omega\), so choose \(\beta\in\mu_k\) with \(\beta^f=\omega\).
Thus, the twist by \(\lambda\), with \(\lambda(F_r)=\beta/\alpha\)
and \(\lambda(\tau)=1\), has coefficient ratio \(\sigma(\beta)/\beta=1\) for all \(\sigma\in\HH\).
If \(f\) is odd, fix the rational restriction \(\rho_g\) on
\(G_{\rm ad}\rtimes\langle\tau\rangle\).
The quotient \(C_f\) has odd order.
By \citeby[Lemma~3.2]{FeitMS}, the extension \(\widehat\rho\) is rational.
On \(\mathrm{GO}(V)\) with
\(F_r\), the extension via \(G_{\rm ad}\rtimes\langle\tau,F_r\rangle\)
has scalar \(1\) at \(zI\).
\end{proof}


\subsectionanchor{spind:uniform-scalar-q}

\begin{lemma}[Torus orbits for \(Q(a,c)\)]
\label{spind:uniform-q-geometry}\leavevmode\hypertarget{work-D573}{}
Let \(a,c\ge1\), \(n=2a+c\ge5\), and \(p\mid q-t\), with
\(p,q\) odd and \(t=\pm1\). Thus, we put \(u=\eta_q(-1)\).
Given \(Q(a,c)\) with labels \((\Lambda_+,\Lambda_-,\lambda)\),
{\rm Theorem~\ref{spind:equal-all}} and
{\rm Corollary~\ref{spind:unequal-all-packets}} give pairs
\((\chi,\phi)\) at \(\theta_s\).
Thus, we determine their union on \(\mathbf T\).
Each eligible \(Q(a,c)\) series has a rational natural lift \(v\)
in \(\mathrm{SO}(V)\). Each row gives one torus orbit \(\mathcal O\)
when its conditions hold. Thus, \(\mathcal O\) is eligible exactly
when \(p\nmid m_{\mathcal O}\).
\[
\begin{array}{c|c|c}
\text{plane types}&\text{condition}&m_{\mathcal O}\\ \hline
\text{all homogeneous} &u=t& n!/(a!^2c!)\\
\text{distinguished quartic plane}&u=-t,\ c=1 &(2a)!/a!^2\\
\text{distinguished sign plane}&u=t&(n-1)!/((a-1)!a!c!)
\end{array}
\]
In rows \(1,2\), the quotient weights are \(a,a\) with cores
of rank \(0\).
In the third row, we put \(P_0\subseteq Y_+\). Then, \(Y_+,Y_-\) have quotient
weights \(a-1,a\) and core ranks \(1,0\), respectively.
The labels are the \(p'\)-degree wreath characters \(P_\pm\)
and the \(p'\)-degree Specht character \(\operatorname{Sp}_\lambda\)
on the active quartic positions \(1,\ldots,c\).
\end{lemma}
\begin{proof}
On a sign coordinate, \(v\) has value \(\pm1\), so \(F^*(v)=v\).
A quartic coordinate has plane type \(u\), since
\(4\mid q-u\). Thus, if all planes have type \(t\), then
\(u=t\) and the ambient sign is \(t^n\).
With a distinguished plane of type \(-t\), the sign is \(-t^n\).
If that plane is quartic, then \(u=-t\) and \(c=1\).
Otherwise, \(u=t\) and the distinguished plane is in \(Y_+\).
Permutations within each type give \(m_{\mathcal O}\) from the positions of \(Y_\pm\) and the quartic planes \(P_i\).
Given a quartic inversion \(r_i\), the inversion \(r_j\) of a
sign plane gives \(\det(r_ir_j)=1\).
Thus, the choice between \(v,-v\) and the inversions change
only the \(2\)-part of the index.
By \citeby[Theorem~5.9 and Proposition~5.11]{SpinMa}, each
\(p'\)-orbit gives one eligible rational class \([s]\).
By \textup{Lemma~\ref{spind:equal-quotient-degree}}, the labels
on \(Y_\pm\) have \(p'\)-degree for the full weights \(a,a\) or \(a-1,a\) as in the table and \(p\nmid P_\pm(1)\).
The active quartic factor has \(\operatorname{ord}_p(uq)=1\).
Thus, the hook formula \citeby[\S13.8]{ExcCarter} gives
\(v_p(\chi_\lambda(1))=v_p(\operatorname{Sp}_\lambda(1))\)
by applying \(v_p((uq)^j-1)=v_p(uq-1)+v_p(j)\) to numerator indices \(j\) and hook lengths \(h\).
If \(c=1\) is inactive, the label is \(1\).
Consequently, the \(p'\)-tests give the domains of
\((\Lambda_+,\Lambda_-,\lambda)\), including cuspidal and staircase
symbols \(\Lambda_\pm\).
\end{proof}

\begin{proposition}[Recovery of the labels]
\label{spind:uniform-q-injective}\leavevmode\hypertarget{work-D574}{}
At the spin torus normalizer \(M\), distinct triples \((\Lambda_+,\Lambda_-,\lambda)\) of
{\rm Lemma~\ref{spind:uniform-q-geometry}} have disjoint images modulo
\((\Lambda_+,\Lambda_-)\) and \((\Lambda_-,\Lambda_+)\) when \(Y_\pm\) admit a rational swap \(w\).
\end{proposition}
\begin{proof}
Put \(B=B_Q\) and \(B^0=B\cap\Omega\).
Since \(B/B^0\) is a subgroup of \(\mathrm O(V)/\Omega(V)\),
its linear characters are restrictions of \(\langle\det,\nu\rangle\).
For \(\rho\in\Irr(B)\), the tensor identity gives
\(\operatorname{Ind}_{B^0}^{B}(\rho|_{B^0})
 =\sum_{\delta\in\Irr(B/B^0)}\rho\delta\).
Frobenius reciprocity therefore implies that two parents
\(\rho,\rho'\) sharing a constituent on \(B^0\) satisfy
\(\rho'=\rho\tau\) for \(\tau\in\langle\det,\nu\rangle\).
The nonsquare multiplier \(g\) acts on both orientations of \(\rho\).
On homogeneous sign planes, normalize by \(\alpha\) on the
negative \(W(B_a)\), where \(\alpha\) is its spinor character.
Thus, on \((P_+,P_-)\) the rules are
\(\det:(P_+',P_-')\), \(\nu:(P_-,P_+)\) and \(g:(P_+,P_-')\) by \textup{Section~\ref{spind:unequal-comparison-section}},
where \(P_\pm'=P_\pm\otimes\varepsilon\) for inversion parity
\(\varepsilon\). Since both cores have rank \(0\), the orbit
of \(P_\pm\) under \(\varepsilon\) determines \(\Lambda_\pm\).
Thus, \(\{\Lambda_+,\Lambda_-\}\) is determined even when \(P_0\) is a passive quartic plane.

If \(P_0\) is a distinguished sign plane in \(Y_+\), choose the
trivial module on \(\mathrm O(P_0)\), the core of rank \(1\).
The \(\nu\)-twist changes the label \(1\) on \(P_0\)
to \(\eta_{q+t}\). Since \(P_0\) is the only plane of type
\(-t\), such a twist cannot restore \(1\) on \(P_0\).
The \(\det\)-twist gives a factor \(-1\) at \(r_0\) and acts by \(P_+\mapsto P_+\otimes\varepsilon\).
Thus, normalization at \(r_0\) to \(1\) fixes the ordered
quotient and recovers \(\Lambda_+\) from \(W(B_{a-1})\).
The multiplier \(g\) fixes \(P_+\), and the orbit of \(P_-\)
under \(\varepsilon\) determines \(\Lambda_-\).
If \(a=1\), \(W(B_{a-1})=1\), so the core of \(Y_+\)
determines \(\Lambda_+\).

On the quartic planes, \(\mathfrak S_c\) consists of plane
permutations in \(\Omega\). Indeed, a transposition \(w_i\) exchanges two isometric
quartic planes of type \(u=\eta_q(-1)\).
It has determinant \(1\), and its minus eigenspace is a copy
of either plane with the quadratic form multiplied by \(2\).
Its spinor norm is therefore the determinant of that plane
modulo squares, so \(\nu(w_i)=u\eta_q(-1)=1\).
If \(L_c\) is the active quartic factor, then \(\operatorname{ord}_p(uq)=1\).
Thus, the weight space for
\(\theta\) is isotypic of type \(\operatorname{Sp}_\lambda\)
under \(\mathfrak S_c\).
If a second weight \(\theta'\) exists, \(\theta'=\theta\nu\).
A conjugator \(g_0\) from \(\theta\nu\) to \(\theta\) exchanges
\(Y_\pm\) and inverts the quartic coordinates \(P_i\) up to
\(\pi\in\mathfrak S_c\).
Given \(\pi\in\mathfrak S_c\), the quartic inversions satisfy
\(\pi(r_1\cdots r_c)\pi^{-1}=r_1\cdots r_c\), and
\(\nu|_{\mathfrak S_c}=1\).
Thus, each constituent over \(\theta|_{\mathbf T\cap\Omega}\) has
\(\operatorname{Sp}_\lambda\)-isotypic action there, including
when \(\operatorname{Sp}_\lambda(1)>1\).
On a passive quartic plane, \(\lambda=(1)\).
Consequently, we recover \((\Lambda_+,\Lambda_-,\lambda)\).
Given a fixed triple \((\Lambda_+,\Lambda_-,\lambda)\), the component labels at \(M\) follow from
\textup{Theorem~\ref{spind:equal-all}} and
\textup{Corollary~\ref{spind:unequal-all-packets}}.
\end{proof}


\subsection{Orthogonal character spaces}
\label{spind:toral-principal-sources}
\begin{proposition}[The toral principal source]\label{spind:toral-principal-source}
Let \(q=r^f\) be odd and \(V=H^a\perp H^b\), with \(a,b\ge1\).
In the dual of \(S=\mathrm{SO}(V)\), let \(t_0\) act by \(1,-1\)
on these two split spaces.
The two proper characters \(\xi_1,\xi_2\) over the trivial connected
labels have extensions over \(\Q\) to
\(E=\mathrm O(V)\rtimes\langle F_r\rangle\).
Their scalar at \(-I\) is \(\eta_q(-1)^b\), and a proper similitude of
nonsquare multiplier exchanges \(\xi_1,\xi_2\).
This includes \(a=b\) and \(a=b=1\).
\end{proposition}
\begin{proof}
On the split Borel torus \(T_S\), let \(\theta\) have \(a\) trivial
and \(b\) quadratic coordinates. Extend it to \(\widetilde\theta\)
on the split Borel of \(H=\mathrm{GSO}(V)\).
The regular parent \(\rho\) over the trivial connected label occurs
in \(\operatorname{Ind}_{B_H}^H\widetilde\theta\) with multiplicity \(1\)
\citebyparen[Theorem~3.2.7]{GeckMalle}.
For the dual map \(\pi:H^*\to S^*\), its central kernel is connected.
If \(\widetilde t_0\) lifts \(t_0\), then \(\widetilde t_0^2\in\ker\pi\).
On the connected inverse image of \(C_{S^*}(t_0)^\circ\), the
commutator with \(\widetilde t_0\) takes values in \((\ker\pi)[2]\),
so is trivial. Hence
\(\pi(C_{H^*}(\widetilde t_0))=C_{S^*}(t_0)^\circ\).
The other component is represented by \(r_+r_-\), with one reflection
on each sign space. It fixes the trivial labels, so precisely two
multiplier twists fix \(\rho\).
The cyclic quotient \(H/S\) therefore gives
\(\rho|_S=\xi_1+\xi_2\), with multiplicity \(1\) and with the two
characters exchanged by a nonsquare proper similitude.
Other multiplier twists lie in different series unless they fix \(\rho\).
Since \(H=SB_H\), Mackey restriction gives coefficient \(1\) on
each \(\xi_i\) in \(\operatorname{Ind}_{B_S}^S\theta\).

By \citeby[Theorem~A(i)--(iii)]{SpinSFT}, each \(\xi_i\) is rational,
field-fixed and graph-fixed: its inner-diagonal stabilizer is
\(\operatorname{Inn}(S)\), as the nonsquare multiplier exchanges the pair.
Choose the graph reflection \(\gamma\) on the last hyperbolic pair.
It normalizes \(B_S\) and inverts its last torus coordinate, hence
fixes \(\theta\); it also commutes with \(F_r\).
Extend \(\theta\) by value \(1\) on \(\gamma,F_r\) and induce to \(E\).
The resulting rational module \(V_\theta\) restricts to
\(\operatorname{Ind}_{B_S}^S\theta\).
Its rational central idempotent \(e_{\xi_i}\) is \(E\)-stable, and
\(e_{\xi_i}V_\theta\) restricts to \(\xi_i\) with multiplicity \(1\).
Thus, it affords the required rational extension.
The central element \(-I\) belongs to \(T_S\), with value
\(\theta(-I)=\eta_q(-1)^b\).
\end{proof}

\begin{proposition}[A marked block similitude]\label{spind:marked-block-similitude}
Let \(d=\operatorname{ord}_p(q)\), \(e=d/\gcd(d,2)\),
\(t=(-1)^{d+1}\), with \(p,q\) odd and \(p\nmid q\).
On each active block of dimension \(2e\) and type \(t\), let
\(T=C_{q^e-t}\), \(C=C_{2e}\), and let \(\eta_T\) be quadratic.
For \(\mu\in\F_q^\times\), there is a proper similitude \(h\)
of multiplier \(\mu\), centralizing the torus, such that
\(\eta_T(hch^{-1}c^{-1})=\eta_q(\mu)^{(1-\det c)/2}\) for \(c\in C\).
The same choice on every block centralizes the toral base and all
block permutations, hence any Sylow subgroup built from them.
\end{proposition}
\begin{proof}
For \(t=1\), realize the block as \(\F_{q^e}\) and its dual.
Here \(e\) is odd. Simultaneous \(q\)-Frobenius and the exchange
\(\iota\) generate \(C_e\times C_2=C_{2e}\); the former has
determinant \(1\), and \(\det\iota=-1\).
Set \(h(x,y)=(\mu x,y)\). It commutes with Frobenius, while its
commutator with \(\iota\) has quadratic value
\(\eta_{q^e}(\mu)=\eta_q(\mu)\).
For \(t=-1\), use \(\F_{q^{2e}}\) with form
\(\operatorname{Tr}_{\F_{q^e}/\F_q}(x^{q^e+1})\).
Take multiplication by \(z\) with \(z^{q^e+1}=\mu\).
The generator \(c=F_q\) has determinant \(-1\) on a normal basis,
and its commutator with \(h\) is multiplication by \(z^{1-q}\).
Its quadratic value is
\((z^{1-q})^{(q^e+1)/2}=\mu^{(1-q)/2}=\eta_q(\mu)\).
Both choices have determinant \(\mu^e\), so are proper.
The formula follows on powers of the generators; identical block
maps commute with permutations.
\end{proof}


\subsectionanchor{spind:marking-global-fields}

\begin{lemma}[Field extensions along ordinary hooks]
\label{spind:marking-reverse-hook}\leavevmode\hypertarget{work-D595}{}
Let \(\chi_i\) be the proper characters over two nondegenerate sign symbols.
Apply Harish--Chandra induction at the rational involution \(t_0\),
including equal ranks of \(Y_+,Y_-\).
Only the final \(\chi_i\) is subject to the \(p'\)-degree test.
Suppose that \(\Lambda_\pm\) are nondegenerate and have rank \(>0\).
An ordinary \(1\)-hook with nondegenerate
result \(\Lambda'\) gives a permutation of multiplicity \(1\)
on the two constituents of \(\mathrm{SO}(V)\).
Thus, a source extension on \(E=\mathrm O(V)\rtimes\langle F_r\rangle\)
gives an extension at \((\Lambda_+,\Lambda_-)\).
The same induction preserves rational-valued full-isometry extensions.
In particular, if both defects are \(0\), the extensions are
over \(\Q\) for every \(f\).
\end{lemma}
\begin{proof}
First, take \(H=\mathrm{GSO}(V)\), with \(S=\mathrm{SO}(V)\).
The split line Levi is \(\mathrm{GL}_1(q)\times H'\). Its
element \((x,h')\) acts by \(\mu(h')/x\) on \(E'\).
Thus, on the Levi of \(S\) put \(\gamma=1\) or \(\eta_q\)
according to the sign of \(E\).
By \citeby[Lemma~7.17(i)]{FeitMS}, the coefficient of the
\(1\)-hook in the connected centralizer is \(1\).
Thus, the regular parents have coefficient \(1\) by
\citeby[\S4.7]{GeckMalle}. Only \(1,\lambda\) from \(r_+r_-\)
fix the parent labels \(\Lambda_\pm\) in the series of \(t_0\).
The marked space has residual rank \(>0\), so the reflections
\(r_\pm\) lie off \(E\oplus E'\).
For the dual representative \(u\) of \(r_+r_-\), \([\widetilde t_0,u]=[\widetilde t'_0,u]\) before and after the hook.
If \(Y_\pm\) have equal ranks, exchange acts by \(t_0\mapsto -t_0\),
so it adds no component to \(\Cen_{S^*}(t_0)\).
By \citeby[Lemma~7.16(a)]{FeitMS}, the two twists \(1,\lambda\)
contribute \(1\) each and the other contributions are \(0\).
The nonsquare multiplier \(h\) exchanges both pairs \(\xi_i,\xi_i'\).
Thus, \(\mathcal B\) has entry sum \(2\) and \(\mathcal B_{ij}=\mathcal B_{3-i,3-j}\)
for \(i,j\in\{1,2\}\), so \(\mathcal B\) is a permutation matrix.

Given \(\Lambda=(A,B)\) with \(A\ne B\) and \(|A|=|B|\),
by \citeby[Lemma~7.17(i)]{FeitMS}, we obtain a \(1\)-hook when
\(\operatorname{rk}(\Lambda)\ge2\).
By \citeby[Theorem~4.4.28]{GeckMalle}, defect \(0\) has only
the cusp of rank \(0\) with equal rows.
Thus, at rank \(1\) the endpoint is \((\{1\},\{0\})\).
At the toral endpoints, \(V_\theta\) of
\textup{Proposition~\ref{spind:toral-principal-source}} has both \(S\)-constituents
with multiplicity \(1\), also when both ranks are \(1\).
Consequently, \(V_\theta\) gives rational extensions \(\widehat\xi_i\).

For a hook addition, tensor with \(\gamma\) on \(E\)
and inflate across \(V_u\). The opposite lines \(E,E'\) are over \(\F_r\).
Since the parabolic contains \(F_r\) and an odd residual isometry
\(r_0\), the restriction to \(S\) has one double coset by \citeby[Problem~5.6]{IsaacsCT}.
By \citeby[Theorem~A]{SpinSFT}, \(\xi\) is rational and fixed by
\(F_r\) and the graph, since \(h\) exchanges \(\xi_1,\xi_2\).
Thus, \(e_\xi\) projects onto a summand of type \(\xi\), giving the ordinary
extension, over \(\Q\) if the source is over \(\Q\).
If the source is \(\HH\)-fixed, the induced character \(\Xi\)
is fixed and its constituent over \(\xi\) is unique.
Thus, the scalar at \(-I\) gains \(\gamma(-1)\) from \(E\).
\end{proof}

\begin{lemma}[Rational cuspidal endpoints]
\label{spind:marking-cusp-field}
For the nondegenerate ordinary-hook endpoints of
{\rm Lemma~\ref{spind:marking-reverse-hook}}, the required extensions
to the full isometry group are rational-valued and field-stable.
If both endpoints are cuspidal, including the anisotropic rank-one
endpoint, the proper characters over them are cuspidal.
A split rank-one endpoint gives a line-induction coefficient \(1\)
on each of the two proper targets.
\end{lemma}
\begin{proof}
An endpoint of positive absolute defect \(2h\) has rank \(h^2\)
\citebyparen[Theorem~4.4.28]{GeckMalle}.
For two cuspidal endpoints, the dual centralizer factors have cuspidal
labels, including the anisotropic toral labels. The \(F\)-split part of
its connected centre equals that of the ambient group.
A proper split Levi containing the semisimple lift consequently has
proper intersection with that centralizer.
Cuspidality on its factors gives zero Harish--Chandra restriction
\citebyparen[\S4.7]{GeckMalle}.
Thus, the proper constituents are cuspidal.
Both sign symbols are nondegenerate, so the determinant twist moves
their full-isometry parents by \citeby[Corollary~8.13]{SpinPan}.
Their restrictions to the special orthogonal group are irreducible,
and hence graph-stable.
By \citeby[Theorem~10.8]{SpinSFT}, their full-isometry extensions are
rational-valued and fixed by \(F_r\).
The anisotropic rank-one character is trivial and has this extension directly.

For a split toral endpoint, take its linear label \(\gamma\) and the
remaining cuspidal label \(\beta_0=\xi_0\) or \(\nu\xi_0\).
The latter has a rational, field-stable full-isometry extension by
\citeby[Theorem~10.8]{SpinSFT}; the spinor twist is rational and field-stable.
The regular cover coefficient is \(1\), so the two proper coefficients
at \(\gamma\boxtimes\beta_0\) sum to \(2\)
\citebyparen[Lemma~7.16(a)]{FeitMS}.
A proper similitude \(h\) of nonsquare multiplier exchanges the two
proper targets and fixes the source, as in
Lemma~\ref{spind:marking-reverse-hook}. Their coefficients are therefore \(1,1\).
Inducing the rational full-isometry source selects one extension of each
target with multiplicity \(1\).
Galois or field transport cannot exchange it with the other extension,
by uniqueness at that multiplicity. This gives the required rational,
field-stable extensions.
\end{proof}


\subsectionanchor{spind:marking-degenerate}

\begin{proposition}[Balanced active extensions]
\label{spind:marking-balanced-torus}
Let \(q=r^f\) be odd, \(p\nmid q\) an odd prime, and put
\(d=\operatorname{ord}_p(q)\), \(e=d/\gcd(d,2)\), \(t=(-1)^{d+1}\).
Let the active space \(V_A\) have \(m=w_++w_-\) marked blocks of dimension
\(2e\) and type \(t\), with \(w_+,w_-\) even.
On \(B_A=N_{\mathrm O(V_A)}(Q_A)\), take the parent \(\Pi_A\) with torus
colours \(1,\eta_T\) and half-turn invariant relative multipartitions.
Its two proper constituents extend to the proper semilinear similitude
normalizer of \(Q_A\), trivially on \(zI\) and fixed by \(\HH\).
A determinant intertwiner \(J_A\) transforms by
\(\partial(g)=\det(g)/\mu(g)^{\dim V_A/2}\).
For \(V_A=0\), take the identity module and operator.
\end{proposition}
\begin{proof}
For \(m>0\), write \(T=C_{q^e-t}\) and
\(B_A=(T\rtimes C_{2e})\wr\mathfrak S_m\).
Its similitude normalizer has torus coordinates \((\mu,(z_j)_j)\):
the paired coordinates are \(z_j,\mu/z_j\) for \(t=1\), and
\(z_j^{q^e+1}=\mu\) for \(t=-1\).
The complement consists of the same block rotations and permutations.
Choose \(\delta_j=\pm1\), in equal numbers on the negative positions \(J_-\),
and set \(\widehat\theta=\eta_T(\prod_{j\in J_-}z_j^{\delta_j})\).
The exponent sum is zero, so the argument has norm \(1\) in the negative
case and \(\widehat\theta(zI)=1\) in either case.
Changing the balanced signs changes the argument by a square.
Thus, marked permutations preserve \(\widehat\theta\); a marked rotation
changes it by \(\eta_q(\mu)\) precisely when its determinant is \(-1\).
These assertions use the block reflection computation of
Proposition~\ref{spind:marked-block-similitude} and allow \(p\mid q-1\):
the quadratic character is trivial on the odd-order torus subgroup.

Let \(W_\pm=C_{2e}\wr\mathfrak S_{w_\pm}\), and let \(V_\pm\) be their
cyclic-character and Specht models, with the spinor convention on the
negative complement. The half-turn on paired equal Specht factors gives
involutions \(J_\pm\) for the determinant characters \(\epsilon_\pm\),
over \(K=\Q(\zeta_{2e})\).
If \(w_->0\), the inertia of \(\widehat\theta\) is
\(T^\sharp\rtimes(W_+\times\ker\epsilon_-)\).
Induce \(\widehat\theta\otimes V_+\otimes V_-^+\), where \(V_-^+\) is a
\(J_-\)-eigenspace. Index-two Clifford theory gives one double coset on
restriction to \(B_A\), and the resulting irreducible character restricts
to \(\Pi_A\).
On the source, \(\partial=\epsilon_+\); hence
\(J^\sharp f(g)=\partial(g)J_+f(g)\) is a determinant intertwiner.
Its two eigenspaces extend the proper constituents.
For \(w_+=0\), take \(J_+=1\).
For \(w_-=0\), extend the unmarked model trivially across \(T^\sharp\)
and use the same formula. All these modules are over \(K\).

Represent block Frobenius by a prime-field signed permutation \(v\).
Since \(m\) is even, \(\det(v)=1\), also for negative blocks.
Lang transport therefore gives a field lift \(F_0\) with
\(F_0^f=v^{-1}\), acting by \(r\)-th powers on the torus and fixing
the complement representatives.
The uniform rotation \(v^{-1}\) is central on the relative label,
has order dividing \(d=\operatorname{ord}_p(q)\), and has even marked parity.
It consequently acts by a scalar \(z\in\mu_d\) on the extended model.
Put \(k=\operatorname{ord}_p(r)\). Since \((\mu_k)^f=\mu_d\), choose
\(A\in\mu_k\) with \(A^f=z\).
The operator \(AI\) defines the field lift and preserves both
\(J^\sharp\)-eigenspaces. The field lift is proper, so the same
\(\partial\)-transformation holds on the semilinear group.
Finally, \(2e,k\mid p-1\); the models and their field scalars are fixed
by \(\HH\), and central scalars act by \(1\).
\end{proof}

\subsectionanchor{spind:marking-degenerate-fields}
\begin{proposition}[The proper degenerate sources]
\label{spind:marking-double-triples}
Let \(q=r^f\) be odd and \(V=Y_+\perp Y_-\), with rational split sign spaces of positive even
ranks, and let both labels \(\Lambda_+,\Lambda_-\) be degenerate.
The proper characters over these labels have rational-valued extensions
to \(\mathrm{GSO}(V)\rtimes\langle F_r\rangle\), trivial on scalar matrices.
An improper isometry on \(Y_+\) exchanges the two proper characters.
\end{proposition}
\begin{proof}
Write \(H=\mathrm{GSO}(V)\), \(S=\mathrm{SO}(V)\).
On its split Borel torus take
\(\widetilde\theta=\eta_q(\prod_{j\in Y_-}z_j)\), with multiplier value \(1\).
The negative rank is even, so \(\widetilde\theta(zI)=1\), and the dual
lift has order \(2\).
The degenerate Weyl labels are principal, so the required regular parents
occur in \(Y=\operatorname{Ind}_{B_H}^H\widetilde\theta\)
\citebyparen[Theorem~3.2.7]{GeckMalle}.
They are rational-valued by \citeby[Theorem~5.1]{SVJordan}, since the
semisimple lift has order \(2\) and the classical unipotent labels are rational.
On a positive torus coordinate, the dual graph map is
\((s_i,z)\mapsto(s_i^{-1},zs_i)\); since \(s_i=1\), it fixes this lift.
It exchanges the degenerate signs on \(Y_+\)
\citebyparen[Theorem~6.2]{SpinSFTV}.
Thus, it moves the proper character on \(S\).
By \citeby[Theorem~A(iii)]{SpinSFT}, that character is diagonal-invariant;
Clifford theory for cyclic \(H/S\) gives irreducible restriction of the parent.

The field map acts on \(Y\) over \(\Q\).
A supporting double-coset kernel is determined by its value at the
prime-field representative \(w\), so its normalization to \(1\) is field-fixed.
Hence, \(F_r\) fixes the endomorphism algebra pointwise.
On the rational isotypic component \(e_\rho Y=V_\rho\otimes L\), its
operator is \(A\otimes I_L\), with \(A^f=I\).
Its character is \(\dim(L)\widehat\rho\); rationality of the isotypic
component implies rationality of the extension \(\widehat\rho\).
The Borel source is trivial on scalar matrices, so is this extension.
Restriction to \(S\) and the chosen field lift gives the asserted extensions.
The same graph action exchanges their proper labels.
\end{proof}


\subsectionanchor{spind:involution-rational-domain}
Let \(X=\operatorname{Spin}_{2n}^{\epsilon}(q)\), where \(q=r^f\)
is odd and \(n\ge5\). Let \(p\ne r\) be an odd prime dividing \(|X|\).
Then, we put \(d=\operatorname{ord}_p(q)\), \(e=\operatorname{ord}_p(q^2)\)
and \(q^e\equiv t\bmod p\) with \(t=\pm1\).
In a rational class \(s\) of type \(I(a,b)\), \(1\le a<b\) and \(a+b=n\).
Thus, we find \(F^*(t_s)=t_s\) for a natural lift \(t_s\), since \(-t_s\)
has ranks \(b,a\) at \(1,-1\).
We fix \(Y_+\) of rank \(n_+=a\) and \(Y_-\) of rank \(n_-=b\),
with types \(\epsilon_+,\epsilon_-\).
By Witt's theorem, \(Y_+\perp Y_-\) is determined up to isometry
by \(n_i,\epsilon_i\) for \(i=+,-\).
A reflection in either \(Y_i\) corrects the determinant to \(1\).
Scaling the form on \(Y_i\) by \(\mu\) changes its
determinant by \(\mu^{2n_i}\), so the types \(\epsilon_i\)
are invariant under projective conjugation of \(t_s\).

\begin{lemma}[The degree test for \(I(a,b)\)]
\label{spind:involution-rational-cut}\leavevmode\hypertarget{work-D605}{}
For \(i=+,-\), we put \(w_i=m(n_i,\epsilon_i)\) count the
rank-\(e\) blocks of type \(t\) in
{\rm Section~\ref{sec:orthogonal-symbol-quotients}}.
Accordingly, let \(U_i\) have rank \(r_i=n_i-ew_i\) and type \(\delta_i=\epsilon_i t^{w_i}\),
and put \(U=U_+\perp U_-\).
Then, \(\mathcal E(X,s)\cap\Irr_{p'}(X)\ne\varnothing\) precisely when
\(w_++w_-\) has no base-\(p\) carry and either \(r_++r_-<e\)
or \(r_++r_-=e\) with \(\delta_+\delta_-=-t\).
When \(s\) meets both tests, the possible \(\xi_i\) on \(Y_i\)
are exactly the unipotent characters with \(p\nmid\xi_i(1)\).
Each ordered symbol for \(\xi_i\) has an ordered core on \(U_i\)
and a quotient tower of size \(w_i\) and \(p'\)-degree.
\end{lemma}
\begin{proof}
\(0\le r_i<e\) except when \(e\mid n_i\)
and \(\epsilon_i\ne t^{n_i/e}\).
Then, \(r_i=e\) and \(\delta_i=-t\).
If \(r_i=0\), \(\delta_i=1\).
Thus, \(p\nmid|\mathrm O(U_i)|\).
By the orthogonal order formula \citebyparen{ExcCarter},
\(p\nmid|\mathrm O(U)|\) precisely under the stated test on \(r_i,\delta_i\).
Then, \(m=w_++w_-\) counts the rank-\(e\) blocks of type \(t\)
in the ambient space. With \(\ell=v_p(q^e-t)\), the ambient valuation is
\(m\ell+v_p(m!)\), so the centralizer index has valuation \(v_p\binom{m}{w_+}\).
Thus, Kummer's theorem gives \(p\nmid\binom m{w_+}\) precisely when \(w_++w_-\) has no carry.
If \(U\) has \(j>0\) further blocks of rank \(e\) and type \(t\),
then the ambient valuation increases by \(j\ell+v_p((m+j)!/m!)>0\).
The component group at \(s\) and the isogeny kernel both have \(2\)-power order.
Consequently, for \(\chi\in\mathcal E(X,s)\), the Jordan degree formula \citeby[Proposition~11.5.6]{ExcDM}
gives \(p\nmid\chi(1)\) exactly when the index has \(p'\)-order and
\(p\nmid\xi_i(1)\) for both \(i\).
In particular, \((\xi_+,\xi_-)=(1,1)\) suffices for nonemptiness.

The symbol for \(\xi_i\) has weight \(w_i\) and a quotient of \(p'\)-degree by \textup{Lemma~\ref{spind:equal-quotient-degree}}.
The core \(\Lambda_i^0\) on \(U_i\) has rank \(r_i\) and type \(\delta_i\).
Conversely, each symbol on \(U_i\) has weight \(0\) by
\textup{Lemma~\ref{spind:equal-quotient-degree}}.
Choose reduced rows \(A_i,B_i\) and a common shift \(h\) with fixed residue modulo \(2e\).
A further shift by \(2e\) adds initial beads to \(A_i,B_i\) and leaves
the partitions on the \(2e\) runners fixed.
Thus, any tuple \((\pi_j)_j\) of weight \(w_i\) fits for large \(h\).
The runners are ordinary for \(t=1\) and alternate rows for \(t=-1\)
as in \textup{Section~\ref{sec:orthogonal-symbol-quotients}}, also at \(r_i=0\).
Row exchange transposes \((A_i,B_i)\) and acts by \(j\mapsto j+e\bmod 2e\).
Thus, the symbol for \(\xi_i\) is degenerate exactly when \((A_i,B_i)\)
and the quotient tuple \((\pi_j)_j\) are fixed by row exchange.
For \(e=1\), the same two-runner packing and row exchange remain inverse.
\end{proof}

\begin{lemma}[Rational residual characters]
\label{spind:involution-residual-rational}\leavevmode\hypertarget{work-D606}{}
Let \(O_0=\mathrm O(U)\), \(S_0=\mathrm{SO}(U)\), and let
\(t_U\) have eigenvalues \(1,-1\) on \(U_+,U_-\), respectively.
Then, the \(O_0\)-parents of the rational \(t_U\)-series correspond to the ordered cores \((\Lambda_+^0,\Lambda_-^0)\)
on \(U_+,U_-\), with \(\det\) transposing both.
Each parent \(\rho\) satisfies \(\rho(g)\in\Q\) for \(g\in O_0\).
\end{lemma}
\begin{proof}
The full-isometry Jordan map accounts for the index \(2\) of \(S_0\); at \(t_U\), its centralizer is \(\mathrm O(U_+)\times\mathrm O(U_-)\), and \(\det\) corresponds to \(\det_+\det_-\) \citebyparen[Propositions~6.1--6.2]{MarkingVinroot}.
Thus, \(\rho\det\) transposes both sign symbols.
For noncentral \(t_U\), every proper constituent \(\chi\) is rational by \citeby[Theorem~A(i)]{SpinSFT}; at \(t_U=\pm I_U\), it is unipotent or its rational spinor twist.
If \(\chi^\gamma\ne\chi\), its induced parent is therefore rational.
Otherwise, the two extensions differ by \(\det\), so it suffices to obtain one rational extension.

At a central parameter, a nondegenerate unipotent label has ordinary hooks from a cuspidal or split toral endpoint.
The cuspidal extension is rational by \citeby[Theorem~10.8]{SpinSFT}, and the split toral source is trivial.
Each line induction has coefficient \(1\) and hence selects a unique extension, preserving rationality.
This is the one-factor hook argument in Lemma~\ref{spind:marking-reverse-hook}; at \(-I_U\), tensor with the rational spinor character \(\nu\).

Suppose that both sign spaces are nonzero and both symbols are nondegenerate.
By Lemma~\ref{spind:marking-reverse-hook}, ordinary hooks reduce the pair to cuspidal endpoints, including \(1\) on \(\mathrm{SO}_2^-(q)\), or to a split toral endpoint.
Lemma~\ref{spind:marking-cusp-field} supplies the rational full-isometry sources in either case and the coefficient \(1\) at the split toral step.
The rationality-preserving assertion of Lemma~\ref{spind:marking-reverse-hook} then gives the required extension along the whole path, including equal sign ranks.

If exactly one symbol is degenerate, take it to be the negative label after the twist by \(\nu\), and choose a maximal singular \(E\subset U_-\).
Induce the rational source \((\eta_q\circ\det)U_{2\lambda}\) on \(\mathrm{GL}(E)\) with the rational extension \(\widehat\xi_+\) already obtained on \(U_+\).
For the resulting character \(Y\), \hyperref[eq:orthogonal-folded-multiplicity]{the flag formula} gives
\(\langle Y|_{\Omega(U)},\chi_B\rangle=[s_{2\lambda}]s_\lambda^2=1\).
Thus, \(Y\) contains a unique extension of the proper target, and it is rational.
If both symbols are degenerate, both sign spaces are split and Proposition~\ref{spind:marking-double-triples} gives \(\chi^\gamma\ne\chi\), also at equal ranks with the fixed lift \(t_U\).
This is the induced case already treated.
\end{proof}


\subsectionanchor{spind:involution-isometric-parents}

\begin{proposition}[The twists at equal ranks]
\label{spind:isometric-parent-actions}
Let \(q=r^f\) be odd, and let \(p\nmid q\) be an odd prime.
Let \(V=Y_+\perp Y_-\), with rational isometric sign spaces of rank \(a\),
and put \(t=I_{Y_+}\perp(-I_{Y_-})\).
Use the marked toral base \(Q\), and put
\(B=B_Q=N_{\mathrm O(V)}(\overline Q)\), \(M_0=B\cap\Omega(V)\).
The \(p'\)-parents \(\rho\) of the \(t\)-series on \(\mathrm O(V)\) and
the local parents \(\Pi\) of the two corresponding torus colours on \(B\)
are paired by their ordered cores and ordinary \(2e\)-quotients.
Their twists are
\(D(\Lambda_+,\Lambda_-)=(\Lambda_+^{\mathsf t},\Lambda_-^{\mathsf t})\)
for \(\det\), and
\(T(\Lambda_+,\Lambda_-)=(\Lambda_-,\Lambda_+)\) for \(\nu\).
Their scalars at \(-I\) agree.
If \(\Lambda_+\notin\{\Lambda_-,\Lambda_-^{\mathsf t}\}\), their constituents
on \(\Omega(V),M_0\) admit an \(\HH\)-equivariant pairing.
The inflated pairs have equal central characters on \(\Z(X)\).
\end{proposition}
\begin{proof}
Put \(a=ew+r_0\), with core spaces \(U_+,U_-\) and \(U=U_+\perp U_-\).
The degree and residue tests are Lemma~\ref{spind:involution-rational-cut}.
On each sign colour, unpack \(\Lambda_i\) into its ordered core
\(C_i\) and \(2e\)-multipartition \(\boldsymbol\lambda_i\).
The latter gives the usual induced tensor of cyclic characters and
rational Specht modules on \(C_{2e}\wr\mathfrak S_w\).
Take torus colour \(1\) on the positive factor; on the negative factor,
twist the same construction by its spinor character \(\nu_-\).
Use the residual parent over \((C_+,C_-)\), and induce from the
stabilizer of the two torus colours in \(B\).
This constructs \(\Pi\) from \(\rho\), and inverse packing recovers \(\rho\).
The multinomial and Specht degree formulas give the same \(p'\)-cut as
Lemma~\ref{spind:equal-quotient-degree}.
Rank-one cores use the toral convention of Lemma~\ref{spind:equal-rank-one}.

The Jordan maps of \citeby[Theorem~8.12 and Corollaries~8.13--8.14]{SpinPan}
give \(D,T\) on the global parents and residual cores.
Locally, the half-turn \(j\mapsto j+e\) on the cyclic labels gives \(D\).
Matching the two colours and using \(\nu_-^2=1\) gives \(T\).
A nonsquare rescaling transposes the negative symbol: for
\(L(\Lambda_+,\Lambda_-)=(\Lambda_+,\Lambda_-^{\mathsf t})\),
\(LDL=D\) and \(LTL=DT\), in agreement with
\(\nu\mapsto\nu\det\) under rescaling.
The global scalar at \(-I\) is \(\epsilon_-\eta_q(-1)^a\)
\citebyparen[Proposition~2.7(i)]{SpinSFT}.
Locally it is
\((\delta_-\eta_q(-1)^{r_0})(\tau\eta_q(-1)^e)^w\),
which is the same scalar since \(\delta_-\tau^w=\epsilon_-\) and \(r_0+ew=a\).

For distinct unordered symbols, the twist stabilizer is \(1\) or
\(\langle\det\rangle\).
By \citeby[Lemma~5.2]{IsaacsCT}, restriction to the joint kernel of
\(\det,\nu\) has squared norm \(1\) or \(2\), respectively, and hence
multiplicity \(1\).
The global constituents on \(\mathrm{SO}(V)\) are rational-valued by
\citeby[Theorem~A(i)]{SpinSFT}; the spinor twist moves their unordered
labels, so their restrictions to \(\Omega(V)\) remain irreducible.
The active module is defined over \(K=\Q(\zeta_{2e})\), and the residual
parent is rational-valued by Lemma~\ref{spind:involution-residual-rational}.
If \(\det\) fixes it, both original symbols and their cores are degenerate.
The half-turn pairs equal Specht factors and gives a \(K\)-defined
involution on the active module. Tensor it with the rational difference
of the two residual \(\mathrm{SO}(U)\)-idempotents, or with \(1\) if \(U=0\).
Galois transports of the residual parent preserve these idempotents,
so preserve the two eigenspaces, which give the constituents on \(M_0\).
Since \(2e\mid p-1\), both are \(\HH\)-fixed, as are the constituents
when the twist stabilizer is trivial.
The common scalar at \(-I\), and the trivial action of \(z_0\), give
all required central scalars after inflation.
\end{proof}

For \(\rho\) in \(\mathcal L_{t_s},\mathcal L_{t_U}\), the proof of
\textup{Lemma~\ref{spind:involution-residual-rational}} gives \(\rho(g)\in\Q\) on \(\mathrm O(V)\) or \(\mathrm O(U)\). Thus, we find \(\rho^\sigma=\rho\) for \(\sigma\in\HH\). Suppose that \(\widehat\rho\) extends \(\rho\) to the field overgroup \(A_\rho\), with ordinary isometry group \(H\). By \citeby[Corollary~6.17]{IsaacsCT},
\(\widehat\rho^\sigma=\widehat\rho\lambda_\sigma,\; \lambda_\sigma\in\Irr(A_\rho/H),\; \lambda_\sigma(1)=1.\)
Thus, the multiplier at \(x\in A_\rho\) is \(\lambda_\sigma(xH)\).

\subsectionanchor{spind:isometric-coincident-flags}

\begin{lemma}[The flag for a principal symbol]
\label{spind:isometric-principal-flag}\leavevmode\hypertarget{work-D614}{}
For equal unordered symbols \(\Lambda\), the orbit of \(\rho\) matches that of \(\Pi\)
by {\rm Proposition~\ref{spind:isometric-parent-actions}}.
Thus, the stabilizers of \(\rho,\Pi\) in \(\Irr(\Delta)\) contain \(\nu\) or \(\nu\det\).
We determine how \(\sigma\in\HH\) permutes the constituents of \(\rho|_{\Omega(V)}\)
and \(\Pi|_{M_0}\).
Suppose that both split spaces \(Y_i\) of rank \(a\) have principal symbol
\(\Lambda\) with unordered bipartition \((u,v)\).
Put \(\tau_i=u_i+v_i\), with missing parts equal to \(0\).
If \(u\ne v\), we have that each parent \(\rho\) on \(\mathrm O(V)\) has two constituents
on \(\Omega(V)\), with permutation sign \(\eta_q(b_\sigma)^a\) for
\(\sigma(\zeta_r)=\zeta_r^{b_\sigma}\).
If \(u=v\), we have that each \(\rho|_{\Omega(V)}\) has \(4\) distinct constituents with values in \(\Q\).
\end{lemma}
\begin{proof}
First, choose a maximal singular \(E\) of dimension \(2a\).
Its stabilizer \(P_E=L R_u\) in \(\mathrm O_{4a}^+(q)\) lies in \(\mathrm{SO}(V)\),
with \(L=\mathrm{GL}_{2a}(q)\).
Let \(\xi\in\Irr(L)\) have dual eigenvalues \(1,-1\), each with multiplicity \(a\)
and partition \(\tau\).
Thus, \(\xi\) has values in \(\Q\) and we inflate it across \(R_u\).
To compute \(\langle\rho|_{P_E},\xi\rangle\), take \(\widetilde P_E\le\mathrm{GSO}(V)\)
a Siegel parabolic. On its Levi \(L\times\F_q^\times\), we extend \(\xi\) by \(1\)
on the multiplier coordinate \(\F_q^\times\).
Since \(\widetilde P_E\mathrm{SO}(V)=\mathrm{GSO}(V)\),
\citeby[Problem~5.2]{IsaacsCT} gives a single induction from \(P_E\). By \citeby[Theorem~3.2.7]{GeckMalle}, each factor \(Y_i\)
has the branching coefficient from \(W(D_a)\) to \(\mathfrak S_a\).
For the \(W(B_a)\)-label \((u,v)\), the branching polynomial is \(s_us_v\).
Consequently, at \(\tau=u+v\) \([s_\tau]s_us_v=1\).
Thus, for \(u\ne v\), the irreducible restriction to \(W(D_a)\)
has coefficient \(1\) for either inclusion of \(\mathfrak S_a\).
The regular parent restricts to \(\chi_0+\chi_1\) on \(\mathrm{SO}(V)\).
Consequently, \(\langle\rho|_{P_E},\xi\rangle=1\) for each full parent \(\rho\).
If \(u=v\), the \(W(B_a)\)-label restricts to \(D_u^++D_u^-\) on \(W(D_a)\)
by \citeby[Lemma~7.19]{FeitMS}.
Thus, for either inclusion of \(\mathfrak S_a\), the coefficients at \(D_u^\pm\) sum to \(1\).
The product over \(Y_+,Y_-\) also gives \(1\).
In the component notation of \citeby[Lemma~7.16]{FeitMS}, only \(1,k\)
fix the source series at \(E\) for the regular lift \(\widetilde t_s\).
Two regular parents \(\widetilde\rho,\widetilde\rho'\) have equal irreducible restrictions to \(\mathrm{SO}(V)\)
precisely under simultaneous sign change \((+,+)\leftrightarrow(-,-)\)
or \((+,-)\leftrightarrow(-,+)\).
Thus, the branches of \(\rho|_{\mathrm{SO}(V)}\) account for the coefficient \(1\).

Since \(R_u\) has odd order, it lies in \(\Omega(V)\).
On \(L\), the spinor character is \(\eta_q\circ\det\).
Thus, \(P_E\cap\Omega(V)=L_0R_u\) with \(L_0=\ker(\eta_q\circ\det)\).
Among the determinant twists of \(\xi\), the stabilizer consists of
\(1,\eta_q\circ\det\), since the dual eigenvalues are exactly \(1,-1\)
with equal labels \(\tau\). Consequently, the constituents of \(\xi|_{L_0}\)
are distinct \(\beta_1,\beta_2\), and each induces to \(\xi\).
By \citeby[Lemma~5.2]{IsaacsCT}, each \(\beta_i\) occurs with multiplicity \(1\) on \(L_0R_u\)
in \(\rho|_{L_0R_u}\). The restrictions \(\beta_i|_{\mathrm{SL}_{2a}(q)}\)
are irreducible and distinct, since \(\xi|_{\mathrm{SL}_{2a}(q)}\)
also has two constituents of multiplicity \(1\).
By \citeby[Theorem~6.1 and Remark~6.2]{SFV}, each \(\beta_i|_{\mathrm{SL}_{2a}(q)}\)
has field \(\Q\) unless \(q\) is nonsquare and \((2a)_2\mid q-1\)
with \(\xi\) fixed by a twist of order \((2a)_2\).
Since the stabilizing group has order \(2\), the exceptional case is \(2\nmid fa\) for \(q=r^f\).
Then, we obtain the field \(\Q(\sqrt{(-1)^{(r-1)/2}r})\).
Thus, the permutation of \(\beta_1,\beta_2\) under \(\sigma\) has sign
\((b_\sigma/r)^{fa}=\eta_q(b_\sigma)^a\).

If \(u\ne v\), the stabilizer of \(\rho\) is generated by
\(\lambda=\nu\) or \(\nu\det\) by \textup{Proposition~\ref{spind:isometric-parent-actions}}.
Thus, \(\rho|_{\Omega(V)}=\chi_1+\chi_2\) with inertia group \(\ker\lambda\)
in \(\mathrm O(V)\), by \citeby[Theorem~6.11]{IsaacsCT}.
An element \(g\in L\) of nonsquare determinant satisfies \(\lambda(g)=-1\).
Thus, \(\chi_1^g=\chi_2\) and \(\beta_1^g=\beta_2\).
Consequently, the multiplicities \(1\) at \(\beta_1,\beta_2\) give
the permutation sign \(\eta_q(b_\sigma)^a\) on \(\rho|_{\Omega(V)}\).
If \(u=v\), all four twists fix \(\rho\).
Thus, \(\|\rho|_{\Omega(V)}\|^2=4\).
By Clifford homogeneity, the coefficient \(1\) at \(\beta_1\) excludes multiplicity \(2\)
on \(\Omega(V)\). Thus, \(\rho|_{\Omega(V)}\) has \(4\) distinct constituents.
Exactly one constituent \(\chi_1\) contains \(\beta_1\) on \(L_0R_u\).
Since \(a=2|u|\) is even, \(\beta_1\) has values in \(\Q\).
\(\rho\) has values in \(\Q\) by
\textup{Lemma~\ref{spind:involution-residual-rational}}.
Thus, \(\chi_1\) and its \(3\) conjugates under \(\mathrm O(V)\) have values in \(\Q\).
\end{proof}

\begin{lemma}[The local square]
\label{spind:isometric-active-square}\leavevmode\hypertarget{work-D615}{}
Let both active spaces \(W_i\) have weight \(w\) and rank \(h=ew\).
Suppose that \(\Lambda_-\) is the \(i\)-th transpose of \(\Lambda_+\),
where \(i\in\{0,1\}\). Then, for \(\lambda=\nu\det^i\), the active model has a \(\lambda\)-intertwiner \(J_A\) over \(K=\Q(\zeta_{p-1})\)
with
\(J_A^2=c_A=t^w\eta_q(-1)^h.\)
Given \(\sigma\in\HH\), we have that the sign on \(J_A/\sqrt{c_A}\) is \(\eta_q(b_\sigma)^h\).
\end{lemma}
\begin{proof}
First, the colour stabilizer is \(H\le B_A/Q\).
Match the \(w\) individual blocks of each colour in \(B_Q\).
Thus, \(s_A\) exchanges the matched orbits and \(s_A^2=1\).
On \(H\), the source model is \(V_1\boxtimes(V_1\otimes\nu_-\det_-^i)\)
over \(K\): its cyclic characters have orders dividing \(2e\), and its Specht matrices are rational.
Thus, the flip \(A\) has \(A^2=I\) and
\(A\rho_H(x)=\lambda(x)\rho_H(s_A^{-1}xs_A)A\) for \(x\in H\),
on the tensor \(\rho_H\).
Consequently, on \(\operatorname{Ind}_{H}^{B_A/Q}\rho_H\),
\(J_A(g\otimes v)=\lambda(g)g s_A\otimes Av\)
is well defined and implements \(\lambda\).
\(J_A^2=\lambda(s_A)\).
The \(-1\)-space of \(s_A\) is the antidiagonal subspace for \(W_+\),
of dimension \(2h\) with its form multiplied by \(2\).
Thus, \(\det(s_A)=1\), \(J_A/\sqrt{c_A}\) has sign \(\eta_q(b_\sigma)^h\).
By the reflection formula \citebyparen[\S24.i]{MilneClifford},
\(\nu(s_A)=t^w\eta_q(-1)^h\), also at \(h=0\).

On the prime-to-\(p\) roots involved, we write \(\sigma\) as the \(p^j\)-power.
Then, \(\sigma(\sqrt{c_A})/\sqrt{c_A}=c_A^{j(p-1)/2}\)
since \(c_A=\pm1\).
\((q/p)^h=(q^e/p)^w=(t/p)^w\) in Legendre symbols.
By quadratic reciprocity, \((p/r)^{fh}=(q/p)^h(-1)^{((p-1)/2)((r-1)/2)fh}\), which equals \((t^w\eta_q(-1)^h)^{(p-1)/2}\).
Thus, \(b_\sigma\equiv p^j\bmod r\) gives \(c_A^{j(p-1)/2}=\eta_q(b_\sigma)^h\).
Since \(J_A\) is over \(K\), \(J_A/\sqrt{c_A}\) has sign \(\eta_q(b_\sigma)^h\).
\end{proof}

\begin{proposition}[Four constituents at equal rows]
\label{spind:isometric-four}\leavevmode\hypertarget{work-D616}{}
Suppose that the common symbol \(\Lambda\) is eligible and degenerate.
Then, each \(\rho|_{\Omega(V)}\) and \(\Pi|_{M_0}\) has four distinct
\(\HH\)-fixed constituents. The paired inflations to \(X,M\) have equal
central characters on \(\Z(X)\), including when \(U\ne0\).
\end{proposition}
\begin{proof}
Since \(\Lambda,\Lambda^0\) have equal rows, \(Y_i,U_i\) are split
with even ranks \(a,r_0\).
Thus, \(W_i\) is split of even rank \(h\), and \(c_A=1\) with \(i=0\)
in \textup{Lemma~\ref{spind:isometric-active-square}}.
On \(\Pi_A\), define \(D_A\) by the half-turn \(j\mapsto j+e\) on cyclic labels, flipping the paired equal Specht factors and the induced coset basis. This is a \(K\)-defined involution for \(\det\).
The operators on \(V_1\) in both factors coincide, so \(D_AA=AD_A\).
\(\det(s_A)=1\) gives \(D_AJ_A=J_AD_A\) after induction.
Both \(D_A,J_A\) are involutions over \(K\).

If \(U\ne0\), by \textup{Lemma~\ref{spind:isometric-principal-flag}},
\(\Theta_0|_{\Omega(U)}\) has four constituents with values in \(\Q\).
\(\Delta\) acts regularly on the \(4\) characters.
Choose a constituent \(\theta\) and let \(e_{\theta^c}\) be the
central idempotent of \(\Q[\Omega(U)]\) at \(\theta^c\) for \(c\in\Delta\).
For \(\mu=\det,\nu\), put \(J_{\mu,0}=\sum_{c\in\Delta}\mu(c)e_{\theta^c}\).
Thus, \(J_{\det,0},J_{\nu,0}\) are involutions on \(\Theta_0\) with \(J_{\det,0}J_{\nu,0}=J_{\nu,0}J_{\det,0}\)
for \(\det,\nu\), respectively.
If \(U=0\), we set \(J_{\mu,0}=I\).
On \(\Pi\), the operators \(D=D_A\otimes J_{\det,0}\) and \(J=J_A\otimes J_{\nu,0}\) satisfy \(DJ=JD\).
Each \(g\in B\) acts on eigenvalues by \((u,v)\mapsto(u\det(g),v\nu(g))\).
Thus, the map \(B\twoheadrightarrow\Delta\) gives \(4\) nonzero joint eigenspaces.
By \citeby[Lemma~5.2]{IsaacsCT}, \(\|\Pi|_{M_0}\|^2=4\).
Consequently, the \(4\) eigenspaces give distinct \(\psi_i\in\Irr(M_0)\).
Since \(D_A,J_A\) are over \(K\) and \(J_{\mu,0}\) comes from \(\Q[\Omega(U)]\),
\(\psi_i^\sigma=\psi_i\) for \(\sigma\in\HH\).
Since equal rows give principal \(\Lambda\), by \textup{Lemma~\ref{spind:isometric-principal-flag}}, we obtain the \(4\) fixed constituents on \(\Omega(V)\).
The parents \(\rho,\Pi\) match by \textup{Proposition~\ref{spind:isometric-parent-actions}},
and their central scalars agree by Proposition~\ref{spind:isometric-parent-actions}.
\end{proof}


\subsectionanchor{spind:isometric-complete-sign}
\leavevmode\hypertarget{work-D617}{}
If \(t=1\), we have that each \(e\)-hook lies in one row of \(\Lambda=(A,B)\). On a row \(D\in\{A,B\}\), the hook replaces \(D\) by
\(D'=(D\setminus\{x\})\cup\{x-e\},\; x\in D,\; x-e\ge0,\; x-e\notin D.\) Thus, the core \(\Lambda^0\) consists of the two \(e\)-cores of \(A,B\). If \(w\) hooks give \(\Lambda^0\), we find \(\operatorname{rk}\Lambda-\operatorname{rk}\Lambda^0=ew\). In particular, a principal \(\Lambda\) has principal core \(\Lambda^0\).

\leavevmode\hypertarget{work-D621}{}
If \(F^*\) swaps the geometric sign spaces \(Y_+,Y_-\), then
by \citeby[(7.17)]{FeitMS}, we obtain one factor \(\mathrm{SO}_{2a}^{\epsilon}(q^2)\)
in the centralizer at \(s\). By the order formulas \citebyparen{ExcCarter},
\(q^{2a}-\epsilon\) and \(q^{4j}-1\) for \(1\le j<a\) cancel.
Thus, the index at \(s\) has valuation \(v_p(\prod_{j=1}^{a}(q^{4j-2}-1))\).
If \(e\) is even, it divides no index \(2j-1\).
If \(2\nmid e\), we have that the case \(c=0\) is excluded by \textup{Proposition~\ref{spind:exchanged-inverse}}.
Thus, \(\mathcal E(X,s)\cap\Irr_{p'}(X)\ne\varnothing\) exactly when \(2\mid e\), or \(4\mid d\).
At \(2\mid e\), we have that the label \(1\) gives a character of \(p'\)-degree by
\citeby[Proposition~11.5.6]{ExcDM}.
\textup{Lemma~\ref{spind:faithful-sign}} gives \(\chi(z_0)=-\chi(1)\).
The inverse in \textup{Proposition~\ref{spind:exchanged-inverse}} is on \(\N_X(Q)\)
for the characteristic toral base \(Q\).
\(\N_X(P)\) includes \(K_j\) on the Sylow orbits.


\subsectionanchor{spind:natural-two-normalizers}
\begin{proposition}[The natural torus normalizer]
\label{spind:toral-natural-normalizer}
Let \(X=\operatorname{Spin}_{2n}^{\epsilon}(q)\), with \(n\ge5\), \(q\) odd,
and \(p\mid |X|\) odd with \(p\nmid q\).
Put \(d=\operatorname{ord}_p(q)\), \(e=d/\gcd(d,2)\), and
\(\tau=(-1)^{d+1}\). Let \(Q\) be the marked toral base, with
\(w\) active blocks \(V_i\) of dimension \(2e\) and residual space \(V_R\).
Write \(T_b=C_{q^e-\tau}\), \(H=T_b\rtimes C_{2e}\), and
\(B_Q=N_{\mathrm O(V)}(\overline Q)\), where \(\overline Q\) is the image of \(Q\).
Then
\(B_Q=O_A\times O_R=(H\wr\mathfrak S_w)\times\mathrm O(V_R)\),
and \(N_X(Q)/\langle z_0\rangle\cong
B_Q^0:=\ker(\det|_{B_Q})\cap\ker(\nu|_{B_Q})\),
where \(\nu\) is the spinor character.
The parents of each irreducible character of \(B_Q^0\) form one orbit
under the twists \(\det,\nu\); their degrees are prime to \(p\)
exactly when the constituent degree is prime to \(p\).
On a transposition \(\pi\) of two active blocks,
\(\det(\pi)=1\) and \(\nu(\pi)=\eta_q(-1)^e\tau\).
In particular, \(\nu(\pi)=1\) on quartic blocks.
\end{proposition}
\begin{proof}
The distinct kernels of the nontrivial \(Q\)-weights distinguish the blocks
\(V_i\), while \(V^Q=V_R\).
On \(V_i\), its weight orbit has centralizer \(T_b\); the block models
of Proposition~\ref{spind:marked-block-similitude} give the field and
inversion complement \(C_{2e}\).
Thus, every normalizing isometry permutes the blocks, with arbitrary
isometry on \(V_R\), giving the stated product.
The spin map has image \(\Omega(V)=\ker\det\cap\ker\nu\) and kernel
\(\langle z_0\rangle\).
The inverse image of the odd group \(\overline Q\) has a unique Sylow
\(p\)-subgroup \(Q\): the central kernel has order \(2\), and its
Schur--Zassenhaus complements are conjugate by that kernel
\citebyparen[Theorems~3.8 and~3.12]{IsaacsFGT}.
Consequently, every element of \(N_{\Omega(V)}(\overline Q)\) lifts to
\(N_X(Q)\), giving the quotient formula.
Since \(B_Q/B_Q^0\) embeds into \(C_2^2\), Clifford theory gives the
\(p'\)-degree assertion, and
\citeby[Lemma~5.2]{IsaacsCT} gives the orbit under \(\det,\nu\).
The \(-1\)-space of \(\pi\) is an antidiagonal copy of \(V_i\), with
its form multiplied by \(2\).
Its dimension is \(2e\), so the reflection formula gives
\(\det(\pi)=1\) and \(\nu(\pi)=\eta_q(-1)^e\tau\)
\citebyparen[\S24.i]{MilneClifford}.
A quartic block has \(e\) odd and \(\tau=\eta_q(-1)\), hence spinor value \(1\).
\end{proof}
\subsection{Spin characters}
\begin{proposition}[The fourth-root parent]
\label{spind:natural-fourth-parent}\leavevmode\hypertarget{work-D644}{}
Let \(n\ge5\). By {\rm Proposition~\ref{spind:toral-natural-normalizer}}, we choose \(B_Q,B_Q^0\).
Write \(T_b=C_{q^e-\tau}\), with \(\tau\in\{1,-1\}\).
On \(\Pi\in\Irr(B_Q)\), impose \(\theta^4=1\) on each torus weight
and \(t_0^4=I\) on the residual lift \(t_0\).
Then, each constituent on \(B_Q^0\) determines both tests.
The \(p'\)-parents \(\Pi\) satisfying it correspond bijectively to \(p'\)-parents \(\rho\)
on \(\mathrm O(V)\) with natural lift \(t^4=I\).
The bijection is equivariant for \(\det,\nu\), has equal scalars at \(-I\),
and recovers the signed dimensions of \(t\).
\end{proposition}
\begin{proof}
Let \(w_+,w_-,v\) count the weights of orders \(1,2,4\), respectively.
The torus \(T_b\) has quartic weights precisely when \(e\) is odd and \(\tau=\eta_q(-1)\).
Then, inversion in \(C_{2e}\) exchanges \(\theta,\theta^{-1}\), with inertia \(C_e\).
On \(V_R\), let \(t_0\) have sign ranks \(r_\pm\), types \(\delta_\pm\) and multiplicity \(c_0\) at \(i\).
A space of rank \(0\) has type \(1\). Thus, the invariants of \(t\) are
\(a_\pm=r_\pm+ew_\pm\), \(c=c_0+ev\) and \(\epsilon_\pm=\delta_\pm\tau^{w_\pm}\).
Indeed, a sign block contributes rank \(e\) and type \(\tau\),
whereas a quartic block contributes \(e\) reciprocal pairs.
The type \(A\) factor at \(i,-i\) has sign \(\eta_q(-1)\).

Restrict \(\Pi\) to \(\prod_bT_b\times\mathrm{SO}(V_R)\) for its weights \(\theta\) and series at \(t_0\).
Cyclic torus duality gives orders \(1,2,4\).
Thus, the lift \(t\) projects to \(s\) on the spin Levi \(L\).
The twist by \(\det\) fixes \(t\) and the twist by \(\nu\) gives \(-t\).
Consequently, the tests are unchanged by both parent twists \(\det,\nu\), and descend to \(B_Q^0\) by Proposition~\ref{spind:toral-natural-normalizer}.
If \(a_++a_->0\), a reflection in \(V_+\) or \(V_-\) centralizes \(t\).
Thus, \(t^{\mathrm O(V)}=t^{\mathrm{SO}(V)}\).
The dimensions and types \((a_\pm,\epsilon_\pm),c\) determine the rational class of \(t\).
Given \(s\), we choose the orbits of \((a_\pm,\epsilon_\pm)\) under \(t\mapsto-t\).
A similitude of multiplier \(\mu\) scales each discriminant by \(\mu^{2a_\pm}\), a square.
If \(a_+=a_-=0\), Lemma~\ref{spind:rational-fourth-parents} gives the two special orthogonal classes and determinant \((-1)^n\) for inversion.
\citeby[Theorem~7.5 and Proposition~7.7]{SpinMa} gives the ordinary labels at \(s\).

\hypertarget{work-D645}{}
Take the Jordan maps \(\mathcal L_t,\mathcal L_{t_0}\) of
\citeby[Theorem~8.12 and Corollaries~8.13--8.14]{SpinPan}.
Thus, the residual symbols \(C_+,C_-\) accompany the partition \(\rho_A\) at \(i,-i\).
For rank \(0\), set \(C_\pm=\varnothing\).
On sign colours \(\pm\), take labels \(\eta_\pm\) of \(C_{2e}\wr\mathfrak S_{w_\pm}\).
On the negative group \(B_-\), define the convention by tensoring the positive construction with its spinor character \(\nu_-\).
Let \(I_A\) be the quartic inertia group.
Thus, \(\theta\) of order \(4\) extends with value \(1\) on \(C_e\) and \(\mathfrak S_v\).
Thus, the label \(\eta_A\) is an \(e\)-multipartition.
The common odd rotation \(k\) acts by \(\theta\mapsto \theta^{-1}\) and fixes \(C_e,\mathfrak S_v\) by conjugation.
Given a block swap \(\pi\), \(\nu(\pi)=1\) by \textup{Proposition~\ref{spind:toral-natural-normalizer}}.
Since \(\nu(k_b^2)=1\) for block rotations \(k_b\), inversion fixes \(\eta_A\).

Unpack \(\eta_\pm\) over \(C_\pm\) as in \textup{Lemma~\ref{spind:involution-rational-cut}}.
At \(\tau=1\), take hooks, and at \(\tau=-1\) take cohooks.
Thus, pad modulo \(2e\) with common origins.
Then, \(m\) beads with partition \(\pi\) have heights \(\pi_j+m-j\) for \(1\le j\le m\).
Thus, row exchange maps index \(u\) to \(u+e\bmod2e\) and transposes \(C_\pm\).
The twist by \(\det\) transposes both \(\Lambda_\pm\).
Thus, transposing only \(\Lambda_-\) can distinguish constituents on \(B_Q^0\).
If \(4\mid|T_b|\), unpack \(\eta_A\) over the \(e\)-core \(\rho_A\).
Otherwise, the quartic label is \(\rho_A\).

To check the cores, put \(R=r_++r_-+c_0\).
By the order formula, \(R\le e\), with type \(-\tau\) if \(R=e\).
Thus, \(r_\pm=e\) leaves no other space in \(V_R\), and an \(e\)-move would give rank \(0\)
of type \(-1\), whether it is a hook for \(\tau=1\) or a cohook for \(\tau=-1\).
If \(4\mid|T_b|\), then \(c_0=e\) would give type \(\tau^e=\tau\), contrary to type \(-\tau\).
Otherwise, the period at \(\rho_A\) is \(2e>c_0\).

With \(L=v_p(q^e-\tau)\), write \(w=w_++w_-+v\).
On \(B_Q\), the valuation is that of
\(\frac{w!}{w_+!w_-!v!}\eta_+(1)\eta_-(1)\eta_A(1)\),
since \(p\nmid|\mathrm O(V_R)|\) and the inertia indices are \(2\)-powers.
On \(\mathrm O(V)\), the formula in \textup{Proposition~\ref{spind:unequal-cut}} assigns
\(bL+v_p(b!)\) to \(b\) blocks before division by \(\eta(1)\).
Losing a block adds at least \(L\) to \(v_p(\rho(1))\), since the multinomial is integral.
Consequently, \(p'\)-degree requires the full count \(w\), no carry in \(w_++w_-+v\)
and \(p'\)-degree for \(\eta_+,\eta_-,\eta_A\).
Conversely, these tests suffice at \(R\le e\), with type \(-\tau\) at \(R=e\).
Thus, the inverse gives all \(\rho\) of \(p'\)-degree, since the remaining indices are \(2\)-powers.

By the convention at \(\nu_-\), spinor twist exchanges \((\Lambda_+,\epsilon_+),(\Lambda_-,\epsilon_-)\)
with \(\eta_A\) fixed.
Thus, the correspondence matches the \(\langle\det,\nu\rangle\)-orbits.
Put \(\epsilon_-=(-1)^{x_-}\), \(s_q=(q-1)/2\bmod2\) and \(l_q=(q^2-1)/8\bmod2\).
By \citeby[Proposition~2.7(i)]{SpinSFT}, torus evaluation gives \((-1)^{a_-s_q+x_-+c l_q}\) at \(-I\).
Each negative block contributes \(\tau\eta_q(-1)^e\), and each quartic block contributes
\((-1)^{(q^e-\tau)/4}=(-1)^{e l_q}\).
Thus, the scalar from \(t_0\) times the block contributions gives \((-1)^{a_-s_q+x_-+c l_q}\).
Since \(\Z(X)\) maps into \(\{I,-I\}\), this gives the central comparison.
\end{proof}

\begin{lemma}[Rational fourth-root parents]
\label{spind:rational-fourth-parents}
Let \(V\) have dimension \(2n\), with \(n\ge1\) and \(q\) odd.
Every full isometry parent \(\rho\in\Irr(\mathrm O(V))\) with rational natural
semisimple lift \(t\) satisfying \(t^4=I\) has values in \(\Q\).
If \(\ker(t-I)=\ker(t+I)=0\), the rational \(\mathrm O(V)\)-class of \(t\)
splits into two rational \(\mathrm{SO}(V)\)-classes.
In this case, every isometry sending \(t\) to \(-t\) has determinant \((-1)^n\).
\end{lemma}
\begin{proof}
For \(n=1\), \(\mathrm O(V)\) is dihedral. The selected parents have
linear values \(\pm1\), or torus values \(\zeta+\zeta^{-1}\) with
\(\zeta^4=1\), so are rational-valued. A torus-inverting reflection
has determinant \(-1\), giving the other assertions.
Assume henceforth that \(n\ge2\), and put
\(W=\ker(t-I)\perp\ker(t+I)\) and
\(c=(\dim V-\dim W)/2\).
If \(c=0\), Lemma~\ref{spind:involution-residual-rational} gives the claim.
Otherwise, the centralizer of \(t\) lies in the Levi dual to
\(L=\mathrm{GL}_c^{\eta_q(-1)}(q)\times\mathrm{SO}(W)\).
A constituent \(\xi\) on \(\mathrm{SO}(V)\) is the signed induction of
\(\theta(\det)u_\lambda\boxtimes\tau_W\), where \(|\theta|=4\)
and \(\tau_W\) belongs to an involution series
\citebyparen[Theorem~3.3.22]{GeckMalle}.
By \citeby[Theorem~A(i)]{SpinSFT}, \(\tau_W\) has values in \(\Q\);
central and rank-one cases are included in
Lemma~\ref{spind:involution-residual-rational}.
Thus, \(\xi\) has values in \(\Q(i)\).
If an improper isometry moves \(\xi\), then
\(\rho=\operatorname{Ind}_{\mathrm{SO}(V)}^{\mathrm O(V)}\xi\)
has values in \(\Q(i)\).
Every element of \(\mathrm O(V)\) is conjugate to its inverse by
\citeby[Lemma~4.7]{SpinReal}; hence \(\rho\) has values in
\(\Q(i)\cap\mathbb R=\Q\).
This includes \(W=0\), since \(C_{\mathrm O(V)}(t)\le\mathrm{SO}(V)\).

If \(\xi\) is graph-stable and \(W\ne0\), extend \(\tau_W\) rationally
to \(\mathrm O(W)\) by Lemma~\ref{spind:involution-residual-rational}.
A reflection on \(W\) normalizes the Levi and its geometric radical.
The virtual character \(Z\) of Lemma~\ref{spind:mixed-unitary-sign}
therefore satisfies \(Z|_{\mathrm{SO}(V)}=\pm\xi\).
Its Lefschetz trace and source values give values in \(\Q(i)\),
which are real because \(\mathrm O(V)\) is a real group.
Thus, \(Z\) is rational-valued.
The two extension coefficients \(n_+,n_-\) sum to \(\pm1\).
A Galois interchange of the extensions would force \(n_+=n_-\),
a contradiction. Both extensions are consequently rational-valued.

If \(W=0\), the centralizer of \(t\) consists of proper isometries,
so its full rational class splits into two special orthogonal classes.
For split isotropic halves, an isometry interchanging them has determinant
\((-1)^n\); in the unitary realization, conjugation on each Hermitian
line has determinant \(-1\), giving the same product.
These maps send \(t\) to \(-t=t^{-1}\).
Any two such maps differ by an element of \(C_{\mathrm O(V)}(t)\),
so their determinants agree.
\end{proof}

\subsectionanchor{spind:separated-field}
\begin{proposition}[Relative row orientations]
\label{spind:separated-field-triples}
Let \(X=\operatorname{Spin}_{2n}^{\epsilon}(q)\) with \(n\ge5\), \(q=r^f\) odd and \(p\mid|X|\) odd with \(p\ne r\). In \(\mathcal E(X,s)\), suppose that the two involution spaces \(V_\pm\) are separately rational. Let \(\Lambda_\pm=(A_\pm,B_\pm)\) with \(A_\pm\ne B_\pm\). Assume that the unordered labels \((\{A_\pm,B_\pm\},n_\pm,\epsilon_\pm)\) differ. Then, the orientations at \(p'\)-degree give the pairs \((\chi_j,\psi_j)\), \(j=0,1\), at \(N_X(Q)\). On the semilinear stabilizer \(S_j\), each pair satisfies \(\succeq_c\) of {\rm Definition~\ref{def:inductive}} for every \(f\) and \(d=\operatorname{ord}_p(q)\).
\end{proposition}
\begin{proof}
\hypertarget{work-D694}{}
Write \(V=V_+\perp V_-\) and \(U=U_+\perp U_-\) for the residue in Lemma~\ref{spind:involution-rational-cut}. At \(Q\), take the ordered arrays \(\boldsymbol\pi_\pm\) at \(1,-1\) and the parent \(\rho_U\) on \(\mathrm O(U)\) with cores \(\Lambda_\pm^0\). Consequently, the \(p'\)-degree labels are \((\Lambda_\pm^0,\boldsymbol\pi_\pm)\). The inverse \((\Lambda_\pm^0,\boldsymbol\pi_\pm)\mapsto\Lambda_\pm\) is before restriction to \(B_Q\cap\Omega(V)\). Thus, \(\Lambda_+,\Lambda_-\) distinguish the positions even if \(|\boldsymbol\pi_+|=|\boldsymbol\pi_-|\).
On a negative block \(\mathcal B_-\), extend the quadratic weight \(\vartheta_-\) by \(\nu\) on the complement, including permutations \(\pi\). If \(\eta_q(\mu(g))=-1\), the reflection formula \citeby[\S24.i]{MilneClifford} gives \(\nu(gxg^{-1})=\nu(x)\det(x)\) for \(x\) on this factor. By Proposition~\ref{spind:marked-block-similitude}, \(gxg^{-1}=x\) for \(x\in Q\) with identical coordinates on permuted blocks \(\mathcal B_-\). Thus, it gives \(j\mapsto j+e\) on \(\mathbb Z/(2e)\mathbb Z\), keeping the corresponding Specht partition \(\pi_j\). On \(U_-\), the forms \(b_-\) and \(\mu(g)b_-\) have equal discriminant class \([\det b_-]\). Thus, \(U_-\) has a similitude with multiplier \(\mu(g)\). By \citeby[Corollaries~8.3 and~8.13]{SpinPan}, it acts by \(\Lambda_-^0\mapsto (\Lambda_-^0)^{\rm T}\). Consequently, the reconstructed labels are \((\Lambda_+,\Lambda_-^{\rm T})\), including \(\Lambda_-^0\ne\varnothing\). The determinant twist gives \((\Lambda_+^{\rm T},\Lambda_-^{\rm T})\). The global actions on \(\Lambda_\pm\) are those of \citeby[Theorem~8.12 and Corollaries~8.3 and~8.13]{SpinPan}.

\hypertarget{work-D702}{}
By \citeby[Corollary~8.14]{SpinPan}, \(\nu\) swaps the labels \((\{A_\pm,B_\pm\},n_\pm,\epsilon_\pm)\). Since they differ, neither \(\nu\) nor \(d_{\mathrm O}\nu\) fixes the parent, with \(d_{\mathrm O}=\det\). \(\nu|_{\Omega(V)}=1\), so fix \((\Lambda_+,\Lambda_-)\) in that order. \(d_{\mathrm O}\) changes both rows because \(A_\pm\ne B_\pm\). By Frattini, \(\mathrm O(V)=\Omega(V)N_{\mathrm O(V)}(P)\). The wreath description of \(P\) and Lemma~\ref{spinb:charbase} give \(N_{\mathrm O(V)}(P)\le B_Q=N_{\mathrm O(V)}(Q)\). Thus, \(B_Q\) maps onto \(\mathrm O(V)/\Omega(V)\). By \citeby[Lemma~5.2]{IsaacsCT}, the restrictions to \(\Omega(V)\) and \(B_Q\cap\Omega(V)\) are irreducible. Therefore, the labels \((\Lambda_+,\Lambda_-)\) give \((\chi_0,\psi_0),(\chi_1,\psi_1)\) after simultaneous transposition. Given \(g\in\mathrm O(V)\), each pair is fixed. If \(\eta_q(\mu(g))=-1\), \(g\) exchanges the pairs.

\hypertarget{work-D697}{}
For \(W=V,U\), the full-isometry parent \(\rho_W\) is rational
by Lemma~\ref{spind:involution-residual-rational}.
The semilinear-stability argument in
Lemma~\ref{spind:common-field-character} gives
\(\rho_W^{F_W}=\rho_W\), including nonsplit forms and the
anisotropic plane with \(F_W^f:x\mapsto x^q\).
For \(W=0\), take \(\rho_W=1\).
The cyclic quotient therefore permits an extension to
\(\langle\mathrm O(W),F_W\rangle\) by
\citeby[Corollary~11.22]{IsaacsCT}.

\hypertarget{work-D695}{}
On the active blocks \(V_j\), let \(F_A\) be the \(r\)-power map. Then, \(F_A^f=v\) is the diagonal \(q\)-rotation with \(|v|\mid d\). On the relative wreath module \(M_A\), \(v\) acts centrally. Since \(v\) is uniform on cosets \(gI\), its scalar is \(z=\prod_j z_j\) for coordinate scalars \(z_j\). Thus, \(z^d=1\). On the source model, \(F_A\) fixes \(\vartheta_\pm\), the normalization by \(\nu\), the rotations \(c_j\) and the permutations \(\pi\). Thus, its matrix before imposing \(F_A^f=v\) is the identity. Put \(k=\operatorname{ord}_p(r)\). Since \(d=k/\gcd(k,f)\), we choose \(A\in\mu_k\) with \(A^f=z\). \(k\mid p-1\), so \(\mathcal H_p\) fixes \(A\) and the values in \(\mathbb Q(\zeta_{p-1})\).

If \(f\) is odd, use the rational real extensions
\(\widehat\rho_V,\widehat\rho_U\) from
Lemma~\ref{spind:mixed-unitary-sign}.
If \(f\) is even and \(d\) is odd, then \(e=d\), and every
\(e\)-hook preserves the signed defect of its symbol.
Lemma~\ref{spind:common-field-character}, at quartic partition
\(\varnothing\), gives extensions satisfying
\(\widehat\rho_V^\sigma=\widehat\rho_V\lambda_\sigma\) and
\(\widehat\rho_U^\sigma=\widehat\rho_U\lambda_\sigma\)
for the same \(\lambda_\sigma\in\Irr(C_f)\).
On the common field lift \((F_A,F_U)\), take the local operator
\(AI\otimes T_U\), where \(T_U\) represents \(F_U\).
Its \(f\)-th power represents \((v,F_U^f)\), and its coefficient
twist is \(\lambda_\sigma\), since \(A^\sigma=A\).
Replacing \(F_W\) by \(g_WF_W\) preserves that twist because
\(\lambda_\sigma(g_W)=1\).

\hypertarget{work-D701}{}
If \(d,f\) are even, by Lemma~\ref{spind:common-field-character}, we obtain \(\mathcal H_p\)-fixed extensions \(\widehat\rho_V,\widehat\rho_U\) at quartic partition \(\varnothing\). The \hyperlink{spind-fourth-cusp-field}{cuspidal normalization} holds on \(W\) with either type \(\epsilon_W\) and distinct signed defects \(d_\pm\). If \(f\) is odd, take the real extensions \(\widehat\rho_W\) above. Thus, \(A^\sigma=A\) gives \(\lambda_\sigma=1\) on both sides for even \(d\).
The square-multiplier stabilizer \(S_j\) is the image of \(\langle\mathrm O(V),F_V\rangle\) modulo \(\{\pm I\}\). An isometry representative of an automorphism stabilizing the Sylow lift \(P\) normalizes its natural image. The characteristic base of Lemma~\ref{spinb:charbase} is therefore preserved, so these representatives lie in the semilinear normalizer of \(Q\). For the section \(s\), we have \(s(x)s(y)s(xy)^{-1}\in\{\pm I\}\). By Proposition~\ref{spind:natural-fourth-parent}, the scalars at \(\pm I\) agree. Consequently, the factor sets \(\alpha,\alpha'\) and centralizing scalars from \(s\) agree. Since the twists \(\lambda_\sigma\) agree, the coefficient functions \(\mu_{x,\sigma},\mu'_{x,\sigma}\) agree, also after a common correction \(x\in\mathrm O(V)\). Finally, \(g\) with \(\eta_q(\mu(g))=-1\) takes the comparison for \((\chi_0,\psi_0)\) to \((\chi_1,\psi_1)\).
\end{proof}

\subsectionanchor{spind:separated-assembly}
\begin{theorem}[Separately rational involutions]
\label{spind:separated-all}\leavevmode\hypertarget{work-D706}{}
Take \(X,q,p,Q\) as in {\rm Proposition~\ref{spind:separated-field-triples}}. Suppose that \(V_+,V_-\) are separately rational. Then, on \(\mathcal E(X,s)_{p'}\) the comparison at \(N_X(Q)\) satisfies \(\succeq_c\) of {\rm Definition~\ref{def:inductive}} at each pair \((\chi,\psi)\) for every \(f\).
\end{theorem}
\begin{proof}
At \(Q\), the inverse in Proposition~\ref{spind:natural-fourth-parent} is \((\Lambda_\pm^0,\boldsymbol\pi_\pm)\mapsto\Lambda_\pm\) on full wreath parents. Its \(\mathrm O(U)\)-factor has the residual involution label \(t|_U\). Since the twist \(\nu\) exchanges the labels at \(t,-t\), the inverse recovers the orbit of \((s,u)\). If the complete labels \(u_+,u_-\) coincide, Section~\ref{spind:rational-stabilizers} gives \(F_0\) and the inertia idempotents \(e_\theta\). Thus, take distinct unordered labels \((\Lambda_\pm,n_\pm,\epsilon_\pm)\) with row order forgotten. If \(A_\pm\ne B_\pm\) in \(\Lambda_\pm=(A_\pm,B_\pm)\), the comparison is Proposition~\ref{spind:separated-field-triples} at \(N_X(Q)\).

\hypertarget{work-D703}{}
Suppose that \(\Lambda_i=(A_i,A_i)\) for \(i=+,-\). Thus, \(V_i\) is split of even rank \(n_i>0\). By Lemma~\ref{spind:involution-rational-cut}, the core \(\Lambda_i^0\) has equal rows and \(j\mapsto j+e\) fixes the quotient. Consequently, \(2\mid w_i\), and \(U_i\) is split if nonzero. Take \(\theta=\eta_q(\prod_{j=1}^{n_-}x_{-,j})\). Thus, \(\theta(zI)=\eta_q(z)^{n_-}=1\). By Proposition~\ref{spind:marking-double-triples}, the two proper extensions \(\widehat\rho^\pm\) come from Borel induction at \(\theta\). The split field map \(F_r\) fixes the kernels \(K_w\), whose representatives lie in \(\mathbb F_r\). Thus, \(F_r\) fixes the two rational blocks of \(\operatorname{End}_{\mathrm{GSO}(V)}(Y_\theta)\). An improper \(g\) exchanges the two labels \(\pm1\) on the proper pair. \(\nu\) swaps the distinct \(\Lambda_\pm\) by \citeby[Corollary~8.14]{SpinPan}. Hence, \(\widehat\rho^\pm|_{\Omega(V)}\) are irreducible by \citeby[Lemma~5.2]{IsaacsCT}.

If both \(U_i\ne0\), choose the proper extensions on \(\mathrm{SO}(U)\) by Proposition~\ref{spind:marking-double-triples}. The eigenvalues \(1,-1\) distinguish the positions even if \(\Lambda_+^0=\Lambda_-^0\). An improper isometry \(r_U\) exchanges the two proper characters \(\rho_U^\pm\). Thus, at index \(2\) induction of either gives \(\rho_U\) with determinant operator \(J_U\) acting by \(\pm1\) on \(\rho_U^\pm\). If only \(U_i\ne0\), take the split degenerate unipotent lift \(\theta_i\). If \(i=-\), take \(\theta_i\nu\) with \(\nu\) extended by \(1\) on \(\operatorname{diag}(\mu I,I)\) and \(F_r\). Indeed, \(\nu\) is invariant under this section, and \(\nu(zI)=\eta_q(z)^{\dim U/2}=1\) since \(\dim U/2\) is even. Thus, induction gives \(J_U\). If \(U=0\), the factor is \(1\).

On \(V_A=U^\perp\), choose exponents \(\delta_j\in\{1,-1\}\) on the marked positions \(J_-\) as in Proposition~\ref{spind:marking-balanced-torus}. Since \(\sum_{j\in J_-}\delta_j=0\), the balanced weight \(\widehat\theta_A\) is trivial at \(zI\). Also, \(\widehat\theta_A\) is trivial on \(T_{2'}\), so the formula holds for \(p\mid q-1\). If \(w_-=0\), take the unmarked module, and if \(w_+=0\), set \(J_+=\operatorname{id}\) on the trivial factor. At \(J_-\), the complement signs are \(\nu(c_j),\nu(\pi)\in\{1,-1\}\). Thus, \(J_A\) of Proposition~\ref{spind:marking-balanced-torus} transforms by \(\det(g_A)/\mu(g_A)^{\dim V_A/2}\). Its proper characters \(\rho_A^\pm\) are \(\mathcal H_p\)-fixed by the relative model over \(\mathbb Q(\zeta_{p-1})\) and the field root \(A\) from Proposition~\ref{spind:separated-field-triples}. For negative period, \(F_A\) has sign \((-1)^{w_++w_-}=1\) relative to \(F_r\). Otherwise, \(\partial(F_A|_{V_j})=1\) on each block.

Since \(V^Q=U\), each semilinear normalizer element \(g\) has \(gU=U\) and \(gV_A=V_A\). The factors agree on \(\mu(g)\) and the field image in \(C_f\). Thus, take \(J_A\otimes J_U\) on the fibre product, with \(I\) on a zero space. For linear \(g\), its sign is \(\det(g)/\mu(g)^n\). Since \(u_+\ne u_-\), the self-twists are \(1,d_{\mathrm O}\). By \citeby[Lemma~5.2]{IsaacsCT}, the eigenspaces \(E_\pm\) give kernel constituents of multiplicity \(1\). For proper \(g_A,g_U\), the traces on \(E_\pm\) are \(\sum_{\delta=\pm1}\rho_A^\delta(g_A)\rho_U^{\pm\delta}(g_U)\). If \(\partial(g_A)=\partial(g_U)=-1\), they exchange summands in \(E_\pm\), giving trace \(0\). Since \(F_A,F_U\) are proper, these formulas hold at \(gF_r^a\). Consequently, the extensions on \(E_\pm\) are \(\mathcal H_p\)-fixed and trivial at \(zI\). By Lemma~\ref{red:common-central-section}, the common section compares \(S_\pm\). An improper \(g\) exchanges the pairs \((\chi_0,\psi_0),(\chi_1,\psi_1)\).

\hypertarget{work-D704}{}
Suppose that exactly one \(\Lambda_i\) has equal rows. After replacing \(t\) by \(-t\) if necessary, we set \(\Lambda_-=(A_-,A_-)\). On \(W=V_+\), take the parent \(h\) with scalar-trivial extension \(\widehat h\) by the \hyperlink{spind-mixed-nonsplit-flag}{similitude construction}. The extensions \(\widehat h_V,\widehat h_U\) on \(V_+,U_+\) have common twist \(k_\sigma\) by Lemma~\ref{spind:common-field-character}. If \(d\) is odd, the hooks fix \(d_+\). If \(d\) is even, choose \(\mathcal H_p\)-fixed extensions, and if \(f\) is odd, take the real extensions \(\widehat h\). Thus, \(k_\sigma\) also holds on the similitudes. If \(\Lambda_+^0\) has equal rows, take \(k_\sigma=1\), since for odd \(d\) we have \(d_+=0\) and line induction starts at \(W_*=0\).

\hypertarget{work-D705}{}
If \(\Lambda_-=(\lambda,\lambda)\), take the singular space \(L\) of dimension \(2|\lambda|\) with label \((\eta_q\circ\det)U_{2\lambda}\), and tensor with \(\widehat h\). Thus, for either \(\epsilon_W\), the \hyperlink{spind-mixed-nonsplit-flag}{folded flag} has support \((\lambda,\lambda)\), and the semilinear similarities fix \(\chi\in\Irr(\Omega(V))\). The \hyperref[eq:orthogonal-folded-multiplicity]{folded coefficient} is \([s_{2\lambda}]s_\lambda^2=1\). Thus, the extension \(\widehat\chi\) has twist \(k_\sigma\).
If \(U_-\ne0\) and \(\Lambda_+^0\) is nondegenerate, fold the flag on \(U\). If \(U_-=0\), keep the positive extension \(\widehat h\) on \(U_+\). If \(U_+=0\) or both \(\Lambda_i^0\) have equal rows, choose \(\rho_U\) with \(k_\sigma=1\) as above. If \(U=0\), we set \(\rho_U=1\). By Section~\ref{spind:mixed}, \(\Lambda_+^0\) has fixed order when nondegenerate. Thus, \(\boldsymbol\pi_+\) reconstructs \(\Lambda_+\). If the rows of \(\Lambda_+^0\) agree, the opposite order on \(\boldsymbol\pi_+\) gives the twist \(d_{\mathrm O}\) on the full parent. Since \(\Lambda_-\) has equal rows, \(2\mid w_-\) and \(j\mapsto j+e\) fixes \(\boldsymbol\pi_-\). By the balanced weight, \(\rho_A(zI)/\rho_A(1)=1\) with the unmarked factor \(V_{\boldsymbol\pi_+}\) intact. Even if \(F_A\) is improper, \(F_A^f=v\) lies in the even inertia \(I_A\). Thus, the scalar \(z\) of \(v\) gives \(A^f=z\). The tensor with \(\widehat\rho_U\) is over common \((\mu,F_r^a)\), with twist \(k_\sigma\) and scalar \(1\) at \(zI\). Since \(\Lambda_+^{\rm T}\ne\Lambda_+\) and \(\nu\) swaps the distinct \(\Lambda_\pm\), Clifford restriction gives irreducibles \(\chi,\psi\) by \citeby[Lemma~5.2]{IsaacsCT}. Thus, the section gives equal \(\alpha,\alpha'\), mixed functions \(\mu_{x,\sigma},\mu'_{x,\sigma}\) and central scalars at \(z_0,zI\).
\end{proof}

\begin{corollary}[Proper Levis with rational lifts]
\label{spind:separated-proper-levi}\leavevmode\hypertarget{work-D707}{}
Let \(n\ge5\). For the rational lift \(t\) of {\rm \citeby[Proposition~7.3]{FeitMS}}, suppose that the Levi torus \(\mathbf Z_s\) has independent scalars \(a_x\) on the reciprocal pairs \(\{x,x^{-1}\}\), \(x\ne\pm1\). Then, at \(N_X(Q)\) the eligible lift orbits satisfy \(\succeq_c\) of {\rm Definition~\ref{def:inductive}}. In particular, this covers \(\dim V_1\ne\dim V_{-1}\). For balanced weights on \(U_x\), the conclusion holds if \(t^2|_Y=I\) or \(t|_Y\) has type \(Q(a,c)\), on the zero-weight space \(Y\).
\end{corollary}
\begin{proof}
For unequal signs, change \(t\) to \(-t\) so that \(2a=\dim V_1<\dim V_{-1}=2b\). Since \(F(1)=1\) and \(F(-1)=-1\), these ranks give \(F(t)\ne-t\) and \(t\not\sim-t\). If \(a=0\) and \(t=\pm I\), we have that the comparison on \(\mathcal E(X,1)\) is \citebyparen[Theorem~D]{RSST}. Otherwise, \citeby[Proposition~7.3, Step~1]{FeitMS} gives \(a_x\). If one sign space \(W\) occurs, the orthogonal centralizer factor is \(\mathrm{SO}(W)\), including \(\dim W=2\), since the reciprocal determinants satisfy \(\det(A)\det(A^{-{\rm T}})=1\). If \(V_1=0\) or \(V_{-1}=0\), \(s\in Z(L^*)\). Thus, the \hyperref[eq:spind-scalar-translate]{scalar twist} at \(B=L\) selects \(\mathcal E(L,s)\), and its restriction to \(J\) selects the local class \([s]_{J^*}\). This includes \(Y=0\) with independent scalars \(a_x\).

By Lemma~\ref{spind:orbit-inertia}, each marked class \([s]_{G^*}\) has one eligible centralizer orbit \(\mathcal O_s\). Thus, a normalizer correction \(g\) fixes \(\mathcal O_s\) on a mixed return. Then, \(c\in C_X(Q)\) fixes the marks \(s,u\) by Section~\ref{spind:local-transfer}. For linear \(x\), the primal fixed space \(Y_L\) is from \citeby[Proposition~7.3, Step~2]{FeitMS}. Choose a cocharacter \(\lambda\) in that fixed space with \(\langle\alpha,\lambda\rangle\ne0\) for \(\alpha\notin\Phi_L\). Then, \(\mathbf U(\lambda)\) is stable, with local radical \(\mathbf U(\lambda)\cap\mathbf K\). Thus, the comparison on \(L,I\) transfers by Proposition~\ref{spind:relative-assembly}.

Suppose that \(V_1,V_{-1}\ne0\) with independent \(a_x\). Then, \(Y=\ker(t^2-I)\), and \(t\) is scalar on each type \(A\) factor. By Theorem~\ref{spind:separated-all}, the comparison on \(Y\) has torus colours \(1,-1\) and the residual parent \(\rho_U\). Their inverse recovers \((V_1,V_{-1})\) modulo \(t\mapsto-t\). The ambient action on \(Y\) is by semilinear similitudes.
If \(2\le\operatorname{rk}Y\le4\) and both signs occur, then \(1\le n_\pm\le3\), so \(n_\pm<s^2\) for each \(s\ge2\). At \(A_i\ne B_i\), the paths in Proposition~\ref{spind:separated-field-triples} end on \(T\). On two sign planes \(V_\pm\), the field lift \(F_Y\) and orientation \(\xi\) follow Lemmas~\ref{spind:equal-rank-one} and~\ref{spind:opposite-rank-one}. If \(\Lambda_i\) is degenerate, \(n_i=2\). The folded flag has quotient \(V_{-i}\), so its \hyperref[eq:orthogonal-folded-multiplicity]{coefficient} at \(2\lambda\) is \(1\). If both are degenerate, then \(n_+=n_-=2\) and \(\Lambda_+=\Lambda_-\). Thus, the maximal split flag gives \(\theta_1,\ldots,\theta_4\). By Frattini, \(\langle d_{\mathrm O},\nu\rangle\) gives the full quotient on \(\vartheta_\pm\) and the plane models. In split \(D_4\) and for the rank-one pair \(V_\pm\), Section~\ref{spind:rational-stabilizers} gives the induction at \(\vartheta_\pm\) and the power \(F_Y^f\). Thus, the section compares the action \(\iota\) on \(Y\). If \(p\nmid|\mathrm O(Y)|\), take the identity on \(\mathrm O(Y)\).

For balanced weights and \(t^2|_Y=I\), Theorem~\ref{spind:uniform-low-residue} covers \(\dim Y\le6\). For \(\dim Y>6\) with \(t|_Y=\pm I\), take the map on \(\mathcal E(R,1)\) of \citeby[Theorem~D]{RSST}. Otherwise, for \(V_1,V_{-1}\ne0\) take Theorem~\ref{spind:separated-all}. If \(t|_Y\) has type \(Q(a,c)\), \(\operatorname{rk}Y\le3\) is again Theorem~\ref{spind:uniform-low-residue}. At \(\operatorname{rk}Y=4\), the \hyperlink{work-D717}{comparison for \(Q(1,2)\)} gives the local orbit \(\mathcal O_{s_Y}\) and its scalar. For \(\operatorname{rk}Y\ge5\), \(V_\pm=\ker(t|_Y\mp I)\) are rational. Hence, \(z_0\in\ker\chi_Y\) by Lemma~\ref{spind:faithful-sign}. The comparison for \(\chi_Y\) is Corollary~\ref{spind:unequal-all-packets}. By Proposition~\ref{spind:natural-fourth-parent}, \(\epsilon_\pm\) and the quartic label \(\lambda\) are recovered modulo \(d_{\mathrm O},\nu\). Consequently, the image on \(N_R(Q_Y)\) is \(\mathcal O_{s_Y}\). The action \(\iota\) on \(Y\) inherits the scalars and functions \(\mu_{x,\sigma}\).

Take the maps on \(H,I_{\mathbf H}\) from Proposition~\ref{spind:uniform-parent-descent}. Since \((z_0,z_0)\) acts trivially on the tensor for \(L\), its scalar pair at \(z_0\) is \((\varepsilon,\varepsilon)\). The partners have scalars \((\varepsilon,\varepsilon)\). Thus, their tensor descends to \(I\). Conversely, descent to \(I\) requires equal scalars at \(z_0\). Thus, on \(I/B_I\) the common powers give \(\succeq_c\) by Proposition~\ref{spind:uniform-projected-middle}. Since the factors \(U_x\) are balanced, Lemma~\ref{spind:fibre} gives \([s]=[ks]\). Thus, Corollary~\ref{spind:uniform-toral-series} transfers the comparison to \(N_X(Q)\) at the class \([s]\).

For independent \(a_x\), the cover \(H\) has the \hyperref[eq:spind-scalar-translate]{scalar twist} \(\alpha_c\). Its pullback formula is \(\prod_i(\theta_i\circ\det_i)\) on \(A_0\), since the scalar coordinates of \(t\) are rational. Thus, \(\alpha_c(z_0)=1\). By Lemma~\ref{spind:faithful-sign}, the characters on \(R\) are trivial at \(z_0\). Consequently, the tensors descend through \(\langle(z_0,z_0)\rangle\) and select the projected orbits on \(R,H\).
On \(R\), the comparison includes \(I/B_I\). On \(H\) the \hyperref[eq:spind-scalar-translate]{scalar-twist section} keeps \(xy,x^2\) for representatives \(x,y\), including permutations \(\pi\) and dualities \(U_x\leftrightarrow U_x^\vee\). By multiplication in \(H^1(F,\mu_2)\), both natural images have \(\nu_Y=\prod_i\eta_i\circ\det_i\). For \(\operatorname{rk}Y=2,3\), the spin map still has kernel \(\mu_2\) and connected preimage of the rational maximal torus.
The Lang argument in the proof of Lemma~\ref{spind:shared-quotient} therefore gives \(B_I=I\cap B\), \(L=BI\) and the common quotient \(C_2\), represented in that torus.
Proposition~\ref{spind:uniform-projected-middle} now gives \(\succeq_c\) on \(L,I\).

If projection loses the relative sign \(\lambda\), Proposition~\ref{spind:orbit-descent} gives \(\{[s],[ks]\}\). By Lemma~\ref{spind:sharp}, \(ks\) has representative \(j_t t\) with \(j_t|_Y=I\), so \(j_t t|_Y=t|_Y\). Changing \(t\) to \(-t\) exchanges the signs via \(\nu\). Consequently, the comparison on \(Y\) holds at \(t\) and \(j_t t\). By Proposition~\ref{spind:orbit-descent}, a correction \(g\) returning the global character \(\beta\) also returns the local partner \(\psi\). Thus, Proposition~\ref{spind:relative-assembly} gives the comparison at \(N_X(Q)\).
\end{proof}
\subsectionanchor{spind:natural-conclusion}

\begin{theorem}[Natural orthogonal groups]
\label{spind:natural-family-assembly}\leavevmode\hypertarget{work-D718}{}
Let \(S=\mathrm P\Omega_{2n}^{\epsilon}(q)\) be simple with \(n\ge4\).
Then, for every prime \(p\mid |S|\), we have that the universal cover \(X\) satisfies \(\imn(S,p)\).
\end{theorem}

\begin{proof}
At \(p\mid q\), apply \citeby[Theorem~1.3]{RuDef} and \citeby[Theorem~1.1]{JohDefining}. If \(X\) is an exceptional cover, apply \citeby[Lemma~4.1(2)]{RSF}.
If \(p=2\) and \(q\) is odd, apply \citeby[Theorem~A(3)]{RSFtwo}.
If \(q\) is even and \(p\nmid 2q\), Theorem~\ref{spind:even-family} gives \(\imn(S,p)\).
For odd \(q\) and \(n=4\), Theorems~\ref{spind:four-odd-family}
and~\ref{spind:minus-four-odd-family} give \(\imn(S,p)\) for
\(\epsilon=+\) and \(\epsilon=-\), respectively.
Thus, assume that \(q,p\) are odd, \(p\nmid q\), and \(n\ge5\).
Let \(P\in\Syl_p(X)\), with toral base \(Q\) as in
Section~\ref{spind:exchanged-symbols}, and put \(K=C_X(Q)\), \(M=N_X(Q)\).
By Section~\ref{spind:exchanged-symbols}, \(M=N_X(\mathbf S_d)\),
where \(\mathbf S_d\) is a Sylow \(d\)-torus for \(d=\operatorname{ord}_p(q)\).
\(Q\) is characteristic in \(P\) by Lemma~\ref{spinb:charbase}
and the central isogeny \(X\to\Omega_{2n}^\epsilon(q)\) of degree \(2\).
Thus, \(N_X(P)\le M\) and \(\Aut(X)_P\) stabilizes \(M\).
Since \(Q\ne1\) and \(O_p(X)=1\), \(M<X\).
For \(n\ge5\), \(\Aut(X)=\langle\operatorname{InnDiag}(X),F_r,\gamma\rangle\)
with field and graph generators \(F_r,\gamma\) \citebyparen[Proposition~7.3]{FeitMS}.

Let \(z_0\) generate the kernel of \(X\to\mathrm{SO}_{2n}^{\epsilon}(q)\).
Thus, for \(z_0\) acting by \(-1\), Theorem~\ref{spind:faithful-sector}
gives \(\succeq_c\) on the matched characters of \(X,M\).
Given \(z_0\in\ker\chi\), Lemma~\ref{spind:faithful-sign} gives a rational
lift \(t\) of the adjoint element \(s\) for \(\chi\).
If \(s=1\), the local set in \citeby[Theorem~D and \S4.4]{RSST} is
\(\{\psi\in\Irr_{p'}(M)\mid
       \langle\psi|_K,\nu\rangle_K>0\text{ for some }\nu\in\mathcal E(K,1)\}\).
If \(\operatorname{Spec}(t)\cap\{1,-1\}=\varnothing\), by Corollary~\ref{spind:sign-free-odd}, we obtain \(\succeq_c\) at \(s\).
It remains to consider \(s\ne1\) with \(1\) or \(-1\) an eigenvalue of \(t\).
If \(s\) is quasi-isolated, by \citeby[Lemmas~7.16 and~7.42]{FeitMS}, we obtain \(t\) of type \(I(a,b)\) or \(Q(a,c)\).
In both cases \(V_\pm=\ker(t\mp I)\) are rational.
Thus, for \(I(a,b)\), we cite Theorem~\ref{spind:separated-all}.
Given \(Q(a,c)\), by Proposition~\ref{spind:unequal-cut}, we obtain the \(p'\)-characters of \(X\), and Corollary~\ref{spind:unequal-all-packets}
gives \(\succeq_c\) on the corresponding pairs.

Otherwise, \(C_{\mathbf X^*}(s)\le\mathbf L^*<\mathbf X^*\) for a Levi
subgroup \(\mathbf L^*\).
By \citeby[Proposition~7.3, Step~1]{FeitMS}, the lift of \(\mathbf Z_s\)
has independent scalars \(a_x\) on pairs \(\{x,x^{-1}\}\),
or it is \((\mathbf A_0^j)^\circ\) for \(jtj^{-1}=-t\),
where \(\mathbf A_0\) is the torus of independent scalars \(a_x\).
In the latter case \(\dim V_+=\dim V_-\).
By Proposition~\ref{spind:uniform-fourth-power},
\(U_x=V_x\oplus V_{-x}\) and \(U_x^\vee\) have nonzero weights,
with \(V_x=\ker(t-xI)\).
On the zero weight space \(Y\), either \(t^2|_Y=I\)
or \(t|_Y\) has type \(Q(a,c)\) with \(i^2=-1\) on the eigenvalue pair \(\{i,-i\}\).
By Corollary~\ref{spind:separated-proper-levi}, we obtain \(\succeq_c\) at \(M=N_X(Q)\) in both cases.
For independent scalars \(a_x\), the comparison on
\(\{[s],[ks]\}\) is Proposition~\ref{spind:orbit-descent}.
For the spaces \(U_x=V_x\oplus V_{-x}\), by Lemma~\ref{spind:fibre}, \([s]=[ks]\).

Finally, for \(\psi\in\Irr_{p'}(M)\), Clifford's theorem
\citeby[Theorem~6.2]{IsaacsCT} gives one \(M\)-orbit of constituents
of \(\psi|_K\), with size prime to \(p\).
Thus, its orbit of \(K\)-series has size prime to \(p\).
By Lemma~\ref{spind:orbit-inertia}, each eligible class \([s]\)
determines one such orbit \(\mathcal O_s\) in \([s]_{X^*}\).
Each comparison exhausts the characters of \(M\) above
\(\mathcal O_s\) or above the fibre \(\{[s],[ks]\}\).
\(\tau\colon[s]\mapsto[ks]\) is equivariant with \(\tau^2=1\)
by Lemma~\ref{spind:sharp}.
Consequently, the bijection \(\Irr_{p'}(X)\to\Irr_{p'}(M)\)
follows from Lemma~\ref{gen:packet-union}, with the
\hyperref[eq:triple]{\(\succeq_c\) relation} on each matched stabilizer.
\end{proof}
\subsection{Proof of Theorem~\ref{spind:triality-family}}
\begin{proof}
Let \(S={}^3D_4(q)\).
At the field prime \(s\), \citeby{RuDef} gives \(\imn(S,s)\)
with \(M=\N_S(P)\).
For odd \(q\), \citeby[Theorem~8.8]{JohThesis} gives \(\imn(S,2)\) on \(\N_S(\mathbf S)\), where \(\mathbf S\) is a Sylow \(d\)-torus for \(d=\operatorname{ord}_4(q)\).
\citeby[Theorem~B]{SF} gives the \(\mathcal H_2\)-equivariant bijection to \(\N_S(P)\).
Given odd \(p\ne s\), put \(d=\operatorname{ord}_p(q)\). Since \(q^8+q^4+1=\Phi_3(q)\Phi_6(q)\Phi_{12}(q)\), the order of \(S\) gives \(d\in\{1,2,3,6,12\}\). If \(d=12\), \textup{Proposition~\ref{spind:primitivecor}} gives the comparison on \(\N_S(P)\).
If \(d\in\{1,2,3,6\}\), the local group is \(M=T\rtimes V\). By \citeby[Theorem~D]{RSST}, \(\mathcal E(S,1)\cap\Irr_{p'}(S)\) corresponds to the inflation of \(\Irr_{p'}(M/T)\). Given a nontrivial weight \(\theta\), the paired \(\chi,\psi\) have the descent in Section~\ref{spind:remaining} and satisfy \(\succeq_c\). Consequently, \(\imn(S,p)\) holds with \(\Gamma\)-stable \(M\) containing \(\N_S(P)\). Since \(M\) is solvable and \(\N_M(P)=\N_S(P)\), \citeby{TurAbove} gives an \(\HH\)-equivariant bijection from \(\Irr_{p'}(M)\) to \(\Irr_{p'}(\N_S(P))\).
In nonisolated series, if \(2\mid[A_\chi:S]\), the subfield module \(\mathbb Q[S/S^j]\) gives the extension in Proposition~\ref{spind:globalfield}.
If \(S=\mathrm P\Omega_{2n}^{\epsilon}(q)\), Theorem~\ref{spind:natural-family-assembly} gives \(\imn(S,p)\) on its universal cover.
\end{proof}

\section{Exceptional groups}\label{sec:E}

\begin{theorem}\label{exc:all-exceptional}
Let \(S\) be a nonabelian simple group of type \(E_6,{}^2E_6,E_7,E_8,F_4,G_2,{}^2B_2,{}^2G_2\) or \({}^2F_4\), including the Tits group \({}^2F_4(2)'\). Then \(\imn(S,p)\) holds for every prime \(p\mid |S|\).
\end{theorem}

\subsection{Centralizers and primitive tori}
\subsectionanchor{exc:levi}

Let \(q=r^f\) for the field prime \(r\), and let \(p\) be the McKay prime.
Let \((\mathbf G,F)\) over \(\overline{\F}_r\) be connected reductive, with dual
\((\mathbf G^*,F^*)\) and \(G=\mathbf G^F\).
For semisimple \(s\in\mathbf G^{*F^*}\), we write \(\mathcal E(G,s)\) for the rational Lusztig series at \(s\).
Put \(C=\Cen_{\mathbf G^*}(s)\) and \(\mathbf L^*(s)=\Cen_{\mathbf G^*}(\Z(C)^\circ)\).
Indeed, \(\Z(C)^\circ\) is a torus by \citeby[1.1.7 and~1.1.13]{GeckMalle}.
\(\mathbf L^*(s)\) is the smallest Levi containing \(C\) by
\citeby[\S11.5]{ExcBRJordan} and \citeby[proof of Proposition~4.16, Step~1]{FeitMS}.
For \(a\) coprime to \(|s|\), \(F^*(\mathbf L^*(s))=\mathbf L^*(s)=\mathbf L^*(s^a)\).
Given \(g\in\mathbf G^*\), we also have that \(\mathbf L^*(s^g)=\mathbf L^*(s)^g\).
Let \(\mathbf L\) be rational and dual to \(\mathbf L^*(s)\), with \(L=\mathbf L^F\).
We compare \(\N_G(\mathbf L)_{\mathcal E(L,s)}\) with \(\N_G(P)\) for \(P\in\Syl_p(G)\).
By \citeby[Theorem~B\(^{\prime}\) and Remark~10.12]{ExcBRJordan}, signed induction pairs \(\beta\in\mathcal E(L,s)\) with \(\chi\in\mathcal E(G,s)\) of degree \(\chi(1)=|G:L|_{r'}\beta(1)\). By \citeby[Theorem~3.3.12]{GeckMalle}, \(\chi(z)/\chi(1)=\beta(z)/\beta(1)\) for \(z\in\Z(\mathbf G)^F\).\phantomsection\label{exc:degree}
If \(p\ne r\) and \(p\nmid\chi(1)\), then \(|G:L|_p=1\) and \(P\le L\)
for some \(P\in\Syl_p(G)\).
Consequently, the bijection restricts to the \(p'\)-degree characters of
\(\mathcal E(L,s)\) and \(\mathcal E(G,s)\).

Suppose that \(P\in\Syl_p(X)\) for a finite group \(X\), and put \(T=\Cen_X(P)\).
Given \(s\in T\), Sylow conjugacy in \(\Cen_X(t)\) for \(t\in s^X\cap T\)
gives \(s^X\cap T=s^{\N_X(P)}\). Similarly, for \(P\le L\le X\),
\(s^L\cap T=s^{\N_L(P)}\) when \(s\in L\cap T\).

\begin{proposition}[Split field action]
\label{exc:split-field-levi}
Let \(F=\phi^f\) be split for the pinned Frobenius \(\phi\) over \(\F_r\).
Take a regular inclusion \(\mathbf G\le\widetilde{\mathbf G}\)
on which \(F,\phi\) act, allowing \(\widetilde{\mathbf G}=\mathbf G\).
Thus, we put \(G=\mathbf G^F\) and
\(\Gamma=\widetilde{\mathbf G}^F\rtimes\langle\phi|_{\widetilde{\mathbf G}^F}\rangle\),
with a cyclic field factor of order \(f\).
Let \(\mathbf K\) be an \(F\)-stable Levi, with \(K=\mathbf K^F\).
For \(\beta\in\mathcal E(K,s)\) with \(\Cen_{\mathbf G^*}(s)\le\mathbf K^*\), put
\(B=\N_\Gamma(\mathbf K)_\beta,\quad A=GB,\quad \chi=\epsilon_{\mathbf G}\epsilon_{\mathbf K}R_{\mathbf K}^{\mathbf G}(\beta).\)
The action of \(x\phi^j\) on \(\mathbf K\) is by \(\operatorname{Int}(x)\phi^j\).
Since \(F(\mathbf K)=\mathbf K\), its normalizer condition depends on \(j\bmod f\).
Then, we find \(G\cap B=K\). On \(\Delta=A\times_{A/G}B\), we have that the character
\(\chi\boxtimes\beta^\vee\) has an extension fixed by each
\((t,\sigma)\in\N_\Gamma(\mathbf K)\times\mathcal H_p\) with \(\beta^{(t,\sigma)}=\beta\).
The diagonal subgroup for \(B\cap\Z(\widetilde{\mathbf G})^F\) acts trivially.
If \([\mathbf G,\mathbf G]\ne1\), we find \(\Cen_A(G)=B\cap\Z(\widetilde{\mathbf G})^F\).
Thus, the factors and twists at \(\chi,\beta\) agree by {\rm Corollary~\ref{exc:projective}}
on \(A/G\cong B/K\).
\end{proposition}

\begin{proof}
Put \(\widetilde{\mathbf K}=\mathbf K\Z(\widetilde{\mathbf G})\).
By \citeby[(7.1)]{BDR}, a coset in \(\N_G(\mathbf K)/K\) fixes \(\mathcal E(K,s)\)
exactly when its dual coset fixes \([s]_{\mathbf K^{*F^*}}\).
Since \(\Cen_{\mathbf G^*}(s)\le\mathbf K^*\), its stabilizer in
\(\N_{G}(\mathbf K)/K\) is trivial. Thus, \(G\cap B=K\).
\citeby[Proposition~23.2]{MalleTesterman} gives the surjection \(\widetilde{\mathbf K}^F\to\widetilde{\mathbf G}^F/G\) since \(\mathbf K\) is connected.
By \citeby[Proposition~2.6.16]{GeckMalle}, \(\mathcal E(K,s)\) consists of constituents of
\(\widetilde\beta|_K\) from the lifted series in \(\widetilde{\mathbf K}^F\).
Thus, \(\widetilde{\mathbf K}^F\) fixes \(\mathcal E(K,s)\) as a set.
Given \(b\in B\cap\widetilde{\mathbf G}^F\), we choose \(k_0\in\widetilde{\mathbf K}^F\)
with \(k_0G=bG\). Then, \(k_0^{-1}b\in\N_G(\mathbf K)\) stabilizes \(\mathcal E(K,s)\).
Consequently, \(k_0^{-1}b\in K\) and \(B\cap\widetilde{\mathbf G}^F\le\widetilde{\mathbf K}^F\).
Thus, the kernel of \(B\to\langle\phi\rangle\) acts on \(\mathbf G\)
by inner automorphisms from \(\mathbf K\) and fixes every parabolic with Levi \(\mathbf K\).

By \citeby[proofs of Proposition~4.17, Step~4, and Lemma~4.19]{FeitMS}, take
\(\mathbf G_0=\mathbf G^f\), \((\tau z)_i=z_{i+1}\) modulo \(f\)
and \(\mathcal F=\tau^{-1}\operatorname{diag}(\phi)\).
Put \(\mathbf K_0=\prod_i\phi^i(\mathbf K)\).
The fixed-point map \(x\mapsto\widehat x=(x,\phi(x),\ldots,\phi^{f-1}(x))\)
gives \(\mathbf G_0^{\mathcal F}=\widehat G\) and
\(\mathbf K_0^{\mathcal F}=\widehat K\).
The action is \(d(x\phi^j)=\operatorname{Int}(\widehat x)\tau^j\), so \(d(b)\mathcal F=\mathcal Fd(b)\) and \(d(b)\mathbf K_0=\mathbf K_0\) for \(b\in B\).
The position stabilizer in \(B\) is \(B\cap\widetilde{\mathbf G}^F\).
By its action through \(\mathbf K\), a parabolic \(\mathbf P_i\) at a representative
\(i\) of each \(B\)-orbit gives a \(B\)-stable product with radical \(U\).
If \(\beta^{(t,\sigma)}=\beta\), then \(B^t=B\) since
\((\beta^t)^\sigma=(\beta^\sigma)^t\).
Thus, \(V=d(t)U\) is also \(B\)-stable.
Since \(d(b)\mathcal F=\mathcal Fd(b)\), \(\mathcal F\) extends to \(\mathbf G_0\rtimes B\) by the identity on \(B\).
Put \(\widehat{\mathbf K}_0=\mathbf K_0\rtimes B\).
If \(\ell\ne r\) and \(\ell\nmid |(\mathbf G_0\rtimes B)^{\mathcal F}|\),
take a splitting field \(K_\ell/\mathbb Q_\ell\).
Let \(e_s\) be the idempotent of \(\widehat K\) for \(\mathcal E(K,s)\).
By \citeby[proof of Lemma~4.19, Step~3]{FeitMS}, the fixed tuples carry
\(\Cen_{\mathbf G^*}(s)\le\mathbf K^*\) to its product inclusion in \(\mathbf G_0^*\).
Since \(B\) fixes \(\beta\), it fixes \(e_s\).
With opposite right multiplication, we put \(\delta(h)=(h,h^{-1})\).
Then, the acting group is \(D=(\widehat G\times\widehat K^{\mathrm{opp}})\delta(\widehat{\mathbf K}_0^{\mathcal F})\).
For \(b\in B\) as a constant component, the map
\(\Delta\longrightarrow D,\qquad (a,b)\longmapsto(\widehat{ab^{-1}},1)\delta(b)\)
gives the \(\Delta\)-action.
On \(G\times K\) it is \((g,k):zW\mapsto\widehat g z\widehat k^{-1}W\) for \(W=U,V\).
Thus, \((c,c)\) acts trivially for \(c\in B\cap\Z(\widetilde{\mathbf G})^F\).
If \(x\phi^j\in\Cen_A(G)\), \(x\) normalizes \(U_\pm^F\), since \(\phi^j(U_\pm^F)=U_\pm^F\).
Consequently, \(x\in\widetilde{\mathbf B}_+^F\cap\widetilde{\mathbf B}_-^F=\widetilde{\mathbf T}^F\),
where \(\widetilde{\mathbf B}_\pm^F\) normalize the pinned maximal unipotent subgroups \(U_\pm^F\).
On a simple root subgroup \(U_\alpha^F\), this action on \(u\in\F_q\) is
\(u\mapsto\alpha(x)u^{r^j}\).
If \(u=1\), \(\alpha(x)=1\) at each simple root \(\alpha\),
so \(x\in\Z(\widetilde{\mathbf G})^F\).
Since \([\mathbf G,\mathbf G]\ne1\), some \(U_\alpha^F\) occurs.
Thus, \(u^{r^j}=u\) for every \(u\in\F_q\) implies \(f\mid j\).
Consequently, \(\Cen_A(G)=B\cap\Z(\widetilde{\mathbf G})^F\).

By Lemma~\ref{exc:e7-radical}, \(H_c^{\dim Y_U}(Y_U)e_s\cong H_c^{\dim Y_V}(Y_V)e_s\) as \(D\)-modules.
The right \(\beta^\vee\)-isotypic subspace \(X_U\) has character
\(\chi\boxtimes\beta^\vee\) on \(G\times K\).
Indeed, \citeby[proof of Lemma~4.19, Step~3]{FeitMS} computes the induction with \(\prod_i\phi^i(U_0)\)
in place of \(U\) and projection to position \(0\).
Since \(\ell\nmid|K|\), \(s\) has \(\ell'\)-order. By \citeby[Theorem~B$'$]{ExcBRJordan}, \(H_c^i(Y_U)e_s=0\) for \(i\ne\dim Y_U\). Thus, the signed induction of \(\beta\) is \(\chi\).
Since \(V=d(t)U\) and \((\beta^t)^\sigma=\beta\), Lemma~\ref{exc:e7-radical}
gives that the extension on \(X_U\) is fixed by \((t,\sigma)\).
Consequently, \((X_U\otimes P_\beta)^K\) has the factors and twists of \(P_\beta\)
by Corollary~\ref{exc:projective} on \(\Delta\).
\end{proof}

\begin{corollary}[Inertia of \(\mathcal E(G,s)\)]
\label{exc:canonical-field-inertia}
In {\rm Proposition~\ref{exc:split-field-levi}}, suppose that \(\mathbf K^*(s^g)=\mathbf K^*(s)^g\)
for \(g\in G^*\) and \(\mathbf K^*(\alpha(s))=\alpha(\mathbf K^*(s))\) for dual field maps \(\alpha\).
Suppose also that \(\mathbf K^*(s^u)=\mathbf K^*(s)\) if \(\gcd(u,|s|)=1\). Then, we find \(A=\Gamma_\chi\).
Given any \((a,\sigma)\) with \(\chi^{(a,\sigma)}=\chi\), we have that the set
\(\{b\in Ga\cap\N_\Gamma(\mathbf K):\beta^{(b,\sigma)}=\beta\}\)
is a single \(K\)-coset.
Thus, the mixed comparison of \(\chi,\beta\) holds on the full inertia \(A\).
In particular, we let \(s_\pi\) be the \(\pi\)-part of \(s\) for fixed primes \(\pi\).
The assignment can be \(\mathbf L^*(s)\) from {\rm Section~\ref{exc:levi}},
or \(\Cen_{\mathbf G^*}(s_\pi)\) when it is a Levi.
\end{corollary}

\begin{proof}
If \(\sigma\) raises the \(|s|\)-th roots to the \(u\)-th power,
\(\mathcal E(G,s)^\sigma=\mathcal E(G,s^u)\) by \citeby[Lemma~3.2]{SVJordan}.
Thus, \(s\) and \(s^u\) have the Levi \(\mathbf K^*(s)\).
By \citeby[Proposition~2.6.16]{GeckMalle}, \(\mathcal E(G,s)\) is fixed by \(\widetilde{\mathbf G}^F\).
Since \(\chi^{(a,\sigma)}=\chi\), the dual field image of \(s^u\) lies in \([s]_{G^*}\).
Consequently, \(\alpha(\mathbf K^*(s))\in[\mathbf K^*(s)]_{G^*}\) for that field map \(\alpha\).
By \citeby[Corollary~2.13]{SpinRuhDerived}, \(\phi^j(\mathbf K)\in[\mathbf K]_G\)
for the corresponding field map \(\phi^j\).

Write \(a=x\phi^j\) with \(0\le j<f\). Thus, some \(a_0\in G\phi^j\)
stabilizes \(\mathbf K\). By \citeby[Remark~B.17]{FeitMS}, after a correction by \(K\),
the action of \(a_0\) on \(\mathbf K\) has a dual morphism on \(\mathbf K^*\).
The correction is relative to \((\mathbf T_K,\mathbf B_K)\), a rational pair of \(\mathbf K\).
\(\widetilde{\mathbf K}^F\) surjects onto \(\widetilde{\mathbf G}^F/G\).
Thus, for \(k_0\in\widetilde{\mathbf K}^F\) with \(k_0G=xG\), \(a_1=k_0a_0\) lies in \(Ga\)
and the factor \(k_0\) fixes each series \(\mathcal E(K,v)\).
By \citeby[Proposition~3.3.15]{GeckMalle}, \(\mathcal E(K,s)^{(a_1,\sigma)}\) is indexed by \(s'=(a_1^*)^{-1}(s^u)\) for the dual map \(a_1^*\). Then, \(s'\in[s]_{G^*}\) and
\(\mathbf K^*(s')=\mathbf K^*(s)\).
Thus, a rational dual conjugator from \(s'\) to \(s\) belongs to \(\N_{G^*}(\mathbf K^*)\).
By \citeby[Proposition~5.5, (5.9), and Remark~B.17]{FeitMS}, a representative \(g\in\N_G(\mathbf K)\)
of the corresponding Weyl coset satisfies \(\mathcal E(K,s')^g=\mathcal E(K,s)\).
Consequently, \(b=a_1g\in Ga\) and \(\beta^{(b,\sigma)}\in\mathcal E(K,s)\).

By \citeby[Theorem~3.3.22]{GeckMalle}, \(R_{\mathbf K}^{\mathbf G}\) on the series is independent of \(\mathbf P=\mathbf K U\). \citeby[Corollary~3.3.14 and Proposition~3.3.15]{GeckMalle} give covariance under \(\sigma\) and \(b\). Thus, \(\beta^{(b,\sigma)}\) has signed induction \(\chi\), since \(b\in Ga\). By \citeby[Theorem~B$'$]{ExcBRJordan}, signed induction is injective on \(\mathcal E(K,s)\), so \(\beta^{(b,\sigma)}=\beta\).
If \(b_1,b_2\) are two such representatives, \(b_1^{-1}b_2\in G\cap B=K\).
Conversely, right multiplication by \(K\) fixes \(\beta\) and keeps \(bK\subseteq Ga\).
If \(\sigma=1\), the cosets give \(A=GB=\Gamma_\chi\).
Finally, \(\mathbf L^*(s)\) and \(\Cen_{\mathbf G^*}(s_\pi)\) are equivariant under
the conjugations by \(G^*\) and the dual field maps \(\alpha\).
\(\langle s^u\rangle=\langle s\rangle\) implies
\(\langle (s^u)_\pi\rangle=\langle s_\pi\rangle\).
Thus, both Levi assignments have \(\mathbf K^*(s^u)=\mathbf K^*(s)\).
\end{proof}

\begin{lemma}[Diagram involution]
\label{exc:diagram-field-levi}
Let \(\gamma\) be a pinned diagram involution and \(\phi\) the pinned prime-field map,
with \(\gamma\phi=\phi\gamma\) and \(F=\gamma^\nu\phi^f\) for \(\nu\in\{0,1\}\).
Take a regular inclusion \(\mathbf G\le\widetilde{\mathbf G}\) for both maps,
allowing \(\widetilde{\mathbf G}=\mathbf G\).
Then, we find \(\phi^f=\gamma^\nu\) on \(\widetilde{\mathbf G}^F\).
Suppose that the pinned group \(E=\langle\phi,\gamma\rangle\) on \(\widetilde{\mathbf G}^F\)
embeds in \(\Aut(G)/\operatorname{InnDiag}(G)\) by restriction to \(G\).
In {\rm Proposition~\ref{exc:split-field-levi}}, we put \(\Gamma=\widetilde{\mathbf G}^F\rtimes E\).
Suppose also that \(B_0=\{x\phi^a\gamma^b\in B:a\equiv0\bmod f\}\)
stabilizes a parabolic \(\mathbf P\) with Levi \(\mathbf K\).
Then, on \(A\times_{A/G}B\), \(\chi\boxtimes\beta^\vee\) has an extension fixed by
each \((t,\sigma)\) with \(\beta^{(t,\sigma)}=\beta\).
\(\Cen_A(G)\) acts trivially via \(c\mapsto(c,c)\).
Under {\rm Corollary~\ref{exc:canonical-field-inertia}}, suppose that
\(\mathbf K^*(\gamma^*(s))=\gamma^*(\mathbf K^*(s))\) for the dual diagram map \(\gamma^*\).
Then, we find \(A=\Gamma_\chi\).
\end{lemma}

\begin{proof}
By \citeby[proofs of Proposition~4.17, Step~4, and Lemma~4.19]{FeitMS}, on
\(\mathbf G_0=\mathbf G^f\) we put
\(\tau(z_0,\ldots,z_{f-1})=(z_1,\ldots,z_{f-1},\gamma^\nu z_0)\)
and \(\mathcal F=\tau^{-1}\operatorname{diag}(\phi)\).
Thus, \(\mathcal F^f=\operatorname{diag}(F)\) and
\(\tau\widehat x=\widehat{\phi x}\) on the fixed tuples
\(\widehat x=(x,\phi x,\ldots,\phi^{f-1}x)\).
Put \(\mathbf K_0=\prod_{i=0}^{f-1}\phi^i(\mathbf K)\), so \(\mathbf K_0^{\mathcal F}=\widehat K\).
Thus, \(d(x\phi^a\gamma^b)=\operatorname{Int}(\widehat x)\tau^a\operatorname{diag}(\gamma^b)\)
defines the finite action, with \(d(g)\mathcal F=\mathcal Fd(g)\) and
\(d(g)(\mathbf K_0)=\mathbf K_0\) for \(g\in B\).
At position \(i\), a stabilizer element \(x\phi^{fk}\gamma^b\in B_0\) acts by \(\operatorname{Int}(\phi^i(x))\gamma^{\nu k+b}\). Thus, it fixes \(\phi^i(\mathbf P)\) by the hypothesis on \(B_0\).
Consequently, choosing \(\phi^i(\mathbf P)\) at each orbit representative \(i\)
gives a \(B\)-stable product parabolic with radical \(U\).
If \(\beta^{(t,\sigma)}=\beta\), \(B^t=B\) and \(V=d(t)U\) is \(B\)-stable.
The cohomological construction in the proof of Proposition~\ref{exc:split-field-levi}
now applies to these fixed tuples and the \(B\)-stable radicals \(U,V\).
Its hypotheses hold: the dual centralizer inclusion extends coordinatewise,
\(B\) fixes the series idempotent \(e_s\), and projection to position \(0\)
computes induction from \(K\).
Thus, the right \(\beta^\vee\)-part of the top cohomology affords
\(\chi\boxtimes\beta^\vee\) on \(G\times K\), with the same fibre-product action
\((a,b)\mapsto(\widehat{ab^{-1}},1)\delta(b)\).
Lemma~\ref{exc:e7-radical} identifies the \(U,V\) modules and makes this
extension fixed by \((t,\sigma)\).
\((c,c)\) acts trivially for \(c\in B\cap\Z(\widetilde{\mathbf G})^F\).
Since \(E\) embeds in \(\Aut(G)/\operatorname{InnDiag}(G)\), \(\Cen_A(G)\le\widetilde{\mathbf G}^F\).
Thus, \(\Cen_A(G)=B\cap\Z(\widetilde{\mathbf G})^F\) by Proposition~\ref{exc:split-field-levi}.
For \(\alpha=\phi^i\gamma^j\), \(\alpha F=F\alpha\).
By \citeby[Remark~B.17]{FeitMS}, a rational correction can be adjusted by \(K\) so that its restriction to \(\mathbf K\) has a dual on \(\mathbf K^*\).
This preserves its correcting \(K\)-coset.
By Corollary~\ref{exc:canonical-field-inertia}, if \(\chi^{(a,\sigma)}=\chi\),
the corrections in \(Ga\) form one \(K\)-coset by equivariance under \(\gamma^*\). In particular, for \(\sigma=1\) \(A=\Gamma_\chi\).
\end{proof}

\begin{proposition}[Exceptional isogeny of \(F_4\)]
\label{exc:f4-exceptional-levi}
With \(G=F_4(2^f)\) and \(f>1\), we let \(\gamma\) be the pinned
exceptional isogeny with \(\gamma^{2f}=F_q\).
Thus, take
\(\Gamma=G\rtimes\langle\gamma|_G\rangle.\)
Let \(\mathbf K^*=\Cen_{\mathbf G^*}(s)\) be a Levi, with \(K=\mathbf K^{F_q}\), and let \(\beta\in\mathcal E(K,s)\).
Then, for \(A=\Gamma_\chi\), we have that the signed induction \(\chi\in\mathcal E(G,s)\)
has the comparison with \(\beta\) of {\rm Proposition~\ref{exc:split-field-levi}}.
\end{proposition}

\begin{proof}
Put \(n=2f\), \(B=N_\Gamma(\mathbf K)_\beta\), \(A=GB\) and \(\chi=\epsilon_{\mathbf G}\epsilon_{\mathbf K}R_{\mathbf K}^{\mathbf G}(\beta)\).
The full centralizer condition gives \(G\cap B=K\) by \citeby[(7.1)]{BDR}.
Use the finite-action construction in the proof of Proposition~\ref{exc:split-field-levi}, with \(\phi=\gamma\) and exponent \(n\).
Indeed, on \(\mathbf G_0=\mathbf G^n\), set \(\mathcal F=\tau^{-1}\operatorname{diag}(\gamma)\) for cyclic rotation \(\tau\), and \(\mathbf K_0=\prod_{i=0}^{n-1}\gamma^i(\mathbf K)\).
The fixed tuples \(\widehat x=(\gamma^i(x))_i\) identify \(G,K\), and
\(d(x\gamma^j)=\operatorname{Int}(\widehat x)\tau^j\), with \(\tau^n=1\), gives the finite algebraic action.
At position \(i\), the stabilizer \(B\cap G=K\) acts through \(\gamma^i(K)\), which fixes every parabolic with Levi \(\gamma^i(\mathbf K)\).
Choosing one parabolic per \(B\)-orbit gives a \(B\)-stable radical \(U\); for a mixed return \((t,\sigma)\) of \(\beta\), so is \(V=d(t)U\).

By \citeby[proof of Proposition~9.1]{FeitMS}, projection to position \(0\) identifies the dual series and carries \(C_{\mathbf G^*}(s)\le\mathbf K^*\) to \(C_{\mathbf G_0^*}(\widehat s)\le\mathbf K_0^*\).
Thus, the dual radical centralizers are trivial, and \(B\) fixes the series idempotent \(e_s\).
The \(\beta^\vee\)-isotypic top cohomology from the proof of Proposition~\ref{exc:split-field-levi}, using \citeby[Theorem~B$\prime$]{ExcBRJordan} and Lemma~\ref{exc:e7-radical}, therefore gives a mixed-invariant ordinary extension of \(\chi\boxtimes\beta^\vee\) to \(\Delta=A\times_{A/G}B\).
Here \(C_\Gamma(G)=1\): \(Z(G)=1\), and \(\gamma|_G\) generates the cyclic outer group \citebyparen[proof of Proposition~9.1]{FeitMS}.

The assignment \(s\mapsto C_{\mathbf G^*}(s)\) is unchanged by coprime powers and equivariant for \(\gamma^*\), by \citeby[proof of Proposition~9.1]{FeitMS}.
Corollary~\ref{exc:canonical-field-inertia} gives \(A=\Gamma_\chi\), with one correcting \(K\)-coset per mixed return.
Corollary~\ref{exc:projective} now compares the factors, mixed functions and centralizer scalars on the full inertia groups.
\end{proof}


\begin{lemma}[A central torus in a Clifford comparison]
\label{exc:central-torus-lift}
Let \(X\le K\) be normal subgroups of a finite group \(D\), and let \(Z\lhd D\)
with \(Z\le\Z(K)\). Suppose that \(p\nmid[K:XZ]\). For \(P_X\in\Syl_p(X)\), put
\(P=P_XZ_p\), \(C=N_D(P)\), \(N=N_K(P)\) and
\(N_X=N_X(P_X)\).
Suppose \(C\times\mathcal H_p\)-stable subsets
\(\mathcal X\subseteq\Irr_{p'}(X)\) and
\(\mathcal Y\subseteq\Irr_{p'}(N_X)\) admit the equivariant
comparison of {\rm Lemma~\ref{red:triples-above-normal}} relative
to \(D,C\). Then, \(P\in\Syl_p(K)\), and the induced comparison
pairs \(\Irr_{p'}(K\mid\mathcal X)\) with
\(\Irr_{p'}(N\mid\mathcal Y)\).
It preserves the scalar character on \(Z\) and commutes with
twisting by linear characters of \(K/X\cong N/N_X\).
This conclusion allows \(p\mid|Z|\).
\end{lemma}
\begin{proof}
Since \(Z_p\) is central in \(K\), its intersection with \(X\)
lies in every Sylow \(p\)-subgroup of \(X\).
Thus, \(P=P_XZ_p\) is Sylow in \(XZ\), hence in \(K\).
Also, \(P\cap X=P_X\). Because \(D\) preserves \(X,Z_p\),
an element of \(D\) normalizes \(P\) exactly when it normalizes
\(P_X\). Sylow conjugacy in \(X\lhd D\) now gives
\(D=XC\), \(K=XN\) and \(X\cap C=N_X\).
Also, \(C_D(X)\le C\), since a centralizer of \(X\) normalizes
\(P_X\) and \(Z_p\).
Apply Lemma~\ref{red:triples-above-normal} with
\((U,V,N,N')=(D,C,K,N)\).
Its common Clifford representation gives the same linear
twist on both sides, and its central scalar assertion applies
to every \(z\in Z\).

Let \(\Theta\) lie above \(\theta\in\mathcal X\), and let
\(\Theta'\) be its image above the matched \(\eta\in\mathcal Y\).
Lemma~\ref{red:triples-above-normal} gives
\(\Theta(1)\eta(1)=\Theta'(1)\theta(1)\).
Since \(\theta(1),\eta(1)\) are prime to \(p\),
\(p\nmid\Theta(1)\) if and only if \(p\nmid\Theta'(1)\).
Restricting the comparison to these characters proves the claim,
without a cyclicity or extension assumption on \(K/X\).
\end{proof}

\begin{lemma}[Twist on a quotient section]
\label{exc:central-section-twist}
Let \(K\lhd B\), with \(B=KB_P\) and \(K\cap B_P=L\).
Let \(\kappa\in\Irr(K)\) be linear and \(B\)-invariant.
Then, the pair of twists \(\kappa,\kappa|_L\) multiplies the common factor \(c\)
by one factor \(c_\kappa\) on \(B/K\).
For a normalized section \(j\mapsto b_j\in B_P\) and \(m=|j|\), the power factor is \(\prod_{a=0}^{m-1}c_\kappa(j^a,j)=\kappa(b_j^m)^{-1}\).
At \(x\in C_B(K)\cap B_P\), the scalar contributions agree.
If \(a\) normalizes \(B,K,B_P\) and \(\kappa^{(a,\sigma)}=\kappa\), the correcting functions agree.
\end{lemma}

\begin{proof}
First, for \(J=B/K\cong B_P/L\), take a section \(j\mapsto b_j\) in \(B_P\) with \(b_1=1\).
Put \(D_\kappa(kb_j)=\kappa(k)\) and \(h_{ij}=b_i b_j b_{ij}^{-1}\in L\).
Then, the factor is \(c_\kappa(i,j)=\kappa(h_{ij})^{-1}\) on \(J\).
The local model \(D_\kappa|_{B_P}\) has that factor on \(B_P/L\). Since \(D_\kappa(b_j)=1\), the product law gives \(1=D_\kappa(b_j^m)\prod_{a=0}^{m-1}c_\kappa(j^a,j)\), as claimed.
If \(a\) normalizes \(B_P\) and \(\kappa^{(a,\sigma)}=\kappa\),
\(D_\kappa^{(a,\sigma)}/D_\kappa\) is constant on each coset \(Kb_j\).
Thus, at \(j\) both models have twist \((D_\kappa^{(a,\sigma)}/D_\kappa)(b_j)\),
including the correction when \(b_j^a\ne b_j\).
\(D_\kappa(x)=(D_\kappa|_{B_P})(x)\) for a common centralizer element \(x\).
Consequently, both tensors have factor \(cc_\kappa\),
equal twists and equal scalars at \(x\).
\end{proof}

\begin{lemma}[Transfer from a central Levi series]
\label{exc:central-levi-series}
Let \(\mathbf G\) be a connected reductive group with split
Frobenius \(F=\phi^f\), and let \(\ell\) be an odd prime distinct
from the defining characteristic. Let \(\mathbf T\) have
Frobenius mark \(-q\), and put
\(T=\mathbf T^F\), \(T^*=(\mathbf T^*)^{F^*}\).
Suppose that \(s\in T^*\) has full centralizer
\(C_{\mathbf G^*}(s)=\mathbf K^*\), a proper Levi,
and let \(\mathbf K\) be its dual Levi containing \(\mathbf T\).
Put \(G=\mathbf G^F\), \(K=\mathbf K^F\),
\(H=N_K(\mathbf T)\), \(M=N_G(\mathbf T)\), and let
\(\kappa_s\in\Irr(K)\) be the linear character corresponding to \(s\).
Suppose that a unipotent character \(\beta\) of \(K\) and
\(\eta\in\Irr(H/T)\) have the full comparison \(\succeq_c\)
for the marked ambient automorphism and \(\mathcal H_\ell\) actions.
Then, the irreducible characters
\(\chi=\epsilon_{\mathbf G}\epsilon_{\mathbf K}
 R_{\mathbf K}^{\mathbf G}(\kappa_s\beta)\) and
\(\psi=\operatorname{Ind}_H^M((\kappa_s|_H)\eta)\)
have the same full comparison, with equal centralizer scalars.
\end{lemma}
\begin{proof}
For a regular inclusion \(\mathbf G\hookrightarrow\widetilde{\mathbf G}\),
put \(\Gamma=\widetilde{\mathbf G}^{F}\rtimes\langle\phi\rangle\),
\(B=N_\Gamma(\mathbf K)_{\kappa_s}\) and \(C=N_B(\mathbf T)\).
The marked tori in \(\mathbf K\) are \(K\)-conjugate, so
\(B=KC\) and \(K\cap C=H\).
Apply Lemma~\ref{exc:central-section-twist} to \(\kappa_s\).
It multiplies both factors by the same factor \(c_{\kappa_s}\)
on \(B/K\cong C/H\). If \((a,\sigma)\) fixes \(\kappa_s\beta\),
uniqueness of the rational series gives
\(\kappa_s^{(a,\sigma)}=\kappa_s\) and
\(\beta^{(a,\sigma)}=\beta\).
The same lemma therefore preserves the equal correcting functions
and centralizer scalars, even when \(\kappa_s\) does not extend to \(B\).

Finite-torus duality identifies the stabilizer of
\(\theta_s=\kappa_s|_T\) in \(M\) with \(H\), since the full
centralizer of \(s\) is \(\mathbf K^*\).
Thus, Clifford induction gives the stated irreducible \(\psi\).
The full centralizer inclusion also gives the stated irreducible
signed induction \(\chi\).
The assignment \(s\mapsto C_{\mathbf G^*}(s)\) commutes with
conjugation and prime-to-order powers. Hence, every joint stabilizer element transports \(\mathbf K\) and can be corrected to its marked stabilizer.
Proposition~\ref{exc:split-field-levi} and
Lemma~\ref{exc:e7-radical} carry the twisted comparison through
signed induction. On the local side, use the same coset corrections
in Clifford induction. The factors and mixed functions consequently
remain equal. Centralizing pairs act trivially on the paired
induction module, by the centralizer condition in
Proposition~\ref{exc:split-field-levi}. This proves the claim.
\end{proof}


\subsectionanchor{exc:e8-double}

Let \(X=E_8(q)=\mathbf G^F\), with \(q=r^f\), \(p\ne r\), and \(d=\operatorname{ord}_p(q)\in\{5,8,10,12\}\).
On \(A_4\perp A_4\) with the gluing in \citeby[proof of Lemma~12.7]{FeitMS}, put \(w=(c_5,c_5)\) at \(d=5\) and \(w=-(c_5,c_5)\) at \(d=10\).
\(W(A_4)^2\) acts trivially on \((Q(A_4)^\vee/Q(A_4))^2\), and \(-1\) fixes the gluing subgroup.
At \(d=8,12\), we set \(w=(h,h)\) on \(D_4\perp D_4\),
with \(h\in W(F_4)=\Aut(\Phi(D_4))\).
If \(d=8\), \(h\) is a negative four-cycle. If \(d=12\), \(h\) is a Coxeter element.
Put \(D=Q(D_4)^\vee/Q(D_4)\), the discriminant group of \(Q(D_4)\).
The overlattice \(Q(E_8)\) corresponds to \(\{(v,v):v\in D\}\) in \(D^2\).
Thus, \((h,h)\) acts on \(Q(E_8)\) and on \(\Phi(E_8)=\{\alpha\in Q(E_8):(\alpha,\alpha)=2\}\).
Since the diagram of \(E_8\) has trivial automorphism group, \(w\in W(E_8)\).

Let \(\mathbf T\) have mark \(w\) and \(T=\mathbf T^F\).
On each four-space \(w\) has characteristic polynomial \(\Phi_d\).
Thus, on \(Q(E_8)\), its characteristic and minimal polynomials are \(\Phi_d^2\) and \(\Phi_d\).
By \citeby[proof of Lemma~2.20(1)]{EnguehardMichel}, \(T\simeq C_{\Phi_d(q)}^2\). By \citeby[Theorem~4.2(iv) and Table~3]{ExcSpringer}, \(w\) is regular of order \(d\). The degrees of \(B=C_W(w)\) are \((20,30)\), \((8,24)\), and \((12,24)\) for \(d\in\{5,10\},8,12\), respectively. Thus, \(|B|\) is \(600,192,288\), respectively. Since \(p\equiv1\bmod d\), these orders are prime to \(p\). By \citeby[Theorem~3.2(2)]{EnguehardMichel}, \(P=T_p\), with \(P[p]=\ker(qw-1)\) on cocharacters modulo \(p\).

By \citeby[proof of Proposition~5.13]{SpinMa}, the connected centre of \(\Cen_{\mathbf G}^\circ(P[p])\) contains a Sylow \(\Phi_d\)-torus. Thus, \(\Cen_{\mathbf G}^\circ(P[p])=\mathbf T\) by full rank. By \citeby[Proposition~2.19(2) and Lemma~2.20(1)]{EnguehardMichel}, \(B\) acts faithfully on \(P[p]\), giving \(\Cen_X(P)=T\). \citeby[Theorem~3.3]{EnguehardMichel} gives \(\N_X(P)=\N_X(\mathbf T)\), since \(P\) is characteristic in \(T\).
By self-duality in type \(E_8\), the formulas
\(\Cen_{X^*}(P^*)=T^*\) and \(\N_{X^*}(P^*)=\N_{X^*}(\mathbf T^*)\) hold for \(P^*\in\Syl_p(X^*)\) in \(T^*\).

Given \(s\in T^*\), we write \(R_s=\{\alpha\in\Phi(E_8):\alpha(s)=1\}\).
Its rational span is \(w\)-stable, so \(\dim\Q R_s\in\{0,4,8\}\).
If \(d=5,10\) and \(\dim\Q R_s=4\), we have that the order-\(5\) part of \(w\) acts irreducibly on \(\Q R_s\).
A root subsystem of rank \(4\) has at most \(4\) components, so this order-\(5\) action fixes each component.
Thus, \(R_s\) and \(\Phi(E_8)\cap\Q R_s\) are irreducible and admit an order-\(5\) automorphism.
Since \(|W(D_4)\rtimes\mathfrak S_3|\) is prime to \(5\), both have type \(A_4\).
Consequently, \(R_s=\Phi(E_8)\cap\Q R_s\), and \(\Cen_{\mathbf G^*}(s)\) is a Levi.

If \(d=12\), then \(\gcd(\Phi_{12}(q),30)=1\).
Hence, the primes dividing \(|s|\) are good for \(E_8\).
By Geck--Hiss's centralizer result \citebyparen[proof of Proposition~5.13]{SpinMa}, \(\Cen^\circ_{\mathbf G^*}(s)\) is a Levi.
Since \(\mathbf G^*\) is simply connected, \(\mathbf K^*=\Cen_{\mathbf G^*}(s)=\Cen^\circ_{\mathbf G^*}(s)\)
by Steinberg's theorem \citebyparen[\S2.2]{GeckMalle}. For \(K=\mathbf K^F\) dual to \(\mathbf K^*\), we have that the series \(\mathcal E(K,s)\) is the central twist
\(\kappa_s\mathcal E(K,1)\), with \(\kappa_s\) dual to \(s\).
Thus, Corollary~\ref{exc:e8-toral-central-transfer} transfers the comparison on \(\mathcal E(K,1)\)
through signed induction to \(X\) and Clifford induction to \(M=\N_X(P)\).

\begin{proposition}[Order \(12\) in \(E_8\)]
\label{exc:e8-twelve}
Let \(G=E_8(q)\), \(\operatorname{ord}_\ell(q)=12\), \(P\in\Syl_\ell(G)\), and \(M=\N_G(P)\).
Then, the mark \(w\) above gives \(\imn(G,\ell)\) on \(\Irr_{\ell'}(G)\) and \(\Irr_{\ell'}(M)\).
Given \(s\in T^*\) with proper nontoral centralizer \(\mathbf K^*=\Cen_{\mathbf G^*}(s)\),
we have that the group \(\mathbf K_{\rm der}^F\) is \({}^3D_4(q)\) or \(\operatorname{SU}_3(q^2)\).
\end{proposition}

\begin{proof}
Given \(s\in T^*\), the Levi \(\mathbf K^*=\Cen_{\mathbf G^*}(s)\) has semisimple rank \(0,4\) or \(8\).
Rank \(8\) gives \(s=1\) since \(\Z(\mathbf G^*)=1\).
Suppose that \(\dim\Q R_s=4\). Then, \(w\) has polynomial \(\Phi_{12}\) on \(\Q R_s\)
and permutes the components of \(R_s\) transitively.
If \(R_s\) is irreducible, then \(R_s=A_4\) or \(D_4\).
In \(A_4\), the signed action \(\pm\pi\) for \(\pi\in\mathfrak S_5\) has no eigenvalue of order \(12\).
If \(R_s=D_4\), a diagram image of order \(\le2\) implies
that \(w\) is conjugate into \(W(B_4)\).
Thus, each eigenvalue \(x\) satisfies \(x^j=\pm1\) for some \(j\le4\), which excludes order \(12\).
Consequently, the diagram image for \(D_4\) has order \(3\).
If \(R_s=A_2^2\), \(w^2\) on one \(A_2\) has eigenvalues of order \(6\),
so its image in \(\Aut(\Phi(A_2))/W(A_2)\) is nontrivial.
If \(R_s=A_1^4\), the polynomial \(x^4\pm1\ne\Phi_{12}(x)\).
Consequently, the Levi \(\mathbf K\) has simply connected derived group \(\mathbf K_{\rm der}\).
Then, \(H=\mathbf K_{\rm der}^F\) is \({}^3D_4(q)\) or \(\operatorname{SU}_3(Q)\), with \(Q=q^2\).

For every proper centralizer Levi, Section~\ref{exc:e8-double} gives
\(C_G(P)=T\), \(M=N_G(\mathbf T)\), and the dual identities.
Here, \(|W_{\rm rat}|=288\) and \(\ell\ge13\), so
\(\ell>5\) and \(\ell\nmid|W_{\rm rat}|\).
Proposition~\ref{exc:e8-proper-levi-factors} gives the unipotent
comparison on \(K=\mathbf K^F\) and \(L=N_K(\mathbf T)\), above
\(1_T\), with the induced field and diagram operations.
For the exchanged \(A_2\)-components, projection to one component
identifies their exchange with the component Frobenius on
\(\operatorname{SU}_3(q^2)\); this is one of the rational-factor
operations in that proposition. The adjoint quotient construction
includes the full finite groups and their torus normalizers.
Let \(\tau\leftrightarrow\eta\) be a paired unipotent label, and put
\(B=N_\Gamma(\mathbf K)_{\kappa_s\tau}\) and \(B_P=N_B(P)\)
in the ambient field overgroup \(\Gamma\), as in that construction.
On the common quotient section \(j\mapsto b_j\in B_P\), twisting by
\(\kappa_s\) adds the factor
\(\kappa_s(b_i b_j b_{ij}^{-1})^{-1}\) to both models, by
Lemma~\ref{exc:central-section-twist}.
Corollaries~\ref{exc:canonical-field-inertia} and
\ref{exc:e8-toral-central-transfer} then give \(\succeq_c\) on
\(G,M\), retaining the mixed functions and centralizing scalars.
If \(\Cen_{\mathbf G^*}(s)=\mathbf T^*\), the same corollary takes the source \(\theta_s\) on \(T\).
If \(s=1\), by \citeby[Theorem~D]{RSST}, we obtain the comparison at \((\mathbf T,1_T)\) for \(G\).
Finally, for each \(s\) with \(\mathcal E(G,s)\cap\Irr_{\ell'}(G)\ne\varnothing\),
the Jordan degree formula \citebyparen[Proposition~11.5.6]{ExcDM} gives \(|\Cen_{G^*}(s)|_\ell=|G^*|_\ell\).
Thus, \(s\in T^*\) after conjugation. By \citeby[Proposition~5.11]{SpinMa},
\(s^{G^*}\cap T^*=s^{\N_{G^*}(\mathbf T^*)}\).
By \citeby{Clifford1937}, each \(\psi\in\Irr_{\ell'}(M)\) lies over one orbit in \(\Irr(T)\).
Since \(P\ne1\) and \(G\) is simple, \(M<G\).
Consequently, the orbit bijections give \(\succeq_c\) on \(\Irr_{\ell'}(G),\Irr_{\ell'}(M)\)
by Lemma~\ref{gen:packet-union}.
\end{proof}

\subsectionanchor{exc:f4g2}

Let \(d=\operatorname{ord}_p(q)\). If \(X=F_4(q)\) with \(q>2\), mark \(\mathbf T\) by a negative four-cycle in \(W(B_4)\le W(F_4)\) at \(d=8\). At \(d=12\), a Coxeter element with exponents \(1,5,7,11\) marks \(\mathbf T\) \citebyparen[\S5.4]{ExcSpringer}. If \(X=G_2(q)\), the marks at \(d=3,6\) are \(c^2,c\), respectively, for a Coxeter element \(c\) \citebyparen[Theorem~4.2]{ExcSpringer}. Since the mark \(w\) has polynomial \(\Phi_d\) in each case, \(|\mathbf T^F|=\Phi_d(q)\).

Since \(d\) divides one degree in \(2,6,8,12\) or \(2,6\), respectively, \(P=(\mathbf T^F)_p\) is cyclic and Sylow by \citeby[Theorem~25.14]{MalleTesterman}. Also \(d\mid p-1\) gives \(p\nmid |W|\), and \citeby[Proposition~2.2]{MalleSemisimpleSubnormalisers} gives \(\N_X(P)=\N_X(\mathbf T)\). Since \(-I\in C_W(w)\), its lift \(b\) gives \([u,b]=u^{-2}\) for \(u\in P\). Thus, \([P,\N_X(P)]=P\). Proposition~\ref{exc:f4-three-orders} gives \(\imn(X,p)\) for \(F_4(q)\), including characteristic \(2\), and Corollary~\ref{exc:g2-family} gives it for \(G_2(q)\).

Let \(X=F_4(q)\), \(q=r^f\) and \(d=3,6\), with \(\delta=1,-1\), respectively.
If \(q\) is even, we let \(\gamma\) be the exceptional isogeny with \(\gamma^2=F_2\).
The pinned group \(E\) is \(\langle F_r\rangle\) for odd \(q\) and \(\langle\gamma\rangle\) for even \(q\).
Take Coxeter rotations \(c_1,c_2\) in the long and short \(A_2\) factors, respectively.
Thus, \(w=\delta(c_1,c_2)\) has polynomial \(\Phi_d^2\).
By \citeby[proof of Lemma~2.20(1)]{EnguehardMichel}, \(T\simeq C_{\Phi_3(\delta q)}^2\). Thus, \(|T|\) is odd and \(p\ge7\), so \(p\nmid|W(F_4)|\). The degrees \(6,12\) give the two \(p\)-factors of \(|X|\), so \(P=T_p\). Hence, \(P[p]=\ker(qw-1)\) on cocharacters modulo \(p\). By \citeby[Theorem~4.2(iv) and Table~4]{ExcSpringer}, \(w\) is regular. By \citeby[proof of Proposition~5.13]{SpinMa}, \(\Cen_{\mathbf G}^\circ(P[p])=\mathbf T\) since the Sylow \(\Phi_d\)-torus has full rank. By \citeby[Lemma~2.20(1)]{EnguehardMichel}, \(C_W(w)\) acts faithfully on \(P[p]\), giving \(\Cen_X(P)=T\). \citeby[Theorem~3.3]{EnguehardMichel} gives \(M=\N_X(P)=\N_X(\mathbf T)\). By \citeby[Proposition~5.11]{SpinMa}, \(t^X\cap T=t^M\) for \(t\in T\), with the dual formulas for \(T^*\).

With \(A=\N_{\Aut(X)}(\mathbf T)\), we choose \(b\in M\) above inversion \(z=-I\).
Since \(b^2\in T\) and \(b^2\) is fixed by inversion, \(b^2=1\).
Conjugation by \(t\in T\) acts by \(b\mapsto t^{-2}b\) in right-action notation.
Thus, \(Tb\) is one free \(T\)-orbit.
The Weyl element \(z=-I\) is fixed by \(A\), including \(\gamma\).
Consequently, \(A=T\rtimes\Cen_A(b)\) and \(M=T\rtimes\Cen_M(b)\).
Given \(\theta\in\Irr(T)\), we choose \(\widehat\theta\) on \(A_\theta\) with
\(\widehat\theta|_T=\theta\) and \(\widehat\theta|_{\Cen_A(b)_\theta}=1\).
If \(a\in\Cen_A(b)\) and \(\theta^{(a,\sigma)}=\theta\), we find \(\widehat\theta^{(a,\sigma)}=\widehat\theta\).
Thus, when \(M_\theta=T\), we find that the extension
\(\operatorname{Ind}_{A_\theta}^{MA_\theta}\widehat\theta\) of \(\operatorname{Ind}_T^M\theta\) has twist \(1\) at each joint stabilizer \((a,\sigma)\).

By \citeby[Proposition~9.13]{FeitMS}, an isolated \(s\in T^*\setminus\{1\}\) has order \(3\) and root type \(A_2^2\).
Consequently, such an \(s\) occurs only when \(\delta q\equiv1\bmod3\).
If \(\delta q\equiv1\bmod3\), the two central points \(s,s^{-1}\) of order \(3\) are rational.
They satisfy \(s^z=s^{-1}\). Both rational factors have sign \(\delta\).
The Jordan labels \((\lambda_1,\lambda_2)\) are partitions of \(3\). The degrees on each factor are \(1,q(q+\delta),q^3\), prime to \(p\) since \(\delta q\) has order \(3\) modulo \(p\). Since \(P^*=T^*_p\) centralizes \(s\), the Jordan multiplier is prime to \(p\). By \citeby[Proposition~7.7 and Theorem~7.8]{SpinMa}, the local labels over \(\theta^M\) range over \(\Irr(M_\theta/T)\). Connectedness of \(\Cen_{\mathbf G^*}(s)\) gives \(M_\theta/T=C_{W(A_2)^2}(w)=\langle c_1\rangle\times\langle c_2\rangle\). Thus, for \(\eta_i\in\Irr(\langle c_i\rangle)\), the character \(\widehat\theta|_{M_\theta}(\eta_1\boxtimes\eta_2)\) has values in \(\mu_3\).
The pinned field action fixes \(\eta_i\). Its correction by \(z\) also acts trivially on each \(c_i\).
If \(q\) is even, choose the map for \(\langle c_2\rangle\) by \(\gamma\) from \(\langle c_1\rangle\).
Then, \(\gamma(\eta_1,\eta_2)=(\eta_2,\eta_1)\) in these coordinates since \(F_2\) fixes \(\eta_i\).
On the global side, \(\gamma(\lambda_1,\lambda_2)=(\lambda_2,\lambda_1)\)
by \citeby[Propositions~9.13--9.14]{FeitMS}.
Thus, transport of \(\lambda_1\leftrightarrow\eta_1\) by \(\gamma\) selects \(\lambda_2\leftrightarrow\eta_2\),
giving the equivariant pairing \((\lambda_1,\lambda_2)\leftrightarrow(\eta_1,\eta_2)\).

Given \(\nu\in\Irr(M_\theta)\), we put \(\psi=\operatorname{Ind}_{M_\theta}^M\nu\).
By \citeby{Clifford1937}, \(A_\psi=M(A_\theta)_\nu\).
Thus, for \(x\in(A_\theta)_\nu\) mapping to a generator of \(A_\psi/M\) of order \(m\),
we extend \(\nu\) by \(\widehat\nu(x)^m=\nu(x^m)\).
Since \(\nu(x^m)\in\mu_3\), we choose \(\widehat\nu(x)\in\mu_{3m_3}\), where \(m_3=3^{v_3(m)}\).
Put \(f_3=3^{v_3(f)}\) and \(h=\operatorname{ord}_p(r)\).
Since \(\operatorname{ord}_p(q)=h/\gcd(h,f)\) has \(3\)-part \(3\), \(h_3=3f_3\).
\(m\mid 2f\) and \(h\mid p-1\), so \(3m_3\mid3f_3\mid p-1\).
Consequently, \(\HH\) fixes \(\widehat\nu\) and its induction.

By \citeby[proof of Proposition~9.13, Case~2]{FeitMS}, \(\mathcal E(X,s)\) has rational characters. Uniformity of \(\chi\) follows from its \(A_2^2\) label. For even \(q\) and \(\lambda_1\ne\lambda_2\), \citeby[Proposition~9.13(iii)]{FeitMS} gives \(E_\chi=\langle F_2\rangle\).
If \(q\equiv-1\bmod3\) and \(E_\chi\le\langle F_r\rangle\), \citeby[proof of Proposition~9.13, Case~2]{FeitMS} gives a rational \(\widehat\chi\).
For other odd \(|E_\chi|\), the unique real extension \(\widehat\chi\) has \(\Q(\widehat\chi)=\Q(\chi)\) by \citeby[Lemma~3.1]{FeitMS}.
At even \(|E_\chi|\) and \(E_\chi\le\langle F_r\rangle\), its involution is \(j=F_r^{f/2}\).
By \citeby[Theorem~3.1.3(ii)]{ExcKaw}, \(\langle\operatorname{Ind}_{X^j}^X1,\chi\rangle_X=1\).
The rational permutation module on \(X/X^j\) gives a rational \(\widehat\chi\).
If \(q\) is even and \(\lambda_1=\lambda_2\), \citeby[Proposition~9.14(ii)]{FeitMS} gives \(\widehat\chi\) over \(\Q(\zeta_3)\).
Thus, \(\widehat\chi\) is \(\HH\)-fixed since \(p\equiv1\bmod3\).

For nonisolated \(s\ne1\) on the torus, the root system \(R_s\) has rank \(0\) or \(2\), by \(\Phi_d^2\).
If \(R_s\) has rank \(2\), both \(R_s\) and \(\Phi(F_4)\cap\Q R_s\) admit an order-\(3\) rotation.
Since \(3\nmid|\Aut(\Phi(B_2))|\cdot|\Aut(\Phi(A_1^2))|\), both systems have type \(A_2\).
Consequently, we find \(R_s=\Phi(F_4)\cap\Q R_s\).
If \(q\) is even, an odd power of \(\gamma\) exchanges \(\Phi_{\rm long}\) and \(\Phi_{\rm short}\).
A unit power satisfies \(R_{s^a}=R_s\) for \(\gcd(a,|s|)=1\).
\(W(F_4)\) fixes \(\Phi_{\rm long},\Phi_{\rm short}\) as sets.
Thus, if \(R_s=A_2\), every \((a,\sigma)\) in the joint stabilizer of \(s\) has outer part in \(\langle\gamma^2\rangle\).

If \(R_s=A_2\), \(M_\theta/T\) is the rotation subgroup of order \(3\).
Let \(U\) be the marked field lift with \(U|_{M/T}=1\) and \(U^f=w^{-1}\) modulo \(T\).
A rational Weyl transporter \(h\) stabilizing \(\Q R_s\) satisfies \(hw=wh\), so its action on \(\Q R_s\) is in the rotation group \(C_6\).
Extend \(\eta\in\Irr(M_\theta/T)\) to \(\xi\in\Irr(C_6)\) with \(\xi(z)=1\).
On the stabilizer of \(\Q R_s\) modulo \(T\), we choose \(hU^i\mapsto\xi(h|_{\Q R_s})\alpha^i\) with \(\alpha^f=\xi(w^{-1}|_{\Q R_s})\).
Thus, \(\alpha\in\mu_{3f_3}\) can satisfy the relation for \(U^f\).
Since \(3f_3\mid p-1\), \(\HH\) fixes \(\alpha\).
For \((a,\sigma)\) in the joint stabilizer, corrected by \(h\), the same formula is defined at \(hU^i\).
Consequently, the product with \(\widehat\theta\) on \(A_\theta\)
gives an extension \(\widehat\psi\) on \(M A_\theta\) by Clifford induction.
Thus, \(\widehat\psi^{(a,\sigma)}=\widehat\psi\) at each joint stabilizer \((a,\sigma)\).

For \(R_s=\varnothing\) or \(A_2\), we have that the characters \(\chi\) are uniform by
\citeby[Theorem~3.3.22]{GeckMalle} and the type \(A\) formulas.
They are real since \(s^z=s^{-1}\) and opposition fixes each \(A_2\) partition.
If \(|E_\chi|\) is odd, we choose \(\widehat\chi\) by \citeby[Lemma~3.1]{FeitMS}, the unique real extension of \(\chi\).
If \(|E_\chi|\) is even, take its involution \(j=F_r^{f/2}\) in the field group
or \(j=\gamma^f\) in the exceptional group.
Thus, \(j^2=F_q\) on \(\mathbf G\), so \(\langle\operatorname{Ind}_{X^j}^X1,\chi\rangle_X=1\)
by \citeby[Theorem~3.1.3(ii)]{ExcKaw}.
Since \(E\) acts on \(X/X^j\), the rational permutation module \(\Q[X/X^j]\)
gives \(\widehat\chi\) with \(\widehat\chi^{(a,\sigma)}=\widehat\chi\) for each \((a,\sigma)\) in the joint stabilizer.
For the unipotent comparison at \(1_T\) when \(q\) is even, see Corollary~\ref{exc:f4assembly}.
\begingroup
\setlength{\emergencystretch}{3em}

\subsection{Scalar tori in \texorpdfstring{\(E_6\) and \({}^2E_6\)}{E6 and twisted E6}}
\label{exc:six-positive-apartment}
\hypertarget{work-E6T1}{}Let \(X=\mathbf G^F\) be simply connected of type \(E_6^\epsilon\),
with \(q=r^f\) and an odd prime \(\ell\mid q-1\).
Given an \(F\)-stable Borel pair \(\mathbf T\le\mathbf B\), we put \(T=\mathbf T^F,\allowbreak\; B=\mathbf B^F,\allowbreak\; M=N_{\mathbf G}(\mathbf T)^F\), and \(W=M/T\).
Suppose that \(\ell\nmid|W|\). Then, \(\ell\ge7\) in split type and \(\ell\ge5\) in twisted type.
By \citeby[Theorem~6.2]{SF}, \(\Irr_{\ell'}(X)\) and \(\Irr_{\ell'}(M)\) admit an equivariant bijection.
For \((\chi,\psi)\) from \(\operatorname{Ind}_B^X\theta\) and \(\operatorname{Ind}_T^M\theta\),
we compare the models.
The maps \(\gamma,\phi\) satisfy \(\phi\gamma=\gamma\phi\),
and in twisted type \(\phi^f=\gamma\) on \(X\).
The adjoint torus \(T_{\rm ad}\) gives the diagonal action
with \(|T_{\rm ad}/\operatorname{im}(T)|=\gcd(3,q-\epsilon)\) by \citeby[(10.1)--(10.2)]{FeitMS}.
For the exceptional cover at \({}^2E_6(2)\), see Corollary~\ref{exc:e6-six-assembly}.

\begin{lemma}[Rational flags]
\label{exc:six-apartment-sylow}\leavevmode\hypertarget{work-E6T2}{}
Put \(P=O_\ell(T)\). Then,
\(P\in\Syl_\ell(X)\) and \(\N_X(P)=M\).
The rational flags fixed by \(P\) are the rational Borels containing \(\mathbf T\).
\end{lemma}

\begin{proof}
By rational Bruhat decomposition \citebyparen[Chapter~4]{ExcDM},
\([X:B]=\sum_{w\in W}q^{l_{\rm abs}(w)}\equiv |W|\bmod\ell\).
The radical \(U_B\) has order \([B:T]\), an \(r\)-power, so \(P\in\Syl_\ell(B)\).
Thus, \(P\in\Syl_\ell(X)\).
Let \(\delta\) be the diagram part of \(F\) and, for an orbit \(I\) of \(\delta\) on simple nodes, put \(y_I=\sum_{i\in I}\alpha_i^\vee\).
The split cocharacter space \(\sum_I\Q y_I\) contains a strictly dominant cocharacter \(y\).
Thus, for every root \(\alpha\), some \(\langle\alpha,y_I\rangle\ne0\).
Since \(|I|\le2\) and the system is simply laced, \(0<|\langle\alpha,y_I\rangle|\le4<\ell\).
For \(\xi\in\F_q^\times\) of order \(\ell\), \(y_I(\xi)\in P\) and \(\alpha(y_I(\xi))\ne1\).
Consequently, \(\Cen_{\mathbf G}(P)^\circ=\mathbf T\).
Thus, \(\N_X(P)\le M\), and \(P=O_\ell(T)\) gives \(M\le\N_X(P)\).
Finally, if an \(F\)-stable Borel \(\mathbf B'\) contains \(P\), Sylow conjugacy in \(\mathbf B'^F\)
gives a rational maximal torus \(\mathbf T'\le\mathbf B'\) with \(P\le\mathbf T'^F\).
Since \(\mathbf T'\le\Cen_{\mathbf G}(P)^\circ=\mathbf T\), \(\mathbf T'=\mathbf T\).
Conversely, every rational Borel containing \(\mathbf T\) contains \(P\).
\end{proof}

\begin{lemma}[The rank-one torus criterion]\label{exc:six-rank-one-torus}
Let \(X=E_{6,\mathrm{sc}}^\epsilon(q)\), with maximally split Borel
pair \((\mathbf B,\mathbf T)\), \(T=\mathbf T^F\), and diagram part
\(\delta\) of \(F\).
For a \(\delta\)-orbit \(I\) on simple roots, put
\(s_I=\prod_{i\in I}s_i\) and
\(\mathbf T_I=\mathbf T\cap[\mathbf L_I,\mathbf L_I]\), where
\(\mathbf L_I\) is the standard Levi for \(I\).
For every \(\theta\in\Irr(T)\),
\(s_I\theta=\theta\) if and only if \(\theta|_{\mathbf T_I^F}=1\).
The same assertion holds for a relative reflection and its transported torus.
\end{lemma}
\begin{proof}
The roots in \(I\) are mutually orthogonal, and \(|I|\le2\).
Write \(\Lambda=X^*(\mathbf T)\) and let \(R\) be its root lattice,
so \([\Lambda:R]=3\).
If \(v=\sum_{i\in I}a_i\alpha_i\in\Lambda\), with \(a_i\in\Q\),
coroot pairing gives \(2a_i\in\mathbb Z\), while \(3v\in R\) gives
\(3a_i\in\mathbb Z\). Hence \(a_i\in\mathbb Z\), proving saturation
of the span of these roots in \(\Lambda\).
Represent \(\theta\) by \(x\in\Lambda/(q\delta-1)\Lambda\) and put
\(c_i=\langle x,\alpha_i^\vee\rangle\).
If \(s_I\theta=\theta\), then
\(\sum_{i\in I}c_i\alpha_i=x-s_Ix=(q\delta-1)y\).
The root span is \(\delta\)-stable, and \(q\delta-1\) is invertible
both on it and on the quotient of \(\Q\Lambda\) by it.
Thus, \(y\) lies in that span; saturation gives
\(y=\sum_{i\in I}a_i\alpha_i\), with integral \(a_i\).
The restrictions to \(\mathbf T_I\) have fundamental-weight coordinates
\((c_i)\). The equality \((c_i)=(q\delta-1)(a_i)\) therefore gives
\(\theta|_{\mathbf T_I^F}=1\).
Conversely, this triviality expresses the coordinates in that form,
giving \(x-s_Ix\in(q\delta-1)\Lambda\).
Rational Weyl transport proves the last assertion.
\end{proof}


\subsectionanchor{exc:six-fixed-apartment}
Assume the hypotheses on \(X,P,T,M\) in
Lemma~\ref{exc:six-apartment-sylow}. Schaeffer Fry's bijection
\(\Irr_{\ell'}(X)\longrightarrow\Irr_{\ell'}(M)\) is equivariant
\citebyparen[Theorem~A]{SF}. Our pairing over \(A,H\) compares multiplicities over \(X,M\).
Let \(J\) be a finite \(\ell'\)-group of operators on \(X\)
that fix \((\mathbf B,\mathbf T)\). We allow any kernel of \(J\to\operatorname{Aut}(X)\).
The automorphisms from \(J\) are pinned field operators on \(X\), pinned diagram operators on \(X\) or diagonal operators via \(\mathbf T\) as in \citeby[(10.1)--(10.2)]{FeitMS}.
With \(A=X\rtimes J\), we put \(H=M\rtimes J\). We fix a complete DVR \(\mathcal O\) with fraction field \(K\) of
characteristic \(0\) and finite residue field \(k=\mathcal O/\mathfrak m\)
of characteristic \(\ell\).
\(K,k\) split \(A,H\) and the algebras below.

Given \(\theta\in\Irr(T)\), we write \(\mathcal O_\theta\) for the
rank one lattice for \(T\), also viewed as a lattice for \(B\)
via \(B\twoheadrightarrow T\). Put
\(V_A(\theta)=\operatorname{Ind}_B^A\mathcal O_\theta,\; V_H(\theta)=\operatorname{Ind}_T^H\mathcal O_\theta .\)
Given an indexed family \((\theta_i)_{i\in I}\), we put
\(V_Y=\bigoplus_{i\in I}V_Y(\theta_i)\) and
\(R_Y=\operatorname{End}_{\mathcal O Y}(V_Y)\) for \(Y\in\{A,H\}\).
Keep the index \(i\) even if two characters \(\theta_i,\theta_j\)
have equal reductions in \(k\). Thus, our reductions are \(\overline V_Y=k\otimes_{\mathcal O}V_Y\)
and \(\overline R_Y=k\otimes_{\mathcal O}R_Y\).

\begin{lemma}[Orbital matrices]
\label{exc:six-fixed-orbitals}\leavevmode\hypertarget{work-E6T10}{}
Restriction to \((A/B)^P=H/T\) followed by reduction modulo \(\mathfrak m\)
gives an algebra isomorphism
\(\overline R_A\cong\overline R_H.\)
The isomorphism maps each projection \(e_i\) onto \(V_A(\theta_i)\)
to the projection onto \(V_H(\theta_i)\). Hence, it maps each corner
\(e_j\overline R_A e_i\) onto \(e_j\overline R_H e_i\).
\end{lemma}
\begin{proof}
By Lemma~\ref{exc:six-apartment-sylow}, the set \((A/B)^P=H/T\)
consists of the apartments in \(X/B\) indexed by \(J\).
The stabilizer \(P\cap{}^aB\) of \(aB\) acts on the line \(aB\) by \({}^a\theta_i|_{P\cap{}^aB}\).
Since \(\ell\nmid |k^\times|\), the action of \(P\cap{}^aB\)
on the reduced line \(k(aB)\) is trivial. Thus, \(\overline V_A\) has a
\(P\)-stable basis whose \(P\)-fixed basis vectors have indices \(hT\in H/T\). The Brauer functor \(\operatorname{Br}_P\) on
\(kA\)-modules \citebyresult[\S2.B]{BDR} gives
\(\operatorname{Br}_P(\overline V_A)=\overline V_H\) as \(kH\)-modules.
In particular, \(\operatorname{Br}_P:\overline R_A\to
\operatorname{End}_{kH}(\overline V_H)\) is multiplicative, and it
maps \(e_i\) to the projection onto \(\overline V_H(\theta_i)\).

We check that the image of \(\overline R_A\) is precisely
\(\overline R_H\) on the bases of \(R_A,R_H\).
By the Bruhat decomposition of \(X\) \citebyparen[Chapters~3--4]{ExcDM},
the \(A\)-orbits on \((A/B)^2\) have representatives \((nB,B)\) for
\(nT\in H/T=W\rtimes J\). By Mackey decomposition \citebyparen[Problem~5.6]{IsaacsCT}, for \(i,j\in I\)
the orbit of \((nB,B)\) contributes a free line to \(e_jR_Ae_i\) if
\(\theta_j^n=\theta_i\) on \(T\), where
\(\theta_j^n(t)=\theta_j(n^{-1}tn)\). Indeed, \(B\cap{}^nB\)
contains \(T\), and both sources are trivial on
\(U\cap{}^n U\) for \(U=O_p(B)\), with \(p\) the characteristic
of \(\mathbb F_q\). The intersection of the orbit with
\(H/T\times H/T\) is the \(H\)-orbit of \((nT,T)\).
Its stabilizer is \(T\), so \(e_jR_He_i\) has a free line at \((nT,T)\) when \(\theta_j^n=\theta_i\) on \(T\).
For each such \(nT\), we normalize the matrix entry at
\((nB,B)\) or \((nT,T)\) to \(1\). The normalized basis of
\(e_jR_Ae_i\) then restricts to the basis of \(e_jR_He_i\) with entry \(1\).
Thus, the restricted matrices give a \(k\)-linear bijection
\(\overline R_A\longrightarrow\overline R_H\), with the products
given by \(\operatorname{Br}_P\).
\end{proof}

\begin{proposition}[Characters over the fixed flags]
\label{exc:six-apartment-bijection}\leavevmode\hypertarget{work-E6T11}{}
If \(J=1\), the construction gives a bijection
\(\Irr_{\ell'}(X)\longrightarrow\Irr(M).\)
For general \(J\),
it pairs the constituents of \(K\otimes_{\mathcal O}V_A\) and
\(K\otimes_{\mathcal O}V_H\) with equal multiplicities under restriction
to \(X,M\), respectively. The pairing for \(A,H\) is equivariant under \(\Irr(J/[J,J])\), under \(\mathcal H_\ell\), and under automorphisms
of \(A,H\) induced by \((\mathbf B,\mathbf T)\).
\end{proposition}
\begin{proof}
We index \(\Irr(T)\) without repetition by \(I\).
With fixed displacements \(w_1,w_2\in H/T\), the two orbit matrices on \(H/T\) in the product give \((hT)w_2\) between the two steps from \(hT\). Hence, the normalized matrices of
\(R_H\) give the groupoid algebra of \(W\rtimes J\) on \(\Irr(T)\)
with a cocycle \(\alpha\) from lifts in \(H\).
For each orbit \(\mathcal C\) and \(\theta\in\mathcal C\),
the summand of \(\overline R_H\) on \(\mathcal C\) is a matrix
algebra over \(k^\alpha[(W\rtimes J)_\theta]\). Indeed, one
transporter from \(\theta\) to each weight in \(\mathcal C\)
gives the matrix indices in \(\mathcal C\). With repeated \(\theta_i\), the matrix size is \(\lvert\{i\in I:\theta_i\in\mathcal C\}\rvert\).
The algebra \(k^\alpha[(W\rtimes J)_\theta]\) is a central
summand of \(kE\), where \(E\) extends \((W\rtimes J)_\theta\) by
\(\langle\operatorname{im}(\alpha)\rangle\le k^\times\). Since \(\ell\nmid |W\rtimes J|\,|k^\times|\), we find \(kE\) semisimple by \citeby[Theorem~1.9]{IsaacsCT}, and our chosen \(k\) splits \(E\).
Consequently, \(\overline R_H\) is split semisimple and so is
\(\overline R_A\) by Lemma~\ref{exc:six-fixed-orbitals}.

Since \(\mathcal O\) is complete, the idempotents \(\bar e_a\in\overline R_Y\) lift to a complete orthogonal
system \((e_a)_a\) in \(R_Y\).
By \citeby[Proposition~2.8]{AtiyahMacdonald}, on the free summand \(e_aR_Ye_b\), we obtain rank \(0\) across distinct blocks and rank \(1\) within one block.
For a fixed \(e_b\) in the block \(R_Ye\), we lift matrix units to \(u_a\in e_aR_Ye_b\)
and \(v_a\in e_bR_Ye_a\). Since \(v_a u_a\) is a unit in
\(\mathcal O e_b\), we normalize it to \(e_b\), whence
\(u_av_a=e_a\). Thus, \(u_av_c\) give matrix units and
\(R_Y\) is a product of algebras \(\operatorname{Mat}_d(\mathcal O)\).
The central idempotent \(e\) of a block of \(R_Y\) is uniquely
determined by \(\bar e\). Therefore, the common
\(\bar e\) pairs the simple constituents in \(K\otimes_{\mathcal O}V_A\)
and \(K\otimes_{\mathcal O}V_H\).

Let \(f\in R_A\) be a primitive idempotent for \(\chi\), and let
\(f'\in R_H\) be an idempotent above \(\operatorname{Br}_P(\bar f)\)
for the paired character \(\psi\). Then,
\(\operatorname{tr}(f)=\chi(1)\) and \(\operatorname{tr}(f')=\psi(1)\).
On the \(P\)-stable basis of \(\overline V_A\), the diagonal
entries of \(\bar f\) are constant on each \(P\)-orbit \(\mathcal Q\).
Since \(|\mathcal Q|\equiv0\pmod{\ell}\) if \(|\mathcal Q|>1\),
\(\operatorname{tr}(\bar f)=\operatorname{tr}(\operatorname{Br}_P(\bar f))\)
on the fixed lines \((A/B)^P\). Hence, \(\chi(1)\equiv\psi(1)\pmod{\ell}\).
By \citeby[Lemma~5.2]{IsaacsCT}, each \(\psi\in\Irr(H)\) occurs in
\(K\otimes_{\mathcal O}V_H\). Since \(T\lhd H\) is abelian, \(\psi(1)\mid[H:T]\) by \citeby[Theorem~6.15]{IsaacsCT}. Since \(\ell\nmid[H:T]\),
all \(\chi\) have \(\ell'\)-degree. If \(J=1\),
\(\lvert\Irr_{\ell'}(X)\rvert=\lvert\Irr(M)\rvert\) follows from \citeby[Theorem~6.2]{SF}. Thus, every
\(\chi\in\Irr_{\ell'}(X)\) occurs over \(V_A\).

By \citeby[Problem~5.6]{IsaacsCT} on \(X\) and \(M\), the restrictions
\(V_A\!\downarrow_X\) and \(V_H\!\downarrow_M\) are direct sums
indexed by \((j,i)\in J\times I\) with weights \(\theta_i^j\).
Hence, the inclusions of \(R_A,R_H\) into the commutants over \(X,M\)
are compatible with the map on \((A/B)^P\). Given a primitive idempotent \(f\in R_A\) for \(\chi\), let \(e\)
be the central idempotent for \(\xi\in\Irr(X)\). Then, the multiplicity
\([\chi|_X,\xi]\) is the rank of \(ef\) on the multiplicity space \(L_e\).
Since \(L_e=\operatorname{im}(ef)\oplus\ker(ef)\) over \(\mathcal O\),
the rank of \(ef\) on \(L_e\) is the rank of \(\overline{ef}\) on
\(k\otimes_{\mathcal O}L_e\). By Lemma~\ref{exc:six-fixed-orbitals}, \(e,f\) reduce to the paired
idempotents over \(M,H\), respectively. Therefore, the multiplicities agree
over \(X,M\), and an extension to \(A\) is paired with an
extension to \(H\).

Finally, the coefficient action of \(\sigma\in\mathcal H_\ell\)
on the orbital from \((\theta_i,\theta_j)\) is the orbital
from \((\theta_i^\sigma,\theta_j^\sigma)\) on the chosen normalizer lifts \(n\).
An automorphism of \((A,H,\mathbf B,\mathbf T)\) maps \(A/B\) and
\((A/B)^P\) to themselves. It transports the orbital normalized at
\((nB,B)\) to the orbital normalized at its image; restriction gives
the same normalization at \((nT,T)\). Given \(\nu\in\Irr(J)\) of degree \(1\), the coset \(ajB\) with \(a\in X\)
has scaling factor \(\nu(j)^{-1}\) under \(V_A\otimes\nu\cong V_A\).
Hence, the orbital at \((nB,B)\) for \(nT=wj\) and the orbital at \((nT,T)\) both have twist factor \(\nu(j)^{-1}\).
Thus, the map \(\bar e\mapsto\bar e'\) is equivariant for
\(\sigma\), the automorphisms of \((A,H,\mathbf B,\mathbf T)\),
and the twists by \(\nu\).
\end{proof}

\hypertarget{work-E6T12}{}Suppose that the diagonal quotient is \(1\),
that \(\ell\nmid f\), and that the pinned outer group \(C\)
is cyclic. In type \({}^2E_6\), or in type \(E_6\) with \(f\) odd,
the pinned group \(C\) is cyclic.
Given a pair \((\chi,\psi)\) under the bijection, we put \(J=C_\chi=C_\psi\). Since \(J\) is cyclic, \(\chi\) extends to
\(\widetilde\chi\in\Irr(X\rtimes J)\)
\citebyparen[Corollary~11.22]{IsaacsCT}. The character \(\widetilde\chi\) occurs in
\(K\otimes_{\mathcal O}V_A\) by \citeby[Lemma~5.2]{IsaacsCT}, since
\(\chi\!\downarrow_B\) contains some \(\theta\in\Irr(T)\) inflated to \(B\).
Thus, Proposition~\ref{exc:six-apartment-bijection} pairs
\(\widetilde\chi\) with an extension \(\widetilde\psi\) of \(\psi\).
If a pair \((a,\sigma)\) fixes \((\chi,\psi)\) and
\(\widetilde\chi^{a\sigma}=\nu\widetilde\chi\) for
\(\nu\in\Irr(J)\) of degree \(1\), then
\(\widetilde\psi^{a\sigma}=\nu\widetilde\psi\) by equivariance.
Since \(Z(X)=1\), we have that the natural map
\(X\rtimes\operatorname{Aut}(X)_P\to\operatorname{Aut}(X)\)
has kernel \(C_{X\rtimes\operatorname{Aut}(X)_P}(X)\).
In particular, \(C_{X\rtimes\operatorname{Aut}(X)_P}(X)\) acts trivially
on the inflated characters \(\widetilde\chi,\widetilde\psi\).

\hypertarget{work-E6T13}{}Suppose that the pinned inertia group \(J\) is noncyclic. Write \(J=\langle a_1\rangle\times\langle a_2\rangle\)
with \(|a_i|=m_i\). Choose matrices \(D_i\) for \(a_i\)
on the representation affording \(\chi\) such that \(D_i^{m_i}=1\).
Then, \(D_1D_2D_1^{-1}D_2^{-1}=\zeta I\), where
\(\zeta^{m_1}=\zeta^{m_2}=1\). Thus, \(D_1,D_2\) and \(\zeta I\)
give an action extending \(\chi\) over a central extension
\(J^\sharp\) of \(J\) by \(\langle\zeta\rangle\), with the power
relations \(D_i^{m_i}=1\). The pinned group \(C\) acts trivially on \(J\) and on the chosen \(J^\sharp\). We apply the flag pairing to
\(J^\sharp\to J\), with separate indices in \(A/B\) and \(H/T\) for all
elements of \(\ker(J^\sharp\to J)\). If \(z\in\ker(J^\sharp\to J)\), then the
matrix for \(z\) on \((A/B)^P\) is its matrix on \(H/T\). Hence, the actions of \(z\) on the
two constituents paired by \(\bar e\) have congruent scalar values
in \(k\). Since \(z\) has \(\ell'\)-order, its scalar values over
\(K\) are equal. Therefore, a section \(J\to J^\sharp\)
gives equal projective factors on \(\chi,\psi\). Finally, for an action \((a,\sigma)\) fixing \((\chi,\psi)\),
the two quotient twists \(\nu\) agree by
\textup{Proposition~\ref{exc:six-apartment-bijection}}.

\subsectionanchor{exc:six-apartment-inertia}
\begin{theorem}[Positive scalar primes]
\label{exc:six-positive-family}
Let \(S=E_6^\epsilon(q)_{\mathrm{simple}}\), \(q=r^f\), and let
\(\ell\mid q-1\) be a prime with \(\ell\ge7\) in split type and
\(\ell\ge5\) in twisted type. The bijection \(\Omega\) of
{\rm Proposition~\ref{exc:six-apartment-bijection}} gives
\(\imn(S,\ell)\) on the universal cover \(X\) with \(M=N_X(P)\)
for every \(f\ge1\) and every central character of \(X\).
\end{theorem}
\begin{proof}
\hypertarget{work-E6T14}{}
Let \(\overline{\mathbf T}\) be the image of \(\mathbf T\) in the adjoint group.
Write \(\overline T_0\) for the image of \(T\) in \(\overline{\mathbf T}^F\)
and put \(\Delta=O_3(\overline{\mathbf T}^F)\) if \(3\mid q-\epsilon\)
and \(\Delta=1\) otherwise.
By Lang's theorem \citebyparen[Proposition~4.2.10]{ExcDM}, the map
\(\overline{\mathbf T}^F\to H^1(F,Z(\mathbf G))\) is onto with kernel
\(\overline T_0\). Since the quotient has order \((3,q-\epsilon)\),
the image of \(\Delta\) is \(H^1(F,Z(\mathbf G))\). If
\(\delta\in\Delta\cap\overline T_0\), the \(3\)-part of a preimage
of \(\delta\) in \(T\) also maps to \(\delta\).
Since \(\Delta\le\overline{\mathbf T}^F\), it fixes \(\mathbf T\) pointwise
and normalizes \((\mathbf B,\mathbf T)\).

Let \(C=\langle F_r|_X,\tau|_X\rangle\) with the pinned field operator
\(F_r\) and diagram involution \(\tau\).
In type \({}^2E_6\), \(F_r^f|_X=\tau|_X\)
\citebyparen[(10.1)--(10.2)]{FeitMS}. In particular, \(C\) is abelian,
and \(\tau\) normalizes \(\Delta\). The group
\(\Gamma=\Delta\rtimes C\) surjects onto \(\Out(X)\)
by \citeby[(10.1)--(10.2)]{FeitMS}. Since \(\Gamma\) fixes \(P\),
Lemma~\ref{exc:six-apartment-sylow} gives that
\(\Aut(X)_P=\operatorname{Inn}(M)\Gamma\).
The field operators in \(C\) act on
\(\overline{\mathbf T}^F\) by power maps. Hence, the Sylow
\(\ell\)-subgroup \(C_\ell\) of \(C\) acts on \(\Delta\) through
\((\mathbb Z/\exp(\Delta)\mathbb Z)^\times\), whose order is a \(\{2,3\}\)-number. Thus, \(\Gamma=\Gamma_0\times C_\ell\),
where \(\Gamma_0=\Delta\rtimes O_{\ell'}(C)\) and \(C_\ell\) is cyclic.

\hypertarget{work-E6T15}{}
With \(\psi=\Omega(\chi)\), we put \(J=\Gamma_\chi=\Gamma_\psi\).
Then, \(J=J_0\times L\) with \(J_0=J\cap\Gamma_0\)
and \(L=J\cap C_\ell\), since \((|\Gamma_0|,|C_\ell|)=1\).
For \((\gamma,\sigma)\in(\Gamma\times\mathcal H_\ell)_\chi\),
\(\Gamma_{\chi^\sigma}=\Gamma_\chi\), so \(\gamma\) normalizes
\(J\) and \(J_0\). Put \(h=|J_0|\). Let \(F_0\) be free on
\(\{x_j:j\in J_0\}\), with \(R_0=\ker(F_0\to J_0)\) for \(x_j\mapsto j\).
The group \(J_0^\sharp=F_0/([F_0,R_0]R_0^{\,h})\) has central kernel
\(K_0\) over \(J_0\), and \(K_0\) is finite since \(R_0\) is
finitely generated and \(K_0\) has exponent dividing \(h\).
Each automorphism of \(J_0\) acts on \(J_0^\sharp\)
by its permutation of the \(x_j\).

By \citeby[Theorem~11.7]{IsaacsCT}, \(\chi\) has a projective class in \(H^2(J_0,\mathbb C^\times)\). By \citeby[Theorem~11.15]{IsaacsCT}, choose its representative \(\alpha\) in a complement to \(B^2(J_0,\mathbb C^\times)\). Thus, \(\alpha^h=1\). The associated extension \(E\) of \(J_0\)
by \(\mu_h\) admits a homomorphism \(F_0\to E\) over \(J_0\).
Since the image of \(R_0\) lies in the central subgroup \(\mu_h\),
the map \(F_0\to E\) factors through \(J_0^\sharp\).
Thus, \(\chi\) extends to \(\widehat\chi\) on \(X\rtimes J_0^\sharp\).
The order \(|J_0^\sharp|\) is prime to \(\ell\). \(\widehat\chi\) occurs in \(K\otimes_{\mathcal O}V_{X\rtimes J_0^\sharp}\)
by \citeby[Lemma~5.2]{IsaacsCT} because \(\chi|_B\) contains a character
\(\theta\) inflated from \(T\). Hence,
Proposition~\ref{exc:six-apartment-bijection} pairs \(\widehat\chi\)
with an extension \(\widehat\psi\) on \(M\rtimes J_0^\sharp\).
If \((\gamma,\sigma)\) fixes \((\chi,\psi)\), the induced action on
\(J_0^\sharp\) gives
\(\widehat\chi^{\gamma\sigma}=\nu_{\gamma,\sigma}\widehat\chi\)
for a linear character \(\nu_{\gamma,\sigma}\) of \(J_0^\sharp\)
by \citeby[Corollary~6.17]{IsaacsCT}. Thus, by Proposition~\ref{exc:six-apartment-bijection},
\(\widehat\psi^{\gamma\sigma}=\nu_{\gamma,\sigma}\widehat\psi\).

We compare the scalars on \(C_{X\rtimes\Gamma}(X)\).
An element \((x,b)\) of \(C_{X\rtimes\Gamma}(X)\) has
\(b=\operatorname{Int}(x^{-1})\). Since \(C\) injects into \(\Out(X)/\Out_{\rm diag}(X)\),
\(b\in\Delta\). Thus, \(x\in T\), and
\(\lvert x\rvert\) is a power of \(3\) since its adjoint image is
\(b^{-1}\) and \(|Z(X)|\mid3\).
In particular, \((x,b)\in M\rtimes J_0\).
Given a lift \(y=(x,b^\sharp)\) in \(X\rtimes J_0^\sharp\), the order
of \(y\) is prime to \(\ell\), since \((x,b)\) is a \(3\)-element
and \(\ell\nmid|K_0|\). Let \(e,e'\) be primitive idempotents over \(\mathcal O\)
for \(\widehat\chi,\widehat\psi\), with \(\operatorname{Br}_P(\bar e)=\bar e'\). As \(y\) centralizes \(X\) and each selected summand affords \(\chi\) or \(\psi\) on the base group, \(ye=\lambda e\) and
\(ye'=\lambda' e'\). Since \(y\in M\rtimes J_0^\sharp\), its matrix on
\((A/B)^P=H/T\) is the local matrix of \(y\), where
\(A=X\rtimes J_0^\sharp\) and \(H=M\rtimes J_0^\sharp\).
\(y\) permutes the lines in \((A/B)^P\).
Hence, the submatrix of \(ye\) on \((A/B)^P\) reduces to \(\overline{ye'}\)
by Lemma~\ref{exc:six-fixed-orbitals}. Consequently,
\(\bar\lambda\bar e'=\bar\lambda'\bar e'\). Since \(\bar e'\ne0\)
and \(\lambda,\lambda'\) have \(\ell'\)-order, \(\lambda=\lambda'\).
In particular, the elements \((1,z)\) for \(z\in K_0\) give
the common character \(\lambda_0\) of \(K_0\).

\hypertarget{work-E6T16}{}
The group \(L\) acts trivially on \(J_0^\sharp\), since \(L\le Z(\Gamma)\) and conjugation fixes each \(x_j\).
Given \(a\in L\), we have that the twist \(\nu_{a,1}\) has order dividing \(|a|\):
the identity \(\widehat\chi^{a}=\nu_{a,1}\widehat\chi\) iterated
\(|a|\) times gives \(\nu_{a,1}^{|a|}=1\) by uniqueness of \(\nu_{a,1}\).
Since \(\ell\nmid|J_0^\sharp|\), \(\nu_{a,1}=1\).
Thus, both \(\widehat\chi,\widehat\psi\) are \(L\)-invariant.
For either choice \((Y,\eta)=(X,\widehat\chi)\) or
\((M,\widehat\psi)\), we put \(D=Y\rtimes J_0^\sharp\).
The \(L\)-invariant linear character \(\det\eta\) of \(D\)
extends to \(\delta\in\Irr(D\rtimes L)\) with \(\delta|_L=1\).
By \citeby[Theorem~8.15 and Lemma~6.24]{IsaacsCT}, choose the unique extension
\(\widetilde\eta\) with \(\det\widetilde\eta=\delta\) since \((\eta(1),|L|)=1\).
For \((\gamma,\sigma)\) fixing \((\chi,\psi)\), the twist of
\(\widetilde\eta\) restricts to \(\nu_{\gamma,\sigma}\) on \(J_0^\sharp\).
\(\gamma\) fixes \(L\) pointwise, so both determinants
on \(L\) remain trivial. Therefore, the twist \(\nu\) satisfies \(\nu^{\eta(1)}|_L=1\), whence \(\nu|_L=1\).
Thus, the twists on \(J_0^\sharp\times L\) coincide.

Choose a section \(s:J\to J_0^\sharp\times L\) extending the identity
on \(L\), with \(s(1)=1\). The factor at \(j,k\in J\) on each module is
\(\lambda_0(s(j)s(k)s(jk)^{-1})\). \(s(j)^\gamma s(j^\gamma)^{-1}\in K_0\) for the lifted action of
\(\gamma\) on \(J_0^\sharp\times L\). Since the scalar on \(K_0\)
and the twists \(\nu_{\gamma,\sigma}\) agree, the functions
\(\mu_{\gamma,\sigma}\) in \citeby[Lemma~1.4]{NSV} agree on \(J\).
The centralizer scalars remain equal on \(C_{X\rtimes\Gamma}(X)\),
which lies in \(M\rtimes J_0\). Hence, the triples on
\(G_0=X\rtimes\Gamma_{\chi^{\mathcal H_\ell}}\) and
\(H_0=M\rtimes\Gamma_{\psi^{\mathcal H_\ell}}\) satisfy
the relation \(\ge_c\) of \citeby[Definition~1.5]{NSV}.
Finally, apply Lemma~\ref{red:natural-triple-transport} to
\(A=X\rtimes\Gamma\), \(H=M\rtimes\Gamma\).
Here \(M=N_X(P)\), and \(\Gamma\) surjects onto \(\Out(X)\), so conjugation by \(A\) induces \(\Aut(X)\).
The resulting natural comparison gives \(\imn(S,\ell)\).
\end{proof}

\subsectionanchor{exc:six-positive-cubic-section}

\begin{lemma}[Cubic weights and opposition idempotents]
\label{exc:six-cubic-bruhat-data}
With \(X,T\) as above, let \(\theta\in\Irr(T)\) be dual to the cubic
class with connected centralizer \(A_2^3\) and component group \(C_3\).
Put \(R=A_2^3\), \(K_0=\mathbb Q(\sqrt q)\) and \(K=K_0(\zeta_3)\).
The \(3'\)-labels over \(\theta\) are the three extensions of each
constant triple \((i,i,i)\), with \(i\in\Irr(\mathfrak S_3)\).
The normalized Bruhat operators on the principal-series models admit
inverse transports between \(\theta\) and \(\theta^{-1}\), compatible
with field and graph operations. In each \(H_Q(A_2)\), for
\(Q\in\{q,q^2\}\), there are primitive idempotents \(e_i\) over \(K_0\)
fixed by opposition; at parameter \(1\) they give the local construction.
\end{lemma}
\begin{proof}
By \citeby[proof of Proposition~10.9]{FeitMS},
\(W_\theta=\mathfrak S_3^3\rtimes\langle c\rangle\), with \(c\) rotating
the factors. A nonconstant triple induces a character of degree divisible
by \(3\). Each constant triple extends by cyclic permutation on
\(U_i^{\otimes3}\); its three \(\Irr(\langle c\rangle)\)-twists have
\(3'\)-degree, since \(\dim U_i\in\{1,2\}\).
These nine labels correspond to the global cubic characters under
\(\Omega_3\) of \citeby[Theorem~6.2 and (2)]{SF}.

\hypertarget{work-E6T21}{}
For \(\theta,\theta^{-1}\), the subsystem \(R\) has positive roots
\(R^+\) relative to \(B\), with \(\theta\circ\alpha^\vee=1\)
for \(\alpha\in R\) on \(\mathbb F_q^\times\).
By \citeby[proof of Proposition~10.10, Step~7]{FeitMS},
\(v=w_0(E_6)w_0(R)\) takes \(\theta\) to \(\theta^{-1}\),
has \(v(R^+)=R^+\), and has a pinned lift \(n_v\)
fixed by field operator \(\phi\) and graph operator \(\gamma\). In particular, \(v^2=1\).
In \(W_\theta\), we find stabilizer \(\langle c\rangle\) for \(R^+\).
Put \(K_0=\Q(\sqrt q)\) and \(K=K_0(\zeta_3)\).

Given \(\eta\in W\theta\), put \(V_\eta=\operatorname{Ind}_B^X K_\eta\)
with \(\eta\) inflated from \(T\) to \(B\).
\(B_w:V_\eta\to V_{w\eta}\) denotes the operator
at \(n_w\), normalized by \(q^{-\ell(w)/2}\).
Since \(\eta^3=1\), \(\eta(T[2])=1\). The length-additive product
is \(B_{w_1}B_{w_2}=B_{w_1w_2}\), and the rank-one product has identity
coefficient \(1\) and \(B_a\)-coefficient
\(q^{-1/2}\sum_{t\in\mathbb F_q^\times}\eta(\alpha^\vee(t))\)
\citebyparen[Propositions~10.5.1, 10.7.3 and Corollary~10.7.4]{ExcCarter}.
Thus, for \(a=s_\alpha\), \(B_aB_a=1\) when
\(\eta\circ\alpha^\vee\ne1\), and otherwise
\(B_a^2=1+(\sqrt q-1/\sqrt q)B_a\). These identities apply at every
weight \(w\eta\).

By \citeby[Proposition~10.7.5]{ExcCarter}, the based algebra
for \(W_\theta=W(R)\rtimes\langle c\rangle\) contains \(H_q(W(R))\) on the simple reflections of \(R\), since \(|U_\alpha|=q\).
Since \(c(R^+)=R^+\), the operators satisfy
\(B_c^3=1\) after length normalization and evaluation on \(T[2]\).
Thus, \(\operatorname{End}_{KX}V_\theta=
H_q(A_2)^{\otimes3}\rtimes\langle B_c\rangle\).
\(v\) has no inversions in \(R^+\), so the two
\(B_v\) give inverse maps \(V_\theta\rightleftarrows V_{\theta^{-1}}\)
by \citeby[(10.14) and its proof]{FeitMS}. \(B_vB_{s_\beta}B_v^{-1}=B_{s_{v\beta}}\)
for each simple root \(\beta\) of \(R\). Hence,
\(B_vB_cB_v^{-1}=B_{vcv^{-1}}\in\{B_c,B_c^{-1}\}\). The field operator \(\phi\) fixes
the pinned lifts and \(\gamma\) permutes them. \(\sigma\in\operatorname{Gal}(K/K_0)\) gives \(B_w^\sigma\) as the operator at \(\eta^\sigma\).
On \(V^M_\eta=\operatorname{Ind}_T^M K_\eta\) the same
formulas for \(v,c,\phi,\gamma,\sigma\) hold in the group-algebra specialization \(q=1\),
since \(\eta(T[2])=1\).

\hypertarget{work-E6T22}{}
For the blocks of \(H_q(A_2)\) of degrees \(1,1,2\), choose
primitive idempotents \(e_i\) over \(K_0\) fixed by opposition.
If \(\dim U_i=1\), choose the central idempotent \(e_i\).
For \((2,1)\), write \(b\) for the central idempotent and put
\(T_{121}=T_1T_2T_1\). By \citeby[proof of Lemma~4.4, (4.2)]{FeitMS}, \(T_{121}^2 b=q^3 b\). Since \(T_{121}\) conjugates \(T_1\)
to \(T_2\), which differ in this block, \(T_{121}b\)
is nonscalar. Thus, \(e_i=b(1+q^{-3/2}T_{121})/2\)
is primitive and opposition fixes \(e_i\).
On \(V^M_\theta\), we choose \(e_i\) at \(q=1\).
Consequently, the idempotent
\(E_i=e_i^{\otimes3}(1+B_c+B_c^2)/3\) projects onto one
irreducible \(X\)- or \(M\)-submodule. Indeed, \(e_i^{\otimes3}\) selects a line in \(U_i^{\otimes3}\).
Among the three extensions of \(U_i^{\otimes3}\), just one
has \(B_c=1\) on that line. Also,
\(E_i\) is fixed by \(B_c\mapsto B_c^{-1}\), by \(\mathfrak S_3\) on \(U_i^{\otimes3}\), and by opposition in \(H_q(A_2)\).

Replacing \(q\) by \(Q\in\{q,q^2\}\) gives the stated idempotents in
\(H_Q(A_2)\), since \(\sqrt Q\in K_0\). The rank-one formulas likewise
use the root-group order \(Q\) in place of \(q\).
\end{proof}

\subsectionanchor{exc:six-folded-positive-section}
\begin{theorem}[Odd primes dividing \(q-1\)]
\label{exc:six-positive-all}
With \(X=E_{6,\mathrm{sc}}^\epsilon(q)\), we put \(S=X/Z(X)\).
If \(\ell\mid q-1\) is odd, \(\imn(S,\ell)\) holds on \(X\) with \(M=N_X(\mathbf T)\) for a
maximally split torus \(\mathbf T\). Put \(W=M/\mathbf T^F\).
If \(\ell\nmid |W|\), then \(M=N_X(P)\) for \(P\in\Syl_\ell(X)\)
as in {\rm Lemma~\ref{exc:six-apartment-sylow}}. Otherwise, \(M\) is the
local subgroup of {\rm \citeby[Theorem~6.2]{SF}}.
\end{theorem}
\begin{proof}
If \(\ell\nmid |W|\), we apply Theorem~\ref{exc:six-positive-family}.
For \(\epsilon=1\) and \(\ell\in\{3,5\}\), choose \(P\in\Syl_\ell(X)\) with \(N_X(P)\le M<X\) by \citeby[Theorem~6.2]{SF}; Theorem~\ref{exc:split-pinned-triple} applies to split type \(E_6\) with this \(M\).
Since \(|W(F_4)|=2^7 3^2\), it remains to take
\(X={}^{2}E_{6,\mathrm{sc}}(q)\) and \(\ell=3\mid q-1\).
\hypertarget{work-E6T24}{}
By \citeby[Theorem~6.2 and (2)]{SF}, a weight \(\theta\) of \(T\)
below a local \(3'\)-character has \(3\nmid[W:W_\theta]\)
for \(W=W(E_6)^\gamma=W(F_4)\).
In the numbering of \citeby[(10.23)]{FeitMS}, we put
\(c=s_2s_4(s_1s_6)(s_3s_5)\) in \(W(F_4)\).
On the \(\gamma\)-fixed space,
\(c\) has order \(12\) and exponents \(1,5,7,11\), so \(c^4\)
has no fixed vectors. On the \((-1)\)-space of \(\gamma\),
we choose the basis \(\alpha_1-\alpha_6,\alpha_3-\alpha_5\).
The reflections \(s_2,s_4\) act trivially on that basis,
and \(s_1s_6,s_3s_5\) are the two \(A_2\) reflections
since the Gram matrix is \(\left(\begin{smallmatrix}4&-2\\-2&4\end{smallmatrix}\right)\).
Thus, \(c^4\) has order \(3\) on the \((-1)\)-space of \(\gamma\),
with fixed space \(0\). Consequently, \(1+c^4+c^8\) is zero on the absolute lattice \(X^*(\mathbf T)\).
The Sylow condition gives \(w c^4 w^{-1}\in W_\theta\)
for some \(w\in W\). Thus, \(\theta^3=1\).

Let \(s\in(\mathbf T^*)^{\gamma F_q}\) be dual to \(\theta\).
Since \(s^3=1\) and \(q\equiv1\bmod3\), we have that the identity
\(\gamma F_q(s)=s\) gives \(\gamma(s)=s\).
Given any simple root \(\alpha_j\) of \(\mathbf T^*\), write \(\alpha_j(s)=\zeta_3^{x_j}\), with \(x_j\in\mathbb F_3\).
Then, \(x=(a,b,c,d,c,a)\) and the rule for \(s_i\) is
\(x_j\mapsto x_j-C_{ji}x_i\) for the Cartan matrix \(C\).
Given any \(x\), we close \(\{x\}\) under \(s_2,s_4,s_1s_6,s_3s_5\).
The four orbit sizes are \((0,0,0,0):1,\; (0,0,0,1):32,\; (0,0,1,1):24,\; (0,0,1,2):24\).
Thus, the orbits with \(3\nmid[W:W_\theta]\) have lengths \(1,32\).
The representative \((0,0,0,1)\) is the image of
\(\omega_4^\vee(\zeta_3)\) from \citeby[(10.23)]{FeitMS}.
Since \((3,q+1)=1\), the rational connected centralizer of \(s\) has factors
\(A_2(q^2),A_2(q)\) and the rational component group is \(1\) by \citeby[(10.30)]{FeitMS}.
Thus, \(W_\theta=W(A_2)\times W(A_2)\), of order \(36\).
Each \(\eta\in\Irr(W_\theta)\) has degree \(1,2\) or \(4\).
Hence, the bijection \(\Omega_3\) in \citeby[(2)]{SF} pairs
the nine characters over \(\theta\) in \(\Irr(M)\) with the nine
characters of \(X\) in \(\mathcal E(X,s)\). \(\chi\in\mathcal E(X,s)\) is rational and fixed by \(\langle\phi\rangle\)
of order \(2f\) by \citeby[proof of Proposition~10.9, Steps~3--5]{FeitMS}.

\hypertarget{work-E6T25}{}
We compare \(\chi,\psi=\Omega_3(\chi)\) over \(E=\langle\phi\rangle\),
with \(\phi=F_r|_X\).
We fix \(n_2,n_4,n_1n_6,n_3n_5\) as in \citeby[(10.12)]{FeitMS}.
For each wall \(a\) write \(Q_a\in\{q,q^2\}\) for its root group order.
Since \(\theta^3=1\), all factors in \(T[2]\) at the pinned lifts
have value \(1\). The rank one product \(B_a B_a\) in
Lemma~\ref{exc:six-cubic-bruhat-data} takes \(Q_a\) in place of \(q\).
By Lemma~\ref{exc:six-rank-one-torus}, a reflection \(a\)
fixes a weight \(\eta\) exactly when \(\eta|_{\mathbf T_a^F}=1\).
Thus, \(B_a B_a=1\) along opposite crossings at walls outside
\(R'=A_2\times A_2\). By \citeby[Proposition~10.7.5]{ExcCarter},
the algebra over \(\theta\) is \(H_{q^2}(A_2)\otimes H_q(A_2)\),
since \(W_\theta=W(R')\). The algebra on \(V_\theta^M\) is \(H_1(A_2)\otimes H_1(A_2)\).

Put \(v=w_0(F_4)w_0(R')\). Since \(w_0(F_4)=-1\),
\(v\theta=\theta^{-1}\), \(v^2=1\), and
\(v(R'^+)=R'^+\). \(v\) acts on each \(A_2\) factor of \(R'\) by opposition.
Given a reduced expression \(v=a_1\cdots a_k\), normalize the orbital
\(B_v\) by \(\prod_{i=1}^k Q_{a_i}^{-1/2}\).
Since \(v\) has no inversions in \(R'^+\), the two \(B_v\)
at \(\theta,\theta^{-1}\) satisfy \(B_vB_v=1\)
by \citeby[(10.14)]{FeitMS}. By \citeby[Proposition~10.7.5]{ExcCarter}, \(B_vB_{s_\beta}B_v^{-1}=B_{s_{v\beta}}\).
\(\phi\) fixes the pinned representatives.
With \(K_0=\Q(\sqrt q)\), put \(K=K_0(\zeta_3)\).
Given \(\eta\in W\theta\), put \(V_\eta=\operatorname{Ind}_B^X K_\eta\)
and \(V_\eta^M=\operatorname{Ind}_T^M K_\eta\), with \(K_\eta\)
inflated to \(B\) via \(B\to T\). Next, in \(H_{q^2}(A_2)\) and \(H_q(A_2)\), we choose the primitive
idempotents \(e_i,e_j\) of Lemma~\ref{exc:six-cubic-bruhat-data}
fixed by opposition. Thus, \(e_i\otimes e_j\) over \(K_0\) selects a simple submodule of \(V_\theta\).
On \(V^M_\theta\) take \(e_i\otimes e_j\) at \(q=1\).

On both selected summands, we let \(A_\phi=P_\phi\) if
\(r\equiv1\bmod3\), and \(A_\phi=B_vP_\phi\) if \(r\equiv-1\bmod3\),
where \(P_\phi\) is the pinned action on \(V_\eta,V_\eta^M\).
In the second case \(P_\phi\) exchanges \(\theta,\theta^{-1}\),
and \(A_\phi^2=P_\phi^2\) since the two \(B_v\) are inverse.
Hence, \(A_\phi^{2f}=1\) and the lift of \(\gamma=\phi^f\)
is \(A_\phi^f\). If \(\kappa\) generates
\(\operatorname{Gal}(K/K_0)\), \((B_v\kappa)^2=1\) and \(B_v\kappa A_\phi=A_\phi B_v\kappa\).
Since the idempotents \(e_i\otimes e_j\) are fixed by \(B_v\kappa\),
Galois descent gives the extensions \(\widehat\chi,\widehat\psi\) over \(K_0\).
By \citeby[Lemma~2.2]{RSST}, \(\mathcal H_3\) fixes \(K_0\)
since \(q\equiv1\bmod3\).

Since \(Z(X)=1\) and the diagonal quotient is trivial,
\(\Aut(X)=X\rtimes E\) by \citeby[(10.1)--(10.2)]{FeitMS}.
In \(\Syl_3(X)\), choose \(P\) with \(N_X(P)\le M\) as in
\citeby[Theorem~6.2]{SF}. Given any \(\phi^i\in E\), we have \(P^{\phi^i}\le M\),
so \((P^{\phi^i})^m=P\) for some \(m\in M\). Hence,
\(\Aut(X)_P\le M\rtimes E\), since all corrections differ by \(n\in N_X(P)\le M\).
With \(G=X\rtimes\Aut(X)_P\), we put \(H=M\rtimes\Aut(X)_P\).
The product map \(\rho(x,\delta)=x\delta\) into \(\Aut(X)\)
takes \(G\) into \(X\rtimes E\) and \(H\) into \(M\rtimes E\).
Thus, for each pair \((\chi,\psi)\), the extensions above
compose with \(\rho\) to give extensions on \(G,H\).
Since \(C_{\Aut(X)}(X)=1\), we have \(\rho(C_G(X))=1\).
Thus, each \((x,\delta)\in C_G(X)\) has \(\delta=x^{-1}\)
in \(\Aut(X)\) and \(x\in N_X(P)\le M\). Hence, \(C_G(X)\le H\),
with scalar \(1\) for both extensions.
Since they are \(\mathcal H_3\)-fixed, the ordinary factors
\(\alpha,\alpha'\) and mixed twists \(\mu_a,\mu_a'\) are all \(1\)
in \citeby[Definition~1.5]{NSV}.
Consequently, \(\Omega_3\) compares triples for \(\mathcal E(X,s)\)
and weights in \(W\theta\).
If \(s=1\), the \(1\)-split Levi is \(\mathbf T\), and
\citeby[Theorem~D]{RSST} gives the comparison with \(\Irr_{3'}(M\mid1_T)\).
Thus, \(1_T\) and \(W\theta\) exhaust the local weights, giving \(\imn(S,3)\).
\end{proof}

\subsectionanchor{exc:six-longest-torus}

\begin{lemma}[The \(\Phi_2\)-torus]\label{exc:six-longest-mark}
\leavevmode\hypertarget{work-E6T26}{}
Let \(\mathbf G\) be simply connected of type \(E_6\), with pinned
diagram involution \(\gamma\), and let \(F=\gamma^t F_q\),
where \(t=0,1\) and \(q=r^f\) for a prime \(r\).
Let \(\ell\) be an odd prime dividing \(q+1\).
Thus, \(d_\ell(q)=2\), with Sylow \(\Phi_2\)-torus \(\mathbf S_2\).
Let \(n_0\) be the pinned lift of \(w_0\in W(E_6)\), the longest element.
With \(F'=\operatorname{Int}(n_0)F\), we put \(X=\mathbf G^{F'}\) and \(T=\mathbf T^{F'}\) and \(\delta=\gamma^{1+t}\).
Then, we find a Sylow \(\Phi_2\)-torus \(\mathbf S_2\) with
\(C_{\mathbf G}(\mathbf S_2)=\mathbf T\) and
\(M=N_X(\mathbf S_2)=N_{\mathbf G}(\mathbf T)^{F'}\).
\(M/T=W(E_6)^\delta\), of type \(F_4\) for \(t=0\)
and \(E_6\) for \(t=1\). For \(P\in\Syl_\ell(X)\) chosen in \(M\),
\(N_X(P)\le M\).
\end{lemma}
\begin{proof}
By Lang's theorem \citebyparen[Theorem~4.2.9]{ExcDM}, we choose \(g\in\mathbf G\)
with \(g^{-1}F(g)=n_0\). Thus, conjugation by \(g\) maps
\(\mathbf G^{F'}\) to \(\mathbf G^F\), and the torus \(\mathbf T\)
to \({}^g\mathbf T\), with the dual marking of \(\mathbf T^*\) from \citeby[proof of Proposition~10.9, Step~1]{FeitMS}.
Since \(w_0=-\gamma\) on \(X_*(\mathbf T)\), the endomorphism \(F'\)
acts there as \(-q\delta\). Its \((-q)\)-eigenspace has dimension
\(4\) for \(t=0\) and \(6\) for \(t=1\).
The degrees \(2,5,6,8,9,12\) give \(\Phi_2\) exponents \(4,6\)
in \(|X|\), since the factor of degree \(j\) is
\(q^j-(-1)^{tj}\).
Thus, the \((-q)\)-eigenspace defines the Sylow \(\Phi_2\)-torus
\(\mathbf S_2\). The vector \(2\rho^\vee=\sum_{\alpha>0}\alpha^\vee\)
is \(\delta\)-fixed and strictly dominant, so
\(\langle\alpha,2\rho^\vee\rangle\ne0\) for each root \(\alpha\).
Hence, the Levi \(C_{\mathbf G}(\mathbf S_2)\) is \(\mathbf T\).
Since the \((-q)\)-eigenspace is \(N_{\mathbf G}(\mathbf T)^{F'}\)-stable, \(N_{\mathbf G}(\mathbf T)^{F'}\le N_X(\mathbf S_2)\).
Conversely, an element of \(N_X(\mathbf S_2)\) normalizes
\(C_{\mathbf G}(\mathbf S_2)=\mathbf T\).
By Lang's theorem on \(\mathbf T\), \(M/T=W(E_6)^\delta\).
By \citeby[Theorem~5.14]{SpinMa}, \(N_X(P)\le M\) for
\(P\in\Syl_\ell(X)\) chosen in \(M\). Finally, in a regular
injection \(\mathbf G\hookrightarrow\widetilde{\mathbf G}\),
we have \(C_{\widetilde{\mathbf G}}(\mathbf S_2)
=\mathbf T Z(\widetilde{\mathbf G})\) with rational Weyl quotient \(W(E_6)^\delta\).
\end{proof}

\begin{proposition}[Extensions from the torus]
\label{exc:six-longest-extension}\leavevmode\hypertarget{work-E6T27}{}
Let \(\mathbf G\hookrightarrow\widetilde{\mathbf G}\) be a regular
inclusion to which \(F'\) and the pinned automorphisms \(a\) extend.
Put \(\widetilde T=(\mathbf T Z(\widetilde{\mathbf G}))^{F'}\) and \(\widetilde M=N_{\widetilde{\mathbf G}^{F'}}(\mathbf S_2)\).
There is an extension map \(\Lambda\) for \(\widetilde T\lhd\widetilde M\)
on \(\Irr(\widetilde T)\). In particular, \(\Lambda\) is equivariant
under the marked automorphisms, \(\operatorname{Gal}(\Q^{\rm ab}/\Q)\),
and multiplication by characters of \(\widetilde M/M\).
\end{proposition}
\begin{proof}
By \citeby{ExcSpathExceptional}, each \(\eta\in\Irr(T)\) extends to \(M_\eta\).
Given \(\theta\in\Irr(\widetilde T)\), let \(s\) be dual to \(\theta\) in \((\widetilde{\mathbf T}^{\,*})^{F'^*}\).
Since the derived group of \(\widetilde{\mathbf G}^*\) is simply
connected, \(C_{\widetilde{\mathbf G}^*}(s)\) is connected by
Steinberg's theorem \citebyparen[Chapter~3]{ExcDM}.
Put \(R=\{\alpha:\alpha^*(s)=1\}\).
In \(E_6\), the dual-root map is \(\alpha\mapsto\alpha^*\).
Then \(W(R)\) is the absolute stabilizer of \(s\).
Since \(F'^*\) acts as \(-q\delta\) on the semisimple root lattice,
\(\alpha^*(s)=1\) if and only if \((\delta\alpha)^*(s)=1\).
\(\delta\) gives \(\delta(R^+)=R^+\).
Thus, in \(\widetilde M/\widetilde T\), we find stabilizer \(W(R)^\delta\) for \(\theta\).

For the absolute Tits group \(V\), we have \(F'|_V=\delta|_V\).
Indeed, \(n_0n_i n_0^{-1}=n_{\gamma(i)}\) by the braid
relations, and \(F_q(n_i)=n_i\) for each \(i\).
Let \(\mathbf G_R=\langle U_\alpha:\alpha\in R\rangle\) and
\(i_R:\mathbf H_R\to\mathbf G_R\) be the simply connected cover of \(\mathbf G_R\).
For root vectors from \(\mathbf G\), the Tits group
\(V_R\) satisfies \(i_R(V_R)\le V\). The vectors
\(x_\alpha\) and \(-x_\alpha\) give lifts differing by \(\alpha^\vee(-1)\)
in \(V_R\). The action \(\delta_R\) on \(\mathbf H_R\) lifts
\(\delta|_{\mathbf G_R}\) along \(i_R\).

Choose simple root vectors for \(R\) permuted by \(\delta_R\).
If \(\delta_R\alpha=\beta\ne\alpha\), we set \(x_\beta=\delta_R(x_\alpha)\).
If \(\delta=\gamma\) and \(\gamma\alpha=\alpha\),
\(\alpha\) is a long root of \(F_4\).
By \citeby[proof of Proposition~10.6]{FeitMS}, for a fixed
simple root \(\beta\) there is a \(\gamma\)-fixed lift
\(n_w\) with \(w\beta=\alpha\). Thus, \(\operatorname{Ad}(n_w)x_\beta\)
is a fixed vector for \(\alpha\).
Given any \(\delta_R\)-orbit \(I\) on simple roots of \(R\), the longest element \(w_I\in W_I\) has a \(\delta_R\)-fixed
positive Tits lift \(n_{w_I}\). By \citeby[\S2.9]{ExcCarter}, the \(w_I\) generate \(W(R)^\delta\),
including \(I\) with adjacent simple roots.
Thus, \(U_R=i_R(V_R^{\delta_R})\le M\) maps onto \(W(R)^\delta\).

If \(u\in U_R\cap\widetilde T\), we choose \(v\in V_R^{\delta_R}\)
with \(i_R(v)=u\). The Weyl image of \(v\) is \(1\) since
\(W(R)\le W(E_6)\), so \(v\) belongs to the sign subgroup \(\mathbf T_R[2]\)
of the torus \(\mathbf T_R\) of \(\mathbf H_R\).
If \(2\nmid r\), \(-q\delta_R\) acts as \(\delta_R\) on
\(\mathbf T_R[2]\). For \(r=2\) this subgroup is trivial.
Thus, \(v\in\mathbf T_R^{F_R}\), where \(F_R=-q\delta_R\) on
the cocharacter lattice of \(\mathbf T_R\).
The map of tori \(i_R:\mathbf T_R\to\widetilde{\mathbf T}\)
is rational for \(F_R,F'\). Since all \(\alpha^*(s)=1\)
for \(\alpha\in R\), the image of \(s\) in the adjoint dual
torus \(\mathbf T_R^*\) is \(1\) in its simple root coordinates.
Therefore, \(\theta\circ i_R|_{\mathbf T_R^{F_R}}=1\)
by finite torus duality. In particular,
\(\theta|_{U_R\cap\widetilde T}=1\).

Consequently, \(\widetilde M_\theta=\widetilde T U_R\) and
\(\Lambda(\theta)(tu)=\theta(t)\) for \(t\in\widetilde T\) and
\(u\in U_R\). The value \(\theta(t)\) is independent of \(tu\) since
\(\theta|_{U_R\cap\widetilde T}=1\). \(\theta^u=\theta\)
for all \(u\in U_R\), so \(\Lambda(\theta)\) is multiplicative.
Given \(w\in W(E_6)^\delta\), take its \(\delta\)-fixed positive
Tits lift \(n_w\). Conjugation by \(n_w\) takes the root lifts of
\(V_R\) to those of \(V_{wR}\), up to coroot signs in \(V_{wR}\).
The induced isomorphism \(\mathbf H_R\to\mathbf H_{wR}\)
intertwines \(\delta_R,\delta_{wR}\) since \(n_w\) is \(\delta\)-fixed.
Thus, \(n_w U_R n_w^{-1}=U_{wR}\).
Given \(t\in\widetilde T\) and \(u\in U_R\), the commutator
\(tut^{-1}u^{-1}\) has value \(1\) under \(\theta\), since
\(\theta^u=\theta\). Consequently, \(\Lambda\) is
\(\widetilde M\)-equivariant.

Each pinned automorphism \(a\) acts by \(U_R\mapsto U_{aR}\)
because \(a(n_\alpha)=n_{a\alpha}\) up to coroot signs.
If
\(g^{-1}F(g)=n_0\), then \(g a(g)^{-1}\in\mathbf G^F\)
since \(a(n_0)=n_0\). Thus, conjugation by \(g\) transports \(a\) to
\(\operatorname{Int}(g a(g)^{-1})a\).
Let \(E_g=\langle \operatorname{Int}(g a(g)^{-1})a:a\in E\rangle\)
for the pinned group \(E\).
Then, the stabilizer of \({}^g\mathbf S_2\) in \(\mathbf G^F E_g\)
is \({}^g M E_g\), since \(E_g\) fixes \({}^g\mathbf S_2\)
and \(N_{\mathbf G^F}({}^g\mathbf S_2)={}^g M\).
Given \(\sigma\in\operatorname{Gal}(\Q^{\rm ab}/\Q)\), the dual
element of \(\theta^\sigma\) is \(s^k\) with \((k,|s|)=1\).
Hence, \(R(s^k)=R(s)\) and
\(\Lambda(\theta^\sigma)=\Lambda(\theta)^\sigma\).
If \(\nu\in\Irr(\widetilde M/M)\), the restriction
\(\nu|_{\widetilde T}\) multiplies \(s\) by a central dual element.
Thus, \(R\) is fixed and \(\nu|_{U_R}=1\), giving
\(\Lambda(\theta\,\nu|_{\widetilde T})=\Lambda(\theta)\nu|_{\widetilde M_\theta}\).
\end{proof}

\begin{corollary}[The regular correspondence]\label{exc:six-longest-regular}
\leavevmode\hypertarget{work-E6T28}{}
Put
\(\widetilde X=\widetilde{\mathbf G}^{F'}.\)
For every
odd prime \(\ell\mid q+1\), we find a bijection
\(\Irr(\widetilde X\mid\Irr_{\ell'}(X))\to
\Irr(\widetilde M\mid\Irr_{\ell'}(M))\) that matches the central characters
on \(Z(\widetilde X)\). It is equivariant under
\(\mathcal H_\ell\), the marked automorphisms and
\(\Irr(\widetilde X/X)\), acting by restriction on \(\widetilde M\).
\end{corollary}
\begin{proof}
Since \(C_{\widetilde{\mathbf G}}(\mathbf S_2)^{F'}=\widetilde T\),
by Proposition~\ref{exc:six-longest-extension}, we obtain \(\Lambda\) on all \(\Irr(\widetilde T)\).
By \citeby[Theorem~B]{RSST}, we obtain the bijection \(\widetilde\Omega\).
If \((3,q-(-1)^t)=1\), then \(Z(X)=1\) and the central isogeny
\(X\to\mathbf G_{\mathrm{ad}}^{F'}\) is onto.
Since \(\widetilde X\to\mathbf G_{\mathrm{ad}}^{F'}\) has kernel \(Z(\widetilde X)\), \(\widetilde X=X\times Z(\widetilde X)\)
and \(\widetilde M=M\times Z(\widetilde X)\).
Therefore, \(\widetilde\Omega\) at \(1_{Z(\widetilde X)}\) gives a bijection \(\Irr_{\ell'}(X)\to\Irr_{\ell'}(M)\). Explicitly, if \(\widetilde\Omega(\chi\boxtimes1_{Z(\widetilde X)})=\psi\boxtimes1_{Z(\widetilde X)}\), set \(\Omega(\chi)=\psi\).
\end{proof}

\subsectionanchor{exc:six-longest-descent-section}
\begin{theorem}[Descent at primes dividing \(q+1\)]
\label{exc:six-longest-descent}\leavevmode\hypertarget{work-E6T29}{}
For \(X=E_{6,\mathrm{sc}}^\epsilon(q)\) and odd \(\ell\mid q+1\),
we fix \(P,M\) from {\rm Lemma~\ref{exc:six-longest-mark}}.
Then, the map \(\widetilde\Omega\) of {\rm Corollary~\ref{exc:six-longest-regular}}
induces an \(\Aut(X)_P\times\mathcal H_\ell\)-equivariant bijection
\(\Irr_{\ell'}(X)\to\Irr_{\ell'}(M)\) with equal central characters
on \(Z(X)\).
\end{theorem}
\begin{proof}
Take the regular overgroup \(\widetilde{\mathbf G}=
(\mathbf G\times\mathbb G_m)/\mu_3\) from
\citeby[proof of Proposition~10.9, Step~4]{FeitMS}, with
\(\gamma(z)=z^{-1}\) on the scalar factor \(\mathbb G_m\).
By Lang's theorem, \(B=\widetilde X/X=(\widetilde{\mathbf G}/\mathbf G)^{F'}\)
is cyclic since \(\dim(\widetilde{\mathbf G}/\mathbf G)=1\).
\(\widetilde M/M\cong B\) via the map into
\(\widetilde X/X\), since \(\widetilde T\) maps onto
\(\widetilde X/X\) by Lang's theorem on \(\mathbf T\).
On \(X\) and \(M\), the diagonal group is
\(D=\widetilde X/(XZ(\widetilde X))\) of order \((3,q-\epsilon)\)
by \citeby[(10.1)--(10.2)]{FeitMS}.

Given a pair \((\widetilde\chi,\widetilde\psi)\) under \(\widetilde\Omega\),
\hyperref[lem:detfiber]{the formulas for the cyclic quotient \(B\)} give multiplicity-free restrictions to \(X,M\).
Their constituent orbits under \(D\) have sizes \(|\Irr(B)_{\widetilde\chi}|\) and \(|\Irr(B)_{\widetilde\psi}|\).
The \(\Irr(B)\)-orbits of \(\widetilde\chi,\widetilde\psi\) determine these \(D\)-orbits.
Thus, the \(\Irr(B)\)-equivariance of \(\widetilde\Omega\) pairs
the \(D\)-orbits of constituents with equal sizes \(1\) or \(3\).
On \(D\)-orbits the map \(\widetilde\Omega\) is equivariant
under the pinned operators \(\phi,\gamma\) and under \(\mathcal H_\ell\).
In particular, the central character on \(Z(X)\) agrees.
For orbits of size \(1\), pair their unique constituents \(\chi,\psi\).

For orbits of size \(3\), put \(b=\gamma\kappa\) for complex
conjugation \(\kappa\) on values. Thus, \(b\) acts on all of
\(\Irr(X)\) and \(\Irr(M)\). On \(\widetilde{\mathbf G}\), the pinned opposition
acts by \(\gamma\) on \(\mathbf G\) and by \(z\mapsto z^{-1}\) on
\(\mathbb G_m\). The dualizing involution \(\iota\) of \citeby[\S2]{ExcAMDual}
differs from the marked \(\gamma\) by \(\operatorname{Int}(x_0)\)
for \(x_0\in\mathbf G_{\mathrm{ad}}^{F'}\), by Lang transport.
Since \(Z(\widetilde{\mathbf G})\) is connected, the map
\(\widetilde X\to\mathbf G_{\mathrm{ad}}^{F'}\) is onto.
By \citeby[Theorem~1.3]{ExcAMDual}, \(\widetilde\chi^b=\widetilde\chi\)
if the Jordan label \(u_{\widetilde\chi}\) has eigenvalues \(\pm1\).

Given a constituent orbit of size \(3\), take
\(\nu\ne1_B\) with \(\widetilde\chi\nu=\widetilde\chi\).
If \(\widetilde\chi\in\mathcal E(\widetilde X,s)\), \(s\)
is conjugate to \(sz\) for the nonidentity dual central factor
\(z\) of \(\nu\), by Jordan decomposition. Hence, \(s\) is
noncentral, and the root system \(R\) of \(C_{\widetilde{\mathbf G}^*}(s)\)
is a proper subsystem of \(E_6\), with classical components.
By \citeby[Theorem~B]{RSST}, choose \(s\) in the dual marked torus.
On \(R\) the action of \(F'^*\) is \(-q\delta\).
Thus, the based action is \(-w_0(R)\delta\) on \(R^+\).
Since \(\delta(R^+)=R^+\), this action has order at most \(2\).
In particular, the action on a \(D_4\) diagram has order dividing \(2\). Given a component orbit of length \(m\), apply
\((F'^*)^m\) on one component \(\mathbf C_i\).
By \citeby[Theorems~1.3--1.4]{ExcAMDual} for \((\mathbf C_i)_{\mathrm{ad}}\),
its unipotent labels have Frobenius eigenvalues \(\pm1\).
Hence, via the central isogeny \(\mathbf C_i\to(\mathbf C_i)_{\mathrm{ad}}\),
the eigenvalues of \(u_{\widetilde\chi}\) are \(\pm1\). Consequently, \(\widetilde\chi^b=\widetilde\chi\),
so \(b\) stabilizes the \(D\)-orbit of its constituents.

Locally, write
\(\widetilde\psi=\operatorname{Ind}_{\widetilde M_\theta}^{\widetilde M}
(\Lambda(\theta)\eta)\) with \(\theta\in\Irr(\widetilde T)\)
and \(\eta\in\Irr(W(R)^\delta)\).
The group \(W(R)^\delta\) is a finite Weyl group, so
\(\eta^\kappa=\eta\) as in \citeby[proof of Lemma~4.3]{RSST}.
Since \(w_0=-\gamma\) on \(\mathbf T\) and \(b\) fixes
the characters of the scalar \(\mathbb G_m\),
\(\theta^b=\theta^{n_0}\) for the lift \(n_0\in M\).
\(\gamma\) acts on \(W(R)^\delta\) as conjugation
by \(w_0\) into \(W(w_0R)^\delta\).
By Proposition~\ref{exc:six-longest-extension},
\(\Lambda(\theta)^b=\Lambda(\theta^{n_0})\).
Thus, \(\widetilde\psi^b=\widetilde\psi^{n_0}=\widetilde\psi\)
and the orbit of constituents in \(M\) is \(b\)-stable.

In a free \(D\)-orbit of size \(3\), the action of \(b\)
on \(D\) is inversion, since \(\gamma\) inverts \(D\) and
\(\kappa\) is \(D\)-equivariant. Hence, \(b\) acts on
the orbit as \(j\mapsto a-j\) for \(j\in\mathbb Z/3\).
Thus, its unique fixed constituent has \(2j=a\).
For the \(b\)-fixed constituents \(\chi_0,\psi_0\), set
\(\Omega(\chi_0^d)=\psi_0^d\) for \(d\in D\).
The map \(\Omega\) depends only on the paired \(D\)-orbits.
For \(a\in\{\phi,\gamma\}\cup\mathcal H_\ell\) the action on
characters of \(X,M\) satisfies \(ab=ba\).
Their action on \(D\) is induced by the inclusion
\(\widetilde M\le\widetilde X\). Thus, \(\Omega\) is equivariant
under \(\phi,\gamma,\mathcal H_\ell,D\).

Every outer class of \(X\) has a representative \(a\)
from the diagonal torus and \(\langle\phi,\gamma\rangle\).
Since \(a\) normalizes \(\mathbf S_2\), we have
\(P^a\in\Syl_\ell(M)\) and \((P^a)^m=P\) for some \(m\in M\).
If \(a'\) represents the class of \(a\) and fixes \(P\),
then \(a'\) differs from the corrected action by
\(\operatorname{Int}(n)\) for \(n\in N_X(P)\le M\).
Thus, \(\Omega\) is \(\Aut(X)_P\)-equivariant and matches
the characters on \(Z(X)\) by restriction from \(Z(\widetilde X)\).
\end{proof}

\begin{corollary}[The Sylow normalizer of \(S\)]
\label{exc:six-longest-simple}\leavevmode\hypertarget{work-E6T30}{}
Let \(S=X/Z(X)\) and
\(\overline P=PZ(X)/Z(X).\)
Let \(\ell\mid q+1\) be an odd prime, with \(\ell\ge7\) if \(\epsilon=-1\).
Then, there is an \(\mathcal H_\ell\)-equivariant bijection
\(\Irr_{\ell'}(S)\to\Irr_{\ell'}(N_S(\overline P)).\)
\end{corollary}
\begin{proof}
Theorem~\ref{exc:six-longest-descent} on central character \(1_{Z(X)}\)
gives a bijection from \(\Irr_{\ell'}(S)\) to \(\Irr_{\ell'}(M/Z(X))\).
If \(\ell\nmid |W^\delta|\), the order formula gives
\(P=O_\ell(T)\in\Syl_\ell(X)\) for \(T=\mathbf T^{F'}\).
Given an orbit \(I\) of \(\delta\) on simple roots, we put
\(\lambda_I=\sum_{\beta\in I}\beta^\vee\). Since \(|I|\le2\),
every root \(\alpha\) satisfies
\(|\langle\alpha,\lambda_I\rangle|\le4\).
The span of the \(\lambda_I\) contains the strictly dominant
cocharacter \(2\rho^\vee\). Thus, for each \(\alpha\) some \(I\)
has \(\langle\alpha,\lambda_I\rangle\ne0\).
Since \(\ell\ge5\) and \(-q\equiv1\bmod\ell\), for a
primitive \(\ell\)th root \(\zeta\) we have
\(\lambda_I(\zeta)\in P\) with \(\alpha(\lambda_I(\zeta))\ne1\).
Thus, \(C_{\mathbf G}(P)^\circ=\mathbf T\) and \(N_X(P)=M\).
\(P\) is the unique Sylow \(\ell\)-subgroup of
\(PZ(X)\), so \(N_S(\overline P)=N_X(P)/Z(X)\).

In the other split case \(\ell=3\), we have
\(|M/T|=2^7 3^2\). Thus, \(M/T\) is solvable by Burnside's theorem
\citebyparen[Theorem~3.10]{IsaacsCT}, and \(L=M/Z(X)\) is solvable.
\(N_S(\overline P)\le L\) by Lemma~\ref{exc:six-longest-mark}
and the characteristic subgroup \(P\) of \(PZ(X)\).
Consequently, \(N_L(\overline P)=N_S(\overline P)\).
By \citeby{TurAbove} and \citeby[Introduction]{NSV}, the \(3\)-solvable group \(L\) admits an \(\mathcal H_3\)-equivariant bijection \(\Irr_{3'}(L)\to\Irr_{3'}(N_L(\overline P))\). The composition with \(\Omega\) on
\(1_{Z(X)}\) gives the bijection for \(S\).
\end{proof}

\subsectionanchor{exc:six-negative-involution-section}
\begin{proposition}[The isolated involution series]
\label{exc:six-negative-involution}
Suppose that \(q\) is odd and \(\ell\mid q+1\) is odd.
For both signs \(\epsilon\), we have that the \(\ell'\)-characters in the
isolated series \(\mathcal E(X,s)\) of type \(A_5A_1\) satisfy
\(\succeq_c\) under \(\Omega\) of {\rm Theorem~\ref{exc:six-longest-descent}}.
\end{proposition}
\begin{proof}
\hypertarget{work-E6T31}{}
Put \(S=X/Z(X)\) and \(D=\mathbf G_{\mathrm{ad}}^F\), with
\(F=\gamma^tF_q\). By \citeby[\S10, proposition on the isolated involution series]{FeitMS},
this series is trivial on \(Z(X)\), restriction from \(D\) to \(S\) is
irreducible, and twenty of its twenty-two characters extend rationally to
\(\Aut(S)\). In split type the remaining two have \(A_5\)-label
\(\lambda=(3,2,1)\). Its hook lengths are \(5,3,3,1,1,1\), so
\(\ell\mid q+1\) divides the numerator of its hook degree and none of
the denominator factors \(q^{h(x)}-1\). These two characters have
\(\ell\)-divisible degree and do not occur here.

In twisted type the remaining two arise, with multiplicity one each,
in \(\operatorname{Ind}_{P_0}^D(\theta_0\tau)\), where \(P_0=LU\),
\(\theta_0\) is quadratic and \(\tau\) is the cuspidal unipotent character
of \(L_0=\operatorname{PGU}_6(q)\); this is the parabolic construction in
\citeby[\S10, proof of the proposition on the isolated involution series]{FeitMS}.
The connected centre of \(\mathbf L\) gives \(L\twoheadrightarrow L_0\).
Writing \(\phi=F_r\), use \citeby[Lemma~8.1(b) and proof of Proposition~8.5]{RSST},
since \(\operatorname{ord}_\ell(-q)=1\), to extend \(\tau\) to
\(L_0\langle\phi\rangle\) over \(\Q_\ell\). Extend \(\theta_0\) by
\(\phi\mapsto1\), inflate the product to \(P_0\langle\phi\rangle\),
and extract the two rational constituents by multiplicity one as in
\citeby[Lemma~3.12]{FeitMS}. This gives their \(\mathcal H_\ell\)-fixed
extensions to \(\Aut(S)\). The hook polynomial at \(-q\equiv1\pmod\ell\)
also gives \(\tau(1)\equiv\pm6!/(5\cdot3\cdot3)=\pm16\pmod\ell\).

\hypertarget{work-E6T32}{}
In the marking \(F'=\operatorname{Int}(n_0)F\), we choose the adjoint
torus \(T_D\) and its highest root \(\alpha\).
Since \(\delta(\alpha)=\alpha\), the coordinate \(\alpha(t)\)
takes values in \(\mu_{q+1}\) for \(t\in T_D\).
Choose \(\vartheta(t)\) to be the quadratic character of
\(\alpha(t)\), dual to \(\alpha^\vee(-1)\).
For \(T_S=T_D\cap S\) and \(w\in W^\delta\), the relation
\(\vartheta^w|_{T_S}=\vartheta|_{T_S}\) implies
\(\vartheta^w=\vartheta\), since \(T_D/T_S\) has odd order.
Equal involutions \(\beta^\vee(-1)=\alpha^\vee(-1)\)
imply \(\beta^\vee-\alpha^\vee\in2P^\vee\cap Q^\vee=2Q^\vee\)
in the adjoint dual group,
because \([P^\vee:Q^\vee]=3\).
If \(\beta\ne\pm\alpha\), \(0<\|\beta^\vee-\alpha^\vee\|^2<8\), while \(2Q^\vee\) has
minimum nonzero squared length \(8\).
Thus, the rational root lines are \(\delta\)-fixed, with positive
representatives fixed by \(\delta\).
For \(t=0\) these roots are long in \(F_4\), and for \(t=1\)
they are all roots of \(E_6\).
Hence, the local weights of \(\mathcal E(X,s)\) form
\((\vartheta|_{T_S})^{W^\delta}\) by
\citeby[proof of Theorem~B]{RSST}.

By \citeby[\S10, proof of the proposition on the isolated involution series]{FeitMS}, the roots
perpendicular to \(\alpha\) form a system of type \(A_5\), and \(\gamma\)
acts by the diagram involution with \(\gamma(\alpha)=\alpha\).
Thus, \(\gamma\) acts on \(W(A_5)\) by conjugation by \(h=w_0(A_5)\).
The rational inertia quotient \(W_\vartheta\) is
\(C_{\mathfrak S_6}(h)\times\langle s_\alpha\rangle\) for \(t=0\)
and \(\mathfrak S_6\times\langle s_\alpha\rangle\) for \(t=1\).
In particular, \(C_{\mathfrak S_6}(h)\cong W(B_3)\).
Let \(A\) be the marked normalizer of \(\mathbf S_2\) in \(\Aut(S)\)
and put \(\mathbf L_\alpha=\langle U_\alpha,U_{-\alpha}\rangle\).
Since \(A_\vartheta\) permutes \(\alpha,-\alpha\),
it acts on \((\mathbf L_\alpha)_{\rm ad}^{F'}\cong\operatorname{PGL}_2(q)\).
Let \(\iota_\alpha\) be this action into
\(\operatorname{PGL}_2(q)\rtimes\operatorname{Gal}(\mathbb F_q/\mathbb F_r)\).
Since \(x\mapsto x^r\) fixes the square classes of \(\mathbb F_q^\times\),
the determinant character extends by \(1\) on \(\operatorname{Gal}(\mathbb F_q/\mathbb F_r)\).
Write \(\widetilde\vartheta\) for its composition with \(\iota_\alpha\).
Then, \(\widetilde\vartheta|_{T_D}=\vartheta\). Indeed, for a generator \(u\) of \(\mathbb F_{q^2}^\times\),
multiplication by \(u\) has determinant \(u^{q+1}\notin(\mathbb F_q^\times)^2\) and eigenvalue ratio \(u^{1-q}\)
generating the nonsplit torus of order \(q+1\).

Choose \(\rho\in\Irr(W(A_5)^\delta)\) and a representation
\(R_\rho\) affording it. Let \(e=\pm1\) be the value on \(s_\alpha\)
and put \(\Phi=F_r|_X\) in the marked model. On \(W_\vartheta\),
\(\Phi\) is trivial and \(\gamma\) acts by \(h\) on the first factor.
\(\gamma^2=1\), \(\Phi\gamma=\gamma\Phi\), and
\(\Phi^f=\operatorname{Int}(n_0^{-1})\gamma^t\) since \(F'\) fixes \(X\).
The Weyl image of \(n_0\) is \((h,s_\alpha)\).
The elements \(\Phi^i\gamma^j\) for \(0\le i<f\)
and \(0\le j<2\) represent \(2f\) distinct cosets over \(D'=\mathbf G_{\rm ad}^{F'}\)
by \citeby[(10.19)]{FeitMS}.

If \(t=0\), \(h\) is central in \(C_{\mathfrak S_6}(h)\).
Let \(\gamma\) act by \(1\) and \(\Phi\) by \(c\), with
\(c^f=e\,\rho(h)/\rho(1)\).
If \(e\,\rho(h)/\rho(1)=1\), we set \(c=1\).
Otherwise, choose \(c\) of order \(2^{v_2(f)+1}\). Since \(r^f\equiv-1\bmod\ell\),
the \(2\)-part of \(\operatorname{ord}_\ell(r)\) is \(2^{v_2(f)+1}\).
Thus, \(\mathcal H_\ell\) fixes \(c\) by \citeby[Lemma~2.3(a)]{RSST}.
If \(t=1\), let \(\gamma\) act by \(eR_\rho(h)\) and
\(\Phi\) by \(1\). Thus, \(R_{\rho,e}(\Phi)^f=R_{\rho,e}(n_0^{-1}\gamma^t)\)
in both cases, and \(R_{\rho,e}\) affords an extension on \(A_\vartheta/T_D\).
The characters of \(W(A_5)^\delta\) are rational
\citebyparen[proof of Lemma~4.3]{RSST}.
Hence, the character of \(R_{\rho,e}\) is \(\mathcal H_\ell\)-fixed.

We induce \(\widetilde\vartheta R_{\rho,e}\) from \(A_\vartheta\) to \(A\).
Write \(M_S=M/Z(X)\), with Weyl quotient \(W^\delta\).
Since \(T_D/T_S\) represents the diagonal quotient and
\(\Phi,\gamma\in A_\vartheta\), we have \(A=M_S A_\vartheta\).
Thus, restriction to \(M_S\) gives Clifford induction
from \((M_S)_{\vartheta|_{T_S}}\).
As \((\rho,e)\) ranges over \(\Irr(W_\vartheta)\),
we obtain \(\mathcal H_\ell\)-fixed extensions of every
\(\psi\in\Irr(M_S\mid\vartheta|_{T_S})\).
For a matched pair \((\chi,\psi)\), put
\(G=X\rtimes\Aut(X)_{P,\chi}\) and \(H=M\rtimes\Aut(X)_{P,\chi}\).
The Sylow correction in Theorem~\ref{exc:six-longest-descent} gives
\(\pi(x,a)=\operatorname{Int}_S(xZ(X))\bar a\), taking \(G\) into
\(\Aut(S)\) and \(H\) into \(A\). Pull back the fixed extensions along
\(\pi\). Their factors and joint correcting functions are \(1\).
\(C_G(X)\le H\) and \(\pi(C_G(X))=1\), since
\(C_{\Aut(S)}(S)=1\). Thus their centralizer scalars agree, giving
\(\succeq_c\) by \citeby[Definition~1.5]{NSV}.
\end{proof}

\subsectionanchor{exc:six-negative-three-section}
\begin{theorem}[The prime three dividing \(q+1\)]
\label{exc:six-negative-three}
Let \(3\mid q+1\) and
\(X=E_{6,\mathrm{sc}}^\epsilon(q).\)
Then, the comparison on \(M=N_X(\mathbf S_2)\) satisfies \(\succeq_c\)
for the algebraic cover \(X\). In particular, it gives \(\imn(S,3)\)
when \(X\) is the universal cover of \(S=X/Z(X)\).
\hypertarget{work-E6T37}{}If \(S={}^2E_6(2)\), \(\imn(S,3)\) is known by
{\rm \citeby[Lemma~4.1(2)]{RSF}}.
\end{theorem}
\begin{proof}
\hypertarget{work-E6T33}{}
Since \(q=r^f\equiv-1\bmod3\), \(r\equiv-1\bmod3\)
and \(f\) odd. Let \(W=W(E_6)\). Given a weight \(\theta\) of \(T\)
under \(\psi\in\Irr_{3'}(M)\), Clifford theory gives
\(3\nmid[W^\delta:W_\theta]\). If \(\delta=\gamma\),
then \(W^\delta=W(F_4)\) and \(W_\theta\) contains a conjugate
of \(c^4\) from Theorem~\ref{exc:six-positive-all}.
Since \(1+c^4+c^8=0\) on \(X^*(\mathbf T)\), \(\theta^3=1\). If \(\delta=1\), choose \(c\) Coxeter in \(W(E_6)\).
The exponents \(1,4,5,7,8,11\) give \((c^4)^3=1\) with
fixed space \(0\) for \(c^4\). Thus, \(1+c^4+c^8=0\)
again gives \(\theta^3=1\).

Let \(s\) be dual to \(\theta\). Since \(-q\equiv1\bmod3\),
\(s\) is fixed by \(\delta\). If \(\delta=\gamma\),
Theorem~\ref{exc:six-positive-all} gives lengths \(1,32\)
for the orbits with \(3\nmid[W^\delta:W_\theta]\). For \(\delta=1\), a nonidentity \(s\) has \(W_\theta\) containing a Sylow \(3\)-subgroup of \(W(E_6)\). Its full centralizer cannot lie in a proper Levi: the Weyl group of such a Levi has \(3\)-part at most \(3^2\), whereas \(|W(E_6)|_3=3^4\). The quasi-isolated classification \citebyparen[Table~10.2 and proof of Proposition~10.9, Step~1]{FeitMS} leaves type \(A_2^3\): its stabilizer \(\mathfrak S_3^3\rtimes C_3\) has \(3\)-part \(3^4\), while type \(D_4T_2\) has only \(3^2\). Thus the eligible nontrivial orbit has length \(80\). For \(\theta\ne1\), choose the node \(4\) representative \(s\), with lift \(\omega_4^\vee(\zeta_3)\)
from \citeby[(10.21)]{FeitMS}. This lift is fixed by
\(-q\delta\). Consequently, the characters in \(\mathcal E(X,s)\)
are trivial on \(Z(X)\) and factor to \(S=X/Z(X)\)
and \(M_S=M/Z(X)\).

By \citeby[(10.26)--(10.27)]{FeitMS}, \(C^\circ(s)\) has rational factors \(A_2(q^2),{}^2A_2(q)\)
for \(t=0\) and \({}^2A_2(q)^3\) for \(t=1\).
Since \(\theta\) has order \(3\), its extension \(\lambda_\theta\)
is \(1\) on the rational Tits supplement \(V_\theta\), whose
intersection with \(T\) lies in \(T[2]\).
In the fold \(W_\theta=\mathfrak S_3^2\) gives nine \(3'\)-labels.
In the unfolded case \(W_\theta=\mathfrak S_3^3\rtimes\langle u\rangle\),
with \(u\) rotating the three factors. Thus, the \(3'\)-labels are the extensions of \((i,i,i)\)
for \(i\in\Irr(\mathfrak S_3)\), as in
Lemma~\ref{exc:six-cubic-bruhat-data}.

Take \(D\) as in Theorem~\ref{exc:six-longest-descent}.
If \(t=1\), choose the lift \(\widetilde\theta\) of \(\theta\)
to the regular torus \(\widetilde T\) dual to
\(\omega_4^\vee(\zeta_3)\). The stabilizer of \(\widetilde\theta\)
is \(W(A_2)^3\) since \(C_{\widetilde{\mathbf G}^*}(\tilde s)\)
is connected for the dual lift \(\tilde s\).
Thus, \(\widetilde\theta^u/\widetilde\theta\) is a nontrivial
character of \(\widetilde T/T\), trivial on \(Z(\widetilde X)\).
Its value on \(d\in\widetilde T\) is the scalar change
of \(\lambda_\theta(n_u)\) under diagonal conjugation by \(d\),
up to inversion. For each \(w\in W(A_2)^3\) the ratio
\(\widetilde\theta^w/\widetilde\theta\) is \(1\).
Consequently, the three extensions of \((i,i,i)\) form a free \(D\)-orbit.
Thus, \(\Omega\) of Theorem~\ref{exc:six-longest-descent}
pairs it with a \(D\)-orbit of size \(3\) on \(X\).

For \(S\ne{}^2E_6(2)\), \(\mathcal E(X,s)\cap\Irr_{3'}(X)\)
is rational by \citeby[proof of Proposition~10.10, Steps~3--4]{FeitMS}.
If \(S={}^2E_6(2)\), the regular parent series
\(\mathcal E(\widetilde X,\tilde s)\) is fixed by \(\operatorname{Gal}(\Q^{\rm ab}/\Q(\zeta_3))\):
its torus characters have order \(3\), and the unipotent labels
of \({}^2A_2(2)^3\) are uniform, as in
\citeby[proof of Proposition~10.10, Step~4]{FeitMS}.
Thus, \(\sigma\) fixing \(\zeta_3\) stabilizes each \(D\)-orbit
in \(\Irr(X)\). On the local cubes \(U_i^{\otimes3}\),
the action of \(\gamma\) fixes each \(D\)-orbit since
\(\gamma\) permutes the factors and conjugates \(u\) to \(u^{-1}\).
By Theorem~\ref{exc:six-longest-descent}, the global \(D\)-orbits
are stable under both \(\gamma\) and \(\gamma\kappa\).
Hence, on each \(D\)-orbit the permutation \(\kappa\) has
order dividing \(2\) and centralizes \(D\), so \(\kappa=1\) there.
Since each \(\sigma\) fixing \(\zeta_3\) centralizes \(D\) and \(\gamma\),
it fixes the unique \(\gamma\)-fixed member \(\chi_0\).
Consequently, \(\sigma\) fixes \(\chi_0^D\) pointwise.
Thus, every \(\chi\in\chi_0^D\) is rational for \(q=2\).
On \(M_S\), complex conjugation acts by \(\theta\mapsto \theta^{-1}\) and inverts the character of \(\langle u\rangle\)
when \(t=1\). For \(v=w_0(E_6)w_0(A_2^3)\), we choose the rational lift \(n_v\) from \citeby[proof of Proposition~10.10, Step~7]{FeitMS}.
The lift gives \(\theta^v=\theta^{-1}\) and opposition on
the \(A_2\) roots. In the fold, \(v\) fixes each rational factor.
If \(t=1\), \(v\) induces \((2\,3)\) on the factors, so
\(vuv^{-1}=u^{-1}\). Since the tensor permutations and
\(\mathfrak S_3\)-characters are rational, the character
\(\lambda_\theta\eta\) satisfies \((\lambda_\theta\eta)^\kappa
=(\lambda_\theta\eta)^{n_v}\). Hence, \(\psi^\kappa=\psi\) on \(M_S\).

If \(t=0\), the pinned group \(E\) fixes each pair \((\chi,\psi)\)
by \citeby[proof of Proposition~10.10, Step~4]{FeitMS} and the
equivariance of \(\Omega\). If \(t=1\), take the unique
\(\gamma\)-fixed pair \((\chi_0,\psi_0)\) in each diagonal orbit.
Since \(\phi\gamma=\gamma\phi\), the pair \((\chi_0,\psi_0)\)
is fixed by \(\phi\). If \(t=0\), the diagonal group is \(1\), and for \(t=1\)
its stabilizer at \((\chi_0,\psi_0)\) is \(1\).
Thus, the inertia quotients over \(S,M_S\) are \(E\cong C_{2f}\)
by \citeby[proof of Proposition~10.10, Step~4]{FeitMS}.
Given \(E_f\le E\) of order \(f\), \citeby[Lemma~3.1]{FeitMS} gives
rational extensions of \(\chi,\psi\) over \(E_f\).
\(\chi,\psi\) extend over \(E\)
by \citeby[Corollary~11.22]{IsaacsCT}.

\hypertarget{work-E6T34}{}
The element \(n_0\) lies in the connected fixed group \(\mathbf G^\gamma\) of type \(F_4\), so Lang conjugation there preserves \(\gamma\). For \(t=0\), extend \(\lambda_\theta\) and the two \(\mathfrak S_3\)-modules by \(1\) on \(\gamma\), which acts trivially on \(W_\theta\). For \(t=1\), use \(U_i^{\otimes3}\) with trivial rotation label: \(u\) cycles the factors, and each arm extends through \(\operatorname{Aut}(\Phi(A_2))=W(A_2)\times\langle-1\rangle\to W(A_2)\). The graph operator is therefore a rational involution. Tensor with \(\lambda_\theta\), again extended by \(1\) on \(\gamma\), and induce to \(M_S\langle\gamma\rangle\).

Only the cubic character \(\theta\) changes under coefficient automorphisms. If it is inverted, \(n_v\) restores it and centralizes \(\gamma\), giving \(\lambda_\theta^\sigma=\lambda_\theta^{n_v}\) on \(T V_\theta\langle\gamma\rangle\). For \(t=1\), the Weyl matrices satisfy \(R(v)R(\gamma)=R(\gamma)R(v)\); for \(t=0\), opposition is inner on \(\mathfrak S_3^2\) and \(\gamma\) acts trivially. Thus the induced graph extension \(\widehat\psi_\gamma\) is rational. Combine it with the rational \(E_f\)-extension by \cite[Lemma~7.1]{RSST} to obtain a rational extension \(\widehat\psi\) over \(E\).

\hypertarget{work-E6T35}{}
For the graph extension of \(\chi\), take the ordered \(A_2^3\) simple systems from \cite[proof of Proposition~10.10, Step~7]{FeitMS}, on which \(\gamma\) acts by \((2\,3)\). Put \(c=c_1c_2c_3\), with \(c_i\) Coxeter on pair \(i\). Its canonical Tits lift \(n_c\) is \(\gamma,F_r\)-fixed and commutes with \(n_0\). Thus \(F_c=\operatorname{Int}(n_cn_0)F\) admits Lang conjugation in \(\mathbf G^\gamma\). The node-\(4\) lift gives a cubic character \(\vartheta\) of \(T_c=\mathbf T^{F_c}\), fixed by \(\gamma\), with \(\vartheta^{n_0}=\vartheta^{-1}\), \(n_0\in\mathbf G^{F_c}\), and \(\gamma(n_0)=n_0\).

Extend \(\vartheta\) to \(T_c\rtimes\langle\gamma\rangle\) by \(\widehat\vartheta(\gamma)=1\). Disconnected induction \citebyparen[Definitions~2.4 and~3.1]{ExcDMComponents} gives \(V=R_{\mathbf T\rtimes\langle\gamma\rangle}^{\mathbf G\rtimes\langle\gamma\rangle}(\widehat\vartheta)\), restricting to \(R_{\mathbf T}^X(\vartheta)\). On its Deligne--Lusztig variety \(Y\), \(\gamma\) acts on the projector \(p_\vartheta=|T_c|^{-1}\sum_{t\in T_c}\vartheta(t)^{-1}t\). For \(x\in X\langle\gamma\rangle\), the finite-order action of \((x,t)\) has integral alternating trace by \cite[Proposition~3.3]{ExcDLTrace}. Hence \(V^\sigma=R(\widehat\vartheta^\sigma)\). The two possible source characters are \(\widehat\vartheta,\widehat\vartheta^{n_0}\), whose inductions to \(N_c=N_{\mathbf G\rtimes\langle\gamma\rangle}(\mathbf T)^{F_c}\) agree. By \cite[Proposition~3.2]{ExcDMComponents}, \(\langle V^\sigma-V,V^\sigma-V\rangle=0\). Thus \(V\) is rational, including in characteristic \(2\).

\hypertarget{work-E6T36}{}
Lift \(\vartheta\) to \(\widetilde\vartheta\) with dual \(\tilde s=\omega_4^\vee(\zeta_3)\), and choose \(\widetilde\chi\in\mathcal E(\widetilde X,\tilde s)\) above \(\chi\) by \cite[Theorem~2.35]{ExcAMDual}. Regular inclusion gives \(R_{\widetilde{\mathbf T}}^{\widetilde X}(\widetilde\vartheta)|_X=V|_X\). The series twist stabilizer has order \(|C(s)^{F_c^*}/C^\circ(s)^{F_c^*}|\) by \cite[Fact~2.29]{ExcAMDual}; twisting by \(c\in W(C^\circ(s))\) fixes the component group, so this order is \(1\) for \(t=0\), \(3\) for \(t=1\), by \cite[(10.26)--(10.27)]{FeitMS}. It equals the self-twist order of \(\widetilde\chi\), since \(|\chi^D|\) has the same value by Theorem~\ref{exc:six-longest-descent}. All parents of \(\chi\) are quotient twists and restrict with multiplicity \(1\); thus \(\widetilde\chi\) is the only parent in this series. Consequently \(\langle V|_X,\chi\rangle_X=\langle R_{\widetilde{\mathbf T}}^{\widetilde X}(\widetilde\vartheta),\widetilde\chi\rangle_{\widetilde X}\).

Jordan decomposition \citebyparen[Theorem~2.25]{ExcAMDual} identifies this coefficient, up to sign, with that of the corresponding unipotent character in \(R_{\widetilde{\mathbf T}^{\,*}}^{C(\tilde s)}(1)\). On a fixed \(A_2\)-factor, \(F_c^*=-qc_i\); on an exchanged pair its square is \(q^2c_i^2\). The type \(A\) formula \citebyparen[\S13.8]{ExcCarter} therefore gives factors \(\pm\eta_i(c_i)\), \(\eta_i\in\Irr(\mathfrak S_3)\). Their values at a \(3\)-cycle are \(1,1,-1\), so \(\langle V|_X,\chi\rangle_X=\pm1\) in both rational forms. Proposition~\ref{exc:bridge}, applied to \(V\) or \(-V\), gives a rational graph extension of \(\chi\). Combine it with the rational \(E_f\)-extension using \cite[Lemma~7.1]{RSST} to obtain \(\widehat\chi\) on \(E\). For \(t=1\), conjugation by \(d\in D\) transports \(\widehat\chi,\widehat\psi\) to rational extensions of \(\chi^d,\psi^d\).

For \(A=\Aut(X)_{P,\chi}\), rationality gives mixed inertia \(A\times\mathcal H_3\). Sylow correction in \(M\), as in Theorem~\ref{exc:six-longest-descent}, places the images of \(\rho(x,a)=\operatorname{Int}_S(xZ(X))\bar a\) on \(X\rtimes A\), \(M\rtimes A\) in the two marked inertias. Pull back \(\widehat\chi,\widehat\psi\) along \(\rho\). The resulting ordinary extensions are \(\mathcal H_3\)-fixed. A pair centralizing \(X\) lies in \(M\rtimes A\) and maps to the centralizer of \(S\) in \(\Aut(S)\), which is trivial. Thus both centralizer scalars are \(1\). Corollary~\ref{exc:projective} gives the comparison, with factor sets and mixed functions all \(1\). For \(s=1\), use the unipotent comparison of \cite[Theorem~D]{RSST}.
\end{proof}

\subsectionanchor{exc:six-negative-regular-section}

\begin{lemma}[Graph extensions at regular weights]
\label{exc:six-negative-graph}\leavevmode\hypertarget{work-E6T38}{}
With \(X={}^2E_{6,\mathrm{sc}}(q)\) and \(3\nmid q+1\), we let \(\ell\ge5\) divide \(q+1\). Then, \(Z(X)=1\) and the diagonal
quotient is \(1\). Take \(T,M\) from {\rm Lemma~\ref{exc:six-longest-mark}}
with torus action \(-q\) and \(W=M/T=W(E_6)\).
We restrict \(\Omega\) of {\rm Theorem~\ref{exc:six-longest-descent}}
to the \(\ell'\)-characters \(\chi,\psi=\Omega(\chi)\) considered below.
Suppose that \(W_\theta=1\). If \(\gamma(W\theta)=W\theta\),
the graph extensions of \(\chi\) and of \(\psi\) are in bijection.
The bijection \(\widehat\chi\leftrightarrow\widehat\psi\) is equivariant under \(\Irr(\langle\gamma\rangle)\)
and under \(\operatorname{Gal}(\Q^{\rm ab}/\Q)_{W\theta}\).
If \(f=1\), we have that every regular pair \((\chi,\psi)\) satisfies \(\succeq_c\).
\end{lemma}
\begin{proof}
Put \(\chi=eR_{\mathbf T}^X(\theta)\), with \(e=\pm1\)
giving positive degree, and \(\psi=\operatorname{Ind}_T^M\theta\).
Since \(W_\theta=1\), both \(\chi\) and \(\psi\) are irreducible
and depend only on \(W\theta\), by
\citeby[Theorem~6.8]{ExcDLTrace} and Clifford theory.
Since \(\psi(1)=|W|\), these weights occur for \(\ell\ge7\)
and are excluded for \(\ell=5\) from the \(\ell'\)-domain.
Let \(s\) be dual to \(\theta\). Since \(s^{q+1}=1\)
and \(3\nmid q+1\), the lift \(\tilde s\) with \(\tilde s^{q+1}=1\) is unique.
Thus, the projection \(W\tilde s\to Ws\) is a \(\gamma\)-equivariant
bijection. If \(\gamma(W\tilde s)=W\tilde s\), the representative
\(\tilde s\) in the closed alcove is \(\gamma\)-fixed
by \citeby[proof of Proposition~10.6]{FeitMS}.
Since \(M/T=W\), we may assume that \(\theta^\gamma=\theta\).
Moreover, Lang conjugation by \(g\in\mathbf G^\gamma\)
gives a \(\gamma\)-stable Borel \({}^g\mathbf B\) through \({}^g\mathbf T\)
as in Theorem~\ref{exc:six-negative-three}.

With \(A=X\rtimes\langle\gamma\rangle\), we put \(B=M\rtimes\langle\gamma\rangle\) and \(D=T\rtimes\langle\gamma\rangle\).
Given an extension \(\eta\) of \(\theta\) to \(D\), take ordinary
induction \(J_B(\eta)\) and disconnected torus induction \(J_A(\eta)\).
Then, \(J_B(\eta)|_M=\psi\) and \(J_A(\eta)|_X=R_{\mathbf T}^X(\theta)\).
By \citeby[Proposition~3.2]{ExcDMComponents}, \(\|J_A(\eta)\|^2=\|J_B(\eta)\|^2=1\), so \(eJ_A(\eta)\) extends \(\chi\).
The component formula gives \(J_Y(\eta\nu)=J_Y(\eta)\nu\) for
\(Y=A,B\) and each sign \(\nu\) on \(\langle\gamma\rangle\).
By \citeby[Proposition~3.2]{ExcDMComponents},
\(J_A(\eta_1)=J_A(\eta_2)\) if and only if
\(J_B(\eta_1)=J_B(\eta_2)\). The same criterion holds with
\(\eta_2\) over \(\theta^w\) for \(w\in W\) when \(\theta^w\)
is \(\gamma\)-fixed. Given \(\sigma\in\operatorname{Gal}(\Q^{\rm ab}/\Q)\), Theorem~\ref{exc:six-negative-three} gives that
\(J_A(\eta)^\sigma=J_A(\eta^\sigma)\) and
\(J_B(\eta)^\sigma=J_B(\eta^\sigma)\).
Thus, \(eJ_A(\eta)\leftrightarrow J_B(\eta)\) is equivariant under
the sign action \(\eta\mapsto\eta\nu\) and the Galois action \(\eta\mapsto\eta^\sigma\).

If \(f=1\), the outer group is \(\langle\gamma\rangle\).
If \(\chi^\gamma\ne\chi\), the ordinary inertia groups are \(X,M\).
Hence, on \(X/X=M/M=1\) the twist characters are \(\mu=\mu'=1\). In both cases, let \(P\in\Syl_\ell(X)\) with \(P\le M\)
and \(A_\chi=\Aut(X)_{P,\chi}\). By Theorem~\ref{exc:six-longest-descent},
the maps \(\rho(x,a)=\operatorname{Int}(x)a\) on \(X\rtimes A_\chi\)
and \(M\rtimes A_\chi\) have images in \((X\rtimes\langle\gamma\rangle)_\chi\) and
\((M\rtimes\langle\gamma\rangle)_\psi\), respectively. Since \(N_X(P)\le M\), \(C_{X\rtimes A_\chi}(X)\le M\rtimes A_\chi\).
\(\rho\) maps the centralizer to \(1\) since \(Z(X)=1\).
Thus, on \(C_{X\rtimes A_\chi}(X)\) both representations have scalar \(1\).
\end{proof}

\begin{lemma}[Graph extensions at other weights]
\label{exc:six-negative-positive-system}\leavevmode\hypertarget{work-E6T39}{}
Let \(R=\{\alpha:\alpha^*(s)=1\}\) for the element \(s\)
dual to \(\theta\). Then, we find \(W_\theta=W(R)\).
If \(W\theta\) is \(\gamma\)-stable, we choose \(\theta^\gamma=\theta\)
and extend \(\theta\) by \(1\) on \(\gamma\).
Then, \(J_B,J_A\) in {\rm Lemma~\ref{exc:six-negative-graph}} are fixed by
\(\sigma\in\operatorname{Gal}(\Q^{\rm ab}/\Q)\) stabilizing \(W\theta\).
In particular, if \(\chi^\gamma=\chi^\sigma=\chi\)
and \(\langle J_A|_X,\chi\rangle_X\) is odd, both graph extensions of
\(\chi\) are \(\sigma\)-fixed. The analogous claim holds for \(\psi\)
with coefficient \(\langle J_B|_M,\psi\rangle_M\).
\end{lemma}
\begin{proof}
Choose the lift \(\tilde s\) of \(s\) of order dividing \(q+1\).
If an element centralizes \(s\), its lift acts by \(\tilde s\mapsto \tilde s z\) with \(z\) in the central kernel of order \(3\).
Since \(|\tilde s|\) is prime to \(3\), \(|\tilde s|=|\tilde s z|\) gives \(z=1\).
Thus, \(C(\tilde s)\) surjects onto \(C(s)\), and \(C(\tilde s)\) is connected
by Steinberg's theorem \citebyparen[Chapter~3]{ExcDM}.
Thus, \(C(s)\) is connected and \(W_\theta=W(R)\).
By Lemma~\ref{exc:six-negative-graph}, we may choose
\(\theta^\gamma=\theta\) also on an alcove wall containing \(\tilde s\).

Suppose that \(\theta^\sigma\in W\theta\). The root subsystem \(R\)
is constant on generators of \(\langle s\rangle\). The \(w\) with \(\theta^w=\theta^\sigma\)
form a coset of \(W(R)\), so exactly one such \(w\) fixes \(R^+\),
since \(W(R)\) is simply transitive on \(\{vR^+:v\in W(R)\}\).
Since \(\gamma\) fixes \(\theta,\theta^\sigma,R^+\), it fixes \(w\).
Thus, the rational Tits lift \(n_w\) satisfies \(n_w^\gamma=n_w\).
In particular, \(\eta^{n_w}=\eta^\sigma\) for the extension
\(\eta\) with \(\eta(\gamma)=1\). Consequently, \(J_B^\sigma=J_B\).
For \(J_A\), \citeby[Proposition~3.2]{ExcDMComponents}
and Lemma~\ref{exc:six-negative-graph} give that \(J_A^\sigma=J_A\).
If \(\sigma\) swaps the two graph extensions \(\chi_+,\chi_-\)
of \(\chi\), \(\langle J_A,\chi_+\rangle=\langle J_A,\chi_-\rangle\).
Thus, \(\langle J_A|_X,\chi\rangle_X\) is even. With \(J_B\) and \(\psi\),
the identical calculation gives that \(\langle J_B|_M,\psi\rangle_M\)
is even if \(\sigma\) exchanges the extensions of \(\psi\).

If \(R=A_1^k\), each \(\eta\in\Irr(W(R))\) has degree \(1\),
so its multiplicity in \(\operatorname{Ind}_T^M\theta\) is \(1\)
by the extension map \(\Lambda\) in Proposition~\ref{exc:six-longest-extension}.
By Corollary~\ref{exc:six-longest-regular}, we choose \(\widetilde\chi=\chi\boxtimes1\) on \(\widetilde X=X\times Z(\widetilde X)\)
and \(\widetilde\theta=\theta\boxtimes1\) on \(\widetilde T=T\times Z(\widetilde X)\).
Thus, \(\langle J_A|_X,\chi\rangle_X\) equals
\(\langle R_{\widetilde{\mathbf T}}^{\widetilde X}(\widetilde\theta),\widetilde\chi\rangle_{\widetilde X}\).
By \citeby[Theorem~2.25]{ExcAMDual}, its absolute value is
\(|\langle R_{\widetilde{\mathbf T}^*}^{C(\tilde s)}(1),u_{\widetilde\chi}\rangle|\)
in \(\widetilde{\mathbf G}^*\), with \(\tilde s\) dual to \(\widetilde\theta\).
Since \(-q\) fixes the \(k\) factors of \(R=A_1^k\),
this is \(\prod_{i=1}^k|\langle R_i,u_i\rangle|\),
where \(R_i\) is nonsplit torus induction and \(u_i\in\{1,\operatorname{St}\}\).
By the type \(A\) formula \citebyparen[\S13.8]{ExcCarter}, each factor is \(1\).
Therefore, both coefficients are odd when \(R=A_1^k\).
More generally, for a unitary factor \(A_{n-1}\), a torus of cycle
type \(1^n\) contributes \(\eta(1)\) in absolute value for
\(\eta\in\Irr(\mathfrak S_n)\) by \citeby[\S13.8]{ExcCarter}.
Thus, when \(\langle J_A|_X,\chi\rangle_X\) and
\(\langle J_B|_M,\psi\rangle_M\) are odd, the extensions are \(\sigma\)-fixed.
\end{proof}

\begin{proposition}[Field extensions at regular weights]
\label{exc:six-negative-free-fields}\leavevmode\hypertarget{work-E6T40}{}
Let \(q=r^f\). Suppose that the torus label \(\theta\) has \(W_\theta=1\) and that \(\ell\nmid\psi(1)\). Then, the matched pair satisfies
\(\chi\succeq_c\psi .\)
\end{proposition}
\begin{proof}
Let \(F=\gamma F_r^f\). As in Lemma~\ref{exc:six-negative-graph},
take \(g\in\mathbf G^\gamma\) with \(g^{-1}F(g)=n_0\), where
\(n_0\) is from Lemma~\ref{exc:six-longest-mark}.
In particular, \(\mathbf B_0={}^g\mathbf B\) is a \(\gamma\)-stable
Borel through \(\mathbf T_0={}^g\mathbf T\), with \(T_0=\mathbf T_0^F\).
On \(\mathbf G^f\), we put \(u(x_0,\ldots,x_{f-1})=(x_1,\ldots,x_{f-1},\gamma(x_0))\) and put \(\widehat F=u^{-1}\operatorname{diag}(F_r)\).
Then, we extend \(\widehat F\) to \(\mathbf G^f\rtimes\langle u\rangle\)
by \(\widehat F(u)=u\). By \citeby[proofs of Proposition~4.17, Step~4, and Lemma~4.19]{FeitMS},
\(X\cong(\mathbf G^f)^{\widehat F}\) via
\(x\mapsto(x,F_r(x),\ldots,F_r^{f-1}(x))\).
\(u\) induces \(F_r\) on \(X\) with \(u^f=\gamma\).
Thus, \(\mathbf Q=\prod_{j=0}^{f-1}F_r^j(\mathbf T_0)\) is
\(\widehat F\)-stable with \(N_{\mathbf G^f}(\mathbf Q)^{\widehat F}=M\).
Let \(\widehat M=N_{\mathbf G^f\rtimes\langle u\rangle}(\mathbf Q)^{\widehat F}\).
Since \(F_r(n_0)=n_0\), \(gF_r(g)^{-1}\in X\).
\(\operatorname{Int}(gF_r(g)^{-1})F_r\) normalizes \(\mathbf T_0\).
Hence, \(\widehat M/M\cong E=\langle u\rangle\).

Let \(H\le E\) stabilize \(W\theta\), and let \(I\) be the
stabilizer of \(\theta\) in its preimage in \(\widehat M\).
Since \(W_\theta=1\), \(I\cap M=T_0\) and \(I/T_0\cong H\).
Put \(h=|H|\). If \(h\) is even, choose \(\theta^\gamma=\theta\)
by Lemma~\ref{exc:six-negative-graph}.
For a generator lift \(a\in I\), the shift cycles have length \(h\)
when \(h\) is odd and \(h/2\) otherwise; they close because
\(a^h\in T_0\), respectively \(a^{h/2}\in T_0u^f\).
Transporting the initial Borels around these cycles gives an \(I\)-stable
product Borel, since \(\gamma(\mathbf B_0)=\mathbf B_0\).

The degree-zero inertia is \(T_0\) or \(T_0\langle\gamma\rangle\),
so it fixes \(\mathbf B_0\).
Also, \(C_{\mathbf G^*}(s)=\mathbf T_0^*\) for the dual label \(s\):
\(W_\theta=1\), and the scalar torus mark acts trivially on \(W\).
Lemma~\ref{exc:diagram-field-levi}, with \(\mathbf K=\mathbf T_0\)
and \(\beta=\theta\), therefore gives an ordinary extension
\(V\) of \(\chi\boxtimes\theta^\vee\) to
\((X\rtimes H)\times_H I\).
Its character is fixed by every corrected \((z,\sigma)\) fixing \(\theta\).
The product construction retains \(u^f=\gamma\).

Choose an extension \(\eta\) of \(\theta\) to \(I\), using the cyclic quotient
\(I/T_0\). If \(\eta^{z\sigma}=\eta\nu\), with \(\nu\in\Irr(H)\),
Corollary~\ref{exc:projective} applied to \(V,\eta\) gives an ordinary
extension \(\widehat\chi\) on \(X\rtimes H\) with
\(\widehat\chi^{z\sigma}=\widehat\chi\nu\).
The character \(\widehat\psi=\operatorname{Ind}_I^{MI}\eta\)
extends \(\psi=\operatorname{Ind}_{T_0}^M\theta\) by Mackey restriction
and has the same twist \(\nu\).
For any \((y,\sigma)\) fixing \((\chi,\psi)\), the regular labels give
\(m\in M\) such that \(z=ym\) has \(\theta^{z\sigma}=\theta\).
Then \(I^z=I\). The correction by \(m\) is inner on both inertia
groups, so \(\mu=\mu'=\nu\) also for \((y,\sigma)\).
Finally, composition with \(\rho\) from Lemma~\ref{exc:six-negative-graph}
gives genuine extensions on \(X\rtimes A_\chi,M\rtimes A_\chi\)
with scalar \(1\) on \(C_{X\rtimes A_\chi}(X)\).
Thus, \((\chi,\psi)\) satisfies \(\succeq_c\).
\end{proof}

\subsectionanchor{exc:six-negative-source-section}

Let \(T_0=\mathbf T_0^F\), and let \(H\le E=\langle u\rangle\) stabilize \((\chi,\psi)\) on the outer quotient, with \(h=|H|\).
When \(2\mid h\), choose \(\theta^\gamma=\theta\) by Lemma~\ref{exc:six-negative-positive-system}.
Write \(\widehat M_H\) for the preimage of \(H\) in \(\widehat M\), and put \(I_H=(\widehat M_H)_\theta\).
The following comparisons concern \((y,\sigma)\) fixing \((\chi,\psi)\).

\begin{proposition}[Products of rank-one factors]
\label{exc:six-negative-one-product}
If \(R=A_1^k\) with \(k\ge1\), we have that every matched pair
\((\chi,\psi)\) of \(\ell'\)-degree satisfies \(\succeq_c\).
\end{proposition}
\begin{proof}
Take \(n_0,g\) from Proposition~\ref{exc:six-negative-free-fields} and put \(\Phi=gF_r(g)^{-1}u\). On \(T_0\), it acts by the \(r\)th power and fixes the pinned Tits lifts. Since \(F_r^f(g)=gn_0\), \(\Phi^f=(gn_0^{-1}g^{-1})u^f\), \(\Phi^{2f}\in T_0\), and \(\widehat M/T_0=W\times\langle\Phi T_0\rangle\). For \(e\in H\), let \(\Phi_e\) be its field lift. Lemma~\ref{exc:six-negative-positive-system} gives \(W_\theta=W(R)\), so exactly one \(w(e)\in W\) satisfies \(\theta^{w(e)\Phi_e}=\theta\), \(w(e)R^+=R^+\). Uniqueness gives \(w(ee')=w(e)w(e')\). Let \(J_0\) be the preimage of these elements; then \(J_0/T_0\cong H\).

\hypertarget{work-E6T42}{}
Set \(\mathbf K=\langle\mathbf T_0,U_\alpha:\alpha\in R\rangle\), \(K=\mathbf K^F\), and \(L_H=KI_H\). Closedness of \(R\) makes \(\mathbf K\) connected reductive \cite[\S3.3]{ExcDM}; the scalar Frobenius \(-q\) preserves it. \(K\cap I_H=N_{\mathbf K}(\mathbf T_0)^F\), so \(L_H/K\cong H\). The central dual element \(s\in Z(\mathbf K^*)\) gives a linear character \(\lambda\) with \(\lambda|_{T_0}=\theta\), whose restriction on every rational maximal torus is dual to \(s\) \cite[Proposition~11.4.12]{ExcDM}. Thus \(I_H\) fixes \(\lambda\); choose a linear extension \(\widehat\lambda\) to the cyclic quotient \(L_H/K\) \cite[Corollary~11.22]{IsaacsCT}.

Let \(\mathbf B_R=\langle\mathbf T_0,U_\alpha:\alpha\in R^+\rangle\). A representative \(n_v\) of \(v=w_0(R)\) satisfies \({}^{n_v}F(\mathbf B_R)=\mathbf B_R\). For odd \(h\), Lang's theorem gives \(k_1^{-1}F(k_1)=n_v\) in \(\mathbf K\). For even \(h\), choose \(\theta^\gamma=\theta\). A root fixed by \(\gamma\) gives a rank-one group fixed pointwise, by the long-root calculation in \cite[proof of Proposition~10.6]{FeitMS}; two exchanged roots give commuting rank-one factors, whose diagonal image \(x\mapsto x\gamma(x)\) contains a lift of their reflection product. Hence choose \(n_v\in(\mathbf K^\gamma)^\circ\) and \(k_1\) there by Lang. In either case \((\mathbf T_1,\mathbf B_1)={} ^{k_1}(\mathbf T_0,\mathbf B_R)\) is rational; for even \(h\), it and the ambient Borel \({}^{k_1}\mathbf B_0\) are \(\gamma\)-fixed.

In \(\mathbf G^f\), let \(J_1\le L_H\) stabilize the product of the pairs \(F_r^j(\mathbf T_1,\mathbf B_1)\). The first projection identifies \(J_1\cap K\) with \(T_1=\mathbf T_1^F\). Lang's theorem for the connected stabilizer \(\mathbf T_1\) gives one \(K\)-orbit of rational pairs, hence \(J_1/T_1\cong H\), with \(u^f\in J_1\) for even \(h\). For a generator lift \(a\), the relations are \(a^h\in T_1\) for odd \(h\), and \(a^{h/2}\in T_1u^f\) for even \(h\). Propagate the ambient Borel along these cycles as in Proposition~\ref{exc:six-negative-free-fields}. For \(\mathbf Q_1=\prod_jF_r^j(\mathbf T_1)\) and product Borel \(\mathbf P_1\), this gives \(\mathbf D_1=N_{\mathbf G^f\rtimes H}(\mathbf Q_1,\mathbf P_1)\) with \(\mathbf D_1^{\widehat F}=J_1\).

On \(A_H=X\rtimes H\), \(B_H=MI_H\), take
\(Y_X=R_{\mathbf D_1}^{\mathbf G^f\rtimes H}(\widehat\lambda|_{J_1})\), \(Y_M=\operatorname{Ind}_{J_0}^{B_H}(\widehat\lambda|_{J_0})\).
Mackey restriction gives \(Y_M|_M=\operatorname{Ind}_{T_0}^M\theta\), with coefficient \(1\) at \(\psi\) since every \(\eta\in\Irr(W(R))\) is linear \cite[Problem~5.2]{IsaacsCT}. Disconnected induction and the first projection give \(Y_X|_X=R_{\mathbf T_1}^X(\lambda|_{T_1})\) \cite[Definitions~2.4 and~3.1]{ExcDMComponents}, \cite[proof of Lemma~4.19, Step~3]{FeitMS}. Its rational series is that of \(s\), because the connected dual centralizer makes the geometric class rationally unique. Each split rank-one flag contributes coefficient \(\pm1\) at \(1,\operatorname{St}\), so \(|\langle Y_X|_X,\chi\rangle|=1\) by \cite[Theorem~2.1(1)]{SpinSFTV}.

For \((\chi,\psi)^{y\sigma}=(\chi,\psi)\), Clifford theory and the chamber action give \(m\in M\) such that \(z=ym\) has \(\theta^{z\sigma}=\theta\), \(z(R^+)=R^+\). Uniqueness of \(w(e)\) and the trivial conjugation action of \(z\) on the cyclic quotient \(E\) make \(z\) normalize \(K,I_H,J_0,L_H\). Write \(\widehat\lambda^{z\sigma}=\widehat\lambda\nu\), \(\nu\in\Irr(H)\); then \(Y_M^{z\sigma}=Y_M\nu\). Choose \(b\in K\) such that \(zb\) fixes \((\mathbf T_1,\mathbf B_1)\), hence normalizes \(J_1\), without changing \(\nu\). The inductions \(V,V'\) from \(\mathbf P_1,\mathbf P_1^{zb}\), with common character \((\widehat\lambda\nu)|_{J_1}\), have
\(\langle V,V\rangle=\langle V,V'\rangle=\langle V',V'\rangle\)
by \cite[Proposition~3.2]{ExcDMComponents}, so are equal. Theorem~\ref{exc:six-negative-three} identifies their transported traces, giving \(Y_X^{zb\sigma}=Y_X\nu\). Since the corrections are inner, \(Y_X^{y\sigma}=Y_X\nu\), \(Y_M^{y\sigma}=Y_M\nu\). Lemma~\ref{red:cyclic-coprime-extension} therefore gives equal extension twists \(\mu=\mu'=\nu\). Composition with \(\rho\) from Proposition~\ref{exc:six-negative-free-fields} gives \(\succeq_c\), with centralizer scalar \(1\). At \(\ell=5\), no such pair occurs since \(5\mid[W(E_6):W(R)]\).\qedhere
\end{proof}

\subsectionanchor{exc:six-negative-hooks-section}
With \(X={}^2E_6(q)\) and \(3\nmid q+1\), we let \(\ell\)
be an odd prime dividing \(q+1\).
We fix \(T_0,M,\theta,H\) as in Proposition~\ref{exc:six-negative-one-product}.
Suppose that \(R=\prod_i R_i\) with \(R_i\) of type \(A_{n_i-1}\).
Since \(F\) acts as \(-q\) on the marked lattice, \(F(R_i)=R_i\).
The construction of \(K,I_H,L_H,\lambda,\widehat\lambda\)
in Proposition~\ref{exc:six-negative-one-product} depends on only
\(W_\theta=W(R)\), the closed subsystem \(R\), and centrality of \(s\)
in the dual of \(\mathbf K\). Thus, \(K,I_H,L_H,\lambda,\widehat\lambda\) are defined for \(R=\prod_i R_i\).

\begin{lemma}[Local extensions and Sylow subgroups]
\label{exc:six-negative-specht}\leavevmode\hypertarget{work-E6T43}{}
There is an extension \(\widehat\psi\) to \(MI_H\)
whose twist under each \((y,\sigma)\) fixing \((\chi,\psi)\)
equals the twist of \(\widehat\lambda\) on \(H\).
Then, \((\chi,\psi)\succeq_c\) follows if an extension \(\widehat\chi_t\)
has the given twist on each \(H_t\in\Syl_t(H)\).
\end{lemma}
\begin{proof}
If \(D_R=\{w\in N_W(R):wR^+=R^+\}\), \(N_W(R)=W(R)\rtimes D_R\), since \(W(R)\) acts simply transitively
on \(\{vR^+:v\in W(R)\}\).
Let \(\eta=\boxtimes_i\eta_{\mu_i}\in\Irr(W(R))\) be the label of
\(\psi\), with \(\mu_i\vdash n_i\).
For the simply connected cover \(i_R\colon\mathbf H_R\to\mathbf K_{\rm der}\),
the dual image of \(s\) is \(1\) since \(s\in Z(\mathbf K^*)\).
By \citeby[Proposition~4.6]{SpinSFTV}, \(\lambda\circ i_R=1\) on \(\mathbf H_R^F\).
Thus, \(\lambda|_{U_R}=1\) by the definition of \(U_R\) in
Proposition~\ref{exc:six-longest-extension}.
Consequently, \(\lambda|_{M_\theta}=\Lambda(\theta)\) on \(M_\theta=T_0 U_R\).

Given any \(\mu\), choose one rational Specht module \(V_\mu\).
Then, \(d\in(D_R)_\eta\) permutes the factors \(V_{\mu_i}\)
with equal \(\mu_i\). At a chain \(R_i\) with opposition, its operator
on \(V_{\mu_i}\) is the action of \(w_{0,i}\in\mathfrak S_{n_i}\).
Since \(w_{0,i}^2=1\), the tensor permutations and operators
\(w_{0,i}\) give the action of \(W(R)\rtimes(D_R)_\eta\) over \(\Q\).
We extend to \((W(R)\rtimes(D_R)_\eta)\times\langle\Phi T_0\rangle\)
with \(\Phi T_0\) acting as \(1\).
Then, we restrict the representation to \(I_H/T_0\), since
\(w(e)\in(D_R)_\eta\) for \(e\in H\).

Write \(\eta_H\) for its character on \(I_H\). Then,
\(\widehat\psi=\operatorname{Ind}_{I_H}^{MI_H}
(\widehat\lambda|_{I_H}\eta_H)\) restricts to \(\psi\)
by \citeby[Problem~5.2]{IsaacsCT} and \(\lambda|_{M_\theta}=\Lambda(\theta)\).
For \((y,\sigma)\) fixing \((\chi,\psi)\), choose \(m\in M\)
so that \(z=ym\) satisfies \(\theta^{z\sigma}=\theta\) and \(z(R^+)=R^+\).
Thus, the Weyl component of \(z\) lies in \((D_R)_\eta\),
since \(\psi^{z\sigma}=\psi\), \(\Lambda\) is equivariant
and the values of \(\eta\) are rational.
Consequently, \(\eta_H^{z\sigma}=\eta_H\).
If \(\widehat\lambda^{z\sigma}=\widehat\lambda\nu\), \(\widehat\psi^{y\sigma}=\widehat\psi^{z\sigma}=\widehat\psi\nu\).
By \citeby[Corollary~11.22]{IsaacsCT}, we let \(\widehat\chi_0\) extend
\(\chi\) to \(X\rtimes H\).
Since \(H=\prod_{t\mid h}H_t\), iterate \citeby[Lemma~7.1]{RSST} to obtain \(\widehat\chi\) with restrictions \(\widehat\chi_t\) on \(X\rtimes H_t\).
Thus, the twists agree on \(H\) if they agree on every \(H_t\).
The maps \(\rho\) in Proposition~\ref{exc:six-negative-free-fields}
then give \((\chi,\psi)\succeq_c\) with centralizer scalar \(1\).
\end{proof}

\begin{proposition}[Principal hooks and field inertia]
\label{exc:six-negative-hooks}\leavevmode\hypertarget{work-E6T44}{}
Let \(R=\prod_i A_{n_i-1}\). The extensions \(\widehat\chi,\widehat\psi\)
can be chosen with
\(\mu|_{H_{2'}}=\mu'|_{H_{2'}}.\)
If \(2\mid h\), assume that at a
\(\gamma\)-fixed weight \(\theta\), the graph \(\gamma\) fixes each
simple root of each \(\gamma\)-stable \(R_i\) with \(n_i\ge3\).
Then, the twists agree on \(H_2\) as well.
\end{proposition}
\begin{proof}
Let \(t\mid h\) be prime and \(H_t\in\Syl_t(H)\). For \(\mu\vdash n\), choose \(x_\mu\in\mathfrak S_n\) with the principal hook lengths as cycle lengths. The Murnaghan--Nakayama rule gives \(\eta_\mu(x_\mu)=\pm1\): removing the unique rim hook of maximal length leaves the partition \((\mu_2-1,\mu_3-1,\ldots)\), and iteration removes its successive principal hooks. Put \(c_\mu=(x_\mu)_{t'}\). Reduction of the commuting \(t\)- and \(t'\)-parts modulo a prime over \(t\) gives \(\eta_\mu(c_\mu)\equiv\eta_\mu(x_\mu)\pmod t\), since these character values are integers. Its cycles have order prime to \(t\). Set \(c_i=c_{\mu_i}\), except that for \(t=2,n_i=2\), take the reflection, whose two character values are \(\pm1\). Thus \(c=\prod_i c_i\) has \(\prod_i\eta_{\mu_i}(c_i)\) prime to \(t\).

Choose a lift \(n_c\in N_{\mathbf K}(\mathbf T_0)\) and \(k^{-1}F(k)=n_c\), giving \(\mathbf T_c={}^k\mathbf T_0\). For \(t=2\), choose \(c_{\gamma(i)}=\gamma(c_i)\) on exchanged factors. At \(t=2\), on stable factors of rank at least two, the hypothesis makes \(\gamma\) trivial on the simple roots, hence pointwise on the corresponding rank-one groups by Proposition~\ref{exc:six-negative-one-product}. Take lifts in \((\mathbf K^\gamma)^\circ\), using products \(n_i\gamma(n_i)\) on exchanged factors. Lang's theorem there gives \(k^\gamma=k\), so the ambient Borel \({}^k\mathbf B_0\) is \(\gamma\)-stable.

Because \(F\) fixes \(W(R)\) at \(\mathbf T_0\), \(N_{\mathbf K}(\mathbf T_c)^F/T_c=C_{W(R)}(c)\), where \(T_c=\mathbf T_c^F\) \cite[Chapter~4]{ExcDM}. For \(n_i\ge3\), order the cycles of each length in \(c_i\). Their stabilizer is \(\prod_\omega\langle\omega\rangle\), of order prime to \(t\); the centralizer is transitive on these orders. Based maps act on \(\mathfrak S_{n_i}\) by inner automorphisms, and the marked Frobenius acts by \(c_i\), preserving each cycle. For \(n_i=2\), keep \(W(R_i)=C_2\) if \(t\) is odd; if \(t=2\), the reflection mark makes the factor split, and choose a rational Borel, with trivial stabilizer modulo \(T_c\). At \(t=2\), choose all orders and Borels compatibly under \(\gamma\).

Let \(D_t\le L_{H_t}\) stabilize this decorated torus. Every element of \(H_t\) preserves its \(W(R)\)-class, since it preserves the partition labels. A correction in \(K\) fixes \(\mathbf T_c\); a rational lift from its normalizer fixes the decorations. Hence \(D_t/T_c\to H_t\) is onto, with kernel \(Q_t\) of order prime to \(t\). For \(t=2\), the choices also give \(u^f\in D_t\). Choose \(S_t\in\Syl_t(D_t/T_c)\), containing \(u^fT_c\) when \(t=2\), and let \(J_t\) be its preimage. Then \(J_t/T_c\cong H_t\). A generator lift \(a\) satisfies \(a^{|H_t|}\in T_c\) for odd \(t\), or \(a^{|H_2|/2}\in T_cu^f\) for \(t=2\). With \(\mathbf Q_c=\prod_jF_r^j(\mathbf T_c)\) and the propagated Borel, Proposition~\ref{exc:six-negative-free-fields} therefore gives a disconnected torus \(\mathbf D_t\) with fixed points \(J_t\).

Let \(Y_t\) be its induction from \(\widehat\lambda|_{J_t}\) to \(X\rtimes H_t\). As in Proposition~\ref{exc:six-negative-one-product}, \(Y_t|_X=R_{\mathbf T_c}^X(\lambda|_{T_c})\) lies in the rational series of \(s\), since its dual centralizer is connected. The torus expansion gives
\(\langle Y_t|_X,\chi\rangle=\pm\prod_i\eta_{\mu_i}(c_i)\),
prime to \(t\), by \cite[\S13.8]{ExcCarter} and \cite[Theorem~2.1(1)]{SpinSFTV}.

For a mixed stabilizer element \((y,\sigma)\), Lemma~\ref{exc:six-negative-specht} gives \(z=ym\), \(m\in M\), with \(\widehat\lambda^{z\sigma}=\widehat\lambda\nu\). It fixes the label, hence the class of \(c\). Correct the transported torus and decorations in \(K\), then correct the transported \(S_t\) by \(Q_t\), since \(D_t/T_c=Q_tS_t\). Both corrections lift to \(K\), so leave \(\nu|_{H_t}\) unchanged. The corrected induction has the same connected torus and character \((\widehat\lambda\nu)|_{J_t}\). Proposition~3.2 of \cite{ExcDMComponents} compares the Borels, and Theorem~\ref{exc:six-negative-three} identifies the transported traces. Thus \(Y_t^{y\sigma}=Y_t\nu|_{H_t}\), since the corrections in \(X\) are inner. Lemma~\ref{red:cyclic-coprime-extension} gives the same twist \(\nu|_{H_t}\) as the local extension in Lemma~\ref{exc:six-negative-specht}. The twists agree on the product of the indicated Sylow subgroups.\qedhere
\end{proof}

\subsectionanchor{exc:six-negative-chain-section}
Suppose that \(2\mid h\) and \(\gamma\) exchanges the ends of stable \(R_i\).
Then, we compare the twists on \(H_2\) from Proposition~\ref{exc:six-negative-hooks}.
Choose \(\theta^\gamma=\theta\) by Lemma~\ref{exc:six-negative-positive-system}.
Thus, we work in \(\mathbf G^f\) of Proposition~\ref{exc:six-negative-free-fields},
with \(H_2\) acting algebraically. Compare radicals \(V_1,V_2\) of parabolics with common Levi \(\mathbf L\). The complexes for \(e_s\) are
\(R\Gamma_c(Y_{V_i})e_s[\dim Y_{V_i}],\; i=1,2.\)

\begin{lemma}[Equivariant comparison of radicals]
\label{exc:six-equivariant-radicals}\label{exc:e7-radical}
\leavevmode\hypertarget{work-E7T197}{}
Let \(\mathbf Y\) be connected reductive with Frobenius \(F\).
Let \(V_i=R_u(\mathbf P_i)\) for two parabolics \(\mathbf P_1,\mathbf P_2\)
with common \(F\)-stable Levi \(\mathbf L\), and put \(L=\mathbf L^F\).
Suppose that a finite group \(D\) of algebraic automorphisms satisfies
\(dF=Fd\), \(d(\mathbf L)=\mathbf L\), \(d(V_i)=V_i\) and \(d(e_s)=e_s\),
where \(e_s\) is the rational series idempotent of \(L\).
Assume the inclusions
\(C_{V_1^*\cap F^*V_1^*}(s)\le C_{V_2^*}(s)\) and
\(C_{V_2^*\cap F^*V_2^*}(s)\le C_{F^*V_1^*}(s)\).
Then, the complexes \(R\Gamma_c(Y_{V_i})e_s[\dim Y_{V_i}]\)
are isomorphic in \(D^b(\mathbb K[(\mathbf Y^F\times L)\rtimes D])\)
over a splitting field \(\mathbb K\) of characteristic zero.
If \(\dim Y_{V_1}=\dim Y_{V_2}\), the alternating characters of
\(R\Gamma_c(Y_{V_i})e_s\) agree.
Let \(z\) be an algebraic automorphism. Suppose that \(zF=Fz\), \(z(\mathbf L)=\mathbf L\), \(z(V_1)=V_2\) and \(z\) normalizes the finite action. If \((z,\sigma)\) fixes \(e_s\), it fixes the alternating character.

The centralizer inclusions hold whenever \(C_{\mathbf Y^*}(s)^\circ\le\mathbf L^*\);
in that case the top cohomologies \(H_c^{n_i}(Y_{V_i})e_s\),
where \(n_i=\dim Y_{V_i}\), are isomorphic with the same finite action.
If \(C_{\mathbf Y^*}(s)\le\mathbf L^*\), take
\(\beta\in\mathcal E(L,s)\) fixed by \(D\). When \((\beta^z)^\sigma=\beta\),
the right \(\beta^\vee\)-isotypic top cohomology has
\((z,\sigma)\)-invariant character.
These conclusions also hold after restricting or pulling back the action
of \((\mathbf Y^F\times L)\rtimes D\).
\end{lemma}
\begin{proof}
Since \(\mathbf Y\) has field characteristic \(r\), set
\(\mathbb K=\overline{\mathbb Q}_a\) with \(a\ne r\).
By \citeby[Corollary~6.5]{BDR}, compare \(Y_{V_1},Y_{V_2}\) by
\(\Psi_{V_1,V_2,2,s}\circ\operatorname{sh}^*\circ\Psi_{V_2,F(V_1),2,s}^{-1}\).
As in \citeby[proof of Lemma~3.1]{SpinRuhDerived}, \(d\in D\)
acts on the tuple by \((g_i)_i\mapsto(d(g_i))_i\).
Since \(d(V_i)=V_i\) and \(dF=Fd\), the inclusions and projections
in \(\Psi\) and the shift \(\operatorname{sh}\) are \(D\)-equivariant.
The fibre trace
\(H_c^{2b}(\mathbb A^b,\mathbb K(b))\to\mathbb K\)
is invariant under geometric isomorphisms. Thus, \(D\) acts trivially
on the Tate line \(\mathbb K(b)\) in \citeby[Remark~6.6]{BDR}.
Consequently, the maps on \(e_s\) from \citeby[Theorem~6.2]{BDR}
are quasi-isomorphisms for \((\mathbf Y^F\times L)\rtimes D\).
If \(\dim Y_{V_1}=\dim Y_{V_2}\), the signs \((-1)^{\dim Y_{V_i}}\) agree.
The finite action on \(Y_{V_i}\) is defined over \(\F_{q_0}\) for some \(q_0\). Thus, \citeby[Proposition~3.3]{ExcDLTrace} gives integral unprojected traces \(E_i\). Since \(z(V_1)=V_2\), we have \(E_1^{(z,\sigma)}=E_2\). For \(e_s=\sum_{k\in L}a_k(1,k)\), the projected trace at \(h\) is \(\sum_{k\in L}a_kE_i(h(1,k))\). Thus, \((z,\sigma)\) gives the projected trace for \(V_2\) since it fixes \(e_s\).

If \(C_{\mathbf Y^*}(s)^\circ\le\mathbf L^*\), then
\(C_{V_i^*}(s)=1\), since this fixed subgroup is connected.
Thus, the inclusions follow from \citeby[Remark~6.7]{BDR}.
Taking degree zero in the shifted complexes gives the top-cohomology assertion.
If \(C_{\mathbf Y^*}(s)\le\mathbf L^*\),
\citeby[Theorem~B$\prime$]{ExcBRJordan} gives concentration in degree \(n_i\).
Since \(D\) fixes \(\beta\), the right projector
\(e_{\beta^\vee}=\frac{\beta(1)}{|L|}\sum_{k\in L}\beta(k)(1,k)\) commutes with the finite action.
Its projected top trace at \(h\) is
\((-1)^{n_i}\frac{\beta(1)}{|L|}\sum_{k\in L}\beta(k)E_i(h(1,k))\).
The relation \((\beta^z)^\sigma=\beta\) fixes this projector,
while \(E_1^{(z,\sigma)}=E_2\) and \(n_1=n_2\).
Right \(L\)-linearity of the comparison therefore identifies the transported
isotypic character with the original one.
All comparison maps are equivariant for left and right translations as well as \(D\),
so restriction and pullback preserve these identities.
\end{proof}

\begin{lemma}[Induction from the chain Levi]
\label{exc:six-negative-chain-levi}\leavevmode\hypertarget{work-E6T45}{}
Suppose that \(R\) is a chain and that \(\mathbf P<\mathbf G\) has Levi \(\mathbf K\)
and satisfies
\(\gamma(\mathbf P)=\mathbf P.\)
Then, the twists on \(H_2\) agree.
\end{lemma}
\begin{proof}
Put \(L_{H_2}=KI_{H_2}\). Since \(C_{\mathbf G^*}(s)=\mathbf K^*\), \cite[(10.5)]{FeitMS} gives \(\chi=\epsilon_{\mathbf G}\epsilon_{\mathbf K}R_{\mathbf K}^X(\beta)\), with \(\beta=\lambda(\tau\circ\pi)\), \(\pi:K\to A=(\mathbf K_{\rm ad})^F\), and \(\tau\) unipotent \cite[Propositions~11.3.8 and~11.4.12]{ExcDM}. The based Frobenius \(-qw_0(R)\) makes \(A\) unitary; the degree formula gives \(\ell\nmid\tau(1)\) and \(\operatorname{ord}_\ell(-q)=1\). By \cite[proof of Proposition~8.5]{RSST}, take a \(\Q_\ell\)-valued extension \(\widehat\tau\) over its pinned field inertia. The diagram action is \(F_r^f\) on \(A\). Thus the action map \(j:L_{H_2}\to A\langle F_r\rangle_\tau\), restricting to \(\pi\) on \(K\), gives \(\widehat\beta=\widehat\lambda(\widehat\tau\circ j)\).

For a mixed stabilizer element \((y,\sigma)\), Lemma~\ref{exc:six-negative-specht} gives \(z=ym\), \(m\in M\), preserving \(\mathbf K,\tau\). Its action on \(A\) is inner in the pinned field inertia. Since \(\widehat\tau\) is \(\Q_\ell\)-valued, \(\widehat\beta^{z\sigma}=\widehat\beta\nu|_{H_2}\) whenever \(\widehat\lambda^{z\sigma}=\widehat\lambda\nu\).

A generator lift \(a\) of \(H_2\) satisfies \(a^{|H_2|/2}\in Ku^f\). Propagate \(\mathbf P\) along its cycles in \(\mathbf G^f\), using \(a^j(F_r^i(\mathbf P))\) for \(0\le j<|H_2|/2\). Because \(\gamma(\mathbf P)=\mathbf P\), their product radical \(U\) is \(L_{H_2}\)-stable. By \cite[proofs of Proposition~4.17, Step~4, and Lemma~4.19]{FeitMS}, \(\Delta=(X\rtimes H_2)\times_{H_2}L_{H_2}\) acts on \(Y_U\), with \((x,k)\) acting by \(v\mapsto xvk^{-1}\). Tensor the alternating cohomology over \(K\) with \(\widehat\beta\), and denote its character on \(X\rtimes H_2\) by \(Y\). The dual centralizer condition and \cite[Corollary~6.5 and Remark~6.7]{BDR} compare \(U\) with \(\prod_iF_r^i(R_u(\mathbf P))\); the first projection gives \(Y|_X=\pm\chi\).

The corrected map \(z\) normalizes \(L_{H_2}\), takes \(U\) to \(U^z\), and fixes \(e_s\) jointly with \(\sigma\). Their varieties have equal dimension, so Lemma~\ref{exc:six-equivariant-radicals} identifies the projected alternating traces. If \(c(g,kb)\) denotes the unprojected trace, then
\(Y(g)=|K|^{-1}\sum_{k\in K}c(g,kb)\widehat\beta(kb)\).
These traces are integral by \cite[Proposition~3.3]{ExcDLTrace}; the covariance of \(\widehat\beta\) therefore gives \(Y^{z\sigma}=Y\nu|_{H_2}\). The inner correction \(m\in X\) does not change the character, so the same identity holds for \(y\sigma\). Lemma~\ref{red:cyclic-coprime-extension} gives an extension of \(\chi\) with twist \(\nu|_{H_2}\), equal to the local twist in Lemma~\ref{exc:six-negative-specht}.\qedhere
\end{proof}

In the dual alcove \(\mathcal A\), take the graph-fixed lift \(\tilde s\).
Then, the walls through \(\tilde s\) give the simple roots indexed by
\(J\) in \(R\), by \citeby[proof of Proposition~10.6]{FeitMS}.
Since the two systems are \(\gamma\)-stable, we deduce that the unique \(w\in W(R)\)
taking the wall system on \(J\) to \(R^+\) satisfies \(\gamma(w)=w\).
In the affine \(E_6\) diagram, \(\gamma\) exchanges the arms
\((4,3,1)\) and \((4,5,6)\), and fixes \((4,2,0)\).
A chain with exchanged ends contains \(3,4,5\), and \(2\notin J\)
since \(4\) would have degree \(3\) in \(J\).
If \(1\) or \(6\) lies in \(J\), it belongs to that chain.
Consequently, \(J\) is the chain \(C\) or \(C\sqcup\{0\}\).
Since \(C\subseteq\{1,\ldots,6\}\), we deduce that its standard parabolic
\(\mathbf P_C\) is \(\gamma\)-stable. Thus, conjugation by \(gn_w\)
gives \({}^{gn_w}\mathbf P_C\) through \(\mathbf T_0\), with
\(n_w^\gamma=n_w\) and \(g^\gamma=g\).

\begin{proposition}[A chain and an isolated root]
\label{exc:six-negative-chain-line}\leavevmode\hypertarget{work-E6T46}{}
If \(R=C\sqcup A_1\) with \(C\) a chain whose ends \(\gamma\) exchanges,
then \(\mu|_{H_2}=\mu'|_{H_2}\) for suitable extensions of \(\chi,\psi\).
\end{proposition}
\begin{proof}
Let \(\mathbf L_0\le\mathbf K\) be the Levi of \(C\) and
\(\mathbf P_0={}^{gn_w}\mathbf P_C\).
For the isolated root system \(A_1\), we choose \(\alpha\) with
\(U_\alpha\le R_u(\mathbf P_0)\).
Since \(\gamma(\alpha)=\alpha\), \(\gamma\) fixes
\(\mathbf K_\alpha=\langle U_\alpha,U_{-\alpha}\rangle\) pointwise
by Proposition~\ref{exc:six-negative-one-product}.
For \(s_\alpha\), we choose a lift \(n_\alpha\in\mathbf K_\alpha\).
The scalar \(-q\) on the old roots gives
\({}^{n_\alpha}F(U_\alpha)=U_\alpha\).
By Lang's theorem in \(\mathbf K_\alpha\), we obtain \(k\) with
\(k^{-1}F(k)=n_\alpha\) and \(k^\gamma=k\).
With \(\mathbf L={}^k\mathbf L_0\), we put \(\mathbf P={}^k\mathbf P_0\).
Since \(n_\alpha\) normalizes \(\mathbf L_0\), \(\mathbf L\) is \(F\)-stable.
\(\mathbf P\) is \(\gamma\)-stable and its radical contains
\({}^k U_\alpha\), which is \(F\)-stable.

In the adjoint \(A_1\) factor \(\mathbf K_1\) of \(\mathbf K\),
we let \((\mathbf S,\mathbf B_S)\) be the images of
\({}^k\mathbf T_0\) and \({}^k(\mathbf T_0 U_\alpha)\).
The preimage in \(\mathbf K\) of \(\mathbf S\) is \(\mathbf L\).
Thus, \(\mathbf L\) is the stabilizer of \((\mathbf S,\mathbf B_S)\)
under conjugation by \(\mathbf K\).
Let \(J\le L_{H_2}\) stabilize \(\prod_i F_r^i(\mathbf S,\mathbf B_S)\).
Since \(\mathbf L\) is connected, Lang's theorem gives
\(K\)-conjugacy of the rational pairs in \(\mathbf K_1\).
Hence, \(J\cap K=L=\mathbf L^F\) and \(J/L\cong H_2\).
\(u^f\in J\) since the pair is \(\gamma\)-stable.
Thus, a generator \(aL\) of \(J/L\) satisfies \(a^{|H_2|/2}\in Lu^f\).
By Lemma~\ref{exc:six-negative-chain-levi}, the product radical \(U\)
from \(\mathbf P\) is \(J\)-stable and contains \(\prod_i F_r^i({}^kU_\alpha)\).

Let \(\tau\) be the unipotent factor at \(C\) of \(J_s^X(\chi)\),
viewed on the adjoint chain \(A\), and let \(\tau_L\) be its pullback.
Thus, \(\beta=(\lambda|_L)\tau_L\), and \(\ell\nmid\tau(1)\)
by the Jordan degree formula.
With \(\widehat\tau\) from Lemma~\ref{exc:six-negative-chain-levi},
we choose \(j\colon J\to A\langle F_r\rangle_\tau\).
Then, \(\widehat\beta=(\widehat\lambda|_J)(\widehat\tau\circ j)\)
extends \(\beta\).
Given a mixed stabilizer \((y,\sigma)\), choose \(z=ym\) as in
Lemma~\ref{exc:six-negative-specht}. Since the pairs
\((\mathbf S,\mathbf B_S)\) and \((\mathbf S,\mathbf B_S)^z\) are \(K\)-conjugate, choose \(b\in K\) so that \(zb\) fixes \((\mathbf S,\mathbf B_S)\).
The factor \(C\) is distinguished by rank, and \(\tau^{zb\sigma}=\tau\).
Thus, \(\widehat\beta^{zb\sigma}=\widehat\beta\,\nu|_{H_2}\)
as in Lemma~\ref{exc:six-negative-chain-levi}, where
\(\widehat\lambda^{z\sigma}=\widehat\lambda\nu\).

Given any \(w\in W(C)\), we choose the torus \(\mathbf T_w\) of the type
\(A\) expansion of \(\tau_L\) in \citeby[\S13.8]{ExcCarter}.
By \citeby[Proposition~11.4.12]{ExcDM}, multiplication by \(\lambda|_L\)
replaces \(1\) on \(\mathbf T_w^F\) by \(\lambda|_{\mathbf T_w^F}\).
Thus, transitivity \citeby[Chapter~9]{ExcDM} gives
\(R_{\mathbf T_w}^X(\lambda|_{\mathbf T_w^F})\) for each \(w\).
Since \(C_{\mathbf G^*}(s)\) is connected, the rational series
is \(\mathcal E(X,s)\) for every \(w\).
By \citeby[Theorem~2.1(1)]{SpinSFTV}, the coefficient at \(\chi\)
factors over \(C\) and the split \(A_1\).
Thus, on \(C\), the type \(A\) expansion and orthogonality give
\(\langle\eta_C,\eta_C\rangle_{W(C)}=1\) for its Weyl character \(\eta_C\).
On \(A_1\), the split torus coefficient is \(1\) for each of
\(1,\operatorname{St}\), by \citeby[\S13.8]{ExcCarter}.
Thus, \(|\langle R_{\mathbf L}^X(\beta),\chi\rangle|=1\).

With \(U_0=R_u(\mathbf P)\), we put \(V=\prod_i F_r^i(U_0)\).
In each dual radical \(U^*,V^*\), only the marked positive
root of \(A_1\) centralizes \(s_\Pi\) in that coordinate,
since \(C\) lies in the dual Levi.
Thus, \(C_{U^*}(s_\Pi)=C_{V^*}(s_\Pi)=\mathbf U_1^*\),
where \(\mathbf U_1^*=\prod_i U_{\alpha_i^*}\) for the indicated
positive roots \(\alpha_i^*\), with \(\widehat F^*(\mathbf U_1^*)=\mathbf U_1^*\).
By \citeby[Remark~6.7]{BDR}, we apply Lemma~\ref{exc:six-equivariant-radicals} for \(U,V\). For \(U,U^{zb}\), the inclusions hold since
\(zb\) fixes \(\prod_i F_r^i(\mathbf S,\mathbf B_S)\).
Given \(R\Gamma_c(Y_U)\otimes_L\widehat\beta\), we write \(Y\) for its character.
On \(X\), comparison with \(V\) and projection \(p_0\) give
\(Y|_X=\pm R_{\mathbf L}^X(\beta)\).
Since \(U,U^{zb}\) and \(e_s\) are \(J\)-stable with \(e_s^{zb\sigma}=e_s\) and
\(\dim Y_U=\dim Y_{U^{zb}}\), Lemma~\ref{exc:six-equivariant-radicals}
compares the traces on \(\Delta=(X\rtimes H_2)\times_{H_2}J\).
Thus, by Lemma~\ref{exc:six-negative-chain-levi}, averaging over \(L\)
gives \(Y^{y\sigma}=Y\nu|_{H_2}\).
Since \(\langle Y|_X,\chi\rangle=\pm1\),
Lemma~\ref{red:cyclic-coprime-extension} gives the extension with twist \(\nu|_{H_2}\).
\end{proof}


\subsectionanchor{exc:six-negative-centreless-section}
\begin{theorem}[The centreless twisted group at \(d=2\)]
\label{exc:six-negative-centreless}\leavevmode\hypertarget{work-E6T47}{}
With \(X={}^2E_6(q)\) and \(3\nmid q+1\), we let \(\ell\)
be an odd prime dividing \(q+1\). Then, the bijection
\(\Omega\colon\Irr_{\ell'}(X)\to\Irr_{\ell'}(M)\) on the marked
normalizer \(M\) of {\rm Lemma~\ref{exc:six-longest-mark}} satisfies
\(\succeq_c\) on each pair. Given \(P\in\Syl_\ell(X)\) with \(P\le M\),
\(M=N_X(P)\) if \(\ell\ge7\) and \(N_X(P)\le M\) if \(\ell=5\).
\end{theorem}

\begin{lemma}[The \(D_4\) and \(D_5\) centralizers]
\label{exc:six-negative-d-wall}
By {\rm Lemma~\ref{exc:six-negative-positive-system}}, \(C_{\mathbf G^*}(s)\)
is connected and \(W_\theta=W(R)\). Thus, the affine walls at
\(\tilde s\) give a basis of \(R\), with rational lifts for \(W(R)\)
since the action on \(\mathbf T_0\) is \(-q\).
If \(R\) has a component of type \(D\), then \(R=D_4\) or \(D_5\).
\(\mathbf K\) is an \(F\)-stable proper Levi, with
\(A=(\mathbf K_{\rm ad})^F\) of type \(D_4(q)\) or \({}^2D_5(q)\), respectively.
\end{lemma}
\begin{proof}
In the affine node set \(J\), the trivalent vertex is \(4\)
and its three neighbours \(2,3,5\) lie in \(J\).
\(0,1,6\) are adjacent to \(2,3,5\), respectively.
Since the arm lengths of \(D_n\) are \(1,1,n-3\), \(R=D_4\) or \(D_5\), with no other component.
If \(0\notin J\), the roots of \(J\) already give a standard Levi.
If \(0\in J\), a power of \((0,1,6)\) takes an end \(i\notin J\) to \(0\).
Its finite Weyl part puts \(R\) in the finite diagram. Thus, \(\mathbf K\) is a proper Levi
through \(\mathbf T_0\). Since \(F\) acts by \(-q\) on the marked
lattice, \(F(\mathbf K)=\mathbf K\).
The based action on \(R\) is \(-w_0(R)\), so it is \(1\) for \(D_4\)
and the terminal transposition for \(D_5\).
\end{proof}

\begin{proposition}[Extensions for \(D_4\) and \(D_5\)]
\label{exc:six-negative-d-compare}
If \(R=D_4\) or \(D_5\), the extensions of \(\chi,\psi\) can be
chosen with \(\mu_{y,\sigma}=\mu'_{y,\sigma}\) on \(H\)
whenever
\((\chi,\psi)^{y\sigma}=(\chi,\psi).\)
\end{proposition}
\begin{proof}
First, suppose that \(h=|H|\) is odd or \(R=D_4\).
Since \(C_{\mathbf G^*}(s)=\mathbf K^*\), \(\chi=\epsilon_{\mathbf G}\epsilon_{\mathbf K}R_{\mathbf K}^X(\lambda\,\tau_K)\)
by \citeby[(10.5)]{FeitMS}, with \(\tau_K=\tau\circ\pi\) for
\(\tau\in\mathcal E(A,1)\) and \(\pi\colon K\to A\).
If \(h\) is odd, a lift \(a\in L_H\) of a generator of \(H\)
satisfies \(a^h\in K\). Thus, any parabolic \(\mathbf P\) with Levi
\(\mathbf K\) gives \(U\) by Lemma~\ref{exc:six-negative-chain-levi}.
If \(h\) is even and \(R=D_4\), choose \(\theta^\gamma=\theta\).
Then, the standard parabolic at \(J=\{2,3,4,5\}\) is graph-stable.
The element \(a^{h/2}\in Ku^f\) fixes that parabolic in \(\mathbf G^f\).
Thus, fix \(Y_U\) and compare its traces on
\((X\rtimes H)\times_H L_H\) by Lemma~\ref{exc:six-negative-chain-levi}.

Let \(B\) be the diagram image on \(R^+\) of the mixed stabilizer
in \(E\times\mathcal H_\ell\). For \((e,\sigma)\) in the stabilizer, let \(w(e,\sigma)\in D_R\)
satisfy \(\theta^{w(e,\sigma)\Phi_e\sigma}=\theta\).
Since \(\Phi_e,\sigma\) act by powers on \(\theta\),
uniqueness gives \(w(ee',\sigma\sigma')=w(e,\sigma)w(e',\sigma')\). Thus, \(B\) is abelian.
If \(R=D_4\), we have \(B\le\mathfrak S_3\), so \(B\) is cyclic.
Since \(-1\in W(D_4)\), the change to \(q\) from \(-q\)
on the marked root lattice induces \(1\) on the diagram of \(A\).
If \(R=D_5\), diagram involution in the marking
\(F=\gamma_R F_r^f\) induces \(F_r^f\) on \(A\).

If \(R=D_4\), we choose a \(\Q_\ell\)-valued extension of \(\tau\)
over \(\langle F_r\rangle\) by \citeby[proof of Proposition~8.5]{RSST}
with \(d=\operatorname{ord}_\ell(q)=2\).
\citeby[Theorem~3]{SpinDuMa} gives a rational extension of
\(\tau\) to \(A\rtimes B\), for \(B\) cyclic of order \(2\) or \(3\).
By \citeby[proof of Proposition~8.5]{RSST}, the extensions on
\(A\langle F_r\rangle\) and \(A\rtimes B\)
give \(\widehat\tau\) on \(A\rtimes(\langle F_r\rangle\times B)\)
with values in \(\Q_\ell\).
Given \(A\) of type \({}^2D_5\), its unipotent characters occur
in \(\operatorname{Ind}_{B_A}^A(1)\) by \citeby[proof of Proposition~10.6]{FeitMS},
where \(B_A\) is a rational Borel. Thus, \(\omega_\tau=1\),
and the field extension \(\widehat\tau\) is \(\Q_\ell\)-valued
by \citeby[Section~7.3]{RSST}.
Let \(j\) be the map by conjugation from \(L_H\) to the adjoint
inertia of \(\tau\). Then, \(\widehat\beta=(\widehat\lambda|_{L_H})
(\widehat\tau\circ j)\) extends \(\beta=\lambda\tau_K\).
For \((y,\sigma)\) fixing \((\chi,\psi)\), we set \(z=ym\) with \(m\in M\)
such that \(\theta^{z\sigma}=\theta\) and \(z(R^+)=R^+\).
Thus, \(z\) acts on \(A\) in the inertia for \(\widehat\tau\).
Since \(\widehat\tau\) has values in \(\Q_\ell\), its pullback is
fixed by \(z\sigma\), and the twist of \(\widehat\beta\)
is the quotient character \(\nu\) of \(\widehat\lambda\).

For the local character, take \(\eta\in\Irr(W(D_n))\)
with \(\psi=\operatorname{Ind}_{M_\theta}^M(\Lambda(\theta)\eta)\).
If \(|B|=2\), the group \(W(D_n)\rtimes B\) is \(W(B_n)\),
whose Weyl characters are rational. Hence, \(\eta\) has a rational
extension to \(W(D_n)\rtimes B\).
If \(|B|=3\), the extensions of \(\eta\) are a torsor under
\(\Irr(B)\) by \citeby[Corollaries~6.17 and~11.22]{IsaacsCT}.
On \(\Irr(B)\), complex conjugation \(c\) acts by \(\delta\mapsto\delta^{-1}\).
Thus, \(c\) fixes exactly one extension \(\widehat\eta\).
Since \(\eta\) is rational, \(\widehat\eta^\sigma\) is an extension of \(\eta\).
\(c\sigma=\sigma c\), so \(\widehat\eta^\sigma=\widehat\eta\).
Thus, we choose a rational \(\widehat\eta\) of \(W(R)\rtimes B\)
on \(I_H/T_0\), with the formal coordinate \(\Phi T_0\)
acting as \(1\).
Then, \(\operatorname{Ind}_{I_H}^{MI_H}
((\widehat\lambda|_{I_H})\widehat\eta)\) extends \(\psi\)
by \(\lambda|_{M_\theta}=\Lambda(\theta)\), since
\(\lambda|_{U_R}=1\) by \citeby[Proposition~4.6]{SpinSFTV}
as in Lemma~\ref{exc:six-negative-specht}. Since \(z\) acts in
\(W(R)\rtimes B\), the twist on \(\widehat\psi\) is \(\nu\).
On \(X\), the induced character \(Y\) has
\(\langle Y|_X,\chi\rangle_X=\pm1\).
Thus, \(\widehat\chi\) from \(Y\) by Lemma~\ref{red:cyclic-coprime-extension}
also has twist \(\nu\).

Now suppose that \(R=D_5\) and \(2\mid h\).
In the graph-fixed alcove, \(J=\{0,2,3,4,5\}\)
by \citeby[Proposition~10.6(ii)]{FeitMS}.
The nodes \(1,6\) outside the chain have mark \(1\) and both coordinates
are \(1/2\). Thus, the lift \(\tilde s=(\omega_1^\vee+\omega_6^\vee)(-1)\)
has order \(2\), so \(r\) is odd.
By \citeby[proof of Proposition~10.7, Case~1, (10.10)--(10.13)]{FeitMS},
\(\chi\) has a rational extension to \(X\rtimes\langle F_r\rangle\),
since \(X=\mathbf G_{\rm ad}^F\) when \(3\nmid q+1\).

Locally, \(\theta\) and \(\lambda\) have order \(2\)
by duality with the element \(s\) of order \(2\).
Thus, \(\Phi\) fixes both \(\theta\) and \(\lambda\) since \(r\) is odd.
The group \(M_\theta=N_{\mathbf K}(\mathbf T_0)^F\) has quotient
\(W(D_5)\) on which \(\Phi\) acts trivially.
In the marked coordinates,
\(\Phi^f=\operatorname{Int}(n_0^{-1})\gamma\), where \(\gamma(n_0)=n_0\).
Since \(n_0^2=(2\rho^\vee)(-1)\in Z(\mathbf G)\) has order dividing \(2\)
and \(|Z(\mathbf G)|\) divides \(3\), \(n_0^2=1\).
Consequently, \(\Phi^{2f}=1\), with outer image of order \(2f\).
The representation of \(M_\theta\) with character
\((\lambda|_{M_\theta})\eta\) extends to \(M_\theta\langle\Phi\rangle\)
with \(\Phi\) acting as \(1\).
Since \(\lambda,\eta\) are rational, so is the extension
\(\eta_0\) on \(M_\theta\langle\Phi\rangle\).
By \citeby[Problem~5.2]{IsaacsCT}, \(\operatorname{Ind}_{M_\theta\langle\Phi\rangle}^{M\langle\Phi\rangle}\eta_0\)
extends \(\psi\) and is rational.
Thus, \(H=E\) and \(\mu=\mu'=1\) for \(\widehat\chi,\widehat\psi\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{exc:six-negative-centreless}]
Take \(\Omega\) from Theorem~\ref{exc:six-longest-descent}.
If \(s=1\), by \citeby[Theorem~D]{RSST}, we obtain the comparison on \(M\)
with \(\theta=1\). If \(R=\varnothing\), we apply
Proposition~\ref{exc:six-negative-free-fields}.
For \(R=\prod_i A_{n_i}\ne\varnothing\), Proposition~\ref{exc:six-negative-hooks} gives equal twists on \(H_{2'}\), and on \(H_2\) when \(\gamma\) fixes the simple roots of each stable factor. Otherwise, the affine nodes have \(J=C\) or \(C\sqcup\{0\}\); Lemma~\ref{exc:six-negative-chain-levi} and Proposition~\ref{exc:six-negative-chain-line} give equality on \(H_2\), with \(\widehat\lambda|_{L_{H_2}}\). Lemma~\ref{exc:six-negative-specht} then gives \(\succeq_c\), also for the eligible \(5'\)-degree pairs at \(\ell=5\).
If \(R=D_4\) or \(D_5\), apply Proposition~\ref{exc:six-negative-d-compare}.
Since \(R\) is simply laced with \(\operatorname{rk}R\le6\), its only possible
exceptional component is \(E_6\).
If \(R=E_6\), \(s\in Z(\mathbf G^*)=1\).
Thus, for all pairs under \(\Omega\), \(\mu=\mu'\) on \(H\).
The Sylow correction of Proposition~\ref{exc:six-negative-free-fields}
gives \(\succeq_c\).
By Lemma~\ref{exc:six-longest-mark}, \(N_X(P)\le M\).
If \(\ell\ge7\), then \(N_X(P)=M\) by the proof of
Corollary~\ref{exc:six-longest-simple}.
\end{proof}
\subsection{Cubic actions in \texorpdfstring{\(E_6\)}{E6}}\label{exc:e6-central-marked}

\hypertarget{work-E6T48}{}
\begin{proposition}\label{exc:e6-free-central}
Let \(X={}^{2}E_{6,\mathrm{sc}}(q)\) with \(q=r^f\) and \(3\mid q+1\).
Let \(\ell\ge7\) be prime with \(\ell\mid q+1\).
Thus, we choose \(\mathbf T\) from {\rm Lemma~\ref{exc:six-longest-mark}}
and put \(T=\mathbf T^F\).
Since \(w_0=-\gamma\), the torus action is \(-q\) on \(X^*(\mathbf T)\).
By the proof of {\rm Corollary~\ref{exc:six-longest-simple}},
\(P=O_\ell(T)\in\Syl_\ell(X)\) and \(M=N_X(P)=N_X(\mathbf T)\).
\(M/T=W(E_6)=W\), and \(\Gamma=\Aut(X)_P\)
acts on \(\mathbf T=C_{\mathbf G}(P)^\circ\).
Given \(\theta\in\Irr(T)\) with \(W_\theta=1\), the pair
\(\chi=\varepsilon R_{\mathbf T}^{\mathbf G}(\theta),\
 \psi=\operatorname{Ind}_T^M\theta\)
satisfies \(\succeq_c\), with \(\varepsilon\) giving \(\chi(1)>0\).
\end{proposition}
\begin{proof}
By \citeby[Theorem~6.8]{ExcDLTrace} and Clifford theory
\citebyparen{Clifford1937}, \(\chi,\psi\) are irreducible.
\(\chi(1)=|X:T|_{r'}\) and \(\psi(1)=|W|\) are prime to \(\ell\).
For \((\alpha,\sigma)\in\Gamma\times\mathcal H_\ell\),
the pair for \(\theta^{\alpha\sigma}\) is \((\chi^{\alpha\sigma},\psi^{\alpha\sigma})\).
Thus, \(J=\Gamma_\chi=\Gamma_\psi\).
With \(A=X\rtimes J\), put \(C=M\rtimes J\) and \(B=C_\theta\).
Since \(\theta^M=W\theta\), the projection \(B\to J\) is onto
and \(B\cap M=T\). Hence, \(A=XB\) and \(C=MB\).
If \(c=(x,j)\in C_A(X)\), \(j=\operatorname{Int}(x^{-1})\).
Since \(j(P)=P\), \(x\in M\) and \(c\) acts as \(1\) on \(T\).
Thus, \(C_A(X)\le B\).

Take the cyclic product \(\mathbf G^f\) with shift \(u\) and
Frobenius \(\widehat F\) as in Proposition~\ref{exc:six-negative-free-fields}.
Thus, \(\mathbf Q=\prod_i F_r^i(\mathbf T)\).
Given \(b\in B\), a lift in \(\widetilde X\langle F_r\rangle\)
acts on \(\mathbf G^f\) by \(\operatorname{Int}(\tilde x)u^i\)
with \(\tilde x\in(\widetilde{\mathbf G}^f)^{\widehat F}\).
Since \(Z(\widetilde X)\) has trivial conjugation,
the action of \(b\) is well defined.
Let \(H\le\langle u\rangle\) be the image of \(B\), and put \(h=|H|\).
Since \(W_\theta=1\), \(B\to H\) has kernel acting by conjugation
through \(\mathbf Q\). Thus, if \(h\) is odd, a lift \(a\in B\)
of a generator of \(H\) has \(a^h\) acting by toral conjugation.

Suppose that \(2\mid |H|\). Then, \(\gamma(Ws)=Ws\), for \(s\)
dual to \(\theta\). Since \(W_s=1\), the lifts \(\tilde s z\) for \(z\in C_3\)
give three distinct orbits \(W(\tilde s z)\).
By \citeby[proof of Proposition~10.6, Case~2]{FeitMS}, the orbit \(W\tilde s\) is uniquely \(\gamma\)-fixed, with a \(\gamma\)-fixed alcove representative.
Hence, we choose \(\theta^\gamma=\theta\) since \(M/T=W\).
Thus, \(u^f=\gamma\) lies in the algebraic image of \(B\).
The element \(a^{h/2}\) acts as \(u^f\) times a toral conjugation.
Since \(g\in\mathbf G^\gamma\), the Borel \(\mathbf B_0={}^g\mathbf B\)
through \(\mathbf T\) is \(\gamma\)-stable.
Consequently, by Proposition~\ref{exc:six-negative-free-fields},
propagation of \(\mathbf B_0\) in each cycle gives the radical \(U\)
with \(b(U)=U\) for \(b\in B\), for either parity of \(h\).

With \(D_B=A\times_J B\), we set \(D_C=A\times_J C\).
For \((a,b)\in D_B\), the action on \(Y_U\) is the algebraic action
of \(b\) followed by left multiplication by \(ab^{-1}\in X\),
as in \citeby[proofs of Proposition~4.17, Step~4, and Lemma~4.19]{FeitMS}.
Thus, \(C_0=\{(c,c):c\in C_A(X)\}\) acts trivially on \(Y_U\):
the algebraic action of \(c=(x,\operatorname{Int}(x^{-1}))\) is \(1\).
Take the \(\theta^\vee\)-isotypic summand of \(R\Gamma_c(Y_U)\)
for the right action of \(T\).
Since \(B\) fixes \(\theta\), the projector is \(D_B\)-invariant.
By \citeby[proof of Lemma~4.19, Step~3]{FeitMS}, the virtual character
\(\Xi_B\) of this summand restricts to \(\pm\chi\boxtimes\theta^\vee\)
on \(X\times T\).
Since \(D_C=(X\times M)D_B\), we obtain by \citeby[Problem~5.6]{IsaacsCT}
\(\Xi|_{X\times M}=\pm\chi\boxtimes\psi^\vee\)
for \(\Xi=\operatorname{Ind}_{D_B}^{D_C}\Xi_B\).
\(C_0\lhd D_C\), since \(a c^{-1}\in X\) for
\((a,c)\in D_C\) and \(C_A(X)\) centralizes \(X\).
Thus, \(\Xi\) is inflated from \(D_C/C_0\).

Let \((y,\sigma)\) fix \((\chi,\psi)\), and choose \(m\in M\)
with \(z=\operatorname{Int}(m)y\) satisfying \(\theta^{z\sigma}=\theta\).
Since \(\theta\) and \(\theta^\sigma\) have stabilizer \(B\) in \(C\),
\(z\) normalizes \(B\) and acts on \(D_B,D_C\).
The radicals \(U,U^z\) are \(B\)-stable. Since \(C_{\mathbf G^*}(s)=\mathbf T^*\), \citeby[Remark~6.7]{BDR} gives the centralizer inclusions for \(U,U^z\). \(\theta^{z\sigma}=\theta\) fixes the right projector \(e_{\theta^\vee}\) and the series idempotent \(e_s\). Thus, \(\Xi_B^{z\sigma}=\Xi_B\) by Lemma~\ref{exc:six-equivariant-radicals}.
Conjugation by \((c_m,c_m)\in D_C\) gives the correction, where
\(c_m=(1,\operatorname{Int}(m))\in C\).
Consequently, \(\Xi^{y\sigma}=\Xi\).
By Proposition~\ref{exc:bridge}, \(\chi\boxtimes\psi^\vee\)
has an invariant extension \(V\) with \(C_0\le\ker V\).
By Corollary~\ref{exc:projective}, we obtain \(\succeq_c\).
\end{proof}

\hypertarget{work-E6T49}{}
\begin{proposition}\label{exc:e6-central-pullback}
Suppose that \(C_{\mathbf G^*}(s)\) is connected and its root system
\(R\) is one chain of type \(A\). If \(2\mid |H|\) for the field image \(H\),
suppose that there is a parabolic \(\mathbf P\le\mathbf G\)
with Levi \(\mathbf K\) and \(\gamma(\mathbf P)=\mathbf P\)
in the marking with
\(\theta^\gamma=\theta.\)
Then, each matched pair \((\chi,\psi)\) of \(\ell'\)-degree
satisfies \(\succeq_c\) on \(X\).
The parabolic \(\mathbf P\) exists if \(\gamma\) exchanges the ends of \(R\) or \(R=A_1\).
\end{proposition}
\begin{proof}
Since \(R\) is a chain, an end \(j\in\{0,1,6\}\) lies outside \(J_R\).
By Lemma~\ref{exc:six-negative-d-wall}, choose a rotation \(\omega\)
with \(\omega(j)=0\).
Thus, \(J_R\) maps into \(\{1,\ldots,6\}\) under its Weyl part.
Let \(\mathbf K\) be the Levi through \(\mathbf T\), with \(K=\mathbf K^F\).
Connectedness gives \(W_\theta=W(R)\).
Each reflection of \(W(R)\) fixes the lifts of \(s\),
since each \(\alpha\in R\) satisfies \(\alpha(\tilde s z)=1\) for \(z\in C_3\).
Thus, the lifts \(\tilde s z\) of \(s\) have distinct Weyl orbits.
By \citeby[Proposition~11.4.12]{ExcDM}, \(s\in Z(\mathbf K^*)\)
gives a linear character \(\lambda\) of \(K\) with \(\lambda|_T=\theta\).
As in Proposition~\ref{exc:e6-free-central}, set
\(J=\Gamma_\chi=\Gamma_\psi\), \(A=X\rtimes J\), \(C=M\rtimes J\)
and \(B=C_\theta\).
Then, \(B\cap M=N_K(\mathbf T)=M_\theta\).
Since \(B\) normalizes \(\mathbf K\) and fixes \(\theta\), torus duality
gives that \(B\) fixes \(\lambda\).
Thus, \(L=KB\) has \(L/K\cong J\), with \(C_A(X)\le B\).

With \(D=L/\ker\lambda\), we write \(\kappa\colon L\to D\).
Since \(\lambda\) is \(L\)-invariant, the kernel \(Z_\lambda=K/\ker\lambda\)
of \(D\to J\) is central, with character \(\bar\lambda\) from \(\lambda\).
If \(Y\in\{A,C,L,B\}\), set \(\widehat Y=Y\times_J D\).
Thus, on \(\widehat L\) put
\(\Lambda(l,d)=\bar\lambda(\kappa(l)d^{-1})\).
Since \(\kappa(l)d^{-1}\in Z_\lambda\le Z(D)\), \(\Lambda\) is linear.
\(\Lambda(k,1)=\lambda(k)\) and \(\Lambda(1,z)=\bar\lambda(z)^{-1}\)
for \(k\in K\) and \(z\in Z_\lambda\).
For \((y,\sigma)\) fixing \((\chi,\psi)\), choose \(m\in M\) so that
\(y_0=\operatorname{Int}(m)y\) has \(\theta^{y_0\sigma}=\theta\)
and \(y_0(R^+)=R^+\).
Then, \(y_0\) normalizes \(B,K,L\), and \(\lambda^{y_0\sigma}=\lambda\).
Thus, \(y_0\) acts on \(D\) via \(\ker\lambda\) and
\(\Lambda^{y_0\sigma}=\Lambda\).

The Weyl coordinate of \(B\) acts through \(W(R)\rtimes D_R\),
where \(D_R\) stabilizes \(R^+\) in \(N_W(R)\).
Since \(\Phi\) fixes \(W\) and \(\Phi^{2f}\) is toral,
the coordinate \(B\to W\) is a homomorphism.
By Lemma~\ref{exc:six-negative-specht}, \(\eta\) has a rational
Specht extension to \(W(R)\rtimes(D_R)_\eta\).
Thus, the character \(\Lambda|_{\widehat B}\widehat\eta\) on \(\widehat B\)
induces \(\widehat\psi\) on \(\widehat C\).
Indeed, its restriction to \(M\) is the Clifford character from
\(M_\theta\), since \(\lambda|_{M_\theta}=\Lambda(\theta)\)
in the notation of Proposition~\ref{exc:six-longest-extension}.
\(y_0\) acts through the based stabilizer of \(\eta\),
so \(\widehat\psi^{y_0\sigma}=\widehat\psi\).

Globally, \(\chi=\varepsilon R_{\mathbf K}^{\mathbf G}(\lambda\tau_K)\)
by \citeby[(10.5)]{FeitMS}, where \(\tau_K\) is the pullback of
\(\tau\in\mathcal E((\mathbf K_{\rm ad})^F,1)\).
Since \(\chi(1)=|X:K|_{r'}\tau(1)\), \(\ell\nmid\tau(1)\).
\(d'=\operatorname{ord}_\ell(-q)=1\), so
\citebyresult[proof of Proposition~8.5]{RSST} gives \(\widehat\tau\)
on \(A_0\langle F_r\rangle_\tau\) with values in \(\Q_\ell\),
where \(A_0=(\mathbf K_{\rm ad})^F\).
Let \(j\colon L\to A_0\langle F_r\rangle_\tau\) be the action
of \(L\) on \(A_0\) as in Lemma~\ref{exc:six-negative-chain-levi}.
Then, \(\widehat\beta=\Lambda(\widehat\tau\circ j)\) extends
\(\beta=\lambda\tau_K\) to \(\widehat L\), with \(j\) composed with projection to \(L\).
Since \(y_0\) acts in the adjoint inertia and \(\sigma\) fixes the values of
\(\widehat\tau\), \(\widehat\beta^{y_0\sigma}=\widehat\beta\).

In \(\mathbf G^f\), the kernel of \(L\to H\) acts by conjugation in
\(\prod_i F_r^i(\mathbf K)\), including the diagonals from \(\mathbf T\).
Thus, when \(|H|\) is odd, a generator lift \(a\in L\)
returns with \(a^{|H|}\) fixing each \(\mathbf P\) with Levi \(\mathbf K\).
If \(2\mid |H|\), the distinct lift orbits give \(\theta^\gamma=\theta\)
by Proposition~\ref{exc:e6-free-central}.
Given a cycle at \(i\), the parabolics are
\(a^j(F_r^i(\mathbf P))\) for \(0\le j<|H|/2\).
Thus, \(U\) is their product radical and satisfies \(l(U)=U\) for \(l\in L\).

Let \(\widehat\Delta=\widehat A\times_D\widehat L\).
Then, \(\widehat\Delta\) acts on \(Y_U\) through \(A\times_J L\)
by \citeby[proofs of Proposition~4.17, Step~4, and Lemma~4.19]{FeitMS}.
We tensor \(R\Gamma_c(Y_U)\) over \(K\) with \(\widehat\beta\),
with alternating character \(Y_U^\beta\) on \(\widehat A\).
Since \(C_{\mathbf G^*}(s)=\mathbf K^*\),
\citeby[Corollary~6.5 and Remark~6.7]{BDR} and the first projection \(p_0\)
give \(Y_U^\beta|_X=\pm\chi\).
\(L\) stabilizes \(U,U^{y_0}\) and
\(\dim Y_U=\dim Y_{U^{y_0}}\).
Since \(\widehat\beta^{y_0\sigma}=\widehat\beta\), the action of \(y_0\sigma\) fixes \(e_s\). By Lemma~\ref{exc:six-equivariant-radicals}, the trace on \(e_s\) is invariant. Thus, over \(K\), the tensor character satisfies \((Y_U^\beta)^{y_0\sigma}=Y_U^\beta\).
By Proposition~\ref{exc:bridge}, with \(\widehat A\cong\widehat A\times_D D\)
and second base group \(1\), we obtain an invariant extension \(\widehat\chi\).
For \((c,d)\in C_A(X)\times_J D\), the action of \(c\in B\)
is \(1\) on \(Y_U\), on \(A_0\) and on \(W(R)\).
Thus, \((c,d)\) acts by \(\Lambda(c,d)\) on \(\widehat\beta\)
and on \(\widehat\psi\), since \(C_A(X)\) centralizes \(M\).
By Proposition~\ref{exc:bridge}, \(\widehat\chi\) has the same scalar \(\Lambda(c,d)\).

Apply Lemma~\ref{red:common-central-section} to \(E=\widehat A\), \(E_0=\widehat C\), \(Z=Z_\lambda\) and \(\omega=\bar\lambda^{-1}\). A section \(t:J\to D\), \(t(1)=1\), gives the common factor
\(\alpha(j,k)=\bar\lambda(t(j)t(k)t(jk)^{-1})^{-1}\).
The invariant extensions have equal descended functions for \((y_0,\sigma)\). Restoring the inner correction \(c_m=(1,\operatorname{Int}(m))\) uses the same factor on both models, so their functions still agree by \cite[Lemma~1.7]{NSV}. This proves \(\succeq_c\).
If \(\gamma\) exchanges the ends of \(R\), then \(0\notin J_R\)
by Lemma~\ref{exc:six-negative-chain-levi}. Thus, \(\mathbf P_{J_R}\)
is \(\gamma\)-stable.
If \(R=A_1\), its positive root \(\alpha\) is fixed by \(\gamma\).
By \citeby[proof of Proposition~10.6]{FeitMS}, \(\alpha\) is long
in \(F_4\). Hence, choose \(w\in W(E_6)^\gamma\) with \(w\alpha=\alpha_i\)
for a fixed simple root \(\alpha_i\).
Since \(n_w^\gamma=n_w\), the transported parabolic
\(\mathbf P={}^{gn_w^{-1}}\mathbf P_i\) is \(\gamma\)-stable
and has Levi \(\mathbf K\).
\end{proof}

With \(S=X/Z(X)\), we put \(D=\mathbf G_{\rm ad}^F\) and \(M_S=M/Z(X)\) and \(M_D=N_D(\mathbf T_{\rm ad})\).
Let \(T_D=\mathbf T_{\rm ad}^F\).
By \citeby[(10.18)]{FeitMS}, we deduce that \(D=ST_D\), so \(M_D/M_S\cong D/S\cong C_3\).
Since \(q=r^f\equiv-1\bmod3\), \(r\equiv-1\bmod3\) and \(f\) is odd.
With \(\phi=F_r\), we choose \(\Phi\) from
Proposition~\ref{exc:six-negative-one-product}. Since \(n_0^2=1\),
\(\Phi^{2f}=1\) as in Proposition~\ref{exc:six-negative-d-compare}.
\(\gamma\Phi=\Phi\gamma\), because the Lang element \(g\)
is \(\gamma\)-fixed. Thus, \(E_o=\langle\Phi^2\rangle\) has order \(f\)
and \(E=E_o\times\langle\gamma\rangle\cong C_{2f}\)
is a complement to \(D\) in \(\Aut(S)\).
In particular, \(E\) normalizes \(M_D,M_S\).
If \(\bar P=PZ(X)/Z(X)\), \(N_D(\bar P)=M_D\),
since \(C_{\mathbf G_{\rm ad}}(\bar P)^\circ=\mathbf T_{\rm ad}\).

\hypertarget{work-E6T50}{}
\begin{proposition}\label{exc:e6-three-arms}
Let \(s\) be the marked node \(4\) element with root system \(A_2^3\)
and component group \(C_3\). Then, the series on \(X\) factors through \(S\).
The correspondence indexed by \(\boldsymbol\lambda=(\lambda_1,\lambda_2,\lambda_3)\)
modulo rotation satisfies \(\succeq_c\) on the \(\ell'\)-degrees.
\end{proposition}
\begin{proof}
Take \(\tilde s=\omega_4^\vee(\zeta_3)\) from \citeby[(10.23)]{FeitMS}.
Since each lift \(\tilde s z\), \(z\in C_3\), satisfies \((\tilde s z)^3=1\),
it is rational for \(-q\).
Thus, \(\mathcal E(X,s)\) factors through \(S\), by
\citeby[proof of Proposition~10.9, Step~1]{FeitMS}.
The dual centralizer of \(\tilde s\) has three unitary \(A_2\)
factors by \citeby[(10.29)]{FeitMS}.
Given \(\lambda_i\vdash3\), write \(\rho_{\boldsymbol\lambda}\)
for the character of \(D\) in the series of \(\tilde s\).
Then, the twists \(\rho_{\boldsymbol\lambda}\nu\) for \(\nu\in\Irr(D/S)\)
rotate \(\boldsymbol\lambda\) by \citeby[proof of Proposition~10.9, Steps~2--3]{FeitMS}.

Let \(\vartheta\in\Irr(T_D)\) be dual to \(\tilde s\), with stabilizer
\(W_0=W(A_2)^3\) in \(W\).
By Proposition~\ref{exc:six-longest-extension}, the extension
\(\widehat\vartheta\) to \((M_D)_\vartheta\) is \(1\) on the Tits lifts of \(W_0\).
The matched Weyl character is \(\eta_{\boldsymbol\lambda}=\boxtimes_i\eta_{\lambda_i}\).
Then, \(\pi_{\boldsymbol\lambda}=\operatorname{Ind}_{(M_D)_\vartheta}^{M_D}
(\widehat\vartheta\eta_{\boldsymbol\lambda})\).
By Corollary~\ref{exc:six-longest-regular}, the twists by \(\Irr(D/S)\)
rotate the labels of \(\pi_{\boldsymbol\lambda}\) as for \(\rho_{\boldsymbol\lambda}\).
By \citeby[Proposition~10.9, Step~3]{FeitMS}, \(\rho_{\boldsymbol\lambda}|_S\) is irreducible for nonconstant \(\boldsymbol\lambda\).
If \(\boldsymbol\lambda\) is constant, its constituents form a \(D/S\)-orbit of size \(3\).
Thus, Theorem~\ref{exc:six-longest-descent} gives that pattern for \(\pi_{\boldsymbol\lambda}|_{M_S}\).
\(\pi_{\boldsymbol\lambda}(1)=[W:W_0]\eta_{\boldsymbol\lambda}(1)\)
and each \(\eta_{\lambda_i}(1)\) is \(1\) or \(2\).
Thus, we have \(\ell\nmid\pi_{\boldsymbol\lambda}(1)\) for \(\ell\ge7\).
If \(\ell=5\), \(5\mid[W:W_0\rtimes C_3]\).

With \(k=\Q(\zeta_3)\), let \(c\) denote complex conjugation.
Then, \(\gamma,c\) act by \((2\,3)\) on \(\boldsymbol\lambda\),
by \citeby[proof of Proposition~10.9, Steps~4 and~7]{FeitMS}.
\(E_o\) and \(\operatorname{Gal}(\Q^{\rm ab}/k)\)
fix the ordered global labels \(\boldsymbol\lambda\).
Locally, \(n_0\) takes \(\vartheta\) to \(\vartheta^{-1}\) and
induces \(\gamma\) on \(W_0\), since \(w_0=-\gamma\).
Thus, \(\gamma,c\) both act on the labels of \(\pi_{\boldsymbol\lambda}\)
by \((2\,3)\), and \(E_o\) fixes them.
If \(\boldsymbol\lambda\) is constant, \(D/S\)
acts regularly on the constituents of \(\rho_{\boldsymbol\lambda}|_S,\pi_{\boldsymbol\lambda}|_{M_S}\).
The relation \(\gamma d\gamma^{-1}=d^{-1}\) on \(D/S\)
gives a unique \(\gamma\)-fixed constituent \(\chi_0,\psi_0\), respectively.
Match \(\chi_0,\psi_0\) and their translates by \(D/S\).
By \citeby[Proposition~10.9, Step~4]{FeitMS}, \(\chi_0\) and its translates are rational, and \(\Phi^2\) fixes \(\chi_0\).
On the local triple, \(\Gal(\Q^{\rm ab}/k)\) acts in the centralizer of \(\mathfrak S_3\), which is \(1\).
Complex conjugation centralizes the \(3\)-cycle. Hence, its permutation order divides \(\gcd(2,3)=1\).
Thus, \(\psi_0\) and its translates are rational.
\(\Phi^2\) fixes \(\psi_0\) by uniqueness and \(\Phi^2\gamma=\gamma\Phi^2\).

If some \(\lambda_i\) repeat, choose the rotation with \(\lambda_2=\lambda_3\).
Thus, \(\rho_{\boldsymbol\lambda},\pi_{\boldsymbol\lambda}\)
are rational and fixed by \(\gamma\).
By Theorem~\ref{exc:six-negative-three}, take the torus of
\(\mathbf G_{\rm ad}\) marked by \(c_1c_2c_3w_0\), where \(c_i\) is Coxeter
on factor \(i\) and \(\gamma(c_2)=c_3\).
Extend its cubic weight \(\vartheta_c\) by \(\widehat\vartheta_c(\gamma)=1\).
Since \(\widehat\vartheta_c^{n_0}=\widehat\vartheta_c^c\),
Theorem~\ref{exc:six-negative-three} and \citeby[Proposition~3.2]{ExcDMComponents}
give \(Y^c=Y\)
for the disconnected induction \(Y\) to \(D\langle\gamma\rangle\).
\(Y\) has values in \(k\), since \(\widehat\vartheta_c\) does.
\(\langle Y|_D,\rho_{\boldsymbol\lambda}\rangle_D
=\pm\prod_i\eta_{\lambda_i}(c_i)=\pm1\), by
\citeby[Theorem~2.1(1)]{SpinSFTV} and \citeby[\S13.8]{ExcCarter}.
Thus, by Lemma~\ref{red:cyclic-coprime-extension}, \(\rho_{\boldsymbol\lambda}\)
has a rational extension to \(D\langle\gamma\rangle\).
Locally, extend \(\widehat\vartheta\) by \(1\) on \(\gamma\) and take
the rational extension \(\widehat\eta\) of \(\eta_{\boldsymbol\lambda}\)
from Lemma~\ref{exc:six-negative-specht}.
Since \(n_0^\gamma=n_0\), its action on \(W_0\rtimes\langle\gamma\rangle\)
is conjugation by \(\gamma\).
Thus, \((\widehat\vartheta\widehat\eta)^c
=(\widehat\vartheta\widehat\eta)^{n_0}\), so \(\widehat\pi_{\boldsymbol\lambda}\)
on \(M_D\langle\gamma\rangle\) is rational.
For constant \(\boldsymbol\lambda\), we restrict to \(S\langle\gamma\rangle,M_S\langle\gamma\rangle\).
Since \(\chi_0,\psi_0\) have multiplicity \(1\) on \(S,M_S\),
Lemma~\ref{red:cyclic-coprime-extension} gives rational graph extensions
of \(\chi_0,\psi_0\).

For repeated nonconstant \(\boldsymbol\lambda\), the selected pair
\((\rho_{\boldsymbol\lambda},\pi_{\boldsymbol\lambda})\) is \(E\)-invariant.
For constant \(\boldsymbol\lambda\), the selected pair \((\chi_0,\psi_0)\)
is \(E\)-invariant on \(S,M_S\).
Thus, \citeby[Lemma~3.1]{FeitMS} gives rational extensions over \(E_o\).
By \citeby[Lemma~7.1]{RSST}, the extensions on \(E_o\) and \(\langle\gamma\rangle\)
determine rational extensions over \(E\) in the respective groups.
If the \(\lambda_i\) are distinct, then \(\gamma,c\)
exchange the two cyclic triples of \(\boldsymbol\lambda\).
The parents \(\rho_{\boldsymbol\lambda},\pi_{\boldsymbol\lambda}\) have field \(k\),
and \(\rho_{\boldsymbol\lambda}^\gamma=\overline{\rho_{\boldsymbol\lambda}}\)
by \citeby[proof of Proposition~10.10, Step~7]{FeitMS}.
The transporter \(n_0\) gives the corresponding identity for
\(\pi_{\boldsymbol\lambda}\).
Since \(\Phi^2\) fixes \(\boldsymbol\lambda\), the parents are \(E_o\)-invariant.
\(\gamma\) acts trivially on \(E_o\).
By \citeby[Lemma~3.1]{FeitMS}, we obtain \(k\)-valued extensions
\(\widehat\rho,\widehat\pi\) with
\(\widehat\rho^\gamma=\overline{\widehat\rho}\) and
\(\widehat\pi^\gamma=\overline{\widehat\pi}\).
Consequently, a mixed stabilizer acts on \(\widehat\rho,\widehat\pi\)
either through \(\operatorname{Gal}(\Q^{\rm ab}/k)\) and \(E_o\)
or through their product with \((\gamma,c)\).
Thus, \(\widehat\rho,\widehat\pi\) are fixed.

For nonconstant \(\boldsymbol\lambda\), the parents on \(D,M_D\)
extend the constituents on \(S,M_S\).
For constant \(\boldsymbol\lambda\), the inertias at \(\chi_0,\psi_0\)
are \(S\rtimes E,M_S\rtimes E\).
Thus, representatives \(d\in M_D\) of \(D/S\) give the other pairs.
Finally, for \(J=\Gamma_\chi=\Gamma_\psi\) define
\(\rho_J(x,j)=\operatorname{Int}(xZ(X))\bar j\)
on \(X\rtimes J,M\rtimes J\).
Since \(\rho_J\) maps the common centralizer to \(1\),
both pullbacks have scalar \(1\) there and \(\mu=\mu'=1\).
Thus, \((\chi,\psi)\) satisfies \(\succeq_c\).
\end{proof}

\hypertarget{work-E6T51}{}
\begin{proposition}\label{exc:e6-marked-triality}
Let \(s\) be the marked element with \(R=D_4\),
central torus of rank \(2\) and component group \(C_3\) acting by triality.
Then, \((\chi,\psi)\succeq_c\) for the matched \(\ell'\)-characters.
\end{proposition}
\begin{proof}
By \citeby[(10.23)]{FeitMS}, we obtain the lift \(\tilde s=(\omega_1^\vee+\omega_6^\vee)(\zeta_3)\).
Since each lift has cube \(1\), it is rational in the marking \(-q\)
and the series factors through \(S\).
Thus, the dual Levi \(\mathbf K^*\) has nodes \(2,3,4,5\).
Take the dual \(\mathbf K\le\mathbf G_{\rm ad}\),
and let \(\lambda\) be the central linear character of \(K=\mathbf K^F\)
dual to \(\tilde s\).
Since \(-1\in W(D_4)\), the adjoint factor \(A_0=(\mathbf K_{\rm ad})^F\)
is split. By \citeby[(10.5)]{FeitMS}, the parent on \(D\) is
\(\rho=\varepsilon R_{\mathbf K}^D(\lambda\tau_K)\),
where \(\tau_K\) is the pullback of \(\tau\in\mathcal E(A_0,1)\).

Given a generator \(\nu\in\Irr(D/S)\), the twist \(\rho\mapsto\rho\nu\)
acts on \(\tau\) by triality \(\delta\).
\(\gamma\delta\gamma=\delta^{-1}\) by
\citeby[proof of Proposition~10.9, Steps~2--4]{FeitMS}.
Thus, a \(\delta\)-orbit of size \(3\) has a unique \(\gamma\)-fixed \(\tau\).
By \citeby[(10.31) and Proposition~10.9, Steps~3--4]{FeitMS}, the triality \(3\)-orbits contain the degenerate labels of \(W(D_4)\).
The remaining labels are fixed by \(\gamma\).
Choose \(\tau^\gamma=\tau\) in each \(\delta\)-orbit.
By \citeby[Proposition~10.9, Step~3]{FeitMS}, \(\rho|_S\) is irreducible if \(|\tau^{\langle\delta\rangle}|=3\).
Otherwise, \(\rho|_S\) has three constituents of multiplicity \(1\).

By \citeby[Theorem~3]{SpinDuMa}, we choose a rational extension \(\widehat\tau\)
on \(A_0\langle\gamma\rangle\). Set \(\widehat\lambda(\gamma)=1\)
for the extension of \(\lambda\).
Thus, with \(j\colon K\langle\gamma\rangle\to A_0\langle\gamma\rangle\)
the adjoint action, set \(\widehat\beta=\widehat\lambda(\widehat\tau\circ j)\).
For the radical \(U\) of the standard \(\gamma\)-stable parabolic with
Levi \(\mathbf K\), tensor the alternating cohomology of \(Y_U\)
over \(K\) with \(\widehat\beta\), as in Lemma~\ref{exc:six-negative-chain-levi}.
Thus, its character \(Y\) on \(D\langle\gamma\rangle\) has \(Y|_D=\pm\rho\).

Since \(n_0^\gamma=n_0\), the extension \(\widehat\lambda\) satisfies \(\widehat\lambda^{n_0}=\widehat\lambda^c\). On \(A_0\), \(n_0\) and \(\gamma\)
have the same diagram class, since \(-1\in W(D_4)\).
Their ratio is \(\operatorname{Int}(a_0)\) with \(a_0\in\mathbf K_{\rm ad}\).
Since \(F\) fixes the automorphism and \(Z(\mathbf K_{\rm ad})=1\),
\(F(a_0)=a_0\) and \(a_0\in A_0\).
Thus, the action of \(n_0\) on \(A_0\langle\gamma\rangle\)
is conjugation by \(a_0\gamma\).
Consequently, \(\widehat\beta^{n_0}=\widehat\beta^c\).
Since \(U,U^{n_0}\) are \(\gamma\)-stable and
\(\dim Y_U=\dim Y_{U^{n_0}}\), Lemma~\ref{exc:six-equivariant-radicals}
compares their traces on \(e_{\tilde s}\), with
\(C_{(\mathbf G_{\rm ad})^*}(\tilde s)=\mathbf K^*\).
By the integral trace in \citeby[Proposition~3.3]{ExcDLTrace},
\(Y^c=Y\) and \(Y\) has values in \(k\).
Thus, \(\rho\) is rational since \(Y|_D=\pm\rho\).
By Lemma~\ref{red:cyclic-coprime-extension}, we choose \(\widehat\rho\) rational
on \(D\langle\gamma\rangle\).

Next, we let \(\eta\) correspond to \(\tau\) in the \(d=2\) bijection.
By \citeby[proof of Theorem~B]{RSST}, the actions of \(\gamma,E_o\)
and \(\Irr(D/S)\) agree on \(\tau,\eta\).
Thus, \(\eta^\gamma=\eta\), and we choose a rational extension
\(\widehat\eta\) to \(W(D_4)\rtimes\langle\gamma\rangle\cong W(B_4)\).
Extend the cubic weight \(\vartheta\) by \(1\) on the Tits lifts
and on \(\gamma\), with extension \(\widehat\vartheta\).
Since \(\widehat\vartheta^{n_0}=\widehat\vartheta^c\)
and \(\widehat\eta^{n_0}=\widehat\eta\), induction gives a rational
\(\widehat\pi\) on \(M_D\langle\gamma\rangle\), by Proposition~\ref{exc:e6-three-arms}.

If the restrictions to \(S,M_S\) split, choose the \(\gamma\)-fixed
constituents \(\chi_0,\psi_0\) as in Proposition~\ref{exc:e6-three-arms}.
Then, \(\chi_0,\psi_0\) are rational and have multiplicity \(1\) on \(S,M_S\).
Thus, Lemma~\ref{red:cyclic-coprime-extension} gives graph extensions
from \(\widehat\rho,\widehat\pi\) restricted to \(S\langle\gamma\rangle,M_S\langle\gamma\rangle\).
If the restrictions are irreducible, take \(\widehat\rho,\widehat\pi\).
By \citeby[proof of Proposition~10.9, Step~4]{FeitMS}, \(\Phi^2\) fixes \(\tau\)
and so \(\eta\). In a split triple, \(\Phi^2\) fixes \(\chi_0,\psi_0\)
by uniqueness and \(\Phi^2\gamma=\gamma\Phi^2\).
Thus, the pair \((\chi,\psi)\) in the selected position is \(E\)-invariant, and its rational extensions
on \(E_o\) and \(\langle\gamma\rangle\) determine rational extensions over \(E\)
by \citeby[Lemma~3.1]{FeitMS} and \citeby[Lemma~7.1]{RSST}.
Finally, match \(\chi_0,\psi_0\) and their \(D/S\)-translates for split triples.
The maps \(\rho_J\) of Proposition~\ref{exc:e6-three-arms}
then give scalar \(1\) on the common kernel and \(\mu=\mu'=1\).
\end{proof}


\subsectionanchor{exc:six-negative-triangle-section}

\begin{proposition}[The vertex of order six]
\label{exc:six-negative-hexagon}\leavevmode\hypertarget{work-E6T52}{}
Fix \(X,S,D,M,M_S,M_D,E\) from {\rm Section~\ref{exc:e6-central-marked}}.
Thus, \(3\mid q+1\), \(F|_{X^*(\mathbf T)}=-q\) and \(\ell\ge7\) divides \(q+1\).
Let \(t\) be a lift of \(s\in\mathbf G^*\) to \(\mathbf G^*_{\rm sc}\).
Suppose that \(q\) is odd and \(s\) has order \(6\), with \(R=A_1^4\)
and component group \(C_3\), as in {\rm \citeby[table in the proof of Proposition~10.9, Step~1]{FeitMS}}.
Then, \(\mathcal E(X,s)\) factors through \(S\) and the matched
pairs \((\chi,\psi)\) satisfy \(\succeq_c\) on the \(\ell'\)-degrees.
\end{proposition}
\begin{proof}
Take \(t=(\omega_2^\vee+\omega_3^\vee+\omega_5^\vee)(\zeta_6)\) from \citeby[(10.23)]{FeitMS}.
By \citeby[Proposition~10.9, Step~1]{FeitMS}, its rational image is \(s\).
Thus, \(\mathcal E(X,s)\) factors through \(S\).
The form in \citeby[(10.29)]{FeitMS} is \(A_1(q)^4T_2\) up to central isogeny.
Let \(\vartheta\) be the weight of \(T_D\) dual to \(t\).
Since \(t^\gamma=t\) and \(w_0=-\gamma\), \(\vartheta^\gamma=\vartheta\) and \(\vartheta^{n_0}=\vartheta^{-1}\).
By \citeby[proof of Proposition~10.9, Steps~3--4]{FeitMS}, \(C_3\) fixes the fourth \(A_1\) factor and rotates
\(\boldsymbol\lambda=(\lambda_1,\lambda_2,\lambda_3)\) on the others.
If \(\boldsymbol\lambda\) is nonconstant, we choose \(\lambda_2=\lambda_3\)
for the transposition \((2\,3)\) of \(\gamma\).
Thus, both parents \(\rho,\pi\) are \(\gamma\)-fixed.
By \citeby[proof of Proposition~10.9, Step~4]{FeitMS}, \(\rho\) has values in \(\Q(\zeta_3)\).
On both sides, \(n_0\) restores \(t^{-1}\) with permutation \((2\,3)\) on \(\boldsymbol\lambda\).
Thus, \(\bar\rho=\rho\) and \(\bar\pi=\pi\), giving rationality.
By \citeby[Lemma~3.1]{FeitMS}, if \(\rho|_S,\pi|_{M_S}\) are irreducible,
\(\rho,\pi\) are the unique real extensions.

Next, \(\widehat\vartheta\) denotes the extension with \(\widehat\vartheta(\gamma)=1\).
Take its disconnected torus induction \(Y_D\) on \(D\langle\gamma\rangle\)
and ordinary induction \(Y_M\) on \(M_D\langle\gamma\rangle\).
Since \(t\) has order \(6\), the coefficient action on \(\widehat\vartheta\)
is the identity or inversion on \(T_D\).
\(n_0^\gamma=n_0\), so \(\widehat\vartheta^c=\widehat\vartheta^{n_0}\)
for complex conjugation \(c\).
Thus, ordinary induction gives \(Y_M^c=Y_M\).
Theorem~\ref{exc:six-negative-three} and
\citeby[Proposition~3.2]{ExcDMComponents} give \(Y_D^c=Y_D\).
Since both have values in \(\Q(\zeta_6)\), \(Y_D,Y_M\) are rational.
By \citeby[Theorem~2.1(1)]{SpinSFTV}, \(|\langle Y_D|_D,\rho\rangle_D|\)
is the product of \(|\langle R_i,u_i\rangle|\) for \(1\le i\le4\),
with \(u_i\in\{1,\operatorname{St}\}\) and \(R_i\) nonsplit torus induction.
Thus, \(\langle Y_D|_D,\rho\rangle_D=\pm1\) by \citeby[\S13.8]{ExcCarter}.

For the local parent \(\pi\), we put \(\mathbf K=\langle\mathbf T_{\rm ad},U_\alpha:\alpha\in R\rangle\)
and take the covering isogeny \(i_R\colon\mathbf H_R\to\mathbf K_{\rm der}\).
Put \(U_R=i_R(N_{\mathbf H_R}(\mathbf T_R)^F)\) for the covering torus
\(\mathbf T_R\). By Lang's theorem on \(\mathbf T_R\),
\(U_R\) maps onto \(W(R)\) since \(F\) acts trivially on \(W(R)\).
\(U_R\cap T_D=i_R(\mathbf T_R^F)\).
The image of \(t\) on the dual covering torus is \(1\),
since all roots of \(R\) have value \(1\) at \(t\).
Thus, \(\vartheta|_{U_R\cap T_D}=1\) by torus duality.
Thus, \(\Lambda(\vartheta)(xu)=\vartheta(x)\) for \(x\in T_D,u\in U_R\),
by Proposition~\ref{exc:six-longest-extension}.
For \(b\) in the Weyl or diagram group, \(i_R\) maps to \(i_{b(R)}\).
\(\sigma\) acts by \(\vartheta\mapsto\vartheta^\sigma\).
Hence, \(\Lambda\) is equivariant also on \(tz\).
Then, \(\pi=\operatorname{Ind}_{T_DU_R}^{M_D}(\Lambda(\vartheta)\eta)\)
for \(\eta\in\Irr(W(R))\).
Since \(\eta(1)=1\), \citeby[Lemma~5.2]{IsaacsCT} gives
\(\langle Y_M|_{M_D},\pi\rangle_{M_D}=1\).
This construction of \(\Lambda(\vartheta)\) applies at any order of \(t\).

By Lemma~\ref{red:cyclic-coprime-extension}, \(\rho,\pi\) have rational graph
extensions from \(Y_D,Y_M\).
If the parents split on \(S,M_S\), their restrictions to
\(S\langle\gamma\rangle,M_S\langle\gamma\rangle\) have coefficient \(1\)
at the unique \(\gamma\)-fixed constituents \(\chi_0,\psi_0\).
By Lemma~\ref{red:cyclic-coprime-extension}, \(\chi_0,\psi_0\) have rational
graph extensions. The pair \((\chi_0,\psi_0)\) is \(\gamma c\)-fixed,
as in Theorem~\ref{exc:six-longest-descent}.
Since \(r\equiv-1\bmod6\), \(\Phi^2\) fixes \(\vartheta\) and \(\boldsymbol\lambda\).
\(\Phi^2\) fixes \(\chi_0,\psi_0\) since \(\Phi^2\gamma=\gamma\Phi^2\).
Thus, by Proposition~\ref{exc:e6-marked-triality}, the extension over
\(E=E_o\times\langle\gamma\rangle\) and its diagonal translates give
\((\chi,\psi)\succeq_c\) by \(\rho_J\).
When \(r=2\), semisimple \(s\) has odd order, which excludes \(6\).
\end{proof}

\begin{lemma}[Levi subgroups on the fixed triangle]
\label{exc:six-negative-triangle-levi}\leavevmode\hypertarget{work-E6T53}{}
Suppose that \(C=C_{\mathbf G^*}(s)\) is disconnected with \(C\le\mathbf L_0^*<\mathbf G^*\)
for a Levi \(\mathbf L_0^*\). Put \(A=Z(C)^\circ\).
Then, the minimal Levi \(\mathbf L^*=C_{\mathbf G^*}(A)\) has derived type \(A_2^2\)
for \(s\) in the interior of \(\mathcal T\).
On an open edge, \(\mathbf L^*\) has type \(A_5\) if \(c\)
cycles three wall roots, and \(A_2^2A_1\) if \(c\) fixes one wall root \(\alpha'\).
For the dual rational Levi \(\mathbf L\), we put \(M_L=N_{\mathbf L}(\mathbf T)^F\).
Then, induction gives a bijection from \(\Irr(M_L\mid\theta)\)
to \(\Irr(M\mid\theta)\).
\end{lemma}
\begin{proof}
By the affine stabilizer formula,\footnote{C. Bonnaf\'e, \emph{Comm. Algebra}
\textbf{33} (2005), 2315--2337, Proposition~3.14.}
\(W_s=W(R)\rtimes\langle c\rangle\), with Weyl part \(c\) of the rotation.
The coordinates \(a,b,d\) on the orbits \(\{0,1,6\},\{2,3,5\},\{4\}\)
satisfy \(3a+6b+3d=1\).
Thus, \(\dim\ker(c-1)=2\) on the ambient lattice over \(\Q\).
Since \(A=Z(C)^\circ\), \(X_*(A)_\Q=\ker(c-1)\cap R^\perp\).
Thus, \(\dim A\) is \(2\) in the interior of \(\mathcal T\) and \(1\) on an edge.
Hence, \(\mathbf L^*\) has semisimple rank \(4\) in the interior and \(5\) on an edge.
Since \(C\le\mathbf L^*\), \(W_s\le W(\mathbf L^*)\).

For \(n\le5\), an order-\(3\) signed permutation \(v\in W(D_n)\)
has at most one \(3\)-cycle and sign product \(1\) on each cycle.
Thus, \(\operatorname{rk}(v-1)\le2\), excluding a \(D_n\) factor
since \(\operatorname{rk}(c-1)=4\) and the complementary rank is \(\le1\).
In type \(A\), \(\operatorname{rk}(c-1)=4\) gives two \(3\)-cycles. Hence, the type is \(A_2^2\) at rank \(4\).
If \(c\) cycles three wall roots \(\alpha_1',\alpha_2',\alpha_3'\), \(s_{\alpha_i'}\) are disjoint transpositions in one factor \(\mathfrak S_n\).
Thus, \(n\ge6\) and \(\mathbf L^*\) has type \(A_5\).
If \(c\) fixes one wall root \(\alpha'\), then \(s_{\alpha'}\) transposes
two \(c\)-fixed letters. Together with the two \(3\)-cycles of \(c\),
this requires \(A_2^2A_1\) at rank \(5\).

Since \(W_\theta=W_s\le W(\mathbf L^*)\), \(I=M_\theta\le M_L\).
By \citeby[Theorem~6.11]{IsaacsCT}, \(\Irr(I\mid\theta)\) indexes both
\(\Irr(M_L\mid\theta)\) and \(\Irr(M\mid\theta)\) through induction.
Thus, induction \(M_L\to M\) is a bijection.
Put \(C_M=M\rtimes J\), where \(J\) is the ordinary stabilizer.
Let \(B\le C_M\) stabilize \(\mathbf L\) and \(W(\mathbf L)\theta\).
Since each \(j\in J\) fixes \(W\theta\), some \(m\in M\) corrects \(j\)
to an element fixing \(\theta\) and so the canonical \(\mathbf L\).
Thus, \(C_M=MB\). If \(m\in B\cap M\), then
\(\theta^m=\theta^{m_L}\) for some \(m_L\in M_L\).
Since \(mm_L^{-1}\in I\le M_L\), \(B\cap M=M_L\).
On a common central cover \(J'\to J\), we set \(\widehat B=B\times_J J'\)
and \(\widehat C_M=C_M\times_J J'\).
Then, \citeby[Problem~5.2]{IsaacsCT} gives
\((\operatorname{Ind}_{\widehat B}^{\widehat C_M}\widehat\psi_L)|_M
=\operatorname{Ind}_{M_L}^M\psi_L\)
for an extension \(\widehat\psi_L\) of \(\psi_L\).
For \(\nu\in\Irr(J')\) linear, induction takes
\(\widehat\psi_L\nu\) to \((\operatorname{Ind}\widehat\psi_L)\nu\).
Similarly, induction is equivariant under \(\sigma\in\mathcal H_\ell\).

Since \(C(s^u)=C(s)\) for \((u,|s|)=1\), a unit power fixes \(\mathbf L^*\) and \(I\).
Given a mixed stabilizer \((y,\sigma)\), we choose \(m\in M\) with
\(\theta^{z\sigma}=\theta\) for \(z=\operatorname{Int}(m)y\).
Then, \(z\) normalizes \(B\), and induction compares the \((z,\sigma)\)-twists
on an equivariant cover \(J'\).
\(C_{X\rtimes J}(X)\le B\) and centralizes the coset representatives
\(m\in M\), so \(\widehat\psi_L\) gives the same scalar on \(C_{X\rtimes J}(X)\).
Thus, for a common section \(J\to J'\), the correcting functions
\(\mu_{y,\sigma}\) agree by Proposition~\ref{exc:e6-central-pullback}.
\end{proof}

\begin{proposition}[The open faces]
\label{exc:six-negative-triangle-compare}\leavevmode\hypertarget{work-E6T54}{}
For \(s\) in an open face of \(\mathcal T\) of positive dimension,
\((\chi,\psi)\succeq_c\) for the matched pairs.
\end{proposition}
\begin{proof}
Since \(\gamma\) stabilizes each node orbit of \(c\), it fixes \(t\)
in \(\mathcal T\). The image \(s\) is rational in this marking since \(M/T=W\).
Thus, \(t^{q+1}\in C_3\), and \(\gamma\) inverts \(C_3\) while fixing \(t\).
Consequently, \(t^{q+1}=1\) and \(\mathcal E(X,s)\) factors through \(S\).
\(c\) conjugates \(t\) to its central translates \(tz\), \(z\in C_3\).
Thus, all parents on \(D\) belong to \(\mathcal E(D,t)\), and those
on \(M_D\) lie over the orbit of \(\vartheta\) dual to \(t\).

For \(R=\varnothing,A_1,A_1^3\), the labels \(\eta_i\) on each
\(A_1\) factor are \(1,\operatorname{St}\) under Jordan decomposition.
\(\Irr(D/S)\) rotates the three labels on \(A_1^3\)
and fixes the labels for \(R=\varnothing,A_1\).
Take \(\Lambda(\vartheta)\) on \(T_DU_R\) from Proposition~\ref{exc:six-negative-hexagon},
with \(U_R=1\) when \(R=\varnothing\).
Then, the action on local \(\eta_i\) is also by \(\Irr(D/S)\).
By Theorem~\ref{exc:six-longest-descent}, if the rotation fixes \(\rho,\pi\),
their restrictions each have \(3\) constituents of multiplicity \(1\).
Given an orbit of size \(3\), \(\rho|_S,\pi|_{M_S}\) are irreducible.
Since \(\eta_i\in\{1,\operatorname{St}\}\), a moving orbit has one
\(\gamma\)-fixed label. Thus, choose \(\rho,\pi\) at \(\gamma\)-fixed labels.
Since \(n_0(t^{-1})=t\) and \(n_0\) acts as \(\gamma\) on the factors,
\(\rho,\pi\) are real. If \(\rho|_S,\pi|_{M_S}\) are irreducible,
\(\rho,\pi\) are the unique real parents over \(D/S\cong C_3\)
by \citeby[Lemma~3.1]{FeitMS}.
If \(\rho|_S\) splits, the triple determines both \(\rho\) and \(\pi\) uniquely.
Complex conjugation \(\iota\) on the constituents lies in \(D/S\),
the centralizer of the \(3\)-cycle.
Since \(\iota^2=1\), the constituents are real.
Thus, the \(\gamma\)-fixed members are \(\chi_0,\psi_0\) of
Theorem~\ref{exc:six-longest-descent}.

Take \(\widehat\vartheta(\gamma)=1\) and form \(Y_D,Y_M\)
by Proposition~\ref{exc:six-negative-hexagon}.
Then, \(\langle Y_D|_D,\rho\rangle=\pm1\) and \(\langle Y_M|_{M_D},\pi\rangle=1\).
If \((\chi,\psi)^{y\sigma}=(\chi,\psi)\), then \(\rho^{y\sigma}=\rho\)
and \(\pi^{y\sigma}=\pi\) by uniqueness.
Write \(y=d\,e\) with \(d\in M_D\) and \(e\in E\).
The part \(d\) acts by inner conjugation on \(D\langle\gamma\rangle\)
and \(M_D\langle\gamma\rangle\), so only \(e,\sigma\) affect \(Y_D,Y_M\).
Their action on \(t\) gives \(t^u\) with \(u\) prime to \(|t|\).
Since \(\rho^{y\sigma}=\rho\), \(t^u\in Wt\).
\(C_{\mathbf G^*_{\rm sc}}(t)\) is connected, so \(W_t=W(R)\).
Thus, \(w(t^u)=t\) and \(wR^+=R^+\) have a unique solution \(w\),
by simple transitivity of \(W(R)\) on \(\{vR^+:v\in W(R)\}\).
Since \(\gamma\) fixes \(t,t^u,R^+\), \(\gamma(w)=w\).
Thus, the rational Tits lift \(n_w\) satisfies \(n_w^\gamma=n_w\)
and restores \(\widehat\vartheta\), including \(\widehat\vartheta(\gamma)=1\).
By \citeby[Proposition~3.2]{ExcDMComponents} and ordinary induction,
\(Y_D^{y\sigma}=Y_D\) and \(Y_M^{y\sigma}=Y_M\).

Therefore, Lemma~\ref{red:cyclic-coprime-extension} gives graph extensions
\(\widehat\rho_\gamma,\widehat\pi_\gamma\) fixed by \((y,\sigma)\).
If the restrictions split, \(e\sigma\) maps the \(\gamma\)-fixed
\(\chi_0,\psi_0\) to \(\gamma\)-fixed members, since
\(e\gamma=\gamma e\) and \(\sigma\gamma=\gamma\sigma\).
Thus, a return of \(\chi_0,\psi_0\) has \(d\in S\cap M_D=M_S\).
The coefficients at \(\chi_0,\psi_0\) in the restricted witnesses are \(1\).
By Lemma~\ref{red:cyclic-coprime-extension}, \(\chi_0,\psi_0\)
have \((y,\sigma)\)-fixed graph extensions.
For irreducible \(\rho|_S,\pi|_{M_S}\), we choose \(\widehat\rho_\gamma,\widehat\pi_\gamma\) as before.
Next, we put \(E_1=E_{(\chi,\psi)}\) and \(E_{1,o}=E_1\cap E_o\).
By \citeby[Lemma~3.1]{FeitMS}, the unique real extensions over \(E_{1,o}\)
are fixed by \((y,\sigma)\).
Since \(E_1=E_{1,o}\times\langle\gamma\rangle\), \citebyresult[Lemma~7.1]{RSST}
gives invariant extensions over \(E_1\).
Thus, \(\mu=\mu'=1\).
The diagonal translates and maps \(\rho_J\) of Proposition~\ref{exc:e6-three-arms}
give \((\chi,\psi)\succeq_c\).
\end{proof}

\subsectionanchor{exc:six-negative-special-walls-section}
\begin{proposition}[Orders two and four]
\label{exc:six-negative-special-walls}\leavevmode\hypertarget{work-E6T55}{}
With \(q\) odd and \(3\mid q+1\), we choose \(T\) as in {\rm Section~\ref{exc:e6-central-marked}}.
Then, for \(s\) of orders \(2,4\) fixed by \(\gamma\) in {\rm \citeby[(10.9)]{FeitMS}},
we have that the matched \(\ell'\)-pairs satisfy \(\succeq_c\) with the action of \(D/S\).
\(s\) of order \(4\) occurs on \(T\) if \(4\mid q+1\).
\end{proposition}
\begin{proof}
The lift \(\tilde s\) of order \(|s|\) is unique since \(|s|\) is a power of \(2\).
It is rational in the marking \(-q\) if \(|s|\mid q+1\).
Given \(z\in C_3\setminus\{1\}\), the order of \(\tilde sz\) is \(3|s|\).
Thus, the twists by \(\Irr(D/S)\) lie in distinct series \(\mathcal E(D,\tilde sz)\),
by \citeby[proof of Proposition~10.7, (10.21)]{FeitMS}.
Consequently, restriction to \(S\) from \(\mathcal E(D,\tilde s)\)
is irreducible and bijective. On \(M_D\) the order \(|s|\) also separates
the orbit of \(\vartheta\) from the orbits of \(\vartheta\iota\)
for \(1\ne\iota\in\Irr(M_D/M_S)\). Thus, compare \((\rho,\pi)\) on \(D,M_D\) over their field inertia.

If \(|s|=2\), by \citeby[proof of Proposition~10.7, Case~1]{FeitMS}, we obtain a rational extension \(\widehat\rho\) to \(D\langle\phi\rangle\).
Locally, let \(\lambda\) be the quadratic character of the \(D_5\) Levi \(K\).
The source on \((M_D)_\vartheta\) is \((\lambda|_{(M_D)_\vartheta})\eta\)
with \(\eta\in\Irr(W(D_5))\).
Since \(\Phi\) fixes \(\lambda,W(D_5)\) and \(\Phi^{2f}=1\),
by Proposition~\ref{exc:six-negative-d-compare}, we obtain the operator \(1\)
at \(\Phi\). After induction to \(M_D\langle\Phi\rangle\), we obtain a rational extension \(\widehat\pi\) of \(\pi\) with its action
of \(M_D/M_S\).

Suppose now that \(|s|=4\). Since \(q\equiv-1\bmod4\) and \(f\) is odd,
\(r\equiv-1\bmod4\). Put \(k=\Q(i)\) and take the spaces
\(V_\lambda,V_{\lambda^{-1}}\) of \citeby[proof of Proposition~10.7, Case~3]{FeitMS}.
On \(V_\lambda\oplus V_{\lambda^{-1}}\), we write \(P\) for the operation by \(\phi\),
\(K_0\) for coefficient conjugation over \(k\), and \(J_0=J_\lambda\oplus J_{\lambda^{-1}}\)
for the averaging operator in \citeby[proof of Proposition~10.7, Case~3, following (10.15)]{FeitMS}. Since \(J_0\) has rational
normalization and \(\phi\) fixes \(n_1n_6\) and \(U\cap nU^-n^{-1}\), \(P K_0=K_0P\), \(P J_0=J_0P\) and \(K_0J_0=J_0K_0\).
\(J_0^2=1\) by \citeby[proof of Proposition~10.7, Case~3, following (10.15)]{FeitMS}.
Thus, \(A=J_0P\) and \(B=J_0K_0\) act on \(V_\lambda\), with
\(AB=BA,\allowbreak\; A^2=P^2,\allowbreak\; A^{2f}=1\), and \(B^2=1\).
The operator \(A\) implements \(\phi\), and \(B\) is a semilinear
intertwiner for \(D\).

For the simple Hecke generators \(T_j\), the quadratic relation has \(Q_j\in\Q\) with \(Q_j>1\).
Since \(P^{-1}K_0\) fixes the double coset of \(T_j\), its action on \(T_j\)
is \(T_j\mapsto b_j T_j\).
From \(T_j^2=Q_j+(Q_j-1)T_j\), \(b_j=1\).
Thus, \(B=A(P^{-1}K_0)\) acts as \(A\) on the rational Hecke algebra \(\Q\langle T_j\rangle\).
By \citeby[proof of Proposition~10.7, Case~3]{FeitMS},
\(A\) fixes the \(B_2\) factor and exchanges the two \(A_1\) factors.
If the \(A_1\) labels coincide, choose \(e_{B_2}\) primitive over \(\Q\) for \(\rho\) as in
\citeby[proof of Proposition~10.7, Case~3]{FeitMS}. Thus, \(e=e_{B_2}\otimes e_{A_1}\otimes
e_{A_1}\) is fixed by \(A,B\).
Consequently, the module \(eV_\lambda\) with field operator \(A\)
has rational form \((eV_\lambda)^B\) and character \(\widehat\rho\).
If the \(A_1\) labels are unequal, \citeby[proof of Proposition~10.7, Case~3]{FeitMS}
gives the \(k\)-valued parents \(\rho,\rho^\phi\).
The operator \(P^{-1}K_0\) fixes their rational idempotents,
so \(B=A(P^{-1}K_0)\) exchanges the blocks and gives
\(\rho^\phi=\overline\rho\).
Since \(f\) is odd and \(\phi^2\) fixes each block, also
\(\rho^\gamma=\overline\rho\).
By \citeby[Lemma~3.1]{FeitMS}, the extension \(\widehat\rho\) on \(D\rtimes E_o\)
with \(\widehat\rho^\gamma=\overline{\widehat\rho}\) is unique and \(k\)-valued.

For the local quartic weight, \(W_\vartheta=W(A_3)\times W(A_1)^2\).
Since \(\alpha(\tilde s)=1\) for \(\alpha\in R\),
by Proposition~\ref{exc:six-negative-hexagon}, we obtain \(\Lambda(\vartheta)\) on \(T_DU_R\).
The Weyl character \(\eta\in\Irr(W_\vartheta)\) corresponds to \(\rho\)
by Theorem~\ref{exc:six-longest-descent}. The graph \(\gamma\)
fixes the \(A_3\) wall gradients and exchanges the two \(A_1\) factors.
\(n_0\) corrects coefficient inversion with action \(\gamma\)
on \(W_\vartheta\), since \(w_0=-\gamma\).
Thus, \(\gamma\) exchanges the \(A_1\) labels of \(\pi\) as on \(\rho\).
Also, \(\Phi^2\) fixes \(\vartheta\) and \(\eta\).

If the \(A_1\) labels coincide, we set \(\Lambda(\vartheta)(\gamma)=1\)
in the extended source and let \(\gamma\) transpose the \(A_1\) tensor places.
Since \(n_0^\gamma=n_0\), the conjugate source character \(\overline{\Lambda(\vartheta)\eta}\)
equals \((\Lambda(\vartheta)\eta)^{n_0}\), including at \(\gamma\). Thus, induction gives the
graph extension \(\widehat\pi_\gamma\) over \(\Q\). Together with the rational
extension \(\widehat\pi_o\) over \(E_o\), it gives a rational extension
\(\widehat\pi\) over \(E\) by \citeby[Lemma~3.1]{FeitMS} and \citeby[Lemma~7.1]{RSST}.
If the \(A_1\) labels are unequal, the local parent \(\pi\) satisfies
\(\pi^\gamma=\overline\pi\), so \citeby[Lemma~3.1]{FeitMS}
gives the \(k\)-valued extension with \(\widehat\pi^\gamma=\overline{\widehat\pi}\).
Consequently, the mixed stabilizer fixes \(\widehat\rho,\widehat\pi\) on the extensions by \(E_o\).
Finally, restriction to \(S,M_S\) and the maps \(\rho_J\)
of Proposition~\ref{exc:e6-three-arms} give \(\succeq_c\) on \(X,M\).
\end{proof}

\subsectionanchor{exc:six-negative-face-section}
As in Section~\ref{exc:e6-central-marked}, let \(J\) be the ordinary stabilizer,
\(B=(M\rtimes J)_\theta\), and \(H\) the cyclic field image of \(B\).
Let \(C=C_{\mathbf G^*}(s)\) be connected for \(s\ne1\), with root system \(R\).
Then, we find \(W_\theta=W(R)\). Each reflection in \(W(R)\) fixes each lift
\(\tilde sz\), \(z\in C_3\), so the orbits \(W\cdot\tilde sz\) are distinct.
If \(2\mid |H|\), \citeby[proof of Proposition~10.6, Case~2]{FeitMS}
gives the unique graph-fixed orbit \(W\cdot\tilde sz\).
By Proposition~\ref{exc:e6-free-central}, choose \(\theta^\gamma=\theta\) on that orbit.

\begin{proposition}[Levi products]
\label{exc:six-negative-central-product}\leavevmode\hypertarget{work-E6T56}{}
Suppose that \(C\) is a proper Levi and \(R\) is a product of chains.
If \(2\mid |H|\), suppose that \(C\) is the Levi of a
\(\gamma\)-stable parabolic \(\mathbf P^*\) with \(s^\gamma=s\).
Then, the matched \(\ell'\)-pair \((\chi,\psi)\) satisfies \(\succeq_c\)
with its central character on \(Z(X)\).
If \(|s|\) is odd, \(C\) is a proper Levi and \(\mathbf P^*\) can be chosen \(\gamma\)-stable when \(2\mid |H|\).
The comparison \(\succeq_c\) also holds for \(R\) of type \(D\).
\end{proposition}
\begin{proof}
Let \(\mathbf K\) be the primal Levi and put \(K=\mathbf K^F\).
By \citeby[Proposition~11.4.12]{ExcDM}, the element \(s\in Z(\mathbf K^*)\)
determines \(\lambda\in\Irr(K)\) with \(\lambda|_T=\theta\) and \(\lambda(1)=1\).
By \citeby[(10.5)]{FeitMS}, \(\chi=\varepsilon R_{\mathbf K}^{\mathbf G}(\lambda\tau_K)\).
Write \(A_i=(\mathbf K_{i,\mathrm{ad}})^F\) for the adjoint factors.
Thus, \(\tau_K=(\boxtimes_i\tau_i)\circ j_K\), where \(j_K\colon K\to\prod_i A_i\)
is the adjoint map and \(\tau_i\in\mathcal E(A_i,1)\)
by \citeby[Proposition~11.3.8]{ExcDM}.
The action \(-q\) takes \(R_i\) to itself and has based representative \(-qw_0(R_i)\).
Consequently, \(A_i\) has unitary type and \(d'=\operatorname{ord}_\ell(-q)=1\).
Also, \(\ell\nmid\tau_i(1)\) since \(\tau_i(1)\mid\chi(1)\).

By \citeby[proof of Proposition~8.5]{RSST}, each \(\tau_i\)
has an extension \(\widehat\tau_i\) over its field inertia \(E_i\)
with values in \(\Q_\ell\). On \(A_i\), the diagram automorphism
\(\gamma_i\) is a field power modulo \(\operatorname{Inn}(A_i)\).
Thus, we choose identical models \(\widehat V_i\) for \(\widehat\tau_i\)
on equal pairs \((A_i,\tau_i)\).
Let \(J_\tau\) be the stabilizer of \(\boxtimes_i\tau_i\) in the group of factor operations
\(A_i\rtimes E_i\) and permutations \(\Sigma\) of identical pinned factors. Thus, \(J_\tau\)
acts on \(\bigotimes_i\widehat V_i\) by the action of \((a,\sigma_0)\in J_\tau\) as in
\citeby[proof of Theorem~8.5]{RSST}. Write \(\widehat\tau\) for its character on \(J_\tau\).
If the tensor permutation has cycles \(\mathcal C\),
and \(a_i\) maps the \(i\)-th place to its successor, then
\(\widehat\tau((a_i)_i,\mathcal C)
=\prod_{(i_1,\ldots,i_e)\in\mathcal C}\widehat\tau_{i_1}(a_{i_e}\cdots a_{i_1})
\in\Q_\ell\).
Thus, \(\widehat V_i\) may be over \(\mathbb C\) while
\(\widehat\tau\) takes values in \(\Q_\ell\).

Given a joint stabilizer element \((y,\sigma)\), we choose \(m\in M\) as in
Proposition~\ref{exc:e6-central-pullback}, so \(y_0=\operatorname{Int}(m)y\)
satisfies \(\theta^{y_0\sigma}=\theta\) and \(y_0(R^+)=R^+\).
Then, \(\lambda^{y_0\sigma}=\lambda\) by the restriction to \(T\).
The map \(\varepsilon R_{\mathbf K}^{\mathbf G}\) is injective on \(\mathcal E(K,s)\),
and the \(\tau_i\) are rational. Consequently, the action of \(y_0\) is inner in \(J_\tau\),
and \(\widehat\tau^{y_0\sigma}=\widehat\tau\) since \(\sigma\) fixes \(\Q_\ell\). Locally,
Lemma~\ref{exc:six-negative-specht} gives \(\widehat\eta\) over \(\Q\),
with \(w_0(R_i)\) at the diagram involution of \(R_i\).

Form \(L=KB\), \(D_\lambda=L/\ker\lambda\) and \(\Lambda\) by the central-cover construction in Proposition~\ref{exc:e6-central-pullback}. By Proposition~\ref{exc:six-longest-extension}, \(\lambda|_{M_\theta}=\Lambda(\theta)\). The sources \(\Lambda\widehat\tau\) on \(L\times_JD_\lambda\) and \(\Lambda\widehat\eta\) on \(B\times_JD_\lambda\) have the common scalar \(\bar\lambda^{-1}\) on \(Z_\lambda=K/\ker\lambda\).

The kernel of \(L\to H\) acts in \(\prod_i F_r^i(\mathbf K)\),
since its Weyl coordinates are in \(W(R)\) and its diagonal
representatives are in \(\mathbf T\le\mathbf K\).
Thus, the construction of \(U\) in Proposition~\ref{exc:e6-central-pullback}
allows any parabolic \(\mathbf P\) with Levi \(\mathbf K\) if \(|H|\) is odd,
and with \(\gamma(\mathbf P)=\mathbf P\) if \(|H|\) is even.
Since \(C_{\mathbf G^*}(s)=\mathbf K^*\), the comparison of \(Y_U\) with \(Y_{U^{y_0}}\) and
extraction of the signed character \(\pm\chi\) give \(\widehat\chi\).
The induction from \(B\times_J D_\lambda\) gives \(\widehat\psi\), and both extensions have
scalar \(\Lambda(c,d)\) on \(C_{X\rtimes J}(X)\times_J D_\lambda\).
Consequently, the common section \(J\to D_\lambda\) gives the common factor set \(\alpha\) and
functions \(\mu_{y,\sigma}\) from
Proposition~\ref{exc:e6-central-pullback}. Hence, \((\chi,\psi)\) satisfies \(\succeq_c\), also when the scalar on
\(Z(X)\cong C_3\) is faithful.

Next, consider \(C\). Let \(Q=\sum_{i=1}^6\mathbb Z\alpha_i\)
be the lattice \(X^*(\mathbf T^*)\) of the adjoint torus. Thus, for \(R\), the affine description
in \citeby[proof of Proposition~10.6]{FeitMS} gives
\(X^*(Z(C))=Q/\mathbb ZR\), where the included affine gradients generate \(\mathbb ZR\).
If \(R\) has no affine node \(0\), \(Q/\mathbb ZR\) is free. Otherwise, the finite gradients
\(\alpha_j\) give zero in \(Q/\mathbb ZR\),
and the affine gradient \(\alpha_0\) has coefficients \(a_i\)
at nodes \(i\) outside \(R\). Thus, the torsion has order \(\gcd_i a_i\).
The complement \(\{4\}\) with mark \(a_4=3\), gives \(|C/C^\circ|=3\) by \citeby[proof of Proposition~10.6]{FeitMS}.
Consequently, the torsion in \(Q/\mathbb ZR\) has exponent dividing \(2\).

Let \(A=Z(C)^\circ_{\mathrm{red}}\). If \(|s|\) is odd,
\(s\in A\), so \(C=C_{\mathbf G^*}(A)\).
If \(2\mid |H|\), the image of \(a\mapsto a\gamma(a)\) on \(A\)
is in \((A^\gamma)^\circ_{\mathrm{red}}\) and contains \(s^2\).
Since \(|s|\) is odd and \(\gamma(s)=s\), it follows that
\(s\in(A^\gamma)^\circ_{\mathrm{red}}\).
Consequently, \(C=C_{\mathbf G^*}((A^\gamma)^\circ_{\mathrm{red}})\),
and a generic cocharacter in \((A^\gamma)^\circ_{\mathrm{red}}\)
defines a \(\gamma\)-stable parabolic with Levi \(C\).
If \(|H|\) is odd, a generic cocharacter in \(A\) suffices.
For \(|s|\) even, \(s^2\in A\) and, when \(\gamma(s)=s\),
\(s^4\in(A^\gamma)^\circ_{\mathrm{red}}\).
Thus, the Levi condition follows from \(C_{\mathbf G^*}(s^2)=C\) if \(|H|\) is odd or from
\(C_{\mathbf G^*}(s^4)=C\) in the position \(s^\gamma=s\).

Finally, by Lemma~\ref{exc:six-negative-d-wall}, \(R=D_4\) or \(D_5\) if \(R\) has a \(D\)-component.
\(-q\) gives split \(D_4\) or twisted \(D_5\).
By Proposition~\ref{exc:six-negative-d-compare}, the global extension \(\widehat\tau\) and local Weyl extension
\(\widehat\eta\) give scalar \(\Lambda(c,d)\) on the cover above. In \(D_4\) the based image is cyclic
in \(S_3\), and the marked \(D_4\) parabolic is \(\gamma\)-stable. For \(D_5\) the
diagram action \(\gamma_{D_5}\) is a field power \(\Phi^j\). The position with \(R=D_5\) fixed
by \(\gamma\) has complementary coordinates \(1/2,1/2\).
By Proposition~\ref{exc:six-negative-special-walls}, we obtain \(\succeq_c\) there.
\end{proof}

\begin{lemma}[Graph-stable parabolics]
\label{exc:six-negative-face-test}\leavevmode\hypertarget{work-E6T57}{}
Let \(I\subseteq\{0,\dots,6\}\) index complementary nodes with marks \(a_i\) and \(a_0=1\).
Put \(\delta=1\) if \(|H|\) is odd and \(\delta=\gamma\) otherwise,
in the marked position with \(s^\delta=s\).
Then, \(C\) is the Levi of a \(\delta\)-stable parabolic \(\mathbf P^*\) through \(\mathbf
T^*\) if and only if \(0\in I\) or
\(\gcd\{|O|a_i:O\in I/\langle\delta\rangle,\ i\in O\}=1.\)
\end{lemma}
\begin{proof}
The character group of \(Z(C)^\delta\) is \(Q/(\mathbb ZR+(\delta-1)Q)\).
Modulo the included finite roots and \((\delta-1)Q\), the basis vectors
are \(e_O\) for finite node orbits \(O\subseteq I\). If \(0\notin I\),
the affine gradient \(\alpha_0\) gives the relation
\(\sum_{O\in I/\langle\delta\rangle}|O|a_i e_O=0\), with \(i\in O\).
Consequently, the criterion is equivalent to \(Z(C)^\delta\) being a torus.
Since \(s\in Z(C)^\delta\), \(C=C_{\mathbf G^*}(Z(C)^\delta)\).
By \citeby[Theorems~13.33 and~25.1]{MilneClifford}, a generic
cocharacter of \(Z(C)^\delta\) gives a \(\delta\)-stable parabolic with Levi \(C\).

Conversely, suppose that \(\mathbf P^*\) is defined by \(v_0\in X_*(\mathbf T^*)\). The sum
\(v=\sum_{g\in\langle\delta\rangle}gv_0\) lies in the open cone for \(\mathbf P^*\). Hence,
\(v\) is \(\delta\)-fixed and defines \(\mathbf P^*\).
For small \(\varepsilon>0\), the unique \(w\in W(E_6)\) taking the
regular vector \(v+\varepsilon\,2\rho^\vee\) to the dominant chamber is \(\delta\)-fixed.
Also, \(wv\) is dominant. Thus, \(w(C)\) is the standard Levi
on the \(\delta\)-stable set \(\{i:\langle\alpha_i,wv\rangle=0\}\).
The other finite roots \(\alpha_j\) form a permutation basis of \(X^*(Z(w(C)))\), so its
\(\delta\)-coinvariants are free.
Consequently, \(X^*(Z(C)^\delta)\) is free, so the gcd for \(I\) is \(1\) if \(0\notin I\).
For \(\delta=1\) and connected \(C\), the criterion fails exactly when
\(I\subseteq\{2,3,5\}\), since these nodes have mark \(2\)
and \(I=\{4\}\) gives a disconnected centralizer.
If \(\delta=\gamma\) and \(0\notin I\), the orbit coefficients
\(|O|a_i\) at \(\{1,6\},\{3,5\},\{2\},\{4\}\) are \(2,4,2,3\), respectively.
Thus, for connected \(C\) the criterion fails exactly when \(0,4\notin I\).
\end{proof}

The isolated involution \(s\) with \(R=A_5+A_1\) has \(I=\{2\}\).
Nevertheless, by Proposition~\ref{exc:six-negative-involution}, we obtain \(\succeq_c\) on \(X,M\). The
lifts \(\tilde sz\), \(z\in C_3\), have
orders \(2\) at \(z=1\) and \(6\) at \(z\ne1\). Thus, by \citeby[(10.21)]{FeitMS}, restriction of \(\mathcal E(D,\tilde s)\) to \(S\) is irreducible and bijective. Similarly, on \(M_S\), restriction follows as in
Proposition~\ref{exc:six-negative-special-walls}. On \(D\), \citeby[proof of Proposition~10.8, Step~4]{FeitMS}
gives the quadratic line on \(\mathbf K_{\mathrm{ad}}^F\) and two rational constituents of the
\(\mathrm{PGU}_6(q)\) source, with multiplicity \(1\).
On \(M_D\), we have that the quadratic weight \(\vartheta\) is trivial on the rational
torus \(T_R\) of the simply connected \(A_5A_1\) subsystem.
Thus, Proposition~\ref{exc:six-negative-hexagon} gives the source
\(\Lambda(\vartheta)\eta\) with \(\eta\in\Irr(W_\vartheta)\) rational.
Consequently, the source operator \(1\) at \(\Phi\) gives the extension
\(\widehat\pi\) on \(M_D\langle\Phi\rangle\) by induction.

\subsectionanchor{exc:six-negative-last-faces-section}
\begin{theorem}[Cubic diagonals]
\label{exc:six-negative-cubic-all}\leavevmode\hypertarget{work-E6T58}{}
Let \(X={}^2E_{6,\mathrm{sc}}(q)\) with \(3\mid q+1\), and let
\(\ell\ge7\) be a prime dividing \(q+1\).
Then, \(\imn(X/Z(X),\ell)\) holds on \(M=N_X(P)\) for every
central character of \(Z(X)\) and every field degree \(f\).
\end{theorem}

Take \(J,B,H\) from Section~\ref{exc:six-negative-face-section}. Suppose that \(C=C_{\mathbf
G^*}(s)\) is connected and the set \(I\) fails the test in
Lemma~\ref{exc:six-negative-face-test}. If \(|H|\) is odd, the complement satisfies \(I\subseteq\{2,3,5\}\).
If \(|I|=1\), we find \(R=A_5+A_1\) and \(|s|=2\). Otherwise, at most one of \(2,3,5\) remains.
Thus, \(R\) has a chain \(C_0\) through the remaining inner node \(j\notin I\) and isolated
lines indexed by \(A\). If \(I=\{2,3,5\}\), we put \(C_0=\varnothing\) and \(A=\{0,1,4,6\}\).

\begin{lemma}[A smaller Levi]
\label{exc:six-negative-cubic-smaller}
On these faces with \(|H|\) odd and \(|I|\ge2\), we have that each matched pair
\((\chi,\psi)\) of \(\ell'\)-degree satisfies \(\succeq_c\)
with its central character on \(Z(X)\).
If \(|H|\) is even and \(R=C_0\sqcup\{\pm\alpha\}\) for a chain \(C_0\) with nontrivial diagram
action of \(\gamma\) and a fixed isolated root \(\alpha\), then
\((\chi,\psi)\) also satisfies \(\succeq_c\).
\end{lemma}
\begin{proof}
Let \(\mathbf K=\langle\mathbf T,U_\alpha:\alpha\in R\rangle\), \(K=\mathbf K^F\). Torus duality gives \(\lambda\in\Irr(K)\), \(\lambda(1)=1\), \(\lambda|_T=\theta\) \cite[Proposition~11.4.12]{ExcDM}. Since \(W_\theta=W(R)\), \(B\cap K=N_{\mathbf K}(\mathbf T)^F\) and \(KB/K\cong J\), the construction of Proposition~\ref{exc:e6-central-pullback} gives \(D_\lambda=KB/\ker\lambda\) and \(\Lambda\). The local source on \(B\times_JD_\lambda\) is \(\Lambda\widehat\eta\), with rational \(\widehat\eta\) from Proposition~\ref{exc:six-negative-central-product}.

Put \(\mathbf L_0=\langle\mathbf T,U_\alpha:\alpha\in C_0\rangle\). For \(C_0\ne\varnothing\), the end rotation in Lemma~\ref{exc:six-negative-d-wall} makes it a finite standard subsystem, hence a Levi; for \(C_0=\varnothing\), take \(\mathbf L_0=\mathbf T\). Choose \(\mathbf P_0\) with Levi \(\mathbf L_0\), orienting each isolated root \(\alpha\in A\) into its radical. The commuting rank-one groups \(\mathbf K_\alpha=\langle U_{\pm\alpha}\rangle\) centralize the chain. Proposition~\ref{exc:six-negative-chain-line} gives \(k_\alpha^{-1}F(k_\alpha)=n_\alpha\); put \(k=\prod_\alpha k_\alpha\), \(\mathbf L={}^k\mathbf L_0\), \(\mathbf P={}^k\mathbf P_0\). The tuple \(\mathcal T\) of rational torus--Borel pairs in the adjoint line factors has connected stabilizer \(\mathbf L\) in \(\mathbf K\). Lang's theorem therefore gives one \(K\)-orbit of rational markings.

In the cyclic product \(\mathbf G^f\), let \(B'\le KB\) stabilize the field translates of \(\mathcal T\). Then \(KB=KB'\), \(K\cap B'=L=\mathbf L^F\). The kernel of \(B'\to H\) acts through \(\mathbf K\), including diagonal representatives in \(\mathbf T\), so its coordinate stabilizers lie in \(\mathbf L\). For odd \(|H|\), a generator's cycle powers consequently lie in \(\mathbf L\). Propagating \(\mathbf P\) along these cycles gives the \(B'\)-stable radical \(U\), containing the translates of \({}^kU_\alpha\), by \cite[proofs of Proposition~4.17, Step~4, and Lemma~4.19]{FeitMS}.

Let \(\tau\) be the unipotent character of \(A_0=(\mathbf K_{C_0,\mathrm{ad}})^F\), and put \(\tau_L=\tau\circ j_L\), where \(j_L:L\to A_0\) is the adjoint map. Its degree divides \(\chi(1)\), so \cite[proof of Proposition~8.5]{RSST} gives a \(\Q_\ell\)-valued extension \(\widehat\tau\) over its field inertia \(E_{C_0}\); for \(C_0=\varnothing\), use \(\tau_L=\widehat\tau=1\). The global source is \(\widehat\beta=\Lambda\widehat\tau\) on \(B'\times_JD_\lambda\), restricting to \(\beta=(\lambda|_L)\tau_L\). Torus expansion gives coefficient \(1\) from the chain, namely \(\langle\eta_{C_0},\eta_{C_0}\rangle\), and from every split rank-one flag. Hence \(|\langle R_{\mathbf L}^X(\beta),\chi\rangle|=1\) by \cite[Theorem~2.1(1)]{SpinSFTV} and \cite[\S13.8]{ExcCarter}. Central isotypy preserves this calculation \cite[Proposition~11.3.8]{ExcDM}; connectedness of \(C\) gives the unique parent over a selected lift \(\tilde s\), since its central translates have distinct Weyl orbits.

For a joint stabilizer \((y,\sigma)\), correct \(\theta\) by \(m\in M\) and restore \(\mathcal T\) by \(k_1\in K\); put \(y_0=\operatorname{Int}(k_1m)y\). Conjugation by \((k_1,1)\) fixes \(\Lambda\), and the action on \(\widehat\tau\) is inner in \(A_0\rtimes E_{C_0}\). Thus \(\widehat\beta^{y_0\sigma}=\widehat\beta\). If \(V=\prod_iF_r^i(R_u(\mathbf P))\), then
\(C_{U^*}(s_\Pi)=C_{(U^{y_0})^*}(s_\Pi)=C_{V^*}(s_\Pi)=\mathbf U_A^*\),
the product of the transported positive line groups. It is \(\widehat F^*\)-stable. The comparisons of \cite[Corollary~6.5 and Remark~6.7]{BDR} and Lemma~\ref{exc:six-equivariant-radicals} therefore make the alternating character tensored with \(\widehat\beta\) jointly invariant, with coefficient \(\pm1\) at \(\chi\). The local induced source is invariant under the original correction; the extra \(K\)-correction is inner on the global character. On \(C_{X\rtimes J}(X)\times_JD_\lambda\), the geometric action is trivial and both sources have scalar \(\Lambda(c,d)\). Proposition~\ref{exc:bridge} and Lemma~\ref{red:common-central-section}, with \(Z_\lambda=K/\ker\lambda\) and scalar \(\bar\lambda^{-1}\), give the common factors and mixed functions. This proves \(\succeq_c\), preserving the central character.

For even \(|H|\) with nontrivial chain diagram action, \(C_0\) passes through \(3,4,5\), so \(2\in I\) and \(A\subseteq\{0\}\) by the diagram argument preceding Proposition~\ref{exc:six-negative-chain-line}. That proposition gives a \(\gamma\)-stable \(\mathbf P_0\), with \(\gamma\) fixing the isolated rank-one group pointwise and \(k_\alpha^\gamma=k_\alpha\). Thus \(\mathcal T,\mathbf P\) are \(\gamma\)-stable and the half-cycle power acts through \(\mathbf L\gamma\). The same radical and \(\mathbf U_A^*\) comparison applies. If \(A=\varnothing\), use Proposition~\ref{exc:six-negative-central-product}.\qedhere
\end{proof}

\begin{lemma}[Graph extensions]
\label{exc:six-negative-cubic-hooks}
Suppose that \(2\mid |H|\) and \(R=\prod_i R_i\) has type \(A\) factors.
On each \(\gamma\)-stable \(R_i\) of rank at least \(2\), suppose that
\(\gamma(\alpha)=\alpha\) for each simple root \(\alpha\) of \(R_i\). Then, each matched
\(\ell'\)-pair \((\chi,\psi)\) satisfies \(\succeq_c\).
\end{lemma}
\begin{proof}
Since \(r^f\equiv-1\bmod3\), the degree \(f\) is odd. Thus, the \(2\)-part of \(H\) is
\(\langle\gamma\rangle\). Since \(C\) is connected, \(D/S\) fixes \((\chi,\psi)\). Among the
orbits \(W\cdot\tilde sz\),
choose the \(\gamma\)-fixed representative \(t\) as in Proposition~\ref{exc:e6-free-central}.
Since \(t^{q+1}\in C_3\) and \(\gamma(t)=t\), \(t^{q+1}=1\). Thus, \(t\) is
rational in the marking \(-q\). Let \(\rho,\pi\) be the parents on \(D,M_D\) in the series of
\(t\). Each is unique there since \(W\cdot tz\ne W\cdot t\) for \(z\ne1\) in \(C_3\). \(w_0=-\gamma\) takes \(t\) to \(t^{-1}\). The change from \(R_i^+\) to \(-R_i^+\) is by
\(w_0(R_i)\), which fixes the rational character \(\eta_i\). Thus, \(\rho,\pi\) are real and
\(\gamma\)-fixed, by the
coefficients in
\citeby[Theorem~2.1(1)]{SpinSFTV} for \(\rho\) and Clifford induction for \(\pi\). Consequently,
by \citeby[Lemma~3.1]{FeitMS}, the characters \(\rho,\pi\) are unique as real extensions over
\(C_3\). Thus, every joint stabilizer fixes \(\rho,\pi\). Over \(H_{2'}\) we similarly have that
the extensions \(\widehat\rho_o,\widehat\pi_o\) are unique and real.

In \(W(R_i)\), choose \(c_i\) with principal hook lengths of \(\mu_i\) as cycle lengths when
\(\operatorname{rank}(R_i)\ge2\), with \(c_{\gamma(i)}=\gamma(c_i)\). If
\(\operatorname{rank}(R_i)=1\), we set \(c_i=1\). Thus, \(c=\prod_i c_i\) is \(\gamma\)-fixed and
\(\prod_i\eta_i(c_i)=\pm1\) by Proposition~\ref{exc:six-negative-hooks}. Take a representative
\(n_c\) fixed by \(\gamma,F_r\) as in Theorem~\ref{exc:six-negative-three}. Then, in \(\mathbf
G_{\rm ad}^\gamma\) of type \(F_4\), Lang's theorem gives the torus \(\mathbf T_c\) at \(cw_0\).
Its weight
\(\theta_c\) is dual to \(t\). Thus, extend it by \(\widehat\theta_c(\gamma)=1\) and let \(Y\)
be the disconnected torus induction to \(D\langle\gamma\rangle\). On \(D\), its coefficient at
\(\rho\) is \(\pm\prod_i\eta_i(c_i)=\pm1\) by \citeby[Theorem~2.1(1)]{SpinSFTV}.

Since \(\rho^{y\sigma}=\rho\), the pair \((y,\sigma)\) takes \(t\) to \(t'\in W\cdot t\). The
unique transporter \(w\) for \(t',t\) and their positive root systems is \(\gamma\)-fixed.
\(w\) transports each \(c_i^{W(R_i)}\) to the class \(c_j^{W(R_j)}\). On a
fixed higher factor \(R_i\), \(\gamma\) acts trivially on \(W(R_i)\). If \(\gamma(i)\ne i\),
take corrections \(u_i\) and \(u_{\gamma(i)}=\gamma(u_i)\). Thus, \(w_c\) returns \(t'\) to
\(t\) and satisfies \(\gamma(w_c)=w_c\) and \(w_c
c=cw_c\). Since \(w_0=-\gamma\), it centralizes \(cw_0\). Thus, a folded lift \(n_{w_c}\) has
Frobenius discrepancy \(n_{w_c}^{-1}F_c(n_{w_c})\) in the \(\gamma\)-fixed torus, where \(F_c\)
is Frobenius at \(cw_0\). On the adjoint torus \(\mathbf T_{\rm ad}\), the simple roots
\(\alpha_i\) form a basis permuted by \(\gamma\). On its dual \(\mathbf T_{\rm sc}^*\), the
fundamental weights \(\omega_i\) form such a basis. Consequently, \(\mathbf T_{\rm ad}^\gamma\)
and \((\mathbf T_{\rm sc}^*)^\gamma\) are connected. Thus, Lang's theorem lifts \(w_c\) to \(n\)
with \(F_c(n)=n\) and \(\gamma(n)=n\). Thus, \(n\) restores \(\widehat\theta_c\) with
value
\(1\) at \(\gamma\).

The marked \(F_r\) satisfies \(F_r F_c=F_c F_r\). Under the Lang conjugation by \(g_c\in\mathbf
G^\gamma\), its transport differs by \(\operatorname{Int}(g_c^{-1}F_r(g_c))\), which centralizes
\(\gamma\). Thus, the
norm identity of \citeby[Proposition~3.2]{ExcDMComponents} for \(Y^{y\sigma}-Y\) gives
\(Y^{y\sigma}=Y\), since the alternating traces lie in \(\mathbb Z\) by
\citeby[Proposition~3.3]{ExcDLTrace}. For the extensions \(\rho_+,\rho_-\) to
\(D\langle\gamma\rangle\), the integer coefficients
\(m_\pm=\langle Y,\rho_\pm\rangle\) satisfy \(m_++m_-=\pm1\). Hence, \(m_+\ne m_-\) and
\((y,\sigma)\) fixes \(\rho_+,\rho_-\) individually.

On \(M_D\), we let \(\Lambda(\vartheta)\) be the extension of \(\vartheta\) in
Proposition~\ref{exc:six-negative-hexagon}, with value \(1\) on \(U_R\) and at \(\gamma\).
The Weyl extension \(\widehat\eta\) is rational by
Lemma~\ref{exc:six-negative-specht}. At \(w_0\) the transporter \(w\) has an \(F\)-rational lift
\(n_w\) fixed by \(\gamma\), by Lang's theorem on \(\mathbf T_{\rm ad}^\gamma\). Then, \(n_w\)
conjugates the subsystem
normalizer images \(U_R\) and acts on \(\widehat\eta\) by the based stabilizer \((D_R)_\eta\).
Thus, induction from the source \(\Lambda(\vartheta)\widehat\eta\) gives a graph extension
\(\widehat\pi_\gamma\) fixed by \((y,\sigma)\). Finally, \(H=H_{2'}\times\langle\gamma\rangle\)
is cyclic, so \(\rho,\pi\) extend over \(H\). By \citeby[Lemma~7.1]{RSST}, the extensions over
\(H_{2'}\) and \(\langle\gamma\rangle\) determine \(\widehat\rho,\widehat\pi\) over \(H\).
Consequently, restriction to \(S,M_S\) and the maps \(\rho_J\) of
Proposition~\ref{exc:e6-three-arms} give \(\succeq_c\) on \(X,M\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{exc:six-negative-cubic-all}]
Take the matching \(\Omega\) of Theorem~\ref{exc:six-longest-descent}. If \(s=1\), \citeby[Theorem~D]{RSST} with \(d=2\) gives \(\succeq_c\) on \(M\). If \(C_{\mathbf G^*}(s)\) is disconnected,
Propositions~\ref{exc:e6-three-arms}, \ref{exc:e6-marked-triality}
and~\ref{exc:six-negative-hexagon} give \(\succeq_c\) at each vertex \(v\). If \(C_{\mathbf
G^*}(s)\) is disconnected on an open face \(F_s\),
by Proposition~\ref{exc:six-negative-triangle-compare}, we obtain \(\succeq_c\). By Proposition~\ref{exc:e6-free-central}, we obtain \(\succeq_c\) when
\(W_\theta=1\). For connected \(C_{\mathbf G^*}(s)\) with \(s\ne1\) and \(R\ne\varnothing\),
by Proposition~\ref{exc:six-negative-central-product}, we obtain \(\succeq_c\) for \(R=D_n\) and for
type \(A\) when \(I\) satisfies Lemma~\ref{exc:six-negative-face-test}. For
\(|s|=2,4\) as in \citeby[(10.8)]{FeitMS}, by Proposition~\ref{exc:six-negative-special-walls}, we obtain \(\succeq_c\). At \(R=A_5+A_1\), by Proposition~\ref{exc:six-negative-involution}, we obtain \(\succeq_c\). Thus, for the remaining faces with \(|H|\) odd or
a chain \(C_0\) with nontrivial diagram action of \(\gamma\),
by Lemma~\ref{exc:six-negative-cubic-smaller}, we obtain \(\succeq_c\). Otherwise,
by Lemma~\ref{exc:six-negative-cubic-hooks}, we obtain \(\succeq_c\).
Each comparison is on \(M=N_X(P)\) and includes every central character
of \(Z(X)\). The case \(q=2\) is empty since \(q+1=3\).
\end{proof}

\subsectionanchor{exc:six-negative-twisted-all-section}
\begin{theorem}[Odd primes dividing \(q+1\)]
\label{exc:six-negative-twisted-all}\leavevmode\hypertarget{work-E6T59}{}
Let \(S={}^2E_6(q)\) be simple and \(\ell\) an odd prime dividing \(q+1\).
Then, \(\imn(S,\ell)\) holds for every field degree \(f\) and for
\(|Z(X)|=1,3\), where \(X={}^2E_{6,\mathrm{sc}}(q)\).
On \(X\) the comparison is on \(M=N_X(\mathbf T)\).
If \(\ell\ge7\), then \(M=N_X(P)\) for \(P\in\Syl_\ell(X)\) in \(M\).
If \(\ell=5\), we find \(N_X(P)\le M\).
At \(\ell=3\), we have that the extensions on \(X\) and the case \(S={}^2E_6(2)\)
are as in {\rm Theorem~\ref{exc:six-negative-three}}.
\end{theorem}

\begin{lemma}[The toral subgroup at five]
\label{exc:six-negative-toral-five}
Suppose that \(5\mid q+1\). With \(Q=O_5(T)\), we choose \(P\in\Syl_5(M)\).
Then, \(P\in\Syl_5(X)\), \(Q\) is characteristic in \(P\), and \(M=N_X(Q)\).
Consequently, \(N_X(P)\le M<X\) and \(\Aut(X)_P\) fixes \(M\).
\end{lemma}
\begin{proof}
The order formula \citeby[\S13.1]{ExcDM} and \(q\equiv-1\bmod5\)
give \(|X|_5=5(q+1)_5^6\), since \(v_5(q^5+1)=v_5(q+1)+1\).
The degrees \(2,5,6,8,9,12\) of \(W(E_6)\) give
\(|W(E_6)|_5=5\). Thus, \(|M|_5=|X|_5\) and \(P/Q\cong C_5\).
By \citeby[Theorem~5.14]{SpinMa}, \(N_X(P)\le M\).
Let \(w\) generate the image of \(P\) in \(W(E_6)\), and put \(Y=X_*(\mathbf T)\).
Since \(w\) has order \(5\), the lattice \(Y_1=Y\cap(1-w)(\Q\otimes Y)\)
has rank \(4\) and \(\det(1-w|_{Y_1})=\Phi_5(1)=5\).
Thus, \(w\) acts nontrivially on \(Y/5Y\), since \(Y_1\) is saturated.
The subgroup \(Q[5]\) is \(W(E_6)\)-isomorphic to \(Y/5Y\),
so \(P\) is nonabelian. The principal \(5\)-block \(b_0\) of \(X\) has defect group \(P\). Thus,
the maximal abelian normal subgroup \(A\lhd P\) is unique by \citeby[Theorem~11.1]{SpinRuhQuasi}.
Since \([P:Q]=5\), \(A=Q\).
Consequently, \(Q\) is characteristic in \(P\).

By Corollary~\ref{exc:six-longest-simple}, \(C_{\mathbf G}(Q)^\circ=\mathbf T\) follows from the root values
\(\alpha(\alpha^\vee(\zeta_5))=\zeta_5^2\ne1\) for \(\alpha\) a root and \(\zeta_5\) a primitive
fifth root. Thus, \(N_X(Q)\le M\).
Conversely, \(M\) normalizes \(Q=O_5(T)\), so \(N_X(Q)=M\).
Since \(Q\) is characteristic in \(P\), \(\Aut(X)_P\) normalizes \(M\).
Finally, \(QZ(X)/Z(X)\) is a nontrivial \(5\)-subgroup of the simple group
\(S\), so \(N_X(Q)=M<X\).
\end{proof}

\begin{proposition}[Connected centralizers]
\label{exc:six-negative-connected-all}
Let \(X={}^2E_{6,\mathrm{sc}}(q)\), with \(\ell\ge5\) a prime dividing \(q+1\).
Let \((\chi,\psi)\) be an \(\ell'\)-pair of {\rm Theorem~\ref{exc:six-longest-descent}}
with connected \(C_{\mathbf G^*}(s)\).
Then, \((\chi,\psi)\) satisfies \(\succeq_c\) on \(X,M\)
with its central character on \(Z(X)\).
\end{proposition}
\begin{proof}
If \(3\nmid q+1\), by Theorem~\ref{exc:six-negative-centreless}, we obtain \(\succeq_c\).
If \(3\mid q+1\) and \(\ell\ge7\), by Theorem~\ref{exc:six-negative-cubic-all}, we obtain \(\succeq_c\). Thus, take \(3\mid q+1\) and \(\ell=5\). Then, \(q\) is odd, since
\(q=2^f\equiv-1\bmod3\) gives odd \(f\), whereas \(2^f\equiv-1\bmod5\) gives \(f\equiv2\bmod4\).
At \(s=1\), \citeby[Theorem~D]{RSST} with \(d=2\) gives the comparison on \(M\).
Suppose that \(s\ne1\), with centralizer roots \(R\).
By Clifford theory \citebyparen[Theorem~6.11]{IsaacsCT}, \([W:W_\theta]\mid\psi(1)\),
so \(5\mid |W_\theta|\). The map \(w\mapsto w(\tilde s)\tilde s^{-1}\) on \(W_\theta\) has image
in \(C_3\) and kernel \(W(R)\) by connectedness upstairs \citebyparen[Chapter~3]{ExcDM}. Consequently,
\(5\mid |W(R)|\). Since \(C_{\mathbf
G^*}(s)\) is connected, \(W_\theta=W(R)\). Thus, the affine diagram and \(5\mid |W(R)|\) leave
\(R=A_4,A_4+A_1,A_5,A_5+A_1,D_5\).

Let \(I\) index the complementary affine nodes. If \(|H|\) is odd,
by Lemma~\ref{exc:six-negative-face-test}, \(I\subseteq\{2,3,5\}\) whenever the Levi test
fails.
Thus, \(5\mid |W(R)|\) gives \(|I|=1\) among those sets, with \(R=A_5+A_1\).
If \(|H|\) is even, we choose the lift \(\tilde s^\gamma=\tilde s\)
as in Proposition~\ref{exc:six-negative-central-product}.
Thus, \(I\) is \(\gamma\)-stable, and the test fails when \(0,4\notin I\).
Among those sets, only \(I=\{2\}\) and \(I=\{1,6\}\) give \(5\mid |W(R)|\),
with \(R=A_5+A_1,D_5\), respectively. In particular,
\(R=A_3\) and \(R=A_3+A_1^2\) have no \(5'\)-pair.

If \(C_{\mathbf G^*}(s)\) passes the Levi test with \(R\) of type \(A\),
by Proposition~\ref{exc:six-negative-central-product}, we obtain \(\Lambda\widehat\tau,\Lambda\widehat\eta\) on the cover from \(KB/\ker\lambda\).
Indeed, \(d'=\operatorname{ord}_5(-q)=1\) on the unitary factors \(R_i\),
and \(\widehat\eta\) extends the rational label of \(W(R)\).
Thus, its parabolic proof gives \(\succeq_c\) for \(J\le\Aut(X)_P\),
since \(\mathbf T=C_{\mathbf G}(Q)^\circ\) is \(J\)-stable.
If \(R=D_5\) and \(|H|\) is odd, by Proposition~\ref{exc:six-negative-d-compare}, we obtain \(\widehat\tau,\widehat\eta\) for the sources on \(KB/\ker\lambda\).

If \(R=A_5+A_1\), by Proposition~\ref{exc:six-negative-involution}, we obtain \(\succeq_c\) for the isolated involution \(s\).
If \(I=\{1,6\}\) and \(2\mid|H|\), the \(\gamma\)-fixed lift \(\tilde s\) has coordinates
\(1/2,1/2\) at \(1,6\). Thus, \(|s|=2\), and
\citeby[proof of Proposition~10.7, Case~1]{FeitMS} gives the extension on \(D\).
The source on \(M_D\) and the restrictions to \(S,M_S\) follow from
Proposition~\ref{exc:six-negative-special-walls}. Indeed, \(\Phi\) and the lift orders \(2,6\)
are independent of \(\ell\). Put \(\bar Q=QZ(X)/Z(X)\) and
\(\bar P=PZ(X)/Z(X)\). Since \(Z(X)\) is a \(5'\)-group,
\(\bar Q\) is characteristic in \(\bar P\) and
\(C_{\mathbf G_{\rm ad}}(\bar Q)^\circ=\mathbf T_{\rm ad}\).
Consequently, \(N_D(\bar P)\le M_D\), and the marked complement \(E\) of
Proposition~\ref{exc:e6-three-arms} normalizes \(\mathbf T_{\rm ad}\).
Thus, a Sylow stabilizer element \(de\in D E\) has \(d\in M_D\)
because both \(de\) and \(e\) normalize \(\mathbf T_{\rm ad}\).
Consequently, the maps \(\rho_J\) restrict the models on \(DE,M_DE\) to \(X\rtimes J,M\rtimes
J\), giving \(\succeq_c\).
\end{proof}

\begin{proposition}[The prime five]
\label{exc:six-negative-cubic-five}
If \(5\mid q+1\), then \(\imn({}^2E_6(q),5)\) holds on \(M=N_X(O_5(T))\).
\end{proposition}
\begin{proof}
Take \(P\in\Syl_5(M)\) and \(Q=O_5(T)\). By Lemma~\ref{exc:six-negative-toral-five},
\(P\in\Syl_5(X)\), \(Q\) is characteristic in \(P\), and
\(M=N_X(Q)\) is proper and \(\Aut(X)_P\)-stable.
For \(\psi\in\Irr_{5'}(M)\) over \(\theta\), \(5\mid|W(R)|\) by the index \([W:W_\theta]\)
in Proposition~\ref{exc:six-negative-connected-all}. If \(C_{\mathbf G^*}(s)\)
is disconnected, the rotation \(\omega\) has the orbits \(\{4\},\{2,3,5\},\{0,1,6\}\).
On the \(\omega\)-fixed faces, by Lemma~\ref{exc:six-negative-triangle-levi}, \(R=\varnothing,A_1,A_1^3,A_1^4,D_4,A_2^3\).
In each case \(5\nmid |W(R)|\). Thus, all \(5'\)-pairs have connected
\(C_{\mathbf G^*}(s)\). By Proposition~\ref{exc:six-negative-connected-all}, we obtain \(\succeq_c\) for every pair under \(\Omega\) on \(X,M\).
Since \(q+1\ge5\), \(q\ne2\) and \(X\) is the universal cover.
Thus, \(\Omega\), \(N_X(P)\le M\), and Lemma~\ref{gen:packet-union} give \(\imn({}^2E_6(q),5)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{exc:six-negative-twisted-all}]
At \(\ell=3\), Theorem~\ref{exc:six-negative-three} gives the comparison on \(M\),
and \citeby[Lemma~4.1(2)]{RSF} gives \(\imn({}^2E_6(2),3)\).
At \(\ell=5\), Proposition~\ref{exc:six-negative-cubic-five} gives \(\imn(S,5)\).
Thus, suppose that \(\ell\ge7\). By the proof of
Corollary~\ref{exc:six-longest-simple}, \(P=O_\ell(T)\) and \(N_X(P)=M\).
If \(3\nmid q+1\), Theorem~\ref{exc:six-negative-centreless}
gives \(\succeq_c\) on every pair of \(\Omega\).
If \(3\mid q+1\), by Theorem~\ref{exc:six-negative-cubic-all}, we obtain \(\imn(S,\ell)\) for \(\Omega\) on \(M\).
Consequently, \(\imn(S,\ell)\) holds
for every odd \(\ell\mid q+1\).
\end{proof}

\subsectionanchor{exc:six-split-orbits-section}
With \(X=E_{6,\mathrm{sc}}(q)\) and \(q=r^f\), we let \(\ell\ge5\)
be a prime dividing \(q+1\). Take the marked torus \(\mathbf T\)
of Lemma~\ref{exc:six-longest-mark}, with Frobenius action \(-q\gamma\)
on its lattice. Put \(T=\mathbf T^{F'}\), \(P=O_\ell(T)\),
and \(M=N_X(\mathbf T)\), so \(M/T=W^\gamma=W(F_4)\).
Thus, we fix \(\Omega\) from Theorem~\ref{exc:six-longest-descent}.
Given \(\theta\in\Irr(T)\), we write \(s\) for its dual element,
\(R\) for the roots of \(C_{\mathbf G^*}(s)^\circ\), and \(W_s\)
for the stabilizer of \(s\) in \(W=W(E_6)\). Put \(Z_3=Z(\mathbf G^{*\mathrm{sc}})\) on
geometric points. Since \(F'\) acts by \(-q\gamma\), we deduce that the subsystem \(R\) is
\(\gamma\)-stable.
Thus, \(R^+=R\cap\Phi^+\) is \(\gamma\)-stable for the pinned positive system \(\Phi^+\).

\begin{proposition}[Free Weyl orbits]
\label{exc:six-split-free}\leavevmode\hypertarget{work-E6T60}{}
\(P\in\Syl_\ell(X)\) and \(M=N_X(P)\).
If \(W_s^\gamma=1\), then \(\chi=\varepsilon R_{\mathbf T}^X(\theta)\)
and \(\psi=\operatorname{Ind}_T^M\theta\) form a matched pair
with \((\chi,\psi)\succeq_c\), where \(\varepsilon\) gives \(\chi(1)>0\).
\end{proposition}
\begin{proof}
By Corollary~\ref{exc:six-longest-simple}, \(P\in\Syl_\ell(X)\)
and \(M=N_X(P)\), since \(\ell\nmid |W(F_4)|\).
If \(R\ne\varnothing\), the longest element of \(W(R)\) is nonidentity and
\(\gamma\)-fixed, contrary to \(W_s^\gamma=1\). Thus, \(R=\varnothing\).
On a simply connected dual lift \(t\) of \(s\), the map
\(w\mapsto w(t)t^{-1}\) from \(W_s\) to \(Z_3\) has kernel \(W(R)=1\)
by Steinberg's theorem \citebyparen[Chapter~3]{ExcDM}.
Consequently, \(|W_s|\mid3\). By \citeby[Theorem~6.8]{ExcDLTrace} and
\citeby[Theorem~6.11]{IsaacsCT}, \(\chi,\psi\) are irreducible. Their degrees
\(|X:T|_{r'}\) and \(|M:T|\)
are prime to \(\ell\), since \(O_\ell(T)\in\Syl_\ell(X)\).
Take \(J=\Aut(X)_{P,\chi}=\Aut(X)_{P,\psi}\), \(A=X\rtimes J\),
\(C=M\rtimes J\), and \(B=C_\theta\). Then, \(C=MB\), \(A=XB\)
and \(B\cap M=T\), since \(W_s^\gamma=1\).
The group \(C_A(X)\) lies in \(B\) by Proposition~\ref{exc:e6-free-central}.

Suppose the projection of \(B\) to the field and graph group \(\langle F_r,\gamma\rangle\) contains \(\gamma\).
Its action on \(s\) in the marked torus is \(g=w\gamma\) with
\(w\in W^\gamma\) and \(g(s)=s\). Thus, \(g^2\in W_s^\gamma=1\).
Put \(\mathcal O=\{W\cdot tz:z\in Z_3\}\). By \citeby[proof of Proposition~10.6, Case~2]{FeitMS}, choose a \(\gamma\)-fixed orbit \(O\in\mathcal O\) with closed-alcove representative \(t_0\). Thus, \(\gamma(t_0)=t_0\).
Choose \(v\in W\) taking the image of \(t_0\) to \(s\).
Then, \(h=v\gamma v^{-1}\) fixes \(s\) and the chamber \(v(\Phi^+)\). Thus, \(g,h\) are in the nonidentity coset of
\(W_s\rtimes\langle h\rangle\) and have order \(2\).
Since \(|W_s|\) is odd, Sylow conjugacy gives \(g=h^a\) for some \(a\in W_s\).
Consequently, \(g\) fixes the conjugate chamber through \(\mathbf T^*\).

Take \(\mathbf G^f\) as in \citeby[proofs of Proposition~4.17, Step~4, and Lemma~4.19]{FeitMS},
with shift \(u\) and Frobenius \(\widehat F=u^{-1}\operatorname{diag}(F_r)\).
Since \(X\) is split, \(u^f=1\) and the graph \(\gamma\) acts on each coordinate.
Write \(\mathbf T_0\) for the torus in \(X=\mathbf G^F\)
and put \(\mathbf Q=\prod_iF_r^i(\mathbf T_0)\).
A lift of \(b\in B\) acts as \(\operatorname{Int}(\tilde x)u^j\gamma^e\)
on \(\mathbf G^f\), with \(\tilde x\in(\widetilde{\mathbf G}^f)^{\widehat F}\).
Thus, \(Z(\widetilde X)\) acts trivially. In the coordinate stabilizer \(B_i\) at \(i\), the shift is \(u^0\).
If \(\gamma^e=1\), the Weyl coordinate lies in \(W_s^\gamma=1\).
If \(\gamma^e=\gamma\), the chamber action is that of \(g_i=F_r^i g F_r^{-i}\).
Thus, choose a chamber \(C_i^+\) fixed by \(B_i\).
The translates \(b(C_i^+)\), for \(b\in B\), depend only on \(b(i)\).
Consequently, the product Borel has \(B\)-stable radical \(U\).

Use the construction in the proof of Proposition~\ref{exc:e6-free-central}: put
\(D_B=A\times_J B\), \(D_C=A\times_J C\), and
\(C_0=\{(c,c):c\in C_A(X)\}\); take the right \(\theta^\vee\)-Euler character \(\Xi_B\) of \(Y_U\), and \(\Xi=\operatorname{Ind}_{D_B}^{D_C}\Xi_B\).
The same algebraic action kills \(C_0\), which is normal in \(D_C\), so \(\Xi\) is inflated from \(D_C/C_0\).
For \(V=\prod_iF_r^i(R_u(\mathbf B_0))\), with \(\mathbf B_0\) through \(\mathbf T_0\), let \(s_\Pi\) be dual to \(\theta\) on \(\mathbf Q^{\widehat F}\).
The needed radical condition follows from \(R=\varnothing\):
\(C_{U^*}(s_\Pi)=C_{V^*}(s_\Pi)=1\).
Thus \citeby[Corollary~6.5 and Remark~6.7]{BDR} compares the radicals, and coordinate \(0\) in \citeby[proof of Lemma~4.19, Step~3]{FeitMS}, followed by induction as in that proof, gives
\(\Xi|_{X\times M}=\pm\chi\boxtimes\psi^\vee\).
Both central characters are \(\theta|_{Z(X)}\).

For a joint stabilizer \((y,\sigma)\), choose \(m\in M\) so \(z=\operatorname{Int}(m)y\) satisfies \(\theta^{z\sigma}=\theta\). Then \(z\) normalizes \(B\), the radicals \(U,U^z\) are \(B\)-stable with equal variety dimensions, and
\(C_{U^*}(s_\Pi)=C_{(U^z)^*}(s_\Pi)=1\).
The full-series and right \(\theta^\vee\)-projectors return, so Lemma~\ref{exc:six-equivariant-radicals} gives \(\Xi_B^{z\sigma}=\Xi_B\).
The correction is conjugation by \((c_m,c_m)\in D_C\), with \(c_m=(1,\operatorname{Int}(m))\), as in Proposition~\ref{exc:e6-free-central}; hence \(\Xi^{y\sigma}=\Xi\).
Apply Proposition~\ref{exc:bridge} with the sign giving coefficient \(1\), then Corollary~\ref{exc:projective}, to obtain \(\succeq_c\) with common kernel \(C_0\).
\end{proof}

\begin{proposition}[Rank-one factors]
\label{exc:six-split-lines}\leavevmode\hypertarget{work-E6T61}{}
Suppose that
\(R=A_1^a\) and \(W_s^\gamma=W(R)^\gamma\).
 Then, all matched \(\ell'\)-pairs
\((\chi,\psi)\) satisfy \(\succeq_c\) on \(X,M\), including when
\(\gamma\) permutes the factors of \(R\).
\end{proposition}
\begin{proof}
Let \(D_R=(W_s)_{R^+}\). Then, \(W_s=W(R)\rtimes D_R\)
since \(W(R)\) acts simply transitively on \(\{wR^+:w\in W(R)\}\).
The map \(w\mapsto w(t)t^{-1}\) has kernel \(W(R)\) by Steinberg's theorem \citebyparen[Chapter~3]{ExcDM},
so \(|D_R|\mid3\).
\(D_R\) is \(\gamma\)-stable and \(D_R^\gamma=1\).
Take an extension \(\widetilde\theta\) on the regular torus \(\widetilde T\)
of Theorem~\ref{exc:six-longest-descent}, with dual lift \(\tilde s\).
If a twist by \(\nu\in\Irr(\widetilde X/X)\) fixes \(\mathcal E(\widetilde X,\tilde s)\),
its dual translation \(\tilde sz\) is conjugate to \(\tilde s\) for a rational central \(z\)
by \citeby[Fact~2.29]{ExcAMDual}.
Thus, \(z\in Z_3\), since conjugation fixes the quotient
\(\widetilde{\mathbf G}^*/[\widetilde{\mathbf G}^*,\widetilde{\mathbf G}^*]\).
Its coset in \(W_s/W(R)\) is fixed by \(\gamma\), by rationality of \(z\).
Since \(D_R^\gamma=1\), \(z=1\).
Consequently, restriction of \(\mathcal E(\widetilde X,\tilde s)\) to \(X\)
is irreducible and each \(\chi\) has one parent \(\tilde\chi\in\mathcal E(\widetilde X,\tilde s)\)
by \citeby[Fact~2.29 and Theorem~2.35]{ExcAMDual} and \citeby[Corollary~11.22]{IsaacsCT}.
By \citeby[Theorem~2.1(1)]{SpinSFTV}, the coefficient at \(\tilde\chi\)
in \(R_{\widetilde{\mathbf T}}^{\widetilde X}(\widetilde\theta)\) factors over the
\(\gamma\)-orbits on \(R\), up to sign. Each coefficient at
\(1,\operatorname{St}\) is \(\pm1\)
by \citeby[\S13.8]{ExcCarter}. After restriction to \(X\), \(|\langle R_{\mathbf T}^X(\theta),\chi\rangle|=1\).
Locally, take \(U_R=i_R(V_R^{\delta_R})\) from Proposition~\ref{exc:six-longest-extension}.
Then, \(\Lambda(\widetilde\theta)|_{U_R}=1\),
also on exchanged factors \(R_i,R_{\gamma(i)}\).
Thus, \(\Lambda(\theta)=\Lambda(\widetilde\theta)|_{M_\theta}\) is trivial on \(U_R\).
\(W(R)^\gamma\) is generated by the products \(\prod_{i\in O}s_i\)
over the orbits \(O\) of \(\gamma\) on the \(A_1\) factors.
Thus, its labels \(\eta\) are linear. The source on \(M_\theta\) is \(\Lambda(\theta)\eta\), and
\(\langle\operatorname{Ind}_T^M\theta,\psi\rangle=1\) by \citeby[Lemma~5.2]{IsaacsCT}.

We now take \(A,C,J\) from Proposition~\ref{exc:six-split-free} and put \(B=C_{\theta,R^+}\).
Since \(\gamma\) fixes \(R^+\) and its transport \(R_1^+\), the unique \(w\in W(R)\) with \(R_1^+\mapsto R^+\) is \(\gamma\)-fixed.
Thus, \(B\to J\) is onto and \(B\cap M=T\), since \(D_R^\gamma=1\).
Therefore, the mixed correction \(z=\operatorname{Int}(m)y\) can be chosen
with \(\theta^{z\sigma}=\theta\) and \(z(R^+)=R^+\).
If \(\gamma\) lies in the image of \(B\), it acts by \(g=w\gamma\) with \(g(s)=s\),
\(g(R^+)=R^+\), and \(g^2\in D_R^\gamma=1\).
Take the geometric chamber involution \(h\) as in Proposition~\ref{exc:six-split-free}.
Conjugate \(h\) and its chamber by \(W(R)\) so the chamber induces \(R^+\).
Thus, \(g,h\) differ by \(D_R\), and they are conjugate by \(D_R\)
since \(|D_R|\) is odd. Consequently, \(g\) fixes a chamber that induces \(R^+\).
Thus, choose a \(B_i\)-fixed chamber that induces \(F_r^i(R^+)\).
If the graph image is \(1\), \(B_i\) acts trivially on chambers through \(F_r^i(\mathbf T_0)\). Thus, propagation under \(B\) gives a \(B\)-stable radical \(U\)
with \(F_r^i(R^+)\) on each coordinate \(i\).

Take \(D_B,D_C,C_0,\Xi_B,\Xi\) from Proposition~\ref{exc:six-split-free}
for this \(B,U\). \(C_0\le\ker\Xi\), since \(C_A(X)\le B\) acts trivially on \(Y_U\).
Take \(V=\prod_i F_r^i(R_u(\mathbf B_0))\) for \(\mathbf B_0\) that induces \(R^+\).
Then, \(C_{U^*}(s_\Pi)=C_{V^*}(s_\Pi)=\prod_i F_r^i(U_{R^+}^*)\),
where \(U_{R^+}^*=\langle U_\alpha^*:\alpha\in R^+\rangle\).
Similarly, \(C_{U^*}(s_\Pi)=C_{(U^z)^*}(s_\Pi)\),
since \(z\) takes \(F_r^i(R^+)\) to \(F_r^{z(i)}(R^+)\).
By \citeby[Corollary~6.5 and Remark~6.7]{BDR}, we obtain the restriction on \(X\times T\) from \(V\), and
Lemma~\ref{exc:six-equivariant-radicals} gives \(\Xi_B^{z\sigma}=\Xi_B\)
for \(U,U^z\) as in Proposition~\ref{exc:six-split-free}.
Consequently, \(\Xi|_{X\times M}=\delta R_{\mathbf
T}^X(\theta)\boxtimes(\operatorname{Ind}_T^M\theta)^\vee\), and \(\Xi^{y\sigma}=\Xi\).
Since its coefficient at \(\chi\boxtimes\psi^\vee\) is \(\pm1\),
Proposition~\ref{exc:bridge} and Corollary~\ref{exc:projective}
give \(\succeq_c\) on the original \(M=N_X(P)\).
\end{proof}

\subsectionanchor{exc:six-split-cubic-section}
\begin{lemma}[Rational cubic lifts]
\label{exc:six-split-cubic-lift}\leavevmode\hypertarget{work-E6T62}{}
Suppose that \(D_R=(W_s)_{R^+}\) contains \(1\ne c\in W^\gamma\).
Then, \(q\equiv1\bmod3\). Each lift \(t\in\mathbf T_{\rm sc}^*\) obeys \(F'^*(t)=t\), and these
lifts form one \(\langle c\rangle\)-orbit.
Consequently, the characters in \(\mathcal E(X,s)\) are trivial on \(Z(X)\).
\end{lemma}
\begin{proof}
By the lift commutator in \citeby[proof of Proposition~10.9, Step~1]{FeitMS},
\(c(t)=zt\) for \(1\ne z\in Z_3\), independent of \(t\).
Since \(c\) is rational, \(F'^*(z)=z\). The split Frobenius acts by \(z\mapsto z^q\) on \(Z_3\),
so \(q\equiv1\bmod3\).
Conversely, in this congruence the injection \(D_R\to Z_3\)
is Frobenius equivariant and \(F'^*|_{Z_3}=1\).
Thus, if \(D_R\ne1\), then \(D_R^\gamma=D_R\cong C_3\).
In characteristic \(3\) the group \(Z_3\) of geometric points is \(1\).

Let \(V^-\) be the \((-1)\)-eigenspace of \(\gamma\) on
\(X_*(\mathbf T_{\rm sc}^*)\otimes\Q\), of dimension \(2\).
If \(c|_{V^-}=1\), then \((c-1)(V^-+V^+)\subseteq V^+\),
since \(c\gamma=\gamma c\), where \(V^+\) is the fixed space.
Thus, \(\gamma\) fixes \(\operatorname{im}(c-1)\) pointwise on \(\mathbf T_{\rm sc}^*\).
But \(z=c(t)t^{-1}\) belongs to that torus and \(\gamma(z)=z^{-1}\).
Consequently, \(c|_{V^-}\) has order \(3\) with no fixed vector.
The norm \(N_c=1+c+c^2\) satisfies \(N_c(V^-+V^+)\subseteq V^+\).
Thus, \(\gamma\) fixes \(\operatorname{im}N_c\) pointwise, and
\(t\,c(t)c^2(t)=t^3\) gives \(\gamma(t^3)=t^3\).
Since \(s^3\) is rational for \(-q\gamma\), \(t^{3(q+1)}\in Z_3\).
\(t^{3(q+1)}\) is fixed by \(\gamma\), so \(t^{3(q+1)}=1\).

Write \(t=t_{3'}t_3\) for its primary decomposition.
Then, \(t_{3'}\) is a power of \(t^3\) of order dividing \(q+1\),
so \(F'^*(t_{3'})=t_{3'}\). Also, \(|t_3|\mid3\) since \(3\nmid q+1\).
The projection \(s_3\) of \(t_3\) satisfies \(\gamma(s_3)=s_3^{-1}\)
because \(q\equiv1\bmod3\) and \(F'^*(s_3)=s_3\).
Thus, \(\gamma(t_3)t_3\in Z_3\) is fixed by \(\gamma\), and so is \(1\).
Consequently, \(F'^*(t)=t\). The powers of \(c\) give the three lifts
\(t,zt,z^2t\). Thus, by \citeby[proof of Proposition~10.9, Step~1]{FeitMS}, the central character on \(Z(X)\) is \(1_{Z(X)}\).
\end{proof}

Put \(S=X/Z(X)\), \(D=\mathbf G_{\mathrm{ad}}^{F'}\),
\(M_D=N_D(\mathbf T_{\mathrm{ad}})\), and \(M_S=M/Z(X)\).
By Lang's theorem on \(\mathbf T\), \(M_D/M_S\cong D/S\cong C_3\)
as in Theorem~\ref{exc:six-longest-descent}.
Consequently, \(\chi\) has scalar \(1\) on \(Z(X)\) by Lemma~\ref{exc:six-split-cubic-lift}.
Thus, \(\psi\) also has scalar \(1\) there by Theorem~\ref{exc:six-longest-descent}.
We view \(\chi,\psi\) on \(S,M_S\).
Suppose that \(R=A_1^a\), allowing \(a=0\).
An adjoint parent \(\rho\) at \(t\) has labels \(1,\operatorname{St}\)
on the rational factors of \(R=A_1^a\). Its twists by \(\Irr(D/S)\)
translate \(t\) by \(Z_3\) by \citeby[proof of Proposition~10.9, Step~1]{FeitMS}.
Thus, the correction \(c^{-1}\) for \(zt\) permutes the labels of \(\rho\) by the formula in
\citeby[Theorem~2.1(1)]{SpinSFTV}. On \(M_D\), we let \(\vartheta\) be dual to \(t\).
By Proposition~\ref{exc:six-longest-extension}, the map \(\Lambda\)
is equivariant and the twists of \(\Lambda(\vartheta)\eta\)
act on the Weyl label \(\eta\) by \(c^{-1}\) for the translation by \(z\).
Thus, under \(\Omega\), we find that the \(D/S\)-orbits on characters of \(S,M_S\) have equal sizes.
By \citeby[Theorem~6.11 and Corollaries~6.17 and~11.22]{IsaacsCT},
if \(c\) fixes the label, \(\rho|_S\) has three constituents
of multiplicity \(1\). Otherwise, \(\rho|_S=\chi\) is irreducible
with three parents \(\rho_1,\rho_2,\rho_3\) on \(D\). The restrictions from \(M_D\) to \(M_S\)
satisfy the corresponding formulas.

\begin{proposition}[Descent from invariant parents]
\label{exc:six-split-parents}
Let \((\chi,\psi)\) be matched with \(R=A_1^a\).
If \(c\) fixes its label, then
\((\chi,\psi)\succeq_c.\)
If \(c\) moves the label \(\eta\), suppose that the parents \(\rho,\nu\)
over \(t\) are fixed by
\(J_{\mathrm{mix}}=(\Aut(X)_P\times\mathcal H_\ell)_{(\chi,\psi)}.\)
Then, \((\chi,\psi)\succeq_c\) also in this case.
\end{proposition}
\begin{proof}
If \(c\) fixes the labels, the unique parents \(\rho,\nu\) are fixed by \(J_{\mathrm{mix}}\).
Otherwise, take the two parents \(\rho,\nu\) in the hypothesis.
With \(J=\Aut(X)_{P,\chi}=\Aut(X)_{P,\psi}\), put \(\bar P=PZ(X)/Z(X)\).
By Proposition~\ref{exc:six-split-free}, \(J\) normalizes
\(\mathbf T_{\mathrm{ad}}=C_{\mathbf G_{\mathrm{ad}}}(\bar P)^\circ\)
and so \(M_D\).
With \(A_D=D\rtimes J\) and \(C_D=M_D\rtimes J\), we put
\(B_D=(C_D)_{\vartheta,R^+}\). The centralizer of \(t\) is connected
by Steinberg's theorem \citebyparen[Chapter~3]{ExcDM}, so \(W_t=W(R)\).
Consequently, \(B_D\to J\) is onto and \(B_D\cap M_D=T_D\),
where \(T_D=\mathbf T_{\mathrm{ad}}^{F'}\). By Proposition~\ref{exc:six-split-lines}, the alcove
of \(t\) gives a graph chamber for \(B_D\).
The torus coefficient at \(\rho\) is \(\pm1\), and the Weyl label of \(\nu\)
is linear, by Proposition~\ref{exc:six-split-lines}.
If \(R=\varnothing\), Proposition~\ref{exc:six-split-free} gives the corresponding coefficients on \(D,M_D\).
Thus, the fibre product \(A_D\times_J C_D\) has the extension \(V_D\)
of \(\rho\boxtimes\nu^\vee\) from Proposition~\ref{exc:bridge}. \(J_{\mathrm{mix}}\) fixes \(V_D\), and
\(\{(a,a):a\in C_{A_D}(D)\}\le\ker V_D\).

Restrict \(V_D\) to \((S\times M_S)\rtimes J\). The base constituent
\(\chi\boxtimes\psi^\vee\) has multiplicity \(1\), so the \(\chi\boxtimes\psi^\vee\)-space
affords the extension \(V_S\) fixed by the mixed stabilizer.
If \(c\) moves the labels, \(V_D|_{S\times M_S}\) is irreducible.
For \((s_0,j)\in C_{S\rtimes J}(S)\), the automorphism
\(\operatorname{Int}(s_0)j\) of \(D\) is trivial on \(S\).
Its discrepancies \(d^{-1}\operatorname{Int}(s_0)j(d)\) for \(d\in D\)
centralize \(S\). Since \(C_D(S)=1\), the automorphism \(\operatorname{Int}(s_0)j\) is trivial
on \(D\). Thus, the diagonal centralizer on \(S,M_S\)
acts trivially on \(V_S\) through \(V_D\).
Inflation along \(X\to S\) and \(M\to M_S\) gives \(V_X\),
with \(Z(X)\) acting trivially. By Corollary~\ref{exc:projective}, we obtain \(\succeq_c\) on \(X,M\).
\end{proof}

\begin{proposition}[Fixed parents for moving labels]
\label{exc:six-split-moving}\leavevmode\hypertarget{work-E6T63}{}
Suppose that
\(R=A_1^a\) and \(D_R^\gamma\cong C_3\).
Then, every moving pair \((\chi,\psi)\) has parents \(\rho,\nu\)
in the series of \(t\) as in {\rm Proposition~\ref{exc:six-split-parents}}.
\end{proposition}
\begin{proof}
By Lemma~\ref{exc:six-split-cubic-lift}, \(c(t_3)=zt_3\) and \(|t_3|=3\).
Let \(\mathbf T^-=(1-\gamma)(\mathbf T_{\rm sc}^*)\). Since \((1-\gamma)(t_3)=t_3^2\), \(t_3\in\mathbf T^-\).
\(t_3\) and \(z\) are independent, since \(W\) fixes \(Z_3\)
and \(c(t_3)\ne t_3\).
Thus, \(c\) moves the line \(L=\langle t_3\rangle\) in \(\mathbf T^-[3]\).
The roots \(\alpha=\gamma(\alpha)\) form the long \(D_4\) in \(F_4\)
by \citeby[proof of Proposition~10.6]{FeitMS}.
Hence, their group \(W(D_4)\) acts trivially on \(V^-\) and has index \(6\)
in \(W^\gamma\). Let \(u=\alpha_1-\alpha_6\) and \(v=\alpha_3-\alpha_5\)
be a basis for \(V^-\). The products \(s_1s_6,s_3s_5\) act by
\((u,v)\mapsto(-u,v+u)\) and \((u,v)\mapsto(u+v,-v)\), respectively. Thus, their images generate
\(\mathfrak S_3\) on \(V^-\).
Consequently, \(W(D_4)\) is the kernel on \(V^-\) and on \(\mathbf T^-\).
The quotient of order \(6\) has a unique subgroup of order \(3\), generated
by the image of \(c\). Since \(c(L)\ne L\), the stabilizer of \(L\) in
this quotient has order dividing \(2\).

A moving label has a \(c\)-cycle \(O\) of three factors of \(R=A_1^a\).
The rotation \(\omega\) of Lemma~\ref{exc:six-negative-triangle-levi} has triple orbits
\(\{0,1,6\}\) and \(\{2,3,5\}\) cannot both occur in \(R=A_1^a\),
since \(0\) and \(2\) are adjacent. Thus, \(W(R)\) transports this unique \(O\) to the based system \(R^+\).
Since \(\gamma c=c\gamma\) and \(O\) is unique, \(\gamma(O)=O\).
Thus, the involution \(\gamma\) fixes each root \(\alpha\in O\).
Consequently, the lines \(\mathcal U=\{\Q\alpha:\alpha\in O\}\) lie in the long \(D_4\).
An element \(x\in W(D_4)\) of order \(3\) has permutation part conjugate to \((123)\).
It fixes no support \(I=\{i,j\}\) of the roots \(\pm e_i\pm e_j\).
Therefore, if \(x\) stabilizes \(\mathcal U\), their supports form a \(3\)-cycle.
The two support orbits of \((123)\) are
\(\{\{1,2\},\{2,3\},\{1,3\}\}\) and
\(\{\{1,4\},\{2,4\},\{3,4\}\}\).
Thus, the supports \(I,J\) in one orbit satisfy \(|I\cap J|=1\) if \(I\ne J\),
so the corresponding roots \(\alpha,\beta\) have \((\alpha,\beta)=\pm1\).
Since \(\mathcal U\) is orthogonal, \(W(D_4)_{\mathcal U}\) is a \(2\)-group.
Put \(K_0=\{w\in W^\gamma:w(\mathcal U)=\mathcal U,\ w(L)=L\}\).
Consequently, \(K_0\) is a \(2\)-group, since its kernel \(W(D_4)_{\mathcal U}\)
and its image in \((W^\gamma/W(D_4))_L\) are \(2\)-groups.

Given \((y,\sigma)\in J_{\mathrm{mix}}\), write \(y=de\), where \(d\in M_D\)
acts by conjugation and \(e\in\langle\Phi,\gamma\rangle\) in the marked coordinates. Thus, \(d\)
fixes the characters of \(D,M_D\).
Since \(F'^*(t)=t\), \(\gamma(t)=t^{-q}\).
Thus, \((e,\sigma)\) takes \(t\) to \(t^k\) for \(\gcd(k,|t|)=1\).
As \(\psi^{y\sigma}=\psi\), Clifford theory gives \(s^k\in W^\gamma s\).
Consequently, a correction \(w_1\in W^\gamma\) acts by \(s^k\mapsto s\).
A power \(c^i\) then acts by \(w_1(t^k)\mapsto t\).
Finally, a unique \(w_2\in W(R)^\gamma\) restores \(R^+\).
Thus, \(w=w_2c^iw_1\) fixes \(L\) since \(w(t_3^k)=t_3\).
\(W_{s^k}=W_s\), and \(w\) fixes \(R^+\), so it normalizes \(D_R\).
Hence, \(w(\mathcal U)=\mathcal U\) and \(w\in K_0\).

The field and coefficient actions on \(R_i=A_1\) fix \(1,\operatorname{St}\).
Thus, the parent permutation at \(t\)
is the action of \(w\in K_0\) on \(\mathcal U\), by the torus coefficients
for \(\rho\) and \(\Lambda(\vartheta)\) for \(\nu\).
The image \(K_1\) of \(K_0\) on \(\mathcal U\) is a \(2\)-group in \(\mathfrak S_3\).
Consequently, \(K_1\) fixes a line \(U_0\in\mathcal U\).
In a moving binary word \((\eta_U)_{U\in\mathcal U}\), the singleton label is \(\eta^\dagger\).
Thus, set \(\eta_{U_0}=\eta^\dagger\) and keep \(\eta_{U_4}\) if a fourth line \(U_4\) exists.
Consequently, its parents \(\rho,\nu\) are fixed by \(J_{\mathrm{mix}}\),
and Proposition~\ref{exc:six-split-parents} gives \(\succeq_c\).
\end{proof}

If \(R=D_4\) and \(c\) has diagram order \(3\), we have that their diagram permutations \(\bar c,\bar\gamma\) satisfy \(\bar c\bar\gamma=\bar\gamma\bar c\) in \(\mathfrak S_3\).
Thus, the involution \(\gamma\) has trivial diagram action on \(R\).
Thus, \(R\) is the long \(D_4\) of the fold.
The kernel \(W(D_4)\) on \(V^-\) has trivial based stabilizer for \(R\).
Consequently, the group fixing \(R^+\) and the line \(L=\langle t_3\rangle\)
embeds into \((W^\gamma/W(D_4))_L\) of order at most \(2\).
If \(R=A_2^3\), a rational \(c\) permutes its three factors.
Since \(\gamma c=c\gamma\), the involution \(\gamma\) fixes each factor \(R_i\). The lattice \((1-\gamma)\mathbb Z\Phi\) is generated by \(\alpha_1-\alpha_6,\alpha_3-\alpha_5\); its vectors have squared norm \(4(a^2-ab+b^2)\), \(a,b\in\mathbb Z\). Thus its norms are divisible by \(4\), whereas \(\|\alpha-\beta\|^2=6\) for adjacent simple roots \(\alpha,\beta\).
Hence, \(\gamma\) fixes all six based roots of \(R\),
contrary to \(\dim V^+=4\).

\subsectionanchor{exc:six-split-orthogonal-section}
\begin{proposition}[The \(D_4\) triality case]
\label{exc:six-split-triality}\leavevmode\hypertarget{work-E6T64}{}
Suppose that \(C=C_{\mathbf G^*}(s)\) has \(R=D_4\) and
\(C/C^\circ\cong C_3.\)
Then, each matched \(\ell'\)-pair \((\chi,\psi)\) satisfies \(\succeq_c\)
on \(M=N_X(P)\) for both Frobenius actions on \(C/C^\circ\).
\end{proposition}
\begin{proof}
By \citeby[(10.23)]{FeitMS}, the lift \(t\) of the triality element \(s\) and its translates
\(tz\) for \(z\in Z_3\) have order \(3\). Thus, \(r\ne3\).
If \(q\equiv1\bmod3\), choose the rational lift \(t\) of Lemma~\ref{exc:six-split-cubic-lift}.
If \(q\equiv-1\bmod3\), \(F'^*\) inverts \(Z_3\), so each rational \(s\)
has a unique rational lift \(t\). Thus, for \(q\equiv-1\bmod3\) the isogeny gives \(D\cong X\) and \(M_D\cong M\).
The full centralizer of \(t\) is the connected Levi \(\mathbf K^*\)
of type \(D_4\) with centre of dimension \(2\), as in \citeby[proof of Proposition~10.9]{FeitMS}.
Consequently, we set \(K=\mathbf K^{F'}\) on the primal side.

Put \(J_{\mathrm{mix}}=(\Aut(X)_P\times\mathcal H_\ell)_{(\chi,\psi)}\).
Suppose \(q\equiv1\bmod3\). If triality fixes the label \(\eta\), Clifford theory gives unique parents \(\rho,\nu\)
over \(\chi,\psi\) on \(S,M_S\). Otherwise, we put \(\Gamma_t=(W^\gamma)_{R^+,\langle t_3\rangle}\).
Then, \(\Gamma_t\)
has order at most \(2\) by the \(D_4\) case after Proposition~\ref{exc:six-split-moving}.
Each unipotent \(\tau\) of \(D_4(q)\) is rational and fixed by \(F_r\)
by \citeby[proof of Proposition~10.9, Steps~3--4]{FeitMS}. Consequently, after correction to fix
\(t,R^+\) as in Proposition~\ref{exc:six-split-moving},
\(J_{\mathrm{mix}}\) acts on the parents on \(D,M_D\) through \(\Gamma_t\).
Consequently, the images on \(\{\rho_i\}\) and \(\{\nu_i\}\) are \(2\)-groups.
Thus, we choose \(\rho,\nu\) fixed by \(J_{\mathrm{mix}}\) as in Proposition~\ref{exc:six-split-moving}.
If \(q\equiv-1\bmod3\), we set \(\rho=\chi,\nu=\psi\) under \(D\cong X\) and \(M_D\cong M\).
Write \(J=\Aut(X)_{P,\chi}=\Aut(X)_{P,\psi}\) and \(B=(M_D\rtimes J)_\vartheta\),
with \(\vartheta\) dual to \(t\).
Since \(\nu\) is \(J\)-invariant, \(B\to J\) is onto and
\(B\cap M_D=N_{\mathbf K}(\mathbf T_{\rm ad})^{F'}\).

If \(b\in B\) has field part \(1\) and graph part \(\gamma\),
choose a rational correction \(w\) with \(w\gamma(t)=t\) and \(w\gamma(R^+)=R^+\),
as in Proposition~\ref{exc:six-split-lines}. Thus, \(g=w\gamma\) satisfies \(g^2=1\),
since \(g^2\) is based and lies in \(W_t=W(R)\).
Let \(\mathbf A=Z(\mathbf K^*)^\circ_{\rm red}\).
The component group of \(Z(\mathbf K^*)\) has exponent dividing \(2\)
by the centre of the \(D_4\) derived group, so \(t\in\mathbf A\).
Consequently, the norm \(a\mapsto a\,g(a)\) from \(\mathbf A\)
has image in \((\mathbf A^g)^\circ_{\rm red}\) containing \(t^2\),
and so also \(t\). Thus, \(C_{\mathbf G^{*\mathrm{sc}}}((\mathbf A^g)^\circ_{\rm red})=\mathbf K^*\).
A generic integral cocharacter \(v\) of \((\mathbf A^g)^\circ_{\rm red}\)
gives a \(g\)-stable parabolic with Levi \(\mathbf K^*\).
The invariant pairing takes \(v\) to a cocharacter \(v^\vee\) of \(\mathbf T_{\rm ad}\)
after clearing denominators, with parabolic \(\mathbf P\) of Levi \(\mathbf K\).
If the coordinate stabilizer \(B_i\) has graph image \(1\),
any parabolic \(\mathbf P\) of Levi \(\mathbf K\) suffices.

Write \(\delta_R=\gamma|_{R^+}\) for the based action.
Since \(-1\in W(D_4)\), the based action of \(-q\gamma\) is \(\delta_R\).
If \(q\equiv1\bmod3\), \(\delta_R=1\) and the adjoint factor \(A_0\)
has type \(D_4(q)\). If \(q\equiv-1\bmod3\), \(\gamma\) inverts \(c\) in \(D_R\)
by \citeby[proof of Proposition~10.9, Step~1]{FeitMS}. Thus, \(\delta_R\) is a transposition
on the \(D_4\) diagram and \(A_0\) has type \({}^2D_4(q)\).
Thus, the based Weyl maps in \(W^\gamma\) satisfy \(w\delta_R=\delta_Rw\) for \(w\in W^\gamma\),
whose action on \(A_0\) is a field power modulo \(\operatorname{Inn}(A_0)\).

By \citeby[(10.5)]{FeitMS}, \(\rho=\varepsilon R_{\mathbf K}^D(\lambda\tau_K)\),
where \(\lambda\) is linear on \(K\) and dual to \(t\), and \(\tau_K=\tau\circ j_K\)
for the adjoint map \(j_K\colon K\to A_0\).
Since \(\rho(1)/\chi(1)\in\{1,3\}\) by Clifford theory, \(\ell\nmid\tau(1)\) by the degree formula.
By \citeby[proof of Proposition~8.5]{RSST} with \(d=2\), choose \(\widehat\tau\) with values in \(\Q_\ell\) on the pinned inertia \(A_0 E_\tau\).
The rational graph restriction on \(A_0\Gamma_\tau\) in split \(D_4\)
is from \citeby[Theorem~3]{SpinDuMa}, with \(\Gamma_\tau\) the cyclic graph image on \(\tau\).
Locally in split \(D_4\), the diagram image \(D_\eta\) has order \(1\) or \(2\).
Thus, \(\eta\) has a rational extension \(\widehat\eta\)
by Proposition~\ref{exc:six-negative-d-compare}, with \(W(D_4)\rtimes D_\eta=W(B_4)\)
if \(|D_\eta|=2\). In \({}^2D_4\), the transposition \(\delta_R\)
acts trivially on \(W(R)^\gamma=W(B_3)\). Indeed, for a rational Weyl map \(w\),
the \(W(R)\) part and the based part are \(\gamma\)-fixed by uniqueness.
On \(W(R)^\gamma\) the pinned field maps act as \(1\).

Set \(D_\lambda=(KB)/\ker\lambda\) and \(\Lambda\) from Proposition~\ref{exc:e6-central-pullback}.
For \((y,\sigma)\in J_{\mathrm{mix}}\), choose a correction \(m_D\in M_D\)
on \(\vartheta,R^+\). Since \(M_D=M_ST_D\) for \(T_D=\mathbf T_{\rm ad}^{F'}\) by Lang's theorem,
and \(T_D\) acts trivially on \(\vartheta,R^+\), we may take \(m_D\in M_S\).
Thus, \(z=\operatorname{Int}(m_D)y\) has \(\vartheta^{z\sigma}=\vartheta\)
and \(z(R^+)=R^+\), and \(\Lambda^{z\sigma}=\Lambda\).
\(z\) acts by conjugation in \(A_0 E_\tau\) and in the Weyl inertia of \(\eta\).
Thus, \(\widehat\tau^{z\sigma}=\widehat\tau\) and \(\widehat\eta^{z\sigma}=\widehat\eta\),
since their values are in \(\Q_\ell\). Consequently, the sources
\(\Lambda\widehat\tau,\Lambda\widehat\eta\) are fixed under \(z\sigma\).

On \(\mathbf G^f\), a return \(b\in B_i\) with field and graph parts \(1\) acts through \(\mathbf K\).
A graph return acts through \(\mathbf K g\). Thus, propagation of \(\mathbf P\)
as in Proposition~\ref{exc:six-split-free} gives the \(B\)-stable radical \(U\).
Since \(C_{\mathbf G^{*\mathrm{sc}}}(t)=\mathbf K^*\),
\(C_{U^*}(t_\Pi)=C_{(U^z)^*}(t_\Pi)=1\).
Consequently, the section \(J\to D_\lambda\) gives \(\succeq_c\) by
Proposition~\ref{exc:e6-central-pullback}, with source scalar \(\Lambda\).
The product extension of \(\rho\boxtimes\nu^\vee\) has scalar \(1\)
on the diagonal centralizer \(C_0\) since the two scalars \(\Lambda(c,d)\) cancel. Thus,
restriction to \(S,M_S\) and inflation to \(X,M\)
as in Proposition~\ref{exc:six-split-parents} give \(\succeq_c\).
\end{proof}

\begin{proposition}[Connected \(D\)-centralizers]
\label{exc:six-split-orthogonal}\leavevmode\hypertarget{work-E6T65}{}
If \(C_{\mathbf G^*}(s)\) is connected and \(R\) has a \(D\)-component,
then each matched \(\ell'\)-pair \((\chi,\psi)\) satisfies \(\succeq_c\)
with its central scalar on \(Z(X)\).
\end{proposition}
\begin{proof}
By Lemma~\ref{exc:six-negative-d-wall}, \(R=D_4\) or \(D_5\) and
\(C_{\mathbf G^*}(s)=\mathbf K^*\) is a proper Levi through \(\mathbf T^*\).
Thus, set \(K=\mathbf K^{F'}\le X\) with the linear character \(\lambda\) dual to \(s\).
With \(J=\Aut(X)_{P,\chi}\), put \(B=(M\rtimes J)_\theta\).
If \(B_i\) has graph image \(1\), take any \(\mathbf P\) with Levi \(\mathbf K\).
Otherwise, \citeby[proof of Proposition~10.6, Case~2]{FeitMS} gives
a \(\gamma\)-fixed orbit in \(\{W\cdot tz:z\in Z_3\}\), with
a \(\gamma\)-fixed alcove representative \(t_0\).
Take \(h=v\gamma v^{-1}\) for the transport \(v\in W\) to \(s\).
The rational correction \(g=w\gamma\) differs from \(h\) by \(W(R)\),
since \(W_s=W(R)\). Thus, a parabolic \(\mathbf P\) of Levi \(\mathbf K\)
fixed by \(h\) is fixed by \(g\).
If \(R=D_4\), take the transport of \(\mathbf P_{\{2,3,4,5\}}\).
If \(R=D_5\), the complement \(I=\{1,6\}\) has coordinates \(1/2,1/2\).
Thus, \(|s|=2\) and \(q\) is odd.
By \citeby[proof of Proposition~10.6, Case~2]{FeitMS}, the opposite parabolics
\(\mathbf P_\pm\) of Levi \(\mathbf K\) are rational and \(g(\mathbf P_\pm)=\mathbf P_\mp\).
Indeed, the class of \(s\) is rationally unique by connectedness of \(C_{\mathbf G^*}(s)\).
Let \(\delta_R\) be the based action of \(\gamma\) on \(R\).
If \(R=D_4\), based rational Weyl returns of powers \(s^a\) are unique
since \(W_s=W(R)\). If \(w_a\) is the based transporter for \(s^a\), then \(w_{ab}=w_aw_b\)
since \(w_a(s^b)=w_a(s)^b\). Thus, \(w_aw_b=w_bw_a\),
and \(\gamma\) satisfies \(\gamma w=w\gamma\) for \(w\in W^\gamma\).
Their diagram image is abelian in \(\mathfrak S_3\). Hence, it is cyclic.
The factor \(A_0\) is split \(D_4\) or \({}^2D_4\) according as
\(\delta_R\) is trivial or a transposition.
If \(R=D_5\), if \(\delta_R=1\) then \(W(D_5)\le W^\gamma=W(F_4)\),
contrary to \(5\mid |W(D_5)|\) and \(5\nmid |W(F_4)|\).
Thus, \(\delta_R\) exchanges the ends of \(D_5\).
The based action of \(-q\delta_R\) is trivial, since
opposition on \(D_5\) is also that transposition.
Consequently, \(A_0\) is split \(D_5\) and \(W(R)^\gamma=W(B_4)\).

By \citeby[(10.5)]{FeitMS}, the global source is \(\beta=\lambda\tau_K\)
and \(\tau(1)\mid\chi(1)\).
Thus, choose \(\widehat\tau\) on the adjoint inertia \(A_0E_\tau\) as in
Proposition~\ref{exc:six-split-triality}, with \(d=2\).
If \(D_4\) is split, by Proposition~\ref{exc:six-negative-d-compare}, we obtain \(\widehat\eta\) over the cyclic diagram image \(D_\eta\), including \(|D_\eta|=3\).
On \(W(B_3),W(B_4)\), the diagram involution \(\delta_R\) acts as \(1\).
Thus, \(\widehat\eta\) is rational for either folded group \(W(R)^\gamma\).
With \(D_\lambda=(KB)/\ker\lambda\), we choose \(\Lambda\widehat\tau,\Lambda\widehat\eta\)
as in Proposition~\ref{exc:six-split-triality}. For \((y,\sigma)\) fixing \((\chi,\psi)\),
choose \(m\in M\) so \(z=\operatorname{Int}(m)y\) satisfies
\(\theta^{z\sigma}=\theta\) and \(z(R^+)=R^+\).
Then, \((z,\sigma)\) fixes both sources.
If \(B_i\) fixes \(\mathbf P\),
propagation and comparison on \(C_{\mathbf G^*}(s)=\mathbf K^*\)
give \(\succeq_c\) by Proposition~\ref{exc:six-split-triality}.
The common section \(J\to D_\lambda\) gives the same scalar on \(Z(X)\).

Suppose now that \(R=D_5\) and \(g\) exchanges \(\mathbf P_+,\mathbf P_-\).
With \(P_\pm=KU_\pm\), we write \(I_\pm=\operatorname{Ind}_{P_\pm}^X\operatorname{Inf}_{K}^{P_\pm}\beta\).
By \citeby[proof of Proposition~10.6]{FeitMS}, \(I_\pm=\chi\), \(|U_\pm|=q^{16}\), and \(U_\pm\cap P_\mp=1\).
Thus, set \(\widehat A=(X\rtimes J)\times_J D_\lambda\) and \(\widehat L=(KB)\times_J D_\lambda\).
Then, \(\widehat A=X\widehat L\), \(\widehat L\cap X=K\),
and \(C_{\widehat A}(X)\le\widehat L\).
The group \(\widehat L\) permutes \(P_+,P_-\), and the source
\(\widehat\beta=\Lambda\widehat\tau\) is ordinary on \(\widehat L\).
By Lemma~\ref{exc:six-four-rational-opposites} with \(a=q^8\), the source \(\widehat\beta\) gives the ordinary extension \(\widehat\chi\).
Since \(\widehat\beta^{z\sigma}=\widehat\beta\), the source cochain gives \(\widehat\chi^{z\sigma}=\widehat\chi\).
On \(C_{\widehat A}(X)\) its scalar is \(\Lambda(c,d)\).
In particular, \((1,d)\) for \(d\in Z_\lambda\) has scalar \(\bar\lambda(d)^{-1}\).
The local extension \(\widehat\psi\) from \(\Lambda\widehat\eta\) also has scalar \(\Lambda(c,d)\).
Thus, the section \(J\to D_\lambda\) gives \(\succeq_c\) on \(X,M\).
\end{proof}

\subsectionanchor{exc:six-split-chains-section}

\begin{lemma}[Chain extensions]
\label{exc:six-split-chain-sources}\leavevmode\hypertarget{work-E6T66}{}
Let \(s\ne1\) have connected centralizer \(C=C_{\mathbf G^*}(s)\)
with \(R=\prod_iR_i\) as in {\rm Section~\ref{exc:six-split-orbits-section}}.
Put \(\delta=\gamma|_{R^+}\) on \(R^+\). Thus, we find \(F'^*=-q\delta\) on \(\mathbb Z R\).
The graph representative \(g=w\gamma\) fixes \(\theta,R^+\), with possibly \(g|_R\ne\delta\).
Let \(D\) act by pinned operations on \(R\) and on the factors \(A_i\).
Then, \(\tau\in\Irr(\prod_i A_i)\) of unipotent \(\ell'\)-degree extends
to \((\prod_i A_i)\rtimes D_\tau\) with \(\widehat\tau\) valued in \(\Q_\ell\).
\(\eta\in\Irr(W(R)^\delta)\) has a rational extension
\(\widehat\eta\) to \(W(R)^\delta\rtimes D_\eta\).
\end{lemma}
\begin{proof}
Let \(A_i\) be the adjoint factor for a \(\delta\)-orbit in \(\{R_i\}_i\).
On a stable chain \(R_i\), the based Frobenius action is
\(-q\delta w_0(R_i)\), where \(w_0(R_i)\) is its longest element.
Thus, \(A_i\) has type \({}^2A_{n-1}(q)\) if \(\delta\) fixes the basis
and \(A_{n-1}(q)\) if \(\delta|_{R_i}=-w_0(R_i)\).
The descriptions coincide for \(n=2\). If \(\delta(R_i)=R_j\ne R_i\),
then \((-q\delta)^2=q^2\) on \(R_i\) and \(A_i\) has type \(A_{n-1}(q^2)\).
The exchange of \(R_i,R_j\) acts on \(A_i\) by a field power of \(F_r\)
up to a diagram action.

For \({}^2A_{n-1}(q)\) and \(A_{n-1}(q^2)\),
\(\operatorname{ord}_\ell(-q)\) and \(\operatorname{ord}_\ell(q^2)\)
are both \(1\). By \citeby[Proposition~8.5 and its proof]{RSST}, \(\widehat\tau_i\) has values in \(\Q_\ell\).
For \(A_{n-1}(q)\), \(d=\operatorname{ord}_\ell(q)=2\).
Write \(\mu\vdash n\) for the unipotent label and \(\kappa\) for its \(2\)-core.
Since \(j\le n\le7\) and \(\ell\ge5\), \(v_\ell(q^j-1)=v_\ell(q+1)\) if \(2\mid j\) and \(0\) otherwise.
The \(2\)-quotient of \(\mu\) has size \((n-|\kappa|)/2\).
By \citeby[\S13.8]{ExcCarter},
\(v_\ell(\tau_\mu(1))=v_\ell(q+1)(|\kappa|-(n\bmod2))/2\).
Hence, \(|\kappa|=n\bmod2\) if \(\ell\nmid\tau_\mu(1)\).

For \(|\kappa|\le1\), the \(2\)-cuspidal pair is
\((\mathbf T_2,1_{\mathbf T_2^F})\) by \citeby[proof of Proposition~8.5]{RSST}.
The trivial extension \(\widehat{1}_{\mathbf T_2^F}=1\) on the inertia
gives \(\widehat\tau_i\) with values in \(\Q_\ell\) by \citeby[Proposition~8.5]{RSST}.
On \(A_i\rtimes\langle\gamma\rangle\), \(\widehat\tau_i\) is rational
by \citeby[Theorem~7.4]{RSST}, since \(|\kappa|\le1\).
By \textup{Proposition~\ref{exc:six-negative-central-product}}, we obtain \(\widehat\tau\) on the tensor product of the \(\widehat\tau_i\), over \(D_\tau\).
The inner and diagonal operators from \(A_i\) are those of \(\tau_i=\widehat\tau_i|_{A_i}\).

If \(\delta|_{R_i}=1\), \(W(R_i)^\delta=\mathfrak S_n\).
If \(\delta|_{R_i}=-w_0\), \(W(R_i)^\delta=C_{\mathfrak S_n}(w_0)\cong W(B_{\lfloor n/2\rfloor})\).
If \(\delta(R_i)=R_j\ne R_i\), the factor is \(\{(w,\delta(w)):w\in\mathfrak S_n\}\).
Thus, the diagram involution is \(\operatorname{Int}(w_0)\) on \(\mathfrak S_n\)
and \(1\) on \(C_{\mathfrak S_n}(w_0)\).
Consequently, on the Specht module \(S^\mu\), the operator is \(w_0\) with
\(w_0^2=1\) by \textup{Lemma~\ref{exc:six-negative-specht}}.
On \(W(B_{\lfloor n/2\rfloor})\), the corresponding operator is \(1\).
These operators and the permutations in \(D_\eta\) give \(\widehat\eta\).
Since \(F'^*\) acts as \(1\) on \(W(R)^\delta\), the field wraps act as \(1\) on \(\widehat\eta\).
\end{proof}

\begin{proposition}[Full Levi subgroups]
\label{exc:six-split-chain-levi}
Suppose that \(C\) is a Levi and put
\(J=\Aut(X)_{P,\chi}=\Aut(X)_{P,\psi}.\)
If \(J\) has a pure graph representative \(g\) with \(g(\theta,R^+)=(\theta,R^+)\),
suppose that there is a parabolic \(\mathbf P^*\) with Levi \(C\)
and \(g(\mathbf P^*)=\mathbf P^*\).
Then, each matched \(\ell'\)-pair \((\chi,\psi)\) satisfies \((\chi,\psi)\succeq_c\)
on \(M=N_X(P)\).
\end{proposition}
\begin{proof}
Let \(\mathbf K\) be the primal Levi with \(K=\mathbf K^{F'}\).
By \citeby[(10.5)]{FeitMS}, \(\chi=\varepsilon R_{\mathbf K}^X(\lambda\tau_K)\),
where \(\lambda|_T=\theta\) and \(\tau_K\) has adjoint factors \(\tau_i\).
Thus, \(\tau_i(1)\mid\chi(1)\).
Given a joint stabilizer \((y,\sigma)\), we choose \(m\in M\) with
\(z=\operatorname{Int}(m)y\), \(\theta^{z\sigma}=\theta\) and \(z(R^+)=R^+\).
Then, \(\lambda^{z\sigma}=\lambda\) by torus duality.
\((\lambda\tau_K)^{z\sigma}=\lambda\tau_K\) by the bijection
\(\varepsilon R_{\mathbf K}^X\) on \(\mathcal E(K,s)\).
Since \(\tau_K^\sigma=\tau_K\), \(z\) fixes the adjoint tensor label \(\tau\).
Thus, both \(\widehat\tau^{z\sigma}=\widehat\tau\) and \(\widehat\eta^{z\sigma}=\widehat\eta\)
by \textup{Lemma~\ref{exc:six-split-chain-sources}}.
With \(B=(M\rtimes J)_\theta\), we put \(D_\lambda=(KB)/\ker\lambda\).
The sources are \(\Lambda\widehat\tau,\Lambda\widehat\eta\) on
\((KB)\times_J D_\lambda,B\times_J D_\lambda\), respectively, as in
\textup{Proposition~\ref{exc:e6-central-pullback}}.
Since \(C=\mathbf K^*\), the product radical \(U\) satisfies
\(C_{U^*}(s_\Pi)=C_{(U^z)^*}(s_\Pi)=1\) as in \textup{Proposition~\ref{exc:six-split-free}} for \(U\).
Consequently, by \textup{Proposition~\ref{exc:e6-central-pullback}}, \((\chi,\psi)\succeq_c\)
with scalar \(\Lambda|_{Z(X)}\).

Let \(v\) take the alcove centralizer to \(C\). If \(J\) contains a pure graph,
choose the \(\gamma\)-fixed lift orbit \(O\) as in
\textup{Proposition~\ref{exc:six-split-free}} and take \(v\) from \(O\).
Then, \(h=v\gamma v^{-1}\) satisfies \(gh^{-1}\in W_s=W(R)\).
Since \(W(R)\) fixes each \(\mathbf P^*\) with Levi \(C\), the test in
\textup{Lemma~\ref{exc:six-negative-face-test}} is on \(v^{-1}(R)\).
The action on \(v^{-1}(R)\) is \(\gamma\) if \(J\) has a pure graph, and \(1\) otherwise.
Let \(I\) be the affine node complement. If \(J\) has no pure graph and \(C\) is no Levi,
\(I\subseteq\{2,3,5\}\) and \(R\) is \(A_5+A_1,A_3+A_1^2\) or \(A_1^4\).
With a pure graph in \(J\), failure for \(v^{-1}(R)\) gives \(0,4\notin I\)
and \(\gamma(I)=I\). Thus, if \(2\notin I\), the path \(0,2,4\)
is a component, since either of \(3,5\) would give a branch at \(4\).
If \(2\in I\), a chain through \(4\) of rank at least two
is \(A_3\) or \(A_5\), and in the latter case \(0\) is isolated.
Consequently, each such \(R\) has at most one chain \(C_0\) with \(\operatorname{rk}(C_0)\ge2\).
\end{proof}

\begin{proposition}[A chain and complementary lines]
\label{exc:six-split-smaller-chain}\leavevmode\hypertarget{work-E6T67}{}
Consider a face from {\rm Proposition~\ref{exc:six-split-chain-levi}}
with \(R=C_0\sqcup A_1^a\) and
\(\operatorname{rk}(C_0)\ge2.\)
If \(J\) has no pure graph or \(g|_{C_0}=-w_0(C_0)\), then
\((\chi,\psi)\succeq_c.\)
\end{proposition}
\begin{proof}
Use the marked-pair induction construction in the proof of Lemma~\ref{exc:six-negative-cubic-smaller}, with Frobenius \(F'\) and based action \(\delta\). Set \(\mathbf K=\langle\mathbf T,U_\alpha:\alpha\in R\rangle\), \(K=\mathbf K^{F'}\), \(B=(M\rtimes J)_\theta\), \(D_\lambda=KB/\ker\lambda\), where \(\lambda|_T=\theta\). Let \(\Lambda\) be its central-cover character. The end rotation of Lemma~\ref{exc:six-negative-d-wall} makes \(\mathbf L_0=\langle\mathbf T,U_\alpha:\alpha\in C_0\rangle\) a Levi, preserved by \(F'\). Choose \(\mathbf P_0\) with this Levi, orienting the isolated roots \(\mathcal A\) into its radical; independent reflections allow this choice with \(\delta(\mathcal A)=\mathcal A\).

If \(g|_{C_0}=-w_0(C_0)\), its transported path contains \(3,4,5\) and omits \(2\), so its standard parabolic is \(\gamma\)-stable. Transport it and apply the isolated reflections above. Since \(gh^{-1}\in W(R)\), \(g(\mathcal A)=\mathcal A\), and \(W(C_0)\) fixes \(\mathbf P_0\), this gives \(g(\mathbf P_0)=\mathbf P_0\).

Let \(\mathcal T_0\) be the tuple of images of \((\mathbf T,\mathbf T U_\alpha)\), \(\alpha\in\mathcal A\), in the adjoint rank-one factors. In their product choose \(d^{-1}F'(d)=n_{\mathcal A}=\prod_{\alpha\in\mathcal A}n_\alpha\). Then \(\operatorname{Int}(n_{\mathcal A})F'\) takes \(U_\alpha\) to \(U_{\delta(\alpha)}\). Consequently \(\mathbf L={}^d\mathbf L_0\) and the tuple \(\mathcal T={}^d\mathcal T_0\) of torus--Borel pairs are rational; each \(\delta\)-orbit \(O\) gives a split torus over \(\mathbb F_{q^{|O|}}\). The connected stabilizer of \(\mathcal T\) in \(\mathbf K\) is \(\mathbf L\), so its rational markings form one \(K\)-orbit. Hence \(B'=(KB)_{(F_r^i(\mathcal T))_i}\) maps onto \(J\), with \(B'\cap K=L\).

For a graph coordinate \(b\), correct by \(k\in K\) to fix \(\mathcal T\). Since \(b\) fixes \(\mathcal T_0,\mathbf P_0\), \(d^{-1}kb(d)\in\mathbf L_0\), so \(kb\) fixes \(\mathbf P={}^d\mathbf P_0\). With trivial graph action, the coordinate stabilizer lies in \(\widetilde{\mathbf L}\). At a completed field cycle the remaining action lies in \(\widetilde{\mathbf L}\), or in the graph coset fixing \(\mathbf P\). Thus its translates give a \(B'\)-stable radical \(U\).

The sources are \(\widehat\beta=\Lambda\widehat\tau_0\) and \(\Lambda\widehat\eta\) from Lemma~\ref{exc:six-split-chain-sources}; the Jordan degree formula gives \(\ell\nmid\tau_0(1)\). Write \(\beta=(\lambda|_L)\tau_{0,L}\). The selected parent restricts irreducibly since \(C\) is connected. In its torus expansion, the chain Weyl label \(\eta_0\) contributes \(\langle\eta_0,\eta_0\rangle=1\), and every split rank-one orbit contributes \(1\) at either label \cite[Theorem~2.1(1)]{SpinSFTV}, \cite[\S13.8]{ExcCarter}. Therefore \(|\langle R_{\mathbf L}^X(\beta),\chi\rangle|=1\).

For \((y,\sigma)\), choose \(z=\operatorname{Int}(m)y\), \(m\in M\), fixing \(\theta\) jointly with \(\sigma\) and preserving \(R^+\). The local source is fixed. Restore \(\mathcal T\) by \(k\in K\) and put \(z'=\operatorname{Int}(k)z\). The correction fixes \(\Lambda\), while \(\widehat\tau_0\) is fixed by its \(\Q_\ell\)-values and the adjoint chain action. For \(V=\prod_iF_r^i(R_u(\mathbf P))\),
\(C_{U^*}(s_\Pi)=C_{V^*}(s_\Pi)=C_{(U^{z'})^*}(s_\Pi)=\prod_{i,\alpha\in\mathcal A}F_r^i(U_{\alpha,\mathcal T}^*)\).
This product is \(\widehat F^*\)-stable because \(\delta(\mathcal A)=\mathcal A\). All inputs to the comparison in Lemma~\ref{exc:six-negative-cubic-smaller} have now been checked: the two source extensions, the rational marking orbit, coefficient \(\pm1\), and the dual radical equality. Applying its proof with \(F'\) gives joint invariance after tensoring. The centralizing geometric action is trivial, with common scalar \(\Lambda(c,a)\); Proposition~\ref{exc:bridge} and Lemma~\ref{red:common-central-section} give \(\succeq_c\).

At the split \(A_5+A_1\) involution, the chain is \(1,3,4,5,6\) and the line is \(0\). Lemma~\ref{exc:six-split-chain-sources} excludes its \((3,2,1)\)-label by \(\ell\mid\tau_{(3,2,1)}(1)\), and Proposition~\ref{exc:six-negative-involution} treats that series. Thus the remaining chain with \(g|_{C_0}=1\) is on \(0,2,4\).\qedhere
\end{proof}

\subsectionanchor{exc:six-split-middle-section}

\begin{lemma}[A graph fixed parabolic]
\label{exc:six-split-middle-sign}\leavevmode\hypertarget{work-E6T68}{}
Consider \(R=A_3\) or \(A_3+A_1^2\) with \(g|_{A_3}=1\), as in
{\rm Proposition~\ref{exc:six-split-chain-levi}} for \(C_0\) on \(0,2,4\).
Thus, it remains to prove that \((\chi,\psi)\succeq_c\) for these \(R\).
The Levi \(\mathbf L\) has type \(A_1\).
Let \(\beta\) be the middle root of the \(A_3\) basis in \(R^+\).
Then, we find a \(g\)-stable parabolic \(\mathbf P_0\) of \(\mathbf G\) with Levi
\(\mathbf L_0=\langle\mathbf T,U_{\pm\beta}\rangle\) such that
\(R_u(\mathbf P_0)\cap\mathbf K=\langle U_\alpha:\alpha\in R^+\setminus\{\beta\}\rangle\),
where \(\mathbf K=\langle\mathbf T,U_\alpha:\alpha\in R\rangle\).
\end{lemma}
\begin{proof}
By the chamber argument of \textup{Proposition~\ref{exc:six-split-lines}},
\(W_s=W(R)\) gives that \(g\) is \(W\)-conjugate to \(\gamma\).
\(g(\beta)=\beta\) since \(g|_{A_3}=1\).
Let \(V=Y(\mathbf T)_{\mathbb Q}^g\) and \(V_0=\{x\in V:\langle\beta,x\rangle=0\}\).
The restrictions to \(V\) give the reduced system \(F_4\), in which
\(\beta|_V\) is long with unique preimage \(\beta\) by
\citeby[proof of Proposition~10.6]{FeitMS}.
Thus, \(\alpha|_{V_0}\ne0\) for \(\alpha\in\Phi\setminus\{\pm\beta\}\).

\hypertarget{work-E6T69}{}%
In \(\mathbb Q R^\vee\), choose the cocharacter \(x_0\) with \(\langle\beta,x_0\rangle=0\)
and \(\langle\alpha,x_0\rangle=1\) at each other simple root of \(R^+\).
Since \(g\) permutes the simple roots of \(R^+\) and fixes \(\beta\), \(x_0\in V_0\).
Therefore, we obtain an integral \(x\in V_0\) with \(\langle\alpha,x\rangle>0\)
on \(R^+\setminus\{\beta\}\) and \(\langle\alpha,x\rangle\ne0\) on \(\Phi\setminus\{\pm\beta\}\).
Indeed, near \(x_0\) we choose \(x'\in V_0\) outside those hyperplanes
and take \(x=Nx'\) with \(N\in\mathbb Z_{>0}\) clearing denominators.
By \citeby[\S3.4]{ExcDM}, the roots with \(\langle\alpha,x\rangle\ge0\)
define \(\mathbf P_0\) with Levi \(\mathbf L_0\).
Since \(g(x)=x\), \(g(\mathbf P_0)=\mathbf P_0\).
\end{proof}

\begin{proposition}[Induction from a rank one Levi]
\label{exc:six-split-middle}\leavevmode\hypertarget{work-E6T70}{}
Suppose that \(R=A_3\) or \(A_3+A_1^2\) and \(g|_{A_3}=1\).
Then, each matched \(\ell'\)-pair \((\chi,\psi)\) satisfies \((\chi,\psi)\succeq_c\) on \(M=N_X(P)\).
\end{proposition}
\begin{proof}
Take \(\mathbf L_0,\mathbf P_0\) from Lemma~\ref{exc:six-split-middle-sign}, and put \(\mathbf Q_0=\mathbf P_0\cap\mathbf K\), \(\mathcal P_0=(\mathbf L_0,\mathbf Q_0)\). For a lift \(n\) of \(w_0(R)\), choose \(d^{-1}F'(d)=n\). The action \(-qw_0(R)\delta\) sends \(\beta\) to \(q\beta\) and preserves \(R^+\setminus\{\beta\}\). Thus \(\mathcal P=({}^d\mathbf L_0,{}^d\mathbf Q_0)\) is rational. Write \(\mathbf L={}^d\mathbf L_0\), \(L=\mathbf L^{F'}\), \(\mathbf P={}^d\mathbf P_0\). Its connected stabilizer \(N_{\mathbf K}(\mathcal P)=\mathbf L\) gives one \(K\)-orbit of rational markings \cite[Proposition~3.4.2]{ExcDM}.

Use \(B,D_\lambda,\Lambda\) from Proposition~\ref{exc:six-split-smaller-chain} and let \(B'\le KB\) stabilize the field translates of \(\mathcal P\). Then \(B'\to J\) is onto, with \(K\cap B'=L\). A graph representative \(b\) fixes \(\mathbf P_0,\mathcal P_0\); after correction by \(k\in K\), \(d^{-1}kb(d)\in\mathbf L_0\), so \(kb\) fixes \(\mathbf P\). With trivial graph action the coordinate stabilizers lie in \(\widetilde{\mathbf L}\). The marked-orbit construction in that proposition therefore gives a \(B'\)-stable product radical \(U\).

Let \(\rho\in\Irr(\mathfrak S_4)\) be the chain label, \(a=(23)\), and \(z=1,(14)(23)\) for split and unitary \(A_3\), respectively. The two torus coefficients from \(1,\operatorname{St}\) of the middle \(A_1\) are
\(m_\pm=(\rho(z)\pm\rho(az))/2\)
up to sign \cite[\S13.8]{ExcCarter}. For unitary type, a model \(\pi_\rho\) affording \(\rho\) has diagram operator \(\pm\pi_\rho(z)\), so the same formula applies. The \(\mathfrak S_4\)-table gives \(|m_+|=1\) or \(|m_-|=1\) \cite[\(\mathfrak S_4\)]{CT}. Choose \(\nu=1\) in the first case and \(\nu=\operatorname{St}\) otherwise. Every isolated \(\delta\)-orbit gives a split rank-one flag and contributes \(1\). With \(\beta_L=(\lambda|_L)\nu_L\), \cite[Theorem~2.1(1)]{SpinSFTV} gives coefficient \(\pm1\) at \(\tilde\chi\), hence at \(\chi\), since the selected parent restricts irreducibly.

On \(B'\times_JD_\lambda\), take \(\widehat\beta_L=\Lambda\widehat\nu_L\), with \(\widehat\nu_L=1\) or the rational character \(\mathbb C[\mathbb P^1(\mathbb F_q)]-1\). The local source is \(\Lambda\widehat\eta\) from Lemma~\ref{exc:six-split-chain-sources}. For a joint stabilizer \((y,\sigma)\), correct by \(m\in M\) to \(z_0=\operatorname{Int}(m)y\), fixing \(\theta\) jointly and preserving \(R^+\), then by \(k_0\in K\) to \(z_1=\operatorname{Int}(k_0)z_0\), fixing \(\mathcal P\). The first correction fixes the local source; the second fixes \(\Lambda\). Since \(\nu\) depends only on \(\rho,z\), the global source is fixed by \(z_1\sigma\).

For \(V=\prod_iF_r^i(R_u(\mathbf P))\),
\(C_{U^*}(s_\Pi)=C_{V^*}(s_\Pi)=C_{(U^{z_1})^*}(s_\Pi)=\prod_iF_r^i(R_u(\mathbf Q_d^*))\),
where \(\mathbf Q_d={}^d\mathbf Q_0\). Its rationality makes this product \(\widehat F^*\)-stable. The induction comparison in the proof of Proposition~\ref{exc:six-split-smaller-chain} now applies: \cite[Corollary~6.5 and Remark~6.7]{BDR} compares \(U,V\), and Lemma~\ref{exc:six-equivariant-radicals} compares \(U,U^{z_1}\). Tensoring with the fixed source gives joint invariance. The centralizing geometric action is trivial, so both models have scalar \(\Lambda(c,a)\). Proposition~\ref{exc:bridge} and Lemma~\ref{red:common-central-section} give \((\chi,\psi)\succeq_c\).\qedhere
\end{proof}

\subsectionanchor{exc:six-split-assembly-section}
\begin{theorem}[Primes dividing \(q+1\)]
\label{exc:six-split-negative-all}\leavevmode\hypertarget{work-E6T71}{}
Let \(S=E_6(q)\) be split simple and let \(\ell\mid q+1\) be odd.
Then, \(\imn(S,\ell)\) holds on the universal cover \(X\).
For \(\ell\ge5\), we have that the subgroup is \(M=N_X(P)\) for \(P\in\Syl_\ell(X)\).
\end{theorem}
\begin{proof}
If \(\ell=3\), by \textup{Theorem~\ref{exc:six-negative-three}}, we obtain \(\imn(S,3)\).
Hence, suppose that \(\ell\ge5\) and take \(P,M,\Omega\) as in
\textup{Proposition~\ref{exc:six-split-free}} and
\textup{Theorem~\ref{exc:six-longest-descent}}.
If \(s=1\), the \(d\)-cuspidal pair is \((\mathbf T,1_T)\).
By \citeby[Theorem~D and \S8.2]{RSST}, we obtain the comparison between
\(\mathcal E(X,1)\cap\Irr_{\ell'}(X)\) and \(\Irr_{\ell'}(M\mid 1_T)\).
Suppose that \(C=C_{\mathbf G^*}(s)\) has \(R=A_2^3\).
By \citeby[(10.23) and proof of Proposition~10.9, Step~1]{FeitMS}, we have \(|s|=3\)
and \(C/C^\circ\cong C_3\) with the Frobenius action on \(Z_3\).
Since Section~\ref{exc:six-split-cubic-section} excludes \(R=A_2^3\) when
\((C/C^\circ)^{F'^*}\ne1\), \(q\equiv-1\bmod3\).
Hence, \(r\equiv-1\bmod3\), \(f\) is odd and \(Z(X)=1\).
From \(F'^*(s)=s\), \(\gamma(s)=s\), since \(-q\equiv1\bmod3\).
The map on rational tori \((\mathbf T_{\mathrm{sc}}^*)^{F'^*}\to(\mathbf T^*)^{F'^*}\)
is an isomorphism since \(F'^*\) inverts \(Z_3\).
Thus, the lift of \(s\) has order \(3\) and is fixed by \(\gamma\).
By Section~\ref{exc:six-split-cubic-section}, \(\gamma|_{R_i}=1\) whenever
\(\gamma(R_i)=R_i\) for a factor \(R_i=A_2\).
Since \(\dim V^+=4\), \(\gamma\) induces a transposition on \(\{R_1,R_2,R_3\}\).
Thus, \(W_\theta=W(R)^\gamma=\mathfrak S_3^2\) has index \(32\) in \(W^\gamma=W(F_4)\).
Consequently, the nine characters in \(\Irr(M\mid\theta)\) have degrees \(32\eta(1)\)
for \(\eta\in\Irr(\mathfrak S_3^2)\) by \textup{Theorem~\ref{exc:six-negative-three}}.
Since \(32\eta(1)\) is a power of \(2\), the orbit of \(\theta\) at \(3\)
has length \(32\) as in \textup{Theorem~\ref{exc:six-negative-three}}.
\(C^\circ(s)\) has factors \({}^2A_2(q)\), \(A_2(q^2)\)
by \citeby[(10.30)]{FeitMS}. Put \(a=v_\ell(q+1)\).
The four factors \(q^2-1,q^3+1,q^4-1,q^6-1\) each have valuation \(a\),
so \(v_\ell(|C^{F'^*}|)=4a=v_\ell(|X|)\).
The nontrivial unipotent degrees \(q(q-1),q^3,q^2(q^2+1),q^6\)
have valuation \(0\) at \(\ell\) by \citeby[\S13.8]{ExcCarter}.
Consequently, \(v_\ell(\chi(1))=0\) for each \(\chi\in\mathcal E(X,s)\)
by the Jordan degree formula at \(s\).
The nine characters in \(\mathcal E(X,s)\) are those at \(3\) in
\textup{Theorem~\ref{exc:six-negative-three}}.

For the pairs \((\chi,\psi)\) at \(s\), \textup{Theorem~\ref{exc:six-negative-three}}
gives rational extensions \(\widehat\chi,\widehat\psi\) on \(X\rtimes E\) and \(M\rtimes E\),
with \(E\cong C_{2f}\).
In particular, they are fixed by \(\mathcal H_\ell\).
By \textup{Corollary~\ref{exc:six-longest-simple}}, \(C_{\mathbf G}(P)^\circ=\mathbf T\).
Thus, \(J=\Aut(X)_{P,\chi}\) stabilizes \(\mathbf T\).
The maps \(\rho\) of \textup{Theorem~\ref{exc:six-negative-three}}
give \(\widehat\chi\circ\rho,\widehat\psi\circ\rho\) on \(X\rtimes J\) and \(M\rtimes J\).
Consequently, the factor sets \(\alpha,\alpha'\) and functions \(\mu_{y,\sigma},\mu'_{y,\sigma}\)
are \(1\), with scalar \(1\) on \(C_{X\rtimes J}(X)\).

For disconnected \(C\), the triangle of \textup{Lemma~\ref{exc:six-negative-triangle-levi}}
gives \(R=A_2^3,D_4\) or \(A_1^a\) with \(a\ge0\).
Thus, for \(R=A_1^a\) we consider \((C/C^\circ)^{F'^*}\).
If \(W_s^\gamma=W(R)^\gamma\), then \textup{Propositions~\ref{exc:six-split-free}}
and \textup{\ref{exc:six-split-lines}} give \((\chi,\psi)\succeq_c\).
Otherwise, \(|(C/C^\circ)^{F'^*}|=3\). With fixed and moving labels \(\eta\), \textup{Propositions~\ref{exc:six-split-parents}} and \textup{\ref{exc:six-split-moving}}
give \((\chi,\psi)\succeq_c\), respectively.
Finally, for \(R=D_4\) with \(C/C^\circ\cong C_3\),
by \textup{Proposition~\ref{exc:six-split-triality}}, we obtain \(\succeq_c\).
If \(C=C^\circ\) and \(R\) has a \(D\)-component,
by \textup{Proposition~\ref{exc:six-split-orthogonal}}, we obtain \(\succeq_c\) on \(M\).
For \(C=C^\circ\) and \(R\) of type \(A\), the face test in
\textup{Proposition~\ref{exc:six-split-chain-levi}} gives \(\succeq_c\)
if the parabolic with Levi \(C\) exists.
Otherwise, for \(R\ne A_1^a\), there is a unique \(C_0\) with \(\operatorname{rk}(C_0)\ge2\)
by the face test.
If \(J\) has no pure graph or \(g|_{C_0}=-w_0(C_0)\),
by \textup{Proposition~\ref{exc:six-split-smaller-chain}}, we obtain \(\succeq_c\).
Otherwise, \(g|_{C_0}=1\), and \textup{Proposition~\ref{exc:six-split-middle}} gives \(\succeq_c\).
For \(s\ne1\), the weight \(\theta_s\) corresponds to \(s\)
by \citeby[\S4.4 and proof of Theorem~B]{RSST}.
Thus, \(\Omega\) in \textup{Theorem~\ref{exc:six-longest-descent}}
pairs \(\mathcal E(X,s)\cap\Irr_{\ell'}(X)\) with \(\Irr_{\ell'}(M\mid\theta_s)\).
The rational series \(\mathcal E(X,s)\) and the weight orbits of \(\theta_s\)
give \(\Aut(X)_P\times\mathcal H_\ell\)-equivariant partitions.
By \textup{Lemma~\ref{gen:packet-union}}, we obtain \(\imn(S,\ell)\)
on \(M=N_X(P)\), including the pairings at \(s=1\).
\end{proof}
\subsection{Tori in \texorpdfstring{\(E_6\)}{E6}}
\label{exc:six-coxeter-section}
Let \(X=E_{6,\mathrm{sc}}^\epsilon(q)\), \(q=r^f\), and put \(u=\epsilon q\).
The cases \(\operatorname{ord}_\ell(\epsilon q)\in\{5,8,9,12\}\) follow from
Corollary~\ref{exc:six-four-cyclic-orders}.


\subsectionanchor{exc:six-four-mark-sec}
Suppose that \(\operatorname{ord}_\ell(q)=4\). In the \(D_5\)-coordinates of \(E_6\), choose \(c\) with \(c(e_i)=e_{i+1}\) for \(i=1,2,3\), \(c(e_4)=-e_1\), \(c(e_5)=-e_5\) and \(c(e_6)=e_6\). Put \(U=\langle e_1,e_2,e_3,e_4\rangle_\Q\), \(V=\langle e_5,\sqrt3e_6\rangle_\Q\) and \(v=c^2\). Then \(v|_U\) has polynomial \(\Phi_4^2\), and \(v|_V=1\). If \(w_0\) is the longest element and \(j\) the graph involution, \(w_0j=-I\). The marks \(v,vw_0\) in split and twisted type give \(F^*=uv\), with \(u=\epsilon q\). Set \(T=\mathbf T^F\), \(B=C_W(v)\) and \(Q=B\cap W(D_4)\).

\begin{lemma}[Projection to the adjoint \(D_4\)-torus]\label{exc:six-eight-cut}
The projection \(\mathbf T^*\to\overline{\mathbf T}\) to the adjoint \(D_4\)-torus on \(U\) has connected kernel \(\mathbf S\). Put \(h=(\sqrt3e_6+e_5)/2\) and \(k=(\sqrt3e_6-e_5)/2\). Their restrictions form a basis of \(X^*(\mathbf S)\), and the roots outside \(D_4\) restrict to \(\pm h,\pm k,\pm(h-k)\). \(T^*/\mathbf S^{F^*}\simeq\overline{\mathbf T}^{F^*}\), with \(|\overline{\mathbf T}^{F^*}|=(q^2+1)^2\) and \(|\mathbf S^{F^*}|=(u-1)^2\).
\end{lemma}
\begin{proof}
The roots outside \(D_5\) have the form \((\delta_1e_1+\cdots+\delta_5e_5+\delta_6\sqrt3e_6)/2\), where \(\delta_i\in\{\pm1\}\) and \(\delta_6=\prod_{i=1}^5\delta_i\). Thus, \(U\cap\Phi(E_6)=\Phi(D_4)\) and \(V\cap\Phi(E_6)=\varnothing\). A simple system of \(D_4\) extends to one of \(E_6\), so its root lattice is primitive in \(X^*(\mathbf T^*)\). This gives the connected kernel. The vector roots off \(D_4\) restrict to \(\pm e_5=\pm(h-k)\), and the half-roots restrict to \(\pm h,\pm k\); these generate the quotient lattice. Lang's theorem gives the rational quotient \cite[Proposition~23.2]{MalleTesterman}. The determinants of \(uv-1\) on \(U,V\) give the two orders.\qedhere
\end{proof}

For \(s\in T^*\), let \(\bar s\in\overline{\mathbf T}^{F^*}\) be its projection, and put \(C=C_{\mathbf G^*}(s)\) and \(R=\Phi(C^\circ)\).

\begin{lemma}[The Sylow subgroup and six lines]
\label{exc:six-four-mark}\leavevmode\hypertarget{work-E6T89}{}
\(|T|=(u-1)^2(q^2+1)^2\) and \(P=O_\ell(T)\in\Syl_\ell(X)\).
\(C_X(P)=T\) and \(M=N_X(P)=N_X(\mathbf T)\), with \(|M/T|=96\).
Each \(\mathcal E(X,s)\) meeting \(\Irr_{\ell'}(X)\) has \(s\in T^*\) up to conjugacy.
Let \(t\) be an odd prime dividing \(q^2+1\).
Then, we find \(\Phi(s)\ne\varnothing\) for \(1\ne s\in T^*[t]\) precisely on six lines in one \(B\)-orbit.
On these lines \(\Phi(s)=A_3\). \(C_{\mathbf G^*}(s)\) is connected for every \(s\in T^*[t]\).
\end{lemma}
\begin{proof}
The determinant of \(uv-1\) gives \(|T|=(u-1)^2(q^2+1)^2\).
Among the signed degrees, only \(8,12\) contribute to \(|X|_\ell\).
Each contributes \((q^2+1)_\ell\) since \(\ell\ne2,3\).
Thus, \(P=O_\ell(T)\) is Sylow.
In \(\mathbb F_t\), we choose \(i\) with \(i^2=-1\) from the eigenvalue of \(v\) on \(T[t]\).
Thus, a point has coordinates \((x,ix),(y,iy)\) on the two planes of \(U\), and \(0\) on \(V\).
Since \(t\nmid6\), the coordinates coincide on \(T[t]\) and \(T^*[t]\).
Given a vector root \(\alpha\), its restriction is one of \(\xi x,\xi y,(1\pm i)x,(1\pm i)y,\xi x+\zeta y\)
with \(\xi,\zeta\in\mu_4=\{\pm1,\pm i\}\), up to a scalar in \(\mu_4\).
Given \(\alpha\in\Phi(E_6)\setminus\Phi(D_5)\), the restriction of \(2\alpha\) is \((1+i)(\xi x+\zeta y)\),
since \(1-i=-i(1+i)\).
Thus, the root kernels have union \(xy(x^4-y^4)=0\).
The roots \(\pm e_j\pm e_5\) give \(x=0,y=0\).
The roots in \(D_4\) give the four slopes \(x=\xi y\) for \(\xi\in\mu_4\).
In particular, \(\alpha|_{P[\ell]}\ne1\) for every root \(\alpha\).
Consequently, \(C_{\mathbf G}(P)^\circ=\mathbf T\) and \(N_X(P)=N_X(\mathbf T)\).

The same equations on the complex \(i\)-eigenspace \(U_i\) show that \(v\) is regular.
By \citeby[Theorem~4.2]{ExcSpringer}, \(|B|=8\cdot12=96\). The Sylow \(4\)-torus \(\mathbf S_4\le\mathbf T\) has centralizer \(\mathbf T\) and relative Weyl group \(B=N_X(\mathbf T)/T\). By \citeby[Lemma~2.20(1)]{EnguehardMichel}, \(B\) acts faithfully on \(P[\ell]\). Thus, \(C_X(P)=T\), and dually \(C_{G^*}(P^*)=T^*\) for \(P^*=O_\ell(T^*)\). An \(\ell'\)-series has \(|C_{G^*}(s)|_\ell=|G^*|_\ell\) by the Jordan degree formula \citebyparen[Proposition~11.5.6]{ExcDM}. Hence, \(s\) is conjugate into \(T^*\). By \citeby[Proposition~5.11]{SpinMa}, \(N_{G^*}(T^*)\) controls \(G^*\)-fusion in \(T^*\).

The group \(N_W(U)\) embeds in \(\operatorname{Aut}(D_4)\) since no roots lie in \(V\).
On \(U\), the centralizer in \(W(B_4)\) is \(C_4\wr C_2\) by the two negative \(2\)-cycles.
Thus, even sign parity gives \(|Q|=16\), and \(B/Q\cong\mathfrak S_3\).
The three sets of \(8\) weights of \(D_4\) are permuted by \(B/Q\).
The vector weights have kernels \(x=0,y=0\), exchanged by \(Q\).
Consequently, the six lines form one \(B\)-orbit over \(\mathbb F_t\).
At \(x=0,y\ne0\), \(\Phi(s)=D_3=A_3\) on the zero pair and \(e_5\).
Thus, a generic point of \((\Q D_3)^\perp\) gives a Levi with roots \(A_3\).
By \citeby[Corollary~2.9]{BonnafeQuasi}, \(C_{\mathbf G^*}(s)\) is connected since \(|s|=t\ne3\).
Finally, \(|\mathbf S^{F^*}|=(u-1)^2\) is prime to \(t\).
If \(t\mid|\bar s|\), then the order-\(t\) point in \(\langle s\rangle\) has nontrivial projection.
Hence, \(C_{\mathbf G^*}(s)\) lies in the torus or \(A_3\) Levi just described.
\end{proof}

\begin{lemma}[The projection of order two]
\label{exc:six-four-residual}\leavevmode\hypertarget{work-E6T90}{}
Put \(a=h(s),b=k(s)\) on \(\mathbf S\), with \(h,k\) as in
{\rm Lemma~\ref{exc:six-eight-cut}}.
For \(s\in\mathbf S\setminus\{1\}\), the roots are \(D_4\) off the walls
\(a=1,b=1,a=b\), and \(D_5\) on a wall.
If \(\bar s\) has nontrivial \(2\)-power order, the roots are
\(A_1^4\), \(A_3+A_1^2\), or \(A_5+A_1\).
For \(R=A_3+A_1^2\) or \(A_5+A_1\), \(C=C^\circ\).
\end{lemma}
\begin{proof}
On \(\mathbf S\), the restrictions of roots outside \(D_4\) are \(\pm h,\pm k,\pm(h-k)\).
Thus, any one of \(a=1,b=1,a=b\) adds \(16\) roots to \(D_4\) and gives \(D_5\).
Two equations imply \(a=b=1\).
Suppose that \(\bar s\ne1\) has \(2\)-power order. Then, \(q\) is odd.
Take a \(2\)-primary lift \(z=(z_1,z_2,z_3,z_4)\) in the vector torus of \(D_4\),
with \(\bar s\) the class of \(z\) modulo the common sign.
Rationality gives \((uv)z=\delta z\) with \(\delta=\pm1\).
Since \(v^2=-1\) on \(U\), \(z^{q^2+1}=1\).
Thus, \(z_i=\pm1\), since \(v_2(q^2+1)=1\).
If \(\delta=1\), \(z_{v(i)}=z_i\) within each plane, and for \(\delta=-1\), \(z_{v(i)}=-z_i\).
Consequently, \(z_j=z_k=-1\) for two indices \(j,k\) since \(\bar s\ne1\).
Put \(t_0=(e_j+e_k)^\vee(-1)\), so \(s=t_0 z_0\) for \(z_0\in\mathbf S\).
Thus, we put \(a=h(z_0),b=k(z_0)\).

On \(U\), the kernel of \(t_0\) has roots \(D_2+D_2=A_1^4\).
For each direction \(\beta\in\{h,k,h-k\}\), four of the eight roots over \(\beta\)
satisfy \(\alpha(t_0)=1\).
Indeed, \(h-k\) has weights \(\pm e_i\) on \(U\), with value \(z_i\) for each sign.
For \(h,k\), the coroot pairing with \((e_j+e_k)^\vee\) is \((\sigma_j+\sigma_k)/2\).
The change \((\sigma_j,\sigma_i)\mapsto(-\sigma_j,-\sigma_i)\) with \(i\in\{1,2,3,4\}\setminus\{j,k\}\)
changes \((\sigma_j+\sigma_k)/2\) by \(-\sigma_j\) and fixes the restriction to \(\mathbf S\).
Thus, the directions \(\pm\beta\) add \(8\) roots precisely when \(\beta(z_0)=\pm1\).
Put \(m=|\{\alpha\in\{h,k,h-k\}:\alpha(z_0)=\pm1\}|\).
Then, \(m\in\{0,1,3\}\), and \(\Phi(s)\) has \(8+8m\) roots of rank \(4,5,6\), respectively.
Consequently, \(\Phi(s)\) has type \(A_1^4,A_3+A_1^2,A_5+A_1\), respectively.
If \(m=3\), then \(s^2=1\) and its lift of order \(2\) gives \(C=C^\circ\)
by \citeby[proof of Proposition~10.9, Step~1]{FeitMS}.
If \(m=1\), \(C/C^\circ\) embeds in the diagram group of \(A_3+A_1^2\)
times the signs on \((\Q R)^\perp\). Thus, \(C/C^\circ\) is a \(2\)-group and embeds in \(Z_3\).
Consequently, \(C=C^\circ\).
\end{proof}

\begin{lemma}[Cubic components]
\label{exc:six-four-component}\leavevmode\hypertarget{work-E6T91}{}
Given \(s\in\mathbf S\) with root system \(D_4\), \(C/C^\circ\ne1\)
exactly when \(a=b^{-1}\) and \(|b|=3\).
In both cases \(C/C^\circ\cong C_3\).
If \(|\bar s|=2\) and \(R=A_1^4\), then \(C=C^\circ\) for every \(F^*\)-rational \(s\).
\end{lemma}
\begin{proof}
Put \(\mathbf K^*=C_{\mathbf G^*}(\mathbf S)\) with roots \(D_4\).
By \textup{Lemma~\ref{exc:six-four-mark}}, \(N_W(U)/W(D_4)=\mathfrak S_3\).
Thus, the sign change on \(e_5,e_1\) acts by \((h,k)\mapsto (k,h)\).
The other two triality reflections fix \(a=1\) and \(b=1\).
Consequently, the action on \(X^*(\mathbf S)\) is the \(A_2\) action
with simple roots \(h-k,k\) and \((h,k)=1/2\).
Since \(a,b,a/b\ne1\), every reflection moves \((a,b)\).
The product \(r_{h-k}r_k\) acts by \((h,k)\mapsto (k-h,-h)\), so its fixed points satisfy
\(a=b^{-1}\) and \(b^3=1\).
Hence, the two points with \(|b|=3\) have component \(C_3\).
They are \(F^*\)-fixed exactly when \(u\equiv1\bmod3\).

Suppose that \(|\bar s|=2\) and \(R=A_1^4\). Then, \(s^2=z_0^2\) has roots \(D_4\)
by the case \(m=0\) of \textup{Lemma~\ref{exc:six-four-residual}}.
The derived group of \(\mathbf K^*\) is simply connected
since the centre \(C_2^2\) of the simply connected \(D_4\) meets \(Z_3\) trivially.
Thus, \(C_{\mathbf K^*}(s)\) is connected by Steinberg's theorem \citebyparen[Chapter~3]{ExcDM}.
Since \(C_{\mathbf G^*}(s^2)^\circ=\mathbf K^*\), the component group at \(s\)
injects into that at \(s^2\).
It remains to exclude \(|s^2|=3\) when \(\bar s\ne1\).

If \(2\nmid q\), we let \(x_i\in\mathbb F_2\) denote the value at \(\alpha_i\)
of \(x:\mathbb Z\Phi\to\mu_2\).
Take \(c=s_2s_3s_4s_5s_6\) in the standard \(D_5\), so \(v=c^2\).
Then, \(x\circ v=x\) reduces to
\(x_2+x_3+x_4=0,\ x_4=x_5=x_6,\ x_2+x_3+x_4+x_6=0\)
by \(s_i(\alpha_j)=\alpha_j-a_{ij}\alpha_i\).
Its four solutions are \((a,b,b,0,0,0)\) with \(a,b\in\mathbb F_2\).
Since \(F^*|_{\mathbf S}\) is the \(u\)-power, \(\mathbf S[2]\) already gives four solutions.
Thus, \(T^*[2]=\mathbf S[2]\).
Consequently, \(|s^2|=3\) would give \(s^3\in\mathbf S\) and \(s^2\in\mathbf S\),
so \(s=s^3(s^2)^{-1}\in\mathbf S\), contrary to \(\bar s\ne1\).
\end{proof}

\begin{proposition}[The disconnected series]
\label{exc:six-four-cubic-cut}\leavevmode\hypertarget{work-E6T92}{}
If
\(C_{\mathbf G^*}(s)\ne C_{\mathbf G^*}(s)^\circ,\)
then \(R=D_4\) and \(3\mid u-1\).
The two cubic points in \(T^*\) are \(B\)-conjugate and lift to \((\mathbf G_{\mathrm{sc}}^*)^{F^*}\).
\end{proposition}
\begin{proof}
By \textup{Lemma~\ref{exc:six-four-mark}}, we work on \(T^*\).
If an odd prime \(t\) divides \(|\bar s|\), \(C_{\mathbf G^*}(s)\) lies
in a torus or an \(A_3\) Levi \(\mathbf L^*\).
The derived group of \(\mathbf L^*\) is simply connected, since the \(A_3\) centre
upstairs has order prime to \(3\). Thus, \(C_{\mathbf L^*}(s)\) is connected.
If \(R=D_5\), then \(C/C^\circ\) embeds in the diagram group of \(D_5\)
times the signs on \((\Q R)^\perp\). Thus, \(C/C^\circ\) is a \(2\)-group and embeds in \(Z_3\), so it is trivial.
If \(|\bar s|\) is a power of \(2\), including \(\bar s=1\), the two lemmas
\textup{\ref{exc:six-four-residual}} and \textup{\ref{exc:six-four-component}} give
\(C\ne C^\circ\) only for \(R=D_4\) at \(|b|=3,a=b^{-1}\).
Thus, the two points are \(F^*\)-fixed for \(3\mid u-1\).
The transposition in \(B/Q\) swaps the pairs \((a,b)\) and \((b,a)\).

By \citeby[(10.23)]{FeitMS}, in standard \(D_4\) position take
\(t_0=(\omega_1^\vee+\omega_6^\vee)(\zeta_3)\), with coroot coordinates \((2,2,3,4,3,2)\)
for \(\omega_1^\vee+\omega_6^\vee\).
Then, \(\alpha_i(t_0)=\zeta_3\) for \(i=1,6\), and \(1\) otherwise.
Transport \(t_0\) to \(\tilde s\in\mathbf T_{\mathrm{sc}}^*\) by \(W\).
Since \(v\in W(D_4)\), it fixes \(\tilde s\) and \(F^*(\tilde s)=\tilde s^u=\tilde s\).
\(\pm v\in W(D_4)\), so the derived factor \(D_4\) is split.
Consequently, the characters in \(\mathcal E(X,s)\) have central character \(1_{Z(X)}\).
Since \(C^{F^*}\) contains \(P^*\) and \(|C/C^\circ|=3\), the \(\ell'\)-cut on
\(\mathcal E(X,s)\) is the \(\ell'\)-cut on the unipotent labels of \(D_4(q)\)
with their \(C_3\)-action.
\end{proof}

\begin{proposition}[The torus correspondence]
\label{exc:six-four-base}
Let \(M=N_X(P)\). Then, the equivariant correspondence \(\widetilde\Omega\)
pairs regular parents of \(\Irr_{\ell'}(X)\) with those of \(\Irr_{\ell'}(M)\).
\(\widetilde\Omega(\chi\nu)=\widetilde\Omega(\chi)\nu\) for \(\nu\in\Irr(\widetilde X/X)\)
and gives equal scalars on \(Z(\widetilde X)\).
If \(C=C^\circ\), \(\tilde\chi|_X\) and \(\tilde\psi|_M\) are irreducible.
\(\psi=\operatorname{Ind}_{M_\theta}^M(\lambda|_{M_\theta}\eta)\), with \(\lambda\)
dual to \(s\) on \(K\).
\end{proposition}
\begin{proof}
Take the regular overgroup \(\widetilde X\) of \textup{Theorem~\ref{exc:six-longest-descent}}
with torus \(\widetilde{\mathbf T}\).
By \textup{Lemma~\ref{exc:six-four-mark}}, \(C_{\widetilde{\mathbf G}}(\mathbf S_4)=\widetilde{\mathbf T}\)
for the Sylow \(4\)-torus \(\mathbf S_4\).
Thus, \(\widetilde M=N_{\widetilde X}(\widetilde{\mathbf T})\) satisfies \(\widetilde M\cap X=M\).
Let \(\tilde s\) be dual to \(\widetilde\theta\in\Irr(\widetilde T)\).
By Steinberg's theorem \citebyparen[Chapter~3]{ExcDM}, \(C_{\widetilde{\mathbf G}^*}(\tilde s)\) is connected,
since \([\widetilde{\mathbf G}^*,\widetilde{\mathbf G}^*]\) is simply connected.
Thus, we put \(\widetilde{\mathbf K}=\langle\widetilde{\mathbf T},U_\alpha:\alpha\in R\rangle\)
with \(R=\Phi(C_{\widetilde{\mathbf G}^*}(\tilde s))\).
Let \(\pi:\mathbf H\to[\widetilde{\mathbf K},\widetilde{\mathbf K}]\) be the simply connected cover
and \(\mathbf T_H\) the torus above \(\widetilde{\mathbf T}\cap[\widetilde{\mathbf K},\widetilde{\mathbf K}]\).
Since \(\alpha(\tilde s)=1\) for \(\alpha\in R\), torus duality gives
\(\widetilde\theta|_{\pi(\mathbf T_H^F)}=1\).
By Lang's theorem on \(\mathbf T_H\),
\(\widetilde K=\widetilde T\,\pi(\mathbf H^F)\) and
\(\widetilde T\cap\pi(\mathbf H^F)=\pi(\mathbf T_H^F)\).
Indeed, lift \(x\in\widetilde K\) to \((z,h)\in Z^\circ(\widetilde{\mathbf K})\times\mathbf H\).
Then, \(h^{-1}F(h)\in Z(\mathbf H)\le\mathbf T_H\).
By Lang's theorem, \(b\in\mathbf T_H\) with \(b^{-1}F(b)=h^{-1}F(h)\),
so \(hb^{-1}\in\mathbf H^F\).
Consequently, \(\widetilde\lambda\) is unique with
\(\widetilde\lambda|_{\widetilde T}=\widetilde\theta\) and \(\pi(\mathbf H^F)\le\ker\widetilde\lambda\).

Since \(W_{\tilde s}=W(R)\), \(\widetilde M_{\widetilde\theta}=N_{\widetilde K}(\widetilde{\mathbf T})\).
Thus, the extension map is \(\Lambda(\widetilde\theta)=\widetilde\lambda|_{\widetilde M_{\widetilde\theta}}\).
The two restrictions of \(\widetilde\lambda\) are equivariant under field, graph and \(\mathcal H_\ell\)-actions.
If \(\nu\in\Irr(\widetilde X/X)\), then \(\pi(\mathbf H^F)\le\ker\nu\),
so \(\Lambda(\widetilde\theta\nu)=\Lambda(\widetilde\theta)\nu\) with the appropriate restrictions.
Consequently, \citebyresult[Theorem~B and \S4.4]{RSST} gives \(\widetilde\Omega\) on the regular parents.
The \(4\)-Harish-Chandra label \(\eta\) for the torus pair \((\widetilde{\mathbf T},1_{\widetilde T})\)
labels both the Jordan source and \(\operatorname{Ind}_{\widetilde
M_{\widetilde\theta}}^{\widetilde M}(\widetilde\lambda\eta)\).
In particular, \(\tilde\chi,\tilde\psi\) have equal central characters on \(Z(\widetilde X)\).
By Lang's theorem on \(\widetilde{\mathbf T}\), inclusion gives \(\widetilde M/M\cong\widetilde X/X\).

If \(C_{\mathbf G^*}(s)\) is connected, \(W_s=W(R)\) fixes \(\tilde s\)
since \(\alpha(\tilde s)=1\) for each \(\alpha\in R\).
Thus, no nonidentity \(\nu\in\Irr(\widetilde X/X)\) fixes the series of \(\tilde s\)
or the \(\widetilde M\)-orbit of \(\widetilde\theta\).
By cyclic Clifford theory, \(\tilde\chi|_X\) and \(\tilde\psi|_M\) are irreducible.
Consequently, \((\tilde\chi\nu,\tilde\psi\nu)\) restricts to \((\chi,\psi)\).
\(\widetilde\lambda|_K=\lambda\) is dual to \(s\), with \(\lambda|_T=\theta\).
Thus, its value on \(Z(X)\) is \(\theta|_{Z(X)}\).
If \(C_{\mathbf G^*}(s)\) is disconnected, \(\widetilde\Omega\) pairs the orbits under \(D/S\).
By \textup{Proposition~\ref{exc:six-four-cubic-action}}, we obtain \((\chi,\psi)\) in those orbits.
\end{proof}

\begin{lemma}[The cubic labels]
\label{exc:six-four-cubic-base}\leavevmode\hypertarget{work-E6T93}{}
Take \(Q=B\cap W(D_4)\) and \(Q'\le B\) with \(Q'/Q=\operatorname{Alt}(3)\) in \(B/Q\cong\mathfrak S_3\).
With \(S_0=X/Z(X)\), we put \(D=\mathbf G_{\mathrm{ad}}^F\).
Thus, we treat \(\mathcal E(X,s)\) from {\rm Proposition~\ref{exc:six-four-cubic-cut}} for \(|s|=3\).
For the exceptional cover of \({}^2E_6(2)\), by {\rm \citeby[Lemma~4.1(2)]{RSF}}, we obtain \(\imn(S_0,\ell)\).
The cubic series on \(X,M\) have four diagonal orbits of size \(3\) and two of size \(1\) each.
The correspondence through \(Q\) is \(\mathcal H_\ell\)-equivariant.
\end{lemma}
\begin{proof}
For the cubic weight \(\theta\), \(M_\theta/T=Q'\)
by \textup{Lemma~\ref{exc:six-four-component}}.
Then, we put \(V_2=\langle n_w,\mathbf T[2^\infty]:w\in W\rangle\) for the Tits lifts \(n_w\).
Then, \(V_2\) is \(F\)-stable and \(V_2\cap\mathbf T\) is \(2\)-primary.
Each rational \(w\in B\) has a lift in \(V_2^F\):
for \(x\in V_2\) above \(w\), the discrepancy \(x^{-1}F(x)\in\mathbf T[2^\infty]\)
is in the image of \(F-1\) on \(\mathbf T[2^\infty]\).
If \(r=2\), \(\mathbf T[2^\infty]=1\).
Thus, \(\theta\) is trivial on \(V_2^F\cap T\), and we extend it by \(1\) on \(V_2^F\cap M_\theta\).
The normalization \(\Lambda_\theta|_{V_2^F\cap M_\theta}=1\) gives equivariance under inversion,
\(\mathcal H_\ell\) and conjugation by \(V_2^F\).
Also, \(\theta|_{Z(X)}=1\) by \textup{Proposition~\ref{exc:six-four-cubic-cut}}.
Consequently, Clifford induction gives
\(\Irr(M\mid\theta)=\{\operatorname{Ind}_{M_\theta}^M(\Lambda_\theta\eta):\eta\in\Irr(Q')\}\),
and the index \([B:Q']=2\) and all degrees of \(Q'\) are prime to \(\ell\).

On the Gaussian eigenspace, \(Q=\langle j,k,h\rangle\), where
\(j=iI\), \(k=\operatorname{diag}(1,-1)\) and \(h\) swaps the coordinates.
Thus, \(Z(Q)=\langle j\rangle\) and \([k,h]=j^2\).
The matrices \(k,h\) have no common eigenline in \(V_i=\Q(i)^2\) or \(\overline V_i\).
Thus, \(V_i,\overline V_i\) are irreducible with \(j\)-scalars \(i,-i\), respectively.
The degree sum \(16=8+2\cdot2^2\) leaves the eight linear labels of \(Q/\langle j^2\rangle\).
\(B\) fixes \(j\) and induces \(\operatorname{GL}_2(2)\) on \(Q/\langle j\rangle\).
Indeed, an element \(b\) in the kernel acts by \(k\mapsto\pm k,\ h\mapsto\pm h\).
Since \([k,h]=-I\), conjugation by \(q\in Q\) gives the same signs.
Then, \(q^{-1}b\) centralizes \(k,h\), so it is scalar on \(V_i\).
The finite scalars in \(\Q(i)\) lie in \(\langle j\rangle\), so \(b\in Q\).

If \(\eta(j)=\pm1\), the linear labels \(\eta\) form an affine plane over
\(\operatorname{Irr}(Q/\langle j\rangle)\).
Since \(1-c_3\) is invertible for a generator \(c_3\in Q'/Q\), one label is fixed.
Thus, \(c_3\) cycles the other \(3\).
A fixed linear \(\eta\) extends to \(Q'\) by value \(1\) on a complement \(C_3\).
The extension \(\widehat\eta\) of \(2\)-power order is unique, so \(B\) fixes \(\widehat\eta\).
The modules \(V_i,\overline V_i\) extend the two nonlinear labels to \(B\).
Thus, the four distinguished extensions \(\widehat\eta\) have values in \(\Q(i)\),
and the remaining extensions are \(\widehat\eta\nu\) with \(\nu\in\Irr(Q'/Q)\).
Each orbit of size \(3\) gives \(\operatorname{Ind}_Q^{Q'}\eta\).

By \citeby[\S4]{RSST}, the torus pair \((\mathbf T_{D_4},1)\) in split adjoint \(D_4\)
gives the \(\ell'\)-unipotent labels from \(Q\), equivariantly under \(Q'/Q\) and \(B/Q\).
The relative Weyl group is \(Q\) since \(U_i\) is regular for \(D_4\).
By \citeby[proof of Proposition~10.9, Step~3]{FeitMS}, orbits of size \(3\) give one
character of \(X\) and fixed labels \(\eta\) give diagonal triples.
On \(M\), Clifford induction from \(Q\) gives the same orbit lengths.
Consequently, \(D/S_0\) has two orbits of size \(1\) and four of size \(3\) on each side.

The field \(\Q(i)\) is fixed by \(\mathcal H_\ell\) since \(\ell\equiv1\bmod4\).
If \(\theta^\sigma=\theta\), \(\sigma\) fixes \(\mu_3\) and the local labels.
If \(\theta^\sigma=\theta^{-1}\), choose a transposition \(bQ\in B/Q\) returning \(\theta^{-1}\) to \(\theta\).
Then, \(b\) fixes \(\widehat\eta\) and inverts \(Q'/Q\), so \(\nu^{b\sigma}=\nu\) for each cubic twist \(\nu\).
\(b\) fixes each moving orbit indexed by \(\eta(j)\).
Thus, \(\mathcal H_\ell\) fixes \(\Irr(M\mid\theta)\).
By \citeby[proof of Proposition~10.9, Step~4]{FeitMS}, each \(\chi\in\mathcal E(X,s)\) has values in \(\Q\).
\end{proof}

\begin{proposition}[Matching the triples]
\label{exc:six-four-cubic-action}\leavevmode\hypertarget{work-E6T94}{}
Match the \(\gamma\)-fixed members \(\chi_0,\psi_0\) of corresponding triples.
Then, match \(\chi_0^d,\psi_0^d\) for \(d\in D/S_0\).
Thus, the bijection on \(\mathcal E(X,s)\) is \(\Aut(X)_P\times\mathcal H_\ell\)-equivariant.
\end{proposition}
\begin{proof}
Write \(T_D\) for the marked torus of \(D\) and put \(T_0=T_D\cap S_0\).
By Lang's theorem on the torus, \(T_D/T_0\cong D/S_0=C_3\), and both Weyl quotients are \(B\).
The lifts of \(s\) dual to the extensions of \(\theta\) are rational since \(u\equiv1\bmod3\).
Thus, \(Q\) fixes each lift, and \(Q'/Q\) translates it by \(Z_3\) via
the lift commutator in \citeby[proof of Proposition~10.9, Step~1]{FeitMS}.
Given \(t\in T_D\) and \(w\in Q'\), the change under conjugation by \(t\)
is \(\vartheta([t,n_w])\) for a lift \(\vartheta\) of \(\theta\).
By torus duality, it equals \((\vartheta^w/\vartheta)(t)\) up to inversion.
Consequently, \(T_D/T_0\) acts by twists in \(\Irr(Q'/Q)\).
Thus, \(D/S_0\) fixes each singleton \(\psi\).
Each triple is a regular orbit \(\psi^{D/S_0}\).

Take the marked inversion \(j_0\), corrected by \(\mathbf T[2^\infty]\)
as in \textup{Lemma~\ref{exc:six-four-cubic-base}} for \(V_2\).
Then, a transposition \(bQ\in B/Q\) returns \(\theta^{j_0}\) to \(\theta\).
Since \(j_0\) acts identically on \(B\) under conjugation, \(bj_0\) fixes \(\widehat\eta\) and inverts \(Q'/Q\).
Thus, on \(\widehat\eta\nu\) it acts by \(\nu\mapsto \nu^{-1}\).
On characters, the pinned \(\gamma\) is \(d\,bj_0\) for a rotation \(d\in D/S_0\).
The prime field acts by \(r\) on the lattice and trivially on \(B\).
If \(\phi\) inverts \(\theta\), then \(b\) returns the weight with its \(Q\)-orbit.
Thus, \(\phi\) stabilizes each triple \(\psi^{D/S_0}\).
A correction by \(S_0\) returning \(P\) is unique modulo \(N_{S_0}(P)\),
which acts trivially on \(\Irr(N_{S_0}(P))\).
Hence, \([\phi,\gamma]\in\operatorname{Inn}(S_0)\) fixes each local \(\psi\).
Consequently, the unique local \(\gamma\)-fixed member \(\psi_0\) satisfies \(\psi_0^\phi=\psi_0\).
By \citeby[proof of Proposition~10.9, Step~4]{FeitMS}, the global member \(\chi_0\) is also field-fixed.
Since \(\phi\) acts on \(D/S_0\) by the \(r\)-power and \(\gamma\) by inversion,
the pairs \((\chi_0^d,\psi_0^d)\) for \(d\in D/S_0\) are equivariant.
The singletons keep their \(Q\)-labels.
Since \(Z(X)\) is an \(\ell'\)-group, \(M/Z(X)=N_{S_0}(PZ(X)/Z(X))\).
Finally, inflation to \(X,M\) is \(\mathcal H_\ell\)-equivariant by
\textup{Lemma~\ref{exc:six-four-cubic-base}} for \((\chi,\psi)\).
\end{proof}

\begin{proposition}[Global extensions]
\label{exc:six-four-cubic-global}\leavevmode\hypertarget{work-E6T95}{}
For the cubic class \(\tilde s\), each matched \(\chi\) admits an
\(\mathcal H_\ell\)-fixed extension to \(\Aut(S_0)_\chi\).
\end{proposition}
\begin{proof}
By \citeby[(10.23)]{FeitMS}, we choose the \(\gamma\)-fixed \(\tilde s\in\mathbf G_{\mathrm{sc}}^*\)
whose Levi has nodes \(2,3,4,5\).
Thus, in both positions, \(q\) and \(-q\) give the split factor \(D_4(q)\).
Thus, the parent \(\rho\) on \(D\) is \(\varepsilon R_{\mathbf K}^D(\lambda\tau_K)\)
by \citeby[(10.5)]{FeitMS}.
The character \(\lambda\) is dual to \(\tilde s\) on \(K=\mathbf K^F\), and \(\tau_K\) is from
the adjoint \(D_4(q)\).
Thus, we choose \(\tau\) fixed by the diagram reflection \(\gamma|_{D_4}\).
Such a label exists in every \(C_3\)-orbit by \textup{Lemma~\ref{exc:six-four-cubic-base}} for \(B/Q\).

Suppose that \(\epsilon=1\). Put \(b=0\) if \(r\equiv1\bmod3\) and \(b=1\) otherwise.
Then, \(b=1\) implies \(2\mid f\).
The supplement of \(K\) is generated by \(\gamma\) and \(n_0^b\phi\), where
\(n_0\) is the pinned longest lift and \(\phi=F_r\).
Indeed, \(n_0^2=1\) in \(D\), and \(n_0\) satisfies \(n_0\phi=\phi n_0,\ n_0\gamma=\gamma n_0\).
These lifts fix \(\lambda,\tau\), because \(n_0\) induces the diagram action of \(\gamma\)
on \(D_4\) modulo \(W(D_4)\).
Thus, \(\widehat\lambda(\gamma)=\widehat\lambda(n_0^b\phi)=1\).
By \citeby[Proposition~8.5 and its proof]{RSST} at the torus pair for \(d=4\),
\(\tau\) has an \(\mathcal H_\ell\)-fixed extension \(\widehat\tau\).
Consequently, we choose the source \(\widehat\lambda\,\widehat\tau\) via conjugation on \(D_4(q)\).

The rational opposites \(\mathbf P^\pm\) have \(|R_u(\mathbf P^\pm)^F|=q^{36-12}=q^{24}\).
Since \(C_{\mathbf G_{\mathrm{sc}}^*}(\tilde s)=\mathbf K^*\),
\(\operatorname{Ind}_{P^\pm}^D(\lambda\tau_K)=\rho\).
The intertwiners in \textup{Lemma~\ref{exc:six-four-rational-opposites}} have denominator \(q^{12}\)
and act on the cosets exchanging \(\mathbf P^+,\mathbf P^-\).
If \(\lambda^\sigma=\lambda^{-1}\), then \(n_0\) returns \(\lambda^\sigma\) to \(\lambda\).
\(n_0\) centralizes \(\gamma,n_0^b\phi\), and \(\widehat\tau^{n_0}=\widehat\tau\).
Consequently, the normalized intertwiner gives \(\widehat\rho^\sigma=\widehat\rho\).
Suppose that \(\epsilon=-1\). Then, \(r\equiv-1\bmod3\) and \(f\) is odd.
In the \(-q\) position, we choose \(\mathbf P\) with Levi \(\mathbf K\) and \(\gamma(\mathbf P)=\mathbf P\).
\(\widehat\tau_\gamma\) is rational by \citeby[Theorem~7.4]{RSST}.
Put \(Y_\gamma\) for the character on \(D\langle\gamma\rangle\) from \(\lambda\widehat\tau_\gamma\)
and \(\lambda(\gamma)=1\), as in \citeby[proof of Lemma~4.19]{FeitMS}.
The correction \(n_0\) takes \(\lambda^{-1}\) to \(\lambda\) and \(U=R_u(\mathbf P)\) to \(U^{n_0}\).
Since \(C_{U^*}(\tilde s)=C_{(U^{n_0})^*}(\tilde s)=1\), \textup{Lemma~\ref{exc:six-equivariant-radicals}}
compares the two \(\gamma\)-stable radicals.
Thus, \(\sigma\) acts only on \(\lambda\), and the correction by \(n_0\) gives \(Y_\gamma^\sigma=Y_\gamma\).
The same correction on \(R_{\mathbf K}^D(\lambda\tau_K)\) gives \(\rho^\sigma=\rho\) and \(\rho^\phi=\rho\).
By \citeby[(10.5)]{FeitMS}, \(\langle Y_\gamma|_D,\rho\rangle=\pm1\).
By \textup{Lemma~\ref{red:cyclic-coprime-extension}}, we obtain a rational \(\widehat\rho_\gamma\).
On the odd factor \(C_f\), the unique real extension \(\widehat\rho_f\) is rational
by \citeby[Lemma~3.1]{FeitMS}.
Thus, \citeby[Lemma~7.1]{RSST} combines \(\widehat\rho_\gamma,\widehat\rho_f\) over \(C_{2f}\).
For \(\chi=\rho|_{S_0}\) irreducible, choose \(\widehat\rho|_{\Aut(S_0)_\chi}\).
Otherwise, let \(V_{\chi_0}\) be the isotypic space for the \(\gamma\)-fixed member \(\chi_0\).
Then, \(\langle\rho|_{S_0},\chi_0\rangle=1\), and \(\Aut(S_0)_{\chi_0}\) acts on \(V_{\chi_0}\).
Since both \(\widehat\rho\) and \(\chi_0\) are \(\mathcal H_\ell\)-fixed,
the character \(\widehat\chi_0\) on \(V_{\chi_0}\) is \(\mathcal H_\ell\)-fixed.
Consequently, \(\widehat\chi_0^d\) covers \(\chi_0^d\) for \(d\in D/S_0\).
\end{proof}

\begin{proposition}[The cubic comparison]
\label{exc:six-four-cubic-all}\leavevmode\hypertarget{work-E6T96}{}
For the disconnected \(D_4\) series, \((\chi,\psi)\succeq_c\) on \(M=N_X(P)\)
with the matching of {\rm Proposition~\ref{exc:six-four-cubic-action}} for \(|s|=3\).
\end{proposition}
\begin{proof}
Take a cubic lift \(\vartheta\in\Irr(T_D)\) of \(\theta\), with \(B\)-inertia \(Q\).
The three lifts \(\vartheta\nu\) form one \(Q'/Q\)-orbit.
Thus, for a choice of \(\vartheta\), the transposition \(bQ\) with \(b=\operatorname{diag}(i,1)\) on \(U_i\)
returns \(\vartheta^{-1}\) to \(\vartheta\).
Indeed, \(b\in W(D_5)\) has an additional sign change on \(e_5\).
Put \(B_2=\langle Q,b\rangle\). Then, each \(Q'/Q\)-orbit has a \(b\)-fixed \(\eta\).
If \(\eta\) is linear, extend it to \(B_2\) by \(\widehat\eta(b)^2=\eta(b^2)\)
with \(\widehat\eta(b)\in\mu_4\).
If \(\eta\) is nonlinear, we choose the Gaussian \(B\)-module or its conjugate.
Then, \(v\) acts by a scalar \(\zeta\in\mu_4\).

With \(E=\langle\phi,\gamma\rangle\), let \(A_M\) be the marked normalizer in \(D\rtimes E\).
In \(A_M/T_D\), choose \(J\) for inversion and \(\Phi\) for the prime field.
Thus, \(J,\Phi\) act identically on \(B\) under conjugation, and \([J,\Phi]=1\).
The marked Frobenius \(\operatorname{Int}(n_v)J^e F_q\), with \(\epsilon=(-1)^e\),
gives \(J^2=1\) and \(\Phi^f=v^{-1}J^e\).
The lifts have corrections in \(\mathbf T_D[2^\infty]\) by Lang's theorem.
The relations present \(A_M/T_D\), since the bound \(96(2f)\) equals \(|A_M/T_D|\).
Thus, on \(\langle B_2,J,\Phi\rangle\) let \(J\) act by \(1\) and \(\Phi\) by \(\alpha I\),
where \(\alpha^f=\zeta^{-1}\) and \(\alpha\in\mu_{4f_2}\).
Since \(v_2(\operatorname{ord}_\ell(r))=2+v_2(f)\), \(4f_2\mid\ell-1\).
Consequently, the extension \(\widehat\eta\) is \(\mathcal H_\ell\)-fixed.

Put \(I=(A_M)_\vartheta\). Since \(\vartheta^\Phi,\vartheta^J\in\{\vartheta,\vartheta^{-1}\}\),
\(I/T_D\le\langle B_2,J,\Phi\rangle\).
The correction by \(b\) makes \(I\to E\) onto.
Put \(L_2=\langle V_{2,D}^F,J,\Phi\rangle\) with the adjoint version \(V_{2,D}\) of \(V_2\)
and its lifts for \(J,\Phi\).
The relation \(\Phi^f=v^{-1}J^e\) lifts via \(n_v^{-1}J^e\) in \(L_2\).
Thus, \(L_2\cap M_D\) lies in \(V_{2,D}^F\) after reducing the \(J,\Phi\) exponents.
In particular, \(L_2\cap T_D\le\mathbf T_D[2^\infty]\).
Consequently, \(L_2\cap T_D\le\ker\vartheta\), and we extend \(\vartheta\)
by \(\widehat\vartheta|_{L_2\cap I}=1\).

Put \(\widehat\pi=\operatorname{Ind}_I^{A_M}(\widehat\vartheta\,\widehat\eta|_I)\).
Its restriction \(\pi\) to \(M_D\) is irreducible by Clifford induction since \(A_M=M_DI\).
If \(\vartheta^\sigma=\vartheta\), \(\widehat\vartheta^\sigma=\widehat\vartheta\) and
\(\widehat\eta^\sigma=\widehat\eta\).
If \(\vartheta^\sigma=\vartheta^{-1}\), then \(\widehat\vartheta^{n_b\sigma}=\widehat\vartheta\)
by the normalization on \(L_2\), and \(\widehat\eta^{b\sigma}=\widehat\eta\)
by the extension on \(\langle B_2,J,\Phi\rangle\).
Consequently, \(\widehat\pi^\sigma=\widehat\pi\).
If \(\pi|_{M/Z(X)}=\psi\) is irreducible, \(\widehat\pi\) gives \(\widehat\psi\).
For the triple of \(\psi_0\), the \(\psi_0\)-isotypic subspace gives \(\widehat\psi_0\)
as in \textup{Proposition~\ref{exc:six-four-cubic-global}} for \(\chi_0\).
By \textup{Proposition~\ref{exc:six-four-cubic-action}}, the stabilizers of \(\chi,\psi\) agree.
Since \(\chi^\sigma=\chi\) and \(\psi^\sigma=\psi\) for \(\sigma\in\mathcal H_\ell\),
the joint stabilizer is \(\Aut(X)_{P,\chi}\times\mathcal H_\ell\).
Thus, the extensions give \(\mu_{y,\sigma}=\mu'_{y,\sigma}=1\).
Composition with conjugation on \(S_0\) gives the same scalar \(1\) on the common kernel.
Consequently, \((\chi,\psi)\succeq_c\) for every matched pair.
\end{proof}

\begin{lemma}[Classical factor extensions]
\label{exc:six-four-adjoint-sources}
Let \(H=\mathbf H^{F_H}\) be an adjoint classical group over \(\mathbb F_{q_H}\).
With \(A=H E(H)\), we put \(d_H=\operatorname{ord}_\ell(q_H)\).
Suppose that a Sylow \(d_H\)-torus has centralizer \(\mathbf T_H\), and put \(N=N_A(\mathbf T_H)\).
Then, the matched labels \((\tau,\eta)\) have \(\mathcal H_\ell\)-fixed extensions
\(\widehat\tau,\widehat\eta\) over \(A_\tau,N_\eta\), respectively.
The tensor extension \(\bigotimes_i\widehat\tau_i\) with equal factors permuted is
\(\mathcal H_\ell\)-fixed,
as is that of \(\bigotimes_i\widehat\eta_i\).
\end{lemma}
\begin{proof}
Put \(T_H=\mathbf T_H^{F_H}\).
For \((\mathbf T_H,1_{T_H})\), the trivial extension \(1_N\) and
\citeby[Proposition~8.5]{RSST} give \(\widehat\tau\) on \(A_\tau\) with values in \(\Q_\ell\).
Similarly, \citebyresult[Lemma~8.6]{RSST} gives \(\widehat\eta\) on \((N/T_H)_\eta\)
with values in \(\Q_\ell\).
Thus, both extensions on \(A_\tau,N_\eta\) are \(\mathcal H_\ell\)-fixed by \citeby[\S2]{RSST}.
Given a permutation cycle \((i_1,\ldots,i_e)\), the trace is
\(\widehat\tau_{i_1}(a_{i_e}\cdots a_{i_1})\) for the component maps \(a_i\).
For the local maps \(b_i\), the trace is \(\widehat\eta_{i_1}(b_{i_e}\cdots b_{i_1})\).
Thus, the trace products lie in \(\Q_\ell\) by \textup{Proposition~\ref{exc:six-negative-central-product}}.
Consequently, if \(z\) fixes the tensor labels and \(\sigma\in\mathcal H_\ell\), \(\widehat\tau^{z\sigma}=\widehat\tau\) and \(\widehat\eta^{z\sigma}=\widehat\eta\).
\end{proof}

\begin{lemma}[The block types]
\label{exc:six-four-blocks}\leavevmode\hypertarget{work-E6T97}{}
Suppose that an odd prime \(t\) divides \(|\bar s|\).
Then, \(C_{\mathbf G^*}(s)\) is a Levi with \(R=\varnothing,A_1^2\) or \(A_3\).
If \(R=A_1^2\), the adjoint factor is \(\mathrm{PGL}_2(q^2)\).
For \(R=A_3\) it has signed size \(-\epsilon q\).
Thus, \(\widehat\tau,\widehat\eta\) are as in {\rm Lemma~\ref{exc:six-four-adjoint-sources}} for these \(R\).
\end{lemma}
\begin{proof}
Take the least odd \(t\mid|\bar s|\), and \(y\in\langle s\rangle\) of order \(t\).
Thus, \(\mathbf K_0^*=C_{\mathbf G^*}(\langle y\rangle)\) is independent of \(y\) within \(\langle y\rangle\).
By \textup{Lemma~\ref{exc:six-four-mark}}, \(\mathbf K_0^*=\mathbf T^*\) off the six lines.
Then, \(C=\mathbf T^*\) and \(\tau=\eta=1\).
Otherwise, take \(x=0\) by \(B\)-conjugacy.
Then, the roots \(R_0=D_3=A_3\) lie on the zero plane and \(e_5\).
The restriction of \(v\) there has odd sign parity.
Thus, \(c_0=-v|_{R_0}\) lies in \(W(A_3)=\mathfrak S_4\) and has order \(4\).
It is a \(4\)-cycle, with \(F^*=-u c_0\) on \(R_0\).

In the adjoint \(A_3\)-torus write the coordinates of \(s\) as \((z_1,z_2,z_3,z_4)\)
up to common scalar.
Since \(s\) is rational, \(c_0\) permutes the blocks of equal \(z_i\).
Each \(c_0\)-invariant partition of \(\mathbb Z/4\) is by cosets of a subgroup \(L_0\).
Hence, \(k=[\mathbb Z/4:L_0]\) is \(1,2\) or \(4\).
Thus, the subsystem \(R\) is \(A_3,A_1^2,\varnothing\), respectively.
The derived \(A_3\) in \(\mathbf K_0^*\) is simply connected since \(\mu_4\cap Z_3=1\) upstairs.
Consequently, \(C=C^\circ\) by Steinberg's theorem in \(\mathbf K_0^*\) \citebyparen[Chapter~3]{ExcDM}.
The blocks give the Levi \(C=\mathbf K_R^*\).

With \(K_R=\mathbf K_R^F\), we choose \(\lambda\in\Irr(K_R)\) dual to \(s\), with \(\lambda|_T=\theta\).
Then, \(\chi=\varepsilon R_{\mathbf K_R}^X(\lambda\tau)\) by \citeby[(10.5)]{FeitMS}.
Also, \(M_\theta=N_{K_R}(\mathbf T)\) has quotient \(W(R)^v\) over \(T\).
Thus, \(\psi=\operatorname{Ind}_{M_\theta}^M(\lambda|_{M_\theta}\eta)\) with the matching in
\textup{Proposition~\ref{exc:six-four-base}}.
Since \(P^*\le T^*\), \([G^*:C^{F^*}]_\ell=1\).
If \(k=2\), \(F^*\) has a \(2\)-cycle on the lines of \(R\), and \((F^*)^2\) acts by \(-q^2\).
Thus, \(H=\mathrm{PGL}_2(q^2)\) with nonsplit \(\mathbf T_H\) and relative group \(C_2\).
Since \(d_H=\operatorname{ord}_\ell(q^2)=2\), the two torus labels match \(1,\operatorname{St}\).
If \(k=1\), the relative group is \(C_4\) and \(d_H=4\).
The \(\ell'\)-labels of \(A_3\) are the four hooks \(\mu\vdash4\) by \citeby[\S13.8]{ExcCarter},
since a hook of length \(4\) gives the denominator factor \(q^4-1\).
On the primitive plane \(U_4=\{(a,b,-a,-b)\}\) of \(c_0\), every root satisfies \((e_i-e_j)|_{U_4}\ne0\).
Consequently, its Sylow \(4\)-torus has centralizer \(\mathbf T_H\).
In \(\mathrm{PGL}_2(q^2)\), the Sylow \(2\)-torus is \(\mathbf T_H\).
By \textup{Lemma~\ref{exc:six-four-adjoint-sources}}, we obtain \(\widehat\tau,\widehat\eta\) for \(k=1,2\).
\end{proof}

\begin{proposition}[A graph fixed parabolic]
\label{exc:six-four-average}\leavevmode\hypertarget{work-E6T98}{}
Suppose that \(t\mid|\bar s|\) is odd.
If a pure graph \(h\) occurs, \(\mathbf K_0\) has an \(h\)-fixed parabolic \(\mathbf P_0\).
So does \(\mathbf K_R\), except when \(k=2\) and \(h\) fixes both blocks.
When \(\mathbf K_R\) has such a parabolic,
\((\chi,\psi)\succeq_c.\)
\end{proposition}
\begin{proof}
Suppose that a pure graph element \(h\) occurs in the stabilizer. Then, \(h|_{X^*(\mathbf T)}=-w\) with \(w\in B\).
Then, \(h(s)=s\), \(h(y)=y\), and \(h\) normalizes \(W(R_0)\).
\(h^2\in W(R)\) since \(C_{\mathbf G^*}(s)\) is connected.
Thus, \(A=\langle h,W(R_0)\rangle\) has order dividing \(2|W(R_0)|\), prime to \(t\).
Let \(y_0\) be an integral cocharacter above \(y\) modulo \(t\), and put
\(Y=\sum_{a\in A}a(y_0)\).
Then, \(Y\) is \(A\)-fixed and \(Y\equiv |A|y_0\bmod t\).
Thus, \(\alpha(Y)=0\) for \(\alpha\in R_0\), by reflection invariance.
If \(\alpha\notin R_0\), \(\alpha(Y)\ne0\bmod t\).
Consequently, after scaling \(Y\) in \(Y(\mathbf T)_\Q\), the parabolic \(\mathbf P(Y)\)
has Levi \(\mathbf K_0\) and is fixed by \(h\).

Suppose that \(R_0=A_3\).
Since \(-v^2\) fixes \(y\), the difference between \(h\) and \(-v^2\)
belongs to \(W(R_0)^v=\langle c_0\rangle\).
Thus, \(h|_{R_0}=-c_0^j\) for some \(j\).
On the blocks, \(h\) induces a translation \(\pi\) of order dividing \(2\) on \(\mathbb Z/k\).
If \(k>1\) and \(\pi\ne1\), assign distinct rational \(d_i,-d_i\) to each pair \(i\).
Their weighted sum is \(0\) since each block has size \(4/k\).
Thus, the values give \(Z\) in the \(A_3\) cocharacter space, with \(h(Z)=Z\).
Its zero roots in \(R_0\) are exactly \(R\).
For small \(\delta\in\Q_{>0}\), \(\alpha(Y+\delta Z)\ne0\) for \(\alpha\notin R_0\).
An integral multiple of \(Y+\delta Z\) gives the parabolic with Levi \(\mathbf K_R\).
If \(k=1\), \(\mathbf P(Y)\) has Levi \(\mathbf K_R\).
For \(k>1\) and \(\pi=1\), each block is \(h\)-fixed.
Then, the distinct values \(z_i\) satisfy \(z_i^2=a_0\) for a single scalar \(a_0\).
Consequently, \(k=2\), \(r\ne2\), and \(z_1/z_2=-1\).
On the line \(\Q(1,1,-1,-1)\), \(h\) acts by \(-1\).

Without a pure graph, let \(\mathbf P_R\) be any parabolic with Levi \(\mathbf K_R\).
Otherwise, take the \(h\)-fixed \(\mathbf P_R\).
A graph-free coordinate stabilizer element \(b\) acts via \(\widetilde{\mathbf K}_R\), since its Weyl action is in \(W(R)\).
Thus, the coordinate translates of \(\mathbf P_R\) give the product radical \(U\).
By \textup{Proposition~\ref{exc:e6-central-pullback}}, take the sources \(\Lambda\widehat\tau,\Lambda\widehat\eta\)
on the common cover, with \(\widehat\tau,\widehat\eta\) from \textup{Lemma~\ref{exc:six-four-blocks}}.
Given \(z\) in the joint stabilizer with \(\theta^{z\sigma}=\theta\), torus duality gives \(\Lambda^{z\sigma}=\Lambda\).
\(\tau^z=\tau,\eta^z=\eta\) by the matching.
Thus, \((\Lambda\widehat\tau)^{z\sigma}=\Lambda\widehat\tau\) and
\((\Lambda\widehat\eta)^{z\sigma}=\Lambda\widehat\eta\).
Since \(C_{\mathbf G^*}(s)=\mathbf K_R^*\), \(C_{U^*}(s_\Pi)=C_{(U^z)^*}(s_\Pi)=1\).
By \textup{Proposition~\ref{exc:e6-central-pullback}}, we obtain \(\succeq_c\)
with common scalar \(\Lambda\), also for noncyclic split inertia.
\end{proof}

\begin{proposition}[The split two-block case]
\label{exc:six-four-split-block}\leavevmode\hypertarget{work-E6T99}{}
If \(\epsilon=1\), \(k=2\) and \(h\) fixes both blocks, then
\((\chi,\psi)\succeq_c.\)
\end{proposition}
\begin{proof}
Put \(K_1=K_R\). In \(\mathbf K_1/Z^\circ(\mathbf K_0)\), the central cocharacter line is
\(L=\Q(1,1,-1,-1)\) in block coordinates.
Since \(c_0|_L=-1\), the action \(F/q=-\epsilon c_0\) on \(L\) is \(\epsilon\).
Thus, for \(\epsilon=1\), the two opposite \(\mathbf P^\pm\) of \(\mathbf K_0\) with Levi
\(\mathbf K_1\) are rational.
The block sizes \(2,2\) give \(|R_u(\mathbf P^\pm)^F|=q^4\).
Since \(C_{\mathbf G^*}(s)=\mathbf K_1^*\), \citeby[(10.5)]{FeitMS} gives irreducible
Harish-Chandra induction of \(\lambda\tau\) to \(K_0\).

Take \(B=(M\rtimes J)_\theta\) and \(D_\lambda=(K_1B)/\ker\lambda\), with \(J=\Aut(X)_{P,\chi}\).
Thus, the source on \((K_1B)\times_J D_\lambda\) is \(\Lambda\widehat\tau\) from
\textup{Lemma~\ref{exc:six-four-blocks}}.
On the larger cover \((K_0B)\times_J D_\lambda\), the base intersection is \(K_1\),
since the Weyl action of \(B\cap K_0\) lies in \(W(R)\).
The stabilizer elements permute \(\mathbf P^+,\mathbf P^-\).
Thus, \textup{Lemma~\ref{exc:six-four-rational-opposites}} with coefficient \(q^{-2}\)
gives \(\widehat\rho_0\) on \((K_0B)\times_J D_\lambda\).
On that cover, \(\widehat\rho_0\) and \(\Lambda\widehat\tau\) give equal \(\mu_{z,\sigma}\)
and scalar \(\Lambda(c,a)\) at the centralizing pairs \((c,a)\).
On \(B\times_J D_\lambda\), the local source remains \(\Lambda\widehat\eta\).
Then, we choose \(\mathbf P(Y)\) with Levi \(\mathbf K_0\) from \textup{Proposition~\ref{exc:six-four-average}}.
Since \(C_{\mathbf G^*}(s)\le\mathbf K_0^*\), both dual radical centralizers are \(1\).
Transitivity gives \(\chi\) up to sign on \(X\).
Consequently, the common section \(J\to D_\lambda\) gives \((\chi,\psi)\succeq_c\).
If \(\epsilon=-1\), Frobenius swaps \(\mathbf P^+,\mathbf P^-\).
\end{proof}

\begin{lemma}[Opposite parabolics with a fixed normalization]
\label{exc:six-four-rational-opposites}
Let \(P_\pm=LU_\pm\) be opposite rational parabolics in \(Y\), and suppose
\(\mathcal V_\pm=\operatorname{Ind}_{P_\pm}^{Y}\operatorname{Inf}_{L}^{P_\pm}V_\beta\)
are irreducible for \(\beta\in\Irr(L)\).
Assume \(|U_+|=|U_-|=a^2\), where \(a>0\) lies in
\((\Q^{\rm ab})^{\HH}\). Let \(B\) normalize \(Y\), permute
\(P_+,P_-\), and have associated source action \(Q\) on \(V_\beta\).
Then normalized induction on \(\mathcal V_+\) preserves the factor set,
centralizing scalars and mixed correcting functions of \(Q\) on every
joint stabilizer of \(\beta\).
\end{lemma}
\begin{proof}
For \(f\in\mathcal V_\pm\), put
\(A_\mp f(g)=\sum_{u\in U_\mp}f(ug)\).
The sums intertwine right translation and have the required
\(P_\mp\)-covariance. By irreducibility their composites are scalar.
Evaluate \(A_+A_-\) on a function supported on \(P_+\), with value
\(v\) at \(1\). Since \(U_-\cap P_+=1\), only \(u_-=1\)
contributes, leaving \(|U_+|v=a^2v\). Interchanging the signs gives
\(A_-A_+=a^2I\) as well. Thus \(J_{\mp,\pm}=a^{-1}A_\mp\)
are inverse.

For \(b\in B\), let \(C_bf(x)=Q(b)f(b^{-1}xb)\) and set
\(T_b=J_{+,b+}C_b\), with \(J_{+,+}=1\).
Conjugation reindexes the sums. Consequently, the inverse maps cancel
in \(T_bT_c\), leaving exactly the factor of \(Q(b)Q(c)\).
The same reindexing holds for a joint coefficient transport;
\(\sigma(a)=a\) leaves its correcting function unchanged.
If \(c\in C_B(Y)\), then \(C_cf(x)=Q(c)f(x)\) and no exchange
occurs, so \(T_c=Q(c)\). This proves the scalar assertion.
\end{proof}

\begin{lemma}[Frobenius on the source space]
\label{exc:six-four-frobenius}\leavevmode\hypertarget{work-E6T100}{}
Let \(\mathbf G\) be connected reductive with \(F\)-stable Levi \(\mathbf L\).
Write \(q=r^f\) for the field size of \(F\) and \(L=\mathbf L^F\).
Suppose that \(\mathbf P,F(\mathbf P)\) are opposite with Levi \(\mathbf L\) and \(F^2(\mathbf P)=\mathbf P\).
Put \(\mathbf V=R_u(\mathbf P)\) and assume \(d=\dim\mathbf V\) is even.
Given \(\beta\in\mathcal E(L,s)\) with \(C_{\mathbf G^*}(s)\le\mathbf L^*\),
we have that the pullback \((F^2)^*\) on its source space is \(q^d I\).
For the marked actions on \(E_6\), we have that the normalized maps \(\mathcal T_a\) give
the source functions \(\mu_{a,\sigma}\) on the induced character.
\end{lemma}
\begin{proof}
Put \(G=\mathbf G^F\) and take a prime \(\ell_0\nmid r|G||L|\) for
cohomology over \(\overline{\mathbb Q}_{\ell_0}\).
Then, \(s\) has order prime to \(\ell_0\).
By \citeby[Theorem~B$'$]{ExcBRJordan}, \(H_c^\bullet(Y_{\mathbf V})\otimes_L V_\beta\)
is concentrated in degree \(d\) and gives an irreducible \(G\)-module,
where \(V_\beta\) affords \(\beta\).
\(\dim(H_c^d(Y_{\mathbf V})\otimes_L V_\beta)=|G:L|_{r'}\beta(1)\) by the Jordan degree formula.
Write \(Y_{\mathbf V}=\{g\mathbf V:g^{-1}F(g)\in\mathbf V F(\mathbf V)\}\).
Then, \(Y_{\mathbf V}/L\to\{\,{}^g\mathbf P\,\}\) takes \(g\mathbf V\) to \({}^g\mathbf P\).
Its image consists of \(\mathbf P'\) opposite \(F(\mathbf P')\).
Indeed, if \(\mathbf P'={}^g\mathbf P\) is opposite \(F(\mathbf P')\), then
\(g^{-1}F(g)=v t w\) with \(v\in\mathbf V\), \(t\in\mathbf L\) and \(w\in F(\mathbf V)\).
By \citeby[corollary to Theorem~1]{LangFF}, we choose \(x\in\mathbf L\) with \(t=xF(x)^{-1}\).
Thus, \((gx)^{-1}F(gx)\in\mathbf V F(\mathbf V)\), and the choices of \(x\) are \(xL\).
If \(F^2(\mathbf P')=\mathbf P'\), choose \(g\) that conjugates
\((\mathbf P,F(\mathbf P))\) to \((\mathbf P',F(\mathbf P'))\).
Since \(F\) swaps both pairs, \(g^{-1}F(g)\in\mathbf L\).
Thus, we can take \(g\in G\) by Lang's theorem.
Consequently, the \(F^2\)-fixed parabolics form a \(G\)-orbit of size \(|G:L|\),
since a rational stabilizer of \(\mathbf P\) also fixes \(F(\mathbf P)\).
Above \({}^g\mathbf P\), the fibre consists of \(gl\mathbf V\) for \(l\in L\), all \(F^2\)-fixed.

Let \(R(l)\) denote right translation by \(l\in L\).
Then, the Lefschetz trace of \(F^2R(l)\) is \(0\) for \(l\ne1\) and \(|G:L||L|\) for \(l=1\).
Thus, the tensor with \(V_\beta\) has trace \(|G:L|\beta(1)\).
Since \(d\) is even, the trace on \(H_c^d(Y_{\mathbf V})\otimes_L V_\beta\) has positive sign.
\((F^2)^*\in\operatorname{End}_G(H_c^d(Y_{\mathbf V})\otimes_L V_\beta)\).
By \citeby[Corollary~1.6]{IsaacsCT}, we obtain scalar \(|G:L|\beta(1)/(|G:L|_{r'}\beta(1))=|G:L|_r\).
By the root count for \(\mathbf V\), \(|G:L|_r=q^d\).

Let \(a\) be a semilinear lift with \(aF=Fa\), as in \citeby[proof of Lemma~4.19]{FeitMS},
with field exponent \(n(a)\). Put \(e(a)=0\) if \(a(\mathbf P)=\mathbf P\), and \(1\) otherwise,
where \(a\) normalizes \(\{\mathbf P,F(\mathbf P)\}\).
Then, \(aF^{e(a)}\) acts on \(Y_{\mathbf V}\).
Define the pullback transport
\(\mathcal T_a=r^{-n(a)d/2}q^{-e(a)d/2}(aF^{e(a)})^*\)
and tensor \(\mathcal T_a\) with the source map on \(V_\beta\).
Since \(n(ab)=n(a)+n(b)\) and \(e(ab)\equiv e(a)+e(b)\pmod2\), the two factors \(q^{-d/2}\)
when \(e(a)=e(b)=1\) cancel the scalar \(q^d\) from \(F^2\).
Thus, \(\mathcal T_{ab}=\mathcal T_b\mathcal T_a\) on the relevant \(L\)-isotypic spaces for
\(\beta\) and \({}^a\beta\).
For the formal \(F\), the source map is \(1\) and \(\mathcal T_F=q^{-d}(F^2)^*=1\).

We test relations on \(X\) of type \(E_6\).
Then, the pinned quotient for \(X\) is \(C_f\times C_2\) when \(\epsilon=1\) and \(C_{2f}\)
when \(\epsilon=-1\), with \(\phi^f=\gamma\) for \(\epsilon=-1\).
Thus, modulo the formal \(F\), a lift of \(1\in\operatorname{Aut}(X)\) has \(n=0\)
and diagram class \(\gamma^0\).
The image in \((\mathbf X_{\mathrm{ad}})^F\) is \(1\).
In particular, a central representative \(z\) acts as \(1\) on \(Y_{\mathbf V}\).
Since \(\operatorname{Int}(l)\) has right factor \(R(l^{-1})\) for \(l\in L\),
the tensor of \(R(l^{-1})\) and the source operator on \(V_\beta\) is \(1\).
Thus, the tensor action of \(l\) is left translation by \(l\).
On a supplement of \(X\) acting on \(\mathbf L\), a central representative \(z\) has scalar
\(Q(z)\) on \(H_c^d(Y_{\mathbf V})\otimes_L V_\beta\).

For coefficient transport, we put \(D=aF^{e(a)+2m}\) with \(m\) sufficiently large.
Then, \(q^{-md}(F^{2m})^*=1\) on \(H_c^d(Y_{\mathbf V})\otimes_L V_\beta\).
The conjugation and diagram parts of \(D\) and translations by \(g\in G\) and \(l\in L\)
are rational over \(\mathbb F_{r^u}\) for some \(u>0\).
Thus, \((gR(l)D)^j\) is a positive Frobenius for some \(j>0\).
Put \(u=gR(l)D\), a finite endomorphism since \(u^j\) is Frobenius.
Take a model \(Y_0\) of \(Y_{\mathbf V}\) over a finite field, with \(u\) defined on \(Y_0\) and Frobenius \(\Phi\).
By \citeby[Theorem~2.3.2(b) and Remark~2.3.3(c)]{VarshavskyTrace}, for \(k\gg0\) the alternating trace \(a_k\) of \((\Phi^ku)^*\) counts the fixed points of \(\Phi^ku\).
Since \(\Phi^*\) is invertible, \(a_k=\sum_{\lambda\ne0}c_\lambda\lambda^k\).
By the recurrence in \citeby[proof of Proposition~3.3]{ExcDLTrace}, \(a_0\in\Q\).
\(d\) is even, so the scalar factor \(r^{-n(a)d/2}q^{-e(a)d/2-md}\) is rational.
Therefore, averaging \(l\mapsto\operatorname{tr}(gR(l)D)\) against the source trace on \(L\)
leaves the coefficient action \(\sigma\) only on \(V_\beta\).
Since \(H_c^\bullet(Y_{\mathbf V})\otimes_L V_\beta\) is concentrated in degree \(d\),
the normalized trace is \(\widehat\chi(ga)\) for the extended character \(\widehat\chi\).
If \(a\) exchanges \(\mathbf V\) and \(F(\mathbf V)\),
the comparison \(q^{-d/2}F^*\) between the two models induces \(1\) on \(G\) and \(L\).
Consequently, \(\widehat\chi\) has source functions \(\mu_{a,\sigma}\) and source scalars \(Q(z)\).
\end{proof}

\begin{corollary}[Odd projection]
\label{exc:six-four-odd-all}\leavevmode\hypertarget{work-E6T101}{}
If \(\operatorname{ord}_\ell(q)=4\) and an odd prime divides \(|\bar s|\),
then each matched \((\chi,\psi)\) satisfies \(\succeq_c\).
\end{corollary}
\begin{proof}
By \textup{Propositions~\ref{exc:six-four-average}} and \textup{\ref{exc:six-four-split-block}},
only \(\epsilon=-1\) with two \(h\)-fixed blocks remains.
Write \(\nu_1,\nu_2\) for the two block cocharacters in \(\mathbf K_0\).
Then, \(q^{-1}F\) acts by \(-1\) on the cocharacter line through \(\nu_1-\nu_2\).
Thus, \(F\) exchanges the two opposites with Levi \(\mathbf K_1\).
Since \(d=4\) and \(C_{\mathbf G^*}(s)=\mathbf K_1^*\),
by \textup{Lemma~\ref{exc:six-four-frobenius}}, \((F^2)^*=q^4 I\)
for the source \(\lambda\tau\).
The exchange acts by \(q^{-2}F^*\), and a field exponent \(n\) gives the factor \(r^{-2n}\).
On the common cover choose \(\Lambda\widehat\tau,\Lambda\widehat\eta\) from \textup{Lemma~\ref{exc:six-four-blocks}}.
Then, the extended \(K_0\)-character for \(\Lambda\widehat\tau\) has the functions
\(\mu_{a,\sigma}\) of the local character from \(\Lambda\widehat\eta\).
Consequently, the transfer from \(K_0\) to \(X\) via \(\mathbf P(Y)\) follows by
\textup{Proposition~\ref{exc:six-four-split-block}}.
\end{proof}

\begin{proposition}[Connected series on \(\mathbf S\)]
\label{exc:six-four-connected}\leavevmode\hypertarget{work-E6T102}{}
Suppose that \(s\in\mathbf S\setminus\{1\}\) and \(C=C_{\mathbf G^*}(s)\) is connected.
Then, for \(R=D_4,D_5\), we have that the matched pairs \((\chi,\psi)\) satisfy \(\succeq_c\) on \(M=N_X(P)\).
\end{proposition}
\begin{proof}
Write \(K=\mathbf K^F\) with \(\mathbf K^*=C\), \(H\) for the adjoint factor of \(K\), and
\(\lambda\in\Irr(K)\) for the linear character dual to \(s\).
If \(R=D_4\), both \(v\) and \(-v\) are even signed permutations on \(U\).
Thus, \(H\) is split, with \(W(D_4)^v=Q\) by \textup{Lemma~\ref{exc:six-four-mark}}.
By \textup{Lemma~\ref{exc:six-four-mark}}, every \(\alpha\in D_4\) satisfies \(\alpha|_{U_i}\ne0\).
Consequently, the Sylow \(4\)-torus of \(H\) has centralizer \(\mathbf T_H\).
By \textup{Lemma~\ref{exc:six-four-adjoint-sources}}, we choose \(\widehat\tau,\widehat\eta\)
on \(A_\tau,N_\eta\), including triality of order \(3\) if present.
The pairing \(\tau\leftrightarrow\eta\) is from \textup{Proposition~\ref{exc:six-four-base}}.
Suppose that \(\gamma\) has a return with coset \(w\in B/Q\).
Then, \(w(s)=s^{-1}\), so \(w^2\) fixes \(s\).
If \(w=1\), \(a,b\in\{1,-1\}\setminus\{1\}\) and \(a\ne b\), which is impossible.
Since \(C=C^\circ\), the stabilizer of \(s\) in \(B/Q\) is \(1\) by \textup{Lemma~\ref{exc:six-four-component}}.
Thus, \(w\) is a reflection with normal line \(\ker(w+1)\) on \(V\).
Each \(\beta\in\{\pm h,\pm k,\pm(h-k)\}\) has \(\beta|_{\ker(w+1)}\ne0\) on \(V\).
Consequently, a nonzero integral \(\nu\in\ker(w+1)\cap V\) gives \(\mathbf P_0=\mathbf P(\nu)\)
with Levi \(\mathbf K\) and \((-w)(\nu)=\nu\).
If \(\gamma\) has no return, take any \(\mathbf P_0\) with Levi \(\mathbf K\).
Thus, \textup{Proposition~\ref{exc:e6-central-pullback}} with \(\lambda,\widehat\tau,\widehat\eta\)
gives that \((\chi,\psi)\succeq_c\), since \(C=\mathbf K^*\) gives \(C_{U^*}(s_\Pi)=1\)
for the product \(U\) of the propagated radicals.

If \(R=D_5\), we choose \(a=b\ne1\) by triality.
The restriction \(v|_{D_5}\) is even, whereas \(-1\notin W(D_5)\).
Thus, \(H\) has sign \(\epsilon\).
Also, \(C_{W(D_5)}(v)=C_4\wr C_2=G(4,1,2)\) on \(U\).
Indeed, on \(U=U_1\oplus U_2\), the generators are \(v|_{U_1}\), \(v|_{U_2}\) and the swap
\(U_1\leftrightarrow U_2\).
The sign on \(e_5\) follows from even parity.
The Sylow \(4\)-torus has centralizer \(\mathbf T_H\) by \(\alpha|_{U_i}\ne0\) for \(\alpha\in D_5\).
By \textup{Lemma~\ref{exc:six-four-adjoint-sources}}, we obtain \(\widehat\tau,\widehat\eta\) with \(d_H=4\),
including the power relation in \(E(H)\) for \(\epsilon=-1\).

Since \(Z^\circ(\mathbf K)\) has rank \(1\), a return of \(s\) permutes
the two parabolics \(\mathbf P_+,\mathbf P_-\) with Levi \(\mathbf K\).
The triality stabilizer of \(a=b\) fixes the point \((a,a)\) for every \(a\).
Thus, a return of \(\gamma\) gives \(s=s^{-1}\).
If \(\epsilon=1\), \citeby[proof of Proposition~10.6, Case~2]{FeitMS} gives rational \(\mathbf P_\pm\) with \(|R_u(\mathbf P_\pm)^F|=q^{16}\).
By \textup{Lemma~\ref{exc:six-four-rational-opposites}}, we obtain the map
\(q^{-8}\sum_{u\in R_u(\mathbf P_\mp)^F}u\) in the induced models.
If \(\epsilon=-1\), the sign on \(Z^\circ(\mathbf K)\) gives \(F(\mathbf P_\pm)=\mathbf P_\mp\).
Thus, \textup{Lemma~\ref{exc:six-four-frobenius}} with \(d=16\) gives \((F^2)^*=q^{16}I\)
and the comparison \(q^{-8}F^*\).
In both cases induction from \(\Lambda\widehat\tau,\Lambda\widehat\eta\) gives the functions \(\mu_{b,\sigma}\) of \(\Lambda\)
on the marked stabilizers, including at \(s=s^{-1}\) on \(a=b\).
Consequently, the common section for \(\Lambda\) gives that \((\chi,\psi)\succeq_c\).
\end{proof}

\begin{lemma}[Series with even projection]
\label{exc:six-four-even}\leavevmode\hypertarget{work-E6T103}{}
Suppose that \(|\bar s|>1\) is a power of \(2\) and \(\mathcal E(X,s)\) meets \(\Irr_{\ell'}(X)\).
Then, \(q\) is odd and
\(R\in\{A_1^4,A_3+A_1^2\}.\)
Their adjoint groups \(H\) are \(\mathrm{PGL}_2(q^2)^2\) and
\(A_{3,\mathrm{ad}}^{-\epsilon}(q)\times\mathrm{PGL}_2(q^2)\), respectively.
The groups \(W(R)^v\) are \(C_2^2\) and \(C_4\times C_2\).
If \(R=A_1^4\), then \((\chi,\psi)\succeq_c\) on \(M\) via a rational Borel of each
\(\mathrm{PGL}_2(q^2)\).
\end{lemma}
\begin{proof}
If \(R=A_5+A_1\), its semisimple rank is \(6\).
Among the signed degrees \(2,\ldots,6\) of \(A_5\), only \(4\) contributes to the \(\ell\)-part.
The degree \(2\) of \(A_1\) is prime to \(4\).
Thus, \(|C^{F^*}|_\ell=(q^2+1)_\ell<|T^*|_\ell\), since the isogeny kernels have \(\ell'\)-order.
This excludes \(R=A_5+A_1\) for \(s\in T^*\).
If \(R=A_1^4\), then \(C=C^\circ\) by \textup{Proposition~\ref{exc:six-four-cubic-cut}}
and \textup{Lemma~\ref{exc:six-four-component}}.
Since \(v^2=-1\) on \(U\), \(v\) has two \(2\)-cycles on the lines of \(R\).
Thus, \((F^*)^2=-q^2\) on each line, and \(\mathbf T_H\) in each \(\mathrm{PGL}_2(q^2)\) is nonsplit.
Both \(1\) and \(\operatorname{St}\) have \(\ell'\)-degree in \(\mathrm{PGL}_2(q^2)\).
Consequently, we obtain the relative group \(W(R)^v=C_2^2\).
If \(R=A_3+A_1^2\), then \(C=C^\circ\) by \textup{Lemma~\ref{exc:six-four-residual}}.
By \(B\)-conjugacy take \(e_5\) as the unique wall direction outside \(U\).
Thus, \(R\le D_5\) on \(U+\mathbb Qe_5\).
In \(U\), two coordinates are \(+1\) and two are \(-1\) up to common sign.
A root \(\pm e_j\pm e_5\) in \(R\) gives \(z_5\in\{1,-1\}\).
Since \(z_5^u=z_5\) and \(v(e_5)=e_5\), the common Frobenius sign \(\delta\) on the five coordinates is \(+1\).
Thus, the signs on each \(v\)-plane \(U_1,U_2\) are constant, with blocks of sizes \(3,2\).
Consequently, \(R=D_3+D_2\).
On \(D_3=A_3\), \textup{Lemma~\ref{exc:six-four-blocks}} gives sign \(-\epsilon\) and relative group \(C_4\).
On \(D_2=A_1^2\), \(v\) has a \(2\)-cycle with square \(-1\) on each line of \(R\).
Consequently, the factor for \(D_2\) is \(\mathrm{PGL}_2(q^2)\) and \(W(R)^v=C_4\times C_2\).
The \(\ell'\)-labels are the four hooks \(\mu\vdash4\) and the two labels \(1,\operatorname{St}\).

Put \(\mathbf K=\langle\mathbf T,U_\alpha:\alpha\in R\rangle\), \(K=\mathbf K^F\),
and let \(\lambda\in\Irr(K)\) be dual to \(s\).
Since \(C=C^\circ\), \(W_s=W(R)\) and \(M_\theta=N_K(\mathbf T)\) for \(\theta=\lambda|_T\).
Thus, \(\psi=\operatorname{Ind}_{M_\theta}^M((\lambda|_{M_\theta})\eta)\) for \(\eta\) inflated from \(W(R)^v\).
The pairing \(\eta\leftrightarrow\tau\) is from \textup{Proposition~\ref{exc:six-four-base}}.
Thus, \textup{Lemma~\ref{exc:six-four-adjoint-sources}} gives \(\mathcal H_\ell\)-fixed
\(\widehat\tau_i,\widehat\eta_i\) on the factors \(H_i\).
If \(\tau_i=\tau_j\) for permuted factors \(H_i,H_j\), we form the tensor extension of \(\bigotimes_i\widehat\tau_i\)
from that lemma, and similarly for \(\bigotimes_i\widehat\eta_i\).
If \(\tau_i\ne\tau_j\), we form the tensor extension on \(A_{\tau_i}\times A_{\tau_j}\), and
on \(N_{\eta_i}\times N_{\eta_j}\) as well.
\(C=C^\circ\) excludes conjugacy of \(\tilde s\) with \(\tilde s z\) for \(1\ne z\in Z_3\)
by \citeby[proof of Proposition~10.9, Step~1]{FeitMS}, so the parent \(\tilde\chi\) restricts irreducibly to \(X\).

Suppose that \(R=A_1^4\). The following chamber construction uses only connectedness of \(C\). If \(J=\Aut(X)_{P,\chi}\) contains a pure graph, its action on the \(Z_3\)-torsor of lift classes of \(s\) has a fixed class. By \cite[proof of Proposition~10.6]{FeitMS}, take its \(\gamma\)-fixed alcove representative \(t_0\). A Weyl displacement \(w\) to \(\mathbf T\) gives \(h=w\gamma w^{-1}\) fixing \(s\) and the chamber \(w(\Phi^+)\). Any other graph representative \(g\) fixing \(s\) has \(gh^{-1}\in W_s=W(R)\). If there is no pure graph, choose any chamber and put \(h=1\).

Let \(\mathbf P_0\) be its ambient Borel and \(\mathcal T_0=(\mathbf T,\mathbf P_0\cap\mathbf K)\). Lang's theorem gives \(d\in\mathbf K\) such that \(\mathcal T={}^d\mathcal T_0=(\mathbf T_1,\mathbf Q)\) is rational. The connected stabilizer \(N_{\mathbf K}(\mathcal T)=\mathbf T_1\) gives one \(K\)-orbit of rational markings. For a corrected map \(b\), choose \(k\in K\) with \(kb(\mathcal T)=\mathcal T\). At field exponent zero, write \(b=\operatorname{Int}(x)h_b\) with \(x\in\widetilde{\mathbf K}\), \(h_b\in\{1,h\}\). After conjugation by \(d^{-1}\), its inner factor lies in \(\widetilde{\mathbf T}\), so \(kb\) fixes \(\mathbf P_1={}^d\mathbf P_0\).

Take \(B=(M\rtimes J)_\theta\), \(D_\lambda=KB/\ker\lambda\) and \(\Lambda\) as in Proposition~\ref{exc:e6-central-pullback}. The stabilizer \(B'=(KB)_{(F_r^i(\mathcal T))_i}\) maps onto \(J\), with \(B'\cap K=\mathbf T_1^F\). By \cite[proof of Lemma~4.19]{FeitMS}, the translates of \(\mathbf P_1\) give a \(B'\)-stable product radical \(U\). Put \(V_1=\prod_iF_r^i(R_u(\mathbf P_1))\). On each \(\mathrm{PGL}_2(q^2)\), the split flag character \(1+\operatorname{St}\) contains either label with coefficient \(1\), also under exchange of the two factors. Thus \cite[Theorem~2.1(1)]{SpinSFTV} gives coefficient \(\pm1\) at \(\tilde\chi\) in induction from the lifted \(\mathbf T_1^F\), and at \(\chi\) after irreducible restriction.

The sources on the two covers are \(\Lambda\) and \(\Lambda\widehat\eta\). Given a joint stabilizer \((y,\sigma)\), choose \(m\in M\) with \(\theta^{z\sigma}=\theta\), where \(z=\operatorname{Int}(m)y\). The fixed factor extensions give \((\Lambda\widehat\eta)^{z\sigma}=\Lambda\widehat\eta\). Correct by \(k\in K\) so that \(z'=\operatorname{Int}(k)z\) fixes \(\mathcal T\). Then \(z'\) normalizes \(B'\) and fixes \(\Lambda\) jointly with \(\sigma\). On the dual side,
\(C_{U^*}(s_\Pi)=C_{V_1^*}(s_\Pi)=C_{(U^{z'})^*}(s_\Pi)=\prod_iF_r^i(R_u(\mathbf Q^*))\).
The rationality of \(\mathbf Q\) gives the comparison of \(U,V_1\) by \cite[Corollary~6.5]{BDR}; Lemma~\ref{exc:six-equivariant-radicals} compares \(U,U^{z'}\). Consequently, the alternating character tensored with \(\Lambda\) is jointly invariant. Elements of \(C_{X\rtimes J}(X)\) act trivially on the geometric module, so have scalar \(\Lambda(c,a)\) on both extensions. Extraction at coefficient \(\pm1\) and a common section \(J\to D_\lambda\) give \((\chi,\psi)\succeq_c\), as in Proposition~\ref{exc:e6-central-pullback}.\qedhere
\end{proof}

\begin{theorem}[Order four in type \(E_6\)]
\label{exc:six-four-all}\leavevmode\hypertarget{work-E6T104}{}
Let \(S=E_6^\epsilon(q)\) be simple and
\(\operatorname{ord}_\ell(q)=4.\)
Then, \(\imn(S,\ell)\) holds, with \(M=N_X(P)\) on the simply connected cover \(X\).
For the exceptional multiplier of \({}^2E_6(2)\), see {\rm \citeby[Lemma~4.1(2)]{RSF}} with \(\ell=5\).
\end{theorem}
\begin{proof}
For \(|\bar s|>1\) a power of \(2\), \textup{Lemma~\ref{exc:six-four-even}} leaves \(R=A_3+A_1^2\).
If a graph return \(g\) exists, choose \(h\) fixing \(s\) and a chamber \(\Phi^+\) at \(\mathbf T\),
by the chamber construction in the proof of \textup{Lemma~\ref{exc:six-four-even}} and \citeby[proof of Proposition~10.6]{FeitMS}.
Then, \(gh^{-1}\) acts through \(W(R)\) on \(R\).
Otherwise, we choose a chamber \(\Phi^+\) and put \(h=1\).
Thus, \(R^+=R\cap\Phi^+\) has middle \(A_3\)-root \(\alpha\) with \(h(\alpha)=\alpha\).
We construct \(\mathbf P_0\) with Levi \(\mathbf L_0\) of root system \(\{\pm\alpha\}\),
and with \(\mathbf Q_0=\mathbf P_0\cap\mathbf K\) the middle node parabolic of \(\mathbf K\).
When \(h\ne1\), put \(V_h=(\mathbb Q\otimes X_*(\mathbf T))^h\).
Then, the root restrictions to \(V_h\) form the reduced \(F_4\) system of
\citeby[proof of Proposition~10.6]{FeitMS}.
Given \(\beta\in\Phi\), the restriction corresponds to \((\beta+h\beta)/2\), which has
smaller length than \(\alpha\) if \(h\beta\ne\beta\).
Thus, reducedness and \(h\alpha=\alpha\) imply that only \(\pm\alpha\) have restriction proportional to \(\alpha\).
Let \(\Delta_R\) be the simple roots of \(R^+\).
Since \(\Delta_R\) is independent and the values are \(h\)-invariant, we solve \(\beta(\nu_0)=1\) for
\(\beta\in\Delta_R\setminus\{\alpha\}\) in \(V_h\cap\ker\alpha\).
Thus, the points with \(\beta(\nu)>0\) for those \(\beta\) form a nonempty relatively open set \(\mathcal U\).
Choose integral \(\nu\in\mathcal U\) with \(\rho(\nu)\ne0\) for every \(\rho\ne\pm\alpha\).
If \(h=1\), set \(V_h=\mathbb Q\otimes X_*(\mathbf T)\) and set \(\Phi=E_6\) reduced.
Consequently, \(\mathbf P_0=\mathbf P(\nu)\) has Levi \(\mathbf L_0=C_{\mathbf G}(\nu)\) and is \(h\)-stable.

The type of \(\mathcal P_0=(\mathbf L_0,\mathbf Q_0)\) is \(F\)-stable,
since the based action on \(A_3\) fixes \(\alpha\).
By \citeby[Proposition~3.4.2]{ExcDM}, \(N_{\mathbf K}(\mathcal P_0)=\mathbf L_0\).
By Lang's theorem, \(d\in\mathbf K\) with \(\mathcal P={}^{d}\mathcal P_0\) rational
and all rational markings in \(\mathbf K\cdot\mathcal P_0\) form one \(K\)-orbit.
With \(\mathbf P={}^{d}\mathbf P_0\), we put \(\mathbf L={}^{d}\mathbf L_0\) and \(L=\mathbf L^F\).
Given a return \(b\), we choose \(k\in K\) with \(kb(\mathcal P)=\mathcal P\).
If \(b\) has field exponent \(0\), the conjugated map
\(\operatorname{Int}(d^{-1})\circ kb\circ\operatorname{Int}(d)\)
is \(\operatorname{Int}(x)h_b\) with \(h_b\in\{1,h\}\) and \(x\in\widetilde{\mathbf L}_0\),
the stabilizer of \(\mathcal P_0\) in \(\widetilde{\mathbf K}\).
Thus, \(kb(\mathbf P)=\mathbf P\).
Consequently, \citeby[proof of Lemma~4.19]{FeitMS} gives the propagated parabolic for \(\mathcal P\).

Put \(\beta_L=(\lambda|_L)\nu_L\) with \(\nu_L\) from \(1,\operatorname{St}\) of the adjoint middle \(A_1(q)\).
If \(\nu_L=\operatorname{St}\), we set \(\widehat\nu_L=\mathbb C[\mathbb P^1(\mathbb F_q)]-1\) in character notation.
Otherwise, set \(\widehat\nu_L=1\).
Use the coefficient calculation in the proof of Proposition~\ref{exc:six-split-middle}, with \(a=(23)\), \(z=1,(14)(23)\) for split and unitary \(A_3\). For its label \(\rho\in\Irr(\mathfrak S_4)\), choose \(\nu_L=1\) if \(|(\rho(z)+\rho(az))/2|=1\), and \(\nu_L=\operatorname{St}\) otherwise. The rational Borel of the remaining \(\mathrm{PGL}_2(q^2)\) contributes \(1\) at either label. Since the choice depends only on the fixed middle node \(\alpha\) and \(\rho\), every joint stabilizer preserves \(\nu_L\).

In the regular overgroup, \(\tilde\beta_L\) is uniform since \(\Phi(\mathbf L)=A_1\)
and \(\tilde\lambda\) is dual to \(\tilde s\).
Thus, transitivity for \(R_{\widetilde{\mathbf L}}^{\widetilde X}\) and \citeby[Theorem~2.1(1)]{SpinSFTV}
give that \(|\langle R_{\widetilde{\mathbf L}}^{\widetilde X}(\tilde\beta_L),\tilde\chi\rangle|=1\),
the absolute coefficient in the subsystem \(A_3+A_1^2\).
By \textup{Lemma~\ref{exc:six-four-even}}, \(\tilde\chi|_X=\chi\) for the unique parent in
\(\mathcal E(\widetilde X,\tilde s)\).
Hence, \(\langle R_{\mathbf L}^{X}(\beta_L),\chi\rangle=\pm1\).
Take \(J,B,D_\lambda,\Lambda\) as in \textup{Proposition~\ref{exc:e6-central-pullback}}, and put
\(B'=(KB)_{(F_r^i(\mathcal P))_i}\).
Since the markings form one \(K\)-orbit, \(B'\to J\) is onto and \(B'\cap K=L\).
Thus, the sources are \(\Lambda\widehat\nu_L\) on \(B'\times_J D_\lambda\)
and \(\Lambda\widehat\eta\) on \(B\times_J D_\lambda\) for \(\eta\) of \(C_4\times C_2\).
As in \textup{Proposition~\ref{exc:six-split-middle}}, let \(U\) be the propagated radical,
\(V=\prod_iF_r^i(R_u(\mathbf P))\), and \(z_1\) the corrected map stabilizing \(\mathcal P\).
Then, \(C_{U^*}(s_\Pi)=C_{V^*}(s_\Pi)=C_{(U^{z_1})^*}(s_\Pi)\)
equals \(\prod_iF_r^i(R_u(\mathbf Q_d^*))\) for the dual marking of \(\mathbf Q_d={}^{d}\mathbf Q_0\).
Thus, \citeby[Corollary~6.5]{BDR} compares \(U,V\), and
\textup{Lemma~\ref{exc:six-equivariant-radicals}} compares \(U,U^{z_1}\) on \(B'\times_J D_\lambda\).
Since \(\dim Y_U=\dim Y_{U^{z_1}}\), the comparison has sign \(+1\).
The source twists of \(\Lambda\widehat\nu_L,\Lambda\widehat\eta\) are the twists of \(\Lambda\), since the two extended labels are \(\mathcal H_\ell\)-fixed.
Consequently, extraction at \(\chi\) with coefficient \(\pm1\) and \textup{Proposition~\ref{exc:bridge}}
with the dual of \(\Lambda\widehat\eta\) give common factors \(\alpha_B\) and functions \(\mu_{b,\sigma}\).
The section \(J\to D_\lambda\) gives scalar \(\Lambda(c,a)\) as in
\textup{Proposition~\ref{exc:e6-central-pullback}}.

If \(s=1\), \citebyresult[Theorem~D]{RSST} gives the comparison on the normalizer \(M\) of the same Sylow \(4\)-torus.
Given \(s\ne1\) with \(C=C^\circ\), \textup{Proposition~\ref{exc:six-four-base}} gives the pairing
\(\tau\leftrightarrow(\theta,\eta)\).
If an odd \(t\) divides \(|\bar s|\), we have \((\chi,\psi)\succeq_c\) by
\textup{Corollary~\ref{exc:six-four-odd-all}}.
If \(\bar s=1\), \textup{Proposition~\ref{exc:six-four-connected}} gives that \((\chi,\psi)\succeq_c\).
If \(|\bar s|=2^j>1\), \textup{Lemma~\ref{exc:six-four-even}} and the construction with
\(\alpha\) give that \((\chi,\psi)\succeq_c\).
\(k\in K\) correcting a marking has image in \(Z(D_\lambda)\).
Thus, \(k\) acts by the scalar of \(\Lambda\) in both extensions.
If \(C\ne C^\circ\), \textup{Proposition~\ref{exc:six-four-cubic-cut}} places \(s\) in one rational series
when \(3\mid\epsilon q-1\).
Then, the diagonal orbits of \(\chi,\psi\) are paired by \textup{Proposition~\ref{exc:six-four-cubic-action}}.
For these \((\chi,\psi)\), by \textup{Proposition~\ref{exc:six-four-cubic-all}}, we obtain \(\succeq_c\).
By \textup{Lemma~\ref{exc:six-four-mark}}, distinct \(B\)-orbits in \(T^*\) have disjoint \(\mathcal E(X,s)\)
and disjoint orbits of \(\theta\).
Thus, the degree formula in \(\mathcal E(X,s)\) and induction from \(M_\theta\) give all
\(\Irr_{\ell'}(X)\) and \(\Irr_{\ell'}(M)\).
Since \(P\) is noncentral and \(S\) is simple, \(M=N_X(P)<X\) and \(M\) is \(\Aut(X)_P\)-stable.
By \textup{Lemma~\ref{gen:packet-union}}, we obtain \(\imn(S,\ell)\) on \(X\),
and \citeby[Lemma~4.1(2)]{RSF} handles the exceptional multiplier.
\end{proof}

\begin{lemma}[The torus and proper Levis]
\label{exc:six-third-mark}\leavevmode\hypertarget{work-E6T105}{}
Let \(u=\epsilon q\) with \(q=r^f\) and \(\operatorname{ord}_\ell(u)=3\).
Thus, \(\ell\ge7\), and \(\operatorname{ord}_\ell(q)=3\) for \(\epsilon=1\) and \(6\) for \(\epsilon=-1\).
Put \(v=c^4\) for a Coxeter element \(c\) of \(E_6\), with Frobenius \(uv\) on the lattice of \(\mathbf T\).
The torus \(T\) has order \(\Phi_3(u)^3\) and exponent dividing \(\Phi_3(u)\).
Thus, we put \(P=O_\ell(T)\). Then, \(P\in\Syl_\ell(X)\), \(C_X(P)=T\), and
\(M=N_X(P)=N_X(\mathbf T)\) has \(M/T=C_W(v)\) of order \(648\).
Every series \(\mathcal E(X,s)\) meeting \(\Irr_{\ell'}(X)\) has \(s\in T^*\) up to conjugacy.
If \(s\in T^*\) has prime order \(t\ne3\), \(C_{\mathbf G^*}(s)\) is a Levi with
\(R=\varnothing,A_2,A_2^2\) or \(D_4\).
If \(R=D_4\), the adjoint factor is \({}^3D_4(q)\).
\end{lemma}
\begin{proof}
The Coxeter exponents of \(E_6\) give \(v^2+v+1=0\), with multiplicity \(3\) at each primitive cube root.
Thus, \(\mathbf T\) is a Sylow \(e\)-torus for \(e=\operatorname{ord}_\ell(q)\). By \citeby[proof of Lemma~2.20(1)]{EnguehardMichel}, \(T\simeq C_{\Phi_3(u)}^3\).
The signed degrees \(6,9,12\) contribute one \((\Phi_3(u))_\ell\) each, so \(P\in\Syl_\ell(X)\).
Write \(\bar V=X_*(\mathbf T)\otimes\mathbb F_\ell\) and \(\xi=u^{-1}\bmod\ell\).
Then, \(P[\ell]=\ker(v-\xi)\) in \(\bar V\).
Since \(\xi^2\ne1\) and \(\ell\nmid3=\det A_{E_6}\), the form gives that \(P[\ell]^\perp=P[\ell]\).
Since each root has squared length \(2\), no root lies in \(P[\ell]\) under that form.
Thus, \(C_{\mathbf G}(P)^\circ=\mathbf T\), and \(N_X(P)=N_X(\mathbf T)\).
\(N_X(\mathbf T)/T=C_W(v)\) by Lang's theorem for \(\mathbf T\).
A regular \(c\)-eigenvector is regular for \(v\).
By \citeby[Theorem~4.2]{ExcSpringer}, \(|C_W(v)|=6\cdot9\cdot12=648\). By \citeby[Lemma~2.20(1)]{EnguehardMichel}, \(C_W(v)\) acts faithfully on \(P[\ell]\).
Thus, \(C_X(P)=T\) and dually \(C_{G^*}(P^*)=T^*\) for \(P^*=O_\ell(T^*)\).
By \citeby[Proposition~11.5.6]{ExcDM}, an eligible \(s\) has \(|C_{G^*}(s)|_\ell=|G^*|_\ell\).
By Sylow conjugacy, \(P^*\le C_{G^*}(s)\) after conjugation, so \(s\in T^*\).

If \(t\ne3\) divides \(\Phi_3(u)\), then \(t\equiv1\bmod3\) and \(t\ge7\).
Thus, \(C=C^\circ\) by \citeby[Corollary~2.9]{BonnafeQuasi}, since \(|s|=t\ne3\).
Let \(W_s\) be the stabilizer of \(s\) in \(W\), and lift \(s\) to a cocharacter \(y\) modulo \(t\).
The average \(\nu=\sum_{w\in W_s}w(y)\) reduces to \(|W_s|y\) modulo \(t\).
Since \(t\nmid|W(E_6)|\), \(\Phi\cap\nu^\perp\subseteq\Phi(C)\).
Conversely, the reflections in \(\Phi(C)\) fix \(\nu\).
Consequently, \(C=C_{\mathbf G^*}(\nu)\) is a proper \(F^*\)-stable Levi.
Given a graph return \(h\) with field exponent \(0\), take the sum indexed by \(\langle W_s,h\rangle\)
as in \textup{Proposition~\ref{exc:six-four-average}}, since \([\langle W_s,h\rangle:W_s]\le2\).

The action of \(v\) on \(\mathbb Q R\) has no fixed vector, so \(\operatorname{rank}(R)\) is even and at most \(4\).
If \(v\) cycles three components \(R_i\), \(x+v(x)+v^2(x)\ne0\) is fixed for \(0\ne x\in\mathbb Q R_1\).
Thus, \(v(R_i)=R_i\), and \(\dim\mathbb Q R_i\) is even.
In rank \(4\), each element \(g\in W(A_4)=\mathfrak S_5\) of order \(3\) has \(V_0^g\ne0\) on
the deleted module \(V_0\).
An order \(3\) element of \(W(D_4)\) fixes a coordinate vector \(e_i\).
Consequently, \(R\in\{\varnothing,A_2,A_2^2,D_4\}\), and for \(D_4\), \(v\) has triality image.
Since \(-1\in W(D_4)\), the image stays of order \(3\) for \(uv\).
Finally, \(v_3(\Phi_3(u))=1\) if \(3\mid\Phi_3(u)\).
\end{proof}

\begin{lemma}[A graph invariant parabolic]
\label{exc:six-third-parabolic}\leavevmode\hypertarget{work-E6T106}{}
If \(C_{\mathbf G^*}(s)=\mathbf K^*\) is a Levi, a graph return \(h\) of field exponent \(0\)
fixes a parabolic with Levi \(\mathbf K^*\).
If \(t\ne3\) divides \(|s|\), \(C_{\mathbf G^*}(s)^\circ\) is a Levi with roots
\(\varnothing,A_2,A_2^2\) or \(D_4\).
\end{lemma}
\begin{proof}
The exponent \(\Phi_3(u)\) is odd. Put \(h=w\gamma\) with \(w\in W\) and \(h(s)=s\).
Then, \(h^2\in W(\mathbf K^*)\) acts trivially on \(Z(\mathbf K^*)\).
The centre \(Z(\mathbf K^*)\) is connected since its simple roots \(\Delta_{\mathbf K^*}\)
extend to a basis of \(X^*(\mathbf T^*)\).
Thus, \(s=y(\zeta)\) for \(y\in X_*(Z(\mathbf K^*))\) and a primitive \(|s|\)-th root \(\zeta\).
Then, \(y+hy\) is \(h\)-fixed and \((y+hy)(\zeta)=s^2\).
Since \(|s|\) is odd, a root trivial on \(s^2\) is trivial on \(s\).
Consequently, \(\mathbf P(y+hy)\) has Levi \(\mathbf K^*\), and the dual parabolic has Levi \(\mathbf K\).

For \(t\ne3\) dividing \(|s|\), choose \(s_t\in\langle s\rangle\) of order \(t\).
Then, \(R=\Phi(C^\circ)\) is contained in \(R_t=\Phi(C_{\mathbf G^*}(s_t))\).
By \textup{Lemma~\ref{exc:six-third-mark}}, the components of \(R\) all have even rank.
If \(R_t=D_4\) and \(R=A_2^2\), the squared index of \(\mathbb Z R\) in \(\mathbb Z R_t\) would be \(9/4\).
Thus, \(R=R_t\) at rank \(4\).
If \(R_t=A_2^2\), \(\{\pm\alpha,\pm v\alpha,\pm v^2\alpha\}\) is the \(A_2\) factor containing \(\alpha\in R\).
Consequently, \(R\) is a union of factors in \(A_2^2\).
If \(R=A_2\le D_4\), the rank \(2\) classification gives that \(R_t\cap\mathbb Q R=R\).
Thus, \(R=R_t\cap\nu^\perp\) for a cocharacter \(\nu\) in the Levi for \(s_t\), and \(R\) is Levi in \(E_6\).
\end{proof}

\begin{proposition}[Connected series on the cubic torus]
\label{exc:six-third-connected}\leavevmode\hypertarget{work-E6T107}{}
Suppose that a prime \(t\ne3\) divides \(|s|\) and \(C=C_{\mathbf G^*}(s)\) is connected.
Then, the matched pairs \((\chi,\psi)\) over the weight orbit of \(\theta\) satisfy \(\succeq_c\) on \(M=N_X(P)\).
\end{proposition}
\begin{proof}
Let \(\mathbf K^*=C\), \(K=\mathbf K^F\), and \(\lambda\in\Irr(K)\) be dual to \(s\).
Then, \(\chi=\varepsilon R_{\mathbf K}^{X}(\lambda\tau)\) by \citeby[(10.5)]{FeitMS},
and \(\psi=\operatorname{Ind}_{M_\theta}^M((\lambda|_{M_\theta})\eta)\) for \(\theta=\lambda|_T\).
Since \(C=C^\circ\), \(M_\theta=N_K(\mathbf T)\) with quotient \(W(R)^v\) over \(T\).
Let \(H=\mathbf H^F\) be an adjoint factor of \(K\), and take \(\mathbf T_H\) to be the image of
\(\mathbf T\) in \(\mathbf H\).
If \(\alpha|_{V_\zeta}=0\) for \(V_\zeta=\ker(v-\zeta)\), then \(\alpha|_{V_{\bar\zeta}}=0\)
since \(\alpha\) is real.
Since \(V_\zeta+V_{\bar\zeta}\) spans the factor, \(\alpha|_{V_\zeta}\ne0\) for every root \(\alpha\).
Thus, \(\mathbf T_H\) centralizes the Sylow \(d_H\)-torus for \(d_H=\operatorname{ord}_\ell(q)\).
\([G^*:C^{F^*}]_\ell=1\) by \(P^*\le T^*\).
If \(R=\varnothing\), set \(\tau=\eta=1\).
For an \(A_2\) factor, \(v\) acts by a \(3\)-cycle \(c\), and \(H=A_{2,\mathrm{ad}}^\epsilon(q)\).
Thus, the local labels are \(\eta\in\Irr(\langle c\rangle)\).
On \(A=H E(H)\) and \(N=N_A(\mathbf T_H)\), the pair \((\mathbf T_H,1)\) gives
\(\mathcal H_\ell\)-fixed extensions \(\widehat\tau,\widehat\eta\)
by \citeby[Proposition~8.5 and \S8.1]{RSST}, also for the unitary label \((2,1)\).
If an automorphism exchanges \(H_1,H_2\), take tensor extensions of \(\widehat\tau_1,\widehat\tau_2\)
and \(\widehat\eta_1,\widehat\eta_2\) as in \textup{Lemma~\ref{exc:six-four-adjoint-sources}}.

If \(R=D_4\), we put \(a=v|_R\) and \(z=-I\).
Then, the rational lattice operator is \(qz^e a\) with \(\epsilon=(-1)^e\).
The fixed groups \(H_{\mathrm{ad}}\) and \(H_{\mathrm{sc}}\) both equal \({}^3D_4(q)\),
since \(\ker(a-1)=0\) and \(\operatorname{coker}(a-1)=0\) on \(\mathbb F_2^2\) for the spin centre.
By \citeby[Table~1.1]{SpinDM},
\(B=C_{W(D_4)}(a)\cong\mathrm{SL}_2(3)\), with character values in \(\mathbb Q(\zeta_3)\) by
\citeby[\(\mathrm{SL}_2(3)\)]{CT}.
\(C_{\Aut(R)}(a)=B\times\langle a\rangle\), since the diagram projection
lies in \(C_{\mathfrak S_3}(\bar a)=\langle\bar a\rangle\).
With the marked torus \(\mathbf T_H\), by \citeby[Lemma~8.6]{RSST}, we obtain \(\widehat\eta\) on \(N_{\Aut(H)}(\mathbf T_H)_\eta\).
For the matched \(\tau\), the extensions \(\widehat\tau\) on \(\Aut(H)_\tau\)
are \(\mathcal H_\ell\)-fixed by \citeby[\S8.2 and proof of Theorem~D]{RSST}.

Thus, the twists by \(\lambda\) and \(\lambda|_{M_\theta}\) give the common factor \(c_\lambda\)
by \textup{Lemma~\ref{exc:central-section-twist}}.
In \(\widetilde X\), \(\widetilde K=\widetilde{\mathbf K}^F\) maps onto
\(\widetilde X/(XZ(\widetilde X))\)
by \citeby[(10.7)]{FeitMS} and fixes \(\mathcal E(K,s)\).
Given an inner-diagonal return \(b\), choose \(k\in\widetilde K\) with the same image as \(b\) in that quotient.
Then, \(k^{-1}b\) has relative coset in \(W_s/W(R)=1\) since \(C=\mathbf K^*\).
Thus, \(b\) acts by \(\widetilde K\) and fixes each \(\mathbf P\) with Levi \(\mathbf K\).
If the coset of \(\gamma\) occurs at field position \(0\), choose \(h\) after correction with \(h(s)=s\).
Then, \(h^2\) acts by \(\widetilde K\) and \textup{Lemma~\ref{exc:six-third-parabolic}}
gives an \(h\)-fixed parabolic \(\mathbf P\) with Levi \(\mathbf K\) by duality.
\(\mathbf K^*=C_{\mathbf G^*}(s)\) is equivariant for \(F_r,\gamma\) and depends only on \(\langle s\rangle\).
Consequently, \textup{Lemma~\ref{exc:diagram-field-levi}} gives the comparison for \(R_{\mathbf
K}^X\) on the inertia of \(\chi\),
with \(\phi^f=\gamma\) for \(\epsilon=-1\).
Induction from \(M_\theta\) gives the comparison \((\chi,\psi)\succeq_c\) on \(M\).
\end{proof}

\begin{proposition}[Cubic components and degrees]
\label{exc:six-third-cubic-cut}\leavevmode\hypertarget{work-E6T108}{}
If \(C\ne C^\circ\) and \(t\ne3\) divides \(|s|\), then \(C^\circ=\mathbf T^*\)
and
\(C^{F^*}/(\mathbf T^*)^{F^*}\cong C_3.\)
If \(|s|=3\), we have that the series meeting \(\Irr_{\ell'}(X)\) are the lifted \(A_2^3\) series and the
two nonlifted triality \(D_4\) series.
\end{proposition}
\begin{proof}
If \(s_t\in\langle s\rangle\) has prime order \(t\ne3\), \(C\le C_{\mathbf G^*}(s_t)<\mathbf G^*\),
with \(C_{\mathbf G^*}(s_t)\) a Levi by \textup{Lemma~\ref{exc:six-third-mark}}.
Thus, \(s\) avoids the quasi-isolated vertices \(R=A_2^3,D_4,A_1^4\) by
\citeby[proofs of Propositions~10.9 and~10.10]{FeitMS}.
The open edges have \(R=A_1\) or \(A_1^3\).
In either case \(v\) would fix a nonzero vector in \(\mathbb Q R\) on a fixed line or by
\(x+v(x)+v^2(x)\) on a \(3\)-cycle.
Consequently, \(C^\circ=\mathbf T^*\), the interior case.
The component \(w\) permutes affine nodes by \((0,1,6)(2,3,5)\) as in \citeby[Proposition~10.9, Step~2]{FeitMS}.
Thus, \(\operatorname{rank}(w-1)=4\) on \(\mathbb Q\Phi\).
The minimal Levi for \(w\) in \(C_{\mathbf G^*}(s_t)\) has roots \(A_2^2\),
since no element of order \(3\) in \(W(D_4)\) has moved rank \(4\).
Since multiplication by \(1\ne z\in Z_3\) changes the order of a lift \(\tilde s\) of \(3'\)-order,
the component injection gives \(3\mid |s|\) and \(u\equiv1\bmod3\).
Thus, \(F^*\) acts trivially on \(Z_3\).
By the \(F^*\)-equivariant component injection, \(v\) centralizes the component of order \(3\),
so \(M_\theta/T=C_3\).

If \(|s|=3\), then \(u\equiv1\bmod3\).
Since \(v(s)=s\), a representative of \(v\) belongs to \(C\).
A Levi containing \(C\) contains \(\mathbf T^*\).
Its Weyl group contains \(v\), so the Levi is \(\mathbf G^*\) by ellipticity.
Thus, \(s\) is quasi-isolated. By \citeby[proof of Proposition~10.9, Step~1]{FeitMS}, the order-\(3\) types are \(D_4\) and \(A_2^3\), both with component \(C_3\).
Put \(b=(\Phi_3(u))_\ell\), so \(|T^*|_\ell=b^3\).
By \citeby[(10.29)]{FeitMS}, the lifted \(A_2^3\) has three \(A_2^\epsilon(q)\) factors contributing \(b\) each.
By \citeby[(10.24)]{FeitMS}, the nonlifted form has \(A_2^\epsilon(q^3)\), with \(\ell\)-part \(b^2\) from \(u^6-1,u^9-1\).
The lifted \(D_4(q)\) in (10.29) contributes \(b\) from degree \(6\).
Its central torus has \(\ell'\)-order \((u-1)^2\).
For nonlifted \(R=D_4\), \citeby[proof of Proposition~10.9, Step~1, after (10.24)]{FeitMS} gives the direct product \({}^3D_4(q)\times T_2^{F^*}\), where \(|T_2^{F^*}|=\Phi_3(u)\).
The first factor gives \(b\) from \(q^6-1\) and \(b\) from \((q^{12}-1)/(q^4-1)\).
Thus, \(|C^{F^*}|_\ell=b^3\), since \(|C^{F^*}:(C^\circ)^{F^*}|=3\).
Conversely, if \(|C^{F^*}|_\ell=|G^*|_\ell\), we choose \(s\in T^*\) by
\textup{Lemma~\ref{exc:six-third-mark}}, and \(\tau=1\) gives \(\ell'\)-degree.
\(A_2^\epsilon(q)\) has three unipotent labels \(\tau\) of \(\ell'\)-degree.
If \(H={}^3D_4(q)\), the faithful diagonal triples over \(\tau\) are from \citeby[Proposition~10.9, Step~2]{FeitMS}.
Thus, in \(\mathcal E(H,(\mathbf T_H,1))\), the triples of \(\ell'\)-degree correspond to
\(\tau\in\Irr_{\ell'}(H)\).
\end{proof}

\begin{proposition}[Faithful triality for odd \(f\)]
\label{exc:six-third-faithful-local}\leavevmode\hypertarget{work-E6T109}{}
For \(s\) in either faithful triality class, each \(\psi\in\Irr_{\ell'}(M\mid\theta)\)
has an \(\mathcal H_\ell\)-fixed extension \(\widehat\psi\) on \(N_A(\mathbf T)_\psi\) for
\(A=X\rtimes\langle e_0\rangle\),
where \(\langle e_0\rangle=E_{\theta|_{Z(X)}}\) in the pinned group \(E\).
On the two diagonal triples over \(\tau\), we have that the pairing is \(\Aut(X)_P\times\mathcal H_\ell\)-equivariant.
If \(f\) is odd, then \((\chi,\psi)\succeq_c\) for each matched pair \((\chi,\psi)\).
\end{proposition}
\begin{proof}
Let \(B=\mathrm{SL}_2(3)\) as in \textup{Proposition~\ref{exc:six-third-connected}}.
Then, \(M_\theta/T=B\times\langle v\rangle\), since \(v\) fixes \(s\)
and its triality image generates \(C/C^\circ\).
Take \(\widehat\theta\) trivial on \(V_2^F\cap M_\theta\), with \(V_2\) from
\textup{Lemma~\ref{exc:six-four-cubic-base}}.
Thus, the labels are \(\eta\otimes\nu\) with \(\eta\in\Irr(B)\) and
\(\nu\in\Irr(\langle v\rangle)\), all of \(\ell'\)-degree.
Clifford induction gives the three \(\psi_{\eta,\nu}\) for each \(\eta\).
Choose \(\tilde\theta\in\Irr(\widetilde T\mid\theta)\).
By \citeby[Proposition~10.9, Step~1]{FeitMS}, the component pairing at \(\tilde s\) is trivial on \(B\)
and the lift changes by \(z\ne1\) in \(Z_3\) under \(v\).
Let \(\delta\) be a diagonal generator in \(\widetilde T\) by Lang's theorem for \(\mathbf T\).
Thus, \(\delta\) acts by \(\nu\mapsto\nu\nu_0\), where \(\nu_0(v)\) pairs \(\delta\) with \(z\) and has order \(3\).
Therefore, the triple \(\{\psi_{\eta,\nu}:\nu\in\Irr(\langle v\rangle)\}\) is a regular
\(\langle\delta\rangle\)-orbit.
\(\widehat\theta(\eta\otimes\nu)\) has values in \(\mathbb Q(\zeta_3)\), fixed by
\(\mathcal H_\ell\) since \(\ell\equiv1\bmod3\).

By \citeby[Proposition~10.9, Step~3]{FeitMS}, the pinned generator \(e_0\) for the faithful central character
is \(\phi\) if \(\epsilon=1\) and \(r\equiv1\bmod3\), \(\gamma\phi\) if \(\epsilon=1\) and \(r\equiv-1\bmod3\),
and \(\phi^2\) if \(\epsilon=-1\).
In the last case \(r\equiv-1\bmod3\) and \(f\) is odd.
With \(\epsilon=(-1)^t\), we put \(F_x=\operatorname{Int}(x)F\) with \(x=n_vn_0^t\)
for the Tits lifts \(n_v,n_0\) of \(v,w_0\).
Then, the marked lifts are \(\Phi\), \(J\Phi\) and \(\Phi^2\),
where \(J=\operatorname{Int}(n_0)\gamma\) is inversion on \(\mathbf T\).
Thus, these maps fix \(\theta\) of order \(3\) and act trivially on \(M_\theta/T\).
For \(d=\phi,\gamma\), the corrections \(y=1,n_0\), respectively, satisfy
\(y d(x)=xF(y)\) by the longest braid identity \(n_0\gamma(n_v)=n_vn_0\) and \(\gamma(n_0)=n_0\).
Consequently, Lang transport of \(y d\) gives the lifts of \(e_0\) over \(X\).

With \(A=X\rtimes\langle e_0\rangle\), we put \(N_\theta=N_A(\mathbf T)_\theta\).
Extend \(\theta\) to \(N_\theta\) by \(1\) on \(V_2^F\cap M_\theta\) and on the lift \(b\) of \(e_0\)
as in \textup{Proposition~\ref{exc:six-four-cubic-all}}.
Modulo \(T\), the lift \(b\) of \(e_0\) acts identically on \(B\times\langle v\rangle\) under conjugation,
and \(b^f=v^{-1}\) if \(\epsilon=1\) and \(v^{-2}\) if \(\epsilon=-1\), from \(F_x\).
Thus, the relations present \(N_\theta/T\) since the order is \(3|B|f\).
Put \(f_3=3^{v_3(f)}\). Since \(3\mid\operatorname{ord}_\ell(q)\) and \(\nu(b^f)\in\mu_3\), {\rm Lemma~\ref{red:field-root-normalization}} with \(m=3\) gives \(\xi\in\mu_{3f_3}\) fixed by \(\mathcal H_\ell\), with \(\xi^f=\nu(b^f)\). Let \(b\) act by \(\xi\) on \(\eta\otimes\nu\).
Consequently, since \(MN_\theta=N_A(\mathbf T)\), induction to \(N_A(\mathbf T)\) extends \(\psi_{\eta,\nu}\)
and gives \(\widehat\psi_{\eta,\nu}^{\,\sigma}=\widehat\psi_{\eta,\nu}\) for \(\sigma\in\mathcal H_\ell\).

By \citeby[Proposition~10.9, Steps~2--3]{FeitMS}, each unipotent degree of \({}^3D_4(q)\) determines one triple in \(\mathcal E(X,s)\), with field \(\Q(\zeta_3)\). The involution \(\iota=\gamma\sigma_{-1}\) fixes exactly one member \(\chi_0\), with outer stabilizer \(\langle e_0\rangle\).
Match \(\chi_0\) to one \(\psi_0=\psi_{\eta,\nu}\) with \(\eta\) corresponding to \(\tau\).
Then, pair \(\chi_0^{\delta^j}\) with \(\psi_0^{\delta^j}\) for \(j=0,1,2\).
Over the inverse central character, pair \(\chi_0^{\delta^j\gamma}\) with \(\psi_0^{\delta^j\gamma}\).
Since \(\langle e_0\rangle\) and \(\mathcal H_\ell\) fix \(\chi_0^{\delta^j},\psi_0^{\delta^j}\), the pairing is
\(\Aut(X)_P\times\mathcal H_\ell\)-equivariant.
If \(f\) is odd, \citeby[Proposition~10.9, Step~4]{FeitMS} gives an extension \(\widehat\chi_0\)
to \(A\) with values in \(\mathbb Q(\zeta_3)\).
\(C_A(X)=Z(X)\), and \(\widehat\chi_0,\widehat\psi\) have the common scalar on \(Z(X)\)
by torus duality for \(\theta\).
Consequently, \((\chi_0,\psi_0)\succeq_c\), and transport by \(\delta,\gamma\) gives \(\succeq_c\) on both triples.
\end{proof}

\begin{proposition}[Faithful triality for even \(f\)]
\label{exc:six-third-faithful-even}\leavevmode\hypertarget{work-E6T112}{}
If \(\epsilon=1\) and \(f\) is even, each matched pair \((\chi,\psi)\) for the faithful triality
classes satisfies \(\succeq_c\).
\end{proposition}
\begin{proof}
With \(k=f_2>1\), we put \(m=f/k\) and \(q_0=r^m\).
Take the standard \(D_4\) Levi \(\mathbf K^*=C^\circ\) in \(\mathbf G^*\).
Then, the Weyl part \(w\) of the affine rotation acts on \(D_4\) by triality
and acts by \(\tilde s\mapsto \tilde s z\) for a generator \(z\in Z_3\) by \citeby[Proposition~10.9, Step~1]{FeitMS}.
Choose \(d\bmod3\) so that \(w^{dk}\) gives the given component.
Put \(b=0\) if \(q_0\equiv1\bmod3\) and \(b=1\) otherwise.
Then, on \(\mathbf G\) take
\(F_0=\operatorname{Int}(n_{w^d})J^b F_{q_0}\) and \(F'=F_0^k\).
Since \(J\) is inversion on \(\mathbf T\) and \((-1)^b q_0\equiv1\bmod3\), the dual map fixes \(s\).
The map \(F'\) is split since \(k\) is even, with the Weyl part \(w^{dk}\) translating the lift by \(z^{dk}\).
By \citeby[proof of Proposition~10.9, Step~1, after (10.24)]{FeitMS}, \(C^\circ(s)^{F'^*}={}^3D_4(q)\times T_2^{F'^*}\), with \(|T_2^{F'^*}|=\Phi_3(q)\).

With \(F_0=\operatorname{Int}(y)d_0\) and \(d_0=\gamma^bF_{q_0}\), we put \(x=y\,d_0(y)\cdots d_0^{k-1}(y)\).
Then, \(F'=\operatorname{Int}(x)F_q\) and \(y d_0(x)=xF_q(y)\).
Take \(g\) with \(x=g^{-1}F_q(g)\) by Lang's theorem.
Thus, \(a=g y d_0(g)^{-1}\) is \(F_q\)-fixed and its norm for \(d_0\) is \(g x F_q(g)^{-1}=1\).
Since \(d_0=e_0^m\) on \(X\), the element \(a d_0\) gives the cyclic action of \(F_0\)
in \(A_2=X\rtimes\langle e_0^m\rangle\).
\(\chi_0\) is \(A_2\)-invariant by \citeby[Proposition~10.9, Step~3]{FeitMS}.

Put \(K=\mathbf K^{F'}\), with \(\lambda\in\Irr(K)\) dual to \(s\).
The cyclic supplement fixes \(\lambda\), so extend \(\lambda\) by value \(1\) on its generator.
Take \(\widehat\tau\) via the action on \({}^3D_4(q)\) from \textup{Proposition~\ref{exc:six-third-connected}},
and let \(\widehat\beta=\widehat\lambda\widehat\tau\).
Thus, \(\widehat\beta\) extends \(\beta=\lambda\tau\) on \(K\) and is \(\mathcal H_\ell\)-fixed.
With \(\rho\) the cyclic shift on \(\mathbf G^k\), we put \(\mathcal F=\rho^{-1}\operatorname{diag}(F_0)\).
Then, \(U=U_0^k\) is \(\rho\)-stable for a radical \(U_0\) with Levi \(\mathbf K\).
By \citeby[proofs of Proposition~4.17, Step~4, and Lemma~4.19]{FeitMS}, the variety \(Y_U\) has an action of
\(D=A_2\times_{\langle e_0^m\rangle}(K\rtimes\langle e_0^m\rangle)\).
By \citeby[Proposition~3.3]{ExcDLTrace}, the alternating trace on \(Y_U\) is integral.
Thus, the character \(\Xi\) of \((H_c^\bullet(Y_U)\otimes V_{\widehat\beta})^K\) is \(\mathcal
H_\ell\)-fixed on \(A_2\).

Take \(V=\prod_{i=0}^{k-1}F_0^i(U_0)\).
By \citeby[proof of Lemma~4.19, Step~3]{FeitMS}, projection from \(Y_V\) to coordinate \(0\)
gives the variety for \(R_{\mathbf K}^X\).
Since the component group at \(s_\Pi\) is a \(3\)-group and \(r\ne3\), the unipotent intersections
\(C_{U^*}(s_\Pi),C_{V^*}(s_\Pi)\) lie in \(C^\circ(s_\Pi)=(\mathbf K^*)^k\), so both are \(1\).
By \citeby[Corollary~6.5]{BDR}, \(\Xi|_X=\pm R_{\mathbf K}^X(\beta)\).
Lang's theorem for \(\ker(\widetilde{\mathbf G}^*\to\mathbf G^*)\) gives a rational lift \(\tilde s\) of \(s\).
Then, \(C_{\widetilde{\mathbf G}^*}(\tilde s)=\widetilde{\mathbf K}^*\) is connected.
The restrictions satisfy \(\tilde\lambda|_K=\lambda\) and \(\tilde\tau|_K=\tau\).
Thus, \(\tilde\chi=\pm R_{\widetilde{\mathbf K}}^{\widetilde X}(\tilde\lambda\tilde\tau)\) is
irreducible by \citeby[(10.5)]{FeitMS},
and restriction from \(\widetilde X\) gives \(\tilde\chi|_X=\pm R_{\mathbf K}^{X}(\beta)\).
By \citeby[Proposition~10.9, Step~2]{FeitMS},
\(\tilde\chi|_X=\chi_0+\chi_0^\delta+\chi_0^{\delta^2}\) for the diagonal generator \(\delta\).
Consequently, \(\langle\Xi|_X,\chi_0\rangle=\pm1\).

By \textup{Proposition~\ref{exc:bridge}} with \(L=1\) and \(J=\langle e_0^m\rangle\),
the virtual character \(\Xi\) gives an \(\mathcal H_\ell\)-fixed extension of \(\chi_0\) to \(A_2\).
On \(A_{\mathrm{odd}}=X\rtimes\langle e_0^k\rangle\), take the \(\Q(\zeta_3)\)-valued extension from \citeby[proof of Proposition~10.9, Step~5]{FeitMS}.
Put \(A=X\rtimes\langle e_0\rangle\).
By \citeby[Corollary~11.22]{IsaacsCT}, \(\chi_0\) extends to \(A\).
By \citeby[Corollary~6.17]{IsaacsCT}, the Hall restrictions determine \(\widehat\chi_0\) on \(A\).
Thus, \(\widehat\chi_0^\sigma=\widehat\chi_0\) for \(\sigma\in\mathcal H_\ell\).
By \textup{Proposition~\ref{exc:six-third-faithful-local}}, \(\widehat\psi_0\) is \(\mathcal
H_\ell\)-fixed and has scalar \(\theta(z)\)
on \(z\in Z(X)\), as does \(\widehat\chi_0\).
Consequently, \((\chi,\psi)\succeq_c\) for both choices of \(w^{dk}\).
\end{proof}

\begin{proposition}[Local extensions for \(A_2^3\)]
\label{exc:six-third-arms-local}\leavevmode\hypertarget{work-E6T110}{}
In the lifted \(A_2^3\) series, each local adjoint parent \(\rho_{\mathrm{loc}}\) has an
\(\mathcal H_\ell\)-fixed extension on its stabilizer in \(N_{D\rtimes E}(\mathbf T)\).
Thus, its constituents on \(\bar M=M/Z(X)\) match the global characters \(\chi\)
equivariantly under \(\Aut(X)_P\times\mathcal H_\ell\).
\end{proposition}
\begin{proof}
Take \(s_0=\omega_4^\vee(\zeta_3)\) fixed by \(\gamma\) by \citeby[(10.23)]{FeitMS}.
Orient the affine \(A_2\) arms as \((0,2),(1,3),(6,5)\) and let \(c_i\) be their Coxeter rotations.
Then, \(v=c_1c_2c_3\) satisfies \(v^2+v+1=0\).
For the eigenspace \(V_\zeta=\ker(v-\zeta_3)\), \(V_\zeta^\perp=V_\zeta\),
so \(\alpha|_{V_\zeta}\ne0\) for every root \(\alpha\).
Thus, \(v\) is \(W\)-conjugate to \(c^4\) by \citeby[Theorem~4.2]{ExcSpringer}.
Write \(\omega=(0,1,6)(2,3,5)\) for the affine rotation.
Then, \(\omega\) cycles the arms, and \(\gamma\) swaps \((1,3)\) and \((6,5)\).
\(w_0=-\gamma\) satisfies \(w_0\,v=v\,w_0\) and acts by \(s_0\mapsto s_0^{-1}\).
On the \(uv\) torus, \(s_0\) and all its \(Z_3\)-translates are rational since \(u\equiv1\bmod3\)
and \(v\in W(A_2^3)\).
Write \(\lambda\in\Irr(T_D)\) for the weight dual to \(s_0\) and \(\theta=\lambda|_{T_D\cap S}\).

Then, the inertia of \(\lambda\) in \(C_W(v)\) is \(Q=\prod_i\langle c_i\rangle\).
That of \(\theta\) is \(Q\rtimes C_3\), with \(C_3\) cycling the \(\langle c_i\rangle\).
Thus, we choose \(\widehat\lambda\) on its inertia \(N_\lambda\le N_D(\mathbf T)\), trivial on
\(V_{2,D}^F\cap N_\lambda\) as in \textup{Lemma~\ref{exc:six-four-cubic-base}}.
Then, \(\rho_{\mathrm{loc}}=\operatorname{Ind}_{N_\lambda}^{N_D(\mathbf
T)}(\widehat\lambda\eta)\) for \(\eta\in\Irr(Q)\).
View \(\eta=(\eta_1,\eta_2,\eta_3)\) as a word in \(\Irr(C_3)\).
By \textup{Proposition~\ref{exc:six-four-cubic-action}}, the cubic twists give \((\eta_1,\eta_2,\eta_3)\mapsto (\eta_2,\eta_3,\eta_1)\).
Consequently, if \(\eta\) has orbit length \(3\), \(\rho_{\mathrm{loc}}|_{\bar M}\in\Irr(\bar M)\).
If \(\eta=(\eta_1,\eta_1,\eta_1)\), its three extensions to \(Q\rtimes C_3\)
index the constituents of \(\rho_{\mathrm{loc}}|_{\bar M}\).
These constituents have values in \(\mathbb Q(\zeta_3)\), fixed by \(\mathcal H_\ell\).

On arm \(i\), pair \(\eta_i\) with one of \((3),(2,1),(1^3)\).
By \citeby[Proposition~10.9, Steps~3--4]{FeitMS}, the word \(\eta\) gives the corresponding global branches,
and \(\gamma\) acts by the reflection \((23)\).
Similarly, the local lift \(w_0J\) induces \((23)\), with \(J\) inversion on \(\mathbf T\).
The prime field \(\phi\) acts by \((23)\) if \(r\equiv-1\bmod3\) and by \(1\) otherwise.
Thus, we choose \((a,b,b)\) for each orbit with \(a\ne b\), fixed by \((23)\).
For distinct letters choose \((a,b,c)\), with orientation \((a,c,b)\) obtained by \(\gamma\).
Given a constant word \((a,a,a)\), pair \(\gamma\)-fixed members \(\chi_0,\psi_0\) and their
translates \(\chi_0^{\delta^j},\psi_0^{\delta^j}\) for a diagonal generator \(\delta\).
By \citeby[Proposition~10.9, Step~4]{FeitMS}, \(\phi\) fixes \(\chi_0\).
On the local triple, \(\phi\gamma=\gamma\phi\), so \(\phi\) fixes its unique \(\gamma\)-fixed member \(\psi_0\).
The labels \(012,021\) have field \(\Q(\zeta_3)\).
All other global characters have field \(\Q\) by the same step.
Consequently, \(\chi\leftrightarrow\psi\) is \(\Aut(X)_P\times\mathcal H_\ell\)-equivariant.

Put \(t=(1-\epsilon)/2\), so \(F=\gamma^t F_q\) in the standard model.
Modulo \(T_D\), the marked normalizer has the generators \(C_W(v),J,\Phi\), with
\(J^2=1\), \([J,\Phi]=1\) and \(\Phi^f=v^{-1}J^t\).
Both \(J\) and \(\Phi\) centralize \(C_W(v)\).
Thus, the presentation has order \(|C_W(v)|\,2f\), as does \(N_{D\rtimes E}(\mathbf T)/T_D\).
The outer images \(\gamma,\phi\) give \(E=C_f\times C_2\) if \(t=0\) and \(C_{2f}\) if \(t=1\),
with \(\phi^f=\gamma^t\).
Write \(r\equiv(-1)^b\bmod3\). Then, \(bf\equiv t\bmod2\) since \(u\equiv1\bmod3\).
By \citeby[(10.32)]{FeitMS}, \(E_0=\langle\gamma^b\phi\rangle\) has order \(f\).
If \(t=1\), \(f\) is odd and \(E_0=\langle\phi^2\rangle\).

Given a reflection fixed \(\eta\), the weight stabilizer over \(E\) is generated modulo \(T_D\)
by \(Q\), \(g=w_0J\) and \(p=w_0^b\Phi\), since \(w_0Q\) acts by \(\lambda\mapsto \lambda^{-1}\).
Then, \(g^2=1\), \([g,p]=1\), and \(p^f=v^{-1}g^t\).
The actions on \(Q\) are reflection for \(g\) and its \(b\)-th power for \(p\).
Thus, extend \(\eta\) with value \(1\) on \(g\) and value \(\beta\) on \(p\), where \(\beta^f=\eta(v)^{-1}\).
For a distinct letter word, take \(\Psi=J^b\Phi\) over the generator of \(E_0\).
Then, \(\Psi\) fixes \(\lambda\), centralizes \(Q\), and \(\Psi^f=v^{-1}\).
Thus, assign the scalar \(\beta\) to \(\Psi\).
As in \textup{Proposition~\ref{exc:six-third-faithful-local}}, take \(\beta\in\mu_{3f_3}\),
with \(f_3=3^{v_3(f)}\) and \(3f_3\mid\ell-1\).
The extension of \(\eta\) is then \(\mathcal H_\ell\)-fixed.
For the extended weight inertia \(I\) over \(E_\rho\), take \(\widehat\lambda|_{L_2\cap I}=1\)
with \(L_2=\langle V_{2,D}^F,J,\Phi\rangle\) as in \textup{Proposition~\ref{exc:six-four-cubic-all}}.
Then, \(L_2\cap T_D\) has \(2\)-power order and lies in \(\ker\lambda\).
Since \(I\) maps onto \(E_\rho\), we have that induction of \(\widehat\lambda\widehat\eta\) gives an
\(\mathcal H_\ell\)-fixed extension of \(\rho_{\mathrm{loc}}\).
Thus, for \(\eta=(a,a,a)\) take the \(\psi\)-isotypic space of multiplicity \(1\) in
\(\rho_{\mathrm{loc}}|_{\bar M}\).
For a free orbit, \(\rho_{\mathrm{loc}}|_{\bar M}=\psi\).
Consequently, in both cases \(\psi\) has an \(\mathcal H_\ell\)-fixed extension.
\end{proof}

\begin{proposition}[Global extensions for \(A_2^3\)]
\label{exc:six-third-arms-all}\leavevmode\hypertarget{work-E6T111}{}
In the lifted \(A_2^3\) series, each matched \((\chi,\psi)\) satisfies \(\succeq_c\) on \(M=N_X(P)\).
\end{proposition}
\begin{proof}
By \citeby[Proposition~10.9, Steps~4 and~7]{FeitMS}, the adjoint parent \(\rho\) has values in
\(K_0=\mathbb Q(\zeta_3)\).
By \citeby[(10.32)]{FeitMS}, the stabilizer quotient \(E_\rho\) is \(E\) for a \((23)\)-fixed word and \(E_0\) for distinct letters.
Thus, take \(P_2\in\Syl_2(E_\rho)\).
We construct a \(K_0\)-valued extension on \(D\rtimes P_2\) for the adjoint group \(D=\mathbf D^F\).
The Tits representatives \(n_v,n_0\) of \(v,w_0\) are fixed by \(\gamma,F_r\).

First, suppose that \(\epsilon=1\). With \(k=f_2\), we put \(m=f/k\) and \(q_0=r^m\).
If \(k>1\), we let \(\sigma=\gamma^a\phi^m\) with \(a=0\) over \(E\) and \(a=b\) over \(E_0\),
where \(q_0\equiv(-1)^b\bmod3\).
Choose \(d\) with \(dk\equiv1\bmod3\) and the Tits lift \(n=n_{v^d}\), fixed by \(\gamma,F_r\).
In \(\mathbf D\) put \(x=n n_0^b\), \(F_0=\operatorname{Int}(x)\gamma^a F_{q_0}\), and \(F'=F_0^k\).
Then, \(F'=\operatorname{Int}(x^k)F_q\) and \([F_0,\gamma]=1\).
Since \(w_0\) satisfies \(w_0\,v=v\,w_0\) and \(k\) is even, \(x^k=t_k n_v\) with \(t_k\in\mathbf T\).
Thus, \(D'=\mathbf D^{F'}\) has torus \(\mathbf T\) of marking \(v\), and \(F_0|_{D'}\) has \(k\)-th power \(1\).
\(w_0^b\) offsets the \(q_0\)-power on \(s_0\), so \(F_0\) fixes \(\lambda\).
On the ordered labels \(F_0\) acts by \((23)^{a+b}\), so it fixes \(\rho\).
For the words with \(E_\rho=E\), include \(\gamma\), which fixes \(\lambda,\rho\) and the
standard Borel \(\mathbf T\mathbf U\).

By Lang's theorem choose \(g\) with \(g^{-1}F_q(g)=x^k\).
Then, \(\iota=\operatorname{Int}(g)\) takes \(D'\) onto \(D\).
The operators \(s=\iota F_0\iota^{-1}\) and \(c=\iota\gamma\iota^{-1}\) are
\(\operatorname{Int}(h_\sigma)\sigma\) and \(\operatorname{Int}(h_\gamma)\gamma\), where
\(h_\sigma=g x(\gamma^a F_{q_0}(g))^{-1}\) and \(h_\gamma=g\gamma(g)^{-1}\).
Since these endomorphisms are \(F_q\)-equivariant and \(Z(\mathbf D)=1\), both \(h_\sigma,h_\gamma\) lie in \(D\).
\(s^k=c^2=1\) on \(D\) and \([s,c]=1\).
Thus, in \(D\) the norm of \(h_\sigma\) under \(\sigma\) is \(1\),
\(h_\gamma\gamma(h_\gamma)=1\), and \(h_\sigma\sigma(h_\gamma)=h_\gamma\gamma(h_\sigma)\).
With \(A=\langle\gamma\rangle\) for \(E_\rho=E\) and \(A=1\) for \(E_\rho=E_0\),
transport gives \(D'\rtimes(C_k\times A)\cong D\rtimes P_2\).
Indeed, \(\sigma\) has field image of order \(k\), so \(\langle\sigma\rangle\cap\langle\gamma\rangle=1\),
and the outer images generate \(P_2\).
If \(k=1\) in split type, set \(F'=\operatorname{Int}(n_v)F_q\).
If \(\epsilon=-1\), \(f\) is odd, and take \(F'=\operatorname{Int}(n_v n_0)\gamma F_q\)
with torus action \(-qv\).
In both cases \(\gamma\) satisfies \(\gamma\,F'=F'\,\gamma\), fixes \(\lambda\) and the Borel \(\mathbf
T\mathbf U\), and has square \(1\).
Thus, Lang transport gives \(D\rtimes C_2\) when \(E_\rho=E\), with \(h_\gamma\in D\)
and \(h_\gamma\gamma(h_\gamma)=1\).
If \(E_\rho=E_0\), \(P_2=1\), with extension \(\rho\) on \(D\).

In \textup{Lemma~\ref{red:torus-field-extension}}, we set \(n=k\) and \(F=F'\) when \(F'=F_0^k\),
or \(n=1\) and \(F_0=F=F'\) when \(P_2=\langle\gamma\rangle\).
Take the wrap map \(1\) and \(A\le\langle\gamma\rangle\) as above.
Then, \(\Xi\) from the lemma has values in \(K_0\) and \(\Xi|_{D'}=R_{\mathbf T}^{\mathbf D}(\lambda)\).
By \citeby[\S13.8]{ExcCarter}, each signed \(A_2\) factor contributes \(\pm\kappa_i(c_i)\) for
\(\kappa_i\in\Irr(\mathfrak S_3)\).
\(|\kappa_i(c_i)|=1\) by \citeby[\(\mathfrak S_3\)]{CT}.
Thus, \(\langle\Xi|_{D'},\rho\rangle=\pm1\), and \textup{Lemma~\ref{red:torus-field-extension}}
gives a \(K_0\)-valued extension on \(D'\rtimes(C_k\times A)\) and so on \(D\rtimes P_2\).

Let \(O\) be the odd Hall subgroup of \(E_\rho\).
Similarly, on \(D\rtimes O\) take the \(K_0\)-valued extension \(\widehat\rho_O\) from
\citeby[Proposition~10.9, Steps~5 and~7]{FeitMS}.
For a \((23)\)-fixed word the parent \(\rho\) is real, and for distinct letters
\(\rho^\gamma=\overline\rho\) by \citeby[(10.35)]{FeitMS}.
\(\rho\) extends to \(\rho'\) on \(D\rtimes E_\rho\) by \citeby[proof of Proposition~10.9, Steps~5 and~7]{FeitMS}.
Since \(E_\rho=P_2\times O\), \citeby[Lemma~7.1]{RSST} gives the extension \(\widehat\rho\) with those restrictions and their \(K_0\)-rationality.

If \(\eta=(a,a,a)\), take the isotypic spaces over \(\chi,\psi\) in
\(\rho|_S,\rho_{\mathrm{loc}}|_{\bar M}\), each of multiplicity \(1\).
Given an orbit of size \(3\), take all of \(\widehat\rho,\widehat\rho_{\mathrm{loc}}\).
Then, the associated models have factor \(1\) and \(\mu_{a,\sigma}=1\) since \(\mathcal H_\ell\) fixes \(K_0\)
and the local field \(\mathbb Q(\mu_{3f_3})\).
\(C_{D\rtimes E}(S)=1\).
By \citeby[Theorem~2.9]{NSV}, we obtain \((\chi,\psi)\succeq_c\) on the overgroups of \(X,M\)
that induce the same automorphisms.
Since \(\chi,\psi\) are inflated from \(S,\bar M\), the scalar at each \(z\in Z(X)\) is \(1\).
\end{proof}

\begin{proposition}[The regular constituent]
\label{exc:six-third-mixed-global}\leavevmode\hypertarget{work-E6T113}{}
Suppose that \(C\ne C^\circ\) and a prime \(t\ne3\) divides \(|s|\) in
{\rm Proposition~\ref{exc:six-third-cubic-cut}}.
Then, one constituent \(\chi_0(s)\) has an extension \(X_0(s)\) to \(X\rtimes E_s\),
where \(E_s\le E\) stabilizes \(\mathcal E(X,s)\).
Each \((e,\sigma)\) fixing the orbit of \(s\) in \(T^*\) fixes \(X_0(s)\).
\end{proposition}
\begin{proof}
By Lang's theorem for \(\ker(\widetilde{\mathbf G}^*\to\mathbf G^*)\), choose a rational lift \(\tilde s\) of \(s\).
Then, \(C_{\widetilde{\mathbf G}^*}(\tilde s)=\widetilde{\mathbf T}^*\) by \(\Phi(C^\circ)=\varnothing\)
and simple connectedness of \([\widetilde{\mathbf G}^*,\widetilde{\mathbf G}^*]\).
Thus, \(\mathcal E(\widetilde X,\tilde s)\) consists of the regular character
\(\rho=\pm R_{\widetilde{\mathbf T}}^{\widetilde X}(\tilde\theta)\).
By \citeby[Corollary~12.4.10]{ExcDM}, \(\langle\rho,\widetilde\Gamma\rangle=1\) for the
Gelfand--Graev character \(\widetilde\Gamma\).
If a twist by \(\Irr(\widetilde X/X)\) fixes \(\rho\), its dual element \(z\) lies in
\([\widetilde{\mathbf G}^*,\widetilde{\mathbf G}^*]\)
by projection of \(\tilde s z\) to \(\widetilde{\mathbf G}^*/[\widetilde{\mathbf G}^*,\widetilde{\mathbf G}^*]\).
Conversely, the rational inertia \(C_3\) in \textup{Proposition~\ref{exc:six-third-cubic-cut}}
maps onto \(Z_3\) by the component injection of \citeby[proof of Proposition~10.9]{FeitMS}.
Thus, \(\tilde s z\) is conjugate to \(\tilde s\) for each \(z\in Z_3\).
By cyclic Clifford theory, \(\rho|_X\) has three distinct constituents of multiplicity \(1\).
By \citeby[proof of Proposition~12.4.4]{ExcDM}, these exhaust \(\mathcal E(X,s)\), and their
degrees are prime to \(\ell\) since \(\ell\nmid3\) and \(P^*\le C^{F^*}\).

Write \(\mathbf U_0=R_u(\mathbf B_0)\) for the pinned Borel \(\mathbf B_0\), and \(U_0=\mathbf U_0^F\).
For the coordinates \(u_\alpha\) of \(u\in U_0\), we put
\(\xi(u)=\omega(\operatorname{Tr}_{\mathbb F_q/\mathbb F_r}(\sum_{\alpha\in\Delta_0}u_\alpha))\)
with \(1\ne\omega\in\Irr(\mathbb F_r^+)\) and simple roots \(\Delta_0\).
Then, if \(\epsilon=-1\), the pair \(\{\alpha,\gamma\alpha\}\) contributes
\(u_\alpha+u_\alpha^q=\operatorname{Tr}_{\mathbb F_{q^2}/\mathbb F_q}(u_\alpha)\).
Thus, \(\xi\) is nondegenerate and \(E\)-invariant.
Put \(\Gamma=\operatorname{Ind}_{U_0}^X\xi\).
Then, \(\rho|_X\) and \(\Gamma\) have one common constituent \(\chi_0(s)\) of multiplicity \(1\)
by \citeby[Proposition~12.4.11 and Theorem~12.4.12]{ExcDM}.

Extend \(\xi\) to \(\widehat\xi\) by \(1\) on \(E\) and put
\(\widehat\Gamma=\operatorname{Ind}_{U_0\rtimes E}^{X\rtimes E}\widehat\xi\).
Then, \(\widehat\Gamma|_X=\Gamma\).
If \(\sigma(\zeta_r)=\zeta_r^a\), let \(h=\rho^\vee(a)\) in the pinned torus,
where \(\rho^\vee=\sum_{\alpha\in\Delta_0}\omega_\alpha^\vee\).
\(2\rho^\vee\in Q^\vee\) and \(P^\vee/Q^\vee\cong C_3\).
Thus, \(\rho^\vee\in Q^\vee\) and \(\alpha(h)=a\) for every \(\alpha\in\Delta\).
Since \(\rho^\vee\) is \(\gamma\)-fixed and \(a\in\mathbb F_r^\times\), \(h\in X\) centralizes \(E\).
Consequently, \(\widehat\xi^\sigma(u e)=\widehat\xi(h u e h^{-1})\) on \(U_0\rtimes E\),
and \(\widehat\Gamma\) is rational.
By \citeby[proof of Lemma~3.12]{FeitMS}, the multiplicity \(1\) of \(\chi_0(s)\) in \(\Gamma\) gives its unique extension \(X_0(s)\) in \(\widehat\Gamma|_{X\rtimes E_s}\).
Since \(\widehat\Gamma\) is rational, for \((e,\sigma)\in E\times\mathcal H_\ell\) we have
\(X_0(s)^{e\sigma}=X_0(s')\) on the transported domain whenever \(\mathcal E(X,s)^{e\sigma}=\mathcal E(X,s')\).
By \textup{Lemma~\ref{exc:six-third-mark}}, Sylow conjugacy in \(C^{F^*}\) makes rational conjugacy
on \(T^*\) equal to \(N_{G^*}(\mathbf T^*)\)-conjugacy.
Thus, \(X_0(s)^{e\sigma}=X_0(s)\) for each \((e,\sigma)\) fixing the marked orbit of \(s\).
\end{proof}

\begin{theorem}[Signed order three in type \(E_6\)]
\label{exc:six-third-all}\leavevmode\hypertarget{work-E6T114}{}
Let \(X=E_{6,\mathrm{sc}}^\epsilon(q)\) and
\(\operatorname{ord}_\ell(\epsilon q)=3.\)
Then, \(\imn(X/Z(X),\ell)\) holds on \(M=N_X(P)\),
with the pairs for \(\mathcal E(X,s)\) over the weight orbit of \(\theta\in\Irr(T)\).
\end{theorem}
\begin{proof}
For \(C\ne C^\circ\) and \(|s|\) divisible by a prime \(t\ne3\), we set \(A=X\rtimes E\).
Write \(\epsilon=(-1)^b\) and \(F_x=\operatorname{Int}(n_v)J^bF_q\) for the torus marking,
with \(J=\operatorname{Int}(n_0)\gamma\).
Thus, by \textup{Proposition~\ref{exc:six-third-faithful-local}}, the Lang lifts \(J,\Phi\) map
to \(\gamma,\phi\) in \(A/X\).
Put \(V=\langle V_2^{F_x},J,\Phi\rangle\), with \(V_2=\langle n_w,\mathbf T[2^\infty]\rangle\) as in
\textup{Lemma~\ref{exc:six-four-cubic-base}}.
Since \(F_x-1\) is onto on \(\mathbf T[2^\infty]\), \(V_2^{F_x}\) maps onto \(C_W(v)\).
The generator \(\Phi\) fixes the simple lifts \(n_i\), and \(J(n_i)=n_i\) by the longest braid identity.
Thus, \(J,\Phi\) normalize \(V_2^{F_x}\).
Modulo the \(2\)-power torus corrections, \(J^2=1\), \([J,\Phi]=1\), and \(\Phi^f=n_v^{-1}J^b\).
Indeed, choose \(g^{-1}F(g)=x=n_vn_0^b\). A lift \(y d\) has inner coordinate \(g y d(g)^{-1}\).
The product of the coordinates for \(y_i d_i\), \(i=1,2\), has inner coordinate \(g y_1d_1(y_2)d_1d_2(g)^{-1}\).
Thus, the relation \(\phi^f=\gamma^b\) leaves a Tits word in \(x,n_0\) and their images under \(E\).
Consequently, on \(X\) the relations leave \(V\cap T\le\mathbf T[2^\infty]\), and \(N_A(P)=TV\).

Let \(I=(N_A(P))_\theta\) for the full odd order weight \(\theta\) dual to \(s\).
Then, \(I=T(V\cap I)\), and \(\theta|_{V\cap T}=1\).
The formula \(\widehat\theta(tv)=\theta(t)\) for \(v\in V\cap I\) defines a character of \(I\)
because \(\theta\) is \(I\)-invariant.
Thus, \(I\cap M=M_\theta\) gives the three local branches
\(\psi_\nu=\operatorname{Ind}_{M_\theta}^M((\widehat\theta|_{M_\theta})\nu)\) for \(\nu\in\Irr(C_3)\).
By \textup{Proposition~\ref{exc:six-third-faithful-local}}, \(\Delta\) acts regularly on
\(\{\psi_\nu\}\) by the component pairing.
Thus, choose \(\psi_0(s)=\psi_1\) with quotient label \(1\).
Given any \(e\in E_s\), Weyl conjugacy gives a lift \(b_e\in I\) over \(e\).
Consequently, \(I\to E_s\) is onto, and
\(Y_0(s)=\operatorname{Ind}_I^{N_{X\rtimes E_s}(P)}\widehat\theta\) restricts to \(\psi_0(s)\) on \(M\)
by \citeby[Problem~5.2]{IsaacsCT}, since \(MI=N_{X\rtimes E_s}(P)\).
To change \(\theta\) within its \(M\)-orbit, take a lift from \(V\) since \(T\) fixes \(\theta\).
Conjugation by \(V\) and coefficient powers carry \(\widehat\theta\) to the extension with value
\(1\) on the new \(V\cap I\).
Thus, \(Y_0(s)^{e\sigma}=Y_0(s)\) for each \((e,\sigma)\) fixing the marked orbit of \(s\).

Pair \(\chi_0(s)\) with \(\psi_0(s)\) and \(\chi_0(s)^{\delta^j}\) with \(\psi_0(s)^{\delta^j}\)
for a generator \(\delta\) of the diagonal group \(\Delta\).
Since \(X_0(s),Y_0(s)\) are transported together under \((e,\sigma)\), the pairing is
\(\Aut(X)_P\times\mathcal H_\ell\)-equivariant.
For a joint stabilizer \((\delta^j e,\sigma)\) of \(\chi_0(s)\), the pair \((e,\sigma)\) fixes the orbit of \(s\).
Then, \(X_0(s)^{e\sigma}=X_0(s)\) implies \(j\equiv0\bmod3\), since \(\Delta\) acts freely on
\(\{\chi_0(s)^{\delta^i}\}\).
Thus, the ordinary domains are \(A_0=X\rtimes E_s\) and \(N_{A_0}(P)\), with \(\mu_{e,\sigma}=\mu'_{e,\sigma}=1\).
The inner corrections lie in \(X\) and \(M\), respectively.
Since the image of \(E\) in \(\Aut(X)/\operatorname{Inn}(X)\) is faithful, \(C_A(X)=Z(X)\).
Both extensions have scalar \(\theta(z)\) for \(z\in Z(X)\) by torus duality.
Consequently, \((\chi,\psi)\succeq_c\) for \(C\ne C^\circ\) and a prime \(t\ne3\) dividing \(|s|\).

For the union of the comparisons, \(|M/T|=648\) is prime to \(\ell\), and each \(\psi\in\Irr(M)\) lies above a weight orbit of \(T\).
By \textup{Lemma~\ref{exc:six-third-mark}}, Sylow conjugacy in \(C^{F^*}\) gives that the \(G^*\)-classes
on \(T^*\) are the \(N_{G^*}(\mathbf T^*)\)-orbits.
Conversely, each orbit of \(\theta\) corresponds to an \(s\), and Clifford theory gives the
characters \(\psi\) by induction from \(M_\theta\).
Thus, the indexing is \(\Aut(X)_P\times\mathcal H_\ell\)-equivariant.
If \(s=1\), we have \((\chi,\psi)\succeq_c\) by \citeby[Theorem~D]{RSST}.
If \(t\ne3\) divides \(|s|\) and \(C=C^\circ\), then
by \textup{Proposition~\ref{exc:six-third-connected}}, we obtain \((\chi,\psi)\succeq_c\).
If \(C\ne C^\circ\) for such \(s\), the extensions \(X_0(s),Y_0(s)\) give \((\chi,\psi)\succeq_c\).
If \(|s|=3\), \textup{Proposition~\ref{exc:six-third-cubic-cut}} leaves two \({}^3D_4(q)\) classes
and one lifted \(A_2^3\) class.
For \({}^3D_4(q)\) and \(f\) odd, we have \(\succeq_c\) by \textup{Proposition~\ref{exc:six-third-faithful-local}}.
If \(f\) is even, then \(\epsilon=1\) and \(\succeq_c\) follows from
\textup{Proposition~\ref{exc:six-third-faithful-even}}.
The three \(\psi_\nu\) over each triality label \(\eta\) have the corresponding scalar on \(Z(X)\).
For \(A_2^3\), the constant words give \(9\) constituents and the other orbits give \(8\).
Thus, \textup{Propositions~\ref{exc:six-third-arms-local}} and
\textup{\ref{exc:six-third-arms-all}} compare the \(17\) pairs.
By \textup{Lemma~\ref{gen:packet-union}}, we obtain \(\imn(X/Z(X),\ell)\) on \(M\).
For \({}^2E_6(2)\), the exceptional cover is in \citeby[Lemma~4.1(2)]{RSF}, and \(\Phi_3(-2)=3\).
\end{proof}

\subsectionanchor{exc:e6-signed-six}
\hypertarget{work-E6T115}{}

Let \(X=E_{6,\mathrm{sc}}^\epsilon(q)\), with \(q=r^f\), \(u=\epsilon q\), and \(\operatorname{ord}_\ell(u)=6\).
Then, \(\ell\ge7\). Given a Coxeter element \(w\), we put \(v=w^2\).
Then, the Coxeter exponents give \(\Phi_6^2\Phi_3\) as the characteristic polynomial of \(v\).
Write \(U=\ker(v^3+1)\) and \(V=\ker(v^3-1)\) over \(\Q\), of dimensions \(4,2\), respectively.
Since \(V\) is perpendicular to a regular \(w\)-eigenvector, we deduce that \(\Phi\cap V=\varnothing\).
Given a generic cocharacter \(\nu\in V\), the Levi root system is \(R_U=\Phi\cap U\).
Its Weyl group contains \(v^3\), so \(R_U\) has rank \(4\).
As in \textup{Lemma~\ref{exc:six-third-mark}}, \(v^2\) fixes each component of \(R_U\) and gives even rank.
It excludes \(A_4\), and \(v^3|_U=-1\) excludes \(A_2^2\) since \(-1\notin W(A_2)^2\).
Thus, we find \(R_U=D_4\).

Take the torus \(\mathbf T\) with lattice Frobenius \(uv\). With \(T=\mathbf T^F\), we put \(P=O_\ell(T)\) and \(M=N_X(\mathbf T)\).
Then, we find \(|T|=\Phi_6(u)^2\Phi_3(u)\).
The values \(\Phi_6(u)\) and \(\Phi_3(u)\) are odd, with difference \(2u\) and with each prime to \(u\).
Thus, we find \(\gcd(\Phi_6(u),\Phi_3(u))=1\).
On \(X_*(\mathbf T_U)\) and \(X_*(\mathbf T_V)\), the polynomial identities give exponents dividing
\(\Phi_6(u)\) and \(\Phi_3(u)\) on the fixed groups \(T_U,T_V\), respectively.
Consequently, \(T=T_U\times T_V\) since \(|T_U||T_V|=|T|\) and \(|T_U|,|T_V|\) are coprime.
Put \(h=\Phi_6(u)_\ell\). The signed degrees \(6,12\) give that \(|X|_\ell=h^2\), so \(P\in\Syl_\ell(X)\).
If \(\xi=u^{-1}\bmod\ell\), \(P[\ell]=\ker(v-\xi)\) on the reduced cocharacter lattice \(U_\ell\oplus V_\ell\).
The projectors \((1\mp v^3)/2\) give the orthogonal decomposition over \(\mathbb Z_\ell\).
Since \(\ell\nmid\det A_{E_6}=3\), the forms on \(U_\ell,V_\ell\) are nondegenerate.
Thus, we find \(P[\ell]^\perp=P[\ell]\) in \(U_\ell\).
Given \(\alpha\in\Phi\), we have that its projection \(\alpha_U=(\alpha-v^3\alpha)/2\) has squared norm
\((2-(\alpha,v^3\alpha))/2\), with numerator in \(\{1,2,3,4\}\).
Consequently, \(\alpha|_{P[\ell]}\ne1\) as a torus character, and \(C_{\mathbf G}(P)^\circ=\mathbf T\).

By \citeby[Theorem~4.2]{ExcSpringer}, \(B=C_W(v)\) has order \(6\cdot12=72\). Let \(\mathbf S\le\mathbf T\) be the Sylow \(e\)-torus, where \(e=\operatorname{ord}_\ell(q)\). Since the eigenspace for \(\mathbf S\) is regular, \(C_{\mathbf G}(\mathbf S)=\mathbf T\) and \(B\) is the relative Weyl group at \(\mathbf S\). As \(P\le\mathbf S^F\), \citeby[Lemma~2.20(1)]{EnguehardMichel} gives the faithful action of \(B\) on \(P[\ell]\).
Thus, \(C_X(P)=T\), \(M=N_X(P)\), and \(M/T=B\) by Lang's theorem.
Dually, \(C_{G^*}(P^*)=T^*\).
By \citeby[Proposition~11.5.6]{ExcDM}, we have that each eligible \(s\) has \(|C_{G^*}(s)|_\ell=|G^*|_\ell\).
Consequently, \(s\) has a representative in \(T^*\) by Sylow conjugacy.

\hypertarget{work-E6T116}{}
\begin{proposition}[Cubic classes and degrees]\label{exc:e6-six-cut}
For \(|s|=3\) and \(u\equiv1\bmod3\), only the two faithful triality \(D_4\) series meet \(\Irr_{\ell'}(X)\).
For \(|s|=3\) and \(u\equiv-1\bmod3\), only the class with factors \(A_2(q^2)\) and \(A_2^{-\epsilon}(q)\) meets \(\Irr_{\ell'}(X)\).
If \(C\ne C^\circ\) and a prime \(a\ne3\) divides \(|s|\), then
\(C^\circ=\mathbf T^*.\)
In the latter case, the distinguished \(\chi_0(s),\psi_0(s)\) and their diagonal translates satisfy \(\succeq_c\).
\end{proposition}
\begin{proof}
A prime \(a\ne3\) dividing \(\Phi_6(u)\Phi_3(u)\) is at least \(7\).
Thus, for \(t\in\langle s\rangle\) of order \(a\), its lift \(\tilde t\) of order \(a\) differs in order from \(\tilde t z\) for \(1\ne z\in Z_3\).
By \citeby[proof of Proposition~10.9]{FeitMS}, the component map at \(t\) is injective, so \(C_{\mathbf G^*}(t)\) is connected.
Since \(a\nmid|W|\), the average \(\nu\) of \textup{Lemma~\ref{exc:six-third-mark}} gives the Levi \(\mathbf K_t^*=C_{\mathbf G^*}(t)\).
Both \(\Phi(\mathbf K_t^*)\) and \(\Phi(C^\circ)\) are stable under \(v^2=w^4\).
Since \(v^2\) has fixed space \(0\), \textup{Lemmas~\ref{exc:six-third-mark}} and \textup{\ref{exc:six-third-parabolic}}
give the Levi types \(\varnothing,A_2,A_2^2,D_4\).
If \(C\ne C^\circ\), the inclusion \(C\le\mathbf K_t^*\) excludes the quasi-isolated vertices
with \(R=A_2^3,D_4,A_1^4\) in \citeby[proofs of Propositions~10.9 and~10.10]{FeitMS}.
On an open edge, \(R=A_1\) or \(A_1^3\), giving a \(v^2\)-fixed vector as in \textup{Proposition~\ref{exc:six-third-cubic-cut}}.
Consequently, \(s\) lies in the interior and \(C^\circ=\mathbf T^*\).

If \(|s|\) is a nontrivial \(3\)-power, then \(|s|=3\) by the torus exponents.
Since \(v^2\) is elliptic and fixes \(s\), the alcove argument of \textup{Proposition~\ref{exc:six-third-cubic-cut}}
gives \(R=A_2^3,D_4\) with component \(C_3\).
With lifted \(s\), apply \citeby[(10.29)--(10.30)]{FeitMS}. With nonlifted \(s\), apply \citeby[(10.24)]{FeitMS}.
If \(u\equiv1\bmod3\), we have that the lifted \(A_2^\epsilon(q)^3\) has \(\ell'\)-order, and \(A_2^\epsilon(q^3)\)
has \(\ell\)-part \(h\) since \(u^3\equiv-1\bmod\ell\).
The lifted \(D_4(q)\) contributes \(h\) at degree \(6\), with central torus of order \((u-1)^2\).
By \citeby[Proposition~10.9, Step~1]{FeitMS}, \(C^\circ(s)^{F^*}={}^3D_4(q)\times T_2^{F^*}\) for each nonlifted \(D_4\) class, with \(|T_2^{F^*}|=\Phi_3(u)\).
Thus, the torus has \(\ell'\)-order, while \(q^6-1\) and \((q^{12}-1)/(q^4-1)\) each give \(h\).
Thus, only the nonlifted \(D_4\) classes give \(|C^{F^*}|_\ell=h^2\).
By \citeby[Proposition~10.9, Step~1]{FeitMS}, their central characters on \(Z(X)\) are faithful.

If \(u\equiv-1\bmod3\), then \(F^*\) inverts \(C_3\), so \(H^1(F^*,C_3)=1\).
In \(A_2(q^2)\) and \(A_2^{-\epsilon}(q)\), the signed sizes \(q^2,-u\) have order \(3\) modulo \(\ell\)
and each degree \(3\) gives \(h\).
All three unipotent labels of each \(A_2\) have \(\ell'\)-degree.
By contrast, \({}^2D_4(q)\) with torus of order \(q^2-1\) contributes \(h\) from \(q^6-1\),
since \(q^4\pm1\) and \(q^2-1\) are prime to \(\ell\).
Since \(|C/C^\circ|\) and the isogeny kernels have \(\ell'\)-order, only \(A_2^3\) gives \(|C^{F^*}|_\ell=h^2\).
Conversely, when \(|C^{F^*}|_\ell=h^2\), \(\tau=1\) gives \(\chi\in\Irr_{\ell'}(X)\) by the Jordan formula.

For \(a\ne3\) dividing \(|s|\) with \(C\ne C^\circ\), the component injection is \(F^*\)-equivariant by
\citeby[proof of Proposition~10.9]{FeitMS}.
Hence, \(|(C/C^\circ)^{F^*}|=d=(3,u-1)\).
Thus, the argument of \textup{Proposition~\ref{exc:six-third-mixed-global}} gives \(d\) constituents of multiplicity \(1\) in \(\rho|_X\)
for the regular parent \(\rho\) of \(\tilde s\).
On the pinned group \(X\rtimes E\) take the rational Gelfand--Graev extension \(\widehat\Gamma\)
constructed there, with the pinned radical \(\mathbf U_0\).
Since \(\rho|_X\) meets \(\widehat\Gamma|_X\) with multiplicity \(1\) by \citeby[Theorem~12.4.12]{ExcDM},
its selected constituent \(\chi_0(s)\) has the extension \(X_0(s)\) fixed by the joint stabilizer.

If \(A=X\rtimes E\), we choose the lift group \(V_2^{F_x}\langle J,\Phi\rangle\) from the construction in
\textup{Theorem~\ref{exc:six-third-all}} with \(F_x=\operatorname{Int}(n_v)J^bF_q\) and \(\epsilon=(-1)^b\).
Then, its intersection with \(T\) is a \(2\)-group and \(\theta\) has odd order.
Thus, extend \(\theta\) by \(1\) on the lifts in its inertia \(I\), and induce over \(X\rtimes E_s\)
as in that theorem to obtain \(Y_0(s)\) over the trivial relative label \(\psi_0(s)\).
The chosen lifts transport \(Y_0(s)\) under every element of the joint stabilizer of \(s\).
If \(d=3\), \(\Delta=\langle\delta\rangle\) acts regularly on \(\{\chi_0(s)^{\delta^j}\}\) and \(\{\psi_0(s)^{\delta^j}\}\)
by the pairing with \(Z_3\) in \textup{Proposition~\ref{exc:six-third-faithful-local}}.
Thus, pair \(\chi_0(s)^{\delta^j}\) with \(\psi_0(s)^{\delta^j}\) for \(j=0,1,2\).
If \(d=1\), \(M_\theta/T=\Delta=1\).
In both cases \(X_0(s),Y_0(s)\) have \(\mu_{e,\sigma}=\mu'_{e,\sigma}=1\)
and scalar \(\theta(z)\) at \(z\in Z(X)\).
Consequently, \((\chi,\psi)\succeq_c\) for \(C\ne C^\circ\) and \(a\ne3\) dividing \(|s|\).
\end{proof}

\hypertarget{work-E6T117}{}
\begin{proposition}[Connected series]\label{exc:e6-six-connected}
Suppose that \(s\ne1\) and \(C=C_{\mathbf G^*}(s)\) is connected.
The stable \(A_2\) factor has signed size \(-u\), the exchanged pair \(A_2^2\) gives \(\operatorname{PGL}_3(q^2)\),
and \(D_4\) gives \({}^3D_4(q)\).
Then, the matched pairs \((\chi,\psi)\) satisfy \(\succeq_c\) on \(M\).
\end{proposition}
\begin{proof}
On a \(v\)-stable \(A_2\) plane \(L\), the operator \(v^2|_L\) is a Coxeter rotation.
Thus, \(v^3|_L=\pm1\) since its two eigenspaces are \(v^2\)-stable.
Because \(\Phi\cap V=\varnothing\), \(v^3|_L=-1\).
Consequently, \(v|_L=-c\) with \(c\) of order \(3\).
If both \(A_2\) factors were stable, \(A_2^2\) would have full rank in \(D_4\) on \(U\),
with squared lattice index \(9/4\).
Thus, \(v(A_2^{(1)})=A_2^{(2)}\).
The action on \(A_2^{(1)}\) is the Coxeter rotation \(v^2|_{A_2^{(1)}}\) with field size \(q^2\).
Consequently, the adjoint fixed group is \(\operatorname{PGL}_3(q^2)\), with relative group \(C_3\).

Let \(L_0=\Q R\) for a subsystem \(R=D_4\).
As in \textup{Lemma~\ref{exc:six-third-mark}}, \(v^2|_{L_0}\) has diagram image of order \(3\).
Put \(b=-v^3|_{L_0}\in W(R)\) since \(-1\in W(D_4)\).
For generic \(x\in L_0^b\), the stabilizer \(W(R)_x\) is generated by reflections in \(R\cap(L_0^b)^\perp\).
Since \(b\in W(R)_x\), those roots span the moved space \(L_0\cap V\) of \(b\).
Since \(\Phi\cap V=\varnothing\), \(b=1\) and \(L_0=U\).
Thus, \(a=-v|_U\) has order \(3\) with triality image, and \(F^*|_U=(-u)a\).

Given any adjoint factor \(H=\mathbf H^{F_H}\), the image \(P_H\) of \(P\) has \(\alpha|_{P_H[\ell]}\ne1\) for every root \(\alpha\).
Thus, \(C_{\mathbf H}(\mathbf S_{d_H})=\mathbf T_H\) for \(d_H=\operatorname{ord}_\ell(q_H)\), where \(q_H\) is the field size of \(H\).
For \(H=A_{2,\mathrm{ad}}^{-\epsilon}(q)\) or \(H=\operatorname{PGL}_3(q^2)\),
by \citeby[Proposition~8.5 and \S8.1]{RSST}, we obtain the \(\mathcal H_\ell\)-fixed extensions
\(\widehat\tau,\widehat\eta\) for \((\mathbf T_H,1)\) with relative \(C_3\).
If \(H={}^3D_4(q)\), we put \(B_0=C_{W(D_4)}(a)\cong\operatorname{SL}_2(3)\) by \citeby[Table~1.1]{SpinDM}.
\(\eta\in\Irr(B_0)\) has values in \(\Q(\zeta_3)\) by \citeby[\(\operatorname{SL}_2(3)\)]{CT}.
As in \textup{Proposition~\ref{exc:six-third-connected}}, \(a-1\) is invertible on the spin centre \(C_2^2\),
and \(C_{\operatorname{Aut}(R)}(a)=B_0\times\langle a\rangle\).
By \citeby[Lemma~8.6 and proof of Theorem~D]{RSST}, we obtain \(\mathcal H_\ell\)-fixed extensions
\(\widehat\tau,\widehat\eta\) on \(\Aut(H)_\tau,N_{\Aut(H)}(\mathbf T_H)_\eta\).

Take \(\mathbf K^*=C\) and \(\lambda\in\Irr(K)\) dual to \(s\), with \(\theta=\lambda|_T\).
If \(g\) is a pure graph return with \(g(s)=s\), \(|s|\) is odd and the cocharacter \(y+gy\) of
\textup{Lemma~\ref{exc:six-third-parabolic}} gives \(\mathbf P\) fixed by \(g\) with Levi \(\mathbf K\).
Write \(B_0'\) for the stabilizer at field position \(0\).
By \textup{Proposition~\ref{exc:six-third-connected}}, \(B_0'\cap\widetilde X\le\widetilde K\) since \(C=\mathbf K^*\).
Thus, \(B_0'\) fixes \(\mathbf P\), with any choice of \(\mathbf P\) when \(g\) is absent.
The twists by \(\lambda,\lambda|_{M_\theta}\) have the factor \(c_\lambda\) by \textup{Lemma~\ref{exc:central-section-twist}}.
Since \(\mathbf K^*(s)=C_{\mathbf G^*}(s)\), \textup{Lemma~\ref{exc:diagram-field-levi}}
gives the comparison for \(R_{\mathbf K}^X\) on the stabilizer of \(\chi\).
\(M_\theta=N_K(\mathbf T)\) and \(\psi=\operatorname{Ind}_{M_\theta}^M((\lambda|_{M_\theta})\eta)\).
If \(R=\varnothing\), we set \(\tau=\eta=1\).
Consequently, \((\chi,\psi)\succeq_c\).
\end{proof}

\hypertarget{work-E6T118}{}
\begin{proposition}[Faithful cubic series]\label{exc:e6-six-faithful}
Suppose that \(u\equiv1\bmod3\). Given any faithful cubic \(s\), we have that the matched pairs
\((\chi,\psi)\) over a triality label \(\tau\) satisfy \(\succeq_c\).
\end{proposition}
\begin{proof}
The element \(v^2\) fixes \(s\) and has triality image on \(D_4\).
Thus, \(M_\theta/T=B_0\times\langle v^2\rangle\) for \(B_0\) in \textup{Proposition~\ref{exc:e6-six-connected}}.
Put \(z=v^3\), the longest element on \(D_4\), acting trivially on \(V\).
Then, \(v=z(v^2)^2\), with scalar \(\eta(z)\nu(v^2)^2/\eta(1)\) on \(\eta\boxtimes\nu\).
Extend \(\theta\) by \(1\) on \(V_2\cap M_\theta\) as in \textup{Proposition~\ref{exc:e6-six-cut}}.
\(B_0\) lies in the kernel of \(\mu\), the pairing with \(Z_3\) in \textup{Proposition~\ref{exc:six-third-faithful-local}}.
Thus, \(\Delta\) acts regularly on \(\Irr(\langle v^2\rangle)\).

Let \(e\) generate \(E_{\theta|_{Z(X)}}\) as in \citeby[Proposition~10.9, Step~3]{FeitMS}.
Then, \(|e|=f\), and its marked lift \(b\) centralizes \(M_\theta/T\).
By the Frobenius relation of \textup{Theorem~\ref{exc:six-third-all}}, \(b^f=v^{-1}\) for \(\epsilon=1\)
and \(b^f=v^{-2}\) for \(\epsilon=-1\), modulo \(T\).
In split type the scalar at \(v^{-1}\) has order dividing \(6\).
Since \(\operatorname{ord}_\ell(r^f)=6\), \(2f_2,3f_3\mid\ell-1\).
Thus, the scalar for \(b\) may be chosen in \(\mu_{(2f_2)(3f_3)}\).
In twisted type \(\eta(z)^2=\eta(1)^2\), so the scalar on \(v^{-2}\) lies in \(\mu_3\),
and the scalar for \(b\) lies in \(\mu_{3f_3}\).
These scalars and \(\eta,\nu\) are fixed by \(\mathcal H_\ell\).
Consequently, induction gives \(\widehat\psi\) over \(\langle e\rangle\) as in \textup{Proposition~\ref{exc:six-third-faithful-local}}.

By \citeby[Proposition~10.9, Steps~2--3]{FeitMS}, each \(\chi\) in the global triple has field \(\Q(\zeta_3)\), and its unique member \(\chi_0\) fixed by \(\gamma\sigma_{-1}\) has outer stabilizer \(\langle e\rangle\). At odd \(f\), \citeby[Proposition~10.9, Step~4]{FeitMS} extends \(\chi_0\) over \(\langle e\rangle\) with values in \(\Q(\zeta_3)\).
At even \(f\), one has \(\epsilon=1\). By Proposition~\ref{exc:six-third-faithful-even}, the descent takes \(\widehat\tau\) from Proposition~\ref{exc:e6-six-connected}. Indeed, \(C^\circ=\mathbf K^*\) and \(r\nmid |C/C^\circ|=3\) give dual radical intersections \(1\). By \citeby[Proposition~10.9, Step~2]{FeitMS}, the parent \(\widetilde\chi\) has multiplicity \(1\) at \(\chi_0\). Lemma~\ref{red:cyclic-coprime-extension} gives the extension on \(\langle e\rangle_2\). By \citeby[proof of Proposition~10.9, Step~5]{FeitMS}, the extension on \(\langle e\rangle_{2'}\) has values in \(\Q(\zeta_3)\). Thus, the two determine \(\widehat\chi_0\) over \(\langle e\rangle\).
Match \(\chi_0\) with one \(\psi_0\) over \(\tau\).
Then, \(\mu_{e,\sigma}=\mu'_{e,\sigma}=1\) and both scalars on \(Z(X)\) are \(\theta|_{Z(X)}\).
Consequently, \((\chi_0,\psi_0)\succeq_c\), and diagonal and graph transport give \(\succeq_c\) throughout.
\end{proof}

\hypertarget{work-E6T119}{}
\begin{proposition}[The nine cubic pairs]\label{exc:e6-six-nine}
Suppose that
\(u\equiv-1\bmod3.\)
Then, \(\mathcal E(X,s)\) has nine characters of \(\ell'\)-degree for the surviving cubic \(s\).
For the factorwise pairing of \(\tau=(\tau_1,\tau_2)\) and \(\eta=(\eta_1,\eta_2)\), we have that each \((\chi,\psi)\) satisfies \(\succeq_c\).
\end{proposition}
\begin{proof}
Since \((3,u-1)=1\), \(X=D\).
In the simply connected dual take \(s_0=\omega_4^\vee(\zeta_3)\) from \citeby[(10.23)]{FeitMS}.
On the three affine \(A_2\) arms, take rotations \(c_i\) oriented as in \textup{Proposition~\ref{exc:six-third-arms-local}},
and set \(c=\prod_i c_i\) and \(v'=w_0c\).
Then, \(v'\) satisfies \(v'\,\gamma=\gamma\,v'\) and \((v')^3=w_0=-\gamma\).
Let \(L_\gamma\) be the \(\gamma\)-fixed four-space, with \(L_\gamma\otimes\mathbb C=V_\zeta\oplus V_{\bar\zeta}\) for the primitive sixth eigenvalue \(\zeta\).
If \(\alpha|_{V_\zeta}=0\), \(\alpha|_{V_{\bar\zeta}}=0\), contradicting \(\alpha(\rho^\vee)\ne0\) for the strictly dominant \(\rho^\vee\in L_\gamma\).
Thus, \(v'\) is conjugate to \(v\) by \citeby[Theorem~4.2]{ExcSpringer}.
Since \(w_0(s_0)=s_0^{-1}\), the torus with Frobenius \(uv'\) contains \(s_0\).
The fixed arm has signed size \(-u\), and \(v'^2|_{A_2^{(i)}}=c_i^2\) for \(i=2,3\) with field size \(q^2\).

The rational component group is \(1\), so \(M_\theta/T=Q=C_3\times C_3\).
With arm \(1\) fixed by \(\gamma\), \(Q=\langle c_1,c_2c_3\rangle\).
The elements \(w_0,J,\Phi\) centralize \(Q\) in the marked quotient, where \(J=\operatorname{Int}(n_{w_0})\gamma\).
\(\Phi^f=(v')^{-1}J^t\) with \(t=(1-\epsilon)/2\) by \textup{Proposition~\ref{exc:six-third-arms-local}}.
Extend \(\eta\in\Irr(Q)\) by \(1\) on \(w_0,J\) and by \(\alpha\) on \(\Phi\), with \(\alpha^f=\eta(c)^{-1}\).
Since \(3f_3\mid\ell-1\), choose \(\alpha\in\mu_{3f_3}\) fixed by \(\mathcal H_\ell\).
Restrict to \(I=(N_{X\rtimes E}(P))_\theta\) and multiply by \(\widehat\theta\) from \textup{Proposition~\ref{exc:e6-six-cut}}.
Since \(w_0\) inverts \(\theta\) and centralizes \(Q\), \(I\) maps onto \(E\).
Thus, induction gives an \(\mathcal H_\ell\)-fixed extension of \(\psi\) for each \(\eta\).

By \citeby[Proposition~10.9, Steps~4--5]{FeitMS}, the nine global characters \(\chi\) are rational, \(E\)-invariant and extend to \(D\rtimes E\).
In split type, \(q\equiv-1\bmod3\) gives odd \(f\), so \(P_2=\langle\gamma\rangle\) is the Sylow two-subgroup of \(E\).
Take \(F'=\operatorname{Int}(n_{v'})F_q\), with \(n_{v'}\) in the pinned \(F_4\) and fixed by \(\gamma,F_r\).
Indeed, the simple generators of \(W(E_6)^\gamma\) lift to products \(\prod_{i\in O}n_i\) over graph orbits \(O\).
Thus, \(\mathbf T,\mathbf B_0\) are \(\gamma\)-stable, with the Lang correction \(h_\gamma\) as in \textup{Proposition~\ref{exc:six-third-arms-all}}.

If \(\epsilon=-1\), we put \(k=f_2,\ m=f/k,\ q_0=r^m\). Choose \(d\) with \(dk\equiv1\bmod3\)
and \(b\in\{0,1\}\) with \((-1)^bq_0\equiv1\bmod3\).
In the pinned \(F_4\) group put \(n=n_{c^d}n_{w_0}^{\,b}\), \(F_0=\operatorname{Int}(n)F_{q_0}\), and \(F'=\gamma F_0^k\).
Since \(q\equiv1\bmod3\), \(bk\) is even.
Thus, \(F'\) acts on the lattice by \(q\gamma c=uv'\), and \(F_0\) fixes \(s_0\).
Since \(n\) is fixed by \(\gamma,F_{q_0}\), \(F'=\operatorname{Int}(n^k)\gamma F_q\).
Choose \(g\) with \(g^{-1}(\gamma F_q)(g)=n^k\).
Then, transport of \(F_0\) to \(D\) is \(\operatorname{Int}(h_0)\phi^m\), where \(h_0=g n F_{q_0}(g)^{-1}\).
We have \(h_0(\gamma F_q)=(\gamma F_q)h_0\), so \(h_0\in D\) since \(Z(\mathbf D)=1\).
On \(\mathbf D^{F'}\), \(F_0^k=\gamma\), and \(\phi^m\) has order \(2k\) in \(E=C_{2f}\).
Consequently, the cyclic action gives \(D\rtimes P_2\) with \(P_2=\langle\phi^m\rangle\).

In \textup{Lemma~\ref{red:torus-field-extension}} with \(\epsilon=1\), we set \(n=1\), wrap map \(1\), and \(A=\langle\gamma\rangle\).
If \(\epsilon=-1\), set \(n=k\), wrap map \(\gamma\), and \(A=1\).
The lifted weight \(\lambda\) is fixed by \(\gamma\) and by the chosen \(F_0\), and \(\Q(\lambda)=\Q(\zeta_3)\).
As in \textup{Proposition~\ref{exc:six-third-arms-all}}, each \(A_2\) factor has \(|\kappa_i(c_i)|=1\)
for every \(\kappa_i\in\Irr(\mathfrak S_3)\), also with \(c_i^2\).
Thus, \(R_{\mathbf T}^{\mathbf D}(\lambda)\) has coefficient \(\pm1\) at each \(\chi\).
By \textup{Lemma~\ref{red:torus-field-extension}}, we obtain an \(\mathcal H_\ell\)-fixed extension on \(D\rtimes P_2\).
On the odd Hall subgroup \(O\le E\), choose the rational extension from \citeby[Proposition~10.9, Step~5]{FeitMS}.
Since \(E=P_2\times O\), \citeby[Lemma~7.1]{RSST} gives the unique \(\widehat\chi\) with those restrictions and their \(\mathcal H_\ell\)-invariance.
The two Coxeter correspondences give \((\tau_1,\tau_2)\leftrightarrow(\eta_1,\eta_2)\), fixed by \(E\) and \(\mathcal H_\ell\).
Since \(C_{D\rtimes E}(D)=1\), the invariant extension pair gives \((\chi,\psi)\succeq_c\).
\end{proof}

\hypertarget{work-E6T120}{}
\begin{theorem}[Signed order six in type \(E_6\)]
\label{exc:six-sixth-all}
Let \(S=E_6^\epsilon(q)\) be simple and
\(\operatorname{ord}_\ell(\epsilon q)=6.\)
Then, \(\imn(S,\ell)\) holds. Given \(S\ne{}^2E_6(2)\), the local group is \(M=N_X(P)\),
with the pairs for \(\mathcal E(X,s)\) over the orbit of \(\theta\in\Irr(T)\).
\end{theorem}
\begin{proof}
If \(S={}^2E_6(2)\), by \citeby[Lemma~4.1(2)]{RSF}, we obtain \(\imn(S,\ell)\).
Otherwise, take \(|T|=\Phi_6(u)^2\Phi_3(u)\) and \(M/T=C_W(v)\) of order \(72\), prime to \(\ell\).
Thus, pair the orbits of \(s\in T^*\) and \(\theta\in\Irr(T)\) as in \textup{Theorem~\ref{exc:six-third-all}}.
If \(s=1\), the comparison is \citebyparen[Theorem~D]{RSST}.
Given \(s\ne1\) with \(C=C^\circ\), \textup{Proposition~\ref{exc:e6-six-connected}} gives \((\chi,\psi)\succeq_c\).
If \(C\ne C^\circ\) and a prime \(a\ne3\) divides \(|s|\), \textup{Proposition~\ref{exc:e6-six-cut}} gives the comparison
on \(d=(3,u-1)\) pairs.
If \(|s|=3\), the two \({}^3D_4(q)\) series occur when \(u\equiv1\bmod3\) and the \(A_2^3\) series when \(u\equiv-1\bmod3\).
By \textup{Proposition~\ref{exc:e6-six-faithful}}, we obtain \(\succeq_c\) for \(D_4\), and \textup{Proposition~\ref{exc:e6-six-nine}} for \(A_2^3\).
By \textup{Lemma~\ref{gen:packet-union}}, we obtain \(\imn(S,\ell)\) on \(M\).
\end{proof}

\begin{corollary}[Cyclic Sylow subgroups]
\label{exc:six-four-cyclic-orders}
Let \(S=E_6^\epsilon(q)\) be simple and \(\ell\) odd, with
\(\operatorname{ord}_\ell(\epsilon q)\in\{5,8,9,12\}.\)
Then, \(\imn(S,\ell)\) holds on the universal cover \(\widehat S\), with
\(M=N_{\widehat S}(P_{\widehat S}).\)
\end{corollary}
\begin{proof}
Put \(X=E_{6,\mathrm{sc}}^\epsilon(q)\) and \(d=\operatorname{ord}_\ell(\epsilon q)\). Exactly one of \(2,5,6,8,9,12\) is divisible by \(d\). Since \(d\mid\ell-1\), \(\ell\nmid|W(E_6)|=2^7 3^4 5\). Thus, Lemma~\ref{red:toral-cyclic-centralizer} gives cyclic \(P\in\Syl_\ell(X)\) and \(\N_X(P[\ell])=\N_X(P)\).
Let \(\pi:\widehat S\to X\) be the covering map. By \citeby[Table~24.3]{MalleTesterman}, \(\ker\pi\) is a central \(2\)-group. Thus, \(\pi|_{\widehat P}:\widehat P\to P\) is an isomorphism for \(\widehat P\in\Syl_\ell(\widehat S)\) above \(P\). The preimages of \(P\) and \(P[\ell]\) are abelian, since their quotient by \(\ker\pi\) is cyclic. Thus, their Sylow \(\ell\)-subgroups \(\widehat P\) and \(\widehat P[\ell]\) are characteristic. Hence, \(\N_{\widehat S}(\widehat P[\ell])=\pi^{-1}(\N_X(P[\ell]))=\N_{\widehat S}(\widehat P)\). Proposition~\ref{exc:e7-cyclic} gives \(\imn(S,\ell)\) on \(\widehat S\) with this normalizer.
\end{proof}

\begin{corollary}[All primes in type \(E_6\)]
\label{exc:e6-six-assembly}
Let \(S=E_6^\epsilon(q)\) be simple. Then, \(\imn(S,\ell)\) holds for every prime \(\ell\mid |S|\).
\end{corollary}
\begin{proof}
If \(S={}^2E_6(2)\), apply \citeby[Lemma~4.1(2)]{RSF}, including the exceptional multiplier.
At \(\ell=r\), \citeby[Theorem~1.3]{RuDef} gives \(\imn(S,\ell)\).
If \(\ell=2\) and \(q\) is odd, apply \citeby[Theorem~A(3)]{RSFtwo}.
Otherwise, let \(X\) denote the simply connected cover. Put \(u=\epsilon q\). The factors \(u^m-1\) for \(m\in\{2,5,6,8,9,12\}\) in \(|X|\), up to signs, give \(d=\operatorname{ord}_\ell(u)\in\{1,2,3,4,5,6,8,9,12\}\).
If \(\ell\mid q-1\), \(\epsilon=1\) is covered by \textup{Theorem~\ref{exc:split-pinned-triple}},
and \(\epsilon=-1\) by \textup{Theorem~\ref{exc:six-positive-all}} including its local group \(M\).
If \(\ell\mid q+1\), \(\epsilon=1\) is covered by \textup{Theorem~\ref{exc:six-split-negative-all}},
and \(\epsilon=-1\) by \textup{Theorem~\ref{exc:six-negative-twisted-all}}, with \textup{Theorem~\ref{exc:six-negative-three}} for \(\ell=3\).
Thus, \(d=1,2\) give \(\imn(S,\ell)\).
Orders \(3,4,6\) are covered by \textup{Theorems~\ref{exc:six-third-all}}, \textup{\ref{exc:six-four-all}}
and \textup{\ref{exc:six-sixth-all}} for \(d=3,4,6\), respectively.
Given \(d\in\{5,8,9,12\}\), we apply \textup{Corollary~\ref{exc:six-four-cyclic-orders}}.
Consequently, \(\imn(S,\ell)\) holds for every \(\ell\mid |S|\).
\end{proof}

\subsection{Scalar tori in \texorpdfstring{\(E_7\)}{E7}}\label{exc:e7-even-toral}
Let \(G=E_7(q)\), \(q=2^f\), and \(d=\operatorname{ord}_\ell(q)\) for an odd prime \(\ell\mid |G|\).
By \citeby[\S11.1]{FeitMS}, \(G_{\mathrm{sc}}=G_{\mathrm{ad}}=G\) on rational points, and \(G\) is its own universal cover.
Thus, \(\Aut(G)=G\rtimes E\) with \(E=\langle F_2|_G\rangle\).
\(C_{\mathbf G^*}(s)\) is connected for every semisimple \(s\).
Put \(z=-1\in W(E_7)\). Given a mark \(v\in W(E_7)\), the lifts \(n_w\) form a Weyl subgroup since \(n_\alpha^2=1\).
Thus, for \(F'=\operatorname{Int}(n_v)F_q\), the marked field lift \(\Phi\) centralizes the rational lifts \(n_w\) and has \(\Phi^f=n_v^{-1}\) on \(G=\mathbf G^{F'}\).

Take a dual Levi \(\mathbf K^*\) containing \(C_{\mathbf G^*}(s)\) and put \(K=\mathbf K^F\).
By \citeby[Theorem~3.3.22]{GeckMalle}, \(\chi=\pm R_{\mathbf K}^G(\beta)\) is irreducible for \(\beta\in\mathcal E(K,s)\).
If \(s\in Z(\mathbf K^*)\), we write \(\beta=\lambda_s\tau\) with \(\lambda_s\) dual to \(s\) and \(\tau\) inflated from \(\mathbf K_{\mathrm{ad}}^F\).
Let \(D_0\) be the marked supplement fixing \(s,\tau\).
The group \(K\cap D_0\) consists of rational Weyl lifts in \([\mathbf K,\mathbf K]^F\),
since the reflections of \(\mathbf K\) have multiplicative lifts \(n_\alpha\) in \([\mathbf K,\mathbf K]\).
Thus, we find \(\widehat\lambda_s(kx)=\lambda_s(k)\) for \(k\in K,x\in D_0\) extends \(\lambda_s\) to \(KD_0\).
Given \((e,\sigma)\) corrected to fix \(s,\tau\), \(\widehat\lambda_s^{e\sigma}|_{D_0}=1\).

On the Levi \(\mathbf K^*(s)\), \textup{Proposition~\ref{exc:split-field-levi}}
and \textup{Corollary~\ref{exc:canonical-field-inertia}} give \(E_\chi\) acting on \(\mathbf G^f\).
Then, \(x\phi^j\) acts by \(\operatorname{Int}(\widehat x)\tau^j\) with cyclic shift \(\tau\).
At position \(0\) the stabilizer acts by \(K\). Hence, it fixes any parabolic \(\mathbf P\) with Levi \(\mathbf K\).
Consequently, the translates of \(R_u(\mathbf P)\) give an invariant product radical \(U\).
Suppose \((e,\sigma)\) in the joint stabilizer takes \(U\) to \(V\). Then \textup{Lemma~\ref{exc:e7-radical}} compares the bimodules for \(U,V\).
Thus, we find \(\mu_{e,\sigma}^\beta=\mu_{e,\sigma}^\chi\) on the common quotient \(A/G\).
For local induction from inertia \(K\), Clifford theory gives \(\mu_{e,\sigma}^\psi=\mu_{e,\sigma}^\beta\).

For regular semisimple \(s\), \cite[\S\S12.3--12.4]{ExcDM} gives \(\mathcal E(G,s)=\{\chi\}\) and \(\langle\Gamma_G,\chi\rangle_G=1\). On the pinned radical \(U_0\), the \(E\)-fixed character \(\lambda_0(u)=(-1)^{\operatorname{Tr}_{\F_q/\F_2}(\sum_\alpha u_\alpha)}\) is rational. Extend it by \(1\) on \(E\), and put \(\widehat\Gamma=\operatorname{Ind}_{U_0\rtimes E}^{G\rtimes E}\widehat\lambda_0\). Its multiplicity-one \(\chi\)-space gives \(\widehat\chi\) on \(G\rtimes E_\chi\), fixed by the joint stabilizer, as in \cite[regular-character extensions]{Joh}.
For real uniform \(\chi\) and odd \(|E_\chi|\), take the unique real \(\widehat\chi\) by \citeby[Lemma~3.1]{FeitMS}.
If \(|E_\chi|\) is even, let \(j\in E_\chi\) have order \(2\).
Then, \(\chi^j=\chi\), and \(\langle\operatorname{Ind}_{G^j}^G1,\chi\rangle=1\) by \citeby[Theorem~3.1.3(ii)]{ExcKaw}.
Apply \citeby[proof of Lemma~3.12]{FeitMS} to \(1_{G^j\rtimes E_\chi}\).
The unique constituent over \(\chi\) gives \(\widehat\chi\), fixed by each \((e,\sigma)\) in the joint stabilizer.
If \(C_{\mathbf G^*}(s)\) has factors of type \(A\), the Jordan formula gives that \(\chi\) is uniform.
\(z(s)=s^{-1}\), and opposition on each \(A\)-factor fixes its partition \(\tau_i\), so \(\chi\) is real.

\begin{proposition}[Orders three and six]\label{exc:e7-even-regular-orders}
Given \(d\in\{3,6,7,9,14,18\}\), the matched pairs in \(\Irr_{\ell'}(G)\) and \(\Irr_{\ell'}(N_G(P))\) satisfy \(\succeq_c\).
If \(d\in\{3,6\}\), the induced pairs \((\chi,\psi)\) come from the indicated \(\mathbf K\).
\end{proposition}
\begin{proof}
\hypertarget{work-E7T7}{}
\hypertarget{work-E7T8}{}
\hypertarget{work-E7T9}{}
When \(d=3\) or \(d=6\), put \(\delta=1,-1\), respectively, and \(u=\delta q\).
Then, \(\operatorname{ord}_\ell(u)=3\) and \(\ell=7\) or \(\ell\ge13\).
In \(W(A_2A_5)\), choose \(b\) of type \((3)\) on \(A_2\) and \((3,3)\) on \(A_5\), and mark \(v=\delta b\).
The fixed line of \(b\) is spanned by \(y=(1,1,1,-1,-1,-1)\) on \(A_5\), with \((y,y)=6\).
Thus, the primitive eigenspace \(L\) of \(b\) over \(\mathbb F_\ell\) has \(L^\perp=L\) in \(y^\perp\).
Given \(\alpha\in\Phi(E_7)\), its projection to \(y^\perp\) has norm \((12-(\alpha,y)^2)/6\), with \(|(\alpha,y)|\le3\).
This norm is nonzero modulo \(\ell\): at \(\ell=7\), \(12\) is a nonsquare, and at \(\ell\ge13\) the numerator is between \(3\) and \(12\).
Consequently, \(L\) is regular and \(C_{\mathbf G}(P)^\circ=\mathbf T\) for \(P=O_\ell(T)\), \(T=\mathbf T^F\).
By \citeby[Theorem~4.2]{ExcSpringer}, we have \(|C_W(v)|=6\cdot12\cdot18\) and acts faithfully on \(L_{\mathbb C}=\ker(b-\zeta_3)\).
\(|T|=\Phi_3(u)^3(q-\delta)\), and degrees \(6,12,18\) give \(|T|_\ell=|G|_\ell\).
Thus, \(P\in\Syl_\ell(G)\), \(C_G(P)=T\) by the prime-to-\(\ell\) faithful reduction, and \(M=N_G(P)=N_G(\mathbf T)\).
Take \(\widehat\theta\) for \(\theta\in\Irr(T)\) trivial on the Tits stabilizer \(B_\theta\), as in \citeby[Theorem~B]{RSST}.
\(\widetilde G=G\times\mathbb F_q^\times\) for the regular inclusion \((\mathbf G_{\mathrm{sc}}\times\mathbf G_m)/\mu_2\).

\hypertarget{work-E7T10}{}
By \citeby[Proposition~11.5, Steps~1--2]{FeitMS}, the isolated \(s\ne1\) has factors \(A_2,A_5\) of signed size \(\epsilon q\),
where \(\epsilon=(-1)^f\), with rational \(E\)-fixed characters \(\chi\).
The degrees \(3,6\) give \(\Phi_3(u)_\ell^3\) only for \(\epsilon=\delta\).
Thus, \(M_\theta/T=C_3\times(C_3\wr\mathfrak S_2)\) by the cycle types of \(b\).
The empty \(3\)-core partitions of \(3,6\) give ordered \(3\)-quotients of sizes \(1,2\) by \citeby[\S13.8]{ExcCarter}.
Consequently, \(\tau\leftrightarrow\eta\) pairs those partitions with \(\eta\in\Irr(C_3\times(C_3\wr\mathfrak S_2))\).
By \citeby[proof of Proposition~11.5, Step~3]{FeitMS}, \(\chi\) has an extension with values in \(\Q(\zeta_3)\). Since \(\ell\equiv1\bmod3\), this extension is \(\mathcal H_\ell\)-fixed.
On the local side \(z\Phi\) fixes \(\theta\), centralizes \(M_\theta/T\) and satisfies \((z\Phi)^f=b^{-1}\) modulo \(T\),
since \(\delta=(-1)^f\).
Thus, for \(\eta\), choose the scalar at \(z\Phi\) in \(\mu_{3f_3}\) with \(f\)-th power \(\eta(b^{-1})/\eta(1)\).
Since \(3f_3\mid\ell-1\) and \(\Q(\eta)\subseteq\Q(\zeta_3)\), the extension is \(\mathcal H_\ell\)-fixed.

\hypertarget{work-E7T11}{}
For the other \(s\ne1\), choose \(\mathbf K^*=C_{\mathbf G^*}(Z(C_{\mathbf G^*}(s))^\circ)\) as in \citeby[proof of Proposition~11.4]{FeitMS}.
In each adjoint factor \(H\), the image \(s_H\) has centralizer of full rank \(\operatorname{rank}(H)\).
For types \(A,D\), the marks \(1,2\) give \(s_H=1\) since \(|s_H|\) is odd.
Thus, only \(s_H\) of order \(3\) on \(E_6\) can be noncentral, with \(R=A_2^3\) by \citeby[proof of Proposition~10.9, Step~1]{FeitMS}.
On \(\Q R\), the dimension \(\dim(\Q R)^b\) is even and at most \(1\). Hence, it is \(0\).
A \(3\)-cycle of arms would fix \(x+b(x)+b^2(x)\ne0\).
Thus, \(b\) rotates each \(A_2\), and \(s_H\) is rational only for \(u\equiv1\bmod3\).

\hypertarget{work-E7T12}{}
The connected centralizer \(C\) has relative group \(C_3^3=\prod_i\langle b_i\rangle\).
Its partition labels \(\tau_i\vdash3\) pair with \(\eta_i\in\Irr(\langle b_i\rangle)\).
A marked \(w\) taking arm \(i\) to arm \(j\) has \(wb_iw^{-1}=b_j\), since \(w\in C_W(b)\).
Thus, \(z\) and tuple stabilizers act trivially on \(\bigotimes_i\eta_i\).
The scalar on \(\Phi\) has \(f\)-th power \(\prod_i\eta_i(b_i)^{-1}\) in the marking by \(b\).
Thus, choose the scalar in \(\mu_{3f_3}\).
Then, the joint stabilizer transports \(\widehat\psi\) by these formulas.
Since \(C\) has type \(A_2^3\), the global \(\chi\) are real and uniform for all \(\tau_i\).

\hypertarget{work-E7T13}{}
Suppose that \(C=\mathbf K^*\). Then, \(\dim(\Q\Phi(\mathbf K^*))^b\le1\).
A \(b\)-orbit with three components of rank \(n\) has fixed dimension \(n\).
Thus, \(n=1\) and the factor is \(A_1(q^3)\) with field degree \(3f\).
On a stable \(A\)-factor, \(\dim L_{\mathrm{del}}^b=k-1\) for the deleted permutation module \(L_{\mathrm{del}}\) and \(k\) cycles.
Hence, \(k\le2\), and two fixed letters \(i,j\) would give a fixed root \(e_i-e_j\).
On \(D_n\), \(n\ge5\), every order \(3\) signed permutation \(b\) has \(\dim(\Q D_n)^b\ge2\).
Consequently, \(D_4\) has elliptic triality and \(E_6\) has an elliptic \(b\in W(E_6)\).
Thus, \(C_{\mathbf H}(\mathbf S_{d_H})=\mathbf T_H\) for each marked factor \(\mathbf H\) with Sylow \(d_H\)-torus \(\mathbf S_{d_H}\).

\hypertarget{work-E7T14}{}
By Lang's theorem for \(Z(\mathbf K)\), \(M_\theta/T=\prod_i W(H_i,\mathbf T_{H_i})\).
Given \(\tau_i,\eta_i\), \citeby[\S\S8.1--8.2]{RSST} gives the unipotent extensions \(\widehat\tau_i,\widehat\eta_i\).
Then, take the tensor extensions of \(\bigotimes_i\widehat\tau_i\) and \(\bigotimes_i\widehat\eta_i\) by \textup{Lemma~\ref{exc:six-four-adjoint-sources}}.
For the cycle \((i_1,\ldots,i_a)\) the trace is \(\widehat\tau_{i_1}(x_{i_a}\cdots x_{i_1})\) for the component operators \(x_i\),
and the same formula for \(\widehat\eta_{i_1}\).
Thus, the trace formula transports \((\tau_i)_i\) under \(\sigma\in\mathcal H_\ell\).
Tensor the extensions with \(\lambda_s,\theta\) as in Section~\ref{exc:e7-even-toral}.
Then, \(\chi=\pm R_{\mathbf K}^G(\lambda_s\tau)\) and \(\psi=\operatorname{Ind}_{M_\theta}^M(\widehat\theta\eta)\).
Since \(C=\mathbf K^*\), Sylow conjugacy in \(C^{F^*}\) gives rational fusion on \(T^*\).
Consequently, \((\chi,\psi)\succeq_c\) for \(d=3,6\).
Finally, for \(d=7,9,14,18\), by \textup{Corollary~\ref{exc:e7-cyclic-orders}}, we obtain \((\chi,\psi)\succeq_c\) on \(M=N_G(P)\).
\end{proof}

\hypertarget{work-E7T15}{}
\begin{proposition}[Scalar marks]\label{exc:e7-even-scalar}
If \(d\in\{1,2\}\), take \(\delta=1,-1\), respectively, and
\(M=T\rtimes W(E_7).\)
Then, \((\chi,\psi)\succeq_c\) on \(M\) for each matched pair. Also, the \(\mathcal H_\ell\)-equivariant bijection descends to \(\N_G(P)\).
\end{proposition}
\begin{proof}
Put \(W=W(E_7)\) and \(Q\in\Syl_\ell(W)\). Since all fundamental degrees \(i\) are even,
\(v_\ell(q^i-1)=v_\ell(q-\delta)+v_\ell(i)\), so \(P=T_\ell\rtimes Q\) is Sylow in \(G\).
By \citeby[Theorem~5.14]{SpinMa}, \(\N_G(P)\le M\). If \(\ell>7\), then \(P=T_\ell\) is characteristic in \(T\), so \(M=\N_G(P)\).
No root of \(E_7\) is trivial on \(T[\ell]\). Also, the kernel of \(W\to\operatorname{GL}(T[\ell])\) has no odd torsion.
Thus, \(C_{G^*}(T^*[\ell])=T^*\), and Sylow conjugacy places each eligible \(s\) in \(T^*\).
If \(R=\Phi(C_{\mathbf G^*}(s))\), the scalar mark gives \(M_\theta/T=W(R)\).
Consequently, the local degree cut is \(\ell\nmid [W:W(R)]\eta(1)\), also for \(\ell\mid|s|\).

\hypertarget{work-E7T16}{}
By \citeby[Propositions~10.10 and~11.5]{FeitMS} and \textup{Proposition~\ref{exc:e7-even-regular-orders}},
the cases beyond \(C=\mathbf K^*\) are \(A_2A_5\) and \(A_2^3\) in an \(E_6\) Levi.
Both have \(3\mid q-\delta\), with signed size \(\delta q\) on each factor \(A_m\).
Thus, we pair the partition labels \(\lambda\vdash m+1\) and take the real uniform extension \(\widehat\chi\).
For general \(R\), the line stabilizer of \(\theta\) modulo \(W(R)\) embeds in \(\Aut(\langle\theta\rangle)\).
Thus, the diagram image in \(\Aut(R_0)/\operatorname{Inn}(R_0)\) on a stable factor \(R_0\) is abelian. At \(R_0=D_4\), it is cyclic.
On \(A_m,E_6\), opposition is induced by \(w_0\). On \(D_n\), extend \(\eta\) to \(W(B_n)\) for the involution \(C_2\). On \(D_4\) with triality \(C_3\), \citeby[Lemma~2.1]{NTRationalClasses} gives the unique real extension \(\widehat\eta\) of \(\eta\). On an orbit of factors \(R_j\) we choose the tensor extensions \(\widehat\eta\) of \textup{Lemma~\ref{exc:six-four-adjoint-sources}}.
If \(\delta=-1\), take the scalar for \(\Phi\) with \(f\)-th power \(\eta(z)/\eta(1)\) in \(\mu_{2f_2}\).
Since \(2f_2\mid\ell-1\), it is \(\mathcal H_\ell\)-fixed. If \(\delta=1\), take scalar \(1\).
Then, we put \(\widehat\psi=\operatorname{Ind}(\widehat\theta\otimes\widehat\eta)\) from the extended inertia \(M_{\theta,\eta}\) enlarged by the stabilizer of \(\eta\). Each corrected pair \((e,\sigma)\) fixes \(\eta\) there, so \(\mu_{e,\sigma}^\psi=1\).
If \(C=\mathbf K^*\), we extend \(\lambda_s\tau\) by \(\widehat\lambda_s\widehat\tau\),
with the unipotent extension \(\widehat\tau\) from \citeby[\S\S8.1--8.2]{RSST}.
If \(D_4\) is split, we combine the real \(C_3\)-extension and the field extension on \(\langle\phi\rangle\) by quotient twists of \(\widehat\tau\) on \(C_3\times\langle\phi\rangle\). Thus, the comparison in \(\mathbf K^*\) gives \((\chi,\psi)\succeq_c\) on \(M\), and \(s=1\) is \citebyparen[Theorem~D]{RSST}.

\hypertarget{work-E7T17}{}
For descent put \(T_0=T_\ell\times\Cen_{T_{\ell'}}(Q)\).
Since \(T_{\ell'}=[T_{\ell'},Q]\times\Cen_{T_{\ell'}}(Q)\), we have \(\N_G(P)=T_0\rtimes\N_W(Q)\).
Thus, restriction gives the corresponding \(Q\)-fixed weights on \(T,T_0\), equivariantly under \(\N_W(Q)\times\mathcal H_\ell\).
Every eligible \(W\)-orbit meets \(\Irr(T)^Q\).
Two \(Q\)-fixed weights in a \(W\)-orbit are \(\N_W(Q)\)-conjugate since \(Q\in\Syl_\ell(W_\theta)\).
Thus, the comparison is between \(\Irr_{\ell'}(W(R))\) with \(\Irr_{\ell'}(\N_{W(R)}(Q))\).
If \(\ell\in\{5,7\}\), exactly one factor contains \(Q\cong C_\ell\).
On the factor \(R_0\) containing \(Q\), each source character \(\eta\) is rational. Thus, each local \(\eta'\) is \(\mathcal H_\ell\)-fixed by \citeby[Theorem~3.4]{Nav}.
Only \(R_0=D_6\) at \(\ell=5\) can have an outer diagram action \(\gamma\). However, degenerate characters of \(W(D_6)\) have degrees \(\frac12\binom63\chi_\lambda(1)^2\) divisible by \(5\).
The coordinate sign change \(e_6\mapsto-e_6\) fixing the support of \(Q=\langle(12345)\rangle\) induces the diagram action on \(D_6\) and centralizes \(\N_{W(D_6)}(Q)\).
Consequently, any bijection on \(R_0\) is equivariant for these actions.

\hypertarget{work-E7T18}{}
At \(\ell=3\), \(|Q|=3^4\). The Weyl orders for \(A_2A_5\) and classical root systems \(R\) of rank at most \(6\) have \(|W(R)|_3<3^4\).
Thus, only \(W(E_6)\) and \(W(E_7)\) remain.
On the \(A_2^3\) sublattice of \(E_6\), the rotations give \(A=C_3^3\) and \(Q=A\rtimes C_3\).
Since \(C_A(x)\) has order \(3\) for \(x\in Q\setminus A\), an abelian \(H\le Q\) with \(H\nleq A\) has \(|H|\le9\).
Thus, \(A\) is characteristic, and \(\N_{W(E_6)}(Q)\) permutes the three planes of \(A_2^3\).
The glue is diagonal in \((A_2^\vee/A_2)^3\). Thus, each permutation in \(\mathfrak S_3\) has a common sign \(\epsilon\) on the three discriminant groups \(A_2^\vee/A_2\).
Of the two choices \(\epsilon=\pm1\), one gives an element of \(W(E_6)\).
Also, the reflections \(r_j^{\epsilon_j}\) must have equal exponents \(\epsilon_j\in\{0,1\}\) to normalize the cyclic permutation \(C_3\).
Consequently, \(\N_{W(E_6)}(Q)=Q\rtimes(C_2\times C_2)\).
The simultaneous reflection \(r\) and the corrected transposition \(u\) invert separate coordinates of \(Q/[Q,Q]=C_3^2\).
Thus, for \(\ell'\)-degree the character \(\lambda\in\Irr(Q)\) is linear. On \(Q\rtimes\langle r,u\rangle_\lambda\), we extend \(\lambda\) by \(1\) and multiply by a sign character \(\epsilon\).
Then, \(ru\) inverts both coordinates of \(Q/[Q,Q]\), so \(\operatorname{Ind}(\widehat\lambda\epsilon)\) is rational.
On \(E_7\), \(Q\) has fixed line with pointwise stabilizer \(W(E_6)\), and \(z=-1\) on the line.
Thus, \(\N_{W(E_7)}(Q)=\N_{W(E_6)}(Q)\times\langle z\rangle\).
By \citeby{CS}, \(|\Irr_{\ell'}(W(R))|=|\Irr_{\ell'}(\N_{W(R)}(Q))|\), and the diagram actions for \(R=E_6,E_7\) induce inner actions on \(W(R)\).
Consequently, the ordinary bijection descends to \(\N_G(P)\) for \(\ell=3,5,7\), with \((\chi,\psi)\succeq_c\) on \(M\).
\end{proof}

\hypertarget{work-E7T28}{}
\begin{proposition}[Order four]\label{exc:e7-even-four}
If \(d=4\), we put \(U=\langle e_1,e_2,e_3,e_4\rangle\) in the \(E_7\) lattice in \((e_7+e_8)^\perp\).
Let \(J\) be two negative two-cycles on \(U\) and \(1\) on \(U^\perp\).
Then, \(L=D\times\operatorname{SL}_2(q)^3\), \(|D|=(q^2+1)^2\), and
\(\N_G(P)=L\rtimes B\) for \(B=\Cen_{W(F_4)}(J)\) of order \(96\).
Given \(s=th\) with \(t\in D^*\), \(h\in\operatorname{SL}_2(q)^3\), the matched pairs \((\chi,\psi)\) with \(\chi\in\mathcal E(G,s)\cap\Irr_{\ell'}(G)\) satisfy \(\succeq_c\) on \(L\rtimes B\) if \(t=1\) or \(t\) is singular.
\end{proposition}
\begin{proof}
The roots on \(U^\perp\) are \(\pm(e_5-e_6),\pm(e_5+e_6),\pm(e_7-e_8)\).
Thus, \(D_4+A_1^3\) has index \(4\) in the \(E_7\) lattice.
Each nonzero class in \(D_4^\vee/D_4\) has norm \(1\bmod2\), while weight \(j\) in \((A_1^\vee/A_1)^3\) has norm \(j/2\bmod2\).
Consequently, the glue pairs \(D_4^\vee/D_4\) with the even-weight plane of \((A_1^\vee/A_1)^3\).
Therefore, the factor permutations \(\mathfrak S_3\) lift to isometries of the \(E_7\) lattice.
The degrees \(8,12\) give \(|D|_\ell=|G|_\ell\).
The primitive plane \(V\) in \(U\bmod\ell\) satisfies \(V^\perp=V\). Nonzero root projections to \(U\) are the \(F_4\) roots of squared norms \(1,2\), so none lies in \(V\).
Consequently, only roots in \(U^\perp\) centralize \(P[\ell]\), and \(C_{\mathbf G}(P)^\circ=\mathbf L\) with \(L=\mathbf L^F\).
Over \(\mathbb C\), a real root orthogonal to \(U_i=\ker(J-i)\) is also orthogonal to \(U_{-i}\). Thus, \(U_i\) is regular for \(F_4\).
By \citeby[Theorem~4.2]{ExcSpringer}, \(B=C_{W(F_4)}(J)\) has order \(8\cdot12=96\) and acts faithfully on \(U_i\).
Since \(\ell\nmid96\), the action on \(V\) is faithful.
Thus, the glue on \(D_4+A_1^3\) and the Tits lifts give \(N_G(P)=L\rtimes B\).
Given \(\beta\in\Irr(L)\), we extend its weight \(\theta\) by \(1\) on \(B_\theta\) and extend the factors \(\rho_j\) by tensor permutations.
By \citeby[Theorem~B]{RSST}, the map \(\beta\mapsto\widehat\beta\) gives the ordinary bijection for \((G,N_G(P))\). The case \(s=1\) follows from \citeby[Theorem~D]{RSST}.

\hypertarget{work-E7T29}{}
If \(t\ne1\), we have that the order of \(t\) is coprime to \(|h|\), since \(\gcd(q^2+1,q(q^2-1))=1\).
Thus, \(t\in\langle s\rangle\). The projected roots \(\alpha(t)=1\) in \(F_4\) have even rank since \(J^2=-1\) on \(U\). Rank \(4\) would place \(t\) at a vertex of the \(F_4\) alcove, with \(|t|\) dividing a mark, impossible since \(\gcd(|t|,6)=1\).
Hence, at rank \(0\), \(C_{\mathbf G^*}(t)=\mathbf L^*\) and the common source on \(L\) gives the comparison.
At rank \(2\), the roots \(\alpha,J\alpha\) give \(B_2\).
Indeed, for short \(\alpha\), the roots \(\alpha\pm J\alpha\) are long. For long \(\alpha\), the roots \(\tfrac12(\alpha\pm J\alpha)\) are short and have value \(1\) on \(t\), since \(|t|\) is odd. Up to \(W(F_4)\)-conjugacy, the short pair is \((e_1,e_2)\).
Then, \(C_{\mathbf G^*}(t)\) has Levi roots \(D_4\) on \(e_1,e_2,e_5,e_6\) and \(A_1\) on \(e_7-e_8\).
Thus, for \(|s|\) odd, the alcove test in \(D_4A_1\) gives a Levi \(C_{\mathbf G^*}(s)\).
The stabilizer is \(B_t=C_{W(B_2)}(J)=C_4\). In particular, every \(b\in B\) with \(t^b=t^a\) for \(\gcd(a,|t|)=1\) centralizes \(J\).

\hypertarget{work-E7T30}{}
Put \(E'=\langle B,\Phi\rangle\) with central \(\Phi\) and \(\Phi^f=J^{-1}\).
Thus, for \(\beta=\theta\otimes\rho_1\otimes\rho_2\otimes\rho_3\), we choose the spaces \(e_{\rho_i}V_i\) for Gelfand--Graev or flag modules \(V_i\) over \(\mathbb Q\).
Given \(\sigma\in\mathcal H_\ell\), \(e_{\rho_i}^{\sigma}=e_{\rho_i^\sigma}\).
Hence, the field operators \(\Phi\) and the tensor permutations in \(B\) act on \(\bigotimes_i e_{\rho_i}V_i\) according to their joint action on \((\rho_i)_i\).
Since \(J\) acts trivially on each \(e_{\rho_i}V_i\), the operators satisfy \(\Phi^f=J^{-1}\) on the tensor product.
On \(DE'_\theta\), put \(\widehat\theta(dx)=\theta(d)\) for \(d\in D\) and \(x\in E'_\theta\).
Then, \(\widehat\beta\) is an extension on \(LE'_\beta\).
Given \(\eta\in\Irr(I)\) with \(I=B_\beta\) and singular \(t\ne1\), we extend \(\eta\) over the plane rotation \(C_4\).
On \(\Phi\), take the scalar in \(\mu_{4f_2}\) with \(f\)-th power the scalar at \(J^{-1}\), fixed by \(\mathcal H_\ell\).
Consequently, the local extension is \(\operatorname{Ind}(\widehat\beta\otimes\widehat\eta)\) from the extended inertia.

\hypertarget{work-E7T31}{}
If \(t=1\), we put \(B_0=\ker(B\to\mathfrak S_3)\). In the signed permutation model for \(J\), the subgroup \(B_0\le C_4\wr\mathfrak S_2\) has even signs and order \(16\).
Thus, \(|B|=96\) gives \(B/B_0=\mathfrak S_3\). The preimage of a transposition subgroup \(C_2\le\mathfrak S_3\) is \(C_4\wr\mathfrak S_2\).
The group \(I\) is the preimage of \((\mathfrak S_3)_{(\rho_i)_i}\).
If \(\rho_1=\rho_2=\rho_3\), then \(I=B\) and \(\Q(\eta)\subseteq\Q(i)\) by \citeby[Lemma~4.3]{RSST}, where \(B\) occurs for \(d=4\) in split adjoint \(E_7(13)\).
If \(\rho_i=\rho_j\ne\rho_k\) for distinct indices, then \(I=C_4\wr\mathfrak S_2\) and \(\Q(\eta)\subseteq\Q(i)\). Each \((e,\sigma)\) in the joint stabilizer fixes \(\{i,j\}\).
Thus, the scalar for \(\Phi\) lies in \(\mu_{4f_2}\) in both cases.
If the \(\rho_i\) are distinct, \(I=B_0\). The even rotation subgroup \(B_0\cap C_4^2\) and the signs on \(B_0/(B_0\cap C_4^2)\) give \(\Q(\eta)\subseteq\Q(i)\) by Clifford theory.
Let \(\Pi\le\mathfrak S_3\) be the joint image on \((\rho_i)_i\) for field and Galois actions. Thus, \(\Pi\) is abelian.
If \(|\Pi|=2\), the preimage of \(\Pi\) is \(C_4\wr\mathfrak S_2\).
If \(|\Pi|=3\), we have that every \(\Pi\)-invariant \(\eta\) extends since \(\Pi\) is cyclic.
The cubic part of \(\det\widehat\eta\) is a character of \(\Pi\).
Since \(\eta(1)\) is a power of \(2\), a unique character \(\xi\in\Irr(\Pi)\) makes the cubic part of \(\det(\widehat\eta\xi)\) equal to \(1\).
Thus, \(\widehat\eta\xi\) is \(\Q(i)\)-valued by uniqueness.
For other \(\eta\), we work on the preimage of \(\Pi_\eta\). We adjoin \(\Phi\) with scalar in \(\mu_{4f_2}\) and induce \(\widehat\beta\otimes\widehat\eta\) from the extended inertia of \(\beta\) and \(\eta\).
Then, each corrected \((e,\sigma)\) lies in the extended inertia, so \(\mu_{e,\sigma}^{\psi}=1\), including for \(\ell\not\equiv1\bmod3\).

\hypertarget{work-E7T32}{}
If \(t=1\) and \(h\ne1\), \(C_{\mathbf G^*}(s)\) contains \(D_4\) on \(U\).
Thus, \(C_{\mathbf G^*}(s)=\mathbf K^*\) is a proper Levi since neither \(A_2A_5\) nor \(A_2^3\) contains \(D_4\).
For \(t=1\) and for singular \(t\ne1\), the minimal \(4\)-split Levi in \(\mathbf K^*\) is \(C_{\mathbf K^*}(\mathbf D^*)=C_{\mathbf L^*}(s)\).
The factors with \(h_i=1\) have type \(A_1\) and those with \(h_i\ne1\) are tori.
Thus, we extend \(1,\mathrm{St}\) on the \(A_1\) factors by rational flag modules \(V_i\). On a cycle of \(k\) components, the return order is \(4/(4,k)=\operatorname{ord}_\ell(q^k)\).
The \(R_j\)-projection of an eigenvector for \(i\) determines its projections on \(F^a(R_j)\). Thus, a larger torus for \(F^k\) on one component would enlarge the \(4\)-torus for \(F\).
Consequently, for \(C_{\mathbf L^*}(s)\) we choose the adjoint extensions \(\widehat\tau\) from \citeby[Proposition~8.5 and \S8.2]{RSST}. The stabilizer of \(\langle s\rangle\) modulo \(W(R)\) embeds in \(\Aut(\langle s\rangle)\), so its image on a stable \(D_4\) factor is cyclic.
For triality on \(D_4\), we combine the real \(C_3\)-extension and the fixed \(\langle\phi\rangle\)-extension of \(\tau\) by \textup{Proposition~\ref{exc:e7-even-scalar}}.
Take \(\widehat\tau\) by tensor permutations on the other \(F\)-orbits.
In \(C_{\mathbf L^*}(s)\), fix a maximally split rational torus \(\mathbf T_s^*\) containing \(\mathbf D^*\).
After Sylow correction, each pair \((e,\sigma)\) stabilizes the rational conjugacy class of \(\mathbf T_s^*\) in \(C_{\mathbf L^*}(s)\).
Thus, a further correction in \(C_{\mathbf L^*}(s)\) fixes \(\mathbf T_s^*\), and \(\widehat\lambda_s\) is invariant on \(\lambda_s\tau\) by Section~\ref{exc:e7-even-toral}. Since \(C=\mathbf K^*\), signed induction to \(G\) has multiplicity \(1\) up to sign. Hence, \textup{Corollary~\ref{exc:canonical-field-inertia}} gives \(\mu_{e,\sigma}^\chi=\mu_{e,\sigma}^\psi=1\) on the full global inertia.
Consequently, \((\chi,\psi)\succeq_c\).
\end{proof}

\hypertarget{work-E7T33}{}
\begin{corollary}[Even characteristic]\label{exc:e7-even-assembly}
If \(G=E_7(2^f)\), \(f\ge1\), \(\imn(G,\ell)\) holds for every \(\ell\mid|G|\).
For a scalar mark at \(\ell=3,5,7\), \((\chi,\psi)\succeq_c\) on
\(M=N_G(\mathbf T).\)
\end{corollary}
\begin{proof}
If \(\ell=2\), the claim \(\imn(G,2)\) follows from \citeby[Lemma~4.1]{RSF}.
For odd \(\ell\), Theorem~\ref{exc:split-pinned-triple} covers \(d=1\), and Corollary~\ref{exc:e7-cyclic-orders} covers the eight cyclic orders.
Thus, the degrees of \(W(E_7)\) leave \(d=2,3,4,6\).
Since \(Z(G)=1\) and \(\Aut(G)/\operatorname{Inn}(G)=\langle\phi\rangle\), we choose the pinned model \(\Gamma=G\rtimes\langle\phi\rangle\) by \textup{Proposition~\ref{exc:split-field-levi}}. By Lang's theorem, \(\mathbf K^*\) has a conjugate in the model \((\Gamma,\phi)\).
For \(d=2,3,6\) and \(C\) a Levi, take \(\mathbf K^*(s)=C=C_{\mathbf G^*}(s)\) as in \textup{Propositions~\ref{exc:e7-even-scalar}} and \textup{\ref{exc:e7-even-regular-orders}}.
Since \(C_{\mathbf G^*}(s^a)=C\) for \(\gcd(a,|s|)=1\), \textup{Corollary~\ref{exc:canonical-field-inertia}} gives the mixed comparison with \(\lambda_s\tau\). The factors of the source \(\tau\) have adjoint extensions \(\widehat\tau_j\), with tensor permutations on the \(F\)-orbits of \(R_j\).
For \(A_2A_5\) and the cubic \(A_2^3\) vertex in \(E_6\), we choose the real uniform \(\widehat\chi\) with cyclic field operators \(\Phi\) as in Section~\ref{exc:e7-even-toral}. Finally, \(s=1\) follows from \citeby[Theorem~D]{RSST}.

If \(d=4\), the decomposition \(s=th\) in \textup{Proposition~\ref{exc:e7-even-four}} has \(\gcd(|t|,|h|)=1\), with \(t\) the part at primes dividing \(q^2+1\).
If \(t\) is regular, \(C\le C_{\mathbf G^*}(t)=\mathbf L^*\), so the signed induction to \(G\) and local induction to \(\N_G(P)\) have a common source on \(L\).
If \(t\ne1\) is singular or \(t=1,\ h\ne1\), choose \(\mathbf K^*(s)=C\) and its minimal \(4\)-split Levi \(C_{\mathbf L^*}(s)\).
The choice of \(\mathbf K^*(s)\) is equivariant for \(G^*\)-conjugation and \(\phi^j\). It depends only on \(\langle s\rangle\).
Thus, on the full inertia \(\Gamma_\chi\), the comparison follows from \textup{Corollary~\ref{exc:canonical-field-inertia}}.
If \(d\in\{1,2\}\), the constituents of \(\psi|_T\) determine the \(W\)-orbit of \(\theta\). If \(d\in\{3,4,6\}\), Clifford theory and Sylow conjugacy in \(C^{F^*}\) determine the orbit of \(\beta\).
By \textup{Lemma~\ref{gen:packet-union}}, we obtain \(\imn(G,\ell)\) with \(M=N_G(\mathbf T)\) in the scalar case and \(M=N_G(P)\) otherwise.
\end{proof}


\subsectionanchor{exc:e7-scalar-regular}

\begin{lemma}[Torus weights]
\label{exc:e7-scalar-support}\leavevmode\hypertarget{work-E7T146}{}
With \(G=E_{7,\mathrm{sc}}(q)\) and \(q=r^f\), we let \(\ell\) be an odd prime dividing \(q-\epsilon\) for \(\epsilon=\pm1\).
On the maximal torus \(\mathbf T\), the Frobenius \(F\) acts on \(X(\mathbf T)\) by \(\epsilon q\).
Thus, we write \(T=\mathbf T^F\) and \(W=W(E_7)\), and take a split Borel containing \(\mathbf T\) when \(\epsilon=1\).
In the adjoint dual \(\mathbf G^*\), we have that the torus \(\mathbf T^*\) has the scalar marking \(\epsilon q\).
Choose \(Q\in\Syl_\ell(W)\) and a Sylow \(\ell\)-subgroup \(P\) of its preimage in \(N_G(\mathbf T)\).
Then, \(P\in\Syl_\ell(G)\), and \(M=N_G(P)\) has an exact sequence
\(1\longrightarrow T_* \longrightarrow M\longrightarrow N_W(Q)\longrightarrow 1\) with \(T_*=T_\ell C_{T_{\ell'}}(Q)\).
The classes of \(s\in G^*\) with \(\ell\nmid[G^*:C_{G^*}(s)]\) correspond to the \(N_W(Q)\)-orbits in \((T^*)^Q\).
The dual weights \(\theta|_{T_*}\) distinguish these orbits. Each \(\psi\in\Irr_{\ell'}(M)\) lies over one such orbit.
\end{lemma}
\begin{proof}
Since \(W^F=W\), \citeby[Proposition~23.2]{MalleTesterman} gives \(N_G(\mathbf T)/T\simeq W\) in both forms.
Each fundamental degree \(d\) is even, so \(v_\ell(q^d-1)=v_\ell(q-\epsilon)+v_\ell(d)\).
Since \(|W|=\prod d\), \(|P|=|T|_\ell|W|_\ell=|G|_\ell\). Also, the dual central index \(2\) is prime to \(\ell\).
Each root \(\alpha\) pairs to \(2\) with its own coroot \(\alpha^\vee\), so \(\alpha\) is nontrivial on \(T[\ell]\).
Thus, \(C_{\mathbf G}(T[\ell])^\circ=\mathbf T\). Every component of \(C_{\mathbf G}(T[\ell])\) acts on \(X(\mathbf T)\) by an element of \(W\) trivial modulo \(\ell\).
Since the first congruence kernel of \(\mathrm{GL}_7(\mathbb Z_\ell)\) has no torsion for odd \(\ell\), the full centralizer is \(\mathbf T\).

If \(\ell\nmid[G^*:C_{G^*}(s)]\), a conjugate of \(s\) centralizes the marked \(P^*\) and so \(T^*[\ell]\).
Thus, \(s\) is conjugate to a point in \((T^*)^Q\).
Conversely, every point in \((T^*)^Q\) centralizes \(P^*\).
On \(T^*\), the \(W\)-orbits are the \(G^*\)-classes since all elements of \(W\) lift rationally.
If \(s\) and \(s^w\) lie in \((T^*)^Q\), \(Q\) and \(Q^{w^{-1}}\) are Sylow in \(W_s\).
Thus, a correction in \(W_s\) gives \(w'\in N_W(Q)\) with \(s^{w'}=s^w\).
Also, the Jordan degree of \(\chi\in\mathcal E(G,s)\) has the index factor \([G^*:C_{G^*}(s)]_{r'}\), with component and diagonal indices dividing \(2\).

By \citeby[Theorem~5.14]{SpinMa}, \(M\le N_G(\mathbf T)\) for both scalar markings: the exceptions there have type \(A_2\) or \(G_2\), whereas \(G\) has type \(E_7\).
Given \(t\in T_{\ell'}\), \(t\in M\) exactly when \([P,t]\le P\cap T_{\ell'}=1\).
Since \(P\cap T=T_\ell\), it follows that \(M\cap T=T_\ell C_{T_{\ell'}}(Q)\).
Let \(L\) be the preimage of \(Q\). Given \(w\in N_W(Q)\), a lift \(n\in N_G(\mathbf T)\) has \(P^n\in\Syl_\ell(L)\). Thus, we choose \(u\in L\) with \(P^{nu}=P\). Then, choose \(p\in P\) with \(up\in T\), so \(nup\in M\) induces \(w\).
Consequently, \(M/T_*\simeq N_W(Q)\).
By \citeby[Theorem~4.34]{IsaacsFGT}, \(T_{\ell'}=C_{T_{\ell'}}(Q)\times[T_{\ell'},Q]\).
Thus, \(\theta\mapsto\theta|_{T_*}\) is an \(N_W(Q)\)-equivariant bijection \(\Irr(T)^Q\to\Irr(T_*)^Q\).
Given \(\psi\in\Irr_{\ell'}(M)\), its orbit on \(\Irr(T_*)\) has length dividing \(\psi(1)\) by Clifford theory. Thus, the stabilizer \(N_W(Q)_{\theta|_{T_*}}\) contains the normal Sylow subgroup \(Q\) of \(N_W(Q)\).
\end{proof}

\begin{proposition}[Graded algebras]
\label{exc:e7-graded-restriction}
Let \(TU\) be a split Borel subgroup of \(G\), and put \(M=\N_G(T)\), \(K=\mathbb Q^{\mathrm{ab}}\) and \(e=|U|^{-1}\sum_{u\in U}u\).
Suppose that \(\Theta:K[M]\to eK[G]e\) is an algebra isomorphism with \(\Theta(t)=te\) for \(t\in T\).
Suppose also that \(\Theta\) is equivariant for \(\langle\phi\rangle\), \(\widetilde T\) and \(\mathcal H_\ell\).
Then, for the corresponding \(\psi\in\Irr(M)\) and split principal series \(\chi\in\Irr(G)\), we have that the factor sets \(\alpha\) and functions \(\mu_{b,\sigma}\) coincide on \(D'=B_\psi/M\simeq A_\chi/G\), with \(A,B\) as below.
\end{proposition}
\begin{proof}
Put \(A=\widetilde G\rtimes\langle\phi\rangle\) and \(B=\N_A(\mathbf T)\), with \(\widetilde G=\widetilde{\mathbf G}^F\) from the regular overgroup and \(\widetilde T=\widetilde{\mathbf T}^F\).
Then, \(A=GB\) and \(B=M(\widetilde T\langle\phi\rangle)\).
Given \(M\le B'\le B\), we put \(A'=GB'\) and \(D'=B'/M\simeq A'/G\).
Choose a representative \(d_x\in B'\cap\widetilde T\langle\phi\rangle\) for each \(x\in D'\).
Then, each \(d_x\) normalizes \(U\) and satisfies \(d_x\,e=e\,d_x\), and \(d_xd_y d_{xy}^{-1}\in T\).
Since \(\Theta(t)=te\) and \(\Theta\) is equivariant for \(d_x\), the map \(a d_x\mapsto\Theta(a)d_xe\) gives a graded isomorphism \(\Theta':K[B']\to eK[A']e\).
Indeed, on degree \(x\), both \(d_x\) and \(d_xe\) are units. A normalized \(\alpha\) on \(D'\), the map also gives \(K^\alpha[B']\simeq eK^\alpha[A']e\) since both products in degrees \(x,y\) acquire the scalar \(\alpha(x,y)\).

Now, let \(B'=B_\psi\) and \(A'=A_\chi\). By \citeby[Corollary~1.2]{NSV}, take a projective extension \(V\) of \(\psi\) over \(K^\alpha[B']\).
Thus, via the graded isomorphism \(\Theta'\), form \(Y=K^\alpha[A']e\otimes_{eK^\alpha[A']e}V\).
The degree \(x\) part of \(K^\alpha[A']e\) equals \(K[G]e(d_xe)\), with \(d_xe\) a unit of \(eK^\alpha[A']e\).
Thus, in the tensor product \(a(d_xe)\otimes v=a\otimes(d_xe)v\), so \(Y|_G\simeq K[G]e\otimes_{eK[G]e}V|_M\).
The inverse on degree \(x\) acts by \(a(d_xe)\otimes v\mapsto a\otimes(d_xe)v\), and balancing over \(eK[G]e\) gives independence of the representative \(d_x\).
Consequently, by idempotent equivalence, \(Y|_G\) affords \(\chi\), and the projective extension on \(Y\) has factor set \(\alpha\).

A cochain \(c(x)\) on operators of degree \(x\) rescales \(V,Y\) by \(c(x)\), also for \(\alpha\,\partial c\). Conjugation by \(d_x\) and the action of \(\sigma\in\mathcal H_\ell\) correspond under \(\Theta'\) by equivariance on \(d_x\mapsto d_xe\).
Conjugation by \(m\in M\) is given by the operators of \(m\) on \(V,Y\).
Thus, the normalized functions \(\mu_{b,\sigma}\) from \citeby[Lemma~1.4]{NSV} agree on \(D'\).
Finally, \(z\in C_A(G)\) lies in \(Z(\widetilde G)\) and has the same scalar on \(V,Y\) since \(\Theta'(z)=ze\).
\end{proof}
\subsectionanchor{exc:e7-scalar}
With \(q=r^f\), we write \(G=\mathbf G^F=E_{7,\mathrm{sc}}(q)\) and \(W=W(E_7)\).
Throughout, \(\ell\ne r,2\), and \(P\in\Syl_\ell(G)\). On \(X(\mathbf T)\), denote the Weyl action by \(w\), so the mark has
\(F|_{X(\mathbf T)}=qw,\; T=\mathbf T^F,\; d=\operatorname{ord}_\ell(q).\) The mixed comparison for \((\chi,\psi)\) is the \hyperref[eq:triple]{relation \(\succeq_c\)}.

\begin{proposition}[Split principal series]\label{exc:e7-split}
\leavevmode\hypertarget{work-E7T153}{}
Given \(\ell\mid q-1\), we let \(TU_0\) be a split Borel, \(M=\N_G(T)\) and \(P\in\Syl_\ell(M)\).
Then, the split principal series \(\bigcup_{\theta\in\Irr(T)}\mathcal E(G,T,\theta)\) admits an equivariant bijection to \(\Irr(M)\).
The bijection restricts to \(\Irr_{\ell'}(G)\to\Irr_{\ell'}(M)\) and satisfies \((\chi,\psi)\succeq_c\) on these sets.
\end{proposition}
\begin{proof}
Put \(K=\Q^{\mathrm{ab}}\) and \(e=|U_0|^{-1}\sum_{u\in U_0}u\).
Given a simple root \(\alpha_j\), let \(n_j\) be its pinned Tits lift and \(a_j=qen_je\).
Also, write \(e_\theta\) for the idempotent of \(\theta\in\Irr(T)\). Put \(d_j(\theta)=1\) or \(i\) according as \(\theta(\alpha_j^\vee(-1))=1\) or \(-1\).
If \(v_\ell(q-1)>0\), the generators from \(\theta\) to \(s_j\theta\) are \(d_j(\theta)^{-1}n_je_\theta\) in \(K[M]\) and \(d_j(\theta)^{-1}q^{-1/2}a_je_\theta\) in \(eK[G]e\).
In a reduced word for \(w\), the factors \(d_j\) correspond to the inversion set \(\operatorname{Inv}(w)\) at \(\theta\). Thus, the generators \(d_j(\theta)^{-1}n_je_\theta\) satisfy braid relations and have square \(e_\theta\) along \(s_j^2\). The normalized global generators \(d_j(\theta)^{-1}q^{-1/2}a_je_\theta\) satisfy braid relations. For their squares, \(a_j^2=q\alpha_j^\vee(-1)e+\bigl(\sum_{a\in\F_q^\times}\alpha_j^\vee(a)\bigr)a_j\).
On \(e_\theta\), the coroot sum is \(0\) if \(\theta\circ\alpha_j^\vee\ne1\), and \(q-1\) otherwise.
Thus, for \(\theta\circ\alpha_j^\vee=1\), the normalized generator \(b_j\) satisfies \(b_j^2=e_\theta+(v-v^{-1})b_j\).
Given \(\theta\circ\alpha_j^\vee\ne1\), the square at the source is \(e_\theta\).
Consequently, the Bruhat bases for \(eK[G]e\) and \(K[M]\) give monodromic Hecke algebras at \(v=\sqrt q\) and \(v=1\).

Let \(R_\theta=\{\alpha:\theta\circ\alpha^\vee=1\}\) with the induced positive roots \(R_\theta^+\).
In the decomposition of \citeby[\S1.2(e)--(g)]{ExcLusCells}, an arrow \(w:\theta\to w\theta\) is \(cu\), with \(u\in W(R_\theta)\) and \(cR_\theta^+=R_{w\theta}^+\).
The normalized \(c\)-basis multiplies by the rule \(c_2c_1\) and acts on \(H_v(W(R_\theta))\) by based isomorphisms \citebyparen[\S\S3.13 and 4.2--4.6]{LusztigYun}.
Thus, on \(H_v(W(R_\theta))\), we fix \(\phi_1^{-1}\phi_v\) through the asymptotic algebra \(J(W(R_\theta))\).
The specialized maps \(\phi_v\) are defined over \(K\) and natural for based isomorphisms of \(W(R_\theta)\).
Thus, \(\phi_v\) is an isomorphism for \(v=1,\sqrt q\) by \citeby[Remark~20.1(e)]{ExcLusParameters}, since \(H_v(W(R_\theta))\) is semisimple at \(v=1,\sqrt q\).
Thus, extend the inverse map \(\phi_v^{-1}\phi_1\) by the identity on the \(c\)-basis, including for a disconnected stabilizer \(W_\theta\).

Since \(q\equiv1\pmod\ell\), the scalar \(\sqrt q\) is fixed by \(\mathcal H_\ell\) by \citeby[Lemma~2.2]{RSST}.
If \(\sigma(i)=-i\), the normalization at \(w\) changes by \(\theta((\rho^\vee-w^{-1}\rho^\vee)(-1))\).
Since \(c_w=\rho^\vee-w^{-1}\rho^\vee\) is integral and satisfies \(c_{uw}=c_w+w^{-1}c_u\), the sign \(\theta(c_w(-1))\) is multiplicative on \(w\)-arrows. On reflections of \(R_\theta\), we have that the sign is \(1\).
Similarly, \(t\in\widetilde T\) has scalar \(\theta(w^{-1}(t)t^{-1})\) at \(w\). The scalar is multiplicative and is \(1\) on reflections of \(R_\theta\).
Also, \(\phi\) fixes \(n_j\) and \(\theta\circ\alpha_j^\vee=1\) if and only if \(\theta^\phi\circ\alpha_j^\vee=1\).
Thus, \(\Theta:K[M]\to eK[G]e\) is equivariant for \(\mathcal H_\ell\), \(\widetilde T\) and \(\langle\phi\rangle\), with \(\Theta(t)=te\) for \(t\in T\).

By \textup{Proposition~\ref{exc:e7-graded-restriction}}, the projective models for \(\chi,\psi\) share the factor set \(\alpha\), functions \(\mu_{b,\sigma}\) and central scalars.
By \citeby[Theorem~6.2]{SF}, \(P\in\Syl_\ell(G)\) and \(\N_G(P)\le M\).
Put \(A=\widetilde G\rtimes\langle\phi\rangle\) for the regular overgroup \(\widetilde G\) with pinned field group \(\langle\phi\rangle\).
Since \(\widetilde G=G\widetilde T\) by Lang's theorem, \(A=G\N_A(T)\).
Given \(a=gb\in\N_A(P)\) with \(b\in\N_A(T)\), \(P^g=P^{b^{-1}}\) lies in \(\Syl_\ell(M)\).
Thus, there is \(m\in M\) with \(P^g=P^m\), so \(gm^{-1}\in\N_G(P)\le M\) and \(a\in\N_A(T)\).

\hypertarget{work-E7T154}{}
For a simple module \(V_\chi\) matched to \(\psi\), its local model is \(V_\chi^{U_0}\).
The weights of \(V_\chi^{U_0}\) form one \(W\)-orbit, and the invertible operators for \(w\in W\) give equal dimensions.
The multiplicity at \(\theta\) is \(m=\langle\operatorname{Ind}_{TU_0}^G\theta,\chi\rangle\). Hence, \(\psi(1)=[W:W_\theta]m\).
By the Howlett--Lehrer parametrization in \citeby[(2)]{SF}, \(m=\eta(1)\) for the relative Weyl character \(\eta\).
Thus, \(\psi(1)=[W:W_\theta]\eta(1)\) is the degree in \citeby[Proposition~6.1 and Theorem~6.2]{SF}. Consequently, \(\chi(1)\) and \(\psi(1)\) are prime to \(\ell\) simultaneously for all \(v_\ell(q-1)>0\), including \(\ell=3,5,7\).
\end{proof}

\begin{lemma}[Degrees in \texorpdfstring{\(\operatorname{SL}_n\)}{SL(n)}]
\label{exc:split-linear-cut}
Let \(X=\mathrm{SL}_n(q)\), let \(U\) be upper unitriangular and let \(\ell\) be an odd prime dividing \(q-1\).
Then, every irreducible \(X\)-module \(V\) of \(\ell'\)-degree has \(V^U\ne0\).
If \(V^U\ne0\), then
\((\dim V)_\ell=(\dim V^U)_\ell.\)
\end{lemma}
\begin{proof}
Take an irreducible \(\mathrm{GL}_n(q)\)-module \(\widetilde V\) over \(V\).
By \hyperref[lem:detfiber]{the cyclic-quotient formulas}, \(\widetilde V|_X\) is multiplicity free with \(t=|\{\nu:\widetilde V\otimes(\nu\circ\det)\simeq\widetilde V\}|\) constituents, where \(\nu\in\Irr(\F_q^\times)\).
If \(\ell\nmid\dim V\) and \(n\ge3\), Lemma~\ref{lin:splitparents} places \(\widetilde V\) in the split principal series.
If \(n=2\), each determinant twist fixing \(\widetilde V\) has \(\nu^2=1\) by the central character.
Thus, \(t\mid2\), and \(\ell\nmid\dim\widetilde V\) when \(\ell\nmid\dim V\).
By \citeby{Green}, a nonsplit parent in rank \(2\) has degree \(q-1\).
Hence, if \(\ell\nmid\dim V\), \(\widetilde V\) lies in split principal series.

If \(\widetilde V\) belongs to \(\mathcal E(\mathrm{GL}_n(q),T,\theta)\), its colour partitions are \(\lambda_i\vdash m_i\).
The \(W\)-operators act transitively on the \(T\)-weights of \(\widetilde V^U\).
The multiplicity at a weight is \(\prod_i f^{\lambda_i}\), with \(f^{\lambda_i}=\chi_{\lambda_i}(1)\) for \(\mathfrak S_{m_i}\).
Thus, \(\dim\widetilde V^U=(n!/\prod_i m_i!)\prod_i f^{\lambda_i}\), and \((\dim\widetilde V^U)_\ell=(\dim\widetilde V)_\ell\).
The diagonal torus of \(\mathrm{GL}_n(q)\) conjugates the constituents of \(\widetilde V|_X\) transitively and normalizes \(U\).
Consequently, \(\dim V^U=\dim\widetilde V^U/t\) and \(\dim V=\dim\widetilde V/t\).
Conversely, \(V^U\ne0\) implies \(\widetilde V^U\ne0\). Hence, \(\widetilde V\) lies in \(\mathcal E(\mathrm{GL}_n(q),T,\theta)\) for some \(\theta\).
\end{proof}

\begin{theorem}[Split groups]\label{exc:split-pinned-triple}
Let \(S\) be simple of split type \(A_m\) with \(m\ge1\), \(B_m,C_m\) with \(m\ge3\), \(C_2\) with \(q\) odd, \(D_m\) with \(m\ge4\), or \(E_6,E_7,E_8\).
Given any odd prime \(\ell\mid\gcd(q-1,|S|)\), the universal cover of \(S\) satisfies \(\imn(S,\ell)\).
\(M=N_X(\mathbf T)\) for a split maximal torus \(\mathbf T\) of the universal cover \(X\), when \(X=\mathbf X^F\) and \(N_X(P)\le M\).
\end{theorem}
\begin{proof}
Let \(X=\mathbf X^F\), with split simply connected \(\mathbf X\) and pinned Borel \(\mathbf T\mathbf U\).
By \citeby[Lemma~4.1(2),(4)]{RSF}, \(\imn(S,\ell)\) holds for the exceptional covers of \(S\) and the nongeneric \(N_X(P)\). Otherwise, \(X\) is the universal cover. Put \(T=\mathbf T^F\), \(U=\mathbf U^F\), \(M=N_X(\mathbf T)\) and \(e=|U|^{-1}\sum_{u\in U}u\).
Each simple root group \(U_{\alpha_j}\) has order \(q\), including for short \(\alpha_j\).
Thus, the relation for \(a_j^2\) and the \(W\)-braid relations from \textup{Proposition~\ref{exc:e7-split}} give \(v=\sqrt q\) on each neutral simple reflection \(s_j\).
Consequently, the maps \(\phi_v^{-1}\phi_1\) give \(\Theta:\mathbb Q^{\rm ab}[M]\xrightarrow{\sim} e\mathbb Q^{\rm ab}[X]e\).
A pinned diagram automorphism \(\gamma\) acts by \((n_j,\theta)\mapsto (n_{\gamma j},\gamma\theta)\), and \(d_{\gamma j}(\gamma\theta)=d_j(\theta)\).
Since \(\gamma R_\theta^+=R_{\gamma\theta}^+\), the map on \(H_v(W(R_\theta))\) is based. Consequently, \(\Theta\) is equivariant for \(\gamma\), including triality on \(D_4\).

Given \(X\) of type \(B,C,D,E\), the local degree is \([W:W_\theta]\dim(e_\theta V^U)\).
The relative Weyl degree is \(\dim(e_\theta V^U)\) in \citeby[(2) and Theorem~6.2]{SF}. Thus, for \(P\in\Syl_\ell(X)\) in \(M\), the cited theorem gives that \(\ell\nmid\chi(1)\) if and only if \(\ell\nmid\psi(1)\) and \(N_X(P)\le M<X\).
Given \(X\) of type \(A\), the local model is \(V^U\). Hence, \textup{Lemma~\ref{exc:split-linear-cut}} gives the cut at \(\ell'\)-degree in both directions. Also, \(N_X(P)\le M<X\) by \citeby[Theorem~5.14]{SpinMa} in these cases.

Next, embed \(\mathbf X\) regularly into \(\widetilde{\mathbf X}\) with split connected centre \(\mathbf Z\).
In the central product with \(\mathbf X\), set \(\mathbf Z=(\mathbb G_m)^{\operatorname{rk}(\mathbf X)}\) with coordinate \(j\) for the weight \(\varpi_j\). Then, embed \(Z(\mathbf X)\) into \(\mathbf Z\) by the \(\varpi_j\).
Since the \(\varpi_j\) generate \(X(Z(\mathbf X))\) and \(\gamma\) permutes the \(\varpi_j\), the inclusion is equivariant for each \(\gamma\).
For the pinned diagram group \(\Delta\), we set \(E=\langle\phi,\Delta\rangle\). Put \(A=\widetilde{\mathbf X}^F\rtimes E\), \(B=N_A(\mathbf T)\) and \(Z=\mathbf Z^F\).
By \citeby[Theorem~2.5.12]{GLS3}, \(A\) induces \(\Aut(X)\) via \(X,\widetilde{\mathbf T}^F,\langle\phi\rangle\) and \(\Delta\).
Indeed, \(\widetilde{\mathbf X}^F\) maps onto \(\mathbf X_{\mathrm{ad}}^F\) by Lang's theorem for \(\mathbf Z\).
If \(h\delta\in C_A(X)\), it normalizes \(U\) and the opposite subgroup \(U^-\). Thus, \(h\in\widetilde{\mathbf T}^F\) and \(\delta\) fixes each simple \(\alpha\).
On \(U_\alpha\), the action is \(a\mapsto ca^{r^j}\) on \(\F_q\).
Thus, evaluation at \(1\) gives \(c=1\). At a field generator \(a_0\), the identity \(a_0^{r^j}=a_0\) gives that \(\phi^j\) is trivial on \(\F_q\).
Consequently, \(\alpha(h)=1\) for every simple \(\alpha\) and \(C_A(X)=Z\).

Since \(A=XB\), the quotient \(B/M\) has representatives \(d\in\widetilde{\mathbf T}^F E\) with \(U^d=U\).
The representative defect \(d_xd_y d_{xy}^{-1}\) lies in \(T\), and \(\Theta(t)=te\). \(\Theta\) is equivariant for \(\widetilde{\mathbf T}^F E\).
Thus, for \(E\) the graded isomorphism is \(\Theta'\) of \textup{Proposition~\ref{exc:e7-graded-restriction}}, also for \(\Delta=\mathfrak S_3\).
By \citeby[Corollary~1.2]{NSV}, take the local model \(\mathcal P'\) over \(\Q^{\rm ab}\) with root of unity factor set \(\alpha\).
Consequently, the graded equivalence gives \(\mathcal P\) with factor set \(\alpha\) on \(B_\psi/M\) and the same \(\mu_{b,\sigma}\).
Given \(z\in Z\), the map \(z\mapsto ze\) gives the same scalar \(\lambda(z)\), including for \(z\in Z\cap X\).

Given \(b\in B\), \(P^b\in\Syl_\ell(M)\). Thus, \(b\) can be multiplied by an \(m\in M\) so that \(bm\in N_A(P)\).
Conversely, for \(a=xb\in N_A(P)\), choose \(m\in M\) with \(bm\in N_A(P)\). Then, \(xm^{-1}\in N_X(P)\le M\).
Consequently, \(N_A(P)\le B\) and \(B=M N_A(P)\).
Choose a normalized section \(s:\Aut(X)_P\to N_A(P)\) of \(N_A(P)\to\Aut(X)_P\).
Then, the two projective models are \(\mathcal P(xs(\delta))\) and \(\mathcal P'(ms(\delta))\) on \(A_\chi\) and \(B_\psi\).
The defect of \(s\) is \(z=s(\delta)s(\epsilon)s(\delta\epsilon)^{-1}\in Z\).
Given a lift \(y\) in the inertia, the value at \(zy\) differs from that at \(y\) by \(\lambda(z)/\alpha(\bar z,\bar y)\), where \(\bar z,\bar y\) are quotient degrees.
Since \(z\) has finite order and \(\alpha(\bar z,\bar y)\) is a root of unity, \(\lambda(z)/\alpha(\bar z,\bar y)\) is a root of unity in \(\Q^{\rm ab}\). Similarly, evaluation at \(s(\eta)s(\delta)s(\eta)^{-1}\) compares conjugation by \(\eta\) with evaluation on the section \(s\).
Thus, for \((\eta,\sigma)\) in the mixed stabilizer, the scalar and its \(\sigma\)-transform coincide on \(\mathcal P,\mathcal P'\). An extra \(m\in M\) acts by \(\mathcal P(m)\) or \(\mathcal P'(m)\), with quotient degree \(1\).
If \((x,\delta)\) centralizes \(X\), then \(x\in N_X(P)\) and \(xs(\delta)\in Z\), so the scalar for \(xs(\delta)\) is \(\lambda(xs(\delta))\) on both models.
Consequently, \((\chi,\psi)\succeq_c\) on the full \(\mathcal H_\ell\)-orbit stabilizer.
\end{proof}

\begin{proposition}[Unitary factors]\label{exc:e7-negative}
\leavevmode\hypertarget{work-E7T155}{}
Let \(q\) be odd and let \(\ell\) be an odd prime dividing \(q+1\).
Mark \(\mathbf T\) by \(-q\).
Suppose that \(s\in T^*\) has \(C_{\mathbf G^*}(s)=\mathbf K^*\) a proper Levi with roots
\(R=\prod_i A_{m_i-1}.\)
The correspondence \(\chi\leftrightarrow\psi\) on the series of \(s\) has equal \(\ell\)-parts of the degrees and satisfies \((\chi,\psi)\succeq_c\) on \(N_G(\mathbf T)\). For \(\ell\nmid\chi(1)\), the mixed comparison holds on \(\N_G(P)\).
\end{proposition}
\begin{proof}
Let \(K=\mathbf K^F\), let \(\kappa_s\in\Irr(K/K')\) be dual to \(s\),
and put \(\theta=\kappa_s|_T\).
Put \(W_R=\prod_i S_{m_i}\), and pair the unitary partition
\(\lambda_i\vdash m_i\) with its Specht label \(\eta_i\).
Proposition~\ref{exc:e7-unitary-parents}, applied to the central label
on \(K\), gives the full comparison on \(G,N_G(\mathbf T)\) for all \(f\).
For later use, \(-I\) inverts \(s\) and induces inner opposition on
\(W_R\), so both base characters are real.
Every regular lift \(\widetilde s\) is fixed by \(W_R\).
Thus its nontrivial central translates have distinct Weyl orbits,
the global and local regular parents restrict irreducibly, and a
corrected mixed return gives the same diagonal twist on both parents.

Suppose that the field inertia \(C_m\) has odd order. Let \(D_0\) be the Sylow \(2\)-subgroup of the cyclic diagonal quotient \(D_{\rm diag}\).
Since \(C_m\) centralizes \(D_0\), the inertia quotient over \(D_0\) is \(D_0\times C_m\).
Since a translation on \(\Irr(D_0)\) has \(2\)-power order, \(C_m\) fixes each diagonal extension \(\widetilde\chi\) and \(\widetilde\psi\). On the preimages of \(C_m\), \citeby[Lemma~2.1]{NTRationalClasses} gives the unique real extensions of \(\chi,\psi\). Consequently, the common lift \(\widetilde s\) gives equal twists on \(D_0\), and uniqueness gives equal twists on \(C_m\). For \(z'\in Z(\widetilde G)\), the common scalar is
\(\widetilde\theta(z')\), where \(\widetilde\theta\) is dual to \(\widetilde s\).

It remains to compare degrees and, at small primes, replace the
torus normalizer by the Sylow normalizer.

\hypertarget{work-E7T159}{}
Put \(n=\sum_i(m_i-1)\). The \(r'\)-order of \(C_{G^*}(s)\) has torus factor \((q+1)^{7-n}\) and semisimple factors \(\prod_i\prod_{j=2}^{m_i}|(-q)^j-1|\).
By \citeby[Lemma~2.3]{EnguehardMichel}, the connected factors have equal
\(F\)-fixed orders under central isogeny.
At \(|(-q)^j-1|\), the valuation is \(v_\ell(q+1)+v_\ell(j)\). Thus, \(v_\ell([G^*:C_{G^*}(s)])=v_\ell([W:W_R])\).
In the unitary hook formula for \(\lambda_i\), the denominator factor for a hook \(h\) contributes \(v_\ell(q+1)+v_\ell(h)\). Hence, \(v_\ell(\chi(1))=v_\ell([W:W_R]\prod_i f^{\lambda_i})=v_\ell(\psi(1))\), with \(f^{\lambda_i}\) the Specht degree.
If \(\ell>7\), \(P=T_\ell\) is characteristic in \(T\). By \citeby[Theorem~5.14]{SpinMa}, \(N_G(P)\le N_G(\mathbf T)\), so \(N_G(P)=N_G(\mathbf T)\) and \(v_\ell(\chi(1))=v_\ell(\psi(1))=0\).

\hypertarget{work-E7T160}{}
Let \(\ell\in\{3,5,7\}\). Next, we write \(M=N_G(P)\), \(Q\in\Syl_\ell(W)\) for the image of \(P\) and \(T_*=T\cap M\).
By \textup{Lemma~\ref{exc:e7-scalar-support}}, \(M/T_*=N_W(Q)\) and \(T_*=T_\ell C_{T_{\ell'}}(Q)\), and \(\theta\mapsto\theta|_{T_*}\) distinguishes the \(Q\)-fixed weights. Thus, only \(W_R\) containing a conjugate of \(Q\) contributes. After conjugation, assume that \(Q\le W_R\).
Let \(I=M_{\theta_*}\) for \(\theta_*=\theta|_{T_*}\).
Then, \(I/T_*=N_{W_R}(Q)\), and \(I\le K\), so \(\kappa_s|_I\) extends \(\theta_*\).

If \(\ell=3\), then \(m_i\le7\) and \(v_3(m_i!)=\lfloor m_i/3\rfloor\le(m_i-1)/2\).
Since \(n\le6\), it follows that \(v_3(|W_R|)\le3<4=v_3(|W|)\), so no proper \(R\) contributes.
If \(\ell=5,7\), exactly one factor \(S_b\) has \(\ell\le b<2\ell\).
Its type \(A_{b-1}\) has rank at least \(4\), so this type occurs with multiplicity \(1\) in \(R\), with opposition of order \(2\). Therefore, the diagram sign gives odd \(m\).
The normalizer \(N_{S_b}(Q)\) is \(\operatorname{AGL}_1(\ell)\times S_{b-\ell}\).
By the hook formula, the \(\ell'\)-partitions of \(b\) have \(\ell\)-weight \(1\). Thus, the core \(\lambda_{(\ell)}\) gives the \(S_{b-\ell}\)-label. The runner \(i\in\{0,\ldots,\ell-1\}\) gives an affine label \(\nu_i\) by a fixed bijection. On \(\operatorname{AGL}_1(\ell)\), we inflate \(\Irr(C_{\ell-1})\) to obtain linear characters over \(\Q(\mu_{\ell-1})\).
The unique nonlinear character \(\nu\) is the permutation character on \(\mathbb F_\ell\) minus \(1\).
Thus, the affine labels are \(\mathcal H_\ell\)-fixed. A correction that normalizes \(Q\) acts on \(S_b\) by a permutation in \(N_{S_b}(Q)\). On equal factors \(S_c\) with \(c<b\), take the rational Specht model for \(\lambda\).
Next, for the twist comparison, put \(\mu_0=\operatorname{Ind}_I^M(\kappa_s|_I)\).
A lift of \(-I\) in \(M\) gives \(\overline{\mu_0}=\mu_0\).
The regular parent \(\widetilde\mu_0\) is for the global lift \(\widetilde s\). Indeed, \(Q\le W_R\) fixes the corresponding weight \(\widetilde\theta\), and restriction to \(\widetilde T_\ell C_{\widetilde T_{\ell'}}(Q)\) distinguishes the \(Q\)-fixed weights \(\widetilde\theta\) by \citeby[Theorem~4.34]{IsaacsFGT}. By \citeby[Corollary~3.28]{IsaacsFGT}, a diagonal \(2\)-coset has a representative in \(C_{\widetilde T_2}(Q)\), so the representative centralizes \(\widehat Q\).
Thus, \(\widetilde\mu_0|_M=\mu_0\) by Clifford induction. The character \(\widetilde\mu_0\) has the diagonal twist of \(\widetilde\chi\).
On \(C_m\), choose the unique real extension \(\widehat\mu_0\), even if the field stabilizer of \(\mu_0\) strictly contains \(C_m\).
Since the induced weights from \(\theta_*\) are distinct, \(V_{\theta_*}\) has dimension \(1\).
Consequently, the action on \(V_{\theta_*}\) under \(I\)'s extended inertia has mixed twist \(\mu^{\mu_0}_{b,\sigma}\).

We tensor \(V_{\theta_*}\) with the Weyl model \(V_\eta\). On \(A_{c-1}\) for \(c\ge3\), take the inner permutation of \(S_c\), with its operator from \(N_{S_b}(Q)\) when \(c=b\).
On equal components \(R_j\), take tensor permutations. On an \(A_1\) factor with root \(\alpha\), choose the sign of \(\alpha\mapsto\pm\alpha'\).
Thus, the operators on \(V_\eta\) satisfy the signed permutation law on \(R\).
The operator of \(-I\) is the sign \(h\) from the \(A_1\)-factors.
The marked lift \(U\) fixes the Sylow lift \(\widehat Q\) in the Tits group \(\widehat W\). Meanwhile, the torus corrections in \(\widetilde T\) act by \(1\) on \(V_\eta\), including the diagonal representatives. Next, for \(U^i\), we multiply by \(a_0^i\) with \(a_0\in\mu_{2f_2}\) and \(a_0^f=h^{-1}\), to impose \(U^f=n_0^{-1}\).
Since coefficient stabilizers fix \(a_0\) and the matrices on \(V_\eta\), induction from the extended stabilizer of \((\theta_*,\eta)\) restricts to \(\psi\).
Consequently, \(\mu^\psi_{b,\sigma}=\mu^{\mu_0}_{b,\sigma}=\mu^\chi_{b,\sigma}\).
\end{proof}

\begin{proposition}[Disconnected centralizers]\label{exc:e7-negdisc}
\leavevmode\hypertarget{work-E7T161}{}
In the torus marked by \(-q\), suppose that \(q=r^f\) is odd, \(f\) is even and \(\Cen_{\mathbf G^*}(s)\) is disconnected.
Write \(s=ty\) with \(t\) the \(2\)-part and \(y\ne1\) of odd order.
Then, \(\Cen_{\mathbf G^*}(s)\le\mathbf K^*=\Cen_{\mathbf G^*}(y)\), where \(\mathbf K^*\) is a proper classical Levi. \([G:K]_{r'}\) and \([W:W(\mathbf K^*)]\) have equal \(\ell\)-parts.
\end{proposition}
\begin{proof}
Since \((q+1)_2=2\) and \(3\nmid q+1\), \(\gcd(|y|,6)=1\).
The odd order lift \(y_0\) is unique. Thus, each \(g_0\) of \(g\in\Cen(y)\) centralizes \(y_0\).
Thus, \(\Cen(y)\) is connected by Steinberg's theorem, and \(t\ne1\) has order \(2\).
Put \(\mathbf L^*=\Cen_{\mathbf G^*}(\Z(\Cen(y))^\circ)\).
The roots \(\alpha(y)=1\) have full rank on each \(\mathbf L_i^*\) of \(\mathbf L^*\). Thus, the projection \(y_i\) to \(\mathbf L_i^*\) lies at a vertex \(v_i\) of the alcove, with \(|y_i|\) dividing its highest root mark \(a_i\).
Since \(a_i\) has prime factors only in \(\{2,3\}\), each \(y_i=1\).
Consequently, \(\Cen(y)=\mathbf L^*=\mathbf K^*\) is proper since \(y\ne1\) and \(Z(\mathbf G^*)=1\).
Whenever a corrected return \(a\) has \(\langle s^a\rangle=\langle s\rangle\), we have \(\langle y^a\rangle=\langle y\rangle\) and \((\mathbf K^*)^a=\mathbf K^*\).

Given a lift \(s_0\) of \(s\), the centralizer \(C_{\mathbf G^*_{\rm sc}}(s_0)\) is connected. Thus, a representative \(g\) of a nonidentity component of \(\Cen(s)\) satisfies \(g_0s_0g_0^{-1}=zs_0\) for its lift \(g_0\).
In particular, \([g_0,s_0]=z\), the central involution.
Since \(g_0,s_0\) lie over \(\mathbf K^*\), \(z\in[\mathbf K^*_{\rm sc},\mathbf K^*_{\rm sc}]\), where \(\mathbf K^*_{\rm sc}\) is the preimage. For standard \(\mathbf K^*\) with nodes \(J\), the derived cocharacter lattice is \(\sum_{j\in J}\mathbb Z\alpha_j^\vee\).
In Bourbaki numbering, \(2\omega_7^\vee=\sum_j c_j\alpha_j^\vee\) with \((c_1,\ldots,c_7)=(2,3,4,6,5,4,3)\), by the Cartan matrix of \(E_7\). Thus, \(2,5,7\in J\). The standard \(E_6\) subdiagram has nodes \(1,\dots,6\), so \(\mathbf K^*\) is a classical Levi. The weight \(\theta\) has inertia quotient \(W_\theta\) lies in \(W(\mathbf K^*)\), so induction from \(N_K(\mathbf T)\) multiplies degrees by \([W:W(\mathbf K^*)]\).
The global multiplier is \([G:K]_{r'}\) by signed induction from \(K\) \citebyparen[Theorem~3.3.12]{GeckMalle}.
In the scalar marking, a degree \(j\) contributes \(|(-q)^j-1|\) because the invariant \(p_j\) has opposition sign \((-1)^j\). Each central dimension contributes \(q+1\).
Since the ranks of \(\mathbf K^*\) and \(\mathbf G^*\) agree, the valuation \(v_\ell(|(-q)^j-1|)=v_\ell(q+1)+v_\ell(j)\) gives \(v_\ell([G:K]_{r'})=v_\ell([W:W(\mathbf K^*)])\).
If \(v_\ell([G:K]_{r'})>0\), then the induced characters have \(\ell\mid\chi(1),\psi(1)\).
If it is zero, multiplication by \(\kappa_y^{-1}\) in \(K\) reduces \(s=ty\) to \(t\).
For \((\chi,\psi)\succeq_c\), we also compare the extensions on \(K\) and on its marked torus normalizer \(N_K(\mathbf T)\).
\end{proof}


\subsectionanchor{exc:e7-negative-levis}

\begin{lemma}[The minimal Levi]
\label{exc:e7-negative-minimal}
Let \(G=E_{7,\mathrm{sc}}(q)\) with \(q=r^f\) odd, and mark the torus \(\mathbf T\) by \(-q\).
Take an odd prime \(\ell>7\) dividing \(q+1\) and \(s\in T^*\) with disconnected \(C_{\mathbf G^*}(s)\).
By {\rm Lemma~\ref{exc:e7-scalar-support}}, \(P=T_\ell\) is Sylow, \(N_G(P)=N_G(\mathbf T)\), with a rational representative \(n_w\) for every \(w\in W\).
For the full stabilizer \(W_s\) of \(s\) on \(\mathbf T^*\), we put
\(\mathbf A=((\mathbf T^*)^{W_s})^\circ\) and \(\mathbf L^*=\Cen_{\mathbf G^*}(\mathbf A)\).
Then, \(\mathbf L^*\) is the minimal Levi containing \(C_{\mathbf G^*}(s)\).
If \(\mathbf L^*\) is proper, its nodes \(J\) contain \(2,5,7\).
If \(\mathbf L^*\) has a factor \(D_j\), the Levi type is \(D_6,D_5A_1\) or \(D_4A_1\).
In types \(D_5A_1,D_4A_1\), the orthogonal projection \(g\) has eigenvalues \(1,-1\), both occurring. Its \(A_1\)-projection in \(\operatorname{PGL}_2\) is an involution.
\end{lemma}
\begin{proof}
The roots \(\alpha(s)=1\) give \(((\mathbf T^*)^{W_s^\circ})^\circ=Z(C_{\mathbf G^*}(s)^\circ)^\circ\), where \(W_s^\circ=\langle s_\alpha:\alpha(s)=1\rangle\).
Each component of \(C_{\mathbf G^*}(s)\) has a representative in \(N_{\mathbf G^*}(\mathbf T^*)\). Consequently, \(\mathbf A=Z(C_{\mathbf G^*}(s))^\circ\), so \(\mathbf L^*\) is minimal by Section~\ref{exc:levi}. Thus, for \(W_s\), the fixed space in \(Y(\mathbf T^*)\otimes\Q\) is spanned by \(Y(\mathbf A)\) and misses the semisimple span of \(\mathbf L^*\).
For \(g\in\mathbf G^*\) and \(\gcd(j,|s|)=1\), the Levi for \(gs^jg^{-1}\) is \(g\mathbf L^*g^{-1}\).

As for \(s_0\) in \textup{Proposition~\ref{exc:e7-negdisc}}, a lift \(x\) of a nonidentity component representative satisfies \([x,s_0]=z\) for a lift \(s_0\) of \(s\).
Thus, \(z\) belongs to the derived group above \(\mathbf L^*\), and the support of \(2\omega_7^\vee\bmod2\) gives the nodes \(2,5,7\).
A \(D_j\)-factor also contains the trivalent node \(4\) and its neighbors \(2,3,5\).
Consequently, the proper diagrams with \(D_j\) are \(\{2,3,4,5,7\}\) and its extensions by \(1\) or \(6\). The \(E_6\) diagram has nodes \(1,\dots,6\).

Given \(D_jA_1\), \(z=(k,-I)\), where \(\langle k\rangle=\ker(\operatorname{Spin}(V)\to\operatorname{SO}(V))\) has order \(2\). Also, both fork ends of \(D_j\) are fixed by the Frobenius marking \(-q\). Thus, the representative of \(x\) on \(V\) centralizes \(g\) on \(V\), while its lift to \(\operatorname{Spin}(V)\) has commutator \(k\).
Given a reciprocal eigenvalue pair \(\{u,u^{-1}\}\) with \(u^2\ne1\), the corresponding linear factor of \(C_{\operatorname{SO}(V)}(g)\) has a scalar cocharacter \(\nu\).
The full natural centralizer fixes \(\nu\). Hence, \(W_s\) fixes \(\nu\) in the semisimple span of \(\mathbf L^*\), a contradiction.
If \(g=\pm I\), the centralizer is \(\operatorname{SO}(V)\) with connected preimage \(\operatorname{Spin}(V)\).
Consequently, the commutator map into \(\langle k\rangle\) is constant and equals \(1\).
Thus, the eigenspaces \(V_+,V_-\) for \(1,-1\) have nonzero even dimensions since \(g\in\operatorname{SO}(V)\).
On \(A_1\), the lifted element has eigenvalues \(u,u^{-1}\) with \(\{u,u^{-1}\}=\{-u,-u^{-1}\}\) because the commutator is \(-I\).
Therefore, \(u^2=-1\), and \(x\) acts on both \(D_j,A_1\).
\end{proof}

\begin{proposition}[\texorpdfstring{The Levi \(D_6\)}{The Levi D6}]
\label{exc:e7-negative-halfspin}
For a minimal Levi \(\mathbf L^*\) of type \(D_6\), the orthogonal projections have types \(\mathrm I(3,3),\mathrm Q(2,2),\mathrm U(6)\).
For \(\mathrm I(3,3)\) and \(\mathrm Q(2,2)\), the rational class on \(\mathbf H^*\) and the character of \(Z\) determine one rational \(\mathbf L^*\)-class.
For \(\mathrm U(6)\), the nontrivial character of \(Z\) selects the union on the \(\alpha\)-line.
\end{proposition}
\begin{proof}
The involution \(z\) is half spin on \(D_6\), since its odd coordinates contain node \(7\) while the kernel \(k\) on the natural module \(V\) has support at the \(D_6\) fork ends.
Thus, a representative \(x\) with commutator \(z\) acts on natural matrices by \(g\mapsto-g\).
If \(\{u,u^{-1}\}\) is a reciprocal pair distinct from \(\{1\},\{-1\},\{i,-i\}\), \(\{u,u^{-1}\}\ne\{-u,-u^{-1}\}\).
The nonidentity component \(w\) satisfies \(w^2\in W_s^\circ\), which fixes the scalar lines \(\Q\nu_+,\Q\nu_-\) of the two linear factors.
Hence, \(\nu_++w\nu_+\ne0\) is fixed by \(w\), contrary to \textup{Lemma~\ref{exc:e7-negative-minimal}}.
If \(\dim V_\pm=2a=2\), the two scalar lines of \(\operatorname{SO}_2\) give the same contradiction.
Thus, with \(6=2a+c\), sign spaces occur only at \((a,c)=(3,0),(2,2)\). If \(a=0\), all six plane coordinates are \(\pm i\).

Let \(H=(\mathbf L_{\rm der})^F\) and \(Z=(Z(\mathbf L)^\circ)^F\) in the primal Levi \(\mathbf L\). In the map \(\mathbf L^*\to\mathbf H^*\), the kernel \(Z(\mathbf L^*)^\circ\) is a torus, so conjugators in \(\mathbf H^{*F^*}\) lift to \(\mathbf L^{*F^*}\). If the projections to \(\mathbf H^*\) and the character on \(Z\) agree, the discrepancy lies in \(Z(\mathbf L^*)^\circ\cap(\mathbf L^*)_{\rm der}\).
The adjoint \(E_7\) Levi has connected centre, and \((\mathbf L^*)_{\rm der}\) is the quotient of \(\operatorname{Spin}_{12}\) by the half spin involution \(z\).
Consequently, the intersection has order \(2\), with generator the image of \(k\).
In the presence of \(V_+\) and \(V_-\), we choose \(v_+\in V_+\) and \(v_-\in V_-\) in opposite sign planes. The product \(s_{v_+}s_{v_-}\) has determinant \(1\) and normalizes the plane tori \(\mathbf T_\pm\). Its lift is proportional to \(v_+v_-\) by \citeby[\S24.i]{MilneClifford}.
Conjugation by a lift \(g_0\) of \(g\) fixes \(v_+\) and multiplies \(v_-\) by \(-1\). Thus, \([g_0,v_+v_-]=k\).
The element of \(W\) fixes \(Z(\mathbf L^*)^\circ\), and has a representative in \(N_{\mathbf L^*}(\mathbf T^*)^{F^*}\).
Consequently, the two translates by \(k\) are rationally conjugate in \(\mathbf L^*\), giving one class for \(\mathrm I(3,3)\) and \(\mathrm Q(2,2)\).

Given \(\mathrm U(6)\), the two \(\operatorname{SO}_{12}\)-orbits have distinct parities of \(|\{j:g_j=-i\}|\) on the six coordinates \(g_j=\pm i\).
Negation of all six \(g_j\) fixes the parity.
The centralizer \(C_{\operatorname{SO}_{12}}(g)\) is a connected linear group \(C\). Its preimage in \(\operatorname{Spin}_{12}\) contains the maximal torus \(\mathbf T_{\rm sc}^*\) and is connected.
Thus, for \(xgx^{-1}=-g\), the commutator \([x_0,g_0]\) depends only on the orbit of \(g\).
The diagram involution changes \(|\{j:g_j=-i\}|\bmod2\) and acts by \(z\mapsto kz\) on the half spin involution. Hence, \(z\) occurs in at most one \(\operatorname{SO}_{12}\)-orbit of \(g\).

For this \(\mathrm U(6)\)-orbit, we choose the full rank \(A_7\) torus model of \citeby[\S11]{FeitMS}.
Let \(\alpha=e_1-e_2\) be the root perpendicular to \(D_6\). Next, we let \(b\) be the projective element represented by \(\zeta I_8\) with \(\zeta^4=-1\).
Then, \(s(v)=b\alpha^\vee(v)\) for \(v^{q+1}=1\).
The Weyl element \(-Is_\alpha\) fixes \(s(v)\) and acts on lifts by \(s_0(v)\mapsto zs_0(v)\).
Given \(v\ne\pm1\), the six equal coordinates give \(A_5\), the two distinguished coordinates have ratio \(v^2\ne1\), and the four-coordinate roots \(\beta\) give \(\beta(s(v))\in\{-1,-v,-v^{-1}\}\) up to inversion. Thus, for \(\beta\notin A_5\) \(\beta(s(v))\ne1\). The component quotient \(W_{s(v)}/W(A_5)\) has order at most \(2\), so \(W_{s(v)}=W(A_5)\times\langle-Is_\alpha\rangle\), with fixed line spanned by \(\alpha\).
Conversely, every \(w\in W\) has a rational lift that normalizes \(\mathbf T^*\). Conjugators in \(\mathbf H^*\) lift to \(\mathbf L^*\) by Lang's theorem. Lifts of \(s_H\) differ in \(Z(\mathbf L^*)^\circ\) with primitive cocharacter \(\alpha^\vee\), since some root pairs to \(1\) with \(\alpha^\vee\).
The character of \(Z\) corresponds to \(\alpha(s(v))=v^2\).
Consequently, \(v^2\ne1\) gives the proper minimal Levi \(D_6\), whereas for \(v=\pm1\) the neutral subsystem exceeds \(A_5\).
When \(v,-v\) give a fixed character of \(Z\), the union includes both \(s(v),s(-v)\).
\end{proof}

\begin{proposition}[The product Levis]
\label{exc:e7-linked-signs}
Let \(f\) be odd and \(\mathbf L^*\) have type \(D_5A_1\) or \(D_4A_1\) as in {\rm Lemma~\ref{exc:e7-negative-minimal}}. Fix \(s_H\) up to rational conjugacy on \(\mathbf H^*\) and a character of \(Z\).
If one lift \(s\) has minimal Levi \(\mathbf L^*\), each lift of \((s_H,\kappa)\), with \(\kappa\) the character of \(Z\), has minimal Levi \(\mathbf L^*\).
On the orthogonal spaces \(V_\pm\) and the quadratic weight \(\theta_2\), the comparisons give \((\chi,\psi)\succeq_c\) on \(N_G(P)\) by induction from \(K,N_K(P)\).
\end{proposition}
\begin{proof}
After conjugacy in \(\mathbf H^*\), the two projections equal \(s_H\), so the lifts differ by \(c\in Z((\mathbf L^*)_{\rm der})\).
The cover of \((\mathbf L^*)_{\rm der}\) has kernel \(\langle(k,-I)\rangle\).
Thus, a representative of \(c\) belongs to \(Z(\operatorname{Spin}_{2j})\) alone. The sign on \(\mathrm{SL}_2\) is absorbed by multiplication by \((k,-I)\).
Translation by \(c\) fixes the set \(\{\alpha\in\Phi(\mathbf L^*):\alpha(s)=1\}\) and the component action in \(\mathbf L^*\). We check the other roots of \(\mathbf G^*\).

Embed \(D_5A_1\) in \(D_6A_1\). Next, in the natural \(D_6\) coordinates, take signs \(g_1,\ldots,g_5\) on the \(D_5\)-factor and \(t\) on the sixth plane. On the \(A_1\)-factor, choose \(u,u^{-1}\) with \(u^2=-1\).
Both signs occur among the \(g_i\). A central translation multiplies the five \(g_i\) by one sign and fixes \(t,u\).
The other \(D_6\)-roots have values \(t^{\pm1}g_i^{\pm1}\), so one has value \(1\) exactly when \(t=\pm1\).
The half spin weights of \(D_6\) times \(A_1\)-weights have squared values \((\prod_i g_i)t^{\pm1}u^{\pm2}=\pm t^{\pm1}\).
Thus, their neutrality also gives \(t=\pm1\). Consequently, absence of neutral roots beyond \(D_5A_1\) is independent of the lift \(s\).

For \(D_4A_1\), the perpendicular system to \(D_4\) is \(A_1^3\). One line belongs to \(\mathbf L^*\), and the other two span \(Z(\mathbf L^*)^\circ\).
Also, in each nonzero coset of \(D_4^\vee/D_4\), the roots project to eight minuscule \(D_4\)-weights and weights on two \(A_1\)-lines. The squared norm is \(1+\tfrac12+\tfrac12=2\).
The vector weights have both values \(1,-1\) on \(g\). Next, in a half spin weight \(\beta\), change signs in positions \(i,j\) with \(g_i=1,\ g_j=-1\). The new weight \(\beta'\) has the parity of \(\beta\) and satisfies \(\beta'(g)=-\beta(g)\).
Thus, the value set \(S_\lambda\) for each minuscule system \(\lambda\) satisfies \(S_\lambda=-S_\lambda\).
The translate by \(c\) multiplies each value in \(S_\lambda\) by a common sign \(\epsilon_\lambda\) and fixes the \(A_1\)-coordinates.
Hence, in each nonzero coset \(\lambda\), and on the other two \(A_1\)-lines, a root has value \(1\) on \(s\) exactly when one has value \(1\) on \(cs\).

The translate \(c\) lifts to the connected centre of \(\mathbf L^*_{\rm sc}\), so the commutator \([x,s_0]=z\) is the same for \(s,cs\). The component group of \(C_{\mathbf G^*}(s)\) has order at most \(2\). Since each root with \(\alpha(s)=1\) lies in \(\Phi(\mathbf L^*)\), \(W_s=W_s^\circ\cup xW_s^\circ\), writing \(x\) also for its Weyl action.
Consequently, \(W_s\), its fixed torus \(\mathbf A\) and the minimal Levi \(\mathbf L^*\) are constant on the lifts of \((s_H,\kappa)\).

Five negative planes give \(\operatorname{SO}_{10}^-(q)\), with ranks \((1,4)\) or \((2,3)\) up to swapping \(V_+,V_-\).
Four negative planes give \(\operatorname{SO}_8^+(q)\), with ranks \((1,3)\) or \((2,2)\).
For \((2,2)\), both \(V_\pm\) are split of dimension \(4\), with trivial marking cocycle in each \(W(D_2)\) since each inverts two planes in \(V_\pm\). Consequently, the comparison on the inverted \(D_4\) torus follows from \textup{Proposition~\ref{spind:four-identity-all}}.
For \((1,3)\), \textup{Proposition~\ref{spind:four-vector-all}} gives the comparison for \((V_+,V_-)\) with the marked \(A_1\)-line and its rational orientations.
The \(A_1\) source is the quadratic weight \(\theta_2\) on the nonsplit torus \(T_2\le\mathrm{SL}_2(q)\).
The two exceptional characters over \(\theta_2\) match its two linear extensions to \(N_{\mathrm{SL}_2(q)}(T_2)\) by \citeby[Theorem~4.2 and its proof]{Tapp}. The field size \(q=9\) cannot have \(\ell>7\) dividing \(q+1\).

Since \(D_j,A_1\) are nonisomorphic, choose \(\mathcal P_D\otimes\mathcal P_2\) on the induced automorphisms of \(H\).
We compose with the map \(E\to\operatorname{Aut}(H)\) from the external group \(E\) as in \citeby[\S\S2.5, 2.9]{NSV}.
The odd part \((K/H)_{2'}\) comes from \(Z(\mathbf L)^\circ\) by an isogeny \(f_Z\) with \(2\)-primary kernel. By \textup{Lemma~\ref{red:triples-above-normal}}, we obtain \((\chi,\psi)\succeq_c\) on \(K,L=N_K(P)\).
The common quotient of \(K,L\) imposes the relations on \(V_\pm\) with their chosen orientations and on \(Z\) for \((\chi,\psi)\).
The orbit on \(H\) and the scalar on \(Z\) agree for \(\chi,\psi\). Thus, all lifts of \((s_H,\kappa)\) have the comparison.
Any ambient conjugacy \(s\mapsto s'\) acts by \(\mathbf L^*(s)\mapsto \mathbf L^*(s')\).
Since \(C_{\mathbf G^*}(s)\le\mathbf L^*\), both inductions are indexed by \(N_{\mathbf G^*}(\mathbf L^*)^{F^*}\)-orbits on the lifts of \((s_H,\kappa)\).
\end{proof}

In \textup{Proposition~\ref{exc:e7-negdisc}}, the odd part \(y\) selects \(\mathbf K^*=C_{\mathbf G^*}(y)\) in place of the fixed torus \(\mathbf A\).
Given \(D_6,D_5A_1,D_4A_1\), we have that the central isogeny \(Z(\mathbf K)^\circ\to\mathbf K/\mathbf K_{\rm der}\) has \(2\)-primary kernel. Thus, \(Z_o=Z_{2'}\) maps isomorphically to \((K/H)_{2'}\). \(K=Z_o\times K_2\) for the preimage \(K_2\) of \((K/H)_2\), with \(Z_o,K_2\) invariant under the induced automorphisms of \(K\).
Also, \(P=(P\cap H)\times(Z_o)_\ell\).
Given a fixed projected involution \(t_H\), the odd part \(y\) is central and is detected by \(\kappa|_{Z_o}\).
Since \((q+1)_2=2\) for square \(q\), we deduce that the condition \(\kappa|_{Z_o}=1\) selects exactly the lifts \(t'\) of order \(2\).
By \textup{Lemma~\ref{red:triples-above-normal}}, both models agree on \(Z_o\). Multiplication by \(\kappa_y\) recovers the series of \(yt'\) by \textup{Lemma~\ref{exc:central-section-twist}}.

In type \(D_6\), the natural lift \(g\) either squares to \(1\) and has eigenspaces \(V_\pm\) of dimension \(6\), or squares to \(-I\) with a centralizer of type \(\mathrm U(6)\).
If \(g^2=1\), we choose the symbols \(\Lambda_\pm\) of rank \(3\) and their rational action on \(V_\pm\).
If \(g^2=-I\), we choose the series on \(\alpha\) from \textup{Proposition~\ref{exc:e7-negative-halfspin}}.
For \(D_5A_1,D_4A_1\), we have that the sources are \(\theta_2\) on \(T_2\) and the models on \(V_\pm\).
A rational Weyl correction from \(y\) to \(y^j\) is unique modulo \(W_y\). It pairs the Levi unions at \(y,y^j\).
Since \(C_{\mathbf G^*}(yt')=C_{\mathbf K^*}(t')\), the two inductions keep distinct \(W_y\)-orbits for fixed \(y\).
The models on \(T_2,V_\pm\) give the rational series \(\mathcal E(K,yt')\) and mixed functions \(\mu_{b,\sigma}\).

\subsectionanchor{exc:e7-negative-parents}
Let \(q=r^f\) be odd with \(f\) odd and \(\ell>7\) dividing \(q+1\).
In \textup{Lemma~\ref{exc:e7-negative-minimal}}, suppose that \(C_{\mathbf G^*}(s)\) is disconnected and \(\mathbf L^*(s)\) is a proper Levi with only \(A\)-factors.
On a factor where \(z\) maps to \(1\), the nonidentity component fixes each eigenspace \(V_a\) of the natural matrix \(g\). If several \(V_a\) occur, the scalar torus on \(\bigoplus_a V_a\) has a nonzero trace zero vector \(v\) fixed by \(W_s\). Hence, the projection of \(s\) is central.
On a factor where \(z\) projects to \(-1\), the eigenspaces occur in pairs \(V_a,V_{-a}\) with \(\dim V_a=\dim V_{-a}\).
Given two pairs \(V_{\pm a},V_{\pm b}\), we choose scalars \(c_a,c_b\) giving a nonzero trace zero vector \(v\) fixed by \(W_s\).
Thus, each factor with projection \(-1\) has one pair \(V_a,V_{-a}\). The diagonal torus \(\mathbf T_i\) has unitary marking, and \(H=\prod_i\mathrm{SU}_{n_i}(q)\) equals \(\mathbf H^F\) for the simply connected derived group \(\mathbf H\).

\begin{proposition}[Unitary Levi comparisons]
\label{exc:e7-unitary-parents}
Let \(q=r^f\) be an odd prime power, let \(\ell\) be an odd prime divisor of \(q+1\), and let
\(\mathbf L\) be a marked Levi of \(\mathbf G\) whose derived factors
have unitary type \(A\), with regular unitary covers of dimensions at most \(7\).
Suppose that each lifted semisimple label is central or has opposite
eigenvalues \(a,-a\).
The unitary partition correspondence on these series gives a bijection
between the indicated characters of \(L\) and \(N_L=N_L(\mathbf T)\).
It preserves the full torus weight orbit and the character of \(Z(L)\),
and satisfies \(\succeq_c\) for the marked ambient actions.
If the full centralizer of the dual lift is contained in the regular
preimage of \(\mathbf L^*\), signed induction to \(G\) and Clifford
induction to \(N_G(\mathbf T)\) preserve this comparison, including the
constituents of regular parents. If \(\ell>7\), then \(N_G(\mathbf T)=N_G(P)\).
\end{proposition}
\begin{proof}
By \cite[Proposition~23.2]{MalleTesterman}, the connected central
kernels give rational lifts on the unitary tori.
Their eigenvalues lie in \(\mu_{q+1}\) because the torus mark is \(-q\).
On \(U_i=\mathrm{GU}_{n_i}(q)\), use the degree-one occupied labels
of Proposition~\ref{uni:degree}. The local extension on a constant-weight
monomial block is \(g\mapsto\lambda_0(\det g)\), so determinant
translations change both parents by the same character, also on
permutation matrices. For \(n_i\ge3\), Lemma~\ref{uni:common-operators}
and the ambient descent of Proposition~\ref{red:parent-model-comparison}
give common factors, mixed functions and the same self-twist algebra on
\(H_i=\mathrm{SU}_{n_i}(q)\) and its torus normalizer.
The self-twist intertwiners span these commutants; their common
factors identify both their products and their mixed conjugations.
The actual field powers are retained by Lemma~\ref{uni:relativecochain}.
Here \(\operatorname{ord}_\ell(-q)=1\), and the last paragraph of
Lemma~\ref{uni:common-operators} gives the degree-one-colour
construction without a degree cut. Thus no bound \(\ell>n_i\) is needed.
A central label is the common determinant twist of a unipotent label,
with the same section factor by Lemma~\ref{exc:central-section-twist}.
In dimension one use the line itself; the dimension-two construction
below includes the rational labels \(1,\mathrm{St}\).

For \(n_i=2\), use the rank-two construction in the proof of
Proposition~\ref{spind:uniform-parent-descent}.
It gives the chosen torus-labelled parent map and constituent pairing,
including the actual centralizing field lift.
For equal factors choose the same comparison and permute tensor positions;
\cite[Lemma~2.5 and Theorem~2.7]{NSV} retain the common factors,
mixed functions and centralizer scalars on their product.

Let \(\mathbf R\) be the preimage of \(\mathbf L\) in the regular
inclusion \((\mathbf G_{\rm sc}\times\mathbb G_m)/\langle(z,-1)\rangle\),
and put \(\mathbf U=\prod_i\mathrm{GL}_{n_i}\) with the marked unitary Frobenius.
Both groups have the same simply connected derived group \(\mathbf H\)
and adjoint quotient \(\mathbf D\).
The centre of \(\mathbf R\) is connected: \(Q(\mathbf L)\) is
primitive in \(Q(\mathbf G)\), which is primitive in
\(X(\mathbf T_{\rm reg})\).
Form \(\mathbf B=\mathbf R\times_{\mathbf D}\mathbf U\), and write
\(B,R,U,H\) for rational points, with marked torus normalizers
\(N_B,N_R,N_U,N_H\).
The two projection kernels are connected central tori, so
\cite[Proposition~23.2]{MalleTesterman} gives surjections
\(B\to R,U\) and \(N_B\to N_R,N_U\).
Also, \(B/H\) is abelian and \(T_B\to B/H\) is onto, since
\(\mathbf T_B\cap\mathbf H\) is a connected maximal torus of \(\mathbf H\).

Inflate a regular parent \(\xi\in\Irr(R)\) to \(B\).
Its scalar on \(C_U=\ker(B\to U)\) extends to a linear
\(\lambda\in\Irr(B/H)\), because \(C_U\cap H=1\).
Then \(\xi=\rho\lambda\) for an inflated \(\rho\in\Irr(U)\).
For its chosen partner \(\rho_N\), put
\(\xi_N=\rho_N\lambda|_{N_B}\).
The kernel \(C_R=\ker(B\to R)\) maps to central scalars in \(U\),
where \(\rho,\rho_N\) agree; hence \(C_R\le\ker\xi_N\).
Thus \(\xi_N\) descends to \(N_R\).
Changing \(\lambda\) by a character of \(U/H\) cancels by determinant
equivariance, and the inverse construction recovers \(\xi\).
Under duality, inflation applies the same dual map to both torus labels,
and the \(\lambda\)-twist multiplies both by the same central dual element.
Consequently, the full rational weight orbit and all central scalars agree.

An ambient transporter lifts on \(\mathbf U\) to diagonal, field,
graph and factor-permutation maps with the same action on \(\mathbf D\).
The diagonal lift is rational because \(Z(\mathbf U)\) is connected.
Index the mixed operators by all pairs \((h,\varepsilon)\) with
\(\xi^h=\xi\varepsilon\), where \(\varepsilon\) is inflated from \(R/L\).
Since \(R/L\) is cyclic, these pairs cover all transports stabilizing
a constituent on \(L\), by \hyperref[lem:detfiber]{the cyclic-quotient formulas}.
On \(C_U\), this identity gives \(\lambda^h/\lambda=\varepsilon\).
Therefore
\(\delta_{h,\varepsilon}=(\lambda^h/\lambda)\varepsilon^{-1}\)
descends to \(U/H\), and \(\rho^h=\rho\delta_{h,\varepsilon}^{-1}\).
Use the common source operators for this determinant-restoring action.
Their covariance on \(\xi,\xi_N\) has the same character \(\varepsilon\).
Their product factors and mixed functions are equal, because the
\(\lambda\)-factors are identical and \(\lambda^h/\lambda\) is a
coboundary. Thus the assignment \((h,\varepsilon)\mapsto(h,\delta_{h,\varepsilon})\)
respects transport multiplication. Changing \(\varepsilon\) by a self twist
uses the same intertwiner in the two identified source commutants.

The identified source commutants have the same \(L/H\)-action,
since \(L,N_L\) have the same image there. Their invariant
subalgebras identify the commutants on \(L,N_L\), with the same
quotient conjugation characters and hence the same self-twist group.
The common \(\lambda\)-twist preserves this identification. Apply
Lemma~\ref{lem:fiber-transport} to \(R/L\cong N_R/N_L\)
with the operators indexed by \((h,\varepsilon)\).
It gives the individual constituent comparison; its balanced
Hom space cancels the restoring twists and common factors.
A centralizing pair has the same source action and
\(\lambda\)-scalar on both parents. Its diagonal acts trivially,
including the rank-one centralizing element checked above.
Thus the comparison on \(L,N_L\) is full.

The stated centralizer inclusion makes signed induction
irreducible, and Clifford induction is irreducible on the matching
weight orbit. Proposition~\ref{exc:split-field-levi} and
Lemma~\ref{exc:e7-radical} transport the paired source model through
the signed induction, using the same rational coset corrections in
local induction. The paired factors and mixed functions remain equal.
The regular quotient is covered by the marked torus, so restriction
commutes with local induction by \cite[Problem~5.2]{IsaacsCT}.
The same paired Hom construction therefore gives the full comparison
for the resulting constituents on \(G,N_G(\mathbf T)\).
If \(\ell>7\), Lemma~\ref{exc:e7-scalar-support} gives
\(P=T_\ell\) and \(N_G(P)=N_G(\mathbf T)\).
\end{proof}


\subsectionanchor{exc:e7-five-line}

\begin{lemma}[The root line at \texorpdfstring{\(\ell=5\)}{5}]
\label{exc:e7-five-parameter}
With \(\ell=5\mid q+1\) and \(q\) odd, we choose \(P\) over \(Q=\langle(12345)\rangle\) in the full rank \(A_7\).
Then, we find \(Q\in\Syl_5(W)\). By {\rm Lemma~\ref{exc:e7-scalar-support}}, the torus kernel of \(N_G(P)\) is \(T_*=T_5 C_{T_{5'}}(Q)\), and \(\theta\mapsto\theta|_{T_*}\) is injective on \(\Irr(T)^Q\).
Suppose that \(\mathcal E(G,s)\) contains an irreducible character of \(5'\)-degree and that \(C_{\mathbf G^*}(s)\) is disconnected. Then, \(s\) is rationally Weyl conjugate to \(b\alpha^\vee(v)\) on the line of {\rm Proposition~\ref{exc:e7-negative-halfspin}}, with \(v^{q+1}=1\).
If \(v=\pm1\), the elements \(s\) are involutions.
If \(v\ne\pm1\), we have that the minimal Levi \(\mathbf L^*(s)\) is the marked \(D_6\), and the projection has type \(\mathrm U(6)\).
\end{lemma}
\begin{proof}
By the degree formula, \(W_s\) contains a conjugate of \(Q\). Conjugate \(s\) so that \(Q\le W_s\).
The component quotient \(W_s/W_s^\circ\) has order at most \(2\) by the commutator \([\dot w,s_0]\) in \(E_{7,\rm sc}\). Consequently, for \(wW_s^\circ\ne W_s^\circ\), we choose \(w\) with \(Q^w=Q\) by Sylow conjugacy in \(W_s^\circ\).
Take a lift of \(s\) to the diagonal torus of \(\mathrm{SL}_8\).
The \(A_7\) lattice indices give kernels \(\mu_4\) and \(\mu_2\) for the maps to \(E_{7,\rm ad}\) and \(E_{7,\rm sc}\), respectively.
Since \(Q\) has order \(5\), the lift \(s_0\) changes by a scalar in \(\mu_4\) of order dividing \(5\). Hence, \(Q\) fixes \(s_0\).
Thus, the first five entries equal \(a\), and the entries are \((a,a,a,a,a,ax,ay,az)\), and put \(A=a^4\).
Then, \(xyz=A^{-2}\), and \(A,x,y,z\) are invariant under \(\mu_4\) and belong to \(\mu_{q+1}\).

The moving space of \(Q\) has roots \(A_4\). The perpendicular roots in \(E_7\) are \(e_i-e_j\) for \(i,j\in\{6,7,8\}\). Indeed, the root \(\beta_J\) for a four subset \(J\) has both coefficient signs on \(e_1,\ldots,e_5\).
The automorphism group of \(A_4\) is \(S_5\times\langle-I_{A_4}\rangle\), and \(N_{S_5}(Q)=\operatorname{AGL}_1(5)\).
On the first five coordinates, \(S_5\) and ambient \(-I\) induce these actions of \(N_W(Q)\).
The pointwise stabilizer of \(A_4\) is generated by \(s_\alpha\) for perpendicular roots \(\alpha\in A_2\), so it is \(S_3\) on \(6,7,8\).
Thus, \(N_W(Q)\) acts by \(\operatorname{AGL}_1(5)\) on \(1,\ldots,5\), by \(S_3\) on \(6,7,8\) and by ambient inversion \(-I\).

If \(w\in N_W(Q)\) fixes \(s\) with no inversion, \(w\) fixes the entries \(a\) on \(1,\ldots,5\). Thus, the scalar discrepancy is \(1\).
With inversion \(-I\), the scalar discrepancy is \(a^{-2}\). It acts nontrivially modulo \(\mu_2\) precisely when \((a^{-2})^2=A^{-1}=-1\).
Then, \(xyz=1\) and \(\{x,y,z\}=\{x^{-1},y^{-1},z^{-1}\}\) as multisets. Thus, the triple is \(\{1,v,v^{-1}\}\), allowing repetitions.
Consequently, \(s=b\alpha^\vee(v)\). The action of \(-Is_\alpha\) and the neutral roots \(A_5\) give the endpoints and the minimal \(D_6\) for \(v\ne\pm1\) by \textup{Proposition~\ref{exc:e7-negative-halfspin}}.
\end{proof}

\begin{proposition}[The Sylow normalizer]
\label{exc:e7-five-bridge}
Let \(X=\operatorname{Spin}_{12}^+(q)\) be the derived factor for \(\alpha^\perp\), with \(P_X=P\cap X\).
In the marked \(\mathrm U(6)\) series of {\rm Lemma~\ref{spind:quartic-even-branches}}, the lines \(\lambda_j,\lambda_{-j}\) give a comparison on \(\N_X(P_X)\) with the projected weight \(\theta\) and the original mixed functions \(\mu_{a,\sigma}\).
\end{proposition}
\begin{proof}
First, put \(B=N_X(\mathbf T_X)\) and \(B'=N_X(P_X)\). Next, fix the projected quadratic weight \(\theta\) at \(b\).
In \(B\), its Weyl inertia is \(S_6\times\langle-I_D\rangle\), with \(-I_D\) acting by opposition on the \(A_5\) space.
In \(B'\), the inertia of \(\theta'=\theta|_{B'\cap T_X}\) has Weyl quotient \(\operatorname{AGL}_1(5)\times\langle-I_D\rangle\).
Indeed, for a five cycle \(Q\le S_6\), the normalizer \(N_{S_6}(Q)\) acts affinely on \(\{1,\ldots,5\}\) and fixes \(6\).
The Tits preimage \(\widehat Q\) of \(Q\) has a \(2\)-group kernel \(J_2\), which is transitive on its complements \(Q_0\). Hence, each \(w\in N_{S_6}(Q)\) has a lift that normalizes \(Q_0\).
The longest \(D_6\) lift \(n_D\) centralizes the \(A_5\) Tits group and lies in \(B_\theta\cap B'_{\theta'}\).
By \textup{Lemma~\ref{exc:e7-scalar-support}}, \(\theta\mapsto\theta'\) is injective on \(Q\)-fixed weights. Thus, \(B'_{\theta'}=B'\cap B_\theta\).

Let \(J_0\le B_\theta\) be the inertia group above \(S_6\), and \(J_1\le J_0\) the neutral Tits image in \(J_0\). On the lifts in \(J_1\), take scalar \(1\), since \(\theta\) is trivial on the \(A_5\) coroot torus.
The lift \(n_D\) normalizes \(J_0\) and fixes the extension, since \(\theta^2=1\) and \(n_D\) normalizes \(J_1\).
Choose \(j^2=\theta(n_D^2)\). The line on \(J_0\) has two extensions \(\lambda_j,\lambda_{-j}\) to \(B_\theta\), with \(\lambda_{\pm j}(n_D)=\pm j\), because \(B_\theta/J_0\) has order \(2\).
Their restrictions to \(B'_{\theta'}\) are distinct at \(n_D\).
For each corrected action \(a\sigma\) the permutation of \(\{\lambda_j,\lambda_{-j}\}\) agrees after restriction. Indeed, \(\lambda_{\pm j}^{a\sigma}\) is evaluated twice at \(n_D\), with scalar \(1\) on \(J_1\).

On \(B_\theta\), tensor \(\lambda_j\) by an \(S_6\)-character. The \(5'\)-degree labels \(\lambda\vdash6\) have \(5\)-core \((1)\) and \(5\)-weight \(1\), so the \(5\)-quotient has five runners \(i\).
Given \(\lambda_j,\lambda_{-j}\), we apply \citeby[Proposition~2.3]{BN} with the same map \(\Omega\). The labels of \(\operatorname{AGL}_1(5)\) are the four linears from \(\F_5^\times\) and the augmentation of \(\Q[\F_5]\). The linears have values in \(\mu_4\) and the augmentation \(\eta'_0\) is rational. Thus, all labels \(\eta'\) is \(\mathcal H_5\)-fixed.

The corrected transporter of \(\theta\) acts on \(A_5\) through \(S_6\times\langle-I_{A_5}\rangle\).
The projection \(\pi\) to \(S_6\) is a homomorphism. Indeed, \(\pi(r^j)=1\), and the field relation gives \(-I_{A_5}\in\ker\pi\).
On the transporter of \(P_X\), the image is in \(N_{S_6}(Q)\) since \(\langle-I_{A_5}\rangle\) is central.
Composition with \(\pi\) extends the \(S_6\) and affine models \(E,E'\) to the respective transporters of \(\theta,\theta'\) as ordinary representations. At \((a,\sigma)\), the characters of \(E,E'\) are fixed, and elements centralizing \(X\) act by \(1\).

Let \(V\) be the projective model above \(B\) from the marked \(\mathrm U(6)\) comparison.
On the \(\theta\)-space \(V_\theta\), the group \(J_1\) acts through a single \(E\)-summand.
Thus, \(L_j=\operatorname{Hom}_{J_1}(E,V_\theta)\) is a line with \(B_\theta\)-action \(\lambda_j\).
On the upper inertia of \(V\), the line \(L_j\) has its factor set \(\kappa\), since the extension of \(E\) is genuine.
The mixed functions of \(E,V\) satisfy \(\mu^E_{a,\sigma}=\mu^V_{a,\sigma}\), since the extension of \(E\) has invariant character under \((a,\sigma)\).

Restrict \(L_j\) to the transporter above \(B'\), tensor by \(E'\) and induce with factor set \(\kappa\) in the twisted group algebra.
On \(B'\) this gives the irreducible Clifford induction \(\operatorname{Ind}_{B'_{\theta'}}^{B'}(\lambda_j|_{B'_{\theta'}}\otimes E')\).
The normalized functions \(\mu_{a,\sigma}\) coincide by \citeby[Lemma~1.4]{NSV}: the Hom space with \(E\), restriction and induction carry the scalar \(c\) to the same scalar, and \(E,E'\) are fixed by \((a,\sigma)\).
For a Weyl correction above \(B\), Sylow conjugacy in \(B_\theta\) gives one that normalizes \(Q_0\) and \(Q\).
Conversely, the restricted lines distinguish \(j,-j\), and the labels of \(E'\) are fixed at \((a,\sigma)\). An element centralizing \(X\) acts by the scalar on \(L_j\). Thus, the comparison on \(B'\) includes stabilizer elements exchanging \(j,-j\).
\end{proof}

\begin{proposition}[The unitary series on a root line]
\label{exc:e7-five-line-transfer}\label{exc:e7-large-root-line}
\label{exc:e7-square-line}\leavevmode\hypertarget{work-E7T166}{}
Let \(q=r^f\) be odd and let \(\ell\mid q+1\), where
\(\ell=5\) or \(\ell>7\). Take
\(s(v)=b\alpha^\vee(v)\) from
{\rm Proposition~\ref{exc:e7-negative-halfspin}}, with
\(v^{q+1}=1\) and \(v^2\ne1\).
The complete unions over the central lifts \(v,-v\) have
comparison \(\succeq_c\) on \(G,N_G(P)\) for every \(f\).
If \(f\) is even, it also covers the disconnected series
\(s=ty\in T^*\), where \(t=s_2\) and \(y=s_{2'}\ne1\)
lies on a root line of
\(C_{\mathbf G^*}(t)^\circ\).
At \(\ell=5\), every eligible disconnected series with
nontrivial odd part belongs to the stated union.
\end{proposition}
\begin{proof}
Let \(\mathbf K^*\) be the Levi perpendicular to \(\alpha\),
\(X=[\mathbf K,\mathbf K]^F=\operatorname{Spin}_{12}^+(q)\)
and \(Z_0=\Z(\mathbf K)^{\circ F}\).
The negative marking gives a central torus of order \(q+1\),
\(K/X\) is cyclic, and \([K:XZ_0]\le2\).
The Weyl index \([W(E_7):W(D_6)]=126\) is prime to \(\ell\).
The order formulas therefore give \(|G:K|_\ell=1\).
Choose \(P_X\in\Syl_\ell(X)\) and
\(P=P_X(Z_0)_\ell\in\Syl_\ell(G)\), and put
\(N=N_K(P)\).

The adjoint projection of \(s(v)\) on \(X^*\) is the marked
\(\mathrm U(6)\) class, independently of \(v\).
Lemma~\ref{spind:quartic-even-branches}, with \(m=6\), \(e=1\)
and unitary sign \(-1\), gives the full comparison on
\(X,B\), where \(B=N_X(\mathbf T_X)\).
For \(\ell>7\), the Sylow subgroup is toral and
\(B=N_X(P_X)\). For \(\ell=5\),
Proposition~\ref{exc:e7-five-bridge} replaces \(B\) by
\(N_X(P_X)\) with the same mixed functions and the original
projected torus weight.
Both comparisons retain the partition \(\lambda\), its two
constituents and their central characters, for every \(f\).
Pull them back to the induced automorphisms from
\(D=K\rtimes\operatorname{Aut}(G)_{\mathbf K}\) by
\citeby[Theorem~2.9]{NSV}.
Lemma~\ref{exc:central-torus-lift} gives the comparison on
\(K,N\), with a common character \(\nu\) on \(Z_0\).
In particular, no assumption \(\ell\nmid|K/X|\) is needed.

By Proposition~\ref{exc:e7-negative-halfspin}, the character
\(\nu\) has dual parameter \(\alpha(s(v))=v^2\).
The map \(K^*\to X^*\) has connected central kernel, so
rational conjugators lift. After such a conjugation, equal
projected class and equal \(\nu\) leave only the two central
lifts \(s(v),s(-v)\). Thus, the complete Clifford fibre on
\(K\) is exactly their series union.
For the local fibre, Lemma~\ref{exc:e7-scalar-support} recovers
the full torus weight from its restriction to \(T_*\) on
\(Q\)-fixed weights. The projected comparison recovers its
\(X\)-tag, and \(\nu\) recovers \(v^2\).
The same two lifts therefore give exactly the local union
in \(N\). This also treats the nonabelian Sylow subgroup
at \(\ell=5\).

The full centralizer lies in \(\mathbf K^*\) for \(v^2\ne1\),
and \(\mathbf K^*\) is its minimal Levi, by
Proposition~\ref{exc:e7-negative-halfspin}.
Consequently, any fusion between these series transports
\(\mathbf K^*\). Sylow conjugacy in \(K\) corrects its primal
transporter into \(N_G(P)\).
Signed induction from \(K\) and Clifford induction from \(N\)
identify precisely the corresponding normalizer orbits.
The lifted comparison is equivariant for these transports,
so it passes to those orbits, including when \(v,-v\) are
fused by inversion.
For ordinary inertia at a fixed field position, the corrected
transporter lies in the full dual centralizer and hence in
\(\mathbf K^*\); it fixes parabolics with Levi \(\mathbf K\).
Proposition~\ref{exc:split-field-levi} and
Lemma~\ref{exc:e7-radical} now compare signed induction at every
mixed return. On the local side, the same return and Clifford
multiplicity model give the same functions before induction.
Hence, the induced pairs on \(G,N_G(P)\) satisfy \(\succeq_c\).

Finally, let \(f\) be even and suppose \(s=ty\) has the stated
nontrivial odd part \(y=\alpha^\vee(u)\).
Here \((q+1)_2=2\), so \(t^2=1\).
Root pairings with \(\alpha^\vee\)
have absolute value at most \(2\), so
\(C_{\mathbf G^*}(y)\) is the perpendicular \(D_6\)-Levi.
In the half-spin coordinates, the roots of its centralizer
at \(t\) are \(A_5\), and its natural lift has six equal
coordinates with square \(-1\).
Proposition~\ref{exc:e7-negative-halfspin} therefore puts it
in the same \(\mathrm U(6)\) union.
At \(\ell=5\), Lemma~\ref{exc:e7-five-parameter} puts every
eligible disconnected series with nontrivial odd part on
this line. When \(f\) is even, \(v_{(2)}=\pm1\), so
\(\alpha(t)=1\); this is precisely the required root-line case.
\end{proof}

\subsectionanchor{exc:e7-involution-ad}

\begin{lemma}[The connected involution domain]
\label{exc:e7-involution-cut}\label{exc:e7-connected-domain}
\leavevmode\hypertarget{work-E7T34}{}
Let \(G=E_{7,\mathrm{sc}}(q)\), \(S=G/\Z(G)\), and \(D=E_{7,\mathrm{ad}}(q)\),
with \(q=r^f\) odd and pinned field automorphism \(\phi=F_r\).
Thus, \(|\Z(G)|=[D:S]=2\).
The dual involution \(t\) has connected split centralizer of type \(A_1D_6\).
Its lifts \(\widehat t,z\widehat t\) are geometrically distinct;
their series on \(D\) have equal restrictions to \(S\), and every
\(\chi\in\mathcal E(G,t)\) factors through \(S\)
{\rm \citebyparen[Proposition~11.9, Steps~1--2]{FeitMS}}.
Let \(\ell\mid|G|\) be an odd prime distinct from \(r\), with
\(d=\operatorname{ord}_\ell(q)\in\{1,2,3,4,6\}\).
The \(\ell'\)-degree domain in \(\mathcal E(G,t)\) is nonempty precisely
when \(d\in\{1,2\}\) and \(\ell\notin\{3,7\}\), or when \(d=4\).
Every eligible \(S\)-character extends to \(D\rtimes\langle\phi\rangle\)
with an \(\mathcal H_\ell\)-fixed extension.
\end{lemma}\begin{proof}
The centralizer order is
\(|\operatorname{SL}_2(q)\times\operatorname{Spin}_{12}^+(q)|\)
\citebyparen[Proposition~11.9, Step~1]{FeitMS}.
Thus, the prime-to-\(r\) Jordan index is
\(J=\frac{q^{12}-1}{q^4-1}\frac{q^{14}-1}{q^2-1}\frac{q^{18}-1}{q^6-1}
=\Phi_3\Phi_6\Phi_{12}\Phi_7\Phi_{14}\Phi_9\Phi_{18}\),
with \(\Phi_i\) evaluated at \(q\).
At \(q\equiv\pm1\pmod\ell\), the three quotients are
\(3,7,3\pmod\ell\), so \(J\) is an \(\ell\)-unit exactly when
\(\ell\notin\{3,7\}\).
At \(d=3,6\), \(\Phi_d\mid J\); at \(d=4\), no index
\(4\ell^a\), \(a\ge0\), occurs among its cyclotomic factors, since \(\ell\ge5\).
The Jordan label \(1\) gives nonemptiness whenever \(J\) is an \(\ell\)-unit.
Each other label survives exactly when its unipotent degree is prime to \(\ell\).

At \(d=1,2\), the minimal \(d\)-split Levi in \(A_1D_6\) is toral,
since \(-I\in W(A_1D_6)\). Its unipotent source is \(1\), and
\citeby[\S4.4]{RSST} gives the eligible labels in \(\Irr_{\ell'}(W(A_1D_6))\).
The principal characters on \(D\) have rational extensions to
\(D\rtimes\langle\phi\rangle\)
\citebyparen[Proposition~11.9, Steps~2--3]{FeitMS}.
At \(d=1\), the split torus gives precisely this Harish--Chandra series.
For even \(d\), the remaining series has source \(\kappa\psi\) on a split Levi \(L\),
where \(\kappa\) is a \(\phi\)-invariant quadratic character and
\(\psi\) is inflated from a cuspidal unipotent character \(\psi_{\rm ad}\)
of the adjoint \(D_4\)-quotient \(L_{\rm ad}\)
\citebyparen[Proposition~11.9, Step~4]{FeitMS}.
Its Frobenius eigenvalue is \(\omega\in\{1,-1\}\).
Put \(f_2=2^{v_2(f)}\). Lemma~\ref{red:field-root-normalization}, with \(m=d\),
gives \(df_2\mid\ell-1\) and an \(\mathcal H_\ell\)-fixed root
\(\zeta\in\mu_{df_2}\) with \(\zeta^f=\omega\).
By \citeby[Proposition~7.3]{RSST}, this gives an
\(\mathcal H_\ell\)-fixed extension of \(\psi_{\rm ad}\) to
\(L_{\rm ad}\rtimes\langle\phi\rangle\).
Inflate it to \(L\rtimes\langle\phi\rangle\), and multiply by the rational
extension of \(\kappa\) with value \(1\) at \(\phi\).
The source extension gives the required extensions on
\(D\rtimes\langle\phi\rangle\)
by \citeby[Proposition~4.9 and Proposition~11.9, Step~4]{FeitMS}.\qedhere
\end{proof}

\begin{proposition}[The connected involution]
\label{exc:e7-involution-scalar}\leavevmode\hypertarget{work-E7T38}{}
For the connected \(A_1D_6\) series at \(d=1,2\), the comparison is on \(N_G(P)\) for \(P\in\Syl_\ell(G)\).
If \(\ell=5\), the local set has \(20\) characters.
The eligible characters have genuine \(\mathcal H_\ell\)-fixed extensions on \(N_D(P_D)\langle U\rangle\), with \(U=\phi\) at \(d=1\).
\end{proposition}
\begin{proof}
By \textup{Lemma~\ref{exc:e7-involution-cut}}, \(\ell\ne3,7\).
In \(D\), we let \(T\) be the rational scalar torus and \(N=N_D(\mathbf T)\).
The quadratic weight \(\theta\) of \(\widehat t\) has stabilizer \(W_R=W(A_1D_6)\).
Next, we let \(V_R\) be the pinned Tits subgroup for \(R\) over \(\F_r\).
Given any neutral root \(\beta\), torus duality gives \(\theta=1\) on its rational coroot torus \(T_\beta\). In particular, \(\theta(n_\beta^2)=1\) for each simple lift \(n_\beta\) and its conjugates by \(W_R\). Their squares generate \(T\cap V_R\).
Thus, \(I=TV_R\) is the inertia and \(\theta_0(tv)=\theta(t)\) is an extension.
Inflate \(\eta\in\Irr(W_R)\), tensor by \(\theta_0\) and induce to \(N\).
We obtain the degree \([W:W_R]\eta(1)=63\eta(1)\).

At the split mark, \(\phi\) fixes \(V_R,\theta\), and the extension has \(\phi\) acting by \(1\).
At the other mark let \(n\) be the positive Tits lift of \(-I\) in \(D\).
In \(D\) the longest lift has \(n^2=1\), and the braid identity gives \(n n_j=n_j n\) for each Tits generator \(n_j\).
Thus, \(V_R\) is rational for \(\operatorname{Int}(n)F_q\).
If \(g^{-1}F_q(g)=n\), the marked field \(U\) corresponds to \(gF_r(g)^{-1}\phi\).
The multiplier \(gF_r(g)^{-1}\) is \(F_q\)-fixed. Its telescoping product gives \(U^f=n^{-1}\) in the marked coordinates.
Since \(n\in I\) has central Weyl image, \(n^{-1}\) acts by a scalar \(c=\pm1\) in the model of \(\theta_0\otimes\eta\).
Give \(U\) scalar \(a\in\mu_{2f_2}\) with \(a^f=c\).
Also, the operators for \(I,U\) satisfy the group relations of \(I\langle U\rangle\), and the induced extension is \(\mathcal H_\ell\)-fixed.
By \citeby[Theorem~21.7]{MalleTesterman} on \(\mathbf T_{\rm sc}\), the boundary \(T\to D/S\) is onto.
The nontrivial twist from \(D/S\) takes \(\widehat t\) to \(z\widehat t\), which has a distinct \(W\)-orbit.
Thus, restriction to \(N\cap S\) is irreducible and separates the labels \(\eta\) by \citeby{Clifford1937}. The inflations to \(G\) have \(Z(G)\) in the kernel.
If \(\ell>7\), the Weyl order is prime to \(\ell\) and \(N\cap S=N_S(P_S)\), with \(P_S\) the image of \(P\).

\hypertarget{work-E7T39}{}
If \(\ell=5\), set \(Q=\langle(12345)\rangle\) in the \(D_6\) Weyl factor. It is Sylow in \(W\) since \([W:W_R]=63\).
In \(V_R\), choose an order \(5\) lift \(\widehat Q\) across the \(2\)-kernel.
Then, \(P_D=T_5\widehat Q\) is Sylow in \(D\) and belongs to \(S\).
By Frattini, \(N=(N\cap S)N_N(P_D)\), so \(N_N(P_D)\) surjects onto \(D/S\).
On the scalar mark, \(N_S(P_D)\le N\cap S\) gives \(N_D(P_D)=N_N(P_D)\).
Its torus kernel is \(T_*=T_5 C_{T_{5'}}(Q)\).
A correction by the Tits \(2\)-kernel makes each lift of \(w\in N_W(Q)\) normalize \(\widehat Q\).
By \textup{Lemma~\ref{exc:e7-scalar-support}}, \(\theta\mapsto\theta|_{T_*}\) is injective on \(Q\)-fixed weights.
Thus, the inertia above \(\theta|_{T_*}\) has quotient \(N_{W_R}(Q)\), and the \(D/S\)-twist orbits remain distinct at \(\theta|_{T_*}\).
A sign vector in \(W(D_6)\) that normalizes \(Q\) has constant sign \(\epsilon\) on \(1,\ldots,5\), and the sixth sign is \(\epsilon^5=\epsilon\) by even parity. The \(A_1\) sign is independent. Thus, \(N_{W_R}(Q)=C_2^2\times\operatorname{AGL}_1(5)\).
The labels on \(\operatorname{AGL}_1(5)\) are the four linears of \(\F_5^\times\) and the rational augmentation of \(\Q[\F_5]\).
Thus, \(N_{W_R}(Q)\) has \(20\) characters, all \(\mathcal H_5\)-fixed. By \citeby{CS}, there are also \(20\) eligible labels of \(W_R\).
Each global label in \(\Irr_{\ell'}(W_R)\) is fixed by \(\mathcal H_5\). Thus, every bijection \(\Irr_{5'}(W_R)\to\Irr(N_{W_R}(Q))\) is equivariant. On \(I_*\), the smaller inertia, tensor \(\theta_0|_{I_*}\) with the inflated label \(\eta_*\) and extend before induction.
The field \(U\) fixes \(\widehat Q\), and at \(d=2\) the lift \(n\) centralizes \(\widehat Q\) and acts by the sign \(c\).
Next, take scalar \(a\) as above at \(d=2\), and take \(1\) at \(d=1\).
The disjoint \(D/S\)-twist orbits give irreducible restriction to \(N_S(P_D)\).
By Corollary~\ref{red:simple-cyclic-normalizer},
\(N_G(P)=\pi^{-1}(N_S(P_D))\), with \(\pi:G\to S\).
The extensions \(\widehat\chi,\widehat\psi\) on the groups \(D\langle\phi\rangle,N_D(P_D)\langle U\rangle\) are genuine and \(\mathcal H_\ell\)-fixed. Both inflations have central kernel \(Z(G)\), so \((\chi,\psi)\succeq_c\).
\end{proof}

\subsectionanchor{exc:e7-scalar-quasi}

\begin{lemma}[The four scalar classes]
\label{exc:e7-quasi-scalar-cut}
Let \(G=E_7(q)_{\rm sc}\), \(S=G/Z(G)\), and \(D=E_7(q)_{\rm ad}\), with \(q=r^f\) odd.
If \(2\nmid \ell\) and \(\ell\mid q+1\), we let \(P\in\Syl_\ell(G)\) for the negative scalar marking and \(M=N_G(P)\).
In Bourbaki numbering, \(\alpha_0\) is the negative highest root, and \(R=\Phi(C_{\mathbf G^*}(s)^\circ)\).
Specifically, for quasi-isolated \(s\) with \(|s|>2\), the table lists \(R\) on the negative mark with \(\mathcal E(G,s)\cap\Irr_{\ell'}(G)\ne\varnothing\).
\begin{center}
\begin{tabular}{c|c|c}
\(R\) & \(\text{condition on }q\) & \(\ell\)\\ \hline
\(A_2^3\) & \(q\equiv-1\pmod3\) & \(>7\)\\
\(D_4 A_1^2\) & \(q\equiv-1\pmod4\) & \(>7\)\\
\(A_5 A_2\) & \(q\equiv-1\pmod3\) & \(5\text{ or }>7\)\\
\(A_3^2 A_1\) & \(q\equiv-1\pmod4\) & \(>7\)
\end{tabular}
\end{center}
The centralizer for \(A_5A_2\) is connected. Otherwise, \(C_{\mathbf G^*}(s)/C_{\mathbf G^*}(s)^\circ\simeq C_2\).
All four rows have odd \(f\).
\end{lemma}
\begin{proof}
For \(R\) and its rational forms, see \citeby[\S11.4 and Propositions~11.20--11.25]{FeitMS}. If \(3\mid|s|\), the class occurs only for \(r\ne3\). The other classes have \(|s|=2\) and \(R=A_1D_6,E_6,A_7\).
For the isogeny with kernel \(Z\), \(|Z^F|=|Z/(F-1)Z|\).
The component and restriction indices are \(2\)-powers, so \(v_\ell\) is the same.
In type \(A_2^3\), let \(x=\varepsilon q\equiv1\bmod3\) with \(\varepsilon=\pm1\).
For \([G^*:C_{G^*}(s)]_{r'}\), the denominators are
\(|(x-1)(x^2-1)^3(x^3-1)^3|\) and \(|(x+1)(x^4-1)(x^6-1)(x^2-1)(x^3-1)|\).
The second has multiplicity less than \(7\) at \(x=\pm1\), so both \(\Phi_1(x),\Phi_2(x)\) divide the index.
At \(x=1\) only, the first polynomial has multiplicity \(7\). Hence, \(\varepsilon=-1\) for the negative mark.
At \(x\equiv1\bmod\ell\), the valuation is \(v_\ell(|W(E_7)|/6^3)=v_\ell(2^7\cdot3\cdot5\cdot7)\).
Thus, \(\ell\ne3,5,7\) and the three unitary labels \(\lambda_i\) on each \(A_2\) survive.

In type \(D_4A_1^2\), put \(\varepsilon\equiv q\bmod4\), \(\varepsilon=\pm1\), and \(P_j=q^j-1\).
The two denominators are \((q-\varepsilon)P_2^3P_4^2P_6\) and \((q+\varepsilon)P_2P_4^2P_6(q^4+1)\).
At \(q=-1\), only the first can have multiplicity \(7\), with \(\varepsilon=-1\).
After cancellation the index has valuation \(v_\ell(2^2\cdot3^3\cdot5\cdot7)\).
The central character is \(1\). If \(\ell>7\), the eligible \(D_4\) labels are \(\Irr(W(D_4))\) on the \(\Phi_2\) mark.

In type \(A_5A_2\), let \(x=\varepsilon q\equiv1\bmod3\). The denominator has degrees \(2,\ldots,6\) and \(2,3\) at \(x\).
If \(x=-1\), the index is divisible by \(\Phi_2(x)\). At \(x\equiv1\bmod\ell\), its valuation is \(v_\ell(|W(E_7)|/(6!\,3!))=v_\ell(2^5\cdot3\cdot7)\).
Thus, among odd primes only \(\ell=3,7\) divide the index \([G^*:C_{G^*}(s)]\). The hook formula gives \(\ell\nmid f^\lambda,f^\mu\) for \(\lambda\vdash6,\ \mu\vdash3\).
At \(\ell=5\), the eligible \(S_6\)-labels have \(5\)-weight one by \textup{Proposition~\ref{exc:e7-five-bridge}}; all \(\mu\vdash3\) are allowed.
If \(\ell>7\), every partition label is eligible.

Given \(A_3^2A_1\), we put \(\varepsilon\equiv q\bmod4\) and \(x=\varepsilon q\). When the lift \(s_0\) is rational, the denominator is \((x^2-1)^3(x^3-1)^2(x^4-1)^2\).
The other form has factors \(\operatorname{SL}_4(q^2),\operatorname{SL}_2(q)\), with four factors \(q^j-1\), \(j=2,4,6,8\).
Thus, multiplicity seven at \(q=-1\) requires the first form and \(\varepsilon=-1\).
The index valuation is \(v_\ell(|W(E_7)|/(4!^2\,2))=v_\ell(2^3\cdot3^2\cdot5\cdot7)\).
If \(\ell>7\), every unipotent partition label survives.
Finally, even \(f\) gives \(q\equiv1\bmod4\) and \(q\equiv0,1\bmod3\), which contradict the conditions on \(q\) in the table.
\end{proof}


\subsectionanchor{exc:e7-scalar-six}

\begin{lemma}[The component and field action]
\label{exc:e7-six-component}\leavevmode\hypertarget{work-E7T47}{}
Let \(q=r^f\equiv-1\pmod3\), with \(r\ge5\), \(\ell>7\) and \(\ell\mid q+1\).
Thus, \(r\equiv-1\pmod3\) and \(f\) is odd.
By {\rm \citeby[proof of Proposition~11.20, Step~1]{FeitMS}}, we choose \(\bar s\) of order \(6\) with connected roots \(A_2^3\).
Let \(s\) be its order-twelve lift, with \(s^6=z\).
Next, we write \(\theta\) for the weight of \(\bar s\) on \(T\) and \(k=\theta(z)\).
By {\rm \citeby[Proposition~11.20, Steps~1--2]{FeitMS}}, we deduce that \(k=1\) if \(q\equiv11\pmod{12}\) and \(k=-1\) if \(q\equiv5\pmod{12}\).
Let \(M=N_G(P)\). The stabilizer \(M_\theta/T\) has connected Weyl group \(W_0=S_3^3\).
A lift \(y\) of the component \(w\) exchanges the outer \(S_3\) factors.
The two extensions of \(\theta\) with neutral Tits values \(1\) have values \(j,-j\) on \(y\), with \(j^2=k\).
On paired characters, \(\sigma\in\mathcal H_\ell\) has sign \(\sigma(j)/j\).
With the marked prime-field lift \(U\), put \(V=n_0U\).
Both extensions in a pair take \(V\) to \(k^{(f-1)/2}\).
\end{lemma}
\begin{proof}
By Lemma~\ref{exc:e7-scalar-support}, since \(\ell\nmid |W|\), \(P=T_\ell\in\Syl_\ell(G)\) and \(M=N_G(\mathbf T)\).
\(N_G(\mathbf T)/T=W\).
By \citeby[proof of Proposition~11.20, Step~1]{FeitMS}, the simple pairs are
\((\alpha_0,\alpha_1),(\alpha_2,\alpha_4),(\alpha_6,\alpha_7)\).
The component \(w=-w_{0,E_6}\) exchanges the outer pairs, where
\(w_{0,E_6}\) is the longest element on \(\alpha_1,\ldots,\alpha_6\).
Next, we let \(n_0,n_E\) be the positive Tits lifts of \(-I,w_{0,E_6}\).
Next, we set \(y=n_0n_E^{-1}\).
By \citeby[proofs of Propositions~11.21 and~11.22, Step~1]{FeitMS}, \(n_0n_i=n_in_0\)
on the simple lifts \(n_i\), and \(n_0^2=z\).
\(n_E^2\) is central of order dividing \(2\) in simply connected \(E_6\).
Since \(|Z(E_{6,\mathrm{sc}})|=3\), \(n_E^2=1\) and \(y^2=z\).
On the middle \(A_2\), a coroot sign \(t\) adjusts the two conjugation signs of \(y\) on simple lifts \(n_2,n_4\).
Indeed, the Cartan matrix \(C_{A_2}\) is invertible modulo \(2\).
Since \(w(t)=t\) and \(t^2=1\), \((ty)^2=z\).
Next, write \(y\) for the adjusted representative, with \(yn_iy^{-1}=n_i\) for \(i=2,4\).

Let \(M_0\) be the preimage of \(W_0\) in \(M\).
The subsystem \(A_2^3\) has Tits kernel generated by \(\alpha^\vee(-1)\), with \(\theta(\alpha^\vee(-1))=1\).
Thus, the line \(\lambda_0\) on \(M_0\) extends \(\theta\) with \(\lambda_0(n_\alpha)=1\) on the subsystem Tits lifts.
Since \(\lambda_0^y=\lambda_0\), it has extensions \(\lambda_\pm\), with \(\lambda_\pm(y)=\pm j\).
Choose rational models \(D_1,D_2,D_3\) for the three \(S_3\) factors.
If \(D_1\not\simeq D_3\), the tensor model over \(M_0\) induces irreducibly to \(M_\theta\).
If \(D_1=D_3\), \(y(u_1\otimes u_2\otimes u_3)=\pm j(u_3\otimes u_2\otimes u_1)\).
Given \(\sigma\in\mathcal H_\ell\), the matrices of \(D_i\) are rational.
If \(\theta^\sigma=\theta^{-1}\), conjugation by \(n_0\) fixes the Tits lifts and \(y\).
Thus, the sign on \(\lambda_\pm\) is \(\sigma(j)/j\).
By \citeby[proof of Proposition~11.20, Step~1]{FeitMS}, \(w(s)=zs\).
Thus, on the regular torus, \(w([s,t_0])=[s,-t_0]\).
\(W_0\) fixes \([s,t_0]\).
Consequently, the outer diagonal acts by \(\lambda_\pm(y)\mapsto -\lambda_\pm(y)\) and fixes \(\lambda_0\) on \(M_0\).

Let \(U\) lift the marked prime-field map \(F_r\) and put \(V=n_0U\).
Then, \(\theta^V=\theta\), the Weyl matrices \(D_i\) are \(V\)-fixed and \(V^f=n_0^{f-1}=z^{(f-1)/2}\).
Since \(f\) is odd, the scalar \(k^{(f-1)/2}\) has \(f\)-th power \(k^{(f-1)/2}\).
Set the scalar on \(V\) to \(k^{(f-1)/2}\) in both extensions.
If \(D_1\not\simeq D_3\), the sign change at \(y\) has conjugator \(\operatorname{diag}(I,-I)\) on the two induced blocks.
\(k^{(f-1)/2}\) at \(V\) is invariant under \(\operatorname{diag}(I,-I)\).

By \citeby[proof of Proposition~11.20, Step~1]{FeitMS}, the central cocharacter
\(v=2(\omega_3^\vee-\omega_5^\vee)\) satisfies \(v(-1)=z\) and \(w(v)=-v\).
Next, in the regular overgroup, let \(h=[v(a),c]\), where \(a^{-r-1}=-1\) and \(c^{r-1}=-1\).
Next, choose \(c\) of order \(2(r-1)_2\).
The discrepancy for \(V\) is \([z,-1]=1\).
Since \(f\) is odd, \(h\) is rational in the marked torus \(\widetilde T\), and \(c^2\) is a nonsquare in \(\mathbb F_q^\times\).
The element \(h\) centralizes each derived \(A_2\) factor and \(V\).
\(h^2=[v(a)^2,1][1,c^2]\), with the first factor inner.
Thus, \(h\) exchanges the extensions induced by \(\lambda_+,\lambda_-\) via the sign at \(y\).
The scalar \(k^{(f-1)/2}\) on \(V\) is fixed by \(h\).
\end{proof}

\begin{proposition}[Pairs and singletons]
\label{exc:e7-six-scalar-compare}
The rational series of \(\bar s\) has \(9\) singletons and \(9\) pairs by {\rm \citeby[Proposition~11.20, Step~2]{FeitMS}}.
Each \(\chi\) in the series has a partner \(\psi\in\Irr(M)\) with the comparison \(\succeq_c\) and central value
\(\chi(z)/\chi(1)=\psi(z)/\psi(1)=k.\)
\end{proposition}
\begin{proof}
\hypertarget{work-E7T51}{}
We order the unequal labels \(D_1,D_3\) alike on the two sides.
Let \([s,t_0]\) be the regular lift, with \(t_0=1\) if \(k=1\).
If \(k=-1\), choose \(t_0\) of order \(2(r-1)_2\), with \(t_0^r=-t_0\).
By \citeby[Proposition~11.20, Steps~2, 4 and~5]{FeitMS}, an unequal triple \((D_1,D_2,D_3)\) gives a regular character \(\widetilde\rho\) with irreducible rational restriction \(\rho\). Under a Galois exponent \(A\), its quotient twist is dual to \(b_A=(-1)^{e(A)}t_0^{A-1}\), with \(e(A)=0\) for \(A\equiv\pm1\pmod{12}\) and \(e(A)=1\) for \(A\equiv\pm5\pmod{12}\).

Locally, \([s,t_0]\) has stabilizer \(W_0\). For \(A\equiv-1\pmod6\), conjugation by \(n_0\) inverts \(s\), fixes \(t_0^A\), and fixes the lifts of \(W_0\). The corrected first coordinate is \(z^{e(A)}s\), so \(b_A\) also gives the local twist.
Since \(r\equiv q\pmod{12}\) and \(t_0^{r-1}=k\), both cases give \(b_r=1\).
Consequently, each regular parent has \(\widetilde\rho^{F_r}=\widetilde\rho\).
Thus, \(\rho\) is rational and \(\phi\)-invariant.
By \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}, \(\widehat\rho\) is the unique real extension over \(\langle F_r\rangle\) and is rational.
Locally, \(V\) acts by \(k^{(f-1)/2}\) by Lemma~\ref{exc:e7-six-component}.
A field intertwiner \(B\) on \(\widetilde\rho\) is proportional to the chosen \(B_0\) on \(\rho\) on each side.
Since \(B_0^f\) has the given value, we choose \(B=B_0\).
The ratios agree on \(\mathbb F_q^\times\) by \(b_A\) and on \(V\) by \(k^{(f-1)/2}\).
The quotient generators are \(\mathbb F_q^\times,V\), and the common lift \([s,t_0]\) gives both central scalars.

\hypertarget{work-E7T54}{}
Next, let \(\mathbf T_b\) with mark \(-b\).
On each \(A_2\) plane, \(b\) acts by a Coxeter element.
If \(i\in\{1,2\}\), take the lifts \(a_i\) of order \(3\).
Next, we set \(a_3=ya_1y^{-1}\) and \(n_b=a_1a_2a_3\).
Then, \(n_b^3=1\), \(F_r(n_b)=n_b\) and \(yn_by^{-1}=n_b\).
Since \(b\in W_0\), the change from \(-I\) to \(-b\) is in the connected centralizer of \(\bar s\) with the same rational form.
Let \(L_+\) be the saturated cocharacter lattice for \(w=+I\), and put \(\mathbf L=C_{\mathbf G}(\mathbf T_{L_+})\).
The space \(L_+\otimes\mathbb Q\) is the middle \(A_2\) plane plus the outer diagonal \(\{(x,x)\}\).
Its perpendicular \(V_\perp\) has dimension \(3\) and contains no root of \(A_2^3\).
The pointwise Weyl stabilizer of \(L_+\) contains \(w\), with \(w|_{V_\perp}=-I\).
Thus, the roots of \(\mathbf L\) span \(V_\perp\).
Among simply laced rank-\(3\) systems, only \(A_1^3\) has \(-I\) in its Weyl group.
Since \(b\) acts with order \(3\) on \(\{(x,-x)\}\), it cycles the three \(A_1\) root lines.
Thus, \(L_{\rm der}\simeq\mathrm{SL}_2(q^3)\).
An element of \(W_0\) acting trivially on \(L_+\) must fix the middle \(A_2\) plane and the outer diagonal \(\{(x,x)\}\).
Hence, all three \(S_3\) actions are trivial.
In \(L\), the weight inertia quotient is \(\langle w\rangle\).
The lifted centralizer in \(\widetilde L^*\) is a torus.
Thus, \(\widetilde\psi\) is irreducible signed torus induction, with \(\widetilde\psi|_L=\psi_++\psi_-\).
The outer diagonal induced by \(h\) has \(\psi_+^h=\psi_-\).

Take a nondegenerate additive character \(\lambda\) of the root group \(U_1\simeq(\mathbb F_{q^3},+)\) in \(L_{\rm der}\).
Next, we let \(\Gamma_\lambda=\operatorname{Ind}_{U_1}^{L}\lambda\).
Gelfand--Graev multiplicity one for \(\widetilde\psi\) and reciprocity give that \(\langle\Gamma_\lambda,\psi_++\psi_-\rangle_L=1\).
The additive character \(\lambda^h\) selects the other constituent of \(\widetilde\psi|_L\).
The derived torus acts on \(U_1\) by \((\mathbb F_{q^3}^{\times})^2\).
Hence, the orbits of nonzero \(\lambda\) correspond to \(\mathbb F_{q^3}^\times/(\mathbb F_{q^3}^{\times})^2\).
If \(\sigma\) inverts \(\bar s\), we correct by the rational \(n_0\).
On each \(A_1\) factor \(n_0\) inverts the torus and satisfies \(n_0mn_0^{-1}=m\) for the Tits reflection lift \(m\).
The difference between conjugation by \(n_0\) and by \(m\) is a torus scaling by \(d\).
Since that scaling fixes \(m\), \(\alpha^\vee(d)=1\).
Injectivity of the coroot \(\alpha^\vee\) gives that \(d=1\).
The product \(m(n_bmn_b^{-1})(n_b^2mn_b^{-2})\) is rational and induces conjugation by \(n_0\) on \(L_{\rm der}\).
Consequently, for exponent \(a\) of \(\sigma\) on \(\mu_r\), the corrected permutation of \(\{\psi_+,\psi_-\}\) has sign \((a/r)\), since \(3f\) is odd.

\hypertarget{work-E7T55}{}
Let \(I\) be signed induction from \(\{\psi_+,\psi_-\}\) to the pair \(\{\chi_+,\chi_-\}\) with \(D_1=D_3\).
The diagonal gives the rows \((A,B),(B,A)\) of the matrix of \(I\).
By restriction and transitivity, \(\widetilde\chi\) has signed torus multiplicity \(A+B\).
By \citeby[Proposition~11.20, Step~2]{FeitMS}, \(\widetilde\chi\) is the unique parent of \(\chi_+,\chi_-\) in the chosen lifted series.
For \(-b\), the element relative to opposition is \(bw_{0,R}\), where \(R=A_2^3\).
On \(R\), based opposition is conjugation by \(w_{0,R}\).
Thus, the value at \(bw_{0,R}\) is the product of three \(S_3\) values at a \(3\)-cycle, up to sign.
At \(b\), the two linear values are \(1,1\) and the deleted permutation value is \(-1\).
Consequently, \(A+B=\pm1\), so \(A\ne B\).
By \citeby[Proposition~11.20, Step~3]{FeitMS}, the sum \(\chi_++\chi_-\) is rational. Thus, \(A\ne B\) distinguishes the two permutations on \(\{\chi_+,\chi_-\}\).
By \citeby[Proposition~3.3]{ExcDLTrace}, the alternating trace for \(I\) is integral, so \(I(\psi^\sigma)=I(\psi)^\sigma\).
Hence, the source permutation on \(\{\psi_+,\psi_-\}\) determines the target permutation on \(\{\chi_+,\chi_-\}\).
Conjugation by \(n_0\) on \(G\) is inner.
If \(2\nmid r\), \citeby[Theorems~3.3.7 and~3.3.8]{GeckMalle} gives independence of \(I\) from \(\mathbf P\).

Let \(a\equiv\ell^u\pmod r\) for \(\sigma\in\mathcal H_\ell\).
By Section~\ref{sec:prelim}, the \(9\) pairs have sign \((a/r)=\sigma(j)/j\).
Given a global member \(\chi\), let \(c_0\) be complex conjugation.
Set \(\tau=c_0\) when \(\chi^{c_0}=\chi\) and \(\tau=hc_0\) otherwise.
Then, \(\chi^\tau=\chi\) and \(\nu^\tau=\nu^{-1}\) for each odd field quotient character \(\nu\).
Thus, a unique extension \(\widehat\chi\) satisfies \(\widehat\chi^\tau=\widehat\chi\).
Given a diagonal or coefficient action \(d\), \((\widehat\chi^d)^\tau=(\widehat\chi^\tau)^d\).
Locally, the scalar \(k^{(f-1)/2}\) on \(V\) from Lemma~\ref{exc:e7-six-component} is fixed under \(d\).
On \(\langle z,c^2\rangle\), the common central character \(\lambda\) has \(\lambda(z)=k\).
Thus, the field preimages and their \(h\)-conjugates satisfy \(\succeq_c\).
\end{proof}

\subsectionanchor{exc:e7-scalar-four}
Assume that \(q\equiv-1\pmod4\), \(\ell>7\) and \(\ell\mid q+1\).
Thus, \(r\equiv3\pmod4\) and \(f\) is odd.
The two surviving elements \(\bar s\) of order \(4\) have rational lifts \(s\), with central value \(1\) at \(z\) for \(\chi\in\mathcal E(G,\bar s)\).
The connected roots have type \(R=D_4A_1^2\) or \(R=A_3^2A_1\).
On \(R=D_4A_1^2\), the component transposes two \(D_4\)-nodes and exchanges the \(A_1\) factors by \citeby[proof of Proposition~11.22, Step~1]{FeitMS}.
On \(R=A_3^2A_1\), it exchanges the \(A_3\) factors with opposition and fixes \(A_1\) by \citeby[proof of Proposition~11.24, Step~1]{FeitMS}.

\begin{lemma}[Local characters at order four]
\label{exc:e7-four-scalar-local}\leavevmode\hypertarget{work-E7T97}{}
In both series, the characters \(\psi\in\Irr(M)\) are rational and fixed by \(F_r\).
For a Weyl label \(\eta\) with orbit of size \(2\), the adjoint extensions give \(\succeq_c\) at \(M\).
At a fixed label, \(\psi_+,\psi_-\) are exchanged by the outer diagonal \(d\).
The comparison \(\succeq_c\) follows when both partners \(\chi_+,\chi_-\) are \(\mathcal H_\ell\)-fixed.
\end{lemma}
\begin{proof}
By Lemma~\ref{exc:e7-scalar-support}, \(M=N_G(\mathbf T)\) since \(\ell\nmid |W|\).
In the adjoint \(D\), write \(\theta_D\) for the torus character at \(s\).
Since \(C(s)=C(s)^\circ\) upstairs, the Weyl stabilizer of \(\theta_D\) is \(W(R)\).
Let \(V_R\) be the Tits group of \(R\).
The neutral coroot signs \(u\in T\cap V_R\) satisfy \(\theta_D(u)=1\).
Thus, the extension \(\lambda_D\) on \(TV_R\) has value \(1\) on \(V_R\).
Whenever \(\eta\in\Irr(W(R))\), the product \(\lambda_D\eta\) induces irreducibly to \(N_D(T)\).
The Weyl models \(\eta\) are rational and fixed by \(F_r\).
A field or coefficient power gives \(\theta_D\) or \(\theta_D^{-1}\).
Conjugation by the rational longest lift \(n_0\) corrects inversion and centralizes \(V_R\).
Hence, each adjoint local character \(\widetilde\psi\) is rational and \(F_r\)-fixed.
The nontrivial character of \(D/S\) changes \(s\) to \(zs\).
The correction to \(s\) acts on component characters by \(\eta\mapsto\eta^y\).
If \(\eta\ne\eta^y\), both adjoint characters restrict to \(\psi\in\Irr(N_S(P))\).
By \citeby[Propositions~11.22 and~11.24]{FeitMS}, the adjoint global characters \(\widetilde\chi\) have the same orbits of \(\eta\).
\(\widetilde\chi\) is rational and \(\widetilde\chi^{F_r}=\widetilde\chi\).
Each adjoint character has an extension \(\widehat\rho\) to the odd field group \(\langle F_r\rangle\).
The unique real choice of \(\widehat\rho\) is rational.
The quadratic character \(\varepsilon\) of \(D/S\) extends rationally over \(\langle F_r\rangle\).
Since \(\widehat\rho\varepsilon\) is real, the other normalization is \(\widehat\rho\varepsilon\).
Thus, the singleton characters satisfy \(\succeq_c\).

For split restriction, let \(\theta\) be the weight on \(T\le G\).
The inertia quotient contains \(W(R)\) and the based symmetry represented by \(y=n_0n_E^{-1}\), as in Lemma~\ref{exc:e7-six-component}.
Thus, \(y^2=z\).
On the neutral Tits generators \(n_\alpha\) for \(\alpha\in R\), conjugation by \(y\) differs by signs \(\beta^\vee(-1)\) from the based action.
Given \(\beta\in R\), \(\theta(\beta^\vee(-1))=1\).
Since \(\theta(z)=1\), the two line extensions \(\lambda_+,\lambda_-\) have values \(1,-1\) at \(y\).
For the \(D_4\) factor, a graph-fixed \(\eta\in\Irr(W(D_4))\) has rational extensions to \(W(B_4)\).
The ordered bipartitions over \(\eta\) give both extensions.
The equal \(A_1\) factors have the tensor flip \(u\otimes v\mapsto v\otimes u\).
On the two \(A_3\) factors, the longest elements \(w_{0,1},w_{0,2}\) induce opposition.
After correction by \(w_{0,1}w_{0,2}\), the component acts by \(u\otimes v\mapsto v\otimes u\).
Thus, both models are over \(\mathbb Q\).
Conjugation by \(n_0\) corrects inversion of \(\theta\) and fixes \(y\) and these Weyl matrices.
Induction yields \(\psi_\pm\) with rational values and \(\psi_\pm^{F_r}=\psi_\pm\).
The regular weight on \(y\) differs by the quadratic character of \(D/S\).
Thus, the outer diagonal acts by \(\psi_+\mapsto \psi_-\).

By \citeby[Lemma~11.14 and proofs of Propositions~11.22 and~11.24]{FeitMS}, the global characters \(\chi_+,\chi_-\) are \(F_r\)-fixed and \(\chi_++\chi_-\) is rational.
Take an outer diagonal \(d\) over \(\mathbb F_r\).
Then, \(d^2\in S\) and \(F_r(d)=d\).
The image of \(d\) in \(D/S\) is nontrivial since \(f\) is odd.
For one member \(\chi\), set \(\tau=c\) if \(\chi^c=\chi\), and \(\tau=dc\) otherwise, with \(c\) complex conjugation.
Then, \(\chi^\tau=\chi\) and \(\nu^\tau=\nu^{-1}\) for each character \(\nu\) of the odd field quotient \(\langle F_r\rangle\).
We normalize by the unique extension \(\widehat\chi\) with \(\widehat\chi^\tau=\widehat\chi\).
On characters, \(\tau\) satisfies \((\widehat\chi^\sigma)^\tau=(\widehat\chi^\tau)^\sigma\) for each \(\sigma\) in the coefficient stabilizer.
Locally, the unique real extension \(\widehat\psi_+\) has \(d\)-conjugate \(\widehat\psi_-\).
By Sylow conjugacy, \(d\) has a representative in \(N_D(P)\).
If \(\chi_\pm^\sigma=\chi_\pm\), the normalized extensions satisfy \(\widehat\chi_\pm^\sigma=\widehat\chi_\pm\) and \(\widehat\psi_\pm^\sigma=\widehat\psi_\pm\).
Inflation from \(S\) to \(G\) gives central value \(1\) at \(z\) on both sides.
\end{proof}

\begin{proposition}[The \(D_4A_1^2\) class]
\label{exc:e7-four-orthogonal}\leavevmode\hypertarget{work-E7T99}{}
The eligible characters in the \(D_4A_1^2\) case of
{\rm Lemma~\ref{exc:e7-quasi-scalar-cut}} satisfy \(\succeq_c\) at \(M\).
For each diagonal pair, \(\sigma(\sqrt{-r})=\sqrt{-r}\) implies \(\chi_\pm^\sigma=\chi_\pm\).
\end{proposition}
\begin{proof}
By Lemma~\ref{exc:e7-four-scalar-local}, consider only \(\chi_+,\chi_-\).
In \citeby[Proposition~11.22, Step~1]{FeitMS}, we put \(v=\omega_1^\vee+\omega_6^\vee\), \(t=\omega_1^\vee-\omega_6^\vee\), \(s=v(i)\) and \(a=\alpha_0+\alpha_7\).
In \(E_7\), choose \(\alpha^\vee=\alpha\).
The roots \(\alpha_0,\alpha_7\) are orthogonal.
The component fixes \(a\) and acts by \(t\mapsto -t\).
The vector \(t\) has squared length \(2\) and is perpendicular to \(a\) and \(D_4\).
The vector \(a\) is conjugate to \(\omega_6^\vee\).
Indeed, \(\omega_1^\vee=-\alpha_0\), and \(\omega_6^\vee=\omega_1^\vee-t\) is an orthogonal root sum.
In \(\alpha_0^\perp\), the roots form \(D_6\).
The group \(W(D_6)\) is transitive on them.
Consequently, \(\mathbf L=C_{\mathbf G}(a(\mathbf G_m))\) has simply connected derived factors \(D_5,A_1\).
In \(D_5\), no root is perpendicular to \(D_4\).
Thus, the separate \(A_1\) is the root system \(\{\pm t\}\).

The cocharacter \(a\) defines the parabolic.
The element \(s_{\alpha_0}s_{\alpha_7}\) belongs to the connected centralizer of \(s\) and acts by \(a\mapsto -a\).
Thus, the negative mark corrected by \(s_{\alpha_0}s_{\alpha_7}\) fixes \(a\).
By Lang's theorem in \(C(s)^\circ\), the modified mark gives \(\mathcal E(G,\bar s)\).
The dual Levi intersection has \(D_4\) and split tori on \(A_1^2\).
For graph-fixed \(\tau\in\Irr(W(D_4))\), take the corresponding regular Levi character \(\widetilde\psi\).
The component fixes \(a\), so its representatives lie in \(\mathbf L\).
Since the nontrivial quotient twist fixes \(\tau\), \(\widetilde\psi|_L=\psi_++\psi_-\).
By \citeby[\S6]{ExcAMJordan}, Harish--Chandra induction of \(\widetilde\psi\) has label \(\tau\) on \(D_4\) and \(1+\mathrm{St}\) on each rational \(A_1\).
Thus, each invariant target \(\chi\) with entry \(\tau\) has multiplicity \(1\), independently of \(\chi(1)\).
The rational regular parabolic \(\widetilde P_a\) surjects onto \(\widetilde G/G\).
Hence, restriction to \(G\) of induction from \(\widetilde L\) is induction from \(L\) of \(\widetilde\psi|_L\).
The matrix \(B\) between \((\psi_+,\psi_-)\) and \((\chi_+,\chi_-)\) has column sums \(1\).
The outer diagonal \(d\) exchanges both pairs, so \(B\) is a permutation matrix.

The pair \(\psi_+,\psi_-\) is stable under coefficient operations.
Indeed, \((v,t)=-2\) and \(s_t(v)=v+2t=-v+4\omega_1^\vee\), so \(s_t(s)=s^{-1}\).
The rational reflection \(s_t\) acts only on the isolated \(A_1\) factor and fixes the label \(\tau\).
After \(s_t\), the lift differs by a \(\widetilde L/L\) twist.
Next, we put \(H=(\mathbf L_{\rm der})^F\).
Restriction of \(\widetilde\psi\) to \(H\) is multiplicity free.
Each of \(\psi_+,\psi_-\) restricts to one \(L\)-orbit \(O_\pm\) on \(\Irr(H)\), with \(O_+\cap O_-=\varnothing\).
The factorization is \(H=H_D\times\mathrm{SL}_2(q)\), with spin factor \(H_D\).
On the dual of \(\mathrm{SL}_2(q)\), the image of \(s\) is a nontrivial projective involution, since \(t(s)=-1\).
By \citeby[Theorem~B]{SpinSFT}, its two constituents \(\rho_\pm\) have values in \(\mathbb Q(\sqrt{-r})\).

On \(H_D\), choose the dual lift \(s_0\) in \(\mathrm{SO}_{10}\).
Next, we write \(\delta\) for the rational form of \(D_5\).
The four torus coordinates on \(D_4\) can be \(+1\).
The fifth coordinate is \(-1\), since \(s_t\) fixes this factor and inverts \(s\), leaving precisely \(D_4\).
The eigenspaces of \(s_0\) for \(1,-1\) have dimensions \(8,2\).
Thus, \(F(s_0)\ne -s_0\), and isotypy from \(s_0\) gives the series on \(H_D\).
By \citeby[Theorem~A]{SpinSFT}, the characters in \(\mathcal E(\mathrm{SO}_{10}^{\delta}(q),s_0)\) are rational.
The sign of \(\mathrm{SO}_{10}^{\delta}(q)/\Omega_{10}^{\delta}(q)\) corresponds to \(s_0\mapsto-s_0\), in a distinct class from \(s_0\).
Thus, restriction to \(\Omega_{10}^{\delta}(q)\) is irreducible, and inflation to \(H_D\) is rational.
Thus, \(\sigma(\sqrt{-r})=\sqrt{-r}\) gives \(\xi^\sigma=\xi\) for \(\xi\in O_+\cup O_-\).
The disjoint orbits \(O_+,O_-\) distinguish the two characters \(\psi_+,\psi_-\).
Since \(B\) is a permutation matrix, \(\chi_\pm^\sigma=\chi_\pm\).
By \citeby[Lemma~2.3(c)]{RSST}, \(\mathcal H_\ell\) fixes \(\sqrt{-q}\), since \(d=2\).
Thus, it fixes \(\sqrt{-r}\) as \(f\) is odd.
By Lemma~\ref{exc:e7-four-scalar-local}, we obtain \(\succeq_c\).
\end{proof}

\begin{proposition}[The \(A_3^2A_1\) class]
\label{exc:e7-four-two-a}\leavevmode\hypertarget{work-E7T127}{}
The singleton characters and diagonal pairs in the \(A_3^2A_1\) case of
{\rm Lemma~\ref{exc:e7-quasi-scalar-cut}} satisfy \(\succeq_c\) at \(M\).
\end{proposition}
\begin{proof}
Take a pair above \((\lambda,\lambda,\epsilon)\), with \(\lambda\vdash4\) and outside \(A_1\) label \(\epsilon\).
On the first \(A_3=D_3\), we choose the unit axes \(a=(1,-1,-1,1)/2\), \(b=(1,1,-1,-1)/2\), \(c=(1,-1,1,-1)/2\).
The second factor has axes \(a',b',c'\).
Based opposition is \((x_1,x_2,x_3,x_4)\mapsto(-x_4,-x_3,-x_2,-x_1)\).
Thus, it acts by \(a\mapsto -a\) and fixes \(b,c\).
Choose a generic integral cocharacter \(u_0\) in the plane of \(b+c+b'+c'\) and the outside root of \(A_1\).
By \citeby[proof of Proposition~11.24, Step~1]{FeitMS}, the component and mark fix \(u_0\).
Hence, \(u_0\) gives a rational Levi \(\mathbf J\) and rational parabolic \(\mathbf P_{u_0}\).
The component has a representative in \(\mathbf J\).
Since \(b+c=(1,0,0,-1)\), the isotropic-line Levi roots are \(b-c\) and \(b'-c'\).
On the outside \(A_1\), the intersection is the split torus \(T_1\).

Every partition of \(4\) has empty \(2\)-core.
Also, a relative character \(\eta\in\Irr(W(B_2))\) on either unitary factor has constituent \(\tau\in\{1,\mathrm{St}\}\) of multiplicity \(1\) on the rank-one subgroup \(W(A_1)\).
If \(\eta(1)=1\), its restriction is linear.
If \(\eta(1)=2\), the reflection has eigenvalues \(1,-1\).
For the target \((\lambda,\lambda,\epsilon)\), choose \((\tau,\tau)\) on the middle \(A_1\) factors.
The component in \(W(\mathbf J)\) fixes \((\tau,\tau)\).
Hence, the regular Levi character \(\widetilde\psi\) restricts to \(\psi_++\psi_-\).
To check the pair under \(\sigma\), put \(\beta_\pm=a\pm a'\).
The vectors \(\beta_\pm\) are orthogonal to \(u_0\).
The vectors \(\beta_\pm\) have weight class \((2,2,0)\), in the root lattice by \citeby[(11.11)]{FeitMS}.
Since \((\beta_\pm,\beta_\pm)=2\), they are roots of \(E_7\).
On the lift \(s=(iI_4,I_4,I_2)\), both roots have value \(-1\).
Thus, \(s_{\beta_+}s_{\beta_-}\) multiplies \(s\) by \((2a)(-1)=s^2\), acts by \(s\mapsto s^{-1}\) and fixes the labels \((\tau,\tau)\).
By Lang's theorem in \(C_{\widetilde{\mathbf J}^*}(s)^\circ\), the series of \(s^{-1}\) differs by a \(\widetilde J/J\) twist.

In the regular groups, \((\lambda,\lambda,\epsilon)\) has induction coefficient \(1\) for either \(\epsilon\).
If \(\tau=1\), the same source has coefficient \(1\) at the semisimple pair with partitions \((4),(4)\), whereas for \(\tau=\mathrm{St}\), it has coefficient \(1\) at the regular pair with partitions \((1^4),(1^4)\).
Restriction and the common diagonal \(d\) give permutation matrices \(B_0,B_\lambda\) by Proposition~\ref{exc:e7-four-orthogonal}.
For exponent \(u\) on \(\mu_r\), the split Whittaker character \(\lambda_{\rm reg}\) changes by conjugation with \((2\rho^\vee)(\sqrt u)\).
The pair permutation has sign \(+1\) exactly when \(u\) is a square in \(\mathbb F_q^\times\).
Rational Alvis--Curtis duality gives sign \(+1\) under the same condition on \(u\) for the semisimple pair.
By \citeby[Lemma~2.3(c)]{RSST}, \(\mathcal H_\ell\) fixes \(\sqrt{-q}\).
Thus, the sign is \(+1\) on both pairs since \(r\equiv3\bmod4\) and \(f\) is odd.
The matrix \(B_0\) gives \(\psi_\pm^\sigma=\psi_\pm\).
The matrix \(B_\lambda\) gives \(\chi_\pm^\sigma=\chi_\pm\) at \((\lambda,\lambda,\epsilon)\).
The field normalization in Lemma~\ref{exc:e7-four-scalar-local} gives \(\succeq_c\).
\end{proof}

\subsectionanchor{exc:e7-scalar-odd-section}

\begin{lemma}[The neutral root character]
\label{exc:e7-neutral-character}\leavevmode\hypertarget{work-E7T179}{}
Let \(G=E_{7,\mathrm{sc}}(q)\), where \(q=r^f\) with \(r,f\) odd.
Next, fix an odd prime \(\ell\mid q+1\) and a torus \(\mathbf T\) with Frobenius \(-q\) on \(X(\mathbf T)\).
Let \(T=\mathbf T^F\), \(W=W(E_7)\), and take \(P\in\Syl_\ell(N_G(\mathbf T))\).
By {\rm Lemma~\ref{exc:e7-scalar-support}}, \(P\in\Syl_\ell(G)\) has image \(Q\in\Syl_\ell(W)\) and \(M=\N_G(P)\) satisfies \(T\cap M=T_*=T_\ell C_{T_{\ell'}}(Q)\).
The local weights in \(M\) are restrictions to \(T_*\).
Let \(s\in T^*\) have weight \(\theta\in\Irr(T)\), and let \(R\) consist of the roots with value \(1\) on \(s\).
Next, we let \(\mathbf K_R\) be generated by \(\mathbf T\) and the primal subgroups for \(R\).
There is a unique linear character \(\kappa_s\) of \(\mathbf K_R^F\) with \(\kappa_s|_T=\theta\) and \(H_0\le\ker\kappa_s\), where \(H_0\) is the image of \(\mathbf H^F\) for the simply connected derived cover \(\mathbf H\).
For root or coefficient actions \(d\), \(\kappa_{s^d}=\kappa_s^d\).
For a regular lift \(\widetilde s\), we have that the character \(\kappa_{\widetilde s}\) restricts to \(\kappa_s\).
\end{lemma}
\begin{proof}
If \(\alpha,\beta\in R\) and \(\alpha+\beta\) is a root, \((\alpha+\beta)(s)=1\).
Thus, \(R\) is closed, and scalar \(F\) fixes the subsystem \(R\) and the group \(\mathbf K_R\).
Let \(\mathbf H\) be the simply connected cover of \([\mathbf K_R,\mathbf K_R]\).
Next, we write \(H_0\) for the image of \(\mathbf H^F\).
The full preimage of \(\mathbf T\cap[\mathbf K_R,\mathbf K_R]\) in \(\mathbf H\) is its maximal torus \(\mathbf T_H\).
\(T\cap H_0\) is the image of \(\mathbf T_H^F\).
Its cocharacter lattice has basis \(\{\beta^\vee:\beta\in\Delta(R)\}\).
Thus, \(\mathbf T_H^F\) is generated by \(\beta^\vee(\mu_{q+1})\) for \(\beta\in\Delta(R)\).
By torus duality, \(\theta\) is trivial on these subgroups.

If \(x\in\mathbf K_R^F\), choose a lift \(\widehat x\) in \(Z(\mathbf K_R)^\circ\times\mathbf H\).
Its Frobenius discrepancy \(\widehat x^{-1}F(\widehat x)\) lies in the central kernel over \(\mathbf T\).
By \citeby[corollary to Theorem~1]{LangFF}, we choose \(t_0\) in the covering torus with \(t_0^{-1}F(t_0)=\widehat x^{-1}F(\widehat x)\).
Therefore, \(\widehat x t_0^{-1}\) is rational, and \(t_0\) maps into \(T\).
Thus, \(\mathbf K_R^F=TH_0\).
Since \(H_0\lhd\mathbf K_R^F\) and \(\theta(T\cap H_0)=1\), the formula \(\kappa_s(th)=\theta(t)\) is unique.
Also, its restrictions to \(T,H_0\) give \(\kappa_{s^d}=\kappa_s^d\).
Given a lift \(\widetilde s\), the coroot groups \(\beta^\vee(\mu_{q+1})\) agree in the two images of \(H_0\).
A central twist changes \(\kappa_{\widetilde s}|_{\widetilde T}\) and is trivial on \(H_0\).
The argument covers any subsystem \(R\) and includes non-Levi subgroups \(\mathbf K_R\).
\end{proof}

\begin{proposition}[Connected centralizers]
\label{exc:e7-scalar-connected}\leavevmode\hypertarget{work-E7T180}{}
Suppose that \(s\ne1\), \(C_{\mathbf G^*}(s)\) is connected and
\(\mathcal E(G,s)\cap\Irr_{\ell'}(G)\ne\varnothing.\)
If \(2\nmid f\), we have the mixed comparison \(\succeq_c\) on \(M\).
Given \(\ell\in\{3,5,7\}\), the local labels belong to \(\Irr_{\ell'}(Y)\) for \(Y=\N_{W(R)}(Q)\) after rational conjugation to \(Q\le W(R)\).
\end{proposition}
\begin{proof}
By Lemma~\ref{exc:e7-scalar-support}, we may take \(Q\le W_s=W(R)\).
Given any neutral root \(\alpha\), the reflection formula gives \(s_\alpha(\widetilde s)=\widetilde s\) for every regular lift \(\widetilde s\).
Thus, in \(W\), we find stabilizer \(W(R)\) for \(\widetilde s\).
A diagonal self-twist of \(\widetilde\chi\) would require \(\widetilde s z_0\) in the Weyl orbit of \(\widetilde s\) for some central \(z_0\ne1\).
But \(w\widetilde s=\widetilde s z_0\) implies \(w\in W_s=W(R)\) and so \(z_0=1\).
Thus, the quotient formula gives \(\langle\widetilde\chi|_G,\widetilde\chi|_G\rangle_G=1\).
\(\widetilde\psi\) has only the self-twist \(1\).
The weight argument gives that \(\widetilde\psi|_M\) is irreducible.
Indeed, \(T_{\ell'}=C_{T_{\ell'}}(Q)[T_{\ell'},Q]\) by \citeby[Theorem~4.34]{IsaacsFGT}.
Given a \(Q\)-fixed weight \(\theta\), the subgroup \([T_{\ell'},Q]\) lies in \(\ker\theta\).
Thus, \(\theta\) is determined by \(\theta|_{T_*}\).

Write \(C=C_{\mathbf G^*}(s)^F\).
The global labels are unipotent \(\ell'\)-degree characters of \(C\).
The minimal \(2\)-split Levi is the torus \(T^*\).
The relative labels lie in \(\Irr_{\ell'}(W(R))\).
The eligible classical unipotent characters \(\eta\) are rational.
For a proper \(E_6\) component, irrational labels are outside \(\Irr_{\ell'}(C)\) on this mark.
Also, the scalar \(F\) fixes each component of \(R\).
The ambient \(-I\) acts by \(s^{-1}\mapsto s\) and induces opposition up to \(W(R)\)-conjugation.
Its action on \(W(R)\) is inner.
By \citeby[Theorem~B, Proposition~4.6, Corollary~4.7, Table~4.1 and \S4.4]{RSST}, \(\overline{\widetilde\chi}=\widetilde\chi\nu\) for a central quotient character \(\nu\).
Thus, \(\chi=\widetilde\chi|_G\) is real.

On the inertia \(N_G(\mathbf T)_\theta\), we choose \(\kappa_s\) from Lemma~\ref{exc:e7-neutral-character}.
Induce the product \(\kappa_s\eta\) to \(N_G(\mathbf T)\).
If \(\ell>7\), \(Q=1\) and \(M=N_G(\mathbf T)\).
Given a field and coefficient return \(d\), the corrected lift \(\widetilde s^d\) gives the same central character \(\nu_d\) on \(G,M\).
The corrections differ by \(w\in W(R)\), with \(w\widetilde s=\widetilde s\) and inner action on \(W(R)\).
The pure field quotient \(F_0\) has odd order dividing \(f\).
By \citeby[Lemma~2.1]{NTRationalClasses}, each real \(F_0\)-fixed character \(\chi\) has a unique real extension \(\widehat\chi\) over \(F_0\).
The regular diagonal restriction and \(\widehat\chi\) determine the mixed return \(d\) by Proposition~\ref{exc:e7-negative}.

Suppose that \(Q\ne1\), and put \(I=M_{\theta|_{T_*}}\) for a \(Q\)-fixed weight \(\theta\).
The Weyl image \(I/T_*\) is \(Y\).
Indeed, the restriction of \(Q\)-fixed weights to \(T_*\) is injective.
Given \(y\in Y\), choose a Weyl lift \(n_y\) in the preimage of \(\N_W(Q)\).
Sylow conjugacy in the preimage of \(Q\) corrects \(n_y\) to an element of \(M\).
Since \(Y\le W(R)\), \(I\le\mathbf K_R^F\).
Put \(\mu_0=\operatorname{Ind}_I^M(\kappa_s|_I)\).
Its \(T_*\)-weights are distinct conjugates of \(\theta|_{T_*}\), so \(\mu_0\) is irreducible.
The rational correction \(-I\) acts by \(\theta^{-1}\mapsto \theta\), so \(\overline{\mu_0}=\mu_0\).
On the inertia \(A_\eta\) of the final label \(\eta\), take the real field extension of \(\mu_0\) and its matched diagonal restriction on \(A_\eta\).
The weight space \(L_\theta\) for \(\theta|_{T_*}\) has dimension \(1\), since only the coset \(I\) affords \(\theta|_{T_*}\).
Each return operator \(A_d\) restricts to \(L_\theta\).
Thus, the products \(A_dA_e\) and coefficient actions on \(A_d\) give the same scalars on \(L_\theta\) as on \(\mu_0\).
This step depends on reality of \(\mu_0\) alone.

We extend \(\eta\) to its stabilizer.
If \(\ell\in\{5,7\}\), only one component can carry \(\ell\), since \(v_\ell(|W|)=1\).
At \(\ell=5\), we find types \(A_{m-1}\) with \(5\le m\le8\), \(D_5,D_6\) and \(E_6\).
If \(\ell=7\), the types are \(A_6,A_7\).
Given a full-rank \(D_7\), the determinant ratio is \(4/2\), which is not a square.
If \(\ell=3\), \(v_3(|W|)=4\).
The bounds \(v_3((a+1)!)\le a/2\) and \(v_3(a!)\le a/2\) for \(1\le a\le7\) give \(v_3(|W(R)|)\le3\) for classical \(R\) of rank at most \(7\).
Thus, the remaining proper component is \(E_6\).
In type \(E_6A_1\), we have that the determinant ratio \(6/2=3\) is not a square.

Given \(A_{m-1}\) with \(\ell\le m<2\ell\), the normalizer of an \(\ell\)-cycle is \(\operatorname{AGL}_1(\ell)\times S_{m-\ell}\).
By Proposition~\ref{exc:e7-negative}, the core \(\kappa\) gives the residual Specht model \(V_\kappa\).
The occupied runner gives the \(\operatorname{AGL}_1(\ell)\) label.
These characters have values in \(\mathbb Q(\mu_{\ell-1})\).
Root actions on \(S_{m-\ell}\) are inner, and equal inactive factors \(V_i\) have tensor permutations.
For \(D_5,D_6\) at \(\ell=5\), sign vectors in the normalizer are \((\epsilon,\ldots,\epsilon)\) on the \(5\) moving coordinates.
Thus, parity gives \(\operatorname{AGL}_1(5)\) for \(D_5\) and its product with \(\langle-I\rangle\) for \(D_6\).
The root automorphism normalizer adds \(C_2\) in ranks \(5,6\).
The graph element \(\gamma\) exchanges only the global constituents of \((\lambda,\lambda)\).
There is no such bipartition for \(D_5\), and for \(D_6\) the split degree \(\binom63(f^\lambda)^2/2=2\cdot5(f^\lambda)^2\) is divisible by \(5\), where \(f^\lambda\) is the Specht degree.
Next, for \(E_6\) at \(\ell=5\), take the cycle in the \(A_5\) perpendicular to a root \(\alpha\).
The three-subset weights of \(A_5\) have orbits of size \(5\).
Thus, the fixed roots of \(Q\) are \(\pm\alpha\).
Their line stabilizer \(S_6\times\langle s_\alpha\rangle\) gives the normalizer \(\operatorname{AGL}_1(5)\times C_2\).
The full root automorphism normalizer adds \(\langle-I\rangle\).
If \(\ell=3\), the \hyperlink{work-E7T18}{calculation on \(A_2^3\)} gives \(Y=(C_3^3\rtimes C_3)\rtimes(C_2\times C_2)\) in \(W(E_6)\).
Let \(U=C_3^3\rtimes C_3\), with \(U/[U,U]\simeq C_3^2\).
Choose the complementary involutions \(a,b\) on \(\F_3^2\), with \(a(x,y)=(-x,y)\) and \(b(x,y)=(x,-y)\).
Thus, \(Y/[U,U]\simeq\mathfrak S_3\times\mathfrak S_3\).
\(\mathbb Q(\eta)=\mathbb Q\) for \(\eta\in\Irr_{3'}(Y)\), and take value \(1\) on the extra \(-I\).
For non-\(A\) factors, the graph and coefficient actions \(d\) fix the eligible labels \(\eta\), with \(\eta^d=\eta\).
By \citeby{CS}, pair the \(\eta\)-labels.

For the extended Weyl model \(\rho\), write \(\rho(-I)=h\,\mathrm{Id}\), with \(h=\pm1\).
A root return \(v\) on \(\mathbf T\) with field exponent \(j\) has operator \(\rho(v)h^j\) before restriction to \(R\).
The field \(F_r\) fixes the odd complement \(\widehat Q\) in the Tits group \(V\).
A diagonal representative can normalize \(\widehat Q\) after correction.
Changing \(j\) by \(f\) changes \(v\) by \(-I\).
Since \(f\) is odd, \(h^{f+1}=1\) and the two operators \(\rho(v)h^j,\rho(-v)h^{j+f}\) are equal.
Each \(\rho\) is \(\mathcal H_\ell\)-fixed.
Next, induce the product of \(\rho\) with \(L_\theta\).
The factor set \(\alpha\) and the return scalars come from \(L_\theta\).
The global restriction \(\chi\) has matching diagonal twist \(\nu_d\) and unique real extension over \(F_0\).
By Clifford theory on \(T_*\), the characters exhaust the fibre of \(\theta|_{T_*}\).
\end{proof}

\begin{theorem}[Odd field degree]
\label{exc:e7-odd-negative-family}\leavevmode\hypertarget{work-E7T189}{}
Let \(G=E_{7,\mathrm{sc}}(r^f)\), with \(r,f\) odd.
The marked classical comparisons for \(R\), signed Levi comparisons for \(G\) and finite-action comparisons for \(M\), on their stated domains, give \(\succeq_c\) on \(M=\N_G(P)\) for every odd prime \(\ell\mid r^f+1\).
\end{theorem}
\begin{proof}
\hypertarget{work-E7T181}{}If \(s=1\), the weight is trivial.
If \(\ell=3\), the fixed line of \(Q\) gives \(\N_W(Q)=\N_{W(E_6)}(Q)\times\langle-I\rangle\).
If \(\ell=7\), we set \(Q=\langle(1234567)\rangle\) in \(W(A_7)\).
Its moving space has roots \(A_6\) and no perpendicular root of \(E_7\).
Indeed, neither \(e_i-e_j\) nor a half-root with four \(+\) signs is constant on coordinates \(1,\ldots,7\).
Thus, the pointwise stabilizer in \(W\) is \(1\).
The affine group \(\operatorname{AGL}_1(7)\) gives the permutations and \(-I\) gives the other sign.
If \(\ell=5\), the perpendicular roots are the \(A_2\) on coordinates \(6,7,8\).
Their group \(S_3\) centralizes \(\operatorname{AGL}_1(5)\) and \(-I\).
Thus, \(\N_W(Q)=\operatorname{AGL}_1(5)\times C_2\times S_3\) for \(\ell=5\), and \(\N_W(Q)=\operatorname{AGL}_1(7)\times C_2\) for \(\ell=7\).
The eligible characters are rational at \(\ell=3\) and have values in \(\mathbb Q(\mu_{\ell-1})\) at \(\ell=5,7\).
Pair the Weyl labels \(\eta\) by the count for \(W\).
The local lift \(U\) acts by \(h=\rho(-I)\in\{\pm1\}\).
Since \(f\) is odd, \(h^f=h\).
By \citeby[proof of Theorem~8.5]{RSST}, the adjoint unipotent extensions \(\widehat\chi\) are \(\mathcal H_\ell\)-fixed.
Both inflations have value \(1\) on \(z\) and trivial additional quotient twists \(\nu_d=1\).
If \(\ell>7\), the unipotent comparison is already on \(M=N_G(\mathbf T)\).

By Proposition~\ref{exc:e7-scalar-connected}, the comparison holds for \(s\ne1\) with connected \(C_{\mathbf G^*}(s)\).
For the involution with connected roots \(A_1D_6\), by Proposition~\ref{exc:e7-involution-scalar}, we obtain \(\succeq_c\) on both scalar marks.
For disconnected \(C_{\mathbf G^*}(s)\), the map \(w\mapsto w(\widetilde s)\widetilde s^{-1}\) embeds \(W_s/W(R)\) in \(\langle z\rangle\).
The centralizer of \(\widetilde s\) is connected, with Weyl group \(W(R)\).
Thus, the odd Sylow subgroup \(Q\) lies in \(W(R)\).
If \(\ell=3\), a proper qualifying \(E_6\) has parabolic closure of rank \(6\).
It has \(72\) roots, more than any classical \(R\) of rank \(6\).
Thus, \(E_6\) is a Levi.
If \(\ell=7\), the closure of the rank-six \(A_6\) is \(A_6\).
Indeed, the rank-six alternatives \(R\) that are irreducible have \(|W(R)|\) prime to \(7\).
The nonsquare ratios \(7,2\) exclude \(A_6A_1,D_7\), and full-rank \(A_7\) is isolated.
In the proper Levi, \(\mathbb ZR\) is a summand of \(X(\mathbf T^*)\).
Thus, the central line \(Z^\circ\) is connected with pointwise stabilizer \(W(R)\).
Any additional stabilizer inverts \(Z^\circ\), so its fixed points satisfy \(s^2=1\).
For the involution in \(A_7\) see Proposition~\ref{exc:e7-eight-scalar-transport}.
For the other \(s\) of order \(2\), Propositions~\ref{exc:e7-line-involution-hc} and~\ref{exc:e7-line-involution-cusp} give \(\succeq_c\) on the domain of Lemma~\ref{exc:e7-line-involution-local}.

If \(\ell=5\), by Proposition~\ref{exc:e7-five-line-transfer}, we obtain \(\succeq_c\) for the other \(s\) with disconnected \(C_{\mathbf G^*}(s)\).
By Lemma~\ref{exc:e7-quasi-scalar-cut}, for disconnected quasi-isolated \(s\) with \(s^2\ne1\), no character is eligible at \(\ell=3,5,7\).
If \(\ell>7\), Proposition~\ref{exc:e7-six-scalar-compare} covers order \(6\) and Propositions~\ref{exc:e7-four-orthogonal} and~\ref{exc:e7-four-two-a} cover order \(4\).
For the connected cubic \(s\), see Proposition~\ref{exc:e7-scalar-cubic-connected}.
For non-quasi-isolated \(s\), Lemma~\ref{exc:e7-negative-minimal} gives the minimal Levi \(\mathbf L\).
The orthogonal factors \(L_D\) have \(\succeq_c\) by Propositions~\ref{exc:e7-negative-halfspin} and~\ref{exc:e7-linked-signs}.
The unitary factors \(L_A\) have \(\succeq_c\) by Proposition~\ref{exc:e7-unitary-parents}.
The orbit \(W\cdot s\) gives the torus weight orbit \(W\cdot\theta\).
Signed induction is indexed by \(W\cdot s\).
Given \(T_*\), conjugate the two Sylow subgroups within \(W_s\) to \(Q\).
Then, \(\theta\mapsto\theta|_{T_*}\) is injective on \(\Irr(T)^Q\).
Thus, disjoint local sets exhaust \(\Irr_{\ell'}(M)\).
\end{proof}

\subsectionanchor{exc:e7-square-pairs}
Let \(q=r^f\) be odd with even \(f\), with the same torus mark \(-q\).
Write \(s=ty\), where \(t\) is the \(2\)-part and \(y\ne1\) the odd part.
Assume that \(C_{\mathbf G^*}(s)\) is disconnected.
By Proposition~\ref{exc:e7-negdisc}, \(t^2=1\ne t\) and \(\mathbf K^*=C_{\mathbf G^*}(y)\) is a proper Levi.
Write \(R_K\) for its roots and \(R\) for the roots with value \(1\) on \(s\).
The dual cover has kernel \(\langle z\rangle\).
Next, we let \(y_0\) denote the odd-order lift of \(y\).
Given \(w\in W_t\), we put \(\epsilon_t(w)=(-1)^e\) if \(w(t_0)=z^e t_0\).
The two choices \(t_0,zt_0\) give the same character \(\epsilon_t\).
On \(W_s\), its kernel is \(W(R)\) by connectedness of the centralizer of \(t_0y_0\).
Put \(f_2=2^{v_2(f)}\).
Since \(r^f\equiv-1\pmod\ell\), \(2f_2\mid\ell-1\).

\begin{proposition}[Regular and semisimple characters]
\label{exc:e7-square-regular}\leavevmode\hypertarget{work-E7T167}{}
Let \(\ell>7\).
For regular or semisimple \(\chi\in\mathcal E(G,s)\), we have that the extension \(\widehat\chi\) matches the field extension \(\widehat\psi\) of its partner \(\psi\in\Irr(M)\).
If \(\sigma\) has exponent \(a\) on \(\mu_r\), we have that the correction at \(\phi^k\) for the distinguished member \(\chi_+\) is \(\bigl(\frac ar\bigr)^k\).
If \(R=\varnothing\), these characters exhaust \(\mathcal E(G,s)\).
\end{proposition}
\begin{proof}
First, let \(L\) be the \(E_7\) coroot lattice and \(c=2\omega_7^\vee\), with \(z=c(-1)\).
The norm form on \(L/2L\) is \(q_L(x)=(x,x)/2\bmod2\).
A direct computational verification gives that \((c,L)\subseteq2\mathbb Z\) and \(q_L(c)=1\).
Thus, \(q_L(x+c)=q_L(x)+1\).
If \(t_0=x(-1)\), the two lifts would have distinct \(q_L\)-values.
Since \(W_s\) exchanges the lifts, \(t_0^2=z\).
Consequently, \(\epsilon_t(-I)=-1\).
Since \((q+1)_2=2\) and \(y_0^{q+1}=1\), \((t_0y_0)^{q+1}=z\).
The dual isogeny pairing gives \(\chi(z)=-\chi(1)\) for \(\chi\in\mathcal E(G,s)\).

In the regular overgroup \(\widetilde G\), take the Steinberg Jordan label \(\mathrm{St}\).
It is \(W_s\)-fixed, and the lift orbit above \(s\) has size \(2\).
Thus, the regular parent \(\widetilde\chi_{\mathrm{reg}}\) has two diagonal self-twists \(1,\varepsilon\).
The diagonal quotient is cyclic, so \(\widetilde\chi_{\mathrm{reg}}|_G=\chi_{\mathrm{reg},+}+\chi_{\mathrm{reg},-}\).
The outer diagonal \(d\) exchanges \(\chi_{\mathrm{reg},+},\chi_{\mathrm{reg},-}\).
By Alvis--Curtis duality \(D_G\), the semisimple pair \(\chi_{\mathrm{ss},\pm}\) has the same diagonal action \(d\).
The local lines on \(W_s\) are \(\det_R,\epsilon_t\det_R,1,\epsilon_t\).
Next, put \(\det_R(w)=\det(w|_{\mathbb R R})\) for the real span \(\mathbb R R\) of \(R\).
Each local pair differs on \(W_s/W(R)\).
If \(\alpha\in R\), the values at \(s_\alpha\) distinguish the two pairs.
If \(R=\varnothing\), both parents coincide, with local lines \(1,\epsilon_t\).
Since \(\ell\nmid |W|\), the Weyl indices are prime to \(\ell\).
The unipotent degrees \(1,r^b\) then give characters of \(\ell'\)-degree.

On the split radical \(U_G\), we choose the Whittaker character \(\lambda\) from a nontrivial additive character \(\nu_r\) of \(\mathbb F_r\).
On each simple root coordinate \(u_\beta(t)\), its value is \(\nu_r(\operatorname{Tr}_{q/r}(t))\).
The Gelfand--Graev character \(\Gamma_\lambda\) induces to the Gelfand--Graev character \(\widetilde\Gamma_\lambda\) on \(\widetilde G\).
There \(\widetilde\chi_{\mathrm{reg}}\) has multiplicity \(1\).
Thus, \(\Gamma_\lambda\) has constituent \(\chi_{\mathrm{reg},+}\) with multiplicity \(1\).
The split field generator \(\phi\) fixes \(\lambda\).
If \(\sigma\) has exponent \(a\) on \(\mu_r\), set \(x=(2\rho^\vee)(\sqrt a)\) to correct \(\lambda^\sigma\), up to inversion convention.
Since \(f\) is even, \(\sqrt a\in\mathbb F_q\).
By \citeby[proof of Proposition~11.21, Step~1]{FeitMS}, \((2\rho^\vee)(-1)=z\) in \(G\).
Thus, \(\phi^k(x)x^{-1}=z^{ek}\), where \((-1)^e=\bigl(\frac ar\bigr)\).
Extend \(\lambda\) with value \(1\) on the ordinary generator \(\phi^k\) and central value \(-1\) at \(z\).
Its induction has a unique extension \(\widehat\chi_{\mathrm{reg},+}\) of \(\chi_{\mathrm{reg},+}\), since the base multiplicity is \(1\).
Conjugation by \(x\) multiplies the value at \(\phi^k\) by \(\bigl(\frac ar\bigr)^k\).
Since \(\lambda^{\phi^j}=\lambda\), the same sign holds for \((\phi^j,\sigma)\).
Apply extended Alvis--Curtis duality to
\(\widehat\chi_{\mathrm{reg},+}\). Its field-stable parabolics and
rational radical projectors commute with coefficient operations
and field-quotient twists. The signed base multiplicity is \(\pm1\),
so Lemma~\ref{red:cyclic-coprime-extension} gives
\(\widehat\chi_{\mathrm{ss},+}\) with the same correcting character.
The diagonal \(d\) gives the extensions \(\widehat\chi_{\mathrm{reg},-},\widehat\chi_{\mathrm{ss},-}\).

\hypertarget{work-E7T168}{}
By Lemma~\ref{exc:e7-scalar-support}, \(M=N_G(\mathbf T)\) for \(\ell>7\).
Let \(n_0\) lift \(-I\).
By Lang's theorem, \(U^f=n_0^{-1}\) for the marked field lift \(U\).
\(n_0^2=z\) acts by \(-1\) on the weight space \(L_\theta\).
The local Tits normalization \(d_j(\theta)\) in the proof of
Proposition~\ref{exc:e7-split} gives the inversion representative
\(n_0/\delta(\theta)\).
For a longest word, \(\delta(\theta)=i^{|\{\beta>0:\theta(\beta^\vee(-1))=-1\}|}\).
The tests on \(\beta\) and \(-\beta\) agree, so the orbit of \(\theta\) determines \(\delta(\theta)\).
Since \((n_0/\delta(\theta))^2=1\) on \(L_\theta\), \(\delta(\theta)^2=-1\).
Given a local line \(\eta\), we let \(h=\eta(-I)\).
Give field exponent \(j\) the scalar \(\alpha^j\), with \(\alpha^f=\delta(\theta)^{-1}h^{-1}\).
Choose \(\alpha\) of order \(4f_2\), since the odd power \(f/f_2\) permutes the primitive fourth roots \(\pm i\).
Thus, \(U^fn_0=1\) holds on the corrected inertia model \(L_\theta\otimes\eta\).
Induction gives \(\widehat\psi\), with \(\widehat\psi|_M\) irreducible.
Returning Weyl conjugation fixes \(\eta\).
The outer diagonal acts by \(\eta\mapsto \eta\epsilon_t\).
Given \(\sigma\in\mathcal H_\ell\) of exponent \(a\) on \(\mu_r\), we have \(\sigma(i)=i\) since \(4\mid\ell-1\).
By Section~\ref{sec:prelim}, the correction at \(U^k\) is \((\sigma(\alpha)/\alpha)^k=(a/r)^k\).
Thus, the corrections at \(\phi^k\) and the central values at \(z\) agree.
The outer diagonal \(d\) exchanges both pairs.
\end{proof}

\begin{proposition}[Pairs in unitary factors]
\label{exc:e7-square-unitary}\leavevmode\hypertarget{work-E7T169}{}
Suppose that \(\ell>7\) and all irreducible components of \(R_K\) have type \(A\).
For each eligible partition tuple \(\Lambda\) on \(R\), we have that the paired characters \(\chi,\psi\) have equal stabilizers and satisfy \(\succeq_c\) at \(M\).
A fixed tuple \(\Lambda\) gives two constituents \(\chi_\pm\) with distinct determinant parity on \(K\).
\end{proposition}
\begin{proof}
In a standard Levi, \(z\) has coroot signs at nodes \(2,5,7\) by Proposition~\ref{exc:e7-negdisc}.
Write \(z_j\) for the projection onto factor \(j\) of the simply connected cover.
Take \(\mathcal A=\{j:z_j\ne1\}\).
If \(j\in\mathcal A\), the factor is \(\mathrm{SL}_{2a_j}\), and \(z_j\) is the product of coroot signs \(\alpha_i^\vee(-1)\) for odd \(i\).
Thus, \(\sum_{j\in\mathcal A}a_j=3\).
If \(w(t_0)=zt_0\), the element \(w\) exchanges the opposite eigenvalues of multiplicity \(a_j\) on each \(j\in\mathcal A\).
Given \(j\notin\mathcal A\), it fixes the lifted element \(t_{0,j}\).
Thus, the component \(W_s/W(R)\) exchanges the partition pairs for every \(j\in\mathcal A\) simultaneously.
By \citeby[\S4.4]{RSST}, the labels are \(\Lambda\), the unitary partition tuples.

Let \(\widetilde K\) be the regular preimage of \(K\).
On its unitary covers, each projected label is central or has the two
opposite eigenvalues of \(t_{0,j}\); all occupied labels have degree \(1\).
Their dimensions are at most \(7\), and every partition tuple has
\(\ell'\)-degree since \(\ell>7\).
Apply Proposition~\ref{exc:e7-unitary-parents} to \(K\), with its
marked torus. It gives the full constituent comparison on
\(K,N_K(\mathbf T)\), preserving the torus weight orbit, the central
character and the action of every simultaneous field, diagonal,
coefficient and factor-permutation map.
This application includes \(A_1\)-factors through the precise
rank-one pairing in that proposition.

For a fixed tuple \(\Lambda\), the two equal-multiplicity blocks on
\(j\in\mathcal A\) have the same partition \(\lambda_j\).
The quadratic determinant character \(\varepsilon_j\) is then the
unique nontrivial self twist of the corresponding unitary parent.
Write \(H_j\) for its simply connected factor and \(D_j\) for the
rational adjoint group; put \(H=\prod_jH_j\) and \(D=\prod_jD_j\).
The image of \(K\) in \(D\) is
\(\ker\varepsilon\), where \(\varepsilon=\prod_{j\in\mathcal A}\varepsilon_j\).
Indeed, the dual derived cover has kernel \(\langle z\rangle\), so
\(|\pi_0Z(\mathbf K)|=2\), and Lang's theorem gives index \(2\)
with character \(\varepsilon\).
The regular group \(\widetilde K\) maps onto \(D\).
Its orbit on the \(H\)-constituents is the product of the two-point
orbits on \(j\in\mathcal A\), and the other factors contribute no
quadratic self twist. The two \(K\)-orbits are the fibres of
\(\prod_{j\in\mathcal A}s_j\), with \(s_j=\pm1\) indexing those
constituents. Restriction to \(H\) therefore distinguishes the two
characters on \(K\). The same commutant construction in
Proposition~\ref{exc:e7-unitary-parents} pairs these two orbits with
the local constituents. If the component moves \(\Lambda\),
Clifford induction instead gives one irreducible parent on each side.

Since \(y\) is the odd part of \(s=ty\), every element centralizing
\(s\) centralizes \(y\). Hence the full dual centralizer of \(s\)
is contained in \(\mathbf K^*=C_{\mathbf G^*}(y)\), including its
nonidentity component. The induction conclusion of
Proposition~\ref{exc:e7-unitary-parents} thus applies to \(G,M\).
It preserves the paired constituent stabilizers, mixed functions
and centralizer scalars, proving \(\succeq_c\) for every \(\Lambda\).
\end{proof}

\subsectionanchor{exc:e7-square-levis}

\begin{lemma}[Field extensions at five]
\label{exc:e7-square-five-field}\leavevmode\hypertarget{work-E7T177}{}
Let \(q=r^f\) with \(r\) odd and \(f\) even, and let \(\ell\mid q+1\) be odd.
Since \(-1\) is a square modulo \(\ell\), the only possible common prime of \(q+1\) and \(|W(E_7)|\) among odd primes is \(5\).
Put \(M=N_G(P)\).
If \(\ell=5\), {\rm Lemma~\ref{exc:e7-scalar-support}} gives the torus kernel \(T_*\) and quotient \(N_W(Q)\).
Let \(\ell=5\) and \(C_{\mathbf G^*}(s)=\mathbf K^*\) be a proper Levi with some \(R_j\) of non-\(A\) type.
Suppose that \(Q\in\Syl_5(W)\) lies in \(W(\mathbf K^*)\).
The unipotent partners \(\chi,\psi\) on \(K,N_K(P)\) admit \(\mathcal H_5\)-fixed extensions \(\widehat\chi,\widehat\psi\) with matching invariants.
The common twist \(\kappa_s\) is allowed.
If \(s=1\), the same extensions exist on \(G,M\).
\end{lemma}
\begin{proof}
The Levi \(\mathbf K^*\) has rank at most \(6\).
A non-\(A\) factor has rank at least \(4\), so no separate \(A\) factor contains \(Q\).
The factor containing \(Q\) is \(D_5,D_6\) or \(E_6\), with at most one additional \(A_1\).
By central isotypy, an adjoint unipotent \(\chi_{\rm ad}\) gives an irreducible character \(\chi\) before the twist by \(\kappa_s\).
The cyclotomic Levi is \(T\), with source \(1_T\).
The unipotent \(5'\)-degrees correspond to \(\eta\in\Irr_{5'}(W(R))\).
By \citeby[proofs of Theorems~8.4 and~8.5]{RSST}, the graph and field extensions \(\widehat\chi\) are \(\mathcal H_5\)-fixed for the trivial extension of \(1_T\).

Locally take the trivial weight on \(T_*\), with quotient \(Y=N_{W(R)}(Q)\).
By Proposition~\ref{exc:e7-scalar-connected}, \(Y\) has factor \(\operatorname{AGL}_1(5)\) for \(D_5\) and \(\operatorname{AGL}_1(5)\times C_2\) for \(D_6,E_6\).
These Weyl calculations are independent of \(f\).
The root normalizer adds \(C_2\) centrally. The extended models are \(\mathbb Q(i)\)-valued.
By Proposition~\ref{exc:e7-scalar-connected}, the split \(D_6\) labels have degrees divisible by \(5\).
Keep the separate \(A_1\) label \(\eta_1\) when present.

The semilinear action on \(\mathbf T\) has root isometry \(v\) and power \(r^j\).
The ambiguity on \((v,j)\) is generated by \((-I,f)\).
To see this, reduce to \(0\le j<f\) and suppose that \(v\equiv r^j I\pmod{q+1}\).
For adjacent simple roots \(\alpha,\beta\), the integer \(\langle v\alpha,\beta^\vee\rangle\) lies in \(\{0,\pm1,\pm2\}\) and is congruent to \(-r^j\) modulo \(q+1\).
It is odd, so \(r^j\equiv\pm1\pmod{q+1}\).
Thus, \(j=0\) since \(r^j<q\).
At \(j=0\), \(\langle v\alpha,\beta^\vee\rangle=\langle\alpha,\beta^\vee\rangle\) since \(q+1\ge10\).
Thus, \(v=I\).
In type \(A_1\), the root isometries \(\pm I\) give kernel \(\langle(-I,f)\rangle\).
The root normalizers act on \(\mathbf T\).
Choose the odd Tits lift \(\widehat Q\) of the \(5\)-cycle subgroup \(Q\).
The corresponding root actions normalize \(Q\).

Write \(\rho(-I)=h\,\mathrm{Id}\) for \(h\in\{1,-1\}\) in the extended Weyl model \(\rho\).
The order of \(r\bmod5\) is \(4\) and \(f\equiv2\pmod4\), since \(r^f\equiv-1\pmod5\) and \(f\) is even.
In \(\mu_4\), we choose \(a\) with \(a^f=h^{-1}\).
Thus, \((v,j)\mapsto\rho(v)a^j\) has value \(1\) at \((-I,f)\) and inflates the Weyl model for \(j=0\).
Its characters are \(\mathcal H_5\)-fixed.
Both mixed twists are \(1\).
By Lemma~\ref{exc:central-section-twist}, \(\kappa_s\) restores the weight. Its contribution at \(x\) is common to both models.
If \(s=1\) in \(G\), Theorem~\ref{exc:e7-odd-negative-family} computes \(N_W(Q)=\operatorname{AGL}_1(5)\times C_2\times S_3\).
The ordinary McKay count pairs the \(5'\)-labels \(\eta\), all \(\mathcal H_5\)-fixed.
Choose the scalar \(a\) locally and the adjoint extensions \(\widehat\chi_{\rm ad}\) globally.
On \(Z(G)\), both models have scalar \(1\).
\end{proof}

\begin{proposition}[Levi centralizers with a non-\(A\) factor]
\label{exc:e7-square-genuine}\leavevmode\hypertarget{work-E7T162}{}
Suppose that \(C_{\mathbf G^*}(s)=\mathbf K^*\) is a proper Levi with \(R_j\) of non-\(A\) type.
Given any \(\chi\in\mathcal E(G,s)\cap\Irr_{\ell'}(G)\), the comparison \(\succeq_c\) holds on \(M=N_G(P)\) over the torus weight orbit of \(s\).
\end{proposition}
\begin{proof}
Let \(\Gamma=\widetilde G\rtimes\langle\phi\rangle\) for split \(\phi\).
Lang conjugation gives \(\mathbf T,\mathbf K\) there.
With \(\chi=\epsilon_{\mathbf G}\epsilon_{\mathbf K}R_{\mathbf K}^{\mathbf G}(\beta)\), we write \(B=N_\Gamma(\mathbf K)_\beta\).
The Weyl stabilizer of \(s\) is \(W_K=W(\mathbf K^*)\).
On both marked tori \(\mathbf T,\mathbf T^*\), all Weyl elements lift rationally since \(F\) has Weyl part \(-I\).
An ordinary stabilizer element of \(\chi\) admits an inner correction that stabilizes \(\mathbf T\).
The diagonal representative lies in \(\widetilde{\mathbf T}\).
Each mixed stabilizer element acts by \(s\mapsto s'\), including the coefficient power \(a\).
Also, the elements \(s,s'\in T^*\) are conjugate, with corrections in one \(W_K\)-coset.
Since \(\gcd(a,|s|)=1\), \(C_{\mathbf G^*}(s^a)=C_{\mathbf G^*}(s)\).
A rational correction acts by \(C_{\mathbf G^*}(s')\mapsto \mathbf K^*\), and restores \(\mathbf K\) in \(\mathbf G\).
After the series on \(K\) is restored, injectivity of \(R_{\mathbf K}^{\mathbf G}\) restores \(\beta\) for the corresponding coefficient action.
Thus, \(\Gamma_\chi=GB\) as in Proposition~\ref{exc:split-field-levi}.
On \(\mathbf T\), take the corrected maps \(d\) of Corollary~\ref{exc:canonical-field-inertia}.
The stabilizers act within \(\widetilde K\), including diagonal stabilizer elements \(d\).

If \(\ell=5\), the eligible series are those with \(Q\) conjugate into \(W_K\).
Choose \(P\le K\) above \(Q\le W_K\).
Next, put \(L=N_K(P)\) and \(B_P=N_B(P)\).
The kernel on \(L\) and \(M\) is \(T_*\).
The quotients are \(L/T_*=\N_{W_K}(Q)\) and \(M/T_*=\N_W(Q)\).
By \citeby[Theorem~4.34]{IsaacsFGT} for \(T_{5'}\), we distinguish \(Q\)-fixed weights by \(\theta\mapsto\theta|_{T_*}\).
The toral \(5\)-part is contained in \(T_*\).
Thus, \(L=M_{\theta|_{T_*}}\).
Clifford theory gives an irreducible \(\operatorname{Ind}_L^M\psi_0\) for each source \(\psi_0\).
Its index \([M:L]\) is prime to \(5\), since both quotients contain \(Q\).
Sylow conjugacy in \(K\) gives \(B=KB_P\), with \(K\cap B_P=L\).
Consequently, \(N_{GB}(P)=MB_P\) and \((GB)/G\simeq B/K\simeq B_P/L\).
Each joint stabilizer element admits \(K\)-correction to fix \(P\).
The local character \(\operatorname{Ind}_L^M\psi_0\) determines the orbit of \(\theta|_{T_*}\).
After restoring  \(\theta|_{T_*}\), its Clifford correspondent is \(\psi_0\).
Thus, the corrections recover inertias \(GB,MB_P\).
Choose the twist of Lemma~\ref{exc:e7-square-five-field} by \(\kappa_s\).
By Proposition~\ref{exc:split-field-levi}, transfer \(D_G\) with factor set \(c\).
Locally, induce the \(c\)-twisted model \(D_L\).
With coset representatives in \(M\), the effect of a multiplier \(u:B_P/L\to\mathbb C^\times\) agrees on \(D_L\) and its induction.
Consequently, \(\succeq_c\) holds on \(M\).

If \(\ell>7\), Lemma~\ref{exc:e7-scalar-support} gives
\(P=T_\ell\) and \(M=N_G(\mathbf T)\).
The Jordan degree multiplier is an \(\ell\)-unit, so write the
Levi source as \(\kappa_s\tau\) with
\(\tau\in\mathcal E(K,1)\cap\Irr_{\ell'}(K)\).
By \citeby[Theorem~D and its proof]{RSST}, the adjoint unipotent
factors give the full comparison with their local
\(W(R_K)\)-labels. Canonical inflation to \(K\) and restriction
of the local models preserve these labels, since the normalizers
have the same quotient by the marked torus.
The actual field and diagram actions, including permutations
of equal factors, are restrictions of the adjoint actions;
centralizing kernels act trivially on both unipotent models.
Thus, the source comparison holds for the ambient marked actions.
Lemma~\ref{exc:central-levi-series} now gives the comparison
on \(G,M\), with the required full torus weight orbit.
\end{proof}

\begin{proposition}[Connected non-Levi centralizers]
\label{exc:e7-square-nonlevi}\leavevmode\hypertarget{work-E7T175}{}
Let \(s=ty\), with \(y\ne1\) of odd order and \(C_{\mathbf G^*}(s)\) connected and non-Levi.
If \(\ell>7\), we have that the sources are \(D_aD_b\) with optional \(A_1\), or \(A_5A_1\) in \({}^2E_6\).
If \(\ell=5\), only the \(A_5A_1\) source occurs.
The marked comparisons give \(\succeq_c\) on \(M=N_G(P)\).
\end{proposition}
\begin{proof}
We find \(\gcd(|y|,6)=1\).
By the argument of Proposition~\ref{exc:e7-negdisc}, \(\mathbf K^*=C_{\mathbf G^*}(y)\) is a proper Levi.
Since \((q+1)_2=2\), \(t^2=1\).
Also, \(C_{\mathbf G^*}(s)=C_{\mathbf K^*}(t)\) and \(t\ne1\).
Next, on a simple factor of \(\mathbf K^*\), let \(t_j\) be the adjoint image of \(t\).
The order of \(t_j\) divides \(2\).
In type \(A\), the eigenspaces \(V_+,V_-\) of \(t_j\) give the block Levi.
Next, take \(\lambda\) with centralizer \(\mathbf K^*\).
Choose \(\mu\) with the desired centralizer in \(\mathbf K^*\).
Then, \(n\lambda+\mu\) has the same centralizer in \(\mathbf G^*\) for large \(n\).
Indeed, on the roots of \(\mathbf K^*\) its pairings are those of \(\mu\).
For the other roots \(\beta\), the value \(\langle\beta,n\lambda+\mu\rangle\) is nonzero.
Hence, some \(R_j\) of non-\(A\) type has a non-Levi centralizer \(C_j\).

In type \(D\), lift \(t_j\) to \(g\in\mathrm{SO}_{2n}\) with scalar \(g^2\).
If \(g^2=-I\), its isotropic eigenspaces \(V_i,V_{-i}\) give a Levi \(\mathrm{GL}_n\).
If \(g^2=I\) and \(g\) is nonscalar, its eigenspaces have dimensions \(2a,2b\).
When \(\min(a,b)=1\), the root system is the Levi \(D_{n-1}\) with its torus.
Thus, \(a,b\ge2\) in a non-Levi case.
A \(D\)-component has the trivalent node \(\alpha_4\) and its \(3\) neighbors.
The arms in \(E_7\) give \(4\le a+b\le6\), with at most one additional \(A_1\).
The neutral Weyl group on \(D_{a+b}\) is \(W(D_a)\times W(D_b)\), with \(a,b\le4\).
The optional \(A_1\) contributes a factor of order \(2\).
Therefore, \(5\nmid |W(R)|\), so \(\mathcal E(G,s)\) has no character of \(5'\)-degree.

If \(\ell>7\), take the orthogonal sources for \(D_4,D_5,D_6\).
For \(D_4\), each split eigenspace \(V_+\) or \(V_-\) is the sum of \(2\) negative planes and has dimension \(4\).
Triality on \(D_4\) gives the other vector coordinates.
Given \(D_5,D_6\), a rational exchange of \(V_+,V_-\) requires \(a=b\).
In particular, \((a,b)=(2,4)\) has no exchange.
In type \(D_{a+b}\), see Propositions~\ref{exc:e7-negative-halfspin} and~\ref{exc:e7-linked-signs}.
In type \(A_1\), the weight is \(1\) or the quadratic character \(\theta_2\).
Next, for \(1\), we choose the labels \(1,\mathrm{St}\).
Next, for \(\theta_2\), we choose the extensions of \citeby[Theorem~4.2]{Tapp}, denoted \(\widehat\theta_{2,\pm}\).
The tensor comparison is \(\succeq_c\) by Lemma~\ref{red:triples-above-normal}.
With fixed adjoint \(t\), triviality on \(Z_{\rm odd}\) selects the involution lifts \(t_0\) by Section~\ref{exc:e7-negative-levis}.
For central \(y\in\mathbf K^*\), \(C_{\mathbf K^*}(ty)=C_{\mathbf K^*}(t)\).
Thus, connectedness holds for all translated \(ty\).

On \(E_6\), the non-Levi type is \(A_5A_1\) by \citeby[\S\S10.5--10.7]{FeitMS}.
The negative mark gives \(H={}^2E_6(q)\).
The central product with \(\mathbf Z\) has kernel \(C\) of order dividing \(3\).
On \(\mathbf Z\), the action of \(F\) is \(-q\).
Since \(3\nmid q+1\), \(C^F=1\) and \(H^1(F,C)=1\).
In characteristic \(3\), the geometric kernel is trivial.
Thus, \(K=H\times Z\), with \(|Z|=q+1\) and \(N_K(P)=N_H(P\cap H)\times Z\).
Keep the character \(\omega_Z\) of \(Z\).

\hypertarget{work-E7T176}{}
By \citeby[Proposition~10.7, Steps~3--4]{FeitMS}, the adjoint principal-series extensions \(\widehat\chi\) are rational.
If \(\lambda=(3,2,1)\), the parabolic source is \(\theta_2\tau_\lambda\), with unitary cuspidal character \(\tau_\lambda\) and quadratic line \(\theta_2\).
At \(-q\equiv1\pmod\ell\), the generic degree is congruent to \(\pm 2^4\), the signed Specht degree modulo \(\ell\).
Extend \(\theta_2\) by \(1\) on the pinned field \(\phi\).
By \citeby[\S8]{RSST}, \(\widehat\tau_\lambda\) is \(\mathcal H_\ell\)-fixed.
On the parabolic overgroup inflate \(\widehat\theta_2\widehat\tau_\lambda\).
Each rational constituent \(\chi_i\) has multiplicity \(1\).
By \citeby[Lemma~3.12]{FeitMS}, induction gives the unique extension \(\widehat\chi_i\) above \(\chi_i\), fixed by \(\mathcal H_\ell\).

Let \(\alpha\) be perpendicular to \(A_5\), with torus coordinate \(T_\alpha\simeq\mu_{q+1}\).
Its weight inertia acts on \(H_\alpha\) by conjugation.
The induced map to \(\mathrm{PGL}_2(q)\) gives the determinant square class \(\varepsilon_\alpha\), with value \(1\) on \(\phi\).
A generator \(b\) of \(\mathbb F_{q^2}^\times\) has nonsquare norm, and \(b/b^q\) generates \(\mu_{q+1}\).
Thus, the rational extension \(\widehat\theta_2\) affords the given quadratic weight on \(T_\alpha\).
If \(\ell>7\), the relative group on \(N_H(P\cap H)\) is \(S_6\times C_2\).
If \(\ell=5\), we let \(Q\) be the \(5\)-cycle subgroup of \(S_6\).
Choose an odd Tits lift \(\widehat Q\) with the same toral Sylow \(T_5\).
By Proposition~\ref{exc:e7-negative}, the quotient over \(T_*\) is \(\operatorname{AGL}_1(5)\times C_2\).
Next, we restrict \(\widehat\theta_2\) to this inertia.
The \(5\) affine labels over \(\mathbb Q(i)\) and the \(2\) signs match the labels of \(S_6\) of weight one.
The marked lift \(U\) fixes the Tits lifts \(\widehat Q\) and the Weyl quotient \(Y\).
On \(H\), its outer order is \(2f\).
There \(U^f=\operatorname{Int}(n_0^{-1})\gamma\), where \(\gamma\) is the diagram involution, and \(U^{2f}=1\).
Next, extend the Weyl model \(D_W\) by \(1\) on \(U\), tensor with \(\widehat\theta_2\), and induce.
If \(\ell>7\), the model \(D_W\) has group \(S_6\) in place of \(\operatorname{AGL}_1(5)\).
By Lemma~\ref{exc:central-section-twist}, restore \(\omega_Z\) on the \(H\) models.
Given an ambient \(U^{2f}\in Z\), the scalar is \(\omega_Z(U^{2f})\).
Since \(C_{\mathbf G^*}(s)\le\mathbf K^*\), signed induction to \(G\) and local induction to \(M\) give the comparison over \(y\).
\end{proof}

\subsectionanchor{exc:e7-eight-letters}

\begin{lemma}[The \(A_7\) involution]
\label{exc:e7-eight-scalar-local}\leavevmode\hypertarget{work-E7T137}{}
Let \(s\in G^*\) be the involution with connected roots \(A_7\).
By {\rm \citeby[Proposition~11.25]{FeitMS}}, we find two rational forms \(s_{\rm sp},s_{\rm u}\) and diagonal pairs.
Let \(q=r^f\) be odd, \(\ell\mid q+1\) odd, \(P\in\Syl_\ell(G)\) and \(M=N_G(P)\).
The unitary form of \(s\) contributes precisely for \(\ell\ne3\), and the split form contributes no \(\ell'\)-degree characters.
Each eligible partition \(\lambda\vdash8\) gives local characters \(\psi_\pm\) with line values \(j,-j\), where \(j^2=k_z=(-1)^{(q+1)/2}\).
The numbers are \(44,30,14\) for \(\ell>7,\ell=5,\ell=7\), respectively.
\end{lemma}
\begin{proof}
Next, for form \(\varepsilon=\pm1\), put \(X=\varepsilon q\).
The ambient degrees are \(2,6,8,10,12,14,18\), and the denominator has factors \(X^d-1\) for \(2\le d\le8\).
All remaining factors are powers of \(2\) from isogeny, components and restriction.
If \(\varepsilon=1\), the denominator has \(4\) even degrees against \(7\) in the numerator.
\(\Phi_2(q)\) divides the index, so its \(\ell\)-valuation is positive.
If \(\varepsilon=-1\), \(X\equiv1\pmod\ell\).
The valuation formula is \(v_\ell(X^d-1)=v_\ell(q+1)+v_\ell(d)\).
The seven torus contributions cancel from \(v_\ell([G^*:C_{G^*}(s)]_{r'})\).
A direct computational verification gives that \((2\cdot6\cdot8\cdot10\cdot12\cdot14\cdot18)/(2\cdot3\cdot4\cdot5\cdot6\cdot7\cdot8)=2^3\cdot3^2\).
Thus, the index excludes \(\ell=3\).

Given an eligible unipotent label \(\lambda\), the unitary hook formula gives the \(\ell\)-valuation of the Specht degree \(f^\lambda\).
Division by \(2\) has no effect on \(v_\ell(f^\lambda)\).
If \(\ell>7\), all \(22\) partitions in \citeby[proof of Proposition~11.25, Step~2]{FeitMS} are eligible.
If \(\ell\in\{5,7\}\), their weight is \(1\) and the cores have sizes \(3,1\), respectively.
For each core, the \(\ell\) runners label the partitions.
By \citeby[Proposition~11.25(iii)--(iv)]{FeitMS}, \(\chi_\pm(z)/\chi_\pm(1)=k_z\).

Let \(n_0\) be the Tits lift of \(-I\).
By \citeby[proof of Proposition~11.25, Step~1]{FeitMS}, \(s_0^2=z\)
and \(n_0\) exchanges \(s_0,zs_0\).
Thus, \(W_s=W(A_7)\times\langle-I\rangle\).
Whenever \(\alpha\in A_7\), \(\theta(\alpha^\vee(\mu_{q+1}))=1\).
Thus, the neutral line \(\theta_0\) extends \(\theta\) with value \(1\) on \(n_\alpha\).
Since \(n_0n_\alpha=n_\alpha n_0\) and \(n_0^2=z\), its extensions have values \(j,-j\) on \(n_0\).
If \(\ell>7\), tensor with the Specht model \(V_\lambda\).
If \(\ell\in\{5,7\}\), we let \(Q=\langle(1\,2\,\dots\,\ell)\rangle\).
By Proposition~\ref{exc:e7-involution-scalar}, choose an odd complement \(\widehat Q\) in the Tits preimage and keep \(T_*=T_\ell C_{T_{\ell'}}(Q)\).
The inertia quotient over \(T_*\) is \(\operatorname{AGL}_1(\ell)\times S_{8-\ell}\times\langle-I\rangle\).
Next, take the core \(\lambda_0\) for \(S_{8-\ell}\) and runners for the affine labels \(\eta\), all \(\mathcal H_\ell\)-fixed.
The restricted lines still take \(j,-j\) on \(n_0\).
Induction exhausts the fibre of \(\theta|_{T_*}\).
The lift discrepancy \(s_0^{-1}=zs_0\) makes the diagonal act by \(j\mapsto -j\) and fix \(\eta\).
\end{proof}

\begin{lemma}[The staircase in \(\operatorname{Spin}_{12}^+(q)\)]\label{exc:e7-spin-staircase}
Assume \(q=r^f\) is odd.
Next, we choose \(s\) in either half-spin class and \(\lambda=(3,2,1)\) on its unitary form.
Assume that \(\ell\ne r\) is odd and \(v_2(\operatorname{ord}_\ell(q))=1\).
The pinned field group fixes \(\chi_\pm\).
If \(\sigma\in\mathcal H_\ell\) with exponent \(a\) on \(\mu_r\), their permutation has sign \(\bigl(\frac ar\bigr)^f\).
If \(2\mid f\), the quotient twist of \(\widehat\chi_\pm\) at \(\phi\) is \(\bigl(\frac ar\bigr)\).
If \(2\nmid f\), the permutation on the chosen \(\widehat\chi_\pm\) is that on \(\chi_\pm\).
\end{lemma}
\begin{proof}
Let \(\mathbf H=\operatorname{Spin}_{12}\).
By \citeby[Proposition~7.36, Steps~1, 3--5]{FeitMS}, the Jordan type is \((5,5,1,1)\) with nonsplit planes \(V_5,V_1\).
If \(q\equiv1\pmod4\), Step~4 gives nonsquare determinants on both \(V_d\).
If \(q\equiv3\pmod4\), Step~5 gives nonsplit \(V_d\).
In the character \(\Gamma_\theta\), the multiplicity is \(2\) for \(\widetilde\chi\) and \(1\) for each \(\chi_\pm\).
The radical \(U\) has common additive character \(\theta\).

If \(d\in\{5,1\}\), we choose a block with basis \(v_0,\ldots,v_{d-1}\), shift \(Xv_j=v_{j+1}\) for \(j<d-1\), and \(Xv_{d-1}=0\).
The form \(B_d\) has entries \((v_j,v_{d-1-j})=(-1)^j\) and other entries \(0\).
Tensor with the split plane \(V_{d,0}\) over \(\mathbb F_r\).
Next, choose \(e_d\in V_{d,0}\) with norm \(1\), and let \(s_{e_d}\) be its reflection.
The simultaneous isometry \(g\) has minus eigenspace of dimension \(6\).
This space has square discriminant since \(\det(B_d)=1\).
The volume element gives \(w\) in the spin cover over \(\mathbb F_r\).
A direct computational verification gives that \(w^2=(-1)^{6\cdot5/2}=z_0\), the spin kernel involution.
If \(F=\operatorname{Int}(w)F_q\), the planes become nonsplit and \(H=\mathbf H^F\) is split.
On \(U\), the Cayley trace gives \(\theta^w=\theta^{F_r}=\theta\).
Indeed, \(X,B_d\) are defined over \(\mathbb F_r\), and the absolute trace is \(F_r\)-invariant.

On the two \(\theta\)-lines, the eigenvalues of \(w\) are \(\kappa,-\kappa\).
For \(q\equiv1\pmod4\), Step~4 gives the two characters on \(\langle w,Z(H)\rangle\) with distinct values on \(w\) and equal central restriction.
Given \(q\equiv3\pmod4\), Step~5 takes simultaneous inversion \(w\).
Changing \(w\) multiplies both by the weight \(\xi\) of the rotations in rank \(6\).
In both cases \(\kappa^2=\omega(z_0)=(-1)^{(q+1)/2}\).
Next, on \(K=U\langle w\rangle\), we let \(\nu_\kappa|_U=\theta\) and \(\nu_\kappa(w)=\kappa\).
This character has multiplicity \(1\) in one restriction and \(0\) in the other.

Let \(u\) act by \(F_r\) on \(H\), with \(u^f=w^{-1}\).
By \citeby[Theorem~21.7]{MalleTesterman}, choose \(h\in\mathbf H\) with \(h^{-1}F_q(h)=w\).
After conjugation by \(h\), \(H\cong\mathbf H^{F_q}\) and acts by \(u\mapsto hF_r(h)^{-1}\phi\), where \(\phi\) is the pinned generator.
The multiplier \(hF_r(h)^{-1}\) is \(F_q\)-fixed and \((hF_r(h)^{-1}\phi)^f=hw^{-1}h^{-1}\).
By Step~1, \(\phi\) fixes the rational series and \(\lambda\).
Since \(u\) fixes each \(\nu_\kappa\), the pinned generator \(\phi\) fixes \(\chi_\pm\).
Extend \(\nu_\kappa\) to \(K\langle u\rangle\) with scalar \(\alpha_\kappa\) on \(u\), where \(\alpha_\kappa^f=\kappa^{-1}\).
Its induction to \(H\langle u\rangle\) restricts to \(\operatorname{Ind}_K^H\nu_\kappa\).
The base multiplicity \(1\) selects an extension \(\widehat\chi_\kappa\) uniquely.
On each size-\(5\) block take weights \(2,1,0,-1,-2\), and weight \(0\) on each size-\(1\) block.
The positive weights sum to \(2(2+1)=6\), so the cocharacter lifts to \(d_0\) in the spin coroot lattice.
Over \(\mathbb F_r\), \(w(d_0)=d_0\).
Since \(X\) has degree \(-1\), the corrector for \(\theta^\sigma\) is \(d_0(a^{\pm1})\) with \(d_0(a^{\pm1})\in H\) centralizing \(u\).
Thus, \(\sigma\) replaces \((\kappa,\alpha_\kappa)\) by \((\sigma(\kappa),\sigma(\alpha_\kappa))\).
If \(f\) is even, then \(\kappa=\pm i\) and we choose \(\alpha_\kappa\) of order \(4f_2\), where \(f_2=2^{v_2(f)}\).
By Section~\ref{sec:prelim}, \(\sigma(\alpha_\kappa)/\alpha_\kappa=(a/r)\).
If \(2\nmid f\), take the unique \(\alpha_\kappa\in\langle\kappa\rangle\) with \(\alpha_\kappa^f=\kappa^{-1}\).
Then, \(\sigma(\alpha_\kappa)=\alpha_{\sigma(\kappa)}\).
By Section~\ref{sec:prelim}, \(\sigma(\kappa)/\kappa=(a/r)\).
Each quotient character \(\nu\) satisfies \(\nu(u)=\nu(\phi)\).
\end{proof}

\begin{proposition}[Field extensions for \(A_7\)]
\label{exc:e7-eight-scalar-transport}
The characters of {\rm Lemma~\ref{exc:e7-eight-scalar-local}} satisfy \(\succeq_c\) at \(M\) for each eligible \(\lambda\vdash8\), including
\(\lambda=(5,2,1),(5,2,1)^{\rm t}.\)
\end{proposition}
\begin{proof}
The marked lift \(U\) fixes the Tits lifts \(n_\alpha\) and the weight \(\theta\).
Since \(U^f=n_0^{-1}\), take scalar \(\alpha\) on \(U\) with \(\alpha^f=j^{-1}\).
If \(f\) is even, \(k_z=-1\), take \(\alpha\) of order \(4f_2\) with \(f_2=2^{v_2(f)}\).
The base characters are \(\mathcal H_\ell\)-fixed.
Given \(\sigma\) of exponent \(a\) on \(\mu_r\), the extra sign on \(U\) is \((a/r)\) by Section~\ref{sec:prelim}.
If \(f\) is odd, then \(\sigma(j)/j=(a/r)\) by Section~\ref{sec:prelim}.
Thus, \((a/r)^f\) is the base sign.

If \(2\nmid f\), we set \(u_0=\sum_{x\in Q}x(2\omega_7^\vee)\), with \(Q=1\) for \(\ell>7\).
Then, \(u_0\) is \(Q\)-fixed and \(u_0(-1)=z\) since \(|Q|\) is odd.
Put \(V=n_0U\) and \(h=[u_0(b),c]\) in the regular overgroup.
Next, choose \(b^{-r-1}=-1\) and \(c^{r-1}=-1\), with \(c\) of order \(2(r-1)_2\).
The discrepancy at \(V\) is \([z,-1]=1\).
Thus, \(h\) is rational for the mark with \(f\) odd, and \(c^2\) is a nonsquare in \(\mathbb F_q^\times\).
Since \(Q\) fixes \(u_0\), the element \(h\) normalizes \(P\).
Also, \(h^2\) is inner times the common scalar \(c^2\).
The local lift has \(V^f=z^{(f-1)/2}\), so take scalar \(k_z^{(f-1)/2}\) on \(V\).
Since \(f\) is odd, the \(f\)-th power is \(k_z^{(f-1)/2}\), independent of \(j\).
The choice is invariant under \(h,\mathcal H_\ell\) for every affine label \(\eta\).

By \citeby[proof of Proposition~11.25, Step~3]{FeitMS}, \(\chi_++\chi_-\) is rational.
Let \(c_0\) be complex conjugation.
For \(\chi\) in this pair, we set \(\tau=c_0\) if \(\chi^{c_0}=\chi\), and \(\tau=hc_0\) otherwise.
Then, \(\chi^\tau=\chi\) and \(\nu^\tau=\nu^{-1}\) on the odd field quotient \(\langle V\rangle\).
By \citeby[Lemma~3.1 and proof of Lemma~11.14]{FeitMS}, \(\chi\) has a unique extension \(\widehat\chi\) with \(\widehat\chi^\tau=\widehat\chi\).
Given a diagonal or coefficient action \(d\), \((\widehat\chi^d)^\tau=(\widehat\chi^\tau)^d\).
Thus, the base permutations determine \(\mu_d(V)\) for these extensions.
On \(C=\langle z,c^2\rangle\), take the common central character.

\hypertarget{work-E7T142}{}
If \(0\le d\le4\), let \(\mathbf J_d\) centralize the directions \(a_i=e_i-e_{9-i}\) for \(1\le i\le d\).
If \(c_1\gg c_2\gg c_3\gg c_4>0\), we have that the parabolics for \(\sum_{i=1}^d c_i a_i\) are nested.
The element \(w=-w_{0,A_7}\) fixes each \(a_i\) and exchanges the two lifts of \(s\).
Next, we choose \(w\) as the unitary mark, with \((-I)w\in W(A_7)\).
The chain is rational and \(w\in W(\mathbf J_d)\).
Every middle partition \(\lambda_d\) is opposition-fixed.
The regular parent \(\widetilde\chi_d\) has two constituents because \(w\) exchanges its lifts and fixes \(\lambda_d\).
Distinct labels \(\lambda_d\) give disjoint pairs.
Correction of \(s_0^{-1}\) gives rational sums \(\chi_+^{(d)}+\chi_-^{(d)}\).

At each step exclude \(L_i,L_i'\), paired and isotropic.
Next, for fixed \(2\)-core \(\kappa\) and \(2\)-weight \(k\), we apply the unitary branching \(W(B_k)\downarrow W(B_{k-1})\).
A rim domino \(\delta\) gives one quotient box of multiplicity \(1\).
The induction from a source pair \(\chi_\pm^{(d)}\) to a target pair \(\chi_\pm^{(d-1)}\) has matrix \(B_d\) with column sums \(1\).
Indeed, the sum \(\chi_+^{(d)}+\chi_-^{(d)}\) induces with coefficient \(1\) on each target.
The diagonal \(h\) exchanges both pairs, so \(B_d\) is a permutation matrix.
Thus, \(B_d\) intertwines the pair permutations.

The mark \(w\) lies in \(W(\mathbf J_4)\).
By \citeby[corollary to Theorem~1]{LangFF} on \(\mathbf J_4\), choose the split prime-field chain \((\mathbf P_d)_d\).
Induction and radical invariants for \(\mathbf P_d\) are equivariant for \(\sigma\) and quotient twists \(\nu\).
A base multiplicity of \(1\) gives one extension \(\widehat\chi_\pm^{(d-1)}\) in the upward direction and one \(\widehat\chi_\pm^{(d)}\) by reciprocity.
Thus, for \(\kappa=\varnothing\) the extensions are those for \((8)\) through \(d=4\).
If \(\lambda=(8)\), we choose the dual \(D_G(\chi_{\rm reg,\pm})\).
The Whittaker calculation on \(U_G\) is Proposition~\ref{exc:e7-square-regular}, with sign \(k_z\) at \(z\).
Its corrector \(x=(2\rho^\vee)(\sqrt a)\) belongs to \(G\) when \(a\) is a square in \(\mathbb F_q^\times\).
Otherwise, \(x\) induces the outer diagonal \(d\).
Thus, the base sign is \((a/r)^f\).
If \(2\mid f\), \(x\in G\) and \(\phi(x)x^{-1}=z^e\), with \((-1)^e=(a/r)\).
The diagonal \(d\) gives the companion orbit.
Next, let \(\phi_d\) lift the field map corrected by \(d\phi(d)^{-1}\).
In the covering group, \(\phi_d^f\) can be \(z\).
The chosen scalar \(\alpha_d\in\mu_{2f_2}\) is \(\mathcal H_\ell\)-fixed, so the extra twist is \(1\).
The extended duality construction in
Proposition~\ref{exc:e7-square-regular} has signed base multiplicity
\(\pm1\) on \(\chi_{(8)}\). Lemma~\ref{red:cyclic-coprime-extension}
therefore gives \(\widehat\chi_{(8)}\) with the same field twist.
If \(f\) is odd, apply the normalization by \(V,h\).
The chain covers \(20\) of the \(22\) uncut pairs.

\hypertarget{work-E7T145}{}
For size \(8\), the other \(2\)-core is \((3,2,1)\).
Its weight is \(1\), giving \(\lambda=(5,2,1),(5,2,1)^{\rm t}\).
Both have hooks of lengths \(5,7\), so both survive at \(\ell=5,7\).
The direction \(a_1=e_1-e_8\) is an \(E_7\) root with perpendicular system \(D_6\).
The middle differences \(e_i-e_j\), for \(2\le i,j\le7\), form \(A_5\) with value \(1\) on \(s\).
For the other \(D_6\) roots \(\beta\), the end signs agree and \(\beta(s)=-1\).
Also, in orthogonal coordinates, all \(6\) entries of the lift equal \(b\).
The pair sums have value \(b^2=-1\).
Thus, \(H=\operatorname{Spin}_{12}^+(q)\) has unitary source with label \((3,2,1)\).
The mark \(w\) fixes \(a_1\) and lies in \(W(D_6)\).
After the inner untwist, \(\phi\) acts on \(H\) with the same field quotient \(F_0\).

The regular Levi \(\widetilde{\mathbf J}_1\) has connected centre and derived group \(\mathbf H\) with roots \(D_6\).
The Levi root lattice \(\mathbb ZD_6\) is a summand in the saturation \(L_{\rm sat}\) of the ambient roots in \(X(\widetilde{\mathbf T})\).
By \citeby[Proposition~7.36, Step~1]{FeitMS}, the parent \(\widetilde\chi_1\) with label \((3,2,1)\) restricts on \(H\) to \(\chi_{H,+}+\chi_{H,-}\).
Its restriction to \(J_1\) has two constituents \(\chi_{1,+},\chi_{1,-}\). Hence, each restricts to one distinct \(\chi_{H,\pm}\).
Given any field extension \(\widehat\chi_{1,\pm}\) on \(J_1\), a quotient twist gives restriction \(\widehat\chi_{H,\pm}\).
The common generator \(\phi\) detects each twist \(\nu\) on restriction.
By Lemma~\ref{exc:e7-spin-staircase}, at odd \(f\) the base sign is \((a/r)\).
At even \(f\), the characters \(\chi_{H,\pm}\) are fixed and the sign at \(\phi\) is \((a/r)\), with scalar order \(4f_2\).
On the first edge, \(W(B_1)\) branching has multiplicity \(1\) on both target labels \(\lambda\).
Thus, the field signs agree for \(\widehat\chi_\pm,\widehat\psi_\pm\).
\end{proof}

\subsectionanchor{exc:e7-line-involution}
Let \(G=E_{7,\mathrm{sc}}(q)\) with \(q=r^f\) odd and odd \(\ell\mid q+1\).
By \citeby[proof of Proposition~11.21, Steps~1--2]{FeitMS}, the dual involution \(s\) has connected centralizer of type \(E_6T_1\) and component group \(C_2\).
The rational forms have signs \(\varepsilon=\pm1\), each with \(30\) diagonal pairs \(\chi_\pm\) in the full series.
Next, choose \(s\) on the \(-q\) mark.

\begin{lemma}[The degree cut and local lines]
\label{exc:e7-line-involution-local}\leavevmode\hypertarget{work-E7T68}{}
The twisted form contributes for \(\ell\ne7\), and the split form contributes no \(\ell'\)-degree characters.
If \(Q\in\Syl_\ell(W(E_7))\) in \(W(E_6)\), the number of eligible pairs is \(|\Irr_{\ell'}(N_{W(E_6)}(Q))|\).
On the local lines in \(M=N_G(P)\), the values at \(n_0\) are \(j,-j\), with \(j^2=(-1)^{(q+1)/2}\).
For each eligible \(\eta\), the two base and field signs \(\epsilon_\eta,\mu_\eta\) are those in {\rm Proposition~\ref{exc:e7-eight-scalar-transport}}.
\end{lemma}
\begin{proof}
First, put \(x=\varepsilon q\).
The fundamental degrees give the factor \(I_x=|(x^5+1)(x^9+1)(x^{14}-1)/(x-1)|\) in the centralizer index \(I\).
Central maps and restriction contribute \(2\)-powers.
If \(x=q\), the factor \(x^5+1\) is divisible by \(\ell\).
If \(x=-q\), the unsigned factor is congruent to \(2^3\cdot7\) modulo \(\ell\).
Thus, \(\ell\mid I_x\) exactly for \(\ell=7\).
By \citeby[pp.~461--481]{ExcCarter}, the cubic cuspidal degree is \(\frac{q^7}{3}|\Phi_1(x)^6\Phi_2(x)^4\Phi_4(x)^2\Phi_5(x)\Phi_8(x)|\).
Since \(x\equiv1\pmod\ell\), they are excluded even at \(\ell=3\), where \(v_3(\Phi_1(x)^6)\ge6\).
The rational cuspidal label \({}^2E_6[1]\) has degree \(\frac{q^7}{6}(q-1)^4\Phi_8(q)\Phi_{10}(q)\Phi_{12}(q)\Phi_{18}(q)\).
At \(\ell=5\), the factor \(\Phi_{10}(q)\) excludes that label.
At \(\ell=3\), \(v_3(\Phi_{18}(q))=1\) since \(q^3\equiv-1\pmod9\).
Thus, the factor cancels the \(3\)-part of the denominator.
If \(\ell>7\), the degree of \({}^2E_6[1]\) is a unit at \(q\equiv-1\pmod\ell\).

By Ennola substitution, we choose \(\pm d_\lambda(-q)\) for split degree polynomial \(d_\lambda\).
Let \(m\ge1\) exceed the \(\ell\)-valuations of the denominators of \(d_\lambda\), and put \(q'=q^{\ell^m+1}\).
Since \(\ell\mid q+1\), \(v_\ell(q^{\ell^m}+1)=v_\ell(q+1)+m\), so \(q'\equiv-q\pmod{\ell^{m+1}}\).
Clearing denominators gives \(\ell\mid d_\lambda(q')\) exactly when \(\ell\mid d_\lambda(-q)\).
By \citeby[Proposition~6.1 and Theorem~6.2]{SF}, the split count is \(|\Irr_{\ell'}(W(E_6))|\), including at \(\ell=3\).
By Weyl--McKay, the count is \(|\Irr_{\ell'}(N_{W(E_6)}(Q))|\).
The count is over all labels \(\lambda\).

The marked quadratic weight \(\theta\) has Weyl inertia \(W(E_6)\times\langle-I\rangle\).
By Lemma~\ref{exc:e7-neutral-character}, take the neutral extension \(\kappa_s\).
It is inversion-invariant since \(\theta^2=1\).
By \citeby[proof of Proposition~11.21, Steps~1--2]{FeitMS}, \(n_0^2=z\) and its central sign is \((-1)^{(q+1)/2}\).
Thus, the line value \(j\) satisfies \(j^2=(-1)^{(q+1)/2}\).
Next, for \(\ell=3,5\), we choose an odd Tits complement \(\widehat Q\) over \(Q\), with \(2\)-kernel below it.
The corrections of \(\widehat Q\) lie in the subsystem.
On \(T_*\), restriction is injective on \(Q\)-fixed weights.
The inertia quotient is \(N_{W(E_6)}(Q)\times\langle-I\rangle\).
If \(\ell=3\), the \hyperlink{work-E7T18}{calculation on \(A_2^3\)} gives rational labels \(\eta\).
At \(\ell=5\), the factor \(\operatorname{AGL}_1(5)\times C_2\) has values in \(\mathbb Q(i)\).
If \(\ell>7\), take the rational characters of \(W(E_6)\).
The field fixes the Tits lifts \(n_\alpha\).
The outer diagonal exchanges \(j,-j\) and fixes the labels \(\eta\).
Choose \(v\) on the central line with \(v(-1)=z\).
The group \(W(E_6)\) fixes \(v\).
Thus, the diagonal \(h\) of Proposition~\ref{exc:e7-eight-scalar-transport} centralizes \(E_6\) and gives the normalization on \(V=n_0U\).
If \(2\mid f\), we choose the scalar \(\alpha\) on \(U\) with \(\alpha^f=j^{-1}\).
The local sign at \(U\) is \((a/r)\) for exponent \(a\) on \(\mu_r\) by Proposition~\ref{exc:e7-eight-scalar-transport} at \(U\).
\end{proof}

\begin{proposition}[Noncuspidal pairs]
\label{exc:e7-line-involution-hc}\leavevmode\hypertarget{work-E7T75}{}
For each eligible noncuspidal pair \(\chi_\pm\) on \({}^2E_6\), the base sign is \((a/r)^f\).
If \(\sigma\in\mathcal H_\ell\) and even \(f\), the extensions have twist \((a/r)\) at \(\phi\).
If \(2\nmid f\), they admit the normalization on \(V\).
The nonprincipal source \(\lambda=(3,2,1)\) is in {\rm Lemma~\ref{exc:e7-spin-staircase}}.
\end{proposition}
\begin{proof}
First, take the \(25\) ordinary principal labels \(\eta\) before the degree cut.
If \(w=-w_{0,E_6}\), we choose the fixed-space torus \(\mathbf T_+\).
Next, we let \(\mathbf L=C_{\mathbf G}(\mathbf T_+)\) with mark \(w\).
The fixed space contains \(x\) in the \(E_6\) chamber.
Thus, its pointwise stabilizer in \(W(E_6)\) is trivial.
The other component contains \(w\), and \(C_{\widetilde{\mathbf L}^*}(\widetilde s)\) is a torus.
The root lines \(\gamma_1,\gamma_2,\gamma_3\) have type \(A_1\).
Their negative mark gives rational \(\mathrm{SL}_2(q)\) factors with elliptic tori \(T_i\).
The regular character \(\widetilde\psi\) restricts to \(\psi_++\psi_-\).
Also, for a nondegenerate Whittaker \(\lambda\), regular inclusion and reciprocity give \(\langle\Gamma_\lambda,\psi_++\psi_-\rangle_L=1\).

Given any additive coordinate \(\lambda_i\), take its square class relative to \(B_i\).
Specifically, the square classes form an \(\mathbb F_2^3\)-torsor.
The regular Levi \(\widetilde L\) surjects onto the three adjoint factors \(D_i\), giving all translations of \(\mathbb F_2^3\).
The image of \(L\) has index at most \(2\) since the regular diagonal quotient modulo \(Z(\widetilde L)\) has order \(2\).
The two Whittaker detectors for \(\psi_\pm\) make this image proper.
The rational \(3\)-cycle normalizes \(\mathbf L\) and centralizes \(w\).
It permutes the three coordinates of \(\mathbb F_2^3\).
Specifically, the invariant hyperplane is \(H_0=\{(x_1,x_2,x_3):x_1+x_2+x_3=0\}\).
Hence, scaling all additive coordinates by \(a\) changes detector exactly when \(a\) is a nonsquare in \(\mathbb F_q^\times\).
Thus, the permutation of \(\psi_\pm\) has sign \((a/r)^f\).

If \(2\mid f\), Lang conjugation in \(\mathbf L\) gives a prime-field parabolic \(\mathbf P\).
Put \(c_i=\gamma_i^\vee(-1)\).
The quadratic weight on \(T_i\) gives value \(-1\) on \(c_i\), since \((q+1)/2\) is odd.
For detector \(\lambda_+\), we put \(y=1\).
For detector \(\lambda_-\), put \(y=\gamma_1^\vee(\sqrt b)\) with \(b\) nonsquare in \(\mathbb F_q^\times\).
Then, \(t=yF_r(y)^{-1}\in L\) and \(u=t\phi\) fixes \(\lambda_+\) or \(\lambda_-\), respectively.
Its powers \(u^f\) are \(1,c_1\), respectively.
Next, choose scalar \(\beta\in\mu_{2f_2}\) on \(u\) with the given \(\beta^f\), and the central values on \(c_i\).
The coefficient corrector \(x=\prod_i\gamma_i^\vee(\sqrt a)\) changes \(u\) by \((c_1c_2c_3)^e\), with \((-1)^e=(a/r)\).
Since \(\sigma(\beta)=\beta\), multiplicity \(1\) in the induced module gives twist \((a/r)\) on both extensions.

The characters \(\psi_\pm\) are Harish--Chandra cuspidal.
Otherwise, \(\widetilde\psi^{U_0}\ne0\) for a proper rational parabolic \(P_0=L_0U_0\).
Then, \(L_0^*\) contains \(\widetilde s\) and its unique centralizing torus \(\widetilde T_s\), contrary to ellipticity of \(\widetilde T_s\).
Thus, the supports of \(I_\pm\) are equal or disjoint.
If \(\eta=1\), the multiplicities of a fixed \(\chi_1\) in \(I_+,I_-\) sum to \(1\), by the Borel coefficient in \(C_{G^*}(s)^\circ\).
Therefore, \(I_+,I_-\) have disjoint supports.
The outer diagonal \(d\) exchanges \(I_+,I_-\).
Given any principal label \(\eta\), the Borel coefficient \(m_\eta\) is positive.
Thus, \(I_\pm\) contains one of \(\chi_{\eta,+},\chi_{\eta,-}\) with multiplicity \(m_\eta\).
By \citeby[proof of Proposition~11.21, Step~3]{FeitMS}, the sum
\(\chi_{\eta,+}+\chi_{\eta,-}\) is rational for each principal label \(\eta\).
The permutation of \(I_\pm\) determines that of \(\chi_{\eta,\pm}\).

Next, induce \(\widehat\psi_\pm\) over the standard parabolic field group \(P\langle\phi\rangle\).
The field fixes each supporting coset \(PvP\).
Its intertwining line is \(\mathbb CT_v\) by cuspidal Mackey and Schur.
Thus, \(\phi\) acts on Howlett--Lehrer generators by \(T_v\mapsto a_vT_v\).
Given a reflection \(v\), the quadratic relation has constant coefficient \(b_v\ne0\).
Given a complement element \(v\), the inverse coset \(Pv^{-1}P\) gives \(T_v^{-1}\) up to scalar.
Thus, \(T_v\) acts on \(\chi_1\) by a nonzero scalar, with multiplicity \(1\).
By \citeby[proof of Proposition~11.21, Step~3]{FeitMS}, \(\chi_1^\phi=\chi_1\).
Thus, the scalar is \(\phi\)-fixed and \(a_v=1\).
Hence, the field centralizes \(\operatorname{End}(I_\pm)\).
On each isotypic summand \(\chi_\eta^{\oplus m_\eta}\), there is a unique extension \(\widehat\chi_\eta\) repeated \(m_\eta\) times.
The induced extension of \(I_\pm\) has twist \((a/r)\), so each \(\widehat\chi_\eta\) has that twist for every \(m_\eta\).

For the nonprincipal labels, we let \(\gamma\) be the highest root of \(E_6\).
Its perpendicular systems are \(A_5\) in \(E_6\) and \(D_6\) in \(E_7\).
Since \(w(\gamma)=\gamma\), its parabolic \(\mathbf P_\gamma\) is rational.
The inner untwist gives \(H=\operatorname{Spin}_{12}^+(q)\).
The minuscule weight restricts to \(\omega\) of half-spin type with stabilizer \(W(A_5)\).
The mark \(w\) gives unitary type and label \(\lambda=(3,2,1)\).
Inverting the \(6\) coordinates exchanges the lifts and fixes \(\lambda\).
Thus, the regular parent \(\widetilde\chi_L\) splits into \(\chi_{L,\pm}\).
By \citeby[Proposition~7.36, Step~1]{FeitMS}, these restrict irreducibly to distinct \(\chi_{H,\pm}\).
Regular induction of \(\lambda\) has coefficient \(1\) on each target \(\chi_\pm\).
The diagonal gives one constituent from \(\chi_{L,+}\) and one from \(\chi_{L,-}\) in each pair.
On \(H,L\), the common field quotient is \(F_0\), as in Proposition~\ref{exc:e7-eight-scalar-transport}.
Lemma~\ref{exc:e7-spin-staircase} gives sign \((a/r)^f\).
If \(2\mid f\), the twist at \(\phi\) is \((a/r)\).
If \(2\nmid f\), choose the normalization by \(V,h\).
\end{proof}

\begin{proposition}[The rational cuspidal pair]
\label{exc:e7-line-involution-cusp}\leavevmode\hypertarget{work-E7T82}{}
If \(\ell=3\) or \(\ell>7\), the pair \(\chi_{{\rm cusp},\pm}\) for \({}^2E_6[1]\) has the same signs as \(\chi_{{\rm ss},\pm}\).
Both base signs are \((a/r)^f\).
Together with {\rm Proposition~\ref{exc:e7-line-involution-hc}}, \(\succeq_c\) holds on \(M\) for the eligible series of \(s\).
\end{proposition}
\begin{proof}
Take \(\mathbf L\) of type \(A_2(q)A_1(q^3)\Phi_3\) from the first \(E_7\) entry of \citeby[Table~3]{ExcCuspAut}.
The semisimple character \(\widetilde\psi\) has coefficient \(\pm1\) at \(\widetilde\chi_{\rm ss},\widetilde\chi_{\rm cusp}\) by \citeby[proof of Theorem~3.2]{ExcCuspAut}.
The latter has label \({}^2E_6[1]\).
In \(\mathbf L^*\), the connected centralizer has type \(A_2\).
Its component exchanges the lifts \(s_0,zs_0\) and fixes the label \(1\).
Thus, \(\widetilde\psi|_L=\psi_++\psi_-\).
The diagonal \(d\) exchanges both \(\psi_\pm\) and each target pair \(\chi_\pm\).
The signed induction matrix \(B_{\chi}\) has rows \((A,B),(B,A)\), with \(A+B=\pm1\).
Indeed, Lusztig induction \(R_{\mathbf L}^{\mathbf G}\) intertwines the restrictions from \(\widetilde L,\widetilde G\).
In the lifted series, only \(\widetilde\chi\) lies above the pair.
Thus, \(A\ne B\) and \(A\not\equiv B\pmod2\).
By \citeby[Proposition~3.3]{ExcDLTrace}, the alternating trace \(\Xi\) is integral.
If \(2\nmid r\), parabolic independence gives \(d\)-equivariance.
Both target sums \(\chi_++\chi_-\) are rational.
Since \(A\ne B\), the permutation of \(\psi_\pm\) determines that of \(\chi_\pm\).
Thus, the cuspidal base sign is \((a/r)^f\).
If \(2\nmid f\), take the normalization by \(V,h\).

\hypertarget{work-E7T83}{}
Suppose that \(f\) is even, and put \(n=f_2\) and \(q_0=r^{f/n}\).
In a split model of \(\mathbf L\), we choose a prime-field representative \(b\) of the mark, with \(F=\operatorname{Int}(b)F_q\).
Its image in \(N_{\mathbf G}(\mathbf L)/\mathbf L\) has order \(3\).
It fixes the \(A_2\) diagram, cycles the three \(A_1\) factors and acts by \(\Phi_3\) on the perpendicular plane.
Choose \(kn\equiv1\pmod3\) and put \(D=\operatorname{Int}(b^k)F_{q_0}\).
Then, \(b^{1-kn}\in\mathbf L\).
By \citeby[Theorem~21.7]{MalleTesterman} on \(\mathbf L\), choose \(x\) with \(x^{-1}D^n(x)=b^{1-kn}\).
With \(g=x^{-1}D(x)b^k\), we put \(F_0=\operatorname{Int}(g)F_{q_0}\).
The product \(gF_{q_0}(g)\cdots F_{q_0}^{n-1}(g)\) is \(x^{-1}D^n(x)b^{kn}=b\).
Thus, \(F_0^n=F\) with equal multipliers.
Since \(F_{q_0}(b)=b\), cycling the product gives \(g=bF_q(g)b^{-1}\).
Consequently, \(gb^{-k}\in\mathbf L^F\).
In \(\mathbf G\), we choose \(h\) with \(g=h^{-1}F_{q_0}(h)\).
Then, \(b=h^{-1}F_q(h)\), so \(h\) transports \(F_0\) to the pinned field of order \(n\).

Represent the involution \(s_L\) in the split torus of \(\mathbf L^*\).
The split fields fix \(s_L\).
The Weyl mark \(b\) fixes its geometric class \(\mathcal C\), as does \(b^k\).
By \citeby[Theorem~21.11(a)]{MalleTesterman}, \(\mathcal C\) contains \(s'_L\in(\mathbf L^*)^{F_0}\).
Write \(C=C_{\mathbf L^*}(s'_L)\). By \citeby[Theorem~21.11(b)]{MalleTesterman}, the rational classes for \(F_0^n\) correspond to \(F_0^n\)-conjugacy classes in \(C/C^\circ\).
Since \(C/C^\circ\cong C_2\), \(F_0\) acts trivially on it. Hence, \(\mathcal C\) has two rational classes for \(F_0^n\), both \(F_0\)-stable.
The label \(1\) gives the stable pair \(\psi_\pm\).
Each member is fixed since \(\chi_{{\rm ss},\pm}^{F_0}=\chi_{{\rm ss},\pm}\) and \(A\ne B\).
For an ordinary extension \(\widehat\psi\) of \(\psi_\pm\) to \(L\rtimes\langle F_0\rangle\), apply Lemma~\ref{red:torus-field-extension} with \(\gamma=1\) and the auxiliary group \(A\) of that lemma trivial.
Since \(q_0>2\), \citeby[Theorems~3.3.7 and~3.3.8]{GeckMalle} give its radical-independence hypothesis.
The virtual character \(\Xi_{\widehat\psi}\) restricts to \(R_{\mathbf L}^{\mathbf G}(\psi_\pm)\), with coefficients \(A,B\), and commutes with coefficient operations \(\sigma\) and quotient twists \(\nu\).
On the virtual \(\chi\)-part, the signed multiplicity is \(m\).
If \(m\) is odd, then \(\gcd(m,n)=1\).
Thus, \citeby[Lemma~9.10]{FeitMS} gives an extension with twist \(\nu\).
This normalization transports with \(\chi\).

Choose an extension \(\widehat\psi_\pm\).
The odd matrix entry \(m\) gives a semisimple extension with twist \(\nu\) equal to that of \(\widehat\psi_\pm\).
The order of \(r\bmod\ell\) has \(2\)-part \(2n\), since \(r^f\equiv-1\pmod\ell\).
Hence, \(\ell\equiv1\pmod n\), so \(\mathcal H_\ell\) fixes \(\Irr(C_n)\).
Each extension over \(C_n\) of \(\chi_{{\rm ss},\pm}\) has twist \((a/r)\) at \(\phi^{f/n}\), whose exponent \(f/n\) is odd.
Thus, both rows for \(\psi_\pm\) have this twist.
Each cuspidal \(\chi_{{\rm cusp},\pm}\) has an odd coefficient \(m\) in one row.
Extraction gives \(\widehat\chi_{{\rm cusp},\pm}\) over \(C_n\) with twist \(\nu\).

On \(C_{f/n}\), \citeby[Lemma~3.1]{FeitMS} gives the rational extension \(\widehat\chi_{\rm odd}\).
Since \(C_f=C_n\times C_{f/n}\), \citeby[Lemma~7.1]{RSST} combines the extensions on \(C_n,C_{f/n}\).
If \(f\) is even, the bases \(\chi_\pm,\psi_\pm\) are \(\mathcal H_\ell\)-fixed.
The ordinary stabilizer is \(G\langle\phi\rangle\) modulo \(Z(G)\), since the outer diagonal \(d\) exchanges the branches.
Next, choose \(G\rtimes\langle\phi\rangle\) and \(N_{G\rtimes\langle\phi\rangle}(P)\) as preimages, with kernel \(Z(G)\) on \(G\).
Both central characters take \(z\) to \(k_z\).
A common section gives factors \(c(a,b)\) and equal conjugation scalars on \(Z(G)\).
By Lemma~\ref{exc:e7-line-involution-local}, the twist at \(\phi\) is \((a/r)\).
The cubic degrees are divisible by \(\ell\).
The other labels satisfy \(\succeq_c\) by Proposition~\ref{exc:e7-line-involution-hc}.
\end{proof}

\subsectionanchor{exc:e7-negative-assembly}

\begin{corollary}[The primes \(3,5,7\)]\label{exc:e7-negative-small}
Let \(q=r^f\) be odd and \(\ell\in\{3,5,7\}\) divide \(q+1\).
Put
\(G=E_{7,\mathrm{sc}}(q)\) and \(P\in\Syl_\ell(G)\).
Then, \(\imn(E_7(q),\ell)\) holds with local group \(\N_G(P)\).
\end{corollary}
\begin{proof}
By Lemma~\ref{exc:e7-scalar-support}, choose the negative torus \(T\) with \(P\le\N_G(T)\).
Put \(M=\N_G(P)\), \(T_*=M\cap T\), and let \(Q\) be the image of \(P\) in \(W=W(E_7)\).
Given \(\psi\in\Irr_{\ell'}(M)\), we let \(\mathcal O\subseteq\Irr(T_*)\) be its weight orbit.
Since \(|\mathcal O|\mid\psi(1)\) and \(Q\lhd N_W(Q)\), we have \(\mathcal O\subseteq\Irr(T_*)^Q\).
By Lemma~\ref{exc:e7-scalar-support}, we have the bijection \(\Irr(T)^Q\to\Irr(T_*)^Q\) given by \(\theta\mapsto\theta|_{T_*}\).
For \(\theta,	heta'\in\Irr(T)^Q\), we have \(\theta'\in W\cdot\theta\) exactly when \(\theta'\in N_W(Q)\cdot\theta\).

If \(\ell\in\{3,7\}\), the field degree \(f\) is odd because \(-1\) is a nonsquare modulo \(\ell\).
If \(s=1\), by Theorem~\ref{exc:e7-odd-negative-family}, we obtain \(\succeq_c\) with labels on \(N_W(Q)\).
Given \(s\ne1\) with connected centralizer, apply Proposition~\ref{exc:e7-scalar-connected}.
If \(C_{\mathbf G^*}(s)\) is disconnected, its component order divides \(2\), so \(Q\le W(R)\).
If \(\ell=3\), by Theorem~\ref{exc:e7-odd-negative-family}, \(R=E_6\), since \(v_3(|W(R)|)\le3\) for classical \(R\) and the ratio for \(E_6A_1\) is nonsquare.
If \(\ell=7\), by Theorem~\ref{exc:e7-odd-negative-family}, \(R=A_6\) or \(A_7\).
The maximal Levis of types \(E_6,A_6\) have connected central line \(\mathbf Z\).
An extra Weyl stabilizer \(w\) inverts \(\mathbf Z\), so \(s=s^w=s^{-1}\).
In type \(A_7\), the root lattice has index \(2\), which also gives \(s^2=1\).
Corollary~\ref{exc:e7-all-involution-series} gives the comparisons on \(M\).

For \(\ell=5\) and odd \(f\), the unipotent comparison covers \(s=1\).
If \(C_{\mathbf G^*}(s)\) is connected and \(s\ne1\), by Proposition~\ref{exc:e7-scalar-connected}, we obtain \(\succeq_c\).
By Lemma~\ref{exc:e7-five-parameter}, the other \(s\) lie on \(s(v)=b\alpha^\vee(v)\).
If \(v=\pm1\), apply Corollary~\ref{exc:e7-all-involution-series} on \(M\).
If \(v^2\ne1\), we apply Proposition~\ref{exc:e7-five-line-transfer} on \(M\).
For \(\ell=5\) and even \(f\), \(v_2(f)=1\), \(r\equiv2,3\pmod5\) and \(3\nmid q+1\).
Write \(s=ty\) with \(t\) its \(2\)-part.
Since \((q+1)_2=2\), \(y=1\) implies \(s^2=1\).
Lemma~\ref{exc:e7-square-five-field} covers \(s=1\), and Corollary~\ref{exc:e7-all-involution-series} covers \(s\ne1\).
If \(y\ne1\) and \(C_{\mathbf G^*}(s)\) is a Levi \(\mathbf K^*\), Propositions~\ref{exc:e7-negative} and~\ref{exc:e7-square-genuine} give \(\succeq_c\) on \(M\).
For connected non-Levi \(C_{\mathbf G^*}(s)\), Proposition~\ref{exc:e7-square-nonlevi} excludes orthogonal roots \(R\) since \(5\nmid |W(R)|\).
Only \(A_5A_1\) in \({}^2E_6\) remains.
By Proposition~\ref{exc:e7-square-nonlevi}, we obtain \(20\) rational principal-series extensions and \(2\) parabolically induced extensions from \(\lambda=(3,2,1)\).
For the cuspidal \(\widehat\chi\), \(\operatorname{ord}_5(-q)=1\) meets the hypothesis of \citeby[Lemma~8.1 and proof of Proposition~8.5]{RSST}.
On each \(A_1\)-sign, the local \(\operatorname{AGL}_1(5)\)-labels are \(4\) linears and the augmentation \(\eta_{\rm aug}\).
For disconnected \(C_{\mathbf G^*}(s)\), by Lemma~\ref{exc:e7-five-parameter}, we obtain the \(D_6\) root line.
Thus, for \(y\in\alpha^\vee(\mathbf G_m)\), we obtain \(\succeq_c\) from Proposition~\ref{exc:e7-square-line}.
If \(2\mid f\), \(\gcd(|y|,6)=1\).
By Proposition~\ref{exc:e7-square-nonlevi}, \(C_{\mathbf G^*}(y)\) is the Levi \(\mathbf L^*\).
Thus, \(R_{\mathbf L}^{\mathbf G}\) extends to \(\Gamma_\chi\) by Corollary~\ref{exc:canonical-field-inertia}.
By Clifford theory, \(\psi\) determines its \(T_*\)-orbit and \(\psi_0\) on the weight inertia \(M_\theta\).
Thus, disjoint local sets exhaust \(\Irr_{\ell'}(M)\).
Apply Lemma~\ref{gen:packet-union} for each prime \(\ell\).
\end{proof}

\begin{lemma}[Rank-four orthogonal factors]
\label{exc:e7-large-four-source}
Let \(q=r^f\) be odd and \(\ell>7\) divide \(q+1\).
Suppose that \(C_{\mathbf G^*}(s)\) is disconnected and the proper Levi \(\mathbf K\) has type \(D_4A_1\) as in {\rm Proposition~\ref{exc:e7-linked-signs}}, also for even \(f\).
Then, we have \(\succeq_c\) on \(M=N_G(P)\).
We have \(\succeq_c\) if \(C_{\mathbf G^*}(s)\) is connected and non-Levi and \(C_{\mathbf G^*}(y)\) has type \(D_4A_1\) as in {\rm Proposition~\ref{exc:e7-square-nonlevi}}.
\end{lemma}
\begin{proof}
The inversion of the four negative planes \(V_1,\ldots,V_4\) lies in \(W(D_4)\), so the derived factors of \(\mathbf K^F\) are \(H_4=\operatorname{Spin}_8^+(q)\) and \(H_1=\mathrm{SL}_2(q)\). The factor comparisons are those constructed in the proof of Proposition~\ref{exc:e7-linked-signs}, whose construction on these factors does not require odd \(f\): Proposition~\ref{spind:four-vector-all} gives both vector orientations at sign ranks \((1,3)\), while Proposition~\ref{spind:four-identity-all} gives all \(16\) branches and triality at \((2,2)\). In the latter case, each sign space is a sum of two negative planes, hence split with trivial \(W(D_2)\)-cocycle. Only \((2,2)\) occurs for connected non-Levi \(C_{\mathbf G^*}(s)\). On \(H_1\), the quadratic weight has the two nonsplit extensions of \citeby[Theorem~4.2 and its proof]{Tapp}; a central parameter instead gives \(\theta_1=1\) and the two unipotent labels. The exception \(q=9\) has no \(\ell>7\) dividing \(q+1\).

Put \(H=[\mathbf K,\mathbf K]^F\), \(K=\mathbf K^F\), \(Z_K=Z(\mathbf K)^{\circ F}\), and let \(D\) be the external normalizer of \(\mathbf K\). The central isogeny has \(2\)-primary kernel, so \([K:HZ_K]\) is a power of \(2\) and \(P=(P\cap H)(Z_K)_\ell\). The two nonisomorphic derived factors have local groups \(N_{H_i}(T_i)\), since \(\ell\nmid|W(H_i)|\). Tensor the factor models over their common central character, so both descend through the central \(2\)-kernel defining \(H\). Pull back along \(D\to\operatorname{Aut}(H)\), using \citeby[Lemma~2.5 and Theorem~2.9]{NSV}. Lemma~\ref{exc:central-torus-lift}, with \(X=H\) and \(Z=Z_K\), lifts the comparison to \(K,N_K(P)\), with common quotient label \(U_0\) and equal central scalars on \(Z\).

If \(f\) is odd, take all lifts of \((s_H,\kappa)\) as in Proposition~\ref{exc:e7-linked-signs}.
If \(f\) is even, we compare the involution \(t\) over \(1_{Z_{2'}}\) on the odd central torus \(Z_{2'}\).
By Section~\ref{exc:e7-negative-levis}, we twist by \(\nu_y\) on \(K\) and \(N_K(P)\).
Thus, the unions \(\mathcal U,\mathcal V\) are invariant and \(C_{\mathbf G^*}(s)\le\mathbf K^*\).
The assignments from \(\mathbf A\) and \(C_{\mathbf G^*}(y)\) are equivariant for conjugacy and \(F_r\).
\(s\mapsto s^a\) fixes both choices for \(\gcd(a,|s|)=1\).
Consequently, under \(R_{\mathbf K}^{\mathbf G}\) the comparison extends to \(\Gamma_\chi\) by Corollary~\ref{exc:canonical-field-inertia}.
Locally, \(W_\theta\le W(\mathbf K)\), so Clifford induction to \(M\) gives the corresponding orbits.
\end{proof}

\begin{proposition}[Connected negative scalar series]
\label{exc:e7-large-connected}
Let \(q=r^f\) be odd and \(\ell>7\) divide \(q+1\).
If \(C_{\mathbf G^*}(s)\) is connected, then each eligible \(\chi\in\mathcal E(G,s)\) has the comparison \(\succeq_c\) on \(M=N_G(P)\).
\end{proposition}
\begin{proof}
If \(s=1\), we have the correspondence of \citeby[Theorem~D]{RSST} with \(C_G(T)=T\) and \(N_G(T)=M\).
If \(f\) is odd and \(s\ne1\), we apply Proposition~\ref{exc:e7-scalar-connected}.
If \(2\mid f\), Propositions~\ref{exc:e7-negative} and~\ref{exc:e7-square-genuine} give \(\succeq_c\) for genuine proper Levi \(C_{\mathbf G^*}(s)\).
If \(s^2=1\), by Corollary~\ref{exc:e7-all-involution-series}, we obtain \(\succeq_c\).
For the remaining \(s=ty\) with odd part \(y\ne1\), by Proposition~\ref{exc:e7-square-nonlevi}, we obtain the Levi \(\mathbf K^*=C_{\mathbf G^*}(y)\) and the possible non-Levi \(C_{\mathbf K^*}(t)\).

Suppose that the field inertia of \(\chi\) has odd order \(m\).
The eligible Jordan labels lie in \(\Irr(W(R))\) for the negative scalar torus of \(C_{\mathbf G^*}(s)\).
In the orthogonal cases \(R\) has factors \(D_a,D_b\) and possibly \(A_1\).
Alternatively, in the exceptional case \(R\) has factors \(A_5,A_1\).
Scalar Frobenius \(F\) fixes each component of \(R\).
Since \(W_s=W(R)\) fixes \(\widetilde s\), we have the neutral-root character \(\kappa_s\) even for a non-Levi \(C_{\mathbf G^*}(s)\).
Thus, by Proposition~\ref{exc:e7-scalar-connected}, the restrictions \(\widetilde\chi|_G,\widetilde\psi|_M\) are irreducible. Each corrected return \(d\) gives a common central quotient twist \(\nu_d\).
Since \((-I)(s^{-1})=s\) and opposition is inner on \(W(R)\), both base characters \(\chi,\psi\) are real.

Write \(D\) for the cyclic \(2\)-part of the regular quotient and \(C_m\) for the field inertia quotient.
Since \(|\operatorname{Aut}(D)|\) is a power of \(2\), we have \([D,C_m]=1\) and inertia quotient \(D\times C_m\) over the preimage of \(D\).
Since \(\gcd(m,|D|)=1\), translations of \(C_m\) on the \(\Irr(D)\)-torsor are trivial.
Extend \(\widetilde\chi,\widetilde\psi\) and normalize over \(C_m\) by reality.
The preimage of \(C_m\) is normal under the mixed returns \(d\), since field powers centralize \(C_m\) and \([D,C_m]=1\).
Thus, the twists coincide on \(C_m\) by uniqueness and on \(D\) by the comparison of \(\widetilde s\).
Thus, odd \(m\) suffices even when \(2\mid f\).

Finally, let \(m=f/k\) be even, with field generator \(\phi^k\), and let \(R_K\) be the roots of \(\mathbf K^*\).
Since \(\phi^k\) returns the series of \(s\), we choose \(w\) with \(w(y)=y^{r^k}\) and \(w\) fixing a chamber of \(R_K\).
Then, \(w^m=(-I)w_{0,R_K}\).
Indeed, both elements take \(y\) to \(y^{-1}\) and their quotient in \(W_y=W(R_K)\) fixes a chamber.
On \(V_0=\operatorname{Fix}(W(R_K))\), the right side acts by \(-I\).
Since \(m\) is even, \(\det(w^m|_{V_0})=1\), so \(7-\operatorname{rk}(R_K)\) is even.
Thus, \(R_K\) cannot be \(E_6\), \(D_6\) or \(D_5A_1\).
If \(R_K=D_5\), we have that the image of \((-I)w_{0,R_K}\) in \(C_2=\operatorname{Aut}(\Delta_{D_5})\) is nontrivial, whereas \(w^m\) maps to \(1\).
Consequently, Proposition~\ref{exc:e7-square-nonlevi} leaves only \(R_K=D_4A_1\).
By Lemma~\ref{exc:e7-large-four-source}, we obtain \(\succeq_c\) on \(M\).
\end{proof}

\begin{lemma}[Sign spaces of ranks five and six]
\label{exc:e7-large-signs}
Let \(\ell>7\) divide \(q+1\).
On the negative scalar torus \(\mathbf T\), we have \(\succeq_c\) on the rational weight orbits for \(\mathrm I(1,4),\mathrm I(2,3)\) in \(\operatorname{Spin}_{10}^-(q)\) and for \(\mathrm I(3,3)\) in \(\operatorname{Spin}_{12}^+(q)\).
\end{lemma}
\begin{proof}
Put \((n,\epsilon)=(5,-1)\) or \((6,1)\), respectively, and
\(X=\operatorname{Spin}_{2n}^{\epsilon}(q)\).
Here \(d=\operatorname{ord}_\ell(q)=2\), and the negative scalar
torus \(\mathbf T\) is a Sylow \(2\)-torus of \(\mathbf X\).
Since \(\ell>7\), the Weyl group \(W(D_n)\), of order
\(2^{n-1}n!\), has \(\ell'\)-order. Thus, the Sylow
\(\ell\)-subgroup \(P\) is its toral base \(Q\), and the
normalizer description in Section~\ref{spind:exchanged-symbols}
gives \(N_X(Q)=N_X(P)=N_X(\mathbf T)\).

In each of \(\mathrm I(1,4),\mathrm I(2,3),\mathrm I(3,3)\),
the natural involution has separately rational sign spaces.
Theorem~\ref{spind:separated-all}, with \(p=\ell\), therefore
applies to every eligible symbol pair. Its core--quotient
correspondence is the one on the full wreath parents of
Proposition~\ref{spind:natural-fourth-parent}, so its local
characters lie over the same rational weight orbits on
\(\mathbf T\). The theorem includes equal symbols, degenerate
symbols and cuspidal labels. It gives the comparison on the full
semilinear stabilizer, with common factor sets, coefficient
functions and centralizer scalars, for every \(f\).
\end{proof}

\begin{theorem}[The negative scalar torus at the large primes]
\label{exc:e7-large-negative}
Let \(q\) be odd and \(\ell>7\) divide \(q+1\).
For the universal cover \(G\) of \(E_7(q)\) and \(P\in\Syl_\ell(G)\), the comparison \(\imn(E_7(q),\ell)\) holds on \(\N_G(P)\).
\end{theorem}
\begin{proof}
If \(C_{\mathbf G^*}(s)\) is connected, Proposition~\ref{exc:e7-large-connected} gives \(\succeq_c\).
If \(s\) is quasi-isolated, Corollary~\ref{exc:e7-qiso-odd-series} gives \(\succeq_c\).
For the other \(s\) and odd \(f\), we choose the minimal Levi \(\mathbf K^*\) of Lemma~\ref{exc:e7-negative-minimal}.
If \(2\mid f\), we write \(s=ty\) with odd part \(y\ne1\), and take \(\mathbf K^*=C_{\mathbf G^*}(y)\) by Proposition~\ref{exc:e7-negdisc}.
For a type-\(A\) product and odd \(f\), Proposition~\ref{exc:e7-unitary-parents} gives \(\succeq_c\).
If \(f\) is even, Proposition~\ref{exc:e7-square-unitary} gives \(\succeq_c\).
In type \(D_4A_1\), we apply Lemma~\ref{exc:e7-large-four-source}.

Next, for \(D_5A_1\), choose the \(D_5\) comparisons of Lemma~\ref{exc:e7-large-signs} and the nonsplit \(A_1\) comparison of \citeby[Theorem~4.2]{Tapp}.
The central isogeny \(\pi\) has \(2\)-power kernel and the factors \(D_5,A_1\) are nonisomorphic.
By Lemma~\ref{exc:e7-large-four-source}, models \(\rho_5\otimes\rho_1\) give common multiplicity \(U_0\).
Signed induction \(R_{\mathbf K}^{\mathbf G}\) gives \(\succeq_c\) on the lifts of \((s_H,\kappa)\) in Proposition~\ref{exc:e7-linked-signs}.
In type \(D_6\), the single factor gives \(\succeq_c\) on \(\mathrm I(3,3)\) by Lemma~\ref{exc:e7-large-signs}.
If \(2\nmid f\), the derived projection \(s_H\) and central character \(\kappa\) determine the \(\mathbf K^{*F^*}\)-orbit of \(s\) by Proposition~\ref{exc:e7-negative-halfspin}.
If \(2\mid f\), the central twist \(\nu_y\) selects the lifts of \(t\).
The pure unitary case has \(\succeq_c\) by Proposition~\ref{exc:e7-large-root-line}.

Finally, consider \(\mathrm Q(2,2)\).
On the natural torus \(T_0\), we write \(s_0\) with coordinates \(1,1,-1,-1,u,v\) with \(|u|=|v|=4\), modulo negation and Weyl conjugacy.
Then, \(F:x\mapsto x^{-q}\) gives \(F(s_0)\in\{s_0,-s_0\}\).
Since the sign coordinates are fixed, \(F(s_0)=s_0\).
Hence, \(u^{-q}=u\) and \(v^{-q}=v\), so \(4\mid q+1\).
Apply Corollary~\ref{spind:unequal-all-packets} on \(X=\operatorname{Spin}_{12}^+(q)\), with \(n=6\), \(a=c=2\) and \(p=\ell\).
The sign spaces are split of dimension four, with empty \(1\)-cohook cores and weights \(u_\pm=2\); both \(\lambda=(2),(1,1)\) have empty \(1\)-core and weight \(2\).
Thus, the degree test of Proposition~\ref{spind:unequal-cut} has \(R=0<e=1\), \(k=6\), and all multinomial and wreath degrees are prime to \(\ell>7\).
Since \(\ell\nmid|W(D_6)|=2^5 6!\), the toral base equals \(P_X\in\Syl_\ell(X)\), so the target is \(N_X(P_X)\).
The corollary retains the common spin-central scalars and full mixed functions; Proposition~\ref{spind:uniform-q-injective} separates the images and gives all characters over the torus weight orbit.
By Proposition~\ref{exc:e7-negative-halfspin}, the commutator \([x,s_0]\) gives the Levi class from \((s_H,\kappa)\).
As for \(\mathrm I(3,3)\), signed induction \(R_{\mathbf K}^{\mathbf G}\) gives \(\succeq_c\) on \(M=\N_G(P)\).
Since \(\ell\nmid|W(E_7)|\), we have \(M=\N_G(T)\).
The torus weight orbits \(W\cdot\theta\) partition \(\Irr_{\ell'}(M)\).
Thus, the invariant unions give \(\imn(E_7(q),\ell)\) by Lemma~\ref{gen:packet-union}.
\end{proof}
\subsection{Primitive tori in \texorpdfstring{\(E_7\)}{E7}}\label{exc:e7-primitive}

Let \(G=\mathbf G^F=E_{7,\mathrm{sc}}(q)\), with \(q=r^f\) odd.
For an odd prime \(\ell\ne r\), put \(d=\operatorname{ord}_\ell(q)\)
and choose a Sylow \(d\)-torus \(\mathbf D\).
Set \(P=(\mathbf D^F)_\ell\), \(\mathbf L=C_{\mathbf G}(\mathbf D)\),
\(L=\mathbf L^F\) and \(M=N_G(P)\).
For a torus \(\mathbf S\), write
\(N_G(\mathbf S)=G\cap N_{\mathbf G}(\mathbf S)\), and use the
corresponding convention on \(G^*\).
Given a rational dual element \(s\), its neutral roots are those
\(\alpha\) with \(\alpha(s)=1\).


\subsectionanchor{exc:e7-final}

\begin{corollary}[The eight cyclic orders in type \(E_7\)]\label{exc:e7-cyclic-orders}
With \(X=E_{7,\mathrm{sc}}(q)\), we let \(\ell\) be odd, nondefining, and divide \(|X/\Z(X)|\).
Next, we put
\(d=\operatorname{ord}_\ell(q)\) and \(P\in\Syl_\ell(X)\).
Given \(d\in\{5,7,8,9,10,12,14,18\}\), we find an \(\Aut(X)_P\times\mathcal H_\ell\)-equivariant bijection
\(\Irr_{\ell'}(X)\to\Irr_{\ell'}(\N_X(P))\)
satisfying {\rm \hyperref[eq:triple]{\(\succeq_c\)}}.
\end{corollary}
\begin{proof}
Among \(2,6,8,10,12,14,18\), only \(2d\) is divisible by \(d\) at \(d=5,7,9\), and only \(d\) otherwise. Thus, \(\Phi_d\) has multiplicity \(1\) in the order polynomial. Since \(d\mid\ell-1\), the listed \(d\) give \(\ell\notin\{2,3,5,7\}\), so \(\ell\nmid |W(E_7)|\). By Lemma~\ref{red:toral-cyclic-centralizer}, \(P\) is cyclic and \(\N_X(P[\ell])=\N_X(P)\). By Proposition~\ref{exc:e7-cyclic}, the comparison holds on \(\N_X(P)\).
\end{proof}

\begin{lemma}[The Sylow normalizers at orders three, six and four]
\label{exc:e7-last-normalizers}
\leavevmode\hypertarget{work-E7T199}{}
Let \(q\) be odd. If \(d\in\{3,6\}\), we have that the Sylow subgroup \(P\) is toral of rank \(3\), with \(\Cen_G(P)=T\) a maximal torus and \(\N_G(P)=\N_G(T)\).
If \(d=4\), \(P\) is toral of rank \(2\) in \(\mathbf D\), with
\(\Cen_G(P)=L=\Cen_{\mathbf G}(\mathbf D)^F\) and
\(\N_G(P)=\N_G(\mathbf D).\)
The residual root system at \(d=4\) is \(A_1^3\).
These identities also hold for \(G^*\).
\end{lemma}
\begin{proof}
For \(d=3,6\), put \(u=\delta q\) with \(\operatorname{ord}_\ell(u)=3\) and \(\delta\in\{1,-1\}\).
Then, take the torus of type \(\delta b\), with \(b\) the fourth Coxeter power on \(U_6\) of type \(E_6\).
On \(U_6^\perp\), \(b|_{U_6^\perp}=I\). The torus has order polynomial \((q-\delta)\Phi_3(u)^3\) by \citeby[Table~3]{ExcGenericBlocks}.
By \citeby[Table~2]{MalleSemisimpleSubnormalisers}, at \(d=3,6\), its Sylow \(d\)-torus \(\mathbf S_d\) has maximal torus centralizer.
At \(d=4\), the two negative two-cycles on \(D_4\) give \(\mathbf S_4=\mathbf D\). The same table gives its polynomial \(\Phi_4^2\) and residual root system \(A_1^3\).
By \citeby[Proposition~5.6]{SpinMa}, \(P=(\mathbf S_d^F)_\ell\) has rank \(3\) at \(d=3,6\) and rank \(2\) at \(d=4\). Since \(\ell d>18\), only \(\Phi_d(q)\) contributes to the \(\ell\)-part of \(|G|\).
By \citeby[after the proof of Theorem~3.2]{EnguehardMichel},
\(\N_G(P)=\N_G(\mathbf S_d)\) and \(\Cen_G(P)=\Cen_G(\mathbf S_d)\).
Thus, at \(d=3,6\), \(\N_G(P)=\N_G(T)\).
The polynomials and roots agree on \(\mathbf G^*\). Thus, both formulas hold for \(P^*\). Since \(P\) is abelian and normal in \(\N_G(P)\), It\^o's theorem in \citeby[Theorem~6.15]{IsaacsCT} gives \(\chi(1)\mid[\N_G(P):P]\) for \(\chi\in\Irr(\N_G(P))\). By the Jordan degree formula \citebyparen[Proposition~11.5.6]{ExcDM}, \(\ell'\)-degree in \(\mathcal E(G,s)\) implies \(\ell\nmid[G^*:\Cen_{G^*}(s)]\).
Thus, by Sylow conjugacy, the \(G^*\)-class of \(s\) meets \(\Cen_{G^*}(P^*)\).
\end{proof}

For induction from \(\mathbf K\), we apply Section~\ref{exc:levi} to \(\mathcal E(K,s)\) and the finite Levi characters \(\beta\).
If \(C_{\mathbf G^*}(s)\le\mathbf K^*\), we have that the signed induction \(R_{\mathbf K}^{\mathbf G}\) and Clifford induction have matching returns \((a,\sigma)\).
The Sylow correction is unique modulo \(K=\mathbf K^F\).
From \(K_{\rm der}\) to \(K\), we have that the two sections \(s,s'\) yield common factor \(c\) on the inertia quotient.
Tensor by \(U_0\) of factor \(c^{-1}\), then take Clifford induction \(\operatorname{Ind}\).
By Lemma~\ref{red:triples-above-normal}, they have equal scalars \(\omega\) and mixed functions \(\mu_{t,\sigma}\) whenever they coincide on each \(\mathcal E(K,s)\).

\begin{proposition}[The central-line, rootless and odd-order series]
\label{exc:e7-cubic-reduction}
\leavevmode\hypertarget{work-E7T200}{}
Let \(d=3,6\), \(u=\delta q\) as above, and \(h=\Phi_3(u)\).
Under the comparisons below, each \(\ell'\)-series has \(\succeq_c\) on \(\N_G(P)\) if \(s^{2h}\ne1\), its neutral system is empty, or \(|s|\) is odd.
If \(s^{2h}=1\) and \(R_s=\varnothing\), the toral case or {\rm \citeby[Theorems~4.1 and~4.2]{Tapp}} gives \(\succeq_c\).
\end{proposition}
\begin{proof}
Let \(\mathbf K_0^*\) be the minuscule Levi with centre \(\mathbf Z^*\), and put \(x=s^h\).
On \(U_6\), we have \((1-ub)(1-ub^2)=hI\).
Thus, the two marked tori \(T_{\rm ad},T_{\rm der}\) have exponent dividing \(h\).
Consequently, \(x\in\mathbf Z^*\). Equal scalars on \(\Z(\mathbf K_0)^{\circ F}\) give dual elements differing by \(T_{\rm der}\subseteq\ker h\).
This determines \(x\) also at \(3\).
If \(x^2\ne1\), \(\Cen_{\mathbf G^*}(x)=\mathbf K_0^*\).
Indeed, outside roots have exponents \(\pm1\) on \(\mathbf Z^*\).
Its pointwise stabilizer is \(W(E_6)\), and the only further action on \(\mathbf Z^*\) is inversion.
Thus, \(\Cen(s)\le\mathbf K_0^*\).
If \(H=(\mathbf K_{0,\mathrm{der}})^F\), we have \(P\le H\), since the complementary quotient has order \(q-\delta\).
By Theorem~\ref{exc:six-third-all}, we have \(\succeq_c\) on \(H,\N_H(P)\).
Since \(\operatorname{ord}_\ell(\delta q)=3\), the split and twisted orders are \(3,6\), respectively.
Lift to \(K_0,\N_{K_0}(P)\) with equal central scalar, giving equal \(x\).
Ambient fusion on \(\mathbf Z^*\) is inversion by \(-I\), with no exterior ordinary stabilizer of \(x\).
The inductions compare the unions modulo \(x\mapsto x^{-1}\), with \(\succeq_c\) by Lemma~\ref{exc:e7-radical}.
Corrected powers stabilize \(\Cen(x)\).
It remains to take \(x^2=1\), so \(|s|\mid2h\).

\hypertarget{work-E7T201}{}
Write \(s=ty\) with \(t\) its \(2\)-part and \(|y|\) odd.
The quotient by \(\mathbf Z^*\) has odd order, so the \(2\)-part is cyclic on \(\mathbf Z^*\).
If \(s=y\), \citeby[Corollary~2.9]{BonnafeQuasi} gives \(\Cen(s)=\Cen(s)^\circ\), since the fundamental group has order \(2\).
For toral \(\Cen(s)\), choose the torus character \(\theta_s\) for both inductions.
For rootless \(s\) with \(t\ne1\), this suffices when \(y\) is rootless.
Otherwise, each neutral root \(\alpha\) of \(y\) lies outside \(\mathbf K_0^*\) and has \(\alpha(t)=-1\).
If \(\alpha\ne\pm\beta\) and \((\alpha,\beta)\ne0\), one root \(\alpha\pm\beta\) has value \(1\) on \(s\), impossible.
Thus, the neutral system of \(y\) has type \(A_1^j\).
No root line is fixed by \(b\). Each triple contributes dimension \(1\), so \(\dim\operatorname{Fix}(b)=1\) gives \(j=3\).
For another root \(\gamma\) in the span, \(\|\gamma\|^2=2\) needs four half-integer coordinates.
Thus, \(\Cen(y)\) is a proper Levi of type \(A_1^3\) containing \(\Cen(s)\).

Its rational derived group is \(H=\operatorname{SL}_2(q^3)\).
The outside roots have exponents \(\pm1\) on \(\mathbf Z^*\), and \(v_2(q^3-\delta)=v_2(q-\delta)\).
Thus, the derived quadratic class determines \(t\).
The isogeny has \(2\)-power kernel, so the scalar \(\kappa_y\) determines \(y\).
The central \(\ell\)-part splits off, giving \(\N_K(P)=\N_K(P\cap H)\).
Since \(q^3\ge27\) and \(\ell\mid q^3-\delta\), the quadratic label \(\theta_s|_{H\cap T}\) has two extensions to \(\N_H(P\cap H)\). At \(\delta=1\) apply \citeby[Theorem~4.1]{Tapp}, and at \(\delta=-1\) apply \citeby[Theorem~4.2]{Tapp}. Their bijections pair \(\chi_\pm\) with these extensions and give \(\succeq_c\) for \(\Aut(H)_{P\cap H}\times\mathcal H_\ell\).
Up to inner-diagonal \(g\), rotation gives \(F_q\) on tuples \((v,F_q(v),F_q^2(v))\).
Thus, a correction \(n\) includes its field action on \(H\), with equal inner scalars \(\omega\).
By Lemma~\ref{red:triples-above-normal}, take common \(U_0\) on the finite Levi.
Since \(y\) is the odd part of \(s\), by Corollary~\ref{exc:canonical-field-inertia}, we obtain \(\succeq_c\) for \(\Cen(y)\) on full inertia.
Sylow conjugacy in \(\Cen(y)^F\) restores the orbit of \(\theta_s\).

Next, suppose \(|s|\) is odd. For quasi-isolated \(s\), apply its comparison. Otherwise, take \(\mathbf K^*=\Cen_{\mathbf G^*}(\Z(\Cen(s))^\circ)\).
In each adjoint factor of \(\mathbf K^*\), the projection \(s_i\) is isolated.
By \citeby[Theorem~5.1 and Tables~II--III]{BonnafeQuasi}, \(s_i=1\) in types \(A,D\).
Thus, \(\Cen(s)=\mathbf K^*\), or an \(E_6\) factor has the cubic \(A_2^3\)-class.
If \(\Cen(s)=\mathbf K^*\), apply \citeby[Theorem~D]{RSST} to the unipotent characters of \(K_i\).
By \citeby[\S11.5]{ExcBRJordan}, \(\mathcal E(K,s)=\kappa_s\mathcal E(K,1)\). On \(\N_K(P)\), twist by \(\kappa_s|_{\N_K(P)}\).
The Sylow torus has toral centralizer \(T^*\) in \(\mathbf K^*\).
Next, on adjoint \(K_i\), we choose the minimal-torus models \(\rho_i\).
Permuted factors have identical \(\rho_i\) with tensor flips \(P_w\).
Lang gives the relative quotients \(W_i\). After the twist by \(\kappa_s\), both section factors coincide.

For cubic \(s\), the span \(U\) has even fixed dimension \(\le1\), so \(U=U_6\).
The rank-six class \(s_H\) is rational at signed order \(3\).
For fixed \((s_H,\kappa_s)\), the lifts differ by \(Z_3\), the derived centre of order \(3\).
The component \(C_3\) rotates the \(A_2\) factors and acts by translations from \(Z_3\).
The lift \(\widetilde s\) has connected centralizer. Thus, by \citeby[Corollary~2.8(a)]{BonnafeQuasi}, \(C_3\hookrightarrow Z_3\).
By Lang, rational translates \(z_0s\) are conjugate to \(s\) in \(\mathbf K_0^{*F^*}\).
Thus, \((s_H,\kappa_s)\) determines the Levi series \(\mathcal E(K_0,s)\).
\end{proof}

\begin{proposition}[Centralizers at order four]
\label{exc:e7-quartic-geometry}
\leavevmode\hypertarget{work-E7T202}{}
With \(d=4\), we let \(\pi\) be the odd prime divisors of \(q^2+1\).
For aligned \(s\in\mathbf L^{*F}\), we have \(y=s_\pi\in\mathbf D^{*F}\).
If \(y\ne1\), \(\Cen(y)\) is \(\mathbf L^*\) or a proper Levi of type \(D_4A_1\).
If \(y=1\), we have that a projective ratio \(u_i^2\ne1\) gives a proper Levi \(\mathbf K^*\) containing \(\Cen(s)\).
If \(k\ge2\) legs move with distinct \([u_i]\), we have that the marked \(D_4\) comparison gives \(\succeq_c\).
\end{proposition}
\begin{proof}
The three residual adjoint factors have \(\pi'\)-order since \(\gcd(q^2+1,q^2-1)=2\).
Thus, \(y\) lies in the projection kernel \(\mathbf D^*\).
Take odd \(m>1\) dividing \(q^2+1\).
On \(m\)-torsion the coordinates are equivalent. Then, \(qJy=y\) gives \(y=(v,qv,w,qw)\bmod m\).
The projections \(e_i,e_i\pm e_j,\tfrac12(\pm e_1\pm e_2\pm e_3\pm e_4)\) have zeros on six lines, namely \(v=0\), \(w=0\), \(w=\pm v\) and \(w=\pm qv\).
Indeed, \(q^2=-1\) modulo \(m\), the elements \(2,q,1+q,1-q\) are units, and \((1-q)/(1+q)=-q\).
Thus, distinct lines intersect in \(0\), including composite \(m\).
Otherwise, the neutral projection is \(\varnothing\).
On \(v=0,\ w\ne0\), the neutral projections are \(\pm e_1,\pm e_2,\pm e_1\pm e_2\).

The six lines form one \(\Cen_{W(F_4)}(J)\)-orbit.
With \(J=i\) on \((z_1,z_2)\), take plane exchange, quarter-turns and
\(g:(z_1,z_2)\longmapsto\tfrac{1+i}{2}(z_1+z_2,z_1-z_2).\)
The columns of \(g\) are orthogonal half-sums \(\frac12(\pm1,\pm1,\pm1,\pm1)\).
Thus, \(g\) permutes both root sets \(\Phi_{\rm short},\Phi_{\rm long}\), and \(gJ=Jg\).
\(g\) takes \(w=0\) to \(w=v\), while quarter-turns act by \(\pm q\).
Thus, singular nonzero \(y\) has projected neutral system \(B_2\).
By Proposition~\ref{exc:e7-even-four}, the lattice \(D_4\) and its cosets give \(D_4A_1\).
Since \(|y|\) is odd, the gluing of index \(2^a\) gives no extra roots.
On \(D_4\), the mark is \(J_2\oplus I_2\) with negative two-cycle \(J_2\), giving \({}^2D_4\).
By \citeby[Corollary~2.9]{BonnafeQuasi}, \(\Cen(y)\) is connected since \((|y|,2)=1\).
If the neutral projection is \(\varnothing\), \(\Cen(y)=\mathbf L^*\), with common source \(\beta\) on \(\mathbf L^F\).
By Lemma~\ref{exc:e7-last-normalizers} and \citeby[Table~2]{MalleSemisimpleSubnormalisers}, \(M/L\cong G_8\). Thus, \(|M/L|=96\) by \citeby[Table~II]{ShephardTodd}.
For regular \(y\), the stabilizer is \(1\).
On an axis, \(\Cen(y)\) fixes \(Z(\Cen(y))^\circ\), so the stabilizer fixes \(V_1\) pointwise.
On the neutral plane \(V_2\), it lies in \(C_{W(B_2)}(J|_{V_2})\) and contains \(\langle J|_{V_2}\rangle\).
Thus, its order is \(4\).
The \(6(m-1)\) singular points give \((m-1)/4\) orbits, while the \((m-1)(m-5)\) regular points give \((m-1)(m-5)/96\).

Suppose \(y=1\). Since \(J^2=-I\), the primitive quotient has exponent dividing \(q^2+1\), so \(s\) projects to order at most \(2\).
The character lattice of \(\mathbf L^*/\mathbf L^*_{\rm der}\) is \(Q(D_4)\), since the coroot projection gives \(P(D_4)\) via gluing. The nontrivial \(J\)-fixed signs on \(Q(D_4)\) are \(x\mapsto(-1)^{x_i+x_j}\) for the \(2+2\) partitions. On \(Q(D_4)\), complementing \(\{i,j\}\) fixes its sign \(\theta_{ij}\).
The double transposition fixes \(\theta_{ij}\), and \(\det(J-I)=4\).
Choose a geometric lift \(a=(e_i+e_j)(-1)\), or \(a=1\).
We do not assume \(a\) rational.
Write \(s=a(t_1,t_2,t_3)\) modulo simultaneous negation. Next, we put \(u_i=t_i^2\), \([u]=\{u,u^{-1}\}\).

For \([u]\) with \(u^2\ne1\), put
\(b_{[u]}=\sum_{u_i=u}\alpha_i^\vee-\sum_{u_i=u^{-1}}\alpha_i^\vee.\)
Every neutral root \(\alpha\) has \(\langle\alpha,b_{[u]}\rangle=0\).
This is direct for primitive \(\alpha\) and individual leg roots \(\alpha_i\).
Given a gluing root on \(j,k\), squaring its value gives \(u_j^e u_k^{e'}=1\), so its two contributions to \(b_{[u]}\) cancel.
By \citeby[Corollary~2.9]{BonnafeQuasi}, \(|\pi_0\Cen(s)|\mid2\), so \(F\) fixes each component.
Choose \(g\in\Cen(s)^F\) in each component by \citeby[Theorem~21.7]{MalleTesterman}.
Since \(P^*\le\mathbf D^{*F}\le\Cen(s)^{\circ F}\), Sylow conjugacy gives a correction of \(g\) in \(\Cen(s)^{\circ F}\) to normalize \(P^*\).
By Lemma~\ref{exc:e7-last-normalizers}, \(g\) now normalizes \(\mathbf D^*\).
In \(\Cen_{\mathbf L^*}(s)^\circ\), the tori \(\mathbf T^*\) and \({}^g\mathbf T^*\) are maximal.
By \citeby[Chapter~6]{MalleTesterman}, choose \(h\in\Cen_{\mathbf L^*}(s)^\circ\) with \({}^{hg}\mathbf T^*=\mathbf T^*\).
Then, the signed permutation of \(hg\) fixes each \(b_{[u]}\) by the ratios \(u_i\).
Changing \(a\) changes only leg central values.
Thus, \(\Cen(s)\) lies in the centralizer of \(\langle b_{[u]}\rangle\).
This span is \(F\)-stable and nonzero if some \(u_i^2\ne1\).
Otherwise, \(|s|\mid4\).

With \(3\) distinct moving classes the Levi is \(D_4\), and with \(2\) it is \(D_4A_1\).
No gluing root annihilates all \(b_{[u]}\).
Since \(J\in W(D_4)\), the factor \(D_4\) is split.
Its sign \(a\) is trivial or represented by \((1,1,-1,-1)\).
Triality gives the packets for \(\theta_{ij}\).
If \(a=1\), we apply \citeby[Theorem~D]{RSST} for \(\succeq_c\).
For quadratic \(a\), by Lemma~\ref{spind:rank-four-involution}, we obtain \(10\) branches.
The involution has minus spaces \(V_+,V_-\) of dimension \(4\).
Triality carries the kernel \(Z_0\) and orbit \(W\cdot\theta\) together.
By Proposition~\ref{spind:four-rational-partition}, each \(W\cdot\theta\) is on \(\N_K(\mathbf D)\).
The remaining \(A_1\) has order prime to \(\ell\) and comparison \(\operatorname{id}\).
The translates fix \(u_i\) and the primitive root values \(\alpha(a)\).

Next, we let \(\mathbf K^*\) centralize the cocharacter span, set \(\mathbf L_0^*=\mathbf K^*\cap\mathbf L^*\), and put \(J_0=\N_K(\mathbf D)\).
On moving legs, \(L_0\) contains only the tori.
Signed induction \(R_{\mathbf L_0}^{\mathbf L}\) is irreducible on the source since \(\Cen_{\mathbf L^*}(s)\le\mathbf L_0^*\).
Correct each stabilizer element to the torus \(\mathbf T^*\).
Its Weyl element \(w\) fixes \(\langle b_{[u]}\rangle\). Hence, \(w\) corrects to \(J_0\).
Thus, the two quotient stabilizers \(A,A'\) coincide.
At a fixed moving position \(i\), a transporter cannot invert \(u_i\).
Choose \(B_i\) on each position orbit \(\mathcal O\) and propagate by \(A_{\mathcal O}\).
By Lemma~\ref{exc:e7-radical}, the radicals \(U,V\) admit mixed leg permutations \(w\).
Clifford induction to \(\N_G(P)\) from the common lift gives \(c\), scalars \(\omega\) and functions \(\mu_{a,\sigma}\) of \(R_{\mathbf K}^{\mathbf G}\).
\end{proof}

\begin{proposition}[Completion at orders three and six]
\label{exc:e7-cubics}
\leavevmode\hypertarget{work-E7T203}{}
Assume the comparison of {\rm Proposition~\ref{exc:e7-cubic-reduction}} for \(d\in\{3,6\}\) on its stated domains.
On balanced \(\mathrm{GU}_{2b}(q)\) with \(z_i^{-q}=z_i\), take the operators \(K_\chi,A_{u_J}\) of {\rm Proposition~\ref{spind:rational-unitary-mixed}} for \(\lambda\ne\mu\), with their source identities.
If \(\lambda=\mu\), take its normalized operators.
At \(d=3,6\), the remaining series have \(\succeq_c\) on \(\N_G(P)\).
\end{proposition}
\begin{proof}
In the remaining case, \(t=\omega_7^\vee(-1)\ne1\).
Suppose that \(\Cen(y)\) is a \(b\)-stable proper Levi.
Each factor orbit \(\mathcal O\) of fixed dimension \(0\) has its roots in \(U_6\), where \(t\) is central.
At most one \(\mathcal O\) has noncentral \(t\).
An orbit of length \(3\) consists of three \(A_1\)'s with quadratic projection of \(t\).
On a stable \(A\)-factor, \(\dim\operatorname{Fix}(b)=n_c-1\) for the cycle count \(n_c\).
Specifically, \(n_c=2\). Singleton cycles \((i),(j)\) give the fixed root \(e_i-e_j\).
For lengths \(3,1\), the generator \((1,1,1,-3)\) has norm squared \(12\), whereas \(\|2\omega_7^\vee\|^2=6\).
The ratio \(2\notin\Q^{\times2}\).
For lengths \(3,3\), the generator \((1,1,1,-1,-1,-1)=\pm2\omega_7^\vee\) gives the balanced \(A_5\) case.
A further factor \(A_1\) would give a fixed root.
On \(D_5,D_6\), a signed permutation \(b\) of order \(3\) has \(\dim\operatorname{Fix}(b)\ge2\).
On \(D_4,E_6\), parity gives fixed dimension \(0\).

\hypertarget{work-E7T204}{}
We may take \(x=t\) and \(y^h=1\).
Write \(y=jy_3\), where \(j=y_{6'}\) and \(h_3\le3\).
If \(j\ne1\), the lift \(\widetilde j\) and highest-root marks give \(\mathbf K^*=\Cen(j)\) containing \(\Cen(s)\).
If \(t\) is central there, \(\Cen(s)=\Cen(y)\).
At a cubic vertex, \(y^3\in\mathbf Z^{*F^*}\), where \(|\mathbf Z^{*F^*}|=q-\delta\) and \(|y^3|\mid h/3\).
If \(3\mid h\), we have \(\gcd(h/3,q-\delta)=1\), so \(j=1\).
At a full-rank odd vertex, \(j=1\) as well.
Thus, for central \(t\) and \(j\ne1\), we apply the unipotent twist in \(\Cen(y)\).

Suppose \(t\) is noncentral.
For the three cycled \(A_1\)'s, only \(A_2\) can occur as another factor.
Given \(A_5\), the remaining root system is \(\varnothing\).
The central isogeny indices divide \(2^a3^b\), so \(P=(P\cap H)P_Z\) for central \(P_Z\) and \(\N_K(P)=\N_K(P\cap H)\).
In \(A_5\), order the triples \(T_1,T_2\).
Given a lift \(\widetilde y_3\), all ratios lie in \(\mu_3\).
If \(y_3\ne1\), then \(3\mid h\) and \(u\equiv1\pmod3\).
As the ratios are fixed under \(u\)-th powers, rotation scales \(\widetilde y_3\) by \(\xi_0\in\mu_3\).
For \(\xi_0\ne1\), each triple has distinct entries \(z_i\).
Cross ratios lie in \(-\mu_3\) because of \(t\), so \(R_s=\varnothing\) and Proposition~\ref{exc:e7-cubic-reduction} applies.
If \(\xi_0=1\), each triple is constant, with ratio \(-\xi\) on \(s\) and \(\xi^3=1\).
This includes \(y_3=1\).
The kernel \(\mathbf G_m\) is connected, so \(s\) lifts to \(s_0\) in the rational torus \(T\) of linear or unitary type.
On \(T\), signed Frobenius fixes \(z_1,z_2\) separately.

If \(\xi\ne1\), the ratio \(-\xi\) has order \(6\), so the block permutation moves \([s_0]\).
The neutral roots have type \(A_2^2\).
Since \(\Cen(s)\le C(j)\) and the Weyl image is \(S_6\), the full centralizer is Levi \(\mathbf L_s^*\).
Apply the unipotent twist \(\kappa_s\) and Corollary~\ref{exc:canonical-field-inertia}.
On each \(A_2\), the cycle torus gives \(\Irr(C_3)\).
The adjoint extensions \(\widehat\chi\) are \(\Q_\ell\)-valued, also for unitary \((2,1)\) with \(\operatorname{ord}_\ell(-q)=3\) \citebyparen[Lemma~8.1 and proof of Proposition~8.5]{RSST}.
Given a rotation scalar \(\omega\), the local lift has an \(f\)-th root of \(\omega^{-1}\) in \(\mu_{3f_3}\), where \(f_3=3^{v_3(f)}\).
Indeed, \(\operatorname{ord}_\ell(r^f)\in\{3,6\}\) gives \(3f_3\mid\ell-1\).
The opposition \(\gamma\) has value \(1\) by Proposition~\ref{exc:six-third-connected}.
Choose identical \(\widehat\chi\) on isomorphic factors with tensor permutation \(P_w\).
By Lemma~\ref{exc:central-section-twist}, the twist \(\kappa_s\) has equal section values.

If \(\xi=1\), the twist by \(z_1^{-1}\) gives colours \(1,\eta\) with \(\eta^2=1\).
Both slots have \(b=d'=3\), with \(d'=\operatorname{ord}_\ell(\delta q)\), and residual dimension \(0\).
All pairs \(\lambda,\mu\vdash3\) occur since both cycles lie in \(\Cen(s)\) and \(\ell\ge7\).
Only \(\lambda=\mu\) gives a quadratic self-twist \(\eta\circ\det\).
Given \(\mathrm{GL}_3(q)\), the sources \(\chi_i\) are those of Proposition~\ref{spind:linear-opposite} for \(b=3\).
The radicals have orders \(q^9,1\). Since \(q\bmod\ell\) has odd order, \(\sqrt q\in\Q_\ell\) by \citeby[Lemma~2.3(d)]{RSST}.
The middle label \((2,1)\) is on the augmentation of \(\mathbb P^2(\F_q)\).
For the standard dot product, put \(D_{L,M}=1\) if \(L\perp M\), and \(0\) otherwise.
Given \(L\ne M\), there is one common perpendicular. If \(L=M\), there are \(q+1\).
Hence, \(D^2=qI+J\) with \(J\) the all-ones matrix.
On augmentation, \(D/\sqrt q\) gives graph action through \(g\mapsto(g^{-1})^{\mathsf t}\). The field identity is \(F_r(D/\sqrt q)=(D/\sqrt q)F_r\).
The modules \(1,\mathrm{St}\) also have rational actions, with \(\mathrm{St}\) on the building.
For unitary colours \(1,\eta\), Proposition~\ref{spind:rational-unitary-mixed} gives the field power \(F_r^{2f}\).
The determinant twist restores \(\theta_1,\theta_2\).
By Lemma~\ref{spind:uniform-parent-domain} and Proposition~\ref{spind:uniform-parent-descent}, the parents \(\widetilde\chi\) descend to two constituents if \(\lambda=\mu\) and one if \(\lambda\ne\mu\).

For a triple of \(A_1\)'s, the rational group is \(\operatorname{SL}_2(q^3)\).
Moreover, Tapp matches a nonquadratic index \(i\) with induction from \(\{i,-i\}\), and the quadratic weight \(\theta\) with its two extensions.
This includes \(|s_H|=6\) \citebyparen[Theorems~4.1--4.2]{Tapp}.
On an additional \(A_2\), the \(y_3\)-ratios lie in \(\mu_3\), so its entries \(z_i\) are constant or distinct.
For distinct \(z_i\), the series is rootless since \(t\) is noncentral on each \(A_1\).
Otherwise, take the unipotent comparison on \(A_2\).
For nonisomorphic \(H_1,H_2\), the product model \(\rho_1\otimes\rho_2\) has factor \(c_1c_2\) after pullback.
By Lemma~\ref{red:triples-above-normal}, pass to \(K\).

The derived projection has order dividing \(6\), so the connected central scalar determines \(j\).
An active root has exponent \(\pm1\) on the minuscule line \(\mathbf Z^*\), so the projection on \(\mathbf Z^*\) is injective.
Writing \(\overline s\) for the derived projection, we have \(|\overline s^h|=2\) precisely for \(x=t\).
The admitted translates fix \(j,x\), with centralizer in \(\mathbf K^*\).
Fusion fixing \(j\) is in \(\mathbf K^*\), so both inductions compare the union \(\mathcal U\).
Since \(C(j)\) depends on \(\langle s\rangle\), Corollary~\ref{exc:canonical-field-inertia} gives signed transfer on \(\Gamma_\chi\) and on ordinary inertia.

\hypertarget{work-E7T205}{}
If \(j=1\), either \(y=1\) or \(|y|=3\).
If \(y=1\), choose the involution series.
If \(|y|=3\), the affine numerators satisfy \(\sum_i m_i a_i=3\), with only two marks \(m_i=1\).
Thus, at most two \(a_i>0\), and the neutral rank is \(6\) or \(7\).
At rank \(6\), parity gives span \(U_6\), so \(t\) centralizes \(\Cen(y)\).
For \(A_2^3\), the branch edge \(2,4\) must remain, deleting \(3,5\).
Deleting \(4\) leaves an isolated leaf or two \(A_3\)'s. Deleting \(2\) and a path vertex \(i\) gives at most \(2\) components.
But \(m_3=m_5=3\) excludes \(a_3,a_5>0\).
Thus, \(\Cen(y)\) is a Levi.

At rank \(7\), the cubic system is \(A_5A_2\).
The fixed dimension \(1\) gives two 3-cycles on \(A_5\) and one on \(A_2\).
The triple signs give \(R_s=A_2^3\) and \(|s|=6\).
The coordinates \(a_3=a_5=1/6\) give the quasi-isolated \([s]\) \citebyparen[Proposition~11.20, Step~1]{FeitMS}.
By Lemma~\ref{exc:e7-six-odd-domain}, the index for \([s]\) excludes \([s']\) with exchanged blocks.
Proposition~\ref{exc:e7-six-complete} gives \(\succeq_c\) for the other form.
The sets \(x^2\ne1\), \(x^2=1\) exhaust the series with local group \(\N_G(P)\).
\end{proof}

\begin{lemma}[The opposite unitary three-dimensional blocks]
\label{exc:e7-unitary-three-pair}
Let \(q=r^f\) be odd with
\(\operatorname{ord}_\ell(q)=6.\)
Next, take separately rational colours \(1,\eta\) of multiplicity \(3\) in \(\mathrm{GU}_6(q)\), where \(\eta\) is quadratic on \(\mu_{q+1}\).
The operators of {\rm Proposition~\ref{spind:rational-unitary-mixed}} give \(\succeq_c\) on the marked normalizer for every \((\lambda,\mu)\).
If \(\lambda=\mu\), both special-group constituents occur.
\end{lemma}
\begin{proof}
Here \(\operatorname{ord}_\ell(-q)=3\).
Every \(\lambda\vdash3\) has empty \(3\)-core and one quotient letter.
Its unitary degree is \(1,q(q-1)\), or \(q^3\), prime to \(\ell\).
The two colour blocks supply both factors \(\Phi_6(q)_\ell\)
in \(|\mathrm{GU}_6(q)|\), so every pair \((\lambda,\mu)\) is eligible.
Thus Proposition~\ref{spind:rational-unitary-mixed} applies with precisely
these ordered core--quotient labels.

More explicitly, the marked normalizer has two torus blocks of order
\(q^3+1\). Lemma~\ref{uni:common-operators} supplies common factors
and the matrices at the actual \(2f\)-th power for the global and local
parents. Lemma~\ref{uni:relativecochain} preserves this power during
normalization. For the simultaneous lift, each block has the same
linear part \(A_1\); hence its linear determinant is \((\det A_1)^2\).
The quadratic determinant character therefore has value \(1\) there.
If \(\lambda=\mu\), this character is the only nontrivial self twist,
and the common self-twist algebra pairs both constituents on
\(\mathrm{SU}_6(q)\) and its marked normalizer by
Lemma~\ref{lem:fiber-transport}.
For \(\lambda\ne\mu\), both restrictions are irreducible.
The full factor comparison includes the mixed functions and centralizer
scalars by the descent in Proposition~\ref{uni:assembly}.
A common twist \(\theta\circ\det\) restores the original colours
\(z_1,z_2\); its values at matched inner corrections agree.
\end{proof}

\begin{theorem}[The third and sixth orders in type \(E_7\)]
\label{exc:e7-third-sixth}\label{exc:e7-third-no-cubic}
Let \(q\) be odd with
\(\operatorname{ord}_\ell(q)\in\{3,6\}.\)
Then, \(G=E_{7,\mathrm{sc}}(q)\) has the inductive comparison on \(M=\N_G(P)\).
\end{theorem}
\begin{proof}
First, take \(\delta=1\) for \(d=3\) and \(\delta=-1\) for \(d=6\).
With \(h=\Phi_3(\delta q)\), we put \(x=s^h\).
Given \(x^2\ne1\), the Levi for \(C(x)\) has derived group \(H=E_{6,\mathrm{sc}}^\delta(q)\), marked as in Theorem~\ref{exc:six-third-all}.
Next, put \(Z_0=(\Z(\mathbf K)^\circ)^F\).
By \citeby[corollary to Theorem~1]{LangFF} on \(\mathbf H\), \(K/H=(\mathbf K/\mathbf H)^F\), of order \(q-\delta\).
Since \(\ell\nmid q-\delta\), \(P\le H\). The Frattini argument \citebyparen[Theorem~1.12]{IsaacsFGT} gives \(K=H\N_K(P)\), also when \([K:HZ_0]=3\).
Apply the rank-six comparison on \(H,\N_H(P)\).
Let \(\mathcal N\) be the rational normalizer of \(\mathbf K\), acting on \(H\).
The stabilizer of \(P\) induces the marked image on \(H\) since \(P\le H\).
The kernel on \(H\) centralizes \(P\), so \citeby[Theorem~2.9, as in the proof of Theorem~3.3]{NSV} transports \(\succeq_c\) to \(\mathcal N\).
Lemma~\ref{red:triples-above-normal} gives the comparison on \(K,\N_K(P)\) with common multiplicity operator \(D\).
The action restricts to the \(\ell'\)-degree characters.
Each \(z\in Z_0\) centralizes \(H\) and has equal scalars on \(\chi,\psi\).

Restriction to \(Z_0\) is dual to \(\mathbf T^*/\mathbf T_H^*\), with derived torus \(\mathbf T_H^*\).
The kernel \(\mathbf T_H^*\) is connected, so \citeby[corollary to Theorem~1]{LangFF} gives exactness on \(F\)-points.
Take \(L=(2,3,4,6,5,4,3)\) in fundamental coweight coordinates and \(e_7=\omega_7^\vee\).
The primitive row \(L\) is zero on \(\alpha_1^\vee,\ldots,\alpha_6^\vee\) and has \(L(e_7)=3\).
We have \(1+b+b^2=e_7L\), since it is zero on \(U_6\) and is \(3I\) on \(\Q e_7\).
On the rational torus, \(b\) acts as \(u^{-1}\) for \(u=\delta q\), with \(u^3\) acting trivially.
Thus, \(s^h=s\,b(s)\,b^2(s)=\omega_7^\vee(L(s))\).
The character \(L\) has kernel \(\mathbf T_H^*\).

The scalar on \(Z_0\) determines \(x\).
Next, take the full fibre in \(K,\N_K(P)\).
If \([K:HZ_0]=3\), a fixed \(\chi_0\in\Irr(HZ_0)\) has \(3\) extensions.
An orbit of length \(3\) gives \(\operatorname{Ind}_{HZ_0}^K\chi_0\).
The quotient \(K/HZ_0\) matches both cases with \(\N_K(P)\).
The rational Weyl group acts on \(\Q e_7=\operatorname{Fix}(b)\), with pointwise stabilizer \(W(E_6)\).
Thus, the exterior action on \(\Q e_7\) is generated by \(-I\).
Since \(x\ne x^{-1}\), ordinary inertia fixes \(x\) on this line.
Over \(\{x,x^{-1}\}\), signed induction to \(G\) and Clifford induction to \(M\) give one pair \((\chi,\psi)\) per conjugacy orbit.
We have \(C(s)\le C(x)\), and the joint stabilizer fixes \(C(x)=C(s^h)\).
On full inertia, Corollary~\ref{exc:canonical-field-inertia} transfers \(\succeq_c\) for the class of \(s\) in \(\mathbf T^*/\mathbf T_H^*\).

Given a proper Levi \(\mathbf K^*=C(s)\), put \(\mathbf J=\mathbf K/\Z(\mathbf K)\).
Next, we write \(\overline{\mathbf T}\) for the image of the marked \(\mathbf T\) in \(\mathbf J\).
The roots of \(\mathbf K\) span a direct summand of the \(E_7\) root lattice, of index \(2\) in the weight lattice.
Thus, \(\Z(\mathbf K)/\Z(\mathbf K)^\circ\) has exponent dividing \(2\).
By Lang's theorem for \(\Z(\mathbf K)^\circ\), the image of \(K\) has \(\ell'\)-index in \(\mathbf J^F\).
Therefore, the image \(\overline P\) is Sylow in \(\mathbf J^F\).
Both torus normalizers have quotient \(W(\mathbf K)^F\) on rational points by \citeby[corollary to Theorem~1]{LangFF} on \(\mathbf T,\overline{\mathbf T}\).

In each \(F\)-orbit of length \(m\), one factor has field size \(q^m\) and torus action \((\delta b)^m\).
Its rational \(\ell\)-torsion lies in the \(\Phi_{d_m}\)-subtorus \(\mathbf S_m\), with \(d_m=\operatorname{ord}_\ell(q^m)\).
If \(m=1\), the eigenvalues are \(\delta\mu_3\), separated modulo \(\ell\) by \(X^3-\delta\).
If \(m=3\), the mark is \(\delta I\) and \(q^3\equiv\delta\pmod\ell\).
Each root component is \(\delta I\)-stable, so \(m\in\{1,3\}\).
For multiplicity \(a\) of \(\Phi_{d_m}\), the torus valuation is \(a\,v_\ell(\Phi_{d_m}(q^m))\).
The other eigenvalues contribute \(0\).
A larger multiplicity would exceed \(|\overline P_m|\), the projected Sylow order.
Thus, \(\mathbf S_m\) is a Sylow \(d_m\)-torus.
By Lemma~\ref{exc:e7-last-normalizers}, a projected root \(\alpha\) is nontrivial on the image of \(P[\ell]\).
Write \(\overline{\mathbf T}_m\) for the projected maximal torus.
Then \(C(\mathbf S_m)=\overline{\mathbf T}_m\).
Given any adjoint factor \(J_m\), we apply \citeby[\S8 and Theorem~D]{RSST} with torus source \(1\).
This matches unipotents \(\chi_i\) with Weyl labels \(\psi_i\) and their extensions \(\widehat\chi_i,\widehat\psi_i\).
Next, on a factor orbit \(\mathcal O\), take identical extension pairs \((\widehat\chi_i,\widehat\psi_i)\).
Next, choose tensor permutation \(P_w\) as in Proposition~\ref{exc:e8-proper-levi-factors}.
Regularity of \(\mathbf S_m\) allows fixed directions in \(\overline{\mathbf T}\).
Let \(\pi_i\) be the factor map from \(K\) for \(\chi_i\).
By central isotypy, \(\chi_i\circ\pi_i\) is irreducible on \(K\).
The local label is \(\psi_i\circ\varpi_i\), with Weyl
factor map \(\varpi_i\) from \(W(\mathbf K)^F\).
Apply \(\kappa_s\) by Lemma~\ref{exc:central-section-twist} and transfer on \(C(s)\) by Corollary~\ref{exc:canonical-field-inertia}.
Given \(x^2=1\) with \(s\) of odd order, we have \(s^h=1\).
At a cubic vertex in \(\mathbf K^*\), the \(E_6\)-span is \(U_6\) by Proposition~\ref{exc:e7-cubic-reduction}.
Then, \(s^3\) lies on \(\mathbf Z^{*F^*}\) of order \(q-\delta\).
Since \(\gcd(q-\delta,h)\mid3\) and \(v_3(h)\le1\), we have \(s^3=1\).
We compute \(R(y),R(ty)\) for marked \(y\) of order \(3\) and \(t=\omega_7^\vee(-1)\).

These points require \(u\equiv1\pmod3\).
Next, we choose the Coxeter product \(s_1\cdots s_6\) and its fourth power \(b\).
Next, we write \(\alpha_i(y)=\zeta_3^{k_i}\).
Row reduction of \((b-I)k=0\) over \(\F_3\) gives
\(k=(a,c,-a-c,-a-c,-a,a+c,e),\qquad a,c,e\in\F_3.\)
If \((a,c)=(0,0)\), the two nonzero choices of \(k\)
give \(R(y)=R(ty)=E_6\).
Otherwise, the \(24\) choices give \((R(y),R(ty))=(A_5A_2,A_2^3)\).
For the Cartan matrix \(A\), take edges \(13,34,24,45,56,67\).
Reflection \(s_i\) acts on \(k\) by \(k\mapsto k-k_iA_{\bullet i}\).
Thus, the orbits of \(e_i\) under \(v\mapsto v-(Av)_ie_i\) give the roots \(v\).
Next, keep \(v\ge0\) with \(v\cdot k\equiv0\pmod3\), adding \(v_7\equiv0\pmod2\) for \(ty\).
The positive-root counts for \(y,ty\) are \(36,36\) if \((a,c)=(0,0)\) and \(18,9\) otherwise.
Next, discard \(v=v_1+v_2\) with both \(v_i\) chosen.
The simple components have ranks \(6,6\) and \((5,2),(2,2,2)\) in the two cases.

For odd \(s\) with Levi \(C(s)\), apply the twist \(\kappa_s\).
The nonidentity isolated type is \(A_5A_2\).
\(r\ge5\), and Proposition~\ref{exc:e7-cubic-connected-all} with Lemma~\ref{exc:e7-cubic-third} gives \(\succeq_c\) on \(M\).
If \(s=1\), apply \citeby[Theorem~D]{RSST}.
For even \(|s|\), its two-part is \(t\).
The series for \(s=t\) is covered by Corollary~\ref{exc:e7-all-involution-series}.
Otherwise, \(s=tjy_3\), with \(j=s_{6'}\) and \(y_3^3=1\).
If \(j=1\), Proposition~\ref{exc:e7-cubics} gives either a Levi \(C(s)\) or isolated \([s]\) of order \(6\).
In the Levi case apply \(\kappa_s\).
By Proposition~\ref{exc:e7-six-complete}, we obtain \(\succeq_c\) on isolated \([s]\), with connected index excluding \([s']\).
If \(j\ne1\), \(C(j)\) is a proper Levi.
If \(t\in\Z(C(j))\), the argument for \(s\) gives \(C(s)=C(y)\), a Levi.

For noncentral \(t\), we apply \citeby[Theorems~4.1--4.2]{Tapp} to the cycle of \(A_1\)'s at \(\ell\mid q^3-\delta\), including \(|s_H|=6\).
On an additional \(A_2\), distinct colours give \(R(s)=\varnothing\).
Next, for constant colours on \(A_2\), take its unipotent comparison.
In balanced \(A_5\), nonconstant triples give \(R(s)=\varnothing\).
By Proposition~\ref{exc:e7-cubics}, the ratio \(|z_1/z_2|=6\) gives a Levi \(C(s)\).
If \(z_1/z_2=-1\), the diagram action of \(b\) is trivial and \(-I\) induces opposition.
The rational forms are \(\mathrm{GL}_6(q)\) for \(\delta=1\) and \(\mathrm{GU}_6(q)\) for \(\delta=-1\).

Apply Proposition~\ref{spind:linear-opposite} for \(\delta=1\) and Lemma~\ref{exc:e7-unitary-three-pair} for \(\delta=-1\), with \(b=3,c=0\).
Next, choose the twist \(\theta\circ\det\) and the transfer through \(C(j)\) of Proposition~\ref{exc:e7-cubics}.
If \(R(s)=\varnothing\), apply Proposition~\ref{exc:e7-cubic-reduction} on \(M\) with the \(A_1\) or torus models \(T\).
The local weight orbit on \(T\) recovers \(s\) by Sylow conjugacy in \(C(s)^F\).
Lemma~\ref{gen:packet-union} combines the comparisons on \(M\).
\end{proof}

\subsectionanchor{exc:e7-four-centre}

\begin{lemma}[The three projective rank-one factors]
\label{exc:e7-four-projective}\leavevmode\hypertarget{work-E7T107}{}
Assume \(q=r^f\) is odd and  \(\operatorname{ord}_\ell(q)=4\).
In {\rm Proposition~\ref{exc:e7-four-orthogonal}}, take the rational lift \(s\) of order \(4\).
Then, \(\mathcal E(G,s)\) is trivial on \(\Z(G)\) for \(G=E_{7,\mathrm{sc}}(q)\).
Put \(D=E_{7,\mathrm{ad}}(q)\) and \(S=G/\Z(G)\le D\).
Given \(P\in\Syl_\ell(S)\), we write \(M_S=\N_S(P)\) and \(M_D=\N_D(P)\).
Therefore, the series on \(G\) is inflated from \(S\).
Let \(\mathbf T_0\) be the primitive torus on the \(D_4\)-space and put \(T_0=\mathbf T_0^F\).
Then
\(M_D/T_0=\mathrm{PGL}_2(q)^3\rtimes W_c,\; M_S/T_0=K_0\rtimes W_c .\)
Let \(W_c=C_{W(F_4)}(c)\) with \(c=\pm c_1c_2\) for negative two-cycles \(c_i\) of disjoint support.
\(W_c\to S_3\) is onto with kernel \(B=G(4,2,2)\) and third-factor stabilizer \(A=C_4\wr S_2\).
On \(\mathrm{PGL}_2(q)\), we write \(e\) for the determinant square class.
Then \(K_0=\ker(e\otimes e\otimes e)\).
The field lift \(U\) acts entrywise on the factors, fixes \(W_c\) pointwise, and satisfies \(U^f=c^{-1}\) modulo \(T_0\).
\end{lemma}
\begin{proof}
Take \(D_4\) on nodes \(2,3,4,5\), with perpendicular roots \(\alpha_0,\alpha_7,t\) as in Proposition~\ref{exc:e7-four-orthogonal}.
Since \(c^2=-I\) there, the \(\Phi_4\)-eigenspaces span the \(D_4\)-space.
Pin the root groups on \(\alpha_0,\alpha_7,t\).
The \(E_7\) degrees \(8,12\) give both \(\Phi_4(q)\)-factors.
No degree is divisible by \(4\ell\), so \(T_0\) contains a Sylow subgroup.
By Proposition~\ref{exc:e7-quartic-geometry}, \(M_S=\N_S(\mathbf T_0)\).
Since \(\mathbf T_0\cap\Z(G)=1\), the normalizers modulo \(\Z(G)\) are isomorphic via the isogeny.
Since \(S\lhd D\), Sylow conjugacy gives \(D=S M_D\) and \(M_D=\N_D(\mathbf T_0)\).

Orient the perpendicular roots \(\beta_i\) with sum \(2\omega_7\).
For any other orientation, \(s_{\beta_i}\) transports the construction whenever \(\beta_i\) changes sign.
The based \(W(F_4)\)-action lies in \(W(E_6)\) perpendicular to \(\omega_7\).
A derived \(E_6\)-lift permutes the pinned maps \(x_{\beta_i}\) with scalars \(a_i\).
Since their total weight is \(2\omega_7\), the torus has \(\prod_i a_i=1\).
The \(D_4\) simple lifts centralize \(x_{\beta_i}\), so the product factors through \(S_3\).
In \(D_5\), we have that the transposition lift \(w\) is the product for \(e_4+e_5,e_4-e_5\).
Also, \(w\) fixes the third map \(x_{\beta_i}\), and \(w^2=(2e_4)(-1)\) acts trivially on both exchanged \(x_{\beta_j}\).
Thus, \(\prod_i a_i=1\) on the transpositions generating \(S_3\).

The scaling map on the \(E_6\)-torus has kernel dimension \(4\) and image \(\{(a_i):\prod_i a_i=1\}\).
Indeed, the Levi roots \(\beta_i\) span a primitive root sublattice \(\Lambda\).
The weight-lattice saturation is \(\Lambda+\Z\omega_7\), of index \(2\) over \(\Lambda\).
Thus, the residual centre is \(\mathbf T_0\times\Z(G)\), and \(\omega_7\) is nontrivial on \(\Z(G)\).
Thus, the \(E_6\)-torus kernel is \(\mathbf T_0\).
Correct the scalars \(a_i\) to obtain pure permutations modulo \(\mathbf T_0\).

By \citeby[Proposition~23.2]{MalleTesterman} for \(\mathbf T_0\), we choose a prime-field lift \(v\) of \(c\).
If \(q\equiv3\pmod4\), the mark includes \(w_0\), the simultaneous longest lift.
Since diagonal \(\mathrm{SL}_2\) centralizes \(W_c\), Lang conjugation there gives Frobenius \(\operatorname{Int}(v)F_q\) on the series, also for \(q\equiv1\pmod4\).
In \(W(B_4)\), we have that rotating and exchanging \(c_1,c_2\) gives \(C_{W(B_4)}(c)=C_4\wr S_2=A\).
Its even-sign subgroup \(A\cap W(D_4)=B\) has order \(16\).
The \(W(B_4)\)-class stays one \(W(D_4)\)-class because \(A\not\le W(D_4)\).
The equation \(c^2=-I\) determines that class within \(W(D_4)\).
The class of \(c\) is \(S_3\)-stable, so \(W_c\to S_3\) is onto.
In \(W(B_4)\), the transposition \(\tau\) induces the graph action on \(D_4\).
Hence, we obtain the stabilizer \(A\) and \(|W_c|=96\).
On \(\mathbf T_0\), \citeby[corollary to Theorem~1]{LangFF} gives rational pure representatives modulo \(T_0\).

Write \(z_1,z_2,z_3\) for the central involutions of \(\mathrm{SL}_2^3\).
Indeed, we have \((\omega_7)|_{\mathbf T_0}=1\) and takes value \(-1\) on each \(z_i\).
Thus, the kernel modulo \(\mathbf T_0\) consists of the even products \(z_1^{a_1}z_2^{a_2}z_3^{a_3}\).
Quotient by the remaining involution gives \(\mathrm{PGL}_2^3\).
Then \((g_1,g_2,g_3)\) lifts rationally if and only if \(\prod_i e(g_i)=1\).
The pure representatives from \(G\) yield \(M_S/T_0\) and \(M_D/T_0\).
The marked lift \(U\) acts as \(F_r\).
Thus, \(U^f\) cancels the marking by \(v\).
Pure rational representatives of \(c^{-1}\) differ by \(T_0\), giving \(U^f\equiv c^{-1}\pmod{T_0}\).
\end{proof}

\begin{lemma}[The constituents on the derived normalizer]
\label{exc:e7-four-centre-labels}\leavevmode\hypertarget{work-E7T108}{}
On \(M_S\), there are \(14\) singletons and \(12\) diagonal pairs.
The lift \(U\) fixes every label.
If \(\sigma\in\mathcal H_\ell\) acts on \(\mu_r\) by \(\ell^j\), each pair has sign \((\ell/r)^{fj}\), with Legendre symbol \((\,\cdot\,/r)\).
\end{lemma}
\begin{proof}
Take \(x,y\in\{1,\mathrm{St}\}\) on \(\mathrm{PGL}_2(q)\).
The lift \(s=(\omega_1^\vee+\omega_6^\vee)(i)\) has coordinates \((-1,1,t^\vee(-i))\) on the three dual factors since \(\omega_1^\vee+\omega_6^\vee=-2\alpha_0^\vee-t^\vee\).
Thus, \(T_0\) acts trivially with ordered label \((ex,y,\pi)\).
The dual element \(s_\pi\) of order \(4\) is split if \(q\equiv1\pmod4\), nonsplit if \(q\equiv3\pmod4\).
The Weyl group conjugates \(s_\pi\) to \(s_\pi^{-1}\), so \(\pi\) is rational with \(\pi^U=\pi\).
The twist \(e\) also inverts \(s_\pi\), so \(e\pi=\pi\).

Consequently, \(\pi|_{\mathrm{PSL}_2(q)}=\xi_++\xi_-\).
With \(\operatorname{Tr}_{\F_q/\F_r}\), the Gelfand--Graev character \(\Gamma\) contains exactly one \(\xi_\pm\).
Thus, \(U\) fixes both \(\xi_\pm\).
The determinant separates \(ex\) from \(y\), while only \(\pi\) splits.
The inertia quotient \(B\) acts trivially on the tensor model \(\rho\).
Thus, extend \(\rho\) by \(1_B\), tensor by \(\eta\in\Irr(B)\), and induce to \(M_D/T_0\).
Clifford theory gives distinct irreducibles \(\chi_{\eta,x,y}\).
Their degrees are prime to \(\ell\), since the index is \(6\), \(\eta(1)\) is a power of \(2\), and \(r,q-1,q+1\) are prime to \(\ell\).

After reordering, the twist by \(D/S\) induces \((\eta,x,y)\mapsto(\eta^w,y,x)\) for \(w\in A\setminus B\).
The action of \(w\) is the component action in \citeby[proof of Proposition~11.22, Step~1]{FeitMS} for \(D_4\).
Indeed, the eligible unipotents form the \(d=4\) series with relative group \(B\).
The two negative cycles \(c_1,c_2\) exhaust the primitive space of \(D_4\).
The torus source is \(1_{T_0}\) and \(|B|=16\) is prime to \(\ell\), including \(\ell=5\).
Thus, the equivariant parametrization gives precisely \(\Irr(B)\) \citebyparen[\S4.3]{RSST}.
If \(A=C_4^2\rtimes S_2\), equal colours give \(8\) extensions and unequal colours give \(6\) inductions.
The twist by \(A/B\) adds \(2\) to both colours modulo \(4\), fixing \(\{0,2\}\) and \(\{1,3\}\).
Thus, \(\Irr(B)\) has \(6\) fixed and \(4\) moved members under \(w\).
Among the \(40\) parents, \(12\) split on restriction to \(M_S/T_0\), and \(28\) form \(14\) orbits.

If \((\eta,x,y)\) is fixed, we put \(K_1=\{g\in K_0:e(g_3)=1\}\).
The ordered tuple \((x,x,\xi_+)\) has inertia \(K_1\rtimes A\).
Given \(g\in K_1\), we choose \(\rho_+(g)=e(g_1)\rho_x(g_1)\otimes\rho_x(g_2)\otimes\rho_{\xi_+}(g_3)\), with \(\rho_x,\rho_{\xi_+}\) affording \(x,\xi_+\).
Since \(e(g_1)=e(g_2)\) on \(K_1\), the tensor flip extends \(\rho_+\) to \(K_1\rtimes A\).
Tensor by either extension \(\widehat\eta\) of \(\eta\) to \(A\) and induce to \(M_S/T_0\).
Therefore, Clifford induction gives distinct characters \(\psi_+,\psi_-\).
The multiplicity space of \(\rho_+\) in the restricted parent is \(\operatorname{Ind}_B^A\eta\).
Thus, \(\chi_{\eta,x,x}\) restricts to \(\psi_++\psi_-\).

Take \(j_0=(l,1,l)\) with \(e(l)=-1\).
If \(\xi_+\) is replaced by \(\xi_-=\xi_+^{j_0}\), the swap lift changes by \((l,l^{-1},1)^{\pm1}\).
Conjugation absorbs both \(\rho_x(l^{\pm1})\) factors, leaving \(e(l)=-1\).
The correction on \(B\) is \(1\).
Thus, changing \(\xi_+\) to \(\xi_-\) twists \(\widehat\eta\) by the sign of \(A/B\).
By the two-colour description, \(\widehat\eta\) has values in \(\Q(i)\).
The \(B\)-characters have values there too since \(B\) has exponent \(4\).
Since \(\ell\equiv1\pmod4\), the action on \(\xi_\pm\) determines the pair action of \(\sigma\).
Their individual fields are \(\Q\) if \(f\) is even and \(\Q(\sqrt{r^*})\) if \(f\) is odd, with \(r^*=(-1)^{(r-1)/2}r\).
Thus, the pair sign is \((\ell/r)^{fj}\).
The lift \(U\) acts on the pinned models \(\rho_\pm\) and the Weyl lifts \citebyparen[Theorem~B]{SpinSFT}.
\end{proof}

\begin{proposition}[The thirty-eight characters at order four]
\label{exc:e7-four-centre-compare}\leavevmode\hypertarget{work-E7T109}{}
Let \(\operatorname{ord}_\ell(q)=4\) and take the rational \(D_4A_1^2\)-series \(\mathcal E(G,s)\) with trivial character on \(\Z(G)\).
Then \(\succeq_c\) holds on \(\N_G(P)\) for every \(f\), with diagonal and field extensions.
\end{proposition}
\begin{proof}
Match \(\chi,\psi\) by Lemma~\ref{exc:e7-four-centre-labels}.
If \(a=\alpha_0+\alpha_7\), choose the rational parabolic \(\mathbf P_a\) of Proposition~\ref{exc:e7-four-orthogonal}.
If opposition is negative, \(s_{\alpha_0}s_{\alpha_7}\in C(s)^\circ\) corrects the mark to fix \(a\).
The split mark fixes \(a\) already.
The connected intersection includes \(D_4\) and both split flag tori \(\mathbf T_1,\mathbf T_2\).
Thus, source exchange induces permutation on \(\mathcal E(G,s)\).
The Levi reflection \(s_t\) acts by \(s^{-1}\mapsto s\) and fixes the \(D_4\)-label.
On \(H=\operatorname{Spin}_{10}(q)\times\mathrm{SL}_2(q)\), the spin labels \(\theta\) are rational.
Indeed, the lift \(s_{\rm sp}\) has eigenspace dimensions \(8,2\), so the spinor twist moves \([s_{\rm sp}]\).
For \(\xi_\pm\), apply Lemma~\ref{exc:e7-four-centre-labels} for their fields.

Suppose \(f\) is odd and \(\sigma\) exchanges \(\xi_+,\xi_-\).
The central torus \(a(\mathbf G_m)\) meets the derived group in \(\mu_4\).
For \(a\) conjugate to \(\omega_6^\vee\), the primitive quotient character has degree \(4\) on \(a(\mathbf G_m)\).
Since \(|\Z(\mathrm{SL}_2)|=2\), projection gives \(\mu_4\cong\Z(\operatorname{Spin}_{10})\).
Apply Lang to \(a(\mathbf G_m)\) and \(\mathbf H\).
Thus, \(L\) induces full inner-diagonal action on \(\operatorname{Spin}_{10}(q)\).
The quotient \(L/H\) is cyclic, and the spin orbit \(L\cdot\theta\) has \(2\)-power size.
If \(|L\cdot\theta|>1\), its stabilizer in \(L/H\) consists of even powers, fixing each \(\xi_\pm\).
If \(|L\cdot\theta|=1\), the regular parent has at most \(2\) constituents on \(H\) by the full spin action of \(L\).
By multiplicity freeness, \(\chi_\pm|_H\) are disjoint and nonempty.
The bound \(2\) makes each \(\chi_\pm|_H\) irreducible.
Thus, exchanging \(\xi_\pm\) exchanges \(\chi_\pm\), as locally.

If \(2\nmid f\), we let \(\iota\) fix \(\mu_{2^\infty}\) and invert every odd-order root \(\zeta\).
Since \(\psi\) is \(\Q(i)\)-valued and \(f\) is odd, \citeby[Lemma~3.2]{FeitMS} gives its unique extension \(\widehat\psi\) over \(\Q(i)\).
Thus, \(\iota\) and \(\mathcal H_\ell\) fix \(\widehat\psi\).
Given a rational global singleton \(\chi\), choose its unique real extension \(\widehat\chi\) by \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}.
On each split pair \(\{\chi_+,\chi_-\}\), we set \(\kappa=\iota\) or \(d\iota\) according as \(\chi_+^\iota=\chi_+\) or \(\chi_-\).
For nonsquare \(u\in\F_r^\times\), put \(d=\prod_i\beta_i^\vee(\sqrt u)\) in the adjoint group.
Then \(d\) satisfies \(d\,v=v\,d\), and \(F_r(d)d^{-1}\) is central.
With \(f\) odd, \(d\) is outer and \(d^2\) is inner.
On odd field twists, \(\kappa\) acts by inversion.
By \citeby[proof of Lemma~3.1]{FeitMS}, \(\kappa\) fixes a unique extension \(\widehat\chi_\pm\) of each constituent.
On characters, \(\kappa d=d\kappa\) and \(\kappa\sigma=\sigma\kappa\) for \(\sigma\in\mathcal H_\ell\).
Hence, the elements \((d^i,\sigma)\) in the mixed stabilizer fix the choices.

If \(f\) is even, the torus for \(\pi\) is split.
On \(\mathrm{PGL}_2(q)\), take the field permutation \(P_r\) if \(r\equiv1\pmod4\).
If \(r\equiv3\pmod4\), choose \(JP_r/\sqrt q\) with longest intertwiner \(J\).
The normalization of \citeby[Proposition~4.16]{FeitMS} is over \(\Q(i)\).
For coefficient conjugation \(\gamma\), the invertible antilinear map \(J\gamma\) satisfies \(J\gamma\,U=U\,J\gamma\).
Indeed, \(J\) has rational coefficients and \(P_r\) permutes its summands, fixing the representative \(w_0\).
Also, \(\sqrt q\in\Q\).
Thus, \(\widehat\pi\) is real and \(\Q(i)\)-valued. Hence, \(\widehat\pi\) is rational.

On \(ex,y\), take the projective-line action on \(1,\mathrm{St}\) and field value \(1\) on \(e\).
On the Weyl multiplicity space take \(\alpha^f=\eta(c^{-1})/\eta(1)\) with \(\alpha^{4f_2}=1\), where \(f_2=2^{v_2(f)}\).
Since \(c\) is central in \(W_c\), this satisfies the relation for \(U\) in Lemma~\ref{exc:e7-four-projective}.
Such \(\alpha\) exists because \(f/f_2\) is odd.
The order of \(r\bmod\ell\) has two-part \(4f_2\), so \(\mathcal H_\ell\) fixes \(\alpha\).
Induction yields an extension \(\widehat\psi\) fixed by \(\mathcal H_\ell\) on \(M_D\).
The constituents on \(M_S\) are \(U\)-stable of multiplicity \(1\).
Since each constituent \(\psi_i\) is \(\mathcal H_\ell\)-fixed for even \(f\), so is \(\widehat\psi_i\).

On \(L\), take split coordinates for \(\mathbf P_a\) by Lang conjugation.
Then \(F_r\) acts separately on \(\operatorname{Spin}_{10}(q)\) and \(\mathrm{SL}_2(q)\).
Since \(s_t\) corrects inversion of \(s\) and fixes the split \(D_4\)-label \(\tau\), \(F_r\) stabilizes the Levi series at \(\tau\), including degenerate labels.
On \(\mathrm{SL}_2(q)\), \(\xi_\pm(-I)=\xi_\pm(1)\).
In the Gelfand--Graev model \(\Gamma\), a coefficient exponent \(u\) on \(\mu_r\) is compensated by the coroot at \(\sqrt u\), since \(f\) is even.
The commutator with \(F_r\) is in \(\{I,-I\}\), acting trivially.
Let \(h\) be the coroot at \(\sqrt b\) for a nonsquare \(b\in\F_q^\times\).
Then \(\Gamma^h\) detects the other trace orbit.
Take \(hF_r(h)^{-1}F_r\) on \(\Gamma^h\).
Its \(f\)-th power is \(-I\), acting as \(+1\).
Thus, multiplicity \(1\) gives \(\mathcal H_\ell\)-fixed extensions \(\widehat\xi_\pm\).

For the spin factor, choose a full-isometry parent \(\Theta\)
of the involution series with split sign spaces of dimensions \(8,2\).
The two-dimensional symbol is nondegenerate, so transposing both
symbols moves \(\Theta\) by Lemma~\ref{spind:involution-residual-rational}.
Hence \(\Theta|_{\mathrm{SO}_{10}(q)}\) is irreducible.
Its spinor-norm twist has parameter \(-s_{\rm sp}\), with the
sign-space dimensions reversed, so restriction to \(\Omega_{10}(q)\)
is also irreducible.
Lemma~\ref{spind:common-field-character}, with \(d=4\), gives
an \(\mathcal H_\ell\)-fixed extension of \(\Theta\) retaining the
actual semilinear field power. Restriction and pullback give
\(\widehat\theta\) on \(\operatorname{Spin}_{10}(q)\), including
when the \(D_4\)-label \(\tau\) is degenerate.
Tensor with \(\widehat\xi_\pm\), restrict to \(H\) on the
multiplicity-one summands, and induce from \(\mathbf P_a^F\).
Each ambient target has multiplicity \(1\), so
Corollary~\ref{red:twisted-extraction} gives its
\(\mathcal H_\ell\)-fixed field extension.
Keep the regular label on \(D\) at each singleton \(\chi\).
Thus, \(\mathcal H_\ell\) fixes \(\widehat\chi\) at singletons and \(\widehat\chi_\pm\) at pairs.
Restrict the singleton extensions \(\widehat\chi,\widehat\psi\) to \(S,M_S\).
Take \(D/S\) to transport paired extensions.
Hence, on \(G\) both inflated models have scalar \(+1\) at the central involution, giving \(\succeq_c\).
\end{proof}

\subsectionanchor{exc:e7-four-faithful}
For odd \(q=r^f\) and \(\operatorname{ord}_\ell(q)=4\), we put \(G=E_{7,\mathrm{sc}}(q)\).
Take the second rational \(D_4A_1^2\)-form of \citeby[Proposition~11.22]{FeitMS}, with component swapping \(A_1^{(1)},A_1^{(2)}\).
Hence, the derived factor types are \({}^2D_4(q),A_1(q^2)\).
The series is faithful on \(\Z(G)=\langle z\rangle\) with \(|z|=2\).
Let \(\mathbf T\) be the primitive torus of dimension \(4\), and put \(P=(\mathbf T^F)_\ell\), \(L=C_{\mathbf G}(\mathbf T)^F\) and \(M=\N_G(P)\).

\begin{lemma}[The primitive weight and its Levi characters]
\label{exc:e7-four-faithful-weight}\leavevmode\hypertarget{work-E7T110}{}
Then the weight \(\kappa\) on \(T=\mathbf T^F\) has order \(2\).
\([M:I_M(\kappa)]=3\).
For \(x,y\in\{1,\mathrm{St}\}\) the four sources \(\psi_{xy}\) are irreducible on \(L\), rational and field-fixed.
The turns \(\rho,\upsilon\) have order \(4\) and give
\(B_{xy}=I_M(\psi_{xy})/L\).
If \(x=y\), we find \(B_{xy}=\langle\rho\rangle\times\langle\upsilon\rangle\).
Otherwise, \(B_{xy}=\{\rho^i\upsilon^j:i+j\equiv0\bmod2\}\).
Also, the two labels with \(x\ne y\) form one \(M\)-orbit.
\end{lemma}
\begin{proof}
On signed \(D_4\)-coordinates \(f_1,\ldots,f_4\), the graph action is odd.
With \(\alpha=\alpha_0,\gamma=\alpha_7\), choose \(t\) from Proposition~\ref{exc:e7-four-orthogonal}.
Then, choose \(c\) with negative two-cycles on \((f_1,f_2),(\alpha,\gamma)\), fixing \(f_3,f_4\).
Indeed, \(W(D_4)\) adjusts the odd action on \(f_1,\ldots,f_4\).
The outer signs come from \(s_\alpha,s_\gamma\).
If \(q\equiv3\pmod4\), opposition \(-I\) changes both plane orientations.
Lang in \(C(s)^\circ\) transports the rational form.

The frame \(\mathcal F=\{\alpha,\gamma,\delta,\delta'\}\) has \(\delta=f_1-f_2\) and \(\delta'=f_1+f_2\).
The planes give both \(\Phi_4(q)\)-factors in \(|G|\), so \(P\) is Sylow also at \(\ell=5\).
Conjugacy of Sylow \(4\)-tori gives the cocharacter lattice \(Q(D_4)\) for the primitive \(D_4\).
The perpendicular lines are \(f_3-f_4,f_3+f_4,t\).
Thus, Lemma~\ref{exc:e7-four-projective} gives relative group \(W_c\) of order \(96\).
In simply laced coordinates \(s=\alpha(-1)t(-i)\), so its primitive projection is \(\alpha(-1)\).
A root \(\beta\) of \(D_4\) with \((\beta,\alpha)=1\) detects this projection.
For distinct \(u,v\in\mathcal F\), \((u+v)/2\in P(D_4)\), so all axes agree modulo \(2P(D_4)\).
Exactly the frame roots \(\pm\mathcal F\) take value \(1\) at \(\alpha(-1)\).
The other roots have form \(\frac12\sum_{u\in\mathcal F}\epsilon_u u\) for \(\epsilon_u=\pm1\), with odd pairing against \(\alpha\).
Thus, \(W_{\mathcal F}\), the signed permutation group of \(\mathcal F\), is the isometry stabilizer.
Intersect \(W_{\mathcal F}\) with \(C(c)\).
Rotating or exchanging the cycles gives \(C_{W_{\mathcal F}}(c)\simeq C_4\wr S_2\), of order \(32\).
Hence, rational torus duality gives \([M:I_M(\kappa)]=96/32=3\).

Put \(\mathbf H=[C_{\mathbf G}(\mathbf T),C_{\mathbf G}(\mathbf T)]\).
Let \(z_i\) be the involution of factor \(i\).
Thus, the kernel \(K=\mathbf T\cap\mathbf H\) consists of even products of \(z_1,z_2,z_3\) by Lemma~\ref{exc:e7-four-projective}.
Since \(f_3-f_4,f_3+f_4,t\) are rational lines, \(K=K^F\).
Since \(|T|=(q^2+1)^2\) has \(2\)-part \(4\), \(K\) is a Sylow \(2\)-subgroup of \(T\).
Thus, \(\kappa|_K\ne1\).
Each \(z_i\) lies in \(\mathrm{SL}_2(q)'\), including \(q=3\), where \(\mathrm{SL}_2(3)'=Q_8\).
Thus, \(\kappa\) has no linear extension to \(L\).

On the dual Levi, \(s\) has root values \(1,1,-1\).
The two neutral reflections fix \(s\), and \(s_t\) acts by \(s\mapsto s^{-1}\).
Since \(|\bar s|=4\), \(s_t\) moves \(\bar s\).
Also, the Levi Weyl orbit \(W_L\cdot s\) excludes \(zs\).
Hence, in the dual Levi \(C(\bar s)\) is connected.
Thus, the parent \(\widetilde\psi_{xy}\) has trivial quotient self-twist.
Put \(\psi_{xy}=\widetilde\psi_{xy}|_L\), which is irreducible.
On \(\mathbf H^F=\mathrm{SL}_2(q)^3\), the labels are \(x,y,\xi_\pm\), with quadratic pair \(\xi_\pm\) on \(t\).
The old torus \(T_t\) is nonsplit if \(q\equiv1\pmod4\), split if \(q\equiv3\pmod4\).
Thus, both cases give \(\eta_t(-1)=-1\) for the quadratic character \(\eta_t\).
Each coefficient or field action \(\sigma\) gives \(s^\sigma=s^{\pm1}\).
Since \(s_t\) corrects inversion and fixes \(x,y\), the remaining quotient twist restricts to \(1_L\).
Thus, \(\psi_{xy}\) is rational and field-fixed.
Since \(T\) contains both primitive factors, \(\ell\nmid\psi_{xy}(1)\).

The turns \(\rho,\upsilon\) on \((\alpha,\gamma)\), \((\delta,\delta')\) have product \(c\) on the primitive space.
Next, for \(\rho\), choose the graph element \(f_4\mapsto-f_4\) with an outer sign correction.
\(\upsilon\) compensates the negative two-cycle on \((f_1,f_2)\) by \(f_4\mapsto-f_4\).
Thus, both turns exchange \(f_3-f_4,f_3+f_4\) and fix \(t\).
Indeed, the image of \(I_M(\kappa)/L\) in \(S_3\) contains this transposition and is a \(2\)-group, so fixes \(t\).

Exchanging the primitive planes acts by \(\alpha(-1)\mapsto \delta(-1)\) or \(\delta'(-1)\).
In \(Q(D_4)/2Q(D_4)\), the axes have sole relation \(\sum_{u\in\mathcal F}u=0\).
Indeed, \(\Z\mathcal F\) has index \(2\), and the half-sum generates \(Q(D_4)/\Z\mathcal F\).
Thus, neither change from \(\alpha(-1)\) lies in \(\{1,\alpha(-1)\gamma(-1)\}=\{1,zt(-1)\}\).
Since \(\langle z,t(-1)\rangle\cap\mathbf T=\{1,zt(-1)\}\), the exchange survives both \(s_t\) and the regular scalar corrections.
With \(t\) positively oriented, \(\rho\) acts by \(s\mapsto zs^{-1}\), which the reflection on \(t\) corrects to \(zs\).
The turn \(\upsilon\) fixes \(s\).
Thus, \(\rho,\upsilon\) act on the series by \((x,y)\mapsto(y,x)\), giving \(B_{xy}\).
\end{proof}

\begin{lemma}[A rational line on the rotation representatives]
\label{exc:e7-four-faithful-line}\leavevmode\hypertarget{work-E7T114}{}
Fix \(x,y\) and put \(B=B_{xy}\), \(I=I_M(\psi_{xy})\).
There is \(D_B\le I\) with \(I=LD_B\) and \(L\cap D_B=T\).
Thus, \(D_B\) permutes the pinning without scalars.
\(D_B\) has a field-invariant character \(\lambda_0:D_B\to\{1,-1\}\) with
\(\lambda_0|_T=\kappa.\)
If \(c=\rho\upsilon\), the prime-field lift \(v\) may be chosen with \(\lambda_0(v)=1\).
\end{lemma}
\begin{proof}
Consider the transported permutation group \(\mathbf D\) of Lemma~\ref{exc:e7-four-projective}.
Since \(\mathbf T\) is connected, Lang gives \(v\in\mathbf D\), a prime-field lift of \(c\).
Its permutation on \(\mathbf H\) is trivial, so \(v\) centralizes \(\mathbf H\).
Thus, Lang conjugation in \(\mathbf H\) gives trivial residual Weyl action.
Then \(F=\operatorname{Int}(v)F_q\), with the transported Levi class.
Thus, \(D_B\) is the preimage of \(B\) in \(\mathbf D^F\).
By \citeby[Proposition~23.2]{MalleTesterman} for \(\mathbf T\), \(D_B/T\simeq B\).
\(D_B\) centralizes \(\mathrm{SL}_{2,t}\).
The coroot torus \(t^\vee(\mathbf G_m)\) has centralizer \(\operatorname{Spin}_{12}\mathbf T_{\max}\), with maximal torus \(\mathbf T_{\max}\).
Since \(D_B\) centralizes the root groups on \(t\), its remaining torus multiplier lies in \(\ker t\).
This kernel is connected because \(t\) pairs to \(1\) with a coroot.
Thus, \(\ker t\) is the spin maximal torus, and \(D_B\le\operatorname{Spin}_{12}\).

Take the prime-field representation \(\varpi:\operatorname{Spin}_{12}\to\mathrm{SO}_{12}\) with coordinates \(e_1,\ldots,e_6\).
Choose \(\alpha=e_5-e_6\), \(\gamma=e_5+e_6\).
Indeed, disjoint support gives \(A_1^4\) perpendicular to \(\alpha,\gamma\), whereas \(\{\alpha,\gamma\}^\perp\) contains the old \(D_4\).
The second plane is on \(e_1,e_2\) of the old \(D_4\).
Thus, the four-spaces \(V_1,V_2\) are \(\varpi(D_B)\)-stable of these planes.
On \(V_1\), we put \(v_1=\varpi(v)|_{V_1}\) and let \(\mathbf T_1\) be its coordinate torus.
The square \(v_1^2\) exchanges each pair of weight lines \(V_\nu,V_{-\nu}\).
Since \(v_1^2\) fixes \(\langle V_\nu,V_{-\nu}\rangle\) setwise, its scalars are \(a,a^{-1}\).
Thus, \(v_1^4=1\) on \(V_1\).
For \(g\in D_B\) above \(\rho^i\upsilon^j\), the first restriction has unique form \(d_1v_1^i\) with \(i\bmod4\) and \(d_1\in\mathbf T_1^{F_1}\), where \(F_1=\operatorname{Int}(v_1)F_q\).
The torus \(\mathbf T_1^{F_1}\) is cyclic of order \(q^2+1\).
Put \(\lambda_0(g)=\eta_1(d_1)\) for its quadratic character \(\eta_1\).
We have \(\eta_1^{v_1}=\eta_1\), so \(\lambda_0\) is multiplicative.
\(F_r\) fixes \(v_1\) and gives \(\eta_1^{F_r}=\eta_1\).
If \(g=v\), the torus factor is \(d_1=1\), so \(\lambda_0(v)=1\).
On the orthogonal torus, \(\eta_1\otimes1\) is dual to \((-1,-1,1,1)\).
The dual isogeny \(\varpi^*\) gives the image \(\alpha(-1)\) in the adjoint \(D_4\)-torus.
Thus, \(\lambda_0|_T=\kappa\) by the pullback in Lemma~\ref{exc:e7-four-faithful-weight}.
\end{proof}

\begin{proposition}[The forty faithful members of the orthogonal quartic series]
\label{exc:e7-four-faithful-compare}\leavevmode\hypertarget{work-E7T115}{}
At \(\operatorname{ord}_\ell(q)=4\), the faithful rational form of \(D_4A_1^2\) has \(\succeq_c\) on \(M=\N_G(P)\) for every \(f\).
Its \(40\) members form \(20\) diagonal pairs.
If \(\sigma\in\mathcal H_\ell\) acts on \(\mu_r\) by \(a\), each pair has permutation sign \((a/r)^f\).
If \(f\) is even, take extensions with twist \((a/r)\) at \(U\) on both sides.
\end{proposition}
\begin{proof}
Take \(D_B,\lambda_0,v\) from Lemma~\ref{exc:e7-four-faithful-line}.
Let \(V\) afford \(\psi_{xy}\), with flag Borels \(B_x,B_y\) and trace character \(\lambda_t\) on the pinned \(t\)-root group.
The regular parent \(\widetilde\psi\) restricts multiplicity freely to \(\mathbf H^F\).
Both constituents \(\xi_\pm\) occur, since \(K\) allows nonsquares on \(t\) and one flag factor \(x\).
Indeed, by Lang on \(\mathbf T,\mathbf H\), the even cocycle is represented in \(K\).
The flag spaces \(V_x^{B_x},V_y^{B_y}\) have dimension \(1\), and \(\lambda_t\) detects exactly one \(\xi_\pm\).
Thus, the detector \(E\) has dimension \(1\), with conditions stable under \(D_B,F_r\).

Given \(g\in D_B\), normalize \(X(g)\) on \(V\) by \(X(g)|_E=\lambda_0(g)\).
By \citeby[Corollary~1.6]{IsaacsCT}, this determines \(X(g)\).
Since \(\lambda_0(gh)=\lambda_0(g)\lambda_0(h)\), we have \(X(gh)=X(g)X(h)\).
On \(L\cap D_B=T\), this is the torus action on \(V\).
Thus, \(V\) extends to \(X\) on \(I\).
Given any representative \((x,y)\), Clifford induction gives distinct \(\operatorname{Ind}_I^M(X\lambda)\) for \(\lambda\in\Irr(B)\).
If \(x=y\), each label gives \(16\) characters.
The \(x\ne y\) orbit gives \(8\).
The indices and source degrees are \(\ell'\), so all induced degrees are \(\ell'\).

The regular parent satisfies \(\widetilde\psi|_L=\psi_{xy}\).
For the quadratic quotient \(e\), a corrected \(b=\rho^i\upsilon^j\in B\) acts by \(\widetilde\psi\mapsto \widetilde\psi e^i\).
Indeed, \(s_t\) fixes the scalar coordinate.
Multiplication by \(z\) on the first coordinate gives twist \([1,-1]\).
Also, the flags return to \((x,y)\).
Choose an outer diagonal torus element \(h\) with \(e(h)=-1\) and \([h,b]\in L\).
Given a lift \(\dot b\in I\), the regular intertwiner on \(L\) equals \(X(\dot b)\) up to scalar.
At \(h\) the relation gives \(e(h)^i\), since the commutator is in \(L\).
Hence, the diagonal gives \(\lambda\mapsto\lambda\epsilon\), with \(\epsilon(\rho^i\upsilon^j)=(-1)^i\).
Since \(c=\rho\upsilon\) has \(\epsilon(c)=-1\), the pairs have labels \(\lambda|_{\ker\epsilon}\).
If \(x=y\), \(\ker\epsilon=\langle\rho^2\rangle\times\langle\upsilon\rangle\).
If \(x\ne y\), \(\ker\epsilon=\langle\rho^2\rangle\times\langle\upsilon^2\rangle\).
The nonsplit torus over \(q^2\) gives the two \(\langle\rho^2\rangle\)-labels globally.
In twisted \(D_4\), the negative cycle stabilizes the split \(D_2\) source and \(C_4\) exchanges its flags.
Thus, \(x=y\) gives stabilizer \(C_4\), and \(x\ne y\) gives \(C_2\).
This gives \(4+4+2=10\) labels in twisted \(D_4\).
Both the indices and degrees are \(\ell'\).
Thus, by \citeby[Proposition~11.22, Step~2]{FeitMS}, each of the \(20\) global parents splits.
Thus, match the \(20\) pairs by \(\lambda|_{\ker\epsilon}\).

The field lift \(U\) acts by \(F_r\) with \(U^f=v^{-1}\).
Normalize \(X(U)\) to act as \(1\) on \(E\).
Since \(\lambda_0\) is field-fixed, \(X(U)\) conjugates the \(D_B\)-operators by \(F_r\).
\(X(U)^f=X(v^{-1})\) by the action on \(L\) and scalar \(1\) on \(E\).
For the relative label take \(\beta^f=\lambda(c^{-1})\) in \(\mu_{4f_2}\), where \(f_2=2^{v_2(f)}\).
This is possible because \(\lambda(c^{-1})\in\mu_4\) and the odd part of \(f\) acts invertibly on \(\mu_{4f_2}\).
Since \(\operatorname{ord}_\ell(r^f)=4\), the two-part of \(\operatorname{ord}_\ell(r)\) is \(4f_2\).
Thus, \(\mathcal H_\ell\) fixes \(\beta\) and the relative label.
Induction to \(M\langle U\rangle\) extends the character of \(M\).
Put \(\mu=\sum_i\beta_i^\vee\) for the oriented residual roots \(\beta_i\), so \(\mu(-1)=z\).
If \(\sigma(\zeta_r)=\zeta_r^a\), the corrector is \(g_a=\mu(\sqrt a)^{\pm1}\) with the conjugation sign.
The corrector \(g_a\) fixes the flags and centralizes \(D_B\).
If \(f\) is even, \(g_a\in L\).
\(F_r(g_a)g_a^{-1}=z^e\), with \((-1)^e=(a/r)\).
Thus, the scalar ratios on \(D_B,U\) are \(1,(a/r)\) because \(z\) acts by \(-1\).
The corrected models agree on \(L\) and intertwine the actions on \(E,E^\sigma\).
Hence, \(I\langle U\rangle\) has the given twist.
If \(f\) is odd and \(a\) is square, \(g_a\) is inner over \(\F_r\).
For nonsquare \(b\in\F_r^\times\), combine \(\mu(\sqrt b)\) with a regular scalar \(c_0\) satisfying \(c_0^r=-c_0\).
Then the outer diagonal \(h\) satisfies \(hU=Uh,\ hD_B=D_Bh\).
Thus, correction fixes \(X|_E\), with \(\lambda\mapsto\lambda\epsilon^e\) before correction.

Choose \(\mathbf P_{a_0}\) from Proposition~\ref{exc:e7-four-orthogonal}, with \(a_0=\alpha+\gamma\).
Since the corrected mark exchanges \(\alpha,\gamma\) positively, their Borel is over \(q^2\).
Induction gives \(1+\mathrm{St}\) with the \(D_4\)-label fixed.
Thus, each coefficient is \(1\), giving a permutation matrix \(P_0\).
The spin constituents \(\theta\) are rational by eigenspace dimensions \(8,2\).
The central torus \(a_0(\mathbf G_m)\) meets the derived group in \(\mu_4\simeq\Z(\operatorname{Spin}_{10})\).
Thus, Proposition~\ref{exc:e7-four-centre-compare} transfers \(\xi_+\leftrightarrow\xi_-\) to the Levi pair \(\chi_+,\chi_-\).
Thus, the global sign is \((a/r)^f\), with \(\chi^{F_r}=\chi\) for the ambient members \citebyparen[Lemma~11.14 and proof of Proposition~11.22, Step~3]{FeitMS}.

If \(f\) is even, the mark fixes \(a_0\), and Lang gives
\(H_a=\operatorname{Spin}_{10}(q)\times\mathrm{SL}_2(q)\).
The dual involution in \(\mathrm{SO}_{10}(q)\) has minus-type
sign spaces of dimensions \(8,2\).
The symbol on the first space has defect \(\pm2\), since defect
\(\pm6\) requires rank at least \(9\); the second also has defect \(\pm2\).
Let \(\Theta\) be its full-isometry parent.
The determinant twist reverses both nondegenerate symbols, so
\(\Theta|_{\mathrm{SO}_{10}(q)}\) is irreducible.
The spinor-norm twist sends the dual lift \(s_0\) to \(-s_0\),
which has different sign-space dimensions. Thus restriction to
\(\Omega_{10}(q)\) is irreducible, and its pullback is the character
\(\theta\) on \(\operatorname{Spin}_{10}(q)\).
Lemma~\ref{spind:common-field-character}, with
\(d=\operatorname{ord}_\ell(q)=4\), gives an \(\mathcal H_\ell\)-fixed
extension of \(\Theta\) for the marked semilinear isometry,
retaining its actual inner field power.
Restriction and pullback therefore give such an extension of \(\theta\).
On the \(t\)-factor the nonsplit quadratic torus has central sign
\((-1)^{(q+1)/2}=-1\), so Proposition~\ref{exc:e7-four-centre-compare}
gives field ratio \((a/r)\).
Tensor these extensions on \(H_a\) and transfer through the
multiplicity-one matrix \(P_0\) for \(\mathbf P_{a_0}\).
The global and local field ratios at \(U\) are consequently both \((a/r)\).

If \(f\) is odd, let \(\iota\) fix \(\mu_{2^\infty}\) and invert odd-order roots \(\zeta\).
The permutation on \(\xi_\pm\) and the labels \(\lambda_0,\lambda\) show that \(\iota\) fixes each pair.
If it exchanges \(\chi_\pm\), compose with \(h\).
The involution on \(\mathcal X_\chi\) inverts the twists in \(\Irr(C_f)\).
By \citeby[proof of Lemma~3.1]{FeitMS}, the unique fixed extension is \(\widehat\chi\).
Hence, both transports fix \(\widehat\chi\).
Extend the common central sign to \(\langle z,c_0^2\rangle\).
If \(f\) is even, \(\chi_\pm^\sigma=\chi_\pm\).
Thus, ordinary diagonal inertia lies in \(S=G/\Z(G)\).
On the scalar torus \(\mathbf Z_a\), we choose common \(\kappa_0\) with \(\kappa_0(z)=-1\).
Then, \(nbU^i\) acts by \(\kappa_0(b)X(nU^i)\).
Both formulas have \(\kappa_0\) on the overlap.
Thus, for \(F_r,\sigma\) the scalar ratios match, yielding common \(c,\mu_{a,\sigma}\) on the preimages.
\end{proof}

\subsectionanchor{exc:e7-four-linear}

\begin{lemma}[The two series on the primitive Levi]
\label{exc:e7-four-linear-inertia}\leavevmode\hypertarget{work-E7T125}{}
Take odd \(q=r^f\) with \(\operatorname{ord}_\ell(q)=4\).
For \(\bar s\) of type \(A_3A_3A_1\), we write \(C\) for the outer \(A_1\).
The component swaps the \(A_3\)'s up to common opposition.
If \(k=1\), we find a rational lift \(s\).
If \(k=-1\), Frobenius swaps the \(A_3\)'s, giving derived types \(\mathrm{SL}_4(q^2),\mathrm{SL}_2(q)\).
{\rm \citebyparen[proof of Proposition~11.24, Step~1]{FeitMS}}
For the primitive torus \(T=\mathbf T^F\), we put \(P=T_\ell\), \(L=C_{\mathbf G}(\mathbf T)^F\), and \(M=\N_G(P)\).
In both forms, the sources \(\psi_x\) on \(L\) are distinct for \(x=1,\mathrm{St}\) on \(C\).
If \(k=1\), \(B=I_M(\psi_x)/L\) is \(C_4\wr S_2\).
If \(k=-1\), \(B=D_8*C_4\), with common center \(\Z(D_8)=\langle c^2\rangle\) for \(C_4=\langle c\rangle\).
The diagonal acts by \(\lambda\mapsto\lambda\epsilon\), where \(\epsilon\) is the sign on the \(A_3\) planes.
For both \(x\) together, \(k=1\) gives \(12\) singletons and \(8\) pairs, and \(k=-1\) gives \(10\) pairs.
\end{lemma}
\begin{proof}
If \(k=1\), mark each \(A_3\) by \((1,2,3,4)\) with the common sign.
Thus, \(e_1-e_3,e_2-e_4\) span the plane.
Its perpendicular in \(A_3\) is spanned by \((1,-1,1,-1)/2\).
Write \(a,b\) for these unit vectors.
If \(k=-1\), the block swap composed with \((1,w)\) squares to \((w,w)\) for a double transposition \(w\).
Thus, the opposition sign disappears in \(c^2\).
Matched differences \(\beta_1,\beta_2\) span each plane.
Thus, the perpendiculars \(a,b\) have coordinates \((1,1,-1,-1)/2\) in pair order.
In both cases, \(\dim V_4=4\) and the primitive space gives both \(\Phi_4(q)\)-factors in \(|G|\).
By Lemma~\ref{exc:e7-four-projective}, \(M=\N_G(\mathbf T)\), including \(\ell=5\).

Let \(\alpha_C\) be the root on \(C\).
Coroot pairings give \(ma+nb+h\alpha_C/2\) for perpendicular roots, with \(m,n,h\in\Z\).
Thus, \(m^2+n^2+h^2/2=2\) gives lines on \(\alpha_C,\gamma_+=a+b,\gamma_-=a-b\).
By \citeby[(11.11)]{FeitMS}, \(\gamma_\pm\) have lattice class \((2,2,0)\) of \(2\alpha_4\).
Thus, \(\gamma_\pm\) are roots of squared norm \(2\).
If \(s=(iI_4,I_4,I_2)\), both \(\gamma_\pm(s)=-1\) and \(\alpha_C(s)=1\).
Both \(\gamma_\pm\) lines are rational.

The reflection \(s_C\) fixes \(s\).
Each \(s_{\gamma_\pm}\) multiplies \(s\) by \(\gamma_\pm(-1)\).
This is noncentral since \((\gamma_\pm,\beta)\) is odd for some ambient root \(\beta\).
Their product multiplies by \((2a)(-1)=s^2\ne z\). Hence, the product corrects inversion of \(s\).
The residual Weyl orbit excludes \(zs\).
Thus, \(C_{\mathbf L^*}(\bar s)\) is connected with neutral root \(\alpha_C\).
The parent \(\widetilde\psi_x\) has trivial quotient self-twist.
Hence, \(\psi_x=\widetilde\psi_x|_L\) is irreducible.
By Lang in \(C_{\mathbf L^*}(\bar s)\), we obtain a rational inversion correction \(g\).
The element \(g\) fixes \(x\), and the scalar twist restricts to \(1_L\).
Thus, \(\psi_x\) is rational and satisfies \(\psi_x^{F_r}=\psi_x\).

In \(S_4\), the matching stabilizer induces \(D_8\) on the oriented differences \(\beta_1,\beta_2\).
Thus, the two-plane group is \(W=D_8\wr S_2\).
Since the residual kernel \(C_{\mathbf L^*}(\bar s)\) is connected, Lang gives \(B=C_W(c)\).
The \(C\)-labels remain invariant since \(1,\mathrm{St}\) have distinct degrees \(1,q\).
If \(k=1\), the identical quarter-turns give \(B=C_4\wr S_2\).
If \(k=-1\), \(c\) swaps the planes with \(c^2=-I\) on each.
The subgroup of \(B\) with both planes invariant is diagonal \(D_8\) under transport by \(c\).
The other coset is \(D_8c\), with \(c^2\) the common central involution. Hence, \(B=D_8*C_4\).
If \(\epsilon(g)=1\), then \(s^g=s\) up to residual correction.
If \(\epsilon(g)=-1\), then \(s^g=zs\) up to that correction.
Indeed, \(\ker\epsilon\le C(s)^\circ\).
Thus, a swap gives quadratic twist \(e\).
At a regular diagonal \(h\), the intertwiner of Proposition~\ref{exc:e7-four-faithful-compare} gives \(\lambda\mapsto\lambda\epsilon\) for the extension below.

If \(k=1\), a partition \(\nu\vdash4\) needs a \(4\)-hook to cancel \(\Phi_4(q)\) in the degree, since \(4\ell>18\).
The label \(x\) is unrestricted.
Take runners \(i\in\Irr(C_4)\).
If \(i\ne j\), induction to \(C_4\wr S_2\) gives one \(\epsilon\)-fixed label over \(\{i,j\}\).
If \(i=j\), the two extensions are exchanged by \(\epsilon\).
Thus, both \(x\) give \(12\) singletons and \(16\) paired constituents.
If \(k=-1\), \(\operatorname{ord}_\ell(q^2)=2\).
Since \(0\) is the only even staircase size \(\le4\), each partition of \(4\) has empty \(2\)-core.
The two-quotients give \(\Irr(D_8)\) for \(D_8=C_2\wr S_2\).
The choices \(\pm\omega\) for \(c\) have square \(\omega^2\) and are exchanged by \(\epsilon\).
Thus, the Jordan series gives \(20\) restrictions for the two \(x\).
The relative indices and degrees are \(2,3\)-numbers.
Since \(P\le\Z(L)\), the local degrees are \(\ell'\).
\end{proof}

\begin{lemma}[Rotation representatives in the two rational forms]
\label{exc:e7-four-linear-rotations}\leavevmode\hypertarget{work-E7T131}{}
In either form, \(D_B\) permutes the pinning, with \(D_B/T\simeq B\).
The weight of \(\psi_x\) on \(T\) extends to an \(F_r\)-invariant
\(\lambda_0:D_B\to\mu_4.\)
For the mark \(c\), choose a prime-field lift \(v\) with
\(\lambda_0(v)\in\{1,-1\}.\)
\end{lemma}
\begin{proof}
Let \(\Lambda\) be generated by the matching axes \(r_1,\ldots,r_4\).
The Gram determinants of \(\Lambda,Q(D_4)\) are \(16,4\), so the index is \(2\).
The vector \(\omega=\tfrac12\sum_i r_i\) represents the other coset.
On each \(A_3\), its class is \(2\), so \(s(\omega)=-1\) and \(s|_\Lambda=1\).
Thus, \(\kappa\ne1_T\) and \(\kappa^2=1_T\) in both forms.
Transport \(\psi_x,\kappa\) under Lang conjugation.
If \(k=-1\), diagonal \(D_8\) acts with the same sign on \(a,b\).
Indeed, swapping matched pairs gives \(-1\).
Both \(D_8\) and \(c\) stabilize the lines \(\gamma_\pm,\alpha_C\).
Thus, pure lifts centralize the residual \(\mathrm{SL}_2\)-factors.
Since \(S_3\) acts faithfully on the residual lines \(\{\gamma_\pm,\alpha_C\}\), the primitive image lies in \(W(D_4)\).
Take the pairs \(e_1-e_2,e_1+e_2\) and \(e_3-e_4,e_3+e_4\), each exchanged by \(c\).
The frame and half-sums give \(D_4\).
Orient the cycles so that \(c=n_1n_2\).
By \citeby[proof of Proposition~4.19]{MalleSemisimpleSubnormalisers}, the quartic relative group in \(W(D_4)\) is \(G(4,2,2)\) of order \(16\), hence equals \(B\) for \(k=-1\).
Write its elements as \(n_1^i n_2^j s_0^e\) with \(i+j\) even and \(s_0\) exchanging the vector blocks.
\(\epsilon\) records the original permutation of the \(A_3\) factors.

In block \(V_k\), \(n_k\) cycles the isotropic basis \(e_1,e_2,f_1,f_2\) with \((e_i,f_j)=\delta_{ij}\).
Thus, \(s_0\) exchanges equally based blocks.
Both \(n_k\) have determinant \(-1\) and equal spinor norm.
Thus, \(n_1n_2\) has a prime-field lift \(v\in\operatorname{Spin}_8\) centralizing the perpendicular factors \(\mathbf H\).
By Lang in \(\mathbf H\), take their inner markings to be \(1\).
Then, \(F=\operatorname{Int}(v)F_q\), and \(D_B=\N_{\operatorname{Spin}_8}(\mathbf T)^F\) has \(D_B/T\simeq B\) by Lang.
Above \(b=n_1^i n_2^j s_0^e\), the orthogonal image is \(\operatorname{diag}(d_1,d_2)b\).
Since \(b\) is prime-field and satisfies \(b\,n_1n_2=n_1n_2\,b\), \(d_k\) lies in the cyclic marked torus \(T_k\) of order \(q^2+1\).

By \citeby[p.~165]{ClassicalGeometry}, \(-I_4\) has nonsquare spinor norm on \(V_k\) of minus type.
On the cyclic \(T_k\), this sign is its quadratic character \(\theta\).
Given \(s_0\), write \(\Delta\) for its rational spinor sign.
Since \(i+j\) is even, the signs multiply to \(1\).
Thus, a rational spin lift gives \(\theta(d_1)\theta(d_2)=\Delta^e\).
Choose \(b_0^2=\Delta\) and set \(\lambda_0(g)=\theta(d_1)b_0^e\).
If \(g'\) has exponent \(e'\), a swap by \(g\) replaces \(\theta(d'_1)\) by \(\theta(d'_2)\), producing \(\Delta^{ee'}\).
The carry \(e+e'-(e+e'\bmod2)=2ee'\) gives the same sign from \(b_0\).
Thus, \(\lambda_0\) is multiplicative.
The character \(\theta\otimes1\) is dual to \((-1,-1,1,1)\).
Its image annihilates \(\Lambda\) and has value \(-1\) at \(\omega\) in the adjoint \(D_4\)-torus.
Thus, the spin isogeny gives \(\lambda_0|_T=\kappa\).
Since \(F_r\) stabilizes the blocks and fixes \(\theta\), it fixes \(\lambda_0\).
On \(v\), the formula gives \(1\).

\hypertarget{work-E7T132}{}
If \(k=1\), the system perpendicular to \(C\) is \(D_6\).
The two \(A_3=D_3\) factors have disjoint triples \(I_1,I_2\).
Given \(i\in I_1,j\in I_2\), the roots \(\pm e_i\pm e_j\) have class \((2,2,0)\).
Thus, in \(\mathrm{SO}_{12}\) the active spaces are \(V_1,V_2\).
The remaining space \(V_0\) has roots \(\gamma_\pm\).
Since \(n_k\) acts by \(-1\) on the unused coordinate, it exchanges \(\gamma_+,\gamma_-\) as lines.
Both lines are \(s_0\)-stable.
On \(V_0=(M_2,\det)\), adjugation \(J\) is a linear isometry with \(J^2=1\) and \(\det J=-1\).
\(J(gXh^{-1})=hJ(X)g^{-1}\;(g,h\in\mathrm{SL}_2).\)
Thus, \(J\) gives the pinned block swap.
If \(b=n_1^i n_2^j s_0^e\in C_4\wr S_2\), we define \(\rho(b)\) by these rotations and swap on \(V_1,V_2\) and by \(J^{i+j\bmod2}\) on \(V_0\).
Since parity is additive under swaps, \(\rho\) is a prime-field homomorphism into \(\mathrm{SO}_{12}\).
Since \(c=n_1n_2\) is trivial on \(V_0\), reuse \(v\).
The active torus \(\mathbf T_{\rm act}\) has connected spin preimage \(\mathbf T\le\operatorname{Spin}_8\), containing \(\ker(\operatorname{Spin}_8\to\mathrm{SO}_8)\).
Thus, the spin preimage of \(\mathbf T_{\rm act}\rho(B)\) has kernel \(\mathbf T\) over \(B\).
Lang for \(F\) gives \(D_B/T\simeq B\).
\(D_B\) permutes the pinning and centralizes \(C\).

The image of \(g\) is \((d_1,d_2,1)\rho(b)\).
For rational spinor sign \(\operatorname{sn}\), we put \(\tau=\operatorname{sn}\circ\rho\).
The rotations are conjugate, so write \(\tau(n_1)=\tau(n_2)=(-1)^{k_0}\) and \(\tau(s_0)=(-1)^{t_0}\) with \(k_0,t_0\in\{0,1\}\).
If \(\iota^2=-1\), take \(\lambda_0(g)=\theta(d_1)(-1)^{k_0j}\iota^{t_0e}\).
Since \(g\) has a rational spin lift, \(\theta(d_1)\theta(d_2)=\tau(b)\).
In a product with \(g'\), the swap introduces \(\tau(b')^e\) from the torus and \((-1)^{k_0e(i'+j')}\) from exchanging exponents.
The carry in \(e+e'\) contributes \((-1)^{t_0ee'}\).
Thus, their product \(1\) makes \(\lambda_0\) multiplicative.
The dual block sign gives \(\lambda_0|_T=\kappa\), and \(\lambda_0(v)=(-1)^{k_0}\).
The block labels are \(F_r\)-stable, so \(\lambda_0\) is \(F_r\)-invariant.
\end{proof}

\subsectionanchor{exc:e7-four-linear-ext}

\begin{lemma}[The two quadratic rank-one constituents of a Levi source]
\label{exc:e7-four-linear-detector}\leavevmode\hypertarget{work-E7T133}{}
Write \(I=I_M(\psi_x)\). {\rm Lemmas~\ref{exc:e7-four-linear-inertia} and~\ref{exc:e7-four-linear-rotations}} give \(M,L,D_B,\lambda_0\) and \(v\) over \(c\). Next, we write \(\widetilde M_D\) for the adjoint normalizer with field.
\(\chi_\eta\), indexed by \(\eta\in\Irr(B)\), extends over its marked preimage.
If \(\sigma\in\mathcal H_\ell\) acts on \(\mu_r\) by \(a\), its diagonal pair sign is \((a/r)^f\).
If \(2\mid f\), the quotient twist at \(U\) is \(k^e\), where \((-1)^e=(a/r)\).
When \(k=1\), each singleton extends to \(\widetilde M_D\) with \(\mathcal H_\ell\)-fixed values.
\end{lemma}
\begin{proof}
The pinned groups \(U_{\gamma_\pm}\) carry a common nondegenerate trace \(\vartheta\).
On \(C\), we fix the Borel line in \(x\).
Also, the joint space \(E\) in \(\psi_x\) has dimension \(1\).
Indeed, its regular parent on \(\mathbf H^F=\mathrm{SL}_2(q)^3\) has distinct constituents there.
On each \(\gamma_\pm\)-factor the quadratic parent has \(2\) constituents, with \(\vartheta\) of multiplicity \(1\) in one constituent.
The signs from \(L\) include all triples \((d_+,d_-,d_C)\) with \(d_+d_-d_C=1\).
The even-sign central kernel \(Z_0\) is rational. By Lang on \(\mathbf T,\mathbf H\), we obtain each cocycle.
Since \(x\) extends to the projective group of \(C\), the sign \(d_C\) compensates arbitrary \(d_+,d_-\).
Thus, all \(4\) pairs occur. Exactly one satisfies both \(\vartheta\)-conditions, and the flag line of \(x\) has dimension \(1\), including at \(q=3\).

The line \(E\) is invariant under the pure \(D_B,F_r\)-actions.
If \(g\in D_B\), its intertwiner acts on \(E\) by \(\lambda_0(g)\).
Since \(\lambda_0|_T=\kappa\), the line argument of Proposition~\ref{exc:e7-four-faithful-compare} gives \(X\) on \(I\).
Choose the scalar \(\beta\) of the prime-field operator \(U\) by \(\beta^f=\lambda_0(v)^{-1}\).
Then, \(U^f=X(v^{-1})\) and the action on \(D_B\) follows from \(\lambda_0^{F_r}=\lambda_0\).
Let \(\rho_\eta\) afford \(\eta\) on \(B\), and let \(\pi_B:I\to B\) be the quotient.
On \(X_\eta=X\otimes(\rho_\eta\circ\pi_B)\), the relative field scalar \(\alpha\) satisfies \(\alpha^f=\eta(c^{-1})/\eta(1)\), since \(c\in\Z(B)\).
As in the preceding proposition, \(\alpha,\beta\in\mu_{4f_2}\) exist and are \(\mathcal H_\ell\)-fixed.
Let \(\widehat X_\eta\) be the extension to \(I\langle U\rangle\).
By \citeby[Problem~5.6]{IsaacsCT}, \(\operatorname{Ind}_{I\langle U\rangle}^{M\langle U\rangle}\widehat X_\eta\) restricts to \(\operatorname{Ind}_I^M X_\eta\), as desired.

Let \(\mu\) be the sum of the \(3\) oriented residual coroots.
The element \(t=\mu(\sqrt a)\) returns \(\vartheta^\sigma\) to \(\vartheta\) on \(U_{\gamma_+},U_{\gamma_-}\).
It fixes \(E\) on the flag factor and satisfies \(tg=gt\) for the pure representatives \(g\).
The characters \(\eta\) have values in \(\Q(i)\). Specifically, for \(C_4\wr S_2\), the two-colour model suffices. Given \(D_8*C_4\), the dihedral models are real and \(c\) acts by \(\mu_4\)-scalars.
If \(f\) is even, \(t\in L\) and \(F_r(t)=tz^e\).
Thus, \(\chi_\eta^\sigma=\chi_\eta\) and the twist at \(U\) is \(k^e\), including the relative scalar of \(\eta\).
If \(f\) is odd and \((a/r)=-1\), the correction is the diagonal \(\delta\) of Proposition~\ref{exc:e7-four-faithful-compare}.
Both actions on \(E\) give equal scalars. Thus, \(\sigma\) acts by \(\eta\mapsto\eta\epsilon\), where \(\epsilon\) is \(-1\) on plane swaps.
If \((a/r)=1\), \(\chi_\eta^\sigma=\chi_\eta\). Lemma~\ref{exc:e7-four-linear-inertia} gives the orbits under \(\epsilon\).

Given a singleton with \(k=1\), the ordered planes give \(B_0=C_4^2\).
Next, on the adjoint Levi \(L_D\), let \(\psi_D\) lie over \(s\).
Inversion via both \(\gamma_\pm\)-reflections gives \(\Q(\psi_D)=\Q\) and \(\psi_D^{F_r}=\psi_D\).
Next, we let \(D_0\) be the pure lift image over \(B_0\).
The inertia of \(\psi_D\) is \(L_DD_0\), since a plane swap takes \(s\) to \(zs\) in another \(L_D\)-orbit.
By primitive Weyl projection, \(L_D\cap D_0=\bar T\), the image of \(T\).
With the central map \(\pi_D:L\to L_D\), we have \(\psi_D\circ\pi_D=\psi_x\).
Thus, \(E\) gives line scalars for \(D_0,U\).
In the adjoint group \(t=\mu(\sqrt a)\) is rational over \(\F_r\), since the image of \(\mu(-1)=z\) is \(1\).
\(tg=gt\) for each pure lift \(g\), and \(F_r(t)=t\).
Thus, the ordered \(B_0\)-extensions and their inductions to \(\widetilde M_D\) are \(\mathcal H_\ell\)-fixed.
The rational torus \(T_D\le L_D\) surjects onto the diagonal quotient \(\Delta_D\).
The derived restriction gives \(\operatorname{Ind}_{B_0}^B(\eta_1\boxtimes\eta_2)\), with \(\eta_i\) on plane \(i\).
If \(\eta_1\ne\eta_2\), it is irreducible and gives \(12\) singletons.
Thus, each singleton extends over \(\widetilde M_D\).
\end{proof}

\begin{proposition}[The quartic comparison for two rank-three factors]
\label{exc:e7-four-linear-compare}\leavevmode\hypertarget{work-E7T134}{}
Suppose that
\(\operatorname{ord}_\ell(q)=4.\)
Given any \(f\), both rational forms of \(A_3^2A_1\) give \(\succeq_c\) at \(\N_G(P)\).
The domains have sizes \(28\) at \(k=1\) and \(20\) at \(k=-1\).
\end{proposition}
\begin{proof}
Let \(\sigma\) act on \(\mu_r\) by \(a\), and set \(t=(2\rho^\vee)(\sqrt a)\).
A pinned trace \(\vartheta\) detects \(\chi_+\) in the paired restriction \citebyparen[Proposition~11.24]{FeitMS}.
The identities \((\vartheta^\sigma)^t=\vartheta\) and \((2\rho^\vee)(-1)=z\) give pair sign \((a/r)^f\).
By \citeby[Proposition~11.24(ii)--(iii)]{FeitMS}, both members are \(F_r\)-fixed.
If \(2\mid f\), we have \(F_q(t)=t\) and \(F_r(t)=tz^e\), where \((-1)^e=(a/r)\).
On the detected constituent, the multiplicity \(1\) in extended induction gives twist \(k^e\) at \(U\).
For the other detector choose \(y\) with \(F_q(y)=yz\).
Then \((yF_r(y)^{-1}F_r)^f=z\).
A scalar \(\beta\in\mu_{2f_2}\) with \(\beta^f=k\) is \(\mathcal H_\ell\)-fixed.
Since \(ty=yt\), the second twist is also \(k^e\).
On the field group, \(D\) is Alvis--Curtis duality for the \(F_r\)-stable parabolics.
Given a quotient character \(\delta\), \(D(\chi\delta)=D(\chi)\delta\), and \(D(\chi^\sigma)=D(\chi)^\sigma\).
Thus, \(D\) gives both semisimple actions on \(\psi_\pm\) as in Proposition~\ref{exc:e7-square-regular}.

On the exterior \(\mathrm{SL}_2(q)\), the flag label is \(\nu\in\{1,\mathrm{St}\}\).
Regular and semisimple anchors are \(((4),1)\) and \(((1^4),\mathrm{St})\), respectively.
In the parabolics we keep \(\bar s\) rational.
For exchanged \(A_3\)'s choose \(v\in W^\circ\) so the mark \(w'=vw\) gives the signed swap for \(q\bmod4\).
On the root spaces, \((w')^2=1\).
Next, set \(h=(u,w,-w,-u)\) with four distinct entries and \(y=(h,\pm h,0)\) with the sign of \(w'\).
Scale \(y\) to lie in \(X_*(\mathbf T)\).
The component and inversion operations fix \(y\) after simultaneous \((1\,4)(2\,3)\) if needed.
Both lift to \(\mathbf J\) of \(y\).
In \(\mathrm{SL}_4(q^2)\) the intersection is a principal torus \(T_1\), split over \(\F_{q^2}\). It meets the exterior factor in \(C\).
The regular source \(\widetilde\psi_\nu\) restricts to \(\psi_1+\psi_2\).
Its only nontrivial scalar self-twist \(\delta\) comes from the component.
Inversion in \(\mathbf J\) fixes \(\nu\).
For the connected regular centralizer \(\mathbf C_0\), Lang gives conjugate rational lifts.
Hence, \(\{\psi_1,\psi_2\}\) is stable under \(\sigma,F_r\).
Since \(w'(y)=y\), we have \(w'\in W_J\).
Lang on \(\mathbf J\) gives split coordinates on the parabolic \(\mathbf P_y\) and its field induction.

At flag \(\nu\), branching and \citeby[\S6]{ExcAMJordan} give regular coefficient \(m_\lambda=\dim S^\lambda\) for \(\lambda\vdash4\).
A hook of leg \(j\) has odd dimension \(\binom{3}{j}\), with \(0\le j\le3\).
The coefficient at either anchor is \(1\).
For the cover pair \(\chi_\lambda^\pm\) the coefficient matrix is
\(H_\lambda=\left(\begin{smallmatrix}A&B\\B&A\end{smallmatrix}\right).\)
Thus, \(A+B=m_\lambda\). The diagonal \(\delta_{\mathrm{diag}}\) swaps both pairs, and \(\widetilde\psi_\nu\delta=\widetilde\psi_\nu\).
The anchor matrix \(H_\lambda\) is a permutation matrix.
If \(A\ne B\), \(H_\lambda\) gives equivalent permutation actions on \(\{\psi_1,\psi_2\}\) and \(\{\chi_\lambda^+,\chi_\lambda^-\}\).

If \(2\mid f\), the matrices give \(\Q(\chi_\lambda^\pm)=\Q\) and \((\chi_\lambda^\pm)^{F_r}=\chi_\lambda^\pm\) on the hooks.
The anchor entry \(1\) gives the source extension \(\widehat\psi_i\) on radical invariants with twist \(k^e\).
At any hook \(\lambda\), some entry \(m\) per target is odd.
Let \(\Gamma_2\) be the Sylow \(2\)-subgroup of the field quotient \(\Gamma\).
Apply Lemma~\ref{red:cyclic-coprime-extension} to the corresponding
part of the extended induction. Its base coefficient \(m\) is odd,
so the normalized target extension has the source twist on \(\Gamma_2\).
The lemma retains coefficient and ordinary transports.
Put \(O=O_{2'}(\Gamma)\).
Over \(O\), the real extension \(\psi_{\mathrm o}\) is unique as in Lemma~\ref{exc:e7-four-linear-detector}.
Since \(\Gamma=\Gamma_2\times O\), one extension has both restrictions.
At \(U\), its twist is \((a/r)\) for \(k=-1\).

If \(\lambda=(2,2)\), put \(h=(1,1,-1,-1)\).
Both transporters still fix \(y\).
The rational intersection \(J_2\) is the two-block Levi.
Choose \(1\boxtimes1\) on its blocks and flag \(\nu\) outside.
The component and inversion fix \(1\boxtimes1\).
By the horizontal-strip rule, both \((4),(2,2)\) have regular coefficient \(1\) from \(1\boxtimes1\).
Thus, both cover matrices \(H_{(4)},H_{(2,2)}\) are permutation matrices.
The \((4)\)-pair determines both on \(\{\psi_1,\psi_2\}\); the \((2,2)\)-pair inherits both.
This accounts for \(20\) faithful members.

For equal hooks choose \(\mathbf P_a\) of Proposition~\ref{exc:e7-four-two-a} with cocharacter \(y_a\).
Also, opposition and component fix \(y_a\).
Thus, the Levi \(\mathbf J_a\) is rational in both forms.
In \(A_3\) the intersection has the middle \(A_1\), with a flag torus on \(C\).
The unitary \(\mathcal H(B_2)\)-module gives a rank-one label \(\tau\in\{1,\mathrm{St}\}\) of multiplicity \(1\) there.
In split type \(\bigwedge^j V\) gives the hooks, where \(V\) is the reflection module of \(S_4\).
On \(S_2\), \(V=1\oplus1\oplus\mathrm{sgn}\).
For each \(j=0,1,2,3\) at least one of \(1,\mathrm{sgn}\) has multiplicity \(1\).
With \(\tau\boxtimes\tau\), the source restricts to \(\theta_1+\theta_2\).
The perpendicular reflections in \(\mathbf J_a\) correct inversion. Thus, \(\{\theta_1,\theta_2\}\) is stable under coefficients.
For either \(\nu\), the equal-hook target \((\lambda,\lambda,\nu)\) and its anchor have coefficient \(1\).
Hence, both cover matrices give sign \((a/r)^f\) on the target pair.

At even \(f\), Lemma~\ref{exc:e7-quartic-scalar-parents} gives rational extensions \(\widehat\chi_D\) for the split principal parents \(\chi_D\). By \citeby[Proposition~11.24(ii)]{FeitMS}, each summand \(\chi_i\) of a pair is \(F_r\)-fixed and occurs with multiplicity \(1\). Thus, \(\widehat\chi_D\) gives one extension of each \(\chi_i\). Each \(\chi_i\) is \(\mathcal H_\ell\)-fixed by the pair calculation, so \(\widehat\chi_i\) has twist \(1\). At odd \(f\), the \(12\) singleton parents are rational and \(F_r\)-fixed. Their unique real extensions \(\widehat\chi_D\) are rational by \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}.

Finally, we put \(\zeta^{\sigma_0}=\zeta\) for \(2\)-power roots and \(\zeta^{\sigma_0}=\zeta^{-1}\) for odd-order roots.
If \(2\nmid f\), \(\sigma_0\) fixes the local \(\mu_4\)-scalars. On the global pair, \(\sigma_0\) acts as on the anchors. If \(\sigma_0\) swaps the pair, the noninner diagonal \(\delta_{\mathrm{diag}}\) over \(\F_r\) corrects it.
The odd quotient \(\Gamma\) gives the returns of Proposition~\ref{exc:e7-four-faithful-compare}.
If \(2\mid f\), that calculation has scalar \(k\).
A singleton extends to \(\widetilde M_D\) by Lemma~\ref{exc:e7-four-linear-detector}.
Thus, we have \(\succeq_c\) at \(M=\N_G(P)\).
\end{proof}

\subsectionanchor{exc:e7-eight-rotation}

\begin{proposition}[The eight-letter involution at order four]
\label{exc:e7-eight-letter-rotations}\leavevmode\hypertarget{work-E7T143}{}
Let the projective involution \(\bar s\) have connected centralizer of type \(A_7\) and sign \(\varepsilon\).
The central sign at \(z\) is
\(k=(-1)^{(q-\varepsilon)/2}.\)
At \(d=\operatorname{ord}_\ell(q)=4\), each rational form has a domain of \(28\) characters with \(\succeq_c\) at \(\N_G(P)\).
If \(2\mid f\) and the coefficient power on \(\mu_r\) is \(a\), we have that the twist at \(U\) is \(k^e\), with \((-1)^e=(a/r)\).
\end{proposition}
\begin{proof}
Since \(d=4\), \(\operatorname{ord}_\ell(\varepsilon q)=4\).
The primitive factors give \(\ell\nmid[G^*:\Cen_{G^*}(\bar s)]\).
Since \(d\ell>18\), the type \(A\) hook formula leaves precisely \(\lambda\vdash8\) of empty \(d\)-core.
Their weight-\(2\) quotients give \(2\cdot4+\binom42=14\) labels.
Since \(s^2=z\), the regular restriction is \(\chi_1+\chi_2\) with sign \(k\) by \citeby[Proposition~11.25]{FeitMS}.

Moves by \(d\) keep runner counts \(n_0,n_1\) on the two runners. Thus, the \(2\)-core is empty.
Proposition~\ref{exc:e7-eight-scalar-transport} gives \(\mathbf J_j\) centralizing \(e_i-e_{9-i}\) for \(1\le i\le j\le4\), with \(\mathbf J_0=\mathbf G\).
The mark is \(1\) if \(\varepsilon=1\), and \(-w_{0,A_7}\) otherwise. It fixes \(e_i-e_{9-i}\) and gives the component on \(\mathbf J_j\).
Each stage has a restriction pair \(\{\psi_{j,1},\psi_{j,2}\}\).
If \(\varepsilon=-1\), the rim domino gives a \(2\)-quotient edge of multiplicity \(1\).
If \(\varepsilon=1\), the \(2\) boxes have unique order \(\lambda_2\supset\lambda_1\supset\lambda_0\). Each step has multiplicity \(1\).
Thus, every \(\lambda\) reaches the bottom pair for \((8)\).
For the edge matrix \(H_j\), the common swap gives \(H_jS=SH_j\) for the swap matrix \(S\).
Both column sums are \(1\), so \(H_j\in\{I,S\}\).
The bottom Levi \(\mathbf J_{\rm bot}\) is untwisted. Thus, the chain is \(F_r\)-stable, with maps \(R_{\mathbf J_j}^{\mathbf J_{j-1}}\) and \({}^*R_{\mathbf J_j}^{\mathbf J_{j-1}}\) on field extensions.
At anchor \((8)\), Proposition~\ref{exc:e7-four-linear-compare} gives both actions with \(k\).
Since \(2f_2\mid\ell-1\), the alternative detector has scalar \(\beta\in\mu_{2f_2}\) with \(\beta^f=k\).
Thus, the pair sign is \((a/r)^f\), with twist \(k^e\) at \(U\).

Locally mark the eight letters by \(w=\varepsilon w_0\), where \(w_0\) has cycle type \(4^2\).
Specifically, for opposite letters \(i,i'\), the vectors \(b_i=e_i-e_{i'}\) form an orthogonal frame in \(V_d\).
A perpendicular root is constant on \(i,i'\). No root \(e_u-e_v\) qualifies.
The half-roots have \(2\) positive and \(2\) negative pairs. They give \(3\) perpendicular lines \(\gamma_j\).
On each, \(\gamma_j(s)=-1\).
The frame lattice \(Q_0=\sum_i\Z b_i\) has \(\kappa|_{Q_0}=1\) and \(\kappa=-1\) on \(h+Q_0\), where \(h=\frac12\sum_i b_i\).
The letter permutations give \(W(B_4)\) on the frame. Put \(b=(-I)\prod_i(i\,i')\). Then, \(b(b_i)=b_i\), \(b(\gamma_j)=-\gamma_j\) and \(b(s)=zs\) in the residual \(\mathbf L\).
Thus, the regular source restricts to \(\psi+\psi^\delta\).
The relative stabilizer lies in \(\Cen_{W(B_4)}(w)\).
On the frame, the mark \(c\) has two negative \(2\)-cycles, so this stabilizer is \(C_4\wr S_2\), attained by pure lifts.

Each factor \(\mathrm{SL}_2(q)\) has \(2\) quadratic constituents.
The signs from \(L\) are all triples with \(\epsilon_1\epsilon_2\epsilon_3=1\). Thus, there are \(2\) orbits of size \(4\).
The multiplicity-free restriction to \(H\) gives one orbit per source.
Choose the same nondegenerate \(\F_q/\F_r\)-trace character \(\vartheta_j\) on each pinned group \(U_{\gamma_j}\).
The \(\vartheta_j\)-conditions select one tensor with multiplicity \(1\) in \(\psi\).
The pure permutations fix its line \(E\), so they fix \(\psi\).
The other source \(\psi^\delta\) lacks the selected tensor, with \(\delta\) a noninner diagonal.

The separating line \(\gamma_0\) is the exterior line of Lemma~\ref{exc:e7-four-linear-rotations}.
Take its prime-field marking lift \(v\) over \(c\), with marked field relation \(U^f=v^{-1}\).
\(u_i\) swaps the other lines, while \(u_1u_2\) fixes them.
Thus, the section gives \(\lambda_0\) on pure lifts \(g\), which satisfy \(\vartheta_0^g=\vartheta_0\).
Let \(D_B\) denote the pure preimage.
Given \(g\in D_B\), the intertwiner has scalar \(\lambda_0(g)\) on \(E\).
Thus, \(\psi\) extends to \(LD_B\) as in Lemma~\ref{exc:e7-four-linear-detector}.
The field scalar \(\beta\) satisfies \(\beta^f=\lambda_0(v)^{-1}\).
Next, for the relative \(\eta\) take \(\alpha^f=\eta(c^{-1})/\eta(1)\).
Both \(\alpha,\beta\) can be chosen in \(\mu_{df_2}\), fixed by \(\mathcal H_\ell\).
The relative values lie in \(\Q(i)\).
Clifford induction gives \(14\) labels per source, in bijection with the \(4\)-quotients.

The sum \(\mu\) of oriented coroots satisfies \(\mu(-1)=z\).
If \(2\nmid f\), the nonsquare diagonal over \(\F_r\) swaps the determinant orbits.
Its three positions are nonsquare.
In the regular overgroup, \(\delta g=g\delta\) for pure lifts \(g\), and \(\delta U=U\delta\).
The coefficient correction \(\mu(\sqrt a)\) from Lemma~\ref{exc:e7-four-linear-detector} gives permutation sign \((a/r)^f\).
If \(2\nmid f\), the odd normalization applies.

If \(2\mid f\), the corrector \(t=\mu(\sqrt a)\) lies in \(L\), and \(F_r(t)=tz^e\). Thus, the twist is \(k^e\).
Given a nonsquare \(b\in\F_q\), put \(y=\mu(\sqrt b)\). The lift \(V=yF_r(y)^{-1}U\) fixes the translated trace \(\vartheta_j^y\).
Its multiplier is rational since \(F_q(y)=yz\).
Since \(vy=yv\), multiplication of the field translates gives \(V^f=zv^{-1}\).
Multiply the line scalar at \(V\) by \(\beta_1\in\mu_{2f_2}\) with \(\beta_1^f=k\).
If \(u=yF_r(y)^{-1}\), \(tu=ut\). Thus, the twist at \(V\) is also \(k^e\).
The global twists at \(U,V\) are both \(k^e\).
On the regular scalar torus, extend \(k\) as in Proposition~\ref{exc:e7-four-faithful-compare}.
\end{proof}

\subsectionanchor{exc:e7-connected-nonscalar}

\begin{proposition}[The subsystem character at order four]
\label{exc:e7-connected-four-eight}\leavevmode\hypertarget{work-E7T40}{}
At \(d=4\) the connected involution gives \(\succeq_c\) at \(\N_G(P)\), for \(P\in\Syl_\ell(G)\).
The adjoint field extensions \(\widehat\chi,\widehat\psi\) are \(\mathcal H_\ell\)-fixed.
The domain has size \(76\).
\end{proposition}
\begin{proof}
First, we put \(E_7\) in \((e_7+e_8)^\perp\), with exterior root \(b=e_7-e_8\).
The perpendicular subsystem is \(D_6\) on \(e_1,\ldots,e_6\).
In the adjoint algebraic group \(\mathbf D\), set \(\mathbf K=\langle\mathbf T,U_\alpha:\alpha\in\{\pm b\}\cup D_6\rangle\).
With the full \(\mathbf T\), we have that the dual is \(\mathbf K^*\simeq\Cen_{\mathbf D^*}(s)^\circ\) for \(s=b^\vee(-1)\).
Since \(s\in\Z(\mathbf K^*)\), it defines a quadratic \(\kappa\in\Irr(\mathbf K^F)\).
On a rational maximal torus \(T_1\), \(\kappa|_{T_1}\) is dual to \(s\).
This determines \(\kappa|_L\) on a common Levi \(L\ge T_1\) \citebyparen{ExcDM}.
Also, the pinned \(\phi\) fixes \(\kappa\). Thus, \(\widehat\kappa(a\phi^j)=\kappa(a)\) gives a rational extension.

Put \(V=\langle e_1,\ldots,e_4\rangle\).
Let \(w\in W(D_6)\) have two negative \(2\)-cycles on \(V\), fixing the other coordinates.
Choose its Tits lift \(n\) over \(\F_r\) in \(\mathbf K\).
With \(F=\operatorname{Int}(n)F_q\), the primitive torus \(\mathbf A\) has \(|\mathbf A^F|=\Phi_4(q)^2\).
The ambient degrees give \(P_D\in\Syl_\ell(D)\) in \(\mathbf A^F\), including \((\ell,d)=(5,4)\).
Next, we set \(L=C_{\mathbf D}(\mathbf A)^F\) and \(M=N_D(\mathbf A)\).
On \(S\), Proposition~\ref{exc:e7-quartic-geometry} gives \(\N_S(\mathbf A)=\N_S(P_D)\).
Choose a rational maximal torus \(T_0\le L\). By \citeby[Theorem~21.7]{MalleTesterman} on its covering torus, \(T_0\to D/S\) is onto.
\(T_0\) centralizes \(P_D\), so Sylow conjugacy gives \(M=\N_D(P_D)\).
The quotient \(G\to S\) gives \(P\simeq P_D\).

The perpendicular roots are \(e_5-e_6,e_5+e_6,b\).
Every half-root has nonzero \(V\)-projection.
Hence, \(C_{\mathbf D}(\mathbf A)=C_{\mathbf K}(\mathbf A)=\mathbf L\).
The sources are \(\kappa|_L\lambda\), with \(\lambda\) given by \(1,\mathrm{St}\) on the three factors over \(q\).
Because \(\Z(\mathbf L)\) is connected, \(L\) maps onto \((\mathbf L/\Z(\mathbf L))^F\) by \citeby[corollary to Theorem~1]{LangFF}.
Since \(\mathbf A\le\Z(\mathbf L)\), these exhaust Sylow-torus labels in \(\mathbf K^*\).
Central isotypy gives \(\lambda\) across the isogenies \citebyparen[\S\S4.3--4.4]{RSST}.

Let \(M_0=N_{\mathbf K}(\mathbf A)^F\).
The common Weyl kernel \(W_L\) fixes \(s\), and a transporter of its \(L^*\)-class has a representative in \(W(\Cen(s)^\circ)=W(\mathbf K)\).
By \citeby[corollary to Theorem~1]{LangFF} on \(\mathbf L\), choose rational representatives in \(M_0\).
Thus, \(M_0\) stabilizes the entire \(L\)-series.
Geometrically the action on \(V\) is \(W(B_4)\), since an odd sign on \(V\) is compensated on \(e_5\) or \(e_6\).
Also, we obtain the rational quotient \(C_{W(B_4)}(w|_V)\).
At \(4\) it is \(C_4\wr S_2\).
On the two \(D_6\)-lines the sign is \((-1)^{j_1+j_2}\) for rotation exponents \(j_1,j_2\).

At \(d=4\), the inertia \(B_\lambda=C_4\wr S_2\) if the \(D_6\)-labels are equal.
Otherwise, \(B_\lambda=A_{\mathrm{ev}}\rtimes\langle\pi\rangle\), with even-sum rotations \(A_{\mathrm{ev}}\) and swap \(\pi\).
Let \(A_0\) be the rotation subgroup.
If \(\theta^\pi=\theta\) for \(\theta\in\Irr(A_0)\), its extension has value \(1\) at \(\pi\).
Otherwise, \(\operatorname{Ind}_{A_0}^{B_\lambda}\theta\) is irreducible.
Thus, \(\Q(\eta)\subseteq\Q(i)\) for \(\eta\in\Irr(B_\lambda)\).

The full wreath product has \(2\cdot4+\binom42=14\) labels.
Since \((\pi-1)A_{\mathrm{ev}}=\langle(2,2)\rangle\), we have \(|\Irr(A_{\mathrm{ev}})^\pi|=4\).
The unequal orbit gives \(2\cdot4+(8-4)/2=10\).
There are \(2\) exterior choices, giving \(2(2\cdot14+10)=76\).

\hypertarget{work-E7T41}{}
Choose a Lang transporter in \(\mathbf K\) for the mark. Then \(U\) acts by \(F_r\) with \(U^f=n^{-1}\) on the transported \(\widehat\kappa\).
Given a factor over \(\F_{q_i}\), the flag module \(\Q[\mathbb P^1(\F_{q_i})]\) has constants \(V_{i,1}\) and augmentation \(V_{i,\mathrm{St}}\).
If \(\lambda=(\lambda_i)\), choose \(\bigotimes_i V_{i,\lambda_i}\).
The flag action permutes the \(V_{i,\lambda_i}\) and gives \(U^f=n^{-1}\) on their tensor product.
Since \(U\) fixes \(B_\lambda\) and \(w^{-1}\in\Z(B_\lambda)\), we extend the inflated \(\eta\) by scalar \(\alpha\) with \(\alpha^f=\eta(w^{-1})/\eta(1)\).
We can take \(\alpha\in\mu_{df_2}\) since \(d\) is a power of \(2\) and \(df_2\mid\ell-1\).
All three factors are \(\mathcal H_\ell\)-fixed.
Let \(I_\lambda=I_M(\kappa|_L\lambda)\) and \(\widehat\tau_{\lambda,\eta}\) be the tensor model on \(I_\lambda\langle U\rangle\).
Then, \(\operatorname{Ind}_{I_\lambda\langle U\rangle}^{M\langle U\rangle}\widehat\tau_{\lambda,\eta}\) restricts to \(\chi_{\lambda,\eta}=\operatorname{Ind}_{I_\lambda}^M\tau_{\lambda,\eta}\), irreducible by Clifford theory.
Since \(P_D\le L\), the indices are prime to \(\ell\).

The dual \(A_1D_6\) gives eligible global labels \((\lambda,\eta)\) on its Sylow torus \(\mathbf A^*\), with the computed line action.
\(s\mapsto zs\) on \(L\)-series is the twist by \(1\ne\epsilon\in\Irr(D/S)\).
By \citeby[Proposition~11.9, Steps~1--2]{FeitMS}, the restrictions \(\chi|_S\) are distinct irreducibles.
By \citeby[Lemma~5.2 and Problem~5.3]{IsaacsCT}, \(\chi_{\lambda,\eta}|_{M\cap S}\) are distinct irreducibles as well.
Since \(T_0\) maps onto \(D/S\), \(M\langle U\rangle\) covers the outer stabilizer.
The map \(G\to S\) gives central sign \(+1\).
The local argument and Lemma~\ref{exc:e7-connected-domain} give \(\mu_h^{\rm glob}=\mu_h^{\rm loc}=1\).
\end{proof}


\subsectionanchor{exc:e7-line-split}

\begin{lemma}[The field extensions on the two global summands]
\label{exc:e7-line-split-global}\leavevmode\hypertarget{work-E7T60}{}
Let \(G=E_{7,\mathrm{sc}}(q)\) with \(q=r^f\) odd.
By {\rm \citeby[proof of Proposition~11.21, Step~1]{FeitMS}},
the involution \(\bar s\) has connected type \(E_6T_1\).
For \(v=2\omega_7^\vee\), we have \(z=v(-1)\) and \(n_0^2=z\)
for the longest Tits representative \(n_0\).
Next, in the split \(E_6\)-form, we put \(\phi=F_r\), \(k=(-1)^{(q-1)/2}\) and \(j^2=k\).
The choice \(-j\) swaps the pair labels.
If \(2\nmid \ell\) and \(\ell\ne r\) and eligible split \(\tau\), the pair \(\{\chi_+,\chi_-\}\) extends over \(G\rtimes\langle\phi\rangle\).
If \(\sigma\in\mathcal H_\ell\), the permutation sign on extensions is
\(\frac{\sigma(j\sqrt q)}{j\sqrt q}.\)
The diagonal swaps \(\chi_+,\chi_-\). If \(2\nmid f\), we have that a diagonal \(d\) acts on both extensions. If \(2\mid f\), we have that both extensions are \(\mathcal H_\ell\)-fixed.
\end{lemma}
\begin{proof}
Let \(\mathbf K\) be the split Levi of type \(E_6T_1\), with parabolic \(KR\) and radical \(R\).
The element \(\bar s\in\Z(\mathbf K^*)\) gives the quadratic character \(\kappa\) of \(K\).
Next, we write \(\pi:K\to K_{\mathrm{ad}}\) for the map onto adjoint \(E_6\), and set \(\lambda=\kappa(\tau\circ\pi)\).
In a regular inclusion \(G\le\widetilde G\), we have that the lift \(s\) has \(\Cen_{\widetilde G^*}(s)=\widetilde K^*\).
Thus, its Jordan parent is \(\operatorname{Ind}_{\widetilde KR}^{\widetilde G}\widetilde\lambda\), irreducible.
The Levi \(\widetilde K\) surjects onto \(\widetilde G/G\).
Central twists and unipotent isotypy give \(\widetilde\lambda|_K=\lambda\).
By \citeby[Problem~5.2]{IsaacsCT}, the parent restricts to \(V=\operatorname{Ind}_{KR}^G\lambda\).
By \citeby[proof of Proposition~11.21, Step~2]{FeitMS}, its character is \(\chi_++\chi_-\).
The diagonal swaps \(\chi_+,\chi_-\). Thus, \(\chi_+(1)=\chi_-(1)\).

On \(K_{\mathrm{ad}}\), \(n_0\) induces the inner-graph \(\gamma\) with \(\gamma^2=1\) and \(\gamma\phi=\phi\gamma\).
Next, on \(\langle K_{\mathrm{ad}},\gamma,\phi\rangle\), we choose \(\widehat\tau\) fixed by \(\mathcal H_\ell\) as in \citeby[Theorems~7.4 and~7.5, proof of Theorem~8.5]{RSST}.
Opposition fixes \(\kappa\). Its extension has values \(j\) at \(n_0\) and \(1\) at \(\phi\).
The operators \(X(n_0),X(\phi)\) give an extension of \(\lambda\), since \(X(n_0)X(\phi)=X(\phi)X(n_0)\) and \(X(n_0)^2=kI\).
On \(\langle K,\phi\rangle\), the coefficient transform is equivalent to \(X\).
Also, on the \(n_0\)-coset the scalar is \(\sigma(j)/j\).

By \citeby[proof of Proposition~4.16]{FeitMS}, the invariant form on \(X\) gives the coset-sum form on \(V\).
Let \(A\) have kernel supported on \((KR)n_0(KR)\), with value \(X(n_0)\) at \(n_0\), or \(X(n_0)^{-1}\) for the inverse-kernel convention.
Since \(KR\cap n_0(KR)n_0^{-1}=K\), the kernel covariance holds.
Since \(n_0^2=z\), unitarity gives \(A=A^*\).
Its blocks satisfy \(A_{xx}=0\), with \(|R|\) unitary blocks per row.
Hence,
\(\operatorname{tr}A=0,\qquad \operatorname{tr}(A^*A)=|R|\dim V .\)
The eigenvalues \(a_\pm\) are real and \(a_++a_-=0\).
The root counts \(63,36\) give \(|R|=q^{27}\), so \(a_\pm=\pm q^{27/2}\).
The field action satisfies \(\phi A=A\phi\).
Thus, its eigenspaces \(V_\pm\) give \(\widehat\chi_\pm\).
An equivalence on \(\langle K,\phi\rangle\) carries \(A^\sigma\) to \((\sigma(j)/j)A\), by the kernel value at \(n_0\).
Thus, the permutation sign is \(\sigma(j\sqrt q)/(j\sqrt q)\) on the extensions.

If \(2\nmid f\), the one-torus inclusion gives \(d=[v(t),b]\) with \(t^{r-1}=b^{r-1}=-1\).
Then, \(d\) is rational and noninner over \(\F_q\).
It centralizes \(K'\), with \(d\phi=\phi d\) and \(d(KR)d^{-1}=KR\).
The commutator \([d,n_0]\) is \(v(t^2)\) up to inversion, of \(\kappa\)-value \(-1\).
Indeed, inversion takes \(s\) to \(zs\). The quotient twist \(\epsilon\) has \(\epsilon(d)=-1\).
Therefore, \(dAd^{-1}=-A\) and \(d\) swaps the extensions.
If \(2\mid f\), \(j,\sqrt q\in\Q\), so \(\widehat\chi_\pm^\sigma=\widehat\chi_\pm\).
\end{proof}

\begin{proposition}[The split form at order four]
\label{exc:e7-line-split-even}\leavevmode\hypertarget{work-E7T64}{}
At \(d=\operatorname{ord}_\ell(q)=4\), we have that each eligible split \(E_6T_1\)-pair gives \(\succeq_c\) at \(\N_G(P)\).
The relative labels are \(\Irr(C_{W(F_4)}(b))\) for the primitive mark \(b\).
The extensions \(\widehat\chi_\pm\) are from {\rm Lemma~\ref{exc:e7-line-split-global}}.
\end{proposition}
\begin{proof}
First, let \(V_4=\langle e_1,\ldots,e_4\rangle\) in the signed \(D_5\le E_6\).
No \(E_6\)-root is perpendicular to \(V_4\). A \(D_5\)-root needs \(2\) coordinates, and half-spin roots meet \(V_4\).
Orient the three perpendicular roots \(\beta_i\) by \(\langle\beta_i,v\rangle>0\).
Since \(\omega_7^\vee\) is minuscule, \(\langle\beta_i,v\rangle=2\) and orthogonal projection gives \(v=\sum_{i=1}^3\beta_i^\vee\).
Next, for the primitive \(D_4\), put \(\mathcal D=Q(D_4)^\vee/Q(D_4)\).
The lattice \(Q(D_4)\perp Q(A_1^3)\) has index \(4\) in \(Q(E_7)\).
Its gluing pairs the three nonzero classes of \(\mathcal D\) with the
three nonzero even-weight classes of \(Q(A_1^3)^\vee/Q(A_1^3)\):
all these classes have norm \(1\) modulo \(2\).
Thus, the isometries act on \(\mathcal D\setminus\{0\}\) as on the lines \(\langle\beta_i\rangle\).
The based lifts fix \(v\), and give the stabilizer of \(V_4\) in \(W(E_6)\).
In \(W(E_7)\) the kernel on \(V_4\) is generated by \(s_{\beta_1},s_{\beta_2},s_{\beta_3}\).
Let \(b\) have two negative \(2\)-cycles on \(V_4\). The residual permutation has order dividing \(6\), so it has no primitive fourth eigenvalue.
Take the Tits lift \(n\) in the derived \(E_6\) over \(\F_r\) and put \(F=\operatorname{Int}(n)F_q\).
The inner twist is split on \(E_6\).
The primitive torus \(\mathbf A\) contains \(P\in\Syl_\ell(G)\) by the degrees, including \((\ell,d)=(5,4)\).
Lemma~\ref{exc:e7-last-normalizers} gives \(M=\N_G(\mathbf A)=\N_G(P)\).

Put \(\mathbf T=C_{\mathbf K}(\mathbf A)\), a torus since no \(E_6\)-root is perpendicular to \(V_4\).
With \(T=\mathbf T^F\), set \(C=N_{\mathbf K}(\mathbf A)^F\) and \(L=C_{\mathbf G}(\mathbf A)^F\).
Lang on \(\mathbf T\) and the connected ambient Levi gives
\(M=LC,\quad C\cap L=T,\quad M/L\simeq C/T=B=C_{W(F_4)}(b).\)
Thus, \(B\) is the relative group in \(E_6\) on \(\mathbf A^*\).
The labels are \(\eta\in\Irr(B)\) by \citeby[\S4.4]{RSST}.
The index \(J(\bar s)\) of Lemma~\ref{exc:e7-line-involution-local} is \(\Phi_2^3\Phi_6\Phi_{10}\Phi_{18}\Phi_7\Phi_{14}\) up to sign.
It is prime to \(\ell\) at \(d=4\). Since \(P\le T\), we have \(\ell\nmid|B|\).

Set \(R_\pm=(\prod_{i=1}^3 U_{\pm\beta_i})^F\le L\).
Their orders are \(q^3\) even when \(F\) permutes roots.
The group \(C\) normalizes both, so \(H=R_+C\le M\) and \(H\cap L=R_+T\).
Also \(C^{n_0}=C\), \(R_+^{n_0}=R_-\), and \(n_0n=nn_0\).
Hence, \(H\cap H^{n_0}=C\).
Write \(\vartheta(uc)=\kappa(c)\) for \(u\in R_+\) and \(c\in C\).
With \(V_0=\operatorname{Ind}_H^M\vartheta\), \citeby[Problem~5.2]{IsaacsCT} gives
\(V_0|_L=\operatorname{Ind}_{R_+T}^L(\vartheta|_{R_+T}),\)
the principal induction at \(\theta=\kappa|_T\).
Its endomorphism algebra has dimension \(2\).
Indeed, \(W_L\) fixes the line of \(v\) through \(\{1,\omega_0\}\), where \(\omega_0=\prod_i s_{\beta_i}\). Also, both fix \(\bar s\).
The element \(\omega_0\) is rational and takes \(s\) to \(zs\).
The toral parent has Weyl stabilizer \(1\), and \(V_0|_L\) has constituents \(\xi_+,\xi_-\), each of multiplicity \(1\).

Next, we extend \(\kappa|_C\) to \(C\langle n_0\rangle\) by value \(j\) at \(n_0\).
The operator \(A_L\) with kernel on \(Hn_0H\) and value \(j\) at \(n_0\) satisfies \(A_L=A_L^*\), and \((A_L)_{xx}=0\) by Lemma~\ref{exc:e7-line-split-global}.
The eigenspaces \(W_\pm\) extend \(\xi_\pm\) to \(M\).
The rational diagonal \(\delta=[v(t),b_0]\) with \(t^{q-1}=b_0^{q-1}=-1\) centralizes \(C\) and normalizes \(H\).
The regular quotient calculation gives \(\delta A_L\delta^{-1}=-A_L\), so \(\dim W_+=\dim W_-\).
Each row has \([H:C]=q^3\) unitary entries, giving eigenvalues \(\pm q^{3/2}\) by the trace norm.
Since \(q^{27/2}/q^{3/2}=q^{12}\), the signs coincide.

With the marked \(U\) we have \(U^f=n^{-1}\), with \(n\) rational in derived \(E_6\) and \(\kappa(n)=1\).
The source extension has \(\widehat\vartheta(U)=1\).
On the field module \(UA_L=A_LU\), giving eigenspace extensions \(\widehat\xi_\pm\).
On \(M\), we obtain \(\widehat\xi_\pm|_M(\eta\circ\pi_M)\) by \citeby[Corollary~6.17]{IsaacsCT} with \(\pi_M:M\to B\).
The relative \(\eta\)'s are \(\mathcal H_\ell\)-fixed by \citeby[Theorem~4.1 and Lemma~4.3]{RSST}.

Since \(U\) fixes \(B\), we choose \(\alpha\in\mu_{df_{[d]}}\) with \(\alpha^f=\eta(b^{-1})/\eta(1)\).
Lemma~\ref{red:field-root-normalization}, with \(m=d\), gives \(df_{[d]}\mid\ell-1\). Hence, \(\alpha^\sigma=\alpha\) and the extension is fixed.
If \(2\nmid f\), take the diagonal \(\delta_r\) of Lemma~\ref{exc:e7-line-split-global}, with Lang transporter in \(\mathbf K'\).
Then \(\delta_rc=c\delta_r\) for \(c\in C\), and \(\delta_rU=U\delta_r\).
If \(2\mid f\), \(\xi_\pm^\sigma=\xi_\pm\), so no diagonal coset returns \(\xi_\pm\).
On the regular scalar torus, choose \(\nu\) with \(\nu(z)=k\) on both sides by Proposition~\ref{exc:e7-four-faithful-compare}.
Thus, \(\succeq_c\) holds at \(M=\N_G(P)\).
\end{proof}

\subsectionanchor{exc:e7-line-twisted}

\begin{lemma}[The simultaneous trace on the three residual lines]
\label{exc:e7-line-twisted-local}\leavevmode\hypertarget{work-E7T74}{}
Let \(G=E_{7,\mathrm{sc}}(q)\) with \(q=r^f\) odd.
For the other rational \(E_6T_1\)-form of \(\bar s\), the derived type is \({}^{2}E_6\).
We obtain the central sign \(k=(-1)^{(q+1)/2}\).
Suppose that \(d=\operatorname{ord}_\ell(q)=4\), so \(\operatorname{ord}_\ell(-q)=4\).
The index \(J(\bar s)\) of {\rm Lemma~\ref{exc:e7-line-involution-local}} is prime to \(\ell\).
The residual Levi has two characters \(\psi_\pm\) over \(\bar s\), fixed by \(M=\N_G(P)\).
Each gives labels \(\eta\in\Irr(B)\), with \(B\) from {\rm Proposition~\ref{exc:e7-line-split-even}}.
If \(\sigma\in\mathcal H_\ell\) acts on \(\mu_r\) by \(a\), the permutation sign is \((a/r)^f\) at each \(\eta\).
If \(2\mid f\), the twist at \(U\) is \((a/r)\).
\end{lemma}
\begin{proof}
The twisted mark is \(-b\) for split mark \(b\).
The primitive space \(V_4\) has the same perpendicular roots \(\beta_i\).
Indeed, \(\Phi_4(-X)=\Phi_4(X)\).
The extra eigenvalues have orders dividing \(2\) or \(6\).
Thus, \(\mathbf A,L,M\) are taken with the twisted Frobenius \(F\).
If \(v=2\omega_7^\vee\), we have that the stabilizer of \(\langle v\rangle\) in \(W_L\) is generated by simultaneous opposition \(\omega_0\).
It swaps \(s,zs\) and satisfies \(\omega_0(-b)=(-b)\omega_0\).
In \(\widetilde L^*\), the centralizer of \(s\) is a torus.
The parent \(\widetilde\psi\) has only the quadratic self-twist \(\epsilon\).
Thus, \(\widetilde\psi|_L=\psi_++\psi_-\), with the summands swapped by \(\delta\).
The sum is rational since \(\bar s^2=1\) and the unipotent label is \(1\).

In derived \(E_6\), Lemma~\ref{exc:e7-four-projective} gives pure lifts on \(\beta_i\).
Their kernel is \(\mathbf A\), and they centralize the diagonal \(\mathrm{SL}_2\)-group \(\Delta\).
Put \(c=-b\) on \(V_4\), with the pinned action on \(\beta_i\).
Since \(-I\in W(D_4)\), Lang on \(\mathbf A\) gives the lift \(n_c\) over \(\F_r\).
Also, the extra lift \(n_\Delta\in\Delta\) is longest on residual \(\mathrm{SL}_2\)-factors.
By Lang in \(\Delta\), we obtain the model \(F=\operatorname{Int}(n_c)F_q\) and the corresponding Levi series.
With \(D_0\) the rational pure lifts, we have
\(M=LD_0,\quad L\cap D_0=\mathbf A^F,\quad D_0/\mathbf A^F=B=C_{W(F_4)}(b).\)
The old torus weight is \(\kappa=\kappa_6|_T\), where \(\kappa_6\) is linear on \(K\).
It is trivial on \((\mathbf K')^F\), with \(\mathbf K'\) the simply connected derived group.
Since \(\mathbf A\le\mathbf K'\), \(\kappa|_{\mathbf A^F}=1\).
The Lang change in \(\Delta\) centralizes \(\mathbf A\).
Thus, the pure lifts fix \(\kappa\) and the transported \(L\)-series.

Set \(R_+=(\prod_i U_{\beta_i})^F\).
An orbit \(\mathcal O\) gives coordinate \(u_{\mathcal O}\in\F_{q^{|\mathcal O|}}\).
Next, we define \(\lambda(u)=\zeta_r^{\sum_{\mathcal O}\operatorname{Tr}_{\F_{q^{|\mathcal O|}}/\F_r}(u_{\mathcal O})}\).
The regular induction detects \(\widetilde\psi\) with multiplicity \(1\).
Thus, \(\lambda\) detects one \(\psi_\pm\) with multiplicity \(1\), and \(\lambda^g=\lambda\) for \(g\in D_0\) by the orbit trace.
Put \(\mu=\sum_i\beta_i^\vee\). Then \(\mu(\sqrt t)\) scales all three coordinates by \(t\in\F_q^\times\).
The value \(\mu(-1)=z\) in either pinning.
If \(t\in(\F_q^\times)^2\), \(\mu(\sqrt t)\in L\).
Otherwise, \(F_q(\mu(\sqrt t))=\mu(\sqrt t)z\). Then, \(b_q^q=-b_q\) gives the rational diagonal \([\mu(\sqrt t),b_q]\), selecting the other \(\psi_\pm\).
Thus, both characters are \(M\)-fixed because \(D_0\) fixes both trace conditions.

On \(J=R_+\langle z\rangle D_0\), we extend \(\lambda\) by \(\lambda_{\rm ext}|_{D_0}=1\) and \(\lambda_{\rm ext}(z)=k\).
Indeed, \(z\notin D_0\) and the weight on \(\mathbf A^F\) is trivial.
We have \(M=LJ\) and \(L\cap J=R_+\mathbf A^F\langle z\rangle\).
Thus, \((\operatorname{Ind}_J^M\lambda_{\rm ext})|_L=\operatorname{Ind}_{L\cap J}^L(\lambda_{\rm ext}|_{L\cap J})\), the central summand of \(\Gamma_\lambda=\operatorname{Ind}_{R_+}^L\lambda\) at the chosen weight.
Select \(\psi_+\) by this trace.
Multiplicity \(1\) gives the unique constituent \(\widehat\psi_+\) over \(\psi_+\).
The translated trace gives \(\widehat\psi_-\).
By \citeby[Corollary~6.17]{IsaacsCT}, we obtain precisely the labels \(\widehat\psi_\pm(\eta\circ\pi)\) for \(\eta\in\Irr(B)\) and \(\pi:M\to B\).
Globally the toral centralizer in twisted \({}^{2}E_6\) gives the labels \(\Irr(B)\) by \citeby[\S4.4]{RSST}, since \(C(b)=C(-b)\) on \(V_4\).

Let \(U\) act as \(F_r\), with \(U^f=n_c^{-1}\).
The Lang transport gives lift \(l_0U\) for some \(l_0\in L\).
On the first line set \(U=1\) as operator, since \(n_c\in D_0\).
Given \(\eta\), choose \(\alpha\in\mu_{df_{[d]}}\) with \(\alpha^f=\eta(c^{-1})/\eta(1)\).
The split conductor bounds give \(\eta^\sigma=\eta,\ \alpha^\sigma=\alpha\).
If \(2\mid f\), we choose nonsquare \(t\in\F_q\) and put \(y=\mu(\sqrt t)\).
The field lift \(U'=yF_r(y)^{-1}U\) fixes the trace \(\lambda^y\).
The rational multiplier \(u=yF_r(y)^{-1}\) gives \((U')^f=zn_c^{-1}\) by telescoping.
On the second line, \(\beta\in\mu_{2f_2}\) with \(\beta^f=k\).
For exponent \(a\) on \(\mu_r\), the correction \(t_a=\mu(\sqrt a)\) is rational over \(\F_q\) and centralizes \(D_0,y\).
Since \(F_r(t_a)=t_az^e\), \((-1)^e=(a/r)\), both line scalars acquire \(k^e=(a/r)\) at their field lifts.
On \(M\) the twist is trivial. Multiplicity \(1\) gives those twists on \(\widehat\psi_\pm\).

If \(2\nmid f\), we choose nonsquare \(t\in\F_r\).
The traces satisfy \(\lambda^{F_r}=\lambda\) and \((\lambda^y)^{F_r}=\lambda^y\).
The diagonal \(\delta=[\mu(\sqrt t),b_0]\) with \(b_0^r=-b_0\) is rational, centralizes \(D_0\) and satisfies \(\delta U=U\delta\).
It swaps the classes and \(\delta^2=[\mu(t),b_0^2]\), an inner factor times an \(\F_r\)-scalar.
The corrector for \(a\) is prime-field inner if \((a/r)=1\), or \(\delta\) times inner if \((a/r)=-1\).
Thus, the extension permutation has sign \((a/r)^f\).
\end{proof}

\begin{lemma}[Twisted global labels at order four]
\label{exc:e7-line-twisted-four}
At \(d=4\), global pairs match \(\psi_\pm\) in {\rm Lemma~\ref{exc:e7-line-twisted-local}}.
The rational cuspidal source \(\rho_{\rm cusp}\) is from {\rm Proposition~\ref{exc:e7-line-involution-cusp}}.

\end{lemma}
\begin{proof}
For the \(25\) principal labels, Proposition~\ref{exc:e7-line-involution-hc} takes parabolic \(Q\) independent of \(d\).
Its cuspidal sources \(\rho_\pm\) give disjoint induced supports \(S_\pm\).
Each pair \(\{\chi_+,\chi_-\}\) meets each \(S_\pm\) at Borel multiplicity \(m_\chi\).
The Bruhat intertwining lines \(\langle T_w\rangle\) are \(F_r\)-stable.
The generator \(T_w\) has nonzero scalar on fixed \(\chi_w\) of multiplicity \(1\), so \(F_r(T_w)=T_w\).
On \(V_\chi\otimes E_\chi\) the normalized field action gives \(F_r|_{E_\chi}=1\).
Thus, \(\mu_{\rm tar}(U)=\mu_{\rm src}(U)\) for every \(m_\chi\).
The normalization needs \(2f_2\mid\ell-1\), which holds for \(d=4\).
Consequently, the global sign is \((a/r)^f\) with twist \((a/r)\) at \(U\) when \(2\mid f\).

In \({}^{2}E_6\), the nonprincipal noncuspidal degrees are \(D\) and \(q^9D\), with
\(D=q^4\Phi_1(q)^3\Phi_3(q)^2\Phi_4(q)^2\Phi_8(q)\Phi_{12}(q).\)
Since \(\Phi_4(q)\mid D\), both degrees are divisible by \(\ell\).
The cubic degree \(D_{\rm cub}\) is from Lemma~\ref{exc:e7-line-involution-local} at \(x=-q\).
The factor \(\Phi_4(x)\) excludes them at \(d=4\).
The rational cuspidal degree is
\(D_{\rm rat}=q^7(q-1)^4\Phi_8(q)\Phi_{10}(q)\Phi_{12}(q)\Phi_{18}(q)/6 .\)
If \(d=4\), no index \(4\ell^a\) occurs, so this degree is \(\ell'\).

If \(d=4\), Proposition~\ref{exc:e7-line-involution-cusp} gives matrices \(A_s,A_c\) for \(A_2(q)A_1(q^3)\Phi_3\).
Their column sums are \(\pm1\), each with an odd entry.
Thus, \(A_s,A_c\) transfer the semisimple permutation via \(\rho_{\rm cusp}\) to the cuspidal pair.
If \(2\mid f\), the relative mark \(c\) has order \(3\) modulo the Levi.
Since \((3,f_2)=1\), we choose \(c_0\in\langle c\rangle\) with \(c_0^{f_2}=c\).
The bimodule action of \(C_{f_2}\) transfers twists along odd entries of \(A_s,A_c\).
The characters of \(C_{f_2}\) are \(\HH\)-fixed since \(f_2\mid\ell-1\).
The odd quotient gives \(\widetilde\chi_{\rm odd}\), the unique real extension.
If \(k=-1\), the Whittaker twist at \(U\) is \((a/r)\) with the \(2f_2\)-root normalization.
If \(2\nmid f\), the prime-field diagonal gives \(h_0\) on the odd extension torsor \(Y\), with \(|Y^{h_0}|=1\).
Hence, \(\rho_{\rm cusp}\) gives both actions at \(d=4\).
\end{proof}

\subsectionanchor{exc:e7-line-cubic-block}


\subsectionanchor{exc:e7-line-odd-orders}
Fix split \(\bar s\) of Lemma~\ref{exc:e7-line-split-global}.
Next, we put \(W_6=W(E_6)\), and let \(\mathbf K\) be the split Levi of type \(E_6T_1\).
Next, we write \(v=2\omega_7^\vee\) and \(j^2=k=(-1)^{(q-1)/2}\), with \(q=r^f\).
Up to a power of \(2\), the Jordan index is
\(J=(q^5+1)(q^9+1)\frac{q^{14}-1}{q-1} =(\Phi_2^3\Phi_6\Phi_{10}\Phi_{18}\Phi_7\Phi_{14})(q).\)
By \citeby[Proposition~11.5.6]{ExcDM}, the unipotent label \(\lambda\) gives \(\chi(1)_\ell=(J\lambda(1))_\ell\).
The degrees of \(E_7\) are \(2,6,8,10,12,14,18\).
For odd \(\ell\ne r\), \(\ell\mid\Phi_m(q)\) if and only if \(m=d\ell^a\), with \(d=\operatorname{ord}_\ell(q)\) and \(a\ge0\).
The possible orders are \(1,3,4,5,8,9,12\), excluding \((d,\ell)=(1,7)\).
In this domain \(\ell\nmid J\), the index of Lemma~\ref{exc:e7-line-involution-local}.

\begin{proposition}[The two component extensions at the split scalar mark]
\label{exc:e7-line-split-one}\leavevmode\hypertarget{work-E7T59}{}
Suppose that \(\ell\mid q-1\) and \(\ell\ne7\), and let
\(Q\in\Syl_\ell(W_6).\)
The local labels are \(\Irr_{\ell'}(N_{W_6}(Q))\) with the two component values \(j,-j\).
Specifically, they give \(\succeq_c\) at \(\N_G(P)\).
For \(\ell>7\) there are \(25\) diagonal pairs.
\end{proposition}
\begin{proof}
On the split torus \(T\), we let \(\theta\) be the quadratic character dual to \(\bar s\).
Its stabilizer is \(W_6\times\langle-I\rangle\).
Indeed, \(W_6\) fixes \(s\) and inversion takes \(s\) to \(zs\).
On the simple Tits lifts \(n_i\) for \(E_6\), we extend \(\theta\) by \(\widehat\theta(n_i)=1\).
The coroot squares give \(\theta(n_i^2)=1\), so the braid relations suffice.
Also \(n_0n_i=n_in_0\) and \(n_0^2=z\), giving values \(j,-j\) at \(n_0\).
By \citeby[Proposition~6.1 and Theorem~6.2]{SF}, each eligible \(\eta\in\Irr(W_6)\) gives its pair.
Since \([W(E_7):W_\theta]=28\), the degree condition is \(\ell\nmid\eta(1)\), including \(\ell=3\).

If \(\ell>7\), \(Q=1\), \(P=T_\ell\) and \(\N_G(P)=\N_G(T)\) by Proposition~\ref{exc:e7-split}.
All \(25\) labels of \(W_6\) survive.
If \(\ell=3,5\), then \(Q\in\Syl_\ell(W(E_7))\) since \([W(E_7):W_6]=56\).
By \citeby[Theorem~3.8]{IsaacsFGT}, choose a complement \(\widehat Q\) over \(Q\) in the subsystem Tits group.
\(F_r\) fixes \(\widehat Q\).
The split order formula gives \(P=T_\ell\widehat Q\).
By Proposition~\ref{exc:e7-split}, \(M=\N_G(P)\) lies in the torus normalizer.
Put \(T_*=T_\ell C_{T_{\ell'}}(Q)\).
Given \(t\in T\), we have \(t\in M\) exactly when \(t_{\ell'}\in C_{T_{\ell'}}(Q)\).
Given \(w\in N_W(Q)\), choose a Tits lift \(\dot w\).
Conjugacy of complements over \(Q\) gives \(t_0\) in the sign torus with \(\widehat Q^{t_0\dot w}=\widehat Q\).
Thus, \(M\cap T=T_*\) and \(M/T_*=N_W(Q)\), with \(W=W(E_7)\).

A \(Q\)-fixed \(\xi\in\Irr(T)\) is determined by \(\xi|_{T_*}\).
Indeed, \([T_{\ell'},Q]\le\ker\xi\) and \(T_{\ell'}=[T_{\ell'},Q]\times C_{T_{\ell'}}(Q)\).
Two \(Q\)-fixed weights in one \(W\)-orbit are \(N_W(Q)\)-conjugate by Sylow conjugacy in \(W_\xi\).
Thus, \(I_M(\theta|_{T_*})/T_*=N_{W_6}(Q)\times\langle-I\rangle\).
Since \(\widehat Q^{n_0}=\widehat Q\), the restriction has \(\widehat\theta_*(n_0)=j\).
At \(3\), the \hyperlink{work-E7T18}{three-plane calculation} gives rational \(\Irr_{3'}(N_{W_6}(Q))\).
At \(5\) the Sylow \(Q\) is cyclic. By \citeby[\S3]{Nav}, for \(\sigma\in\mathcal H_5\) we have
\(|\Irr_{5'}(W_6)^\sigma|=|\Irr_{5'}(N_{W_6}(Q))^\sigma|.\)
Since \(\Irr(W_6)\) is rational, \(\mathcal H_5\) fixes every local label.
At \(3\), by Lemma~\ref{exc:e7-line-involution-local}, \(|\Irr_{3'}(W_6)|=|\Irr_{3'}(N_{W_6}(Q))|\).
The Weyl labels satisfy \(\eta^{F_r}=\eta^\delta=\eta\).
Thus, any Weyl bijection \(b\) gives \((\eta,\pm j)\mapsto(b(\eta),\pm j)\).

On the inertia extension \(\widehat\rho\), set \(\widehat\rho(\phi)=I\).
Its induction to \(M\langle\phi\rangle\) has sign \(\sigma(j)/j\).
Since \(q\equiv1\bmod\ell\), \(\sqrt q\) is fixed by \citeby[Lemma~2.3(d)]{RSST}. By Lemma~\ref{exc:e7-line-split-global}, \(\sigma(j\sqrt q)/(j\sqrt q)=\sigma(j)/j\).
If \(2\nmid f\), the diagonal \(\delta_r\) of that lemma centralizes derived \(E_6\) and so \(\widehat Q\).
Given \(w\in N_{W_6}(Q)\), correct \(\dot w\) in the subsystem Tits group.
Then \(\delta_r\) changes only the \(n_0\)-value, since \(\theta([\delta_r,n_0])=-1\).
On both sides \(\widehat\chi_\pm^{\delta_r}=\widehat\chi_\mp\).
If \(2\mid f\), \(j,\sqrt q\in\Q\). The diagonal swaps the \(\HH\)-fixed bases. Thus, \(\delta\HH\) gives no returns.
Choose scalar \(\nu\) with \(\nu(z)=k\) on both sides by Proposition~\ref{exc:e7-line-split-even}.
\end{proof}

\begin{lemma}[The full six-dimensional torus at order three]
\label{exc:e7-line-split-three-nine}\leavevmode\hypertarget{work-E7T61}{}
At \(d=3\), the split labels are \(\eta\in\Irr(C_{W_6}(b))\) with component values \(j,-j\).
The local extensions match \(\widehat\chi_\pm\) globally.
\end{lemma}
\begin{proof}
At \(3\), put \(b=b_1b_2b_3\) for the \(A_2\)-rotations \(b_i\in W_6\).
The primitive space is the \(E_6\) reflection space \(V_6\).
If \(V_6^\perp\) contained a root, \(Q(E_6)\perp A_1\) would be a full-rank sublattice of \(Q(E_7)\) with index squared \((3\cdot2)/2=3\), a contradiction.
Choose Tits lift \(n\) in derived \(E_6\) with \(F=\operatorname{Int}(n)F_q\).
Thus, the connected \(E_6\) form stays split.
The centralizer \(C_{\mathbf G}(\mathbf A)=\mathbf T\) is a maximal torus.
At \(d=3\), the contributing degrees \(6,12,18\) have quotients by \(3\) prime to \(\ell\ge7\).

Hence, \(P=(\mathbf A^F)_\ell\) is Sylow.
Uniqueness of the \(\Phi_d\)-torus in \(\mathbf T\) and Sylow normalizer inclusion give \(M=\N_G(P)=\N_G(\mathbf T)\).

The fixed line \(V_6^\perp\) has pointwise stabilizer \(W_6\).
Thus, \(M/T=B\times\langle-I\rangle\), with \(B=C_{W_6}(b)\) and \(\theta=\kappa|_T\). Then, \(\theta^g=\theta\) for \(g\in M\).
The preimage of \(B\) lies in \(K=\mathbf K^F\).
By \citeby[corollary to Theorem~1]{LangFF} on the derived torus, each \(a\in B\) lifts to \(\dot a\) in derived \(E_6\).
The extension of \(\theta\) on this preimage is \(\kappa\) from Lemma~\ref{exc:e7-line-split-global}.
The operations \(n_0,F_r\) fix \(\kappa\).
Choose \(\widehat\theta(n_0)=j\) and \(\widehat\theta(U)=1\), since \(U^f=n^{-1}\) and \(\kappa(n)=1\) on the marked derived \(E_6\).

The dual \(d\)-Levi \(\mathbf L_d^*\) is a torus.
Thus, \(\eta\in\Irr(B)\) all have \(\ell'\)-degree.
The conductor bound in \citeby[Lemma~4.3]{RSST} gives \(\eta^\sigma=\eta\) for \(\sigma\in\mathcal H_\ell\).
If \(r=3\), choose \(b\) on the split form in characteristic \(5\). The quotient is still \(C_{W_6}(b)\), so the conductor bound applies.
Take \(n_0=I\) on the relative factor and choose \(\alpha\in\mu_{df_3}\) with \(\alpha^f=\eta(b^{-1})/\eta(1)\).
Indeed, \(v_3(\operatorname{ord}_\ell(r))=v_3(d)+v_3(f)\), so \(df_3\mid\ell-1\).
Thus, \(\alpha^\sigma=\alpha\). The only sign is \(\sigma(j)/j\).
By \citeby[Lemma~2.3(d)]{RSST}, odd \(d\) gives \(\sqrt q\in\Q_\ell\), so both signs agree.
On \(v\), the diagonal centralizes the derived \(E_6\)-lifts.
If \(2\nmid f\), its prime-field representative \(\delta_r\) satisfies \(\delta_rU=U\delta_r\) and exchanges \(j,-j\).
If \(2\mid f\), both labels are fixed by \(\HH\).
The mixed comparison of Proposition~\ref{exc:e7-line-split-one} has \(\nu(z)=k\).
\end{proof}


\subsectionanchor{exc:e7-line-negative-orders}

\begin{lemma}[The field lift at order six]
\label{exc:e7-line-negative-local}\leavevmode\hypertarget{work-E7T69}{}
Keep \(q=r^f\) odd as in {\rm Lemma~\ref{exc:e7-line-twisted-local}}.
Put \(e=\operatorname{ord}_\ell(-q)=3\), so \(d=\operatorname{ord}_\ell(q)=6\). Each \(\eta\in\Irr(C_{W_6}(b))\) from {\rm Lemma~\ref{exc:e7-line-split-three-nine}} gives a pair.
If \(\sigma\in\mathcal H_\ell\) has exponent \(a\) on \(\mu_r\), the base sign is \((a/r)^f\).
If \(2\mid f\), the further quotient twist at \(U\) is \((a/r)\).
If \(2\nmid f\), the diagonal and coefficients permute \(\widehat\chi_\pm\) as their bases \(\chi_\pm\).
\end{lemma}
\begin{proof}
The negative mark is \(n_0n\), where \(n_0\) is the longest Tits lift.
At \(e=3\), \(-b\) has primitive \(2e\)-eigenvalues on \(V_6\), the \(E_6\) reflection space.
By Lemma~\ref{exc:e7-line-split-three-nine}, \(M=\N_G(P)\) in this mark.
Since \(C_{W_6}(-b)=C_{W_6}(b)\), the inertia quotient of \(\theta\) is \(C_{W_6}(b)\times\langle-I\rangle\).
The dual \(d\)-Levi is toral, with source \(1\).
The labels are \(\eta\in\Irr(C_{W_6}(b))\) with the split conductor bound.
In \(E_6T_1\) extend \(\theta\) by \(\kappa\).
At \(n_0\) take \(j,-j\) with \(j^2=k=(-1)^{(q+1)/2}\), with relative value \(1\) on \(-I\).
We have \(F_r(n)=n\) and \(n_0n=nn_0\), so \(n\) is rational in twisted derived \(E_6\) and \(\kappa(n)=1\).

The marked \(U\) acts by \(F_r\), with \(U^f=(n_0n)^{-1}\).
The rotation scalar is \(u=\eta(b^{-1})/\eta(1)\in\mu_e\).
Next, we set \(f_{[e]}=\prod_{p\mid e}f_p\), with \(f_p\) the \(p\)-part of \(f\).
The order formula gives \(ef_{[e]}\mid\ell-1\), so a root \(\gamma^f=u\) exists in \(\mu_{ef_{[e]}}\) and is \(\HH\)-fixed.
If \(2\nmid f\), put \(V=n_0U\), so \(V^f=z^{(f-1)/2}n^{-1}\).
On both labels take scalar \(k^{(f-1)/2}\gamma\) at \(V\).
Its \(f\)-th power is \(k^{(f-1)/2}u\), with sign part in \(\Q\).
Thus, the coefficient sign is \(\sigma(j)/j\).
The regular diagonal is \(\delta=[v(t),c]\) with \(t^{-r-1}=-1\), \(c^{r-1}=-1\) and \(|c|=2(r-1)_2\).
If \(f\) is odd, \(\delta\in\widetilde G^F\) and \(\delta V=V\delta\).
It centralizes \(n\) and the derived \(E_6\).
The torus commutator with \(n_0\) exchanges the values \(j,-j\).
The extensions swap, with scalar at \(V\) fixed.
If \(2\mid f\), \(k=-1\).
On the \(j\)-choice take \(\alpha=\gamma\beta\) with \(\beta^f=j^{-1}\) in \(\mu_{4f_2}\).
Since \(j=\pm i\), \(|\beta|=4f_2\).
The condition \(2f_2\mid\ell-1\) gives \(\chi_\pm^\sigma=\chi_\pm\) and \(\gamma^\sigma=\gamma\).
By Section~\ref{sec:prelim}, \(\sigma(\alpha)/\alpha=\sigma(\beta)/\beta=(a/r)\).
If \(2\nmid f\), then \((a/r)=\sigma(j)/j\) by Section~\ref{sec:prelim}.
\end{proof}

\begin{proposition}[The noncuspidal labels at order six]
\label{exc:e7-line-negative-global}\leavevmode\hypertarget{work-E7T85}{}
At \(d=6\), the noncuspidal pairs match {\rm Lemma~\ref{exc:e7-line-negative-local}}.
{\rm Proposition~\ref{exc:e7-line-involution-cusp}} covers the rational cusp \(\tau_0\), leaving \(\tau,\bar\tau\).
\end{proposition}
\begin{proof}
For principal \(\chi_\pm\), Proposition~\ref{exc:e7-line-involution-hc} gives sources \(\rho_\pm\) and Bruhat lines \(\langle T_w\rangle\) independently of \(d\).
From \(v_2(d)=1\), \(2f_2\mid\ell-1\).
Thus, over \(\mu_{2f_2}\) that proof gives sign \((a/r)^f\) and the even-field twist \((a/r)\).
The nonprincipal source \(321\) is on \(\operatorname{Spin}_{12}\).
Since \(d=2e\) with \(e\) odd, Lemma~\ref{exc:e7-spin-staircase} gives sign \((a/r)^f\) and twist \((a/r)\) at even \(f\).
The restrictions of multiplicity \(1\) in Proposition~\ref{exc:e7-line-involution-hc} give these on \(\chi_\pm\).
If \(2\nmid f\), \(\Q(\chi_++\chi_-)=\Q\) gives the normalization of \(\widehat\chi_\pm\).

The rational cusp has degree \(D\), with
\(D=q^7(q-1)^4\Phi_8(q)\Phi_{10}(q)\Phi_{12}(q)\Phi_{18}(q)/6.\)
At \(d=6\), \(\ell\ge7\) and no index \(6\ell^a\) occurs, so \(\ell\nmid D\).
On \(A_2(q)A_1(q^3)\Phi_3\), take the matrices \(A_s,A_c\) of Proposition~\ref{exc:e7-line-involution-cusp}.
Each column sum is \(\pm1\), independently of \(\ell\).
Next, for the relative mark \(c\) of order \(3\), we choose \(c_0^{f_2}=c\) modulo the Levi.
Since \(f_2\mid\ell-1\), the cyclic action gives \(\mu_\sigma(U)=(a/r)\) by that proposition.
If \(2\nmid f\), the rational sum \(\chi_+^{\rm c}+\chi_-^{\rm c}\) has the odd-field normalization.\qedhere
\end{proof}

\subsectionanchor{exc:e7-line-cubic-six-section}

\begin{lemma}[The sixth-order torus column]
\label{exc:e7-line-six-bases}\leavevmode\hypertarget{work-E7T87}{}
Let \(G=E_{7,\mathrm{sc}}(q)\) with \(q=r^f\) odd and \(d=\operatorname{ord}_\ell(q)=6\).
Next, we fix a cubic \(\tau\) on \({}^{2}E_6(q)\), with values in \(\Q(\mu_3)\), fixed by \(\mathcal H_\ell\).
The Sylow \(\Phi_6\)-torus in \(E_6\) has dimension \(6\).
Its column determines the permutation over \(\tau\), with multiplicity divisible by \(3\).
Thus, on \(C_{f_3}\) we choose the full \(E_6T_1\) Levi.
For either cubic \(\tau\), we have that the sign at \(\sigma\) equals the semisimple sign when \(\sigma|_{\mu_3}=1\).
If \(\sigma\in\mathcal H_\ell\) has exponent \(a\) on \(\mu_r\), the sign is \((a/r)^f\).
\end{lemma}
\begin{proof}
First, take the primitive \(D_4\)-space \(V\) and lines \(\beta_i\) of Proposition~\ref{exc:e7-line-split-even}.
Let \(c\in W(F_4)\) be Coxeter and put \(b=c^4\).
The exponents \(1,5,7,11\) give \(c^6=-I\) on \(V\), with primitive \(3\)-eigenvalues for \(b\).
The short simple reflections \(s_1,s_2\) give distinct transpositions in \(W(F_4)/W(D_4)\), while the long reflections give \(1\).
Thus, \(c\) induces a \(3\)-cycle there. Hence, \(b\) has primitive \(3\)-eigenvalues on \(\langle\beta_1,\beta_2,\beta_3\rangle\cap v^\perp\).
The mark \(-b\) gives order \(\Phi_6(q)^3\) on twisted \(E_6\), and a negative torus on \(v\).
Let \(\mathbf J\) centralize the subtorus on \(V\).
Its root system is \(A_1^3\).
In the regular dual Levi \(\widetilde{\mathbf J}^*\), the centralizer of \(s\) is toral.
Opposition \(\omega_0\) descends by Lang on \(\mathbf T\), giving the second component.
Also, on \(J=\mathbf J^F\), the source has restriction \(\psi_++\psi_-\), with \(R_{\mathbf T}^{\mathbf J}(\theta)=\pm(\psi_++\psi_-)\).
The sum has field \(\Q\).
The diagonal \(\delta\) swaps \(\psi_\pm\) and also \(\chi_\pm\).

The torus column has \(m_1=1\) and \(m_\tau=m_{\bar\tau}=9\) in absolute value.
The cubic degree \(D(q)\) is
\(D(X)=\tfrac13 X^7\Phi_1(X)^4\Phi_2(X)^6\Phi_4(X)^2\Phi_8(X)\Phi_{10}(X).\)
The full-defect torus \(\mathbf T_6\) is self-centralizing with source \(1\).
By \citeby[Theorems~4.8--4.9]{ExcGenericBlocks}, \(m_\tau\) is the relative Weyl degree.
By \citeby[Theorem~7.3]{ExcEqualHeights}, \(m_\tau=|D(x)|\) when \(\operatorname{ord}(x)=d\).
At \(\operatorname{ord}(x)=6\), \(|x-1|=1\) and \(|x+1|=\sqrt3\), with \(|\Phi_4(x)|=|\Phi_8(x)|=|\Phi_{10}(x)|=1\).
Thus, \(|D(x)|=9\).

By transitivity and regular restriction, \(R_{\mathbf J}^{\mathbf G}\) has matrix
\(H_\chi=\left(\begin{smallmatrix}A&B\\B&A\end{smallmatrix}\right)\)
on source rows \(\psi_\pm\) and target columns \(\chi_\pm\).
The diagonal swaps both pairs. Thus, \(A+B=\pm1\) for the semisimple pair and \(A+B=\pm9\) for the cubic pairs, with \(A\ne B\).
The source sum has field \(\Q\).
The cubic sums are fixed by \(\operatorname{Gal}(\Q^{\rm ab}/\Q(\mu_3))\) by \citeby[Proposition~11.21, Step~3]{FeitMS}.
For ordinary Lusztig induction \(R\), \(R(\psi^\sigma)=R(\psi)^\sigma\).
Let \(P_\psi,P_\chi\) be the permutation matrices. Then \(P_\psi H_\chi=H_\chi P_\chi\).
Since \(A\ne B\), we have \(P_\psi=P_\chi\).
By Proposition~\ref{exc:e7-line-negative-global}, we obtain the sign \((a/r)^f\).
\end{proof}

\begin{lemma}[The three-primary subgroup on the whole Levi]
\label{exc:e7-line-six-three}\leavevmode\hypertarget{work-E7T89}{}
On \(C_n\) with \(n=f_3\), we have that the cubic extensions \(\widehat\rho_\pm\) have twist \(1\) and the permutation of {\rm Lemma~\ref{exc:e7-line-six-bases}}.
If \(2\nmid f\), they give the \(\delta\)-returns.
\end{lemma}
\begin{proof}
Let \(n>1\) and \(q_0=r^{f/n}\).
On \(\mathbf K=E_6T_1\), the mark is \(F=\operatorname{Int}(n_0)F_q\).
Next, we put \(F_0=\operatorname{Int}(n_0)F_{q_0}\).
Since \(n\) is odd and \(n_0^2=z\), \(F_0^n=F\).
Lang in \(\mathbf G\) gives the field subgroup of order \(n\).
The saturation quotient of the \(E_6\) root lattice has order dividing \(3\) by its Cartan determinant and \(2\) by primitivity in \(Q(E_7)\).
Thus, \(\Z(\mathbf K)\) is connected, and \(K=\mathbf K^F\) maps onto \(H={}^{2}E_{6,\mathrm{ad}}(q)\).
For \(\pi:K\to H\), set \(\lambda=\kappa(\tau\circ\pi)\), where \(\kappa\) is dual to \(\bar s\in\Z(\mathbf K^*)\).
In \(G\le\widetilde G\), the lifted \(s\) has centralizer \(\widetilde{\mathbf K}^*\).
The signed induction \(R_{\widetilde K}^{\widetilde G}(\widetilde\lambda)\) is the Jordan parent.
On \(K\), \(\widetilde\lambda|_K=\lambda\) via the common quotient.
Thus, \(R_K^G(\lambda)=\pm(\rho_++\rho_-)\) with one sign.

Lang on \(H\) gives pinned graph--field \(F_0\) and \(F=F_0^n\).
Thus, \(B=F_0^2\) fixes the Weyl group and \(B^n=F^2\).
On \(H\), \(\langle B\rangle=\langle F_0\rangle\) since \(n\) is odd.
The cubic cuspidal character \(\tau\) has Frobenius eigenvalue \(\omega_\tau\in\mu_3\) \citebyparen[\S2.1 and Prop.~2.7]{SpinDuMa}.
Since \(3n\mid\ell-1\), choose \(\xi\in\mu_{3n}\) with \(\xi^n=\omega_\tau\).
Apply \citeby[Proposition~7.3]{RSST} to \(B^n=F^2\). It gives an \(\mathcal H_\ell\)-fixed extension to \(H\langle B\rangle\), since \(\mathcal H_\ell\) fixes \(\xi\). Transfer it to \(H\langle F_0\rangle\) by \(F_0=B^{(n+1)/2}\) on \(H\), obtaining \(\widehat\tau\).
The extended quotient is \(\widehat\pi:K\langle F_0\rangle\to H\langle F_0\rangle\).
Take \(\widehat\tau\circ\widehat\pi\) and \(\widehat\kappa(F_0)=1\), since \(F_0^n=1\) on \(K\).

The \(C_n\)-action of Proposition~\ref{exc:e7-line-involution-cusp} gives extended induction \(\mathcal V\) with coefficient covariance.
At fibre multiplicity \(\pm1\), Lemma~\ref{red:cyclic-coprime-extension} gives the normalized extension \(\widehat\rho_\pm\).
Thus, \(\widehat\rho_\pm^\sigma=\widehat{\rho_\pm^\sigma}\), with quotient twist \(1\).
If \(2\nmid f\), Lemma~\ref{exc:e7-line-negative-local} gives diagonal \(\delta\), with \(F_0(\delta)=\delta\) since \(f/n\) is odd.
Also, it centralizes \(K'\) and normalizes the parabolic \(\mathbf Q\ge\mathbf T\).
The rotation model gives \(\widehat\rho_\pm^\delta=\widehat\rho_\mp\), with twist \(1\).
The regular scalar \(c\) is invariant under Lang transport.
Lifts \(\delta,\delta'\) over \(c\) differ by \(g\in G\), and \(\delta'F_0=F_0\delta'\).
Thus, the local diagonal gives \(\widehat\rho_\pm^{\delta'}=\widehat\rho_\mp\).
\end{proof}

\begin{lemma}[A third-order test torus for the two-primary field subgroup]
\label{exc:e7-line-six-two}\leavevmode\hypertarget{work-E7T90}{}
Suppose that \(2\mid f\) and put \(n=f_2\).
On \(C_n\), we have that the twists satisfy \(\mu_\sigma^{\rm cub}=\mu_\sigma^{\rm ss}\) at \(d=6\).
\end{lemma}
\begin{proof}
With \(\Delta\) from Lemma~\ref{exc:e7-line-twisted-local}, Lang on \(\mathbf A\) gives the lift \(t\) of \(c\) over \(\F_r\), centralizing \(\Delta\).
Next, we let \(m\) be its longest representative and set \(a_0=mt^4\).
On \(V\), \(t^4\) has primitive \(3\)-eigenvalues and \(m|_V=1\).
On the lines \(\beta_i\), \(t^4\) induces a \(3\)-cycle and \(m(\beta_i)=-\beta_i\).
Thus, the six-space polynomial is \(\Phi_3^2\Phi_6\), and \(a_0(v)=-v\).
This gives the twisted form with \(\Phi_3\)-space \(V\).
The order polynomial gives \(\mathbf A_3\) Sylow \(\Phi_3\) in \({}^{2}E_6\).
Its centralizer in \(\mathbf K'\) is toral. The ambient \(\mathbf J=C_{\mathbf G}(\mathbf A_3)\) has roots \(A_1^3\).

Given \(x\) of order \(3\), \(|x-1|=\sqrt3\) and the other factors of \(D(x)\) have absolute value \(1\).
Thus, \(|D(x)|=3\).
The cubic label has full \(\Phi_3\)-defect, with toral source \(1\).
By Lemma~\ref{exc:e7-line-six-bases}, the absolute sums are \(m_1=1,m_\tau=3\).
On \(J\), the pairings \(\langle\beta_i,v\rangle=2\) give \(\beta_i(v(\iota))=-1\) for \(\iota^2=-1\).
The toral lifts are swapped by \(m\).
Its restriction gives \(\psi_+,\psi_-\).
The signed matrices \(H_1,H_\tau\) have column sums \(\pm1,\pm3\), respectively.
On each row of \(H_1\) and column of \(H_\tau\), an entry is odd.
Thus, \(H_1\) distinguishes both rows under \(\sigma,F_r\).

With \(q_0=r^{f/n}\), choose \(k\) with \(nk\equiv1\bmod3\).
Let \(u=t^{4k}\). Then, \(ua_0=a_0u\), \(u(v)=v\) and \(u^n|_V=a_0|_V\).
Thus, \(a_0u^{-n}\in\mathbf J\).
By \citeby[Corollary~21.8]{MalleTesterman} in \(\mathbf J\), the marking \(\operatorname{Int}(a_0)F_q\) is conjugate to \((\operatorname{Int}(u)F_{q_0})^n\) as in Proposition~\ref{exc:e7-line-involution-cusp}.
The transported multiplier \(g\in\mathbf J u\) has norm \(a_0\) over \(n\) factors.
Thus, \(a_0F_q(g)a_0^{-1}=g\). Since \(ua_0=a_0u\), \(gu^{-1}\in J\).
Both \(u\) and the \(q_0\)-power fix \(\bar s\) of order \(2\).
Thus, \(U_0=\operatorname{Int}(g)F_{q_0}\) fixes \(\{\psi_+,\psi_-\}\).
The references \(\chi_\pm\) are \(U_0\)-fixed. Since \(H_1\) separates the rows, \(\psi_\pm^{U_0}=\psi_\pm\).
Also \(\psi_\pm^\sigma=\psi_\pm\) since \(2\mid f\).

For the rotation of Proposition~\ref{exc:e7-line-involution-cusp}, write \(\mathcal V\) for the extended induction.
Since \(2n\mid\ell-1\), \(\HH\) fixes \(\Irr(C_n)\).
For odd multiplicity \(m_0\), choose \(a\) with \(am_0\equiv1\bmod n\).
Proposition~\ref{exc:e7-line-involution-cusp} then gives \(\mu_{\rm row}(U_0)=\mu_{\rm ss}(U_0)\) on the odd entry of \(H_1\).
The odd entry of \(H_\tau\) gives \(\mu_{\rm cub}(U_0)=\mu_{\rm row}(U_0)\).
The root \(u\) exists for all \(n=f_2\) since \(a_0|_V\) has order \(3\).
The McKay order is \(d=6\).
\end{proof}

\begin{proposition}[The two rational forms of the rank-six involution]
\label{exc:e7-line-all-forms}\leavevmode\hypertarget{work-E7T91}{}
Let \(\bar s\) be the involution of connected type \(E_6T_1\) dual to \(G=E_{7,\mathrm{sc}}(q)\), with \(q\) odd.
At each odd \(\ell\mid|G|\) with \(\ell\ne r\) and \(d=\operatorname{ord}_\ell(q)\in\{1,2,3,4,6\}\), we have that both forms give \(\succeq_c\) at \(\N_G(P)\) on their \(\ell'\)-degree members.
\end{proposition}
\begin{proof}
If \(d=6\), Lemma~\ref{exc:e7-line-six-three} gives the cubic extensions on \(C_{f_3}\), and Lemma~\ref{exc:e7-line-six-two} on \(C_{f_2}\).
Put \(m=f/(f_2f_3)\).
If \(2\mid f\), \citeby[proof of Proposition~11.21, Step~4]{FeitMS} gives \(\Q(X_m)=\Q(\rho_\pm)\) for the extension over \(C_m\).
Hence, \(\mu_\sigma|_{C_m}=1\).
If \(2\nmid f\), choose the coefficient involution \(\sigma_0\) fixing \(\mu_{2^\infty},\mu_{3^\infty}\) and inverting roots of odd order prime to \(3\). It fixes \(\tau,\bar s\). Choose the prime-field diagonal \(\delta\) and \(j_0\in\{0,1\}\) so that \(h_0=\sigma_0\delta^{j_0}\) fixes \(\rho_\pm\). On the extension torsor \(Y_m\), \(h_0\) is an involution and inverts \(\Irr(C_m)\): its square is inner, since \(\delta^2=xc_0\) with \(x\in G\) and \(c_0\) a scalar fixed by the field lift. Since \(m\) is odd, \(|Y_m^{h_0}|=1\). Every corrected joint action commutes with \(h_0\), so fixes its unique fixed extension \(X_m\).

The decomposition \(C_f=C_{f_2}\times C_{f_3}\times C_m\) gives the quotient character \(\eta\) with the given adjustments.
On \(\widehat\rho\), the adjustment \(X_f=\widehat\rho\,\eta\) agrees on generators of \(C_f\).
The regular scalar character \(\nu\) has \(\nu(z)=k\) on both sides.
This gives \(\succeq_c\) on the two cubic labels at \(6\).
For split \(\bar s\), the degree cut leaves \(d=1,3,4\) in the stated range. Apply Proposition~\ref{exc:e7-line-split-one}, Lemma~\ref{exc:e7-line-split-three-nine} and Proposition~\ref{exc:e7-line-split-even}, respectively. For \(-q\), the remaining orders are \(d=2,4,6\), except \((d,\ell)=(2,7)\). Propositions~\ref{exc:e7-line-involution-hc} and~\ref{exc:e7-line-involution-cusp} give \(d=2\); Lemmas~\ref{exc:e7-line-twisted-local} and~\ref{exc:e7-line-twisted-four} give \(d=4\); Proposition~\ref{exc:e7-line-negative-global} gives the noncuspidal labels at \(d=6\), and the cubic labels were treated above.
\end{proof}

\subsectionanchor{exc:e7-eight-odd-local}
Let \(G=E_{7,\mathrm{sc}}(q)\), with \(q=r^f\) odd.
By \citeby[proof of Proposition~11.25, Step~1 and (11.16)]{FeitMS},
the lifts \(s,zs\) of \(\bar s\) have \(s^2=z\) and \(zs=s^{-1}\),
and \(n_0\) swaps them. The connected centralizers of \(s,\bar s\)
are \(\mathrm{SL}_8/\mu_2\) and \(\mathrm{SL}_8/\mu_4\), respectively.
The signs are \(\varepsilon=(-1)^e\), with \(e=0,1\) for split and unitary.
By \citeby[proof of Proposition~11.25, Step~2]{FeitMS}, each \(\lambda\vdash8\) gives a parent \(\widetilde\chi_\lambda\) with restriction \(\chi_{\lambda,+}+\chi_{\lambda,-}\) and \(z\)-scalar \(k=(-1)^{(q-\varepsilon)/2}\).
If \(2\nmid \ell\) and \(\ell\mid|G|\) with \(\ell\ne r\), we put \(m=\operatorname{ord}_\ell(\varepsilon q)\).

\begin{lemma}[The degree cut on the partitions of eight]
\label{exc:e7-eight-degree}\leavevmode\hypertarget{work-E7T135}{}
Assume \(d=\operatorname{ord}_\ell(q)\in\{1,2,3,4,6\}\), and put \(m=\operatorname{ord}_\ell(\varepsilon q)\).
The eligible signed orders are \(m=1,4\), excluding \(\ell=3\) at \(m=1\).
At \(m=4\), each form gives \(28\) characters.
If \(m=1\), the counts are \(30,14,44\) for \(\ell=5,7\) and \(\ell>7\), respectively.
\end{lemma}
\begin{proof}
Put \(X=\varepsilon q\). The Jordan index away from \(2,r\) has factor
\(J(X)=\frac{\prod_{j\in\{2,6,8,10,12,14,18\}}(X^j-1)} {\prod_{j=2}^{8}(X^j-1)} .\)
The numerator degrees are even, so \(J\)'s numerator is independent of \(\varepsilon\).
In the stated range, only \(\Phi_1,\Phi_4\) attain full cancellation, with multiplicities \(7,2\).
At \(m=1\), the valuation formula gives index factor \(72\) by Lemma~\ref{exc:e7-eight-scalar-local}.
At \(m=4\), \(4\ell>18\), so higher indices \(4\ell^a\) are absent.
The type \(A\) hook formula requires \(\lfloor8/m\rfloor\) hooks divisible by \(m\), so the \(m\)-core has size \(8\bmod m\).
At \(m=4\), Proposition~\ref{exc:e7-eight-letter-rotations} gives \(14\) quotient labels.
At \(m=1\), both forms have the hook criterion \(\ell\nmid\dim S^\lambda\).
Thus, at \(\ell=5,7\), Lemma~\ref{exc:e7-eight-scalar-local} gives \(15,7\) pairs, respectively. If \(\ell>7\), all \(22\) pairs in
\citeby[proof of Proposition~11.25, Step~2]{FeitMS} are eligible.
\end{proof}



\subsectionanchor{exc:e7-eight-split}

\begin{lemma}[The split Hecke relation and the pinned field operator]
\label{exc:e7-eight-split-principal}\leavevmode\hypertarget{work-E7T139}{}
Keep \(\bar s\) of type \(A_7\), now with \(\varepsilon=1\) and \(q=r^f\) odd. Both constituents over each \(\lambda\vdash8\) occur in the same rational \(G\langle F_r\rangle\)-module, independently of \(\ell\).
Let \(j^2=(-1)^{(q-1)/2}\). Each pair over \(\lambda\vdash8\) has coefficient sign \(\sigma(j\sqrt q)/(j\sqrt q)\), both on \(\chi_\pm\) and on \(\widehat\chi_\pm\) for the chosen extensions. If \(f\) is even, we have
\(\Q(\widehat\chi_\pm)=\Q.\)
\end{lemma}
\begin{proof}
Take the split torus \(T\) and its quadratic weight \(\theta\) dual to \(\bar s\), inflated to the split Borel \(B\). In \(\widetilde G\), torus induction contains all \(\lambda\vdash8\) of the connected \(A_7\), with multiplicities \(\dim S^\lambda>0\). By \citeby[Problem~5.6]{IsaacsCT}, the restriction \(I=\operatorname{Ind}_B^G\theta\) contains both children over each \(\lambda\). The stabilizer is \(W_\theta=S_8\times\langle-I\rangle\).
The positive-system complement of \(S_8\) is generated by \(y=w_{0,E_7}w_{0,A_7}\). It acts on \(S_8\) by inner opposition. In \(W(E_7)\) its Coxeter length is odd since \(\det(y)=(-1)^7(-1)^{28}=-1\). The torus extension takes value \(1\) on the subsystem representatives since the \(A_7\) coroot tori lie in \(\ker\theta\). The lift of \(y\) has value \(\pm j\) by \(n_0^2=z\), and the lift of \(w_{0,A_7}\) centralizes \(n_0\).

At \(y\) the extension factor is the sign \(\sigma(j)/j\). The length factor is \(\sigma(\sqrt q)/\sqrt q\) by the odd length of \(y\). Every \(\eta\in\Irr(S_8)\) has \(\Q(\eta)=\Q\). By \citeby[Theorem~2.2, Lemma~3.1 and Proposition~5.4]{SF}, Hecke and ordinary actions on \(\Irr(W_\theta)\) agree. In type \(A_7\) the extra hypothesis is vacuous. Since \(W_\theta=S_8\times C_2\), we have \(\Q(\chi)=\Q\) for \(\chi\in\Irr(W_\theta)\). Hence, the product sign is \(\sigma(j\sqrt q)/(j\sqrt q)\) for each \(\lambda\). The diagonal exchanges \(\chi_+,\chi_-\) by \citeby[Proposition~11.25]{FeitMS}. At odd \(f\),
\(\Q(j\sqrt q)=\Q\bigl(\sqrt{(-1)^{(r-1)/2}r}\bigr).\)
If \(f\) is even, \(j,\sqrt q\in\Q\).

The model of \(I\) consists of \(B\)-equivariant functions on \(G\).
The pinned \(F_r\) acts by pullback over \(\Q\). Given a supporting coset \(BwB\), a kernel in \(\operatorname{End}_G(I)\) is determined by its value at \(\dot w\), since \(\theta\) is linear. The field fixes \(\dot w\) and leaves both \(\theta\)-covariance relations invariant, so \(F_r\) centralizes \(\operatorname{End}_G(I)\) pointwise. Thus, on \(I_\chi=V_\chi\otimes U_\chi\) its operator is \(A_\chi\otimes I_{U_\chi}\) and \(A_\chi^f=1\). It gives one extension of \(V_\chi\) repeated \(\dim U_\chi\) times in \(I_\chi\). Rationality of the model gives \(\widehat\chi^\sigma=\widehat{\chi^\sigma}\).
\end{proof}

\begin{proposition}[The split scalar comparison on \(N_G(P)\)]
\label{exc:e7-eight-positive-scalar}
If \(\ell\mid q-1\) and \(\ell\ne2,3\), the split \(A_7\) series has the mixed comparison on \(N_G(P)\), with \(30\) members at \(\ell=5\) and \(14\) at \(\ell=7\).
\end{proposition}
\begin{proof}
Keep \(\theta\) on \(T\) and the inertia extension \(\widehat\theta\) from Lemma~\ref{exc:e7-eight-split-principal}. If \(\ell>7\) we have \(P=T_\ell\) and \(N_G(P)=N_G(T)\), with inertia quotient \(S_8\times\langle-I\rangle\). Its factors give \(\lambda\vdash8\) and \(j,-j\) on \(n_0\), yielding \(44\) characters by Clifford induction. At \(\ell=5,7\), we choose \(Q\) generated by an \(\ell\)-cycle of \(S_8\), Sylow in \(W(E_7)\) since \([W(E_7):S_8]=72\). Take its prime-field odd complement \(\widehat Q\) in the Tits group, and put \(P=T_\ell\widehat Q\).

By Proposition~\ref{exc:e7-line-split-one}, \(M=N_G(P)\le N_G(T)\) has torus kernel \(T_*=T_\ell C_{T_{\ell'}}(Q)\) and quotient \(N_W(Q)\). Restriction to \(T_*\) distinguishes the \(Q\)-fixed weights. Sylow conjugacy in \(W_\theta\) gives one weight orbit of \(M\), with inertia quotient
\(\operatorname{AGL}_1(\ell)\times S_{8-\ell}\times\langle-I\rangle.\)
The \(\ell-1\) linear affine characters have values in \(\Q(\mu_{\ell-1})\). The other character is induced from \(1\ne\xi\in\Irr(C_\ell)\), with rational values and degree \(\ell-1\). Hence, \(\mathcal H_\ell\) fixes the \(\ell\) affine characters. Match them to runners \(i\in\mathbb Z/\ell\mathbb Z\) and the core \(\nu\) to the \(S_{8-\ell}\)-character. The choices \(j,-j\) remain on \(n_0\), which centralizes \(\widehat Q\). The inertia indices are prime to \(\ell\); Lemma~\ref{exc:e7-eight-degree} gives \(30,14\) at \(\ell=5,7\).

Let the field lift act by \(1\) on \(\widehat\theta\) and trivially on the quotient factors \(S_8\) or \(\operatorname{AGL}_1(\ell)\times S_{8-\ell}\), and \(C_2\). Above \(N_W(Q)\), the representatives in \(S_8\) admit corrections by the sign torus \(T[2]\) by Lemma~\ref{exc:e7-eight-scalar-local}. The diagonal commutator with \(\widetilde\delta\) exchanges \(j,-j\) on \(n_0\). At odd \(f\), put \(y=\sum_{w\in Q}w(2\omega_7^\vee)\), taking \(Q=1\) for \(\ell>7\). Since \(|Q|\) is odd, \(y(-1)=z\). Choose \(t,c\) with \(t^{r-1}=c^{r-1}=-1\). In the regular overgroup \(\widetilde{\mathbf G}=(\mathbf G_{\mathrm{sc}}\times\mathbf G_m)/\langle(z,-1)\rangle\), put \(\delta=[y(t),c]\). Its Frobenius quotient is \([z,-1]=1\), so \(F_r(\delta)=\delta\). The scalar \(c^2\) is nonsquare in \(\F_q\), and \(Q\)-invariance of \(y\) makes \(\delta\) centralize \(\widehat Q\) and normalize \(P\). Its commutator on \(n_0\) has \(\theta\)-value \(-1\), giving the stated exchange. The character \(\widehat\theta\) is trivial on diagonal commutators from \(S_8\) because \(S_8\) fixes \(s\). Thus, the exchange of \(\widehat\chi_\pm\) has quotient twist \(1\).
Since \(\ell\mid q-1\), \(\sqrt q\) is \(\mathcal H_\ell\)-fixed by \citeby[Lemma~2.3(d)]{RSST}. Lemma~\ref{exc:e7-eight-split-principal} gives global sign \(\sigma(j)/j\). The prime-field diagonal fixes \(B,\theta\) and acts on \(I\) with the pinned \(F_r\). Hence, it exchanges \(\widehat\chi_+,\widehat\chi_-\) when \(\sigma(j)/j=-1\). At even \(f\), the bases and extensions are \(\mathcal H_\ell\)-fixed on \(G,M\). Choose a common character of \(\Z(\widetilde G)\). Thus, the mixed comparison holds on \(N_G(P)\).
\end{proof}

\begin{corollary}[The involution series in odd characteristic]
\label{exc:e7-all-involution-series}
Let \(q\) be odd, \(G=E_{7,\mathrm{sc}}(q)\), and \(\ell\mid |G|\) with \(\ell\ne2,r\) and \(d=\operatorname{ord}_\ell(q)\in\{1,2,3,4,6\}\). Each rational dual involution \(\bar s\) has the comparison on \(\ell'\)-degree characters on \(N_G(P)\) for \(P\in\Syl_\ell(G)\).
\end{corollary}
\begin{proof}
By \citeby[\S11, Propositions~11.9, 11.21 and~11.25]{FeitMS}, the types \(A_1D_6,E_6T_1,A_7\) have \(1,2,2\) rational forms, respectively. In type \(A_1D_6\), by Lemma~\ref{exc:e7-connected-domain}, we obtain the eligible \(d=\operatorname{ord}_\ell(q)\). Proposition~\ref{exc:e7-involution-scalar} covers \(d=1,2\), and Proposition~\ref{exc:e7-connected-four-eight} covers \(d=4\); no other eligible order remains in the stated range. The \(E_6T_1\) cases follow from Proposition~\ref{exc:e7-line-all-forms}. For \(A_7\), Lemma~\ref{exc:e7-eight-degree} leaves signed orders \(m=\operatorname{ord}_\ell(\varepsilon q)=1,4\). At \(m=1\), apply Proposition~\ref{exc:e7-eight-positive-scalar} in the split form and Proposition~\ref{exc:e7-eight-scalar-transport} in the unitary form; Lemma~\ref{exc:e7-spin-staircase} includes both extensions of the \(2\)-core \((3,2,1)\). At \(m=4\), every eligible partition has empty \(2\)-core, so Proposition~\ref{exc:e7-eight-letter-rotations} applies. For characters of \(G/\Z(G)\), these results determine the preimage in \(G\).
\end{proof}

\subsectionanchor{exc:e7-connected-cubic}

\begin{lemma}[The degree domain and rational adjoint extensions]
\label{exc:e7-cubic-adjoint-extensions}\leavevmode\hypertarget{work-E7T118}{}
Next, we write \(G=E_{7,\mathrm{sc}}(q),\allowbreak\; D=E_{7,\mathrm{ad}}(q),\allowbreak\; S=D',\allowbreak\; q=r^f,\allowbreak\; r\geq5\). For \(\bar s\) of {\rm \citeby[Proposition~11.23]{FeitMS}}, the lifts \(s,zs\) have orders \(3,6\), and \(C(s)\) has type \(A_5A_2\). With \(\varepsilon=(-1)^e\equiv q\bmod3\), we put \(X=\varepsilon q\). Let \(\ell\ne r\) be an odd prime divisor of \(|G|\) with \(\operatorname{ord}_\ell(q)\in\{1,2,3,4,6\}\), and set \(m=\operatorname{ord}_\ell(X)\). Both type \(A\) factors are split for \(\varepsilon=1\) and unitary for \(\varepsilon=-1\).
Eligible characters occur precisely at \(m=1\) with \(\ell=5\) or \(\ell>7\), and at \(m=3\). Each eligible character inflates \(\chi|_S\), with \(\chi\in\Irr(D)\) and \(\chi|_S\) irreducible. The parent \(\chi\) extends rationally to \(D\langle F_r\rangle\).
\end{lemma}
\begin{proof}
For the isogeny \(\pi\) in \citeby[(11.9)]{FeitMS}, both \(\ker(\pi^F)\) and \(\operatorname{coker}(\pi^F)\) have order \(|(\ker\pi)^F|\). Thus, the prime-to-\(r\) index is, up to sign,
\(\frac{\prod_{i\in\{2,6,8,10,12,14,18\}}(X^i-1)} {(X^2-1)^2(X^3-1)^2(X^4-1)(X^5-1)(X^6-1)}.\)
Among the admitted orders \(m\), only \(\Phi_1,\Phi_3\) have equal positive multiplicities \(7,3\) in numerator and denominator. At \(m=1\), the index factors \(\Phi_9,\Phi_7\) exclude \(\ell=3,7\). At \(m=3\), we have \(3\ell>18\), so indices \(3\ell^a\) for \(a>0\) are absent.

For the partitions \((\lambda,\nu)\vdash(6,3)\), the hook formula at \(m=3\) requires both \(3\)-cores to be empty. At \(m=1\), require \(\ell\nmid\dim S^\lambda\dim S^\nu\). Thus, every label occurs at \(\ell>7\); at \(\ell=5\), \(\lambda\) has \(5\)-weight one by Proposition~\ref{exc:e7-five-bridge}, and every \(\nu\vdash3\) is allowed.

By \citeby[proof of Proposition~11.23]{FeitMS}, each parent \(\chi\) is rational and \(F_r\)-fixed, and the \(\chi|_S\) are irreducible and distinct. If \(2\nmid f\), \citeby[Lemma~3.2]{FeitMS} gives an extension \(\widehat\chi\) over \(C_f\) with values in \(\Q\). If \(2\mid f\), \(q\) is square and \(\varepsilon=1\). Every \((\lambda,\nu)\) occurs in principal induction on \(D\) from the cubic weight \(\theta\), with neutral reflection type \(A_5A_2\). Take the \(\theta,\theta^{-1}\) models over \(\Q(\zeta_3)\). Next, write \(P_r\) for pinned field pullback and \(J\) for the longest intertwiner from \(\sum_{u\in U_B}u\), where \(U_B=R_u(B)^F\).

At \(r\equiv1\bmod3\), \(P_r\) acts on the \(\theta\)-model by \citeby[Proposition~4.9(i)]{FeitMS}. If \(r\equiv-1\bmod3\), give the cubic weight value \(1\) on \(n_0\phi\), with \((n_0\phi)^f=1\) in \(D\langle\phi\rangle\). On \(I_\chi\), divide \(JP_r\) by the scalar \((\sqrt q)^h\) in \citeby[Proposition~4.16, Step~3]{FeitMS}, with \(h\in\mathbb Z\) and \(\sqrt q\in\Q\). In both cases \(I_\chi\) is isotypic for one extension \(\widehat\chi\). The projector onto \(I_\chi\) is rational because \(\chi\) is rational. Let \(C\) conjugate coefficients. The invertible antilinear map \(JC\) satisfies \((JC)A=A(JC)\) for the operators \(A\) of \(D\) and the field lift. Indeed, \(J\) is rational and \(P_r\) fixes \(\dot w_0\) and permutes \(U_B\). Thus, \(\Q(\widehat\chi)\subseteq\Q(\zeta_3)\cap\mathbb R=\Q\).
\end{proof}

\begin{lemma}[The torus and field generator at signed order three]
\label{exc:e7-cubic-third}\leavevmode\hypertarget{work-E7T120}{}
If \(m=3\), the irreducibles of \((C_3\wr S_2)\times C_3\) label the \(27\) local characters, via the global pair \((\lambda^{(3)},\nu^{(3)})\) of \(3\)-quotients. They have \(\mathcal H_\ell\)-fixed extensions to \(N_D(P)\langle U\rangle\).
\end{lemma}
\begin{proof}
First, take \(b=((123)(456),(123))\in S_6\times S_3\). In the three \(A_2\) subgroups, the Coxeter lifts \(n_i\) satisfy \(n_i^3=1\) and \([n_i,n_j]=1\). Thus, \(n=n_1n_2n_3\) lifts \(b\). Take the longest lift \(n_0\) of \citeby[proof of Proposition~11.23]{FeitMS}, with \(n_0^2=1\) in the adjoint group. \(n_0n=nn_0\), and we set \(F=\operatorname{Int}(n_0^en)F_q\). The fixed line of \(b\) is generated by \((1,1,1,-1,-1,-1)\) in the \(A_5\)-space, of squared norm \(6\), and \(6a^2\ne2\) for \(a\in\Q\). Thus, the primitive \(6\)-space has centralizer \(\mathbf T\). The \hyperlink{work-E7T9}{torsion calculation at \(3\)} is on the \(\ell\)-localized lattice, identical under the \(2\)-isogeny even at \(\ell=7\). It gives \(M=N_D(P)=N_D(\mathbf T)\).

Let \(\mathbf K\) have roots \(A_5A_2\) with the inherited torus lattices, so \(\mathbf K^*=C(s)\). The central \(s\) defines \(\kappa\in\Irr(K)\) of order \(3\), where \(K=\mathbf K^F\). The inertia of \(\kappa|_{\mathbf T^F}\) in \(M\) is \(I=N_K(\mathbf T)\), since its quotient by \(\mathbf T^F\) is \(B=C_{S_6\times S_3}(b)=(C_3\wr S_2)\times C_3\) by Lang. By \citeby[Theorem~4.3.34]{JamesKerber}, the \(9\) wreath-product labels and \(3\) cyclic labels give \(27\) characters with values in \(\Q(\zeta_3)\). Inflate \(\eta\in\Irr(B)\), tensor with \(\kappa|_I\), and induce to \(M\). Its degree is prime to \(\ell\) since \(|C_W(b)|=6\cdot12\cdot18\) and \(\ell\ge7\).

Put \(j=0,1\) for \(r\equiv1,-1\bmod3\), respectively. Let \(U\) lift \(F_r\) in this mark and set \(V=n_0^j U\). Since \(jf\equiv e\bmod2\), we have \(V^f=n^{-1}\), and \(V\) acts trivially on \(B\). On \(\kappa\) the exponent is \(r(-1)^j\equiv1\bmod3\), so \(\kappa^V=\kappa\). On \(\kappa|_I\otimes\eta\), \(n^{-1}\) has scalar in \(\mu_3\) since \(b\in\Z(B)\) and \(n^3=1\). Choose the \(V\)-scalar \(\alpha\in\mu_{3f_3}\) with \(\alpha^f\) equal to that scalar. We have \(\operatorname{ord}_\ell(q)=3,6\), so \(v_3(\operatorname{ord}_\ell(r))=1+v_3(f)\). Hence, \(3f_3\mid\ell-1\), and \(\mathcal H_\ell\) fixes \(\alpha\) and \(\kappa|_I\otimes\eta\). Induction from \(I\langle V\rangle\) to \(M\langle U\rangle\) gives the extension of \(\operatorname{Ind}_I^M(\kappa|_I\otimes\eta)\).
\end{proof}

\begin{proposition}[The connected cubic series]
\label{exc:e7-cubic-connected-all}\label{exc:e7-scalar-cubic-connected}
\leavevmode\hypertarget{work-E7T122}{}\hypertarget{work-E7T119}{}
For \(\bar s\) in {\rm \citeby[Proposition~11.23]{FeitMS}} with \(r\ge5\), the mixed comparison holds on \(N_G(\widehat P)\), for \(\widehat P\in\Syl_\ell(G)\), at every odd \(\ell\ne r\) with \(\operatorname{ord}_\ell(q)\in\{1,2,3,4,6\}\). Next, we restrict the characters from \(D,N_D(P)\) to \(S,N_S(P)\) and inflate to \(G,N_G(\widehat P)\). The adjoint field extensions are \(\mathcal H_\ell\)-fixed.
\end{proposition}
\begin{proof}
Let \(P\in\Syl_\ell(S)\) and \(M=N_D(P)\). Lemma~\ref{exc:e7-cubic-adjoint-extensions} gives the eligible signed orders \(m=1,3\) in this range and the global \(\mathcal H_\ell\)-fixed field extensions. For \(m=3\), use Lemma~\ref{exc:e7-cubic-third}.

At \(m=1\), let \(T\) have mark \(n_0^e\), with the prime-field representative \(n_0\in D\) of \(-I\), and let \(\kappa\in\Irr(T)\) be the cubic weight dual to \(\bar s\). Put \((-1)^j\equiv r\pmod3\), \(j\in\{0,1\}\), so \(e\equiv jf\pmod2\). The marked field lift \(U\) satisfies \(U^f=n_0^{-e}\); hence \(V=n_0^jU\) has \(V^f=1\). The torus inertia quotient is \(S_6\times S_3\) at \(\ell>7\). If \(\ell=5\), take \(Q=\langle(12345)\rangle\le S_6\) and its order-\(5\) lift \(\widehat Q\) across the Tits \(2\)-kernel. Restrict to \(T_*=T_5C_{T_{5'}}(Q)\). The normalizer construction of Proposition~\ref{exc:e7-involution-scalar} and injectivity of restriction on \(Q\)-fixed weights from Lemma~\ref{exc:e7-scalar-support} give inertia quotient
\(N_{S_6\times S_3}(Q)=\operatorname{AGL}_1(5)\times S_3\).
Match the \(S_6\)-label by Proposition~\ref{exc:e7-five-bridge} and retain \(\nu\vdash3\). Extend the weight by \(1\) on the subsystem Tits representatives, with \(V\) acting by identity. The characters of \(S_6\times S_3\) and \(\operatorname{AGL}_1(5)\times S_3\) are \(\mathcal H_\ell\)-fixed. If \(\sigma\) inverts \(\kappa\), \(n_0\) corrects the inversion and fixes \(V\), so the extensions are fixed at \(m=1\) for all \(f\).

In every mark, \(M=N_D(P)\) satisfies \(M/(M\cap S)=D/S\) by Frattini, since \(P\le S\lhd D\) is Sylow in \(D\). The nontrivial twist from \(D/S\) changes \(s\) of order \(3\) to \(zs\) of order \(6\). The torus orbits of \(s\) and \(zs\) are disjoint. At \((m,\ell)=(1,5)\), restriction to \(T_*\) is injective on \(Q\)-fixed weights. By Clifford theory \citeby{Clifford1937} at index \(2\), the restrictions to \(N_S(P)=M\cap S\) are irreducible and distinct. At \(m=3\) this includes \(\operatorname{Ind}_I^M(\kappa|_I\otimes\eta)\) from Lemma~\ref{exc:e7-cubic-third}. Let \(\widehat P\) be the unique Sylow \(\ell\)-subgroup of the preimage of \(P\). Then, \(N_G(\widehat P)\) is the preimage of \(N_S(P)\). Next, inflate the restrictions to \(G,N_G(\widehat P)\), with \(z\) in both kernels. The extensions over \(F_r\) are \(\mathcal H_\ell\)-fixed, have factor set \(1\), and give the same scalars on \(z\). Match \((\lambda,\nu)\) via their quotients at \(m=3\) and the scalar inertia characters at \(m=1\). This includes the \(A_5A_2\) row of Lemma~\ref{exc:e7-quasi-scalar-cut}.
\end{proof}

\subsectionanchor{exc:e7-six-full}

\begin{lemma}[The degree domain and the two inertia groups]
\label{exc:e7-six-odd-domain}\leavevmode\hypertarget{work-E7T46}{}
Let \(G=E_{7,\mathrm{sc}}(q)\), \(q=r^f\), \(r\ge5\). By {\rm \citeby[proof of Proposition~11.20, Step~1]{FeitMS}}, the adjoint element \(\bar s\) has order \(6\) and connected centralizer of type \(A_2^3T_1\). Choose \(\varepsilon=(-1)^e\) with \(x=\varepsilon q\equiv1\bmod3\). Next, we let \(w=(1\,3)\) on the \(A_2\)-factors. Moreover, Frobenius acts by \(1\) or \(w\), independent of \(\varepsilon\). At an odd prime \(\ell\mid |G|\) with \(\ell\ne r\), set \(m=\operatorname{ord}_\ell(x)\).
The form with permutation \(w\) has eligible count \(0\). The form with permutation \(1\) contributes at \(m=1\) with \(\ell>7\) and at \(m=3\), with \(9\) singletons and \(9\) diagonal pairs at either order. In \(M=N_G(P)\), the torus inertia quotient is \(J_0\rtimes\langle w\rangle\), with \(J_0=S_3^3\) at \(m=1\) and \(J_0=C_3^3\) at \(m=3\). The involution \(w\) exchanges the outer factors.
\end{lemma}
\begin{proof}
First, put \(B_0=\Phi_5\Phi_{10}\Phi_7\Phi_{14}\Phi_8\Phi_{12}\Phi_9\Phi_{18}\) at \(x\). The ambient order divided by \(|C_{\mathbf G^*}(\bar s)^F|\) from Lemma~\ref{exc:e7-quasi-scalar-cut} gives, up to sign,
\(\Phi_2^4\Phi_6^3\Phi_4^2B_0,\qquad \Phi_1^3\Phi_2^3\Phi_3\Phi_6^2\Phi_4B_0\)
for permutations \(1,w\), respectively. The second contains \(\Phi_m\) whenever \(m\mid i\) for an ambient degree \(i\). The first is an \(\ell\)-unit only at \(m=1,3\). At \(m=1\), the factors \(\Phi_9,\Phi_5,\Phi_7\) exclude \(\ell=3,5,7\). At \(m=3\), we have \(3\ell>18\). The \(A_2\) degrees \(1,q(q+\varepsilon),q^3\) are \(\ell\)-units at \(m=1,3\). By \citeby[proof of Proposition~11.20, Steps~1--2]{FeitMS}, the form with permutation \(1\) has \(27\) characters, with \(k=1\) at \(q\equiv\pm1\bmod12\) and \(k=-1\) at \(q\equiv\pm5\bmod12\). Thus, all \(27\) are eligible at \(m=1,3\).

Take the ambient longest lift \(n_0\) and the lift \(y\) of \(w\) from Lemma~\ref{exc:e7-six-component}, with \(y^2=z\). The middle coroot correction fixes the \(A_2\)-pinning there. Take order-\(3\) Coxeter lifts \(a_1,a_2\) in the first and middle \(A_2\) and set \(a_3=ya_1y^{-1}\). Then, \([a_i,a_j]=1\), and conjugation by \(y\) exchanges \(a_1,a_3\) and fixes \(a_2\). Put \(n_b=1\) at \(m=1\) and \(n_b=a_1a_2a_3\) at \(m=3\). The mark \(n_0^en_b\) satisfies \(n_0^en_b\,y=y\,n_0^en_b\) and fixes \(\bar s\). It fixes each component of \(A_2^3\).

The primitive torus is maximal at \(m=1\), and at \(m=3\) its space is the direct sum \(V_1\oplus V_2\oplus V_3\) of the \(A_2\)-planes. Its perpendicular line at \(m=3\) has squared norm \(6\) for a primitive vector \(\gamma\) and \(6a^2\ne2\) for \(a\in\Q\). Thus, the centralizer is \(\mathbf T\), the marked maximal torus. At \(m=3\), the degrees \(6,12,18\) contribute the three \(\Phi_3\)-directions, including \(\ell=7\). At either order the rational \(\ell\)-part of \(\mathbf T^F\) is Sylow in \(G\) by the degree list for \(E_7\). By \citeby[Theorem~3.3]{EnguehardMichel}, \(P\) normalizes a unique Sylow \(\operatorname{ord}_\ell(q)\)-torus \(\mathbf S_d\), the one in \(\mathbf T\). Since \(\mathbf T=C_{\mathbf G}(\mathbf S_d)\), \(M\le N_G(\mathbf T)\). Conversely, \(P=(\mathbf T^F)_\ell\) gives \(N_G(\mathbf T)\le M\).

With \(T=\mathbf T^F\), we let \(\theta\) be the weight dual to \(\bar s\). The geometric inertia quotient is \(S_3^3\rtimes\langle w\rangle\). By Lang on \(\mathbf T\), we obtain the centralizer of \(n_0^en_b\) on the geometric quotient, namely \(J_0\rtimes\langle w\rangle\). At \(m=1\), extend \(\theta\) by value \(1\) on subsystem representatives because \(\theta=1\) on neutral coroot tori. At \(m=3\), give value \(1\) on \(\langle a_1,a_2,a_3\rangle\), a complement because the \(a_i\) have order \(3\) and independent images in \(W\). At either order give \(y\) the scalar \(j\) with \(j^2=k\).

For outer labels \(\lambda_1\ne\lambda_3\), induce from \(J_0\). At \(\lambda_1=\lambda_3\), we extend with tensor flip \(\pm\mathrm{flip}\). Each factor has \(3\) labels, giving \(9\) singletons and \(9\) pairs. In the regular group, \(w\) changes \([s,t_0]\) by the quadratic quotient, while \(J_0\) fixes \([s,t_0]\). Hence, the diagonal changes \(j\) to \(-j\) on each pair \((\lambda_1,\lambda_2,\lambda_1)\). The torus weights over \(\bar s\) form one \(M\)-orbit, since Sylow conjugacy in \(C(\bar s)\) lets the conjugator normalize the primitive \(\ell\)-subgroup. All local degrees are \(\ell'\)-numbers since \(P\le T\).
\end{proof}

\begin{lemma}[Extensions for a rotated torus and the split global action]
\label{exc:e7-six-odd-fields}\leavevmode\hypertarget{work-E7T49}{}
At \(m=1,3\), the local pairs have sign \(\sigma(j)/j\) for \(\sigma\in\mathcal H_\ell\), and each singleton is \(\sigma\)-fixed. The field extensions have sign \(\sigma(j)/j\) on pairs and sign \(1\) on singletons. Both global forms \(\varepsilon=\pm1\) have this base action.
\end{lemma}
\begin{proof}
First, choose \(t=0,1\) with \((-1)^t r\equiv1\bmod6\). Next, put \(V=n_0^tU\), where \(U\) acts by \(F_r\) in the preceding mark. Then \(V\) fixes \(\theta,y,a_i\) and
\(V^f=z^{(tf-e)/2}n_b^{-1}.\)
The sign \(k^{(tf-e)/2}\) is \(1\) at even \(f\) since \(q\equiv1\bmod12\). At odd \(f\) this sign is its own \(f\)-th root. The relative scalar on \(n_b^{-1}\) is \(1\) at \(m=1\) and lies in \(\mu_3\) at \(m=3\). At \(\lambda_1\ne\lambda_3\), both blocks have one scalar on \(b^{-1}\) because \(b\) is central in \(J_0\). If \(m=3\), take its \(f\)-th root in \(\mu_{3f_3}\) as in Lemma~\ref{exc:e7-cubic-third}. Choose one \(V\)-scalar for \(\pm j\) at \(\lambda_1=\lambda_3\).
Each \(\sigma\) gives \(\theta^\sigma=\theta^{\pm1}\). At \(\theta^\sigma=\theta^{-1}\), conjugate by \(n_0\), which centralizes \(V\) and the chosen lifts \(y,a_i\). The relative values lie in \(\Q\) at \(m=1\) and \(\Q(\zeta_3)\) at \(m=3\), fixed since \(\ell\equiv1\bmod3\) at \(m=3\). The sign is then \(\sigma(j)/j\). Given \(\lambda_1\ne\lambda_3\), the signs \((1,-1)\) implement it and fix the \(V\)-operator.

At \(\varepsilon=1\), principal induction from \(\theta\) has all \(27\) labels of \(S_3^3\rtimes C_2\). By \citeby[Theorem~2.2, Lemma~4.3, Corollary~4.5 and Proposition~5.4]{SF}, the Hecke action for \(A_2^3\) is ordinary on \(\Irr(S_3^3)\). The extension factors are signs \(\eta_1=\eta_2\), with ratio \(1\). The length factor is \(1\) since \(\sqrt q\) is fixed by \(\mathcal H_\ell\) at \(\operatorname{ord}_\ell(q)=1,3\). Thus, each global pair has sign \(\sigma(j)/j\). At \(m=3\), we have that the calculation on \(C_3^3\) gives the same sign on \(M\). Match the \(3\) labels of \(S_3\) and \(C_3\) by bijections \(f_1,f_2,f_3\) with \(f_1=f_3\). Then, \((f_1\times f_2\times f_3)\circ w=w\circ(f_1\times f_2\times f_3)\).

At \(\varepsilon=-1\), Proposition~\ref{exc:e7-six-scalar-compare} gives the detector at \(-b\) independently of \(\ell\), with rank-one group \(\mathrm{SL}_2(q^3)\). Its two source rows transfer \((a/r)\) to each target with \(\lambda_1=\lambda_3\). The \(A_2\) Weyl values at a \(3\)-cycle are \(1,1,-1\). Thus, their sum is odd in \(\mathbb Z\), so the entries differ. For \(a\bmod r\) on \(\mu_r\), the detected sign is \((a/r)\). Since \(f\) is odd and \(-q\) has odd order modulo \(\ell\), we get \((r/\ell)=(-1/\ell)\). Reciprocity and the value of \(k\) above give \((a/r)=\sigma(j)/j\). At \(\lambda_1\ne\lambda_3\), rationality follows from \citeby[Proposition~11.20, Steps~4--5]{FeitMS}.
\end{proof}

\begin{proposition}[Field and diagonal actions in the factorwise series]
\label{exc:e7-six-complete}\leavevmode\hypertarget{work-E7T53}{}
For \(\bar s\) in {\rm \citeby[Proposition~11.20]{FeitMS}}, the form with permutation \(1\) has the mixed comparison on \(N_G(P)\) for all eligible odd \(\ell\ne r\) and all \(f\). The form with permutation \(w\) has zero eligible characters.
\end{proposition}
\begin{proof}
Suppose \(2\nmid f\). By \citeby[proof of Proposition~11.20, Step~1]{FeitMS}, the central cocharacter \(v\) has \(v(-1)=z\) and \(w(v)=-v\). \(b(v)=v\). Take \(h=[v(u),c]\) with \(u^{\varepsilon r-1}=c^{r-1}=-1\) as in Lemma~\ref{exc:e7-six-component}. Since \(v\) is perpendicular to all three \(A_2\)-factors, \(h\) lies in \(\widetilde G^F\), induces the noninner diagonal, and centralizes \(V\) in both marks. Its commutator on \(y\) flips \(j\) by the quadratic quotient of \(\widetilde G\). Given any \(\chi_\pm\), compose complex conjugation with the diagonal \(h\) if necessary to fix \(\chi_\pm\). It inverts differences in \(\Irr(C_f)\) and fixes a unique extension \(\widehat\chi_\pm\). The sign on both extensions is \(\sigma(j)/j\) by Lemma~\ref{exc:e7-six-odd-fields}. Choose one character of \(\langle z,c^2\rangle\) for both sides.

For the \(9\) singletons, order the parent labels as \((\lambda_1,\lambda_3)\). Next, take the lift \([s,t_0]\) and the scalar \(b_A\) from Proposition~\ref{exc:e7-six-scalar-compare}. By \citeby[Proposition~11.20, Steps~4--5]{FeitMS}, the restrictions on \(G\) are irreducible and the twist on \(\widetilde G\) is dual to \(b_A\). The local calculation applies with \(J_0\) because \(n_0\) centralizes the rotation lifts \(a_i\). At \(A=r\), the factor is \(1\). Glue the parent on \(\widetilde G\) to the rational extension over \(C_f\), and the local parent to its \(M\langle V\rangle\)-extension. On each restriction \(\chi\), the intertwiners differ by \(\alpha\in\mathbb C^\times\), allowing the given power at \(V^f\). The lift formula gives equal \(\widetilde G/G\)-ratios. The extensions give equal \(V\)-ratios.

\hypertarget{work-E7T52}{}Suppose \(f\) is even. Then \(q\equiv1\bmod12\) and \(k=1\). With \(S=G/\Z(G)\), put \(D=E_{7,\mathrm{ad}}(q)\). Next, we let \(I_\theta,I_{\theta^{-1}}\) be split Borel inductions on \(S\). Next, on \(I_\theta\oplus I_{\theta^{-1}}\), take the longest Bruhat operator \(A\) before normalization, on \(U_B\)-coset functions with \(U_B=R_u(B)^F\). It exchanges \(e_\theta,e_{\theta^{-1}}\) and satisfies \(A\,P_r=P_r\,A\). The simple sums \(A_i\) satisfy the positive braid relations by \(U_B\)-coordinates on length-additive cells \(BwB\). In \(E_7\) the longest braid is central, so \([A,A_i]=0\). Also \(A^*=A\) since the adjoint kernel has \(n_0^{-1}=n_0\) in \(S\).

Lift \(\theta\) to the order-\(12\) split weight dual to \(s\) on \(D\). Since \(D=B_DS\), restriction gives the principal modules on \(S\), with the same longest sum on \(U_B\). The reflection stabilizer is \(W(A_2)^3\). By \citeby[Proposition~4.16, Steps~1--2]{FeitMS}, the eigenvalues are \(q^{63+c_\psi}\) of \(A^2\), with \(c_\psi\in\mathbb Z\) and \(63=|\Phi^+(E_7)|\). Their positive square roots lie in \(\Q\) since \(q\) is square. Interpolate \(p\in\Q[X]\) with \(p(a)=a^{-1/2}\) on the distinct eigenvalues and put \(J=Ap(A^2)\). The sum \(I_\theta\oplus I_{\theta^{-1}}\) is rational, so \(J\) is rational and exchanges \(I_\theta,I_{\theta^{-1}}\), with \(J^2=1\).

On \(I_\theta\), \(J^tP_r\) implements the field and has \(f\)-th power \(1\). For a returning Bruhat corner \(e_\theta A_we_\theta\), \(P_r\) fixes \(A_w\) and transports \(e_\theta\), and \(J^t\) returns \(e_\theta\). Evaluation on the pinned representatives \(\dot w\) shows these kernels span the commutant \(\mathcal A\). Thus, \([J^tP_r,\mathcal A]=0\), and the extension of \(\chi\) occurs with its original multiplicity in \(I_\theta\). If \(\sigma\) inverts \(\theta\), correct by \(J\), with \(J(J^tP_r)=(J^tP_r)J\). By Lemma~\ref{exc:e7-six-odd-fields}, \(\chi^\sigma=\chi\), so the chosen extension is \(\sigma\)-fixed. Its local counterpart on \(M\langle V\rangle\) is also \(\sigma\)-fixed. For the pair \((\chi_+,\chi_-)\), the ordinary stabilizers over \(G\) and \(M\) are the field stabilizers, since \(\delta\) exchanges \(\chi_+,\chi_-\).

For an unequal singleton, take parents \(R\) on \(D\) and \(R'\) on \(N_D(P)\) with the same outer ordering. Let \(\nu_A\in\Irr(D/S)\) be nontrivial exactly at \(A\equiv\pm5\bmod12\). With \(t_0=1\), the formula at the lift \(t_0\) gives twist \(\nu_A\) under coefficients and \(\nu_r\) under the field. Next, let \(R|_S\) afford the base character \(\chi\) and write \(T_0\) for its operator on \(V\). Under Lang transport \(V\in S\langle\phi\rangle\). Thus, Schur's lemma on \(R|_S\) gives
\(T_0 R(g)T_0^{-1}=\nu_r(g) R(VgV^{-1}),\qquad T_0^f=R(V^f).\)
Next, choose \(R(g)T_0^i\) on \(gV^i\) for \(0\le i<f\). The multiplication factor on \(gV^i,hV^j\) is \(\nu_r(h)^i\) also when \(i+j\ge f\), by the power relation. For \(R'\) this gives \(\nu_r(h)^i\) on its domain.

Given \(\sigma\in\mathcal H_\ell\), the intertwiners for \(\widehat\chi\) and the parent twist \(\nu_A R\) are proportional on \(S\) since \(R|_S\) is irreducible. Thus, \(\nu_A\) is the coefficient ratio on \(D\) and \(1\) on \(V\), with the same restrictions on \(N_D(P)\langle V\rangle\). Ordinary conjugation has factor set \(\nu_r(h)^i\), also at simultaneous returns. Inflate through \(G\to S\) with \(z\) acting trivially. The eligible orders \(m=1,3\) are from Lemma~\ref{exc:e7-six-odd-domain}.
\end{proof}


\subsectionanchor{exc:e7-quartic-split-scalar-section}

\begin{lemma}[Field extensions of the split adjoint parents]
\label{exc:e7-quartic-scalar-parents}\leavevmode\hypertarget{work-E7T95}{}
Suppose \(q=r^f\equiv1\bmod4\). With \(G=E_{7,\mathrm{sc}}(q)\), we put \(S=G/\Z(G)\) and \(D=E_{7,\mathrm{ad}}(q)\). In both series, \(z\in\Z(G)\) acts trivially. Next, in \(D\) choose a split torus \(T\) and Borel \(B=TU_0\), and put \(M_D=N_D(T)\), \(M_S=M_D\cap S\). The reflection subsystem of \(s\) is \(R=D_4A_1^2\) or \(A_3^2A_1\).
Let \(\theta\in\Irr(T)\) correspond to either quartic lift \(s\). Each constituent of \(\operatorname{Ind}_B^D\theta\) has a rational extension over \(F_r\). If \(7<\ell\mid q-1\), each local parent on \(M_D\) over \(\theta\) has a rational extension over \(F_r\). An extension restricts irreducibly to \(S\langle F_r\rangle\) or \(M_S\langle F_r\rangle\) if its parent restricts irreducibly to \(S\) or \(M_S\).
\end{lemma}
\begin{proof}
By \citeby[Proposition~11.22, Steps~3--4, and Proposition~11.24, Step~2]{FeitMS}, the principal constituents \(\chi\) are rational and \(F_r\)-fixed. At odd \(f\), we choose the real extension \(\widehat\chi\), unique and rational by \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}.
Suppose \(f\) is even and put \(\phi=F_r\). Next, on \(V_\theta\oplus V_{\theta^{-1}}\), let
\((Pv)(g)=v(\phi^{-1}(g)),\qquad (Jv)(g)=\sum_{u\in U_0}v(n_0^{-1}ug).\)
The invertible \(D\)-operator \(J\) exchanges \(V_\theta,V_{\theta^{-1}}\). The coefficients of \(J\) are rational and \(F_r\) fixes \(n_0\) and permutes \(U_0\). Hence, \(J\) satisfies \(JP=PJ,\ JC=CJ\) for coefficient conjugation \(C\). The reflection algebra is \(H_q(W(R))\) since \(\theta(\alpha^\vee(t))=1\). Thus, apply \citeby[Proposition~4.16, Steps~1--3]{FeitMS} for the reflection group \(W(R)\). At \(r\equiv1\bmod4\), \(P\) acts on \(V_\theta\) and gives one extension \(\widehat\chi\) in each isotypic component \(V_\chi\), with its multiplicity by \citeby[Proposition~4.9(i)]{FeitMS}. At \(r\equiv-1\bmod4\), \(n_0\phi\) fixes \(\theta\) and \((n_0\phi)^f=1\) in \(D\langle\phi\rangle\). Give \(n_0\phi\) value \(1\). On the \(\chi\)-isotypic part of \(V_\theta\), the operator for \(\phi\) is \(JP/q_\chi\) by \citeby[Proposition~4.16, Step~3]{FeitMS}. Specifically, \(q_\chi\) is an integral power of \(\sqrt q\in\Q\). The component is isotypic for \(\widehat\chi\).
The models and operators act over \(\Q(i)\). Since \(\chi\) is rational, the projector onto \(V_\chi\) is rational. On \(V_\chi\), the invertible antilinear \(JC\) is \(D\)-linear and centralizes \(P\) or \(JP/q_\chi\). Thus, \(\Q(\widehat\chi)\subseteq\Q(i)\cap\mathbb R=\Q\).

Suppose \(7<\ell\mid q-1\). The covering has kernel \(\langle z\rangle\) of order \(2\), and \(\ell\nmid|W(E_7)|\), so \(P=T_\ell\) is Sylow in \(D\) and corresponds upstairs. A root \(\alpha\) divisible by \(\ell\) in the character lattice would give \(\ell\mid\langle\alpha,\alpha^\vee\rangle=2\). Thus, every root \(\beta\) has \(\beta(T[\ell])\ne1\), and the connected centralizer of \(T[\ell]\) is \(\mathbf T\). Hence, \(N_D(P)=M_D\). The same proof holds in \(S\) and \(G\) because the central \(2\)-cover induces an isomorphism on \(\ell\)-torsion.

The inertia quotient of \(\theta\) in \(M_D\) is \(W(R)\), by connectedness of \(C(s)\). The coroot tori lie in \(\ker\theta\). Thus, we extend \(\theta\) by value \(1\) on subsystem Tits lifts. Tensor with \(\eta\in\Irr(W(R))\) and induce to \(M_D\). The labels \(\eta\) are rational, and \(n_0\) corrects inversion of \(\theta\) and fixes the Tits lifts \(n_\alpha\). Thus, the local parents \(\chi\) are rational and \(F_r\)-fixed. At odd \(f\), take its rational extension \(\widehat\chi\) as above.

At even \(f\), choose \(Jv(g)=v(n_0^{-1}g)\) on the models induced from \(T\), so \(J^2=1\). Next, choose \(P\) or \(JP\) by the same congruences on \(r\); its \(f\)-th power is \(1\). On an admissible \(T\dot w T\), evaluation at \(\dot w\) determines the kernel line. Both \(F_r\) and \(n_0\) fix \(\dot w\). Thus, \(P\) or \(JP\) centralizes the commutant \(\mathcal A\). The component \(V_\chi\) is isotypic for \(\widehat\chi\), rational by the same \(JC\) argument. The nontrivial \(D/S\)-twist gives \(zs\) from \(s\). The conjugator between \(zs\) and \(s\) gives the based component action on \(W(R)\) for both \(D,M_D\). Each orbit of size \(2\) gives one singleton \(\rho\). Its parent extension restricts to \(\widehat\rho\).
\end{proof}


\subsectionanchor{exc:e7-quartic-degree-section}

\begin{proposition}[The quartic degree domain]
\label{exc:e7-orthogonal-quartic-domain}\label{exc:e7-linear-quartic-domain}
\leavevmode\hypertarget{work-E7T116}{}\hypertarget{work-E7T123}{}
Let \(G=E_{7,\mathrm{sc}}(q)\), with \(q=r^f\) odd, and choose
an odd prime \(\ell\mid|G|\), \(\ell\ne r\), and \(P\in\Syl_\ell(G)\).
Put \(d=\operatorname{ord}_\ell(q)\in\{1,2,3,4,6\}\) and
\(q\equiv\varepsilon\pmod4\), with \(\varepsilon\in\{1,-1\}\).
Let \(s\in G^*\) label one of the quartic types \(D_4A_1^2,A_3^2A_1\) of
{\rm \citeby[Propositions~11.22 and~11.24]{FeitMS}}, and let \(z\) be the central involution of \(G\).
The rational lift has central value \(1\) at \(z\), and the other rational form has value \(-1\).
The first has \(\ell'\)-degree characters exactly when
\(\ell>7\) divides \(q-\varepsilon\) or \(d=4\);
the second has them exactly when \(d=4\).
In each nonempty case, the full eligible series \(\mathcal E(G,s)_{\ell'}\)
has the mixed comparison on \(N_G(P)\); denote its local image by \(X_s\).
\end{proposition}\begin{proof}
Write \(P_j=q^j-1\), \(X=\varepsilon q\), and
\(A=P_2P_6P_8P_{10}P_{12}P_{14}P_{18}\).
For \(D_4A_1^2\), the two centralizer denominators away from \(2,r\) are
\((q-\varepsilon)P_2^3P_4^2P_6\) and
\((q+\varepsilon)P_2P_4^2P_6(q^4+1)\), respectively
\citebyparen[proof of Proposition~11.22, Step~1]{FeitMS}.
For \(A_3^2A_1\), they are
\((X^2-1)^3(X^3-1)^2(X^4-1)^2\) and \(P_2P_4P_6P_8\)
\citebyparen[proof of Proposition~11.24, Step~1]{FeitMS}.
In the indicated range of \(d\), cancellation against \(A\) leaves an
\(\ell\)-unit index only at the scalar order and \(d=4\) in the first forms,
and only at \(d=4\) in the second forms.
At the scalar order, evaluation of the cancelled indices at \(X=1\)
gives \(3780\) and \(2520=|W(E_7)|/(4!^2\,2)\), respectively,
excluding \(\ell=3,5,7\). At \(d=4\), \(4\ell>18\).
The Jordan degree formula therefore excludes all other cases in this range.

At the remaining primes, take the Sylow \(\Phi_d\)-series on the connected factors.
The relative Weyl groups have only \(2,3\) as prime divisors, and the residual
\(A_1\)-sources have degrees powers of \(q\). The hook criterion gives
precisely these eligible labels; any omitted \(\Phi_d\)-factor makes the degree
\(\ell\)-divisible, since the residual denominators are \(2\)-powers
\citebyparen[\S\S3--4]{ExcGenericBlocks}\citebyparen[Proposition~7.3]{ExcEqualHeights}.
In the faithful \(A_3^2A_1\)-form, \(\operatorname{ord}_\ell(q^2)=2\),
and every partition of \(4\) has empty \(2\)-core.
At the scalar order with \(\varepsilon=1\), use
Theorem~\ref{exc:split-pinned-triple}; with \(\varepsilon=-1\), use
Propositions~\ref{exc:e7-four-orthogonal} and~\ref{exc:e7-four-two-a}.
At \(d=4\), Propositions~\ref{exc:e7-four-centre-compare},
\ref{exc:e7-four-faithful-compare} and~\ref{exc:e7-four-linear-compare}
compare both rational forms with all their eligible labels.
\end{proof}

\begin{corollary}[Disjoint local images of the quartic series]
\label{exc:e7-quartic-union}
In {\rm Proposition~\ref{exc:e7-orthogonal-quartic-domain}}, the two quartic types give disjoint
\(X_s\subseteq\Irr_{\ell'}(N_G(P)).\)

\end{corollary}
\begin{proof}
At \(d=1,2\), choose a maximal torus of type \(\varepsilon\). At \(d=4\), choose a Sylow \(\Phi_d\)-torus \(\mathbf S\). Such \(\mathbf S\) are rationally conjugate with \((\mathbf S^F)_\ell\in\Syl_\ell(G)\). Conjugate that subgroup to \(P\). Also, the choices differ by \(M=N_G(P)\), which acts trivially on \(\Irr(M)\).
At \(d=1,2\), both contributions have sign \(1\) on \(z\). Each restriction to \(T\lhd M\) lies over the orbit \(W\theta\) of its covering weight \(\theta\). Conjugacy of weights implies conjugacy of \(s\). Hence, the connected centralizers in \(\mathbf G^*\) are conjugate. The types \(D_4A_1^2,A_3^2A_1\) differ, so the two orbits on \(\Irr(T)\) are disjoint. The value on \(z\) distinguishes the forms at each \(d\).
If \(d=4\), we write \(T=\mathbf S^F\) for the common primitive torus, \(L=C_{\mathbf G}(\mathbf S)^F\), and \(M=N_G(P)\). At \(d=4\), the rational \(D_4A_1^2\)-characters are trivial on \(T\) by Lemma~\ref{exc:e7-four-centre-labels}. The rational \(A_3^2A_1\)-sources have nontrivial quadratic weight on \(T\) by Lemma~\ref{exc:e7-four-linear-rotations}. Since \(T\lhd M\), that weight has nontrivial \(M\)-conjugates. Thus, the images differ on \(T\) at central sign \(1\). On \(L\), the constituents of an irreducible of \(M\) form a single \(M\)-orbit, with conjugate inertias. The faithful \(D_4A_1^2\)-inertia quotient over \(L\) is abelian by Lemma~\ref{exc:e7-four-faithful-weight}. For \(A_3^2A_1\) it is \(D_8\circ C_4\) by Lemma~\ref{exc:e7-four-linear-inertia}, nonabelian since the embedded \(D_8\) has commutator subgroup of order \(2\). Thus, the source orbits in \(\Irr(L)\) are disjoint.\qedhere
\end{proof}

\begin{corollary}[The nonidentity quasi-isolated series in odd characteristic]
\label{exc:e7-qiso-odd-series}
Let \(1\ne s\in G^*\) be rational and quasi-isolated, with \(r\nmid |s|\). The \(\ell'\)-degree characters of \(\mathcal E(G,s)\) admit the series-wise comparison on \(N_G(P)\) at every odd \(\ell\ne r\) dividing \(|G|\) with \(\operatorname{ord}_\ell(q)\in\{1,2,3,4,6\}\).
\end{corollary}
\begin{proof}
The types for \(|s|=2\) in \citeby[\S11.4, opening paragraph]{FeitMS} are \(A_1D_6,E_6,A_7\), with \(5\) forms covered by Corollary~\ref{exc:e7-all-involution-series}. At \(|s|=4\), the types \(D_4A_1^2,A_3^2A_1\) each have \(2\) rational forms \(\bar s\), covered by Proposition~\ref{exc:e7-orthogonal-quartic-domain}. Their images \(X_s\) are disjoint by Corollary~\ref{exc:e7-quartic-union}. Given \(r\ge5\), \(A_5A_2\) occurs at \(|s|=3\) and \(A_2^3\) at \(|s|=6\). At \(|s|=3\), see Proposition~\ref{exc:e7-cubic-connected-all}. At \(|s|=6\), Proposition~\ref{exc:e7-six-complete} gives count \(0\) at permutation \(w\) and the comparison for permutation \(1\). If \(r=3\), semisimplicity gives \(3\nmid |s|\). Each comparison takes the local image \(X_s\). For \(\bigcup_s X_s\), see Corollary~\ref{exc:e7-assemble} for disjointness of \(X_s\).
\end{proof}

\begin{proposition}[The singular nonidentity primitive part]
\label{exc:e7-quartic-subtract}
\leavevmode\hypertarget{work-E7T206}{}
In {\rm Proposition~\ref{exc:e7-quartic-geometry}}, we suppose \(y\ne1\) and \(\Cen(y)=\mathbf K^*\) has type \(D_4A_1\). The cyclic comparison on the twisted \(D_4\) and signed induction in \(G\) give the mixed comparison above \(y\).
\end{proposition}
\begin{proof}
Put \(X=\operatorname{Spin}_8^-(q)\), \(S=\mathbf S^F\) for its primitive torus, \(P_X=S_\ell\), and \(L_X=C_X(S)\). Next, we let \(F_X\) denote the bijection of Proposition~\ref{spind:minus-four-cyclic} on \(X\), constructed in Proposition~\ref{exc:e7-cyclic}. Fix \(x\ne1\) as the primitive \(\pi\)-part.
Every aligned nonidentity \(\pi\)-part \(x\) in the dual lies in \(\mathbf S^*\), since \(\operatorname{SO}_4^+(q)\) has \(\pi'\)-order. Given any prime \(v\mid|x|\), its order-\(v\) power \(x_v\) has eigenvalues \(a,a^q,a^{-1},a^{-q}\) on the negative pair, distinct since \(\operatorname{ord}_v(q)=4\). It fixes the residual space \(V_0\) of dimension \(4\). Isometries \(h\) with \(hx_v=x_vh\) have reciprocal eigenvalues on the \(x_v\)-eigenspaces. Hence, \(h\) has determinant \(1\) off \(V_0\) and on \(V_0\). Under a central \(2\)-isogeny \(\pi_0\), \(x_v\) has a unique lift of order \(v\), so its centralizer lifts. This gives \(C_{\mathbf X^*}(x_v)=\mathbf L_X^*\). Since \(x\in\Z(\mathbf L_X^*)\), also \(C_{\mathbf X^*}(x)=\mathbf L_X^*\).

Let \(\theta_x\) be the weight of \(S_\pi\) dual to \(x\). The isogeny \(\mathbf S\times[\mathbf L_X,\mathbf L_X]\to\mathbf L_X\) has \(2\)-primary kernel and rational cokernel. On \(S_\pi\) finite-torus duality gives \(\theta_x\). The primitive normalizer gives \(C_4\), generated by a negative \(2\)-cycle. Correct the quarter-turn \(c\) by a sign on \(V_0\), then lift by Lang in \(\mathbf S\). The \(C_4\)-action on \(S_\pi\) is by \(1,q,-1,-q\) up to orientation, distinct modulo each \(v\mid|x|\). Thus, \(\theta_x\) has inertia \(L_X\) in \(N_X(P_X)\). For each source \(\tau\) of \(L_X\) above \(\theta_x\), the full centralizer \(C_{\mathbf X^*}(x)=\mathbf L_X^*\) gives \(\pm R_{L_X}^X(\tau)\in\Irr(X)\). By Clifford induction, we obtain \(\operatorname{Ind}_{L_X}^{N_X(P_X)}(\tau)\). Both are bijective modulo conjugacy of \(x\).

Write \(q=r^f\) and \(F=\gamma\phi^f\), with diagram involution \(\gamma\) and pinned field map \(\phi\). Thus, \(\phi^f=\gamma\) on rational points. In Lemma~\ref{exc:diagram-field-levi} take \(f\) positions with the wrap by \(\gamma\). At a fixed position \(i\), the ordinary stabilizer acts by \(\tau\gamma^e\), with inner-diagonal \(\tau\) and \(e=0,1\). It fixes \(\mathbf L_X,\mathbf S,\theta_x\), and its action on \(Y(\mathbf S)\) is \(\mathbb Z[i]\)-linear for \(i\) acting by \(F/r^f\). The lattice \(Y(\mathbf S)\) is free of rank \(1\) over the PID \(\mathbb Z[i]\). Its \(\mathbb Z[i]\)-linear automorphisms are \(\{\pm1,\pm i\}\), acting by \(1,q,-1,-q\) on \(S_\pi\). Only \(1\) fixes \(\theta_x\), so the position stabilizer fixes \(Y(\mathbf S)\) pointwise. Choose \(u\in Y(\mathbf S)\) outside the complementary root hyperplanes \(H_\alpha\). Its parabolic \(\mathbf Q_u\) has Levi \(\mathbf L_X\) and is fixed by the \(i\)-stabilizer. By Lemma~\ref{exc:diagram-field-levi}, even at exponent \(f\bmod2f\), this gives the factor set \(\alpha\), central scalars and the functions \(\mu_a\). On \(N_X(P_X)\), Clifford induction gives \(\alpha,\mu_a\) and the same scalars. This defines \(f_X\) onto the characters of \(N_X(P_X)\) nontrivial on \(S_\pi\).
The condition \(x\ne1\) is invariant under the transports of \(x\). The condition \(\theta_x\ne1\) is also invariant on \(S_\pi\). Thus, \(F_X,f_X\) meet the hypotheses of Lemma~\ref{red:prescribed-pairs} for \(X,N_X(P_X)\) with the marked automorphisms of \(X\). This compares the complements, including \(|P_X|=5\). The mixed stabilizer of \(\chi\) is common even at \(F_X(\chi)\in\operatorname{im}(f_X)\) for \(x=1\).

Tensor with the identity on \(A_1\) and descend through \(Z_c\) with common central scalars. Next, in \(K=\mathbf K^F\), we let \(H\) be the image of \(X\times\mathrm{SL}_2(q)\) and \(Z_0=\Z(\mathbf K)^{\circ F}\). Then, \(K/HZ_0\) is a \(2\)-group because the covering kernel \(Z_c\) is a \(2\)-group. In particular, \(P=(P\cap H)(Z_0)_\ell\). In the corrected transport group \(A\) of the source Levi, \(C_A(H)\) centralizes \(P\cap H\) and normalizes \((Z_0)_\ell\), so \(C_A(H)\le N_A(P)\). By Sylow conjugacy in \(H\), \(A=HN_A(P)\). Next, we restrict \(F_X\) to the induced action on \(X\). Both overgroups have one image in \(\operatorname{Aut}(X)\), as in \citeby[Theorem~2.9]{NSV}. Apply Lemma~\ref{red:triples-above-normal} to \(K,N_K(P)\) with the common quotient of \(K,N_K(P)\).

Next, before the twist impose scalar \(1\) on \((Z_0)_\pi\). In \(\mathbf D^F\) and \(\mathbf D^{*F}\), the odd parts decompose by the \(2\)-isogenies from \(\Z^\circ\) times the derived group. Thus, scalar \(1\) on \((Z_0)_\pi\) and the complement comparison select \(x=1\) globally and weight \(1\) on \(\mathbf D_\pi^F\) locally. Restore \(\kappa_y\) by Lemma~\ref{exc:central-section-twist}. Its inertia in \(M/L\) is the relative stabilizer of \(y\) by finite-torus duality, of order \(4\) by Proposition~\ref{exc:e7-quartic-geometry}, with rational representatives in \(N_K(P)\) from the negative \(2\)-cycle of \(X\). Given \(C_{\mathbf G^*}(s_\pi)\), Corollary~\ref{exc:canonical-field-inertia} gives return to \(\mathbf L\) under ordinary and mixed transports of \(s\). Clifford induction to \(M\) and signed induction to \(G\) give the comparison above \(y\). With Proposition~\ref{exc:e7-quartic-geometry} for regular \(y\), this covers \(y\ne1\).
\end{proof}

\begin{lemma}[Two genuine centralizers on a single moving leg]
\label{exc:e7-quartic-one-genuine}
Suppose \(y=1\) and exactly one \(u_i\) satisfies \(u_i^2\ne1\). In the natural \(D_6\)-space, take sign multiplicities \(1,5\), or a sign of multiplicity \(4\) and the pair \(i,-i\) of multiplicity \(2\). Then, \(C_{\mathbf G^*}(s)\) is a rational Levi \(\mathbf C^*\) of type \(D_5\) or \(D_4A_1\), respectively. If \(d=4\), \(\mathcal E(G,s)\cap\Irr_{\ell'}(G)\) has the central mixed comparison on \(N_G(P)\).
\end{lemma}
\begin{proof}
By Proposition~\ref{exc:e7-quartic-geometry}, \(C_{\mathbf G^*}(s)\le\mathbf K^*\), the Levi perpendicular to \(\alpha\), the moving root. In the \(E_8\)-model take \(E_7\) perpendicular to \(e_7+e_8\), and moving root \(e_7-e_8\). The projection of \(Q(E_7)\) onto the first six coordinates contains \(Q(D_6)\). Its other projected roots are \(\tfrac12(\pm e_1\pm\cdots\pm e_6)\) with odd minus parity, all in \(\omega_{\rm spin}+Q(D_6)\). Hence, \(\operatorname{Spin}_{12}\to\mathbf K^*_{\rm der}\) has kernel of order \(2\), with generator mapping to \(-I\) on the natural space since \(e_1\) does not descend.

Lift \(s\) over \(\overline{\mathbb F}_q\) to \(\Z(\mathbf K^*)^\circ\times\operatorname{Spin}_{12}\). A commutator in \(Z_c=\ker(\Z(\mathbf K^*)^\circ\times\operatorname{Spin}_{12}\to\mathbf K^*)\) has first coordinate \(1\). A nontrivial commutator gives \(t_s\mapsto-t_s\), impossible by the unequal multiplicities of \(+1,-1\). Thus, \(C_{\mathbf K^*}(s)\) is the image of \(C(\widetilde s)^\circ\) by Steinberg, where \(\widetilde s\) is the chosen lift. In row \((1,5)\), the neutral roots are \(D_5\) on the complement of \(\mathbb Q e_j\) for the singleton coordinate \(j\). In the quartic row orient coordinates \(5,6\) to have value \(i\). The neutral roots are \(D_4\) on the first four coordinates and \(\pm(e_5-e_6)\), precisely the roots perpendicular to \(e_5+e_6\) in \(D_6\). A lattice multiple of \(e_j\) or \(e_5+e_6\) gives a Levi in \(\mathbf K^*\) and so of \(\mathbf G^*\). It is rational since it is \(\mathbf C^*=C_{\mathbf G^*}(s)\).

Let \(\mathbf C\) be the dual Levi containing \(\mathbf D\), and put \(\mathbf L_0=\mathbf C\cap\mathbf L\), \(J_0=N_C(\mathbf D)\). Both negative \(2\)-cycles remain: in row \((1,5)\), the singleton coordinate is \(5\) or \(6\). Thus, \(\mathbf D\) carries \(P\in\Syl_\ell(C)\) and \(J_0=N_C(P)\). Apply \citeby[Theorem~D and its proof in \S8]{RSST} to the \(D_5\) or \(D_4\) unipotent series. On the additional factor \(A_1(q)\), the comparison is the identity since \(\ell\nmid|A_1(q)|\). Central isotypy gives irreducible pullbacks on \(C,\mathbf L_0^F\) of the adjoint characters \(\chi_{\rm ad},\tau_{\rm ad}\). It gives the same absolute \(W_{\rm rel}\) and its \(F\)-action. As \(C_{\mathbf C}(\mathbf D)\) is connected, \citeby[Proposition~23.2]{MalleTesterman} gives lifts of \(W_{\rm rel}^F\). Thus, the inertia quotients agree on \(W_{\rm rel}^F\), with the same Clifford labels \(\eta\). Restrict the comparison on \(H_{\rm ad}\) to the induced automorphisms.

Twist by \(\kappa_s\) on \(C\) dual to the central \(s\), via Lemma~\ref{exc:central-section-twist}. Signed induction from \(C\) to \(G\) and from \(\mathbf L_0^F\) to \(L\) gives irreducibles since \(C_{\mathbf L^*}(s)=\mathbf C^*\cap\mathbf L^*\) is the marked torus centralizer in \(\mathbf C^*\). The \(L\)-series stabilizer in \(M/L\) is the image of \(J_0/\mathbf L_0^F\). In fact a returning Weyl element \(w\) lifts into \(\mathbf C^*\) after rational \(\mathbf L^*\)-conjugacy so it fixes \(s\). Conversely, \(s\) is central in \(\mathbf C^*\). The stabilizers for each \(\chi\) coincide by injectivity of \(R_{\mathbf L_0}^{\mathbf L}\). At a fixed position \(i\), the inner-diagonal corrector has representative \(g_i\in\mathbf C^*\). Hence, it fixes \(Y(\Z(\mathbf C^*)^\circ)\) pointwise. A generic cocharacter \(u\) there gives parabolics for the Levis \(\mathbf C,\mathbf L_0\). Transport the chamber of \(u\) around the positions \(0,\ldots,f-1\). For \(a\) in the mixed stabilizer, the Galois power of \(s\) generates \(\langle s\rangle\), so fixes the Levi \(\mathbf C^*\). Apply Lemma~\ref{exc:e7-radical} for \(R_C^G,R_{\mathbf L_0^F}^L\). Clifford induction from the inertia in \(M\) gives the comparison of Proposition~\ref{exc:e7-quartic-geometry} above \(s\).
\end{proof}

\begin{lemma}[Rational sign spaces on the two negative two-cycles]
\label{exc:e7-quartic-six-sign-spaces}
Next, for \(I(2,4), I(3,3), Q(2,2)\) after {\rm Lemma~\ref{exc:e7-quartic-one-genuine}}, the factors of \(C_{\mathbf G^*}(s)^\circ\) are as follows. In \(n^\pm\), the sign gives the quadratic type.
\begin{center}
\begin{tabular}{c|c|l}
row & \(F(t)/t\) & rational sign spaces\\ \hline
\(I(2,4)\) & \(+I\) & \(4^+,8^+\ \text{or}\ 4^-,8^-\)\\
\(I(3,3)\) & \(+I\) & \(6^+,6^+\ \text{or}\ 6^-,6^-\)\\
\(I(3,3)\) & \(-I\) & \(6^+\ \text{over }\mathbb F_{q^2}\)\\
\(Q(2,2)\) & \(+I\) & \(4^-,4^-\)\\
\(Q(2,2)\) & \(-I\) & \(4^+\ \text{over }\mathbb F_{q^2}\)
\end{tabular}
\end{center}
\(t\) is the natural lift of \(s\), with \(F(t)=ct\), \(c=\pm1\). In \(Q(2,2)\) there is an additional factor \(\operatorname{GL}_2(q)\) if \(q\equiv c\bmod4\), and \(\operatorname{GU}_2(q)\) otherwise.
\end{lemma}
\begin{proof}
The mark on \(D_6\) has two negative \(2\)-cycles and a residual space \(4^+\) because the ambient \(12\)-space is split. At \(c=1\), each cycle has constant sign in \(t\). In \(I(2,4)\), the smaller space is either residual \(4^+\) or a negative cycle \(4^-\). The product of types is \(+\), so \(8\) has the same sign as \(4\). In \(I(3,3)\), each space is \(4^-\perp V_i\) for a residual plane \(V_i\). The planes \(V_1,V_2\) have equal type. In \(Q(2,2)\), the \(i,-i\) coordinates are residual, and \(V_\pm\) both have type \(4^-\) from one negative cycle.

If \(c=-1\), \(F\) exchanges \(V_+,V_-\) of equal dimension. On \(V_+\), \(F^2\) acts by two negative singletons from \(c_1,c_2\). In \(I(3,3)\), the residual positive \(2\)-cycle on \(4^+\) gives one positive singleton. Thus, \(F^2\) has sign \(+1\), giving split type over \(\mathbb F_{q^2}\). On the natural eigenspaces \(F\) takes the \(i\)-space to the \(ci^q\)-space. This gives the type-\(A\) factor, of \(\ell'\)-order by \(\operatorname{ord}_\ell(q)=4\).

Given \(I(2,4)\), the test in Lemma~\ref{exc:e7-quartic-one-genuine} gives connected \(C_{\mathbf G^*}(s)\) since the multiplicities \(2,4\) differ. Its neutral \(D_2D_4\) spans \(D_6\), so its cocharacter annihilator is \(0\).
\end{proof}

\begin{proposition}[The component on the balanced rows]
\label{exc:e7-quartic-balanced-component}
Take the single-leg Levi \(\mathbf K^*\) of
{\rm Lemma~\ref{exc:e7-quartic-six-sign-spaces}}, and put
\(\mathbf C^*=C_{\mathbf G^*}(s)\).
At \(I(3,3),Q(2,2)\), the component group
\(\mathbf C^*/(\mathbf C^*)^\circ\) has order \(2\), and its
nonidentity component contains a rational representative exchanging
\(V_+,V_-\). At \(Q(2,2)\), it also exchanges the natural
\(i,-i\)-spaces and inverts their central torus. It fixes the
central moving line of \(\mathbf K^*\) pointwise.
\end{proposition}
\begin{proof}
Let \(R_j\) act by \((x,y)\mapsto(-y,x)\) on the active plane
\(V_j\), for \(j=1,2\), and write the six torus entries as
\(i^{n_j}\). In the lattice of
Lemma~\ref{exc:e7-quartic-one-genuine}, the natural lift \(t\)
corresponds to \(n/4\) modulo
\(Q^\vee(D_6)=\{a\in\mathbb Z^6:\sum_j a_j\in2\mathbb Z\}\).
The derived dual kernel is generated by
\(v=(1/2,\ldots,1/2)\). Every \(w\in W(D_6)\) fixes the
central cocharacter, and it fixes \(s\) exactly when
\(w(n/4)-n/4\) is \(0\) or \(v\) modulo \(Q^\vee(D_6)\).
For \(wn\equiv n+2b\mathbf1\bmod4\), with \(b=0,1\), this is
\(\sum_{j:\epsilon_j=-1}n_j\equiv2b\bmod4\), where
\(w(e_j)=\epsilon_j e_{\pi(j)}\).
The case \(b=0\) is the connected centralizer in the spin cover,
by Steinberg's theorem. The case \(b=1\) exchanges the sign spaces.
Since \(\mathbf C^*\le\mathbf K^*\), there are no further components.

Write \(F(t)=ct\). At \(c=1\), orient the active exponents as
\((0,0,2,2)\), and let \(j\) exchange \(V_1,V_2\) without rotation.
For \(I(3,3)\), combine \(j\) with
\(e_5\mapsto-e_6,\ e_6\mapsto-e_5\).
For \(Q(2,2)\), combine \(j\) with \(-I_2\) on the residual axes,
and include \(R_1R_2\) if \(n_5+n_6\equiv0\bmod4\).
These representatives pass the test with \(b=1\) and commute
with the Frobenius mark \(w_F\).

At \(c=-1\), orient the active exponents as \((0,2,0,2)\),
conjugating \(w_F\) by the same signed permutation.
For \(I(3,3)\), use \(R_1R_2\) together with
\(e_5\mapsto-e_6,\ e_6\mapsto-e_5\).
For \(Q(2,2)\), put \(e=0\) if \(n_5=n_6\bmod4\), and \(e=1\)
otherwise, and use \(h=(R_1^{1+2e}R_2,-I_2)\).
Again the exponent test has \(b=1\), and the representatives
commute with \(w_F\). Lang's theorem in the connected centralizer
therefore gives rational representatives.
On the quartic pair the residual operation is \(-I_2\), so it
exchanges the \(i,-i\)-spaces and inverts their central torus.
All these operations lie in \(W(D_6)\), which fixes the moving line.
\end{proof}

\begin{proposition}[The orthogonal series on one moving leg]
\label{exc:e7-quartic-unequal-mixed}
\label{exc:e7-balanced-involution-complete}
Let \(q\) be odd and \(\operatorname{ord}_\ell(q)=4\).
For the single moving leg \(u_3^2\ne1\), the unions of types
\(I(2,4),I(3,3),Q(2,2)\) in
{\rm Lemma~\ref{exc:e7-quartic-six-sign-spaces}}, including all
central lifts and rational forms, have comparison \(\succeq_c\)
on \(K,N_K(P)\). Signed induction and Clifford induction give
\(\succeq_c\) on the corresponding unions for \(G,N_G(P)\).
\end{proposition}
\begin{proof}
Put \(\mathbf X=[\mathbf K,\mathbf K]\),
\(X=\mathbf X^F=\operatorname{Spin}_{12}^+(q)\),
\(Z_0=\Z(\mathbf K)^{\circ F}\), \(L_0=C_K(\mathbf D)\),
\(L_X=L_0\cap X\), \(N=N_K(P)\) and \(N_X=N\cap X\).
The mark on \(D_6\) has two negative two-cycles and a split
four-dimensional residue. Its relative Weyl group has
\(\ell'\)-order, so \(P\) is its toral base and
\(N_X=N_X(\mathbf D)\), by the normalizer description in
Section~\ref{spind:exchanged-symbols}.
The quotient \(\mathbf K/\mathbf X\) is a one-dimensional
torus. Lang's theorem for \(\mathbf X\) and
\(C_{\mathbf X}(\mathbf D)\) gives
\(K=XL_0=XN\) and \(K/X\cong L_0/L_X\cong N/N_X\).
This quotient is cyclic of order \(q-1\) or \(q+1\), hence
has \(\ell'\)-order.

First compare the projected series on \(X,N_X\).
Write \(\bar s\) for the rational adjoint label and \(t\) for
its natural lift, with \(F(t)=ct\), \(c=\pm1\).
The central scalar at \(z_0\) is \(c\) by
Lemma~\ref{spind:faithful-sign}.
For \(c=1\), the involution cases \(I(2,4),I(3,3)\) are
Theorem~\ref{spind:separated-all}; the quartic case \(Q(2,2)\)
is Corollary~\ref{spind:unequal-all-packets} on the degree domain
of Proposition~\ref{spind:unequal-cut}.
For \(c=-1\), apply Proposition~\ref{spind:exchanged-multiplicity}
with \(j=1\), using Proposition~\ref{spind:exchanged-inverse}
for the eligible labels and their inverse.
These results cover every \(f\), both field parities and all
individual constituents. They compare the full semilinear
stabilizers, including common factors, coefficient functions
and centralizer scalars.
For \(c=1\), the inverse on the full wreath parents in
Proposition~\ref{spind:natural-fourth-parent} recovers the
projective tag \(\bar s\) from the local \(L_X\)-orbit.
For \(c=-1\), Proposition~\ref{spind:exchanged-inverse} recovers
that tag, its rational form and the constituent labels.
Thus, the target consists of all characters over the local
\(L_X\)-orbits belonging to the chosen projected series.

The central isogeny \(\mathbf X\times\Z(\mathbf K)^\circ
\to\mathbf K\) has kernel of order \(2\), by the lattice
calculation in Lemma~\ref{exc:e7-quartic-one-genuine}.
Hence, \([K:XZ_0]\le2\).
Put \(\Gamma=\operatorname{Aut}(G)_{\mathbf K}\),
\(D=K\rtimes\Gamma\) and \(C=N_D(P)\).
The three projected types and their rational forms constitute
a \(C\times\mathcal H_\ell\)-stable union.
Pull their comparisons back by \citeby[Theorem~2.9]{NSV}
and apply Lemma~\ref{exc:central-torus-lift}.
It pairs the \(\ell'\)-characters of \(K,N\) above these
projected series with the same character \(\nu\) on \(Z_0\).
Their common Clifford multiplicity model also preserves
all twists by \(\Irr(K/X)\).

It remains to identify these fibres with the required series.
Let \(\pi:\mathbf K^*\to\mathbf X^*\) be dual to
\(\mathbf X\hookrightarrow\mathbf K\), and let
\(\kappa:\mathbf K^*\to(\Z(\mathbf K)^\circ)^*\) be dual
to the central inclusion. The kernel of \(\pi\) is a connected
torus, so rational conjugators in \(X^*\) lift to \(K^*\)
by Lang's theorem.
The moving coroot \(\alpha_3^\vee\) is primitive and generates
\(Y(\Z(\mathbf K)^\circ)\). Hence, torus duality identifies
\(\nu\) with \(\kappa(s)=\alpha_3(s)=u_3\).
On the dual central line, \(\kappa\) is the square map:
\(\alpha_3(\alpha_3^\vee(z))=z^2\).
The lattice calculation in Lemma~\ref{exc:e7-quartic-one-genuine}
therefore gives
\(\ker(\pi,\kappa)=\langle\alpha_3^\vee(-1)\rangle\).
Thus, after a rational conjugation, two labels with the same
\(\bar s\) and \(\nu\) differ only by this central element.
It fixes \(a,u_1,u_2,u_3\), so both labels belong to the stated
union of central lifts.

Restriction of rational series along \(\mathbf X\hookrightarrow
\mathbf K\) gives the label \(\pi(s)\), and restriction to
\(Z_0\) gives \(\kappa(s)\), by
\citeby[Propositions~11.3.10 and~11.4.8]{ExcDM} and
\citeby[Proposition~2.2.20]{GeckMalle}.
Conversely, these two restrictions put every character above
the projected series and \(\nu\) in one of the central lifts
just described. The same argument applies to \(L_X\le L_0\),
using their common central torus and \(L_0/L_X\cong K/X\).
Clifford induction from \(L_0\) then gives precisely the local
series union in \(N\). Therefore, the lifted comparison has
the required domain and target, including all returning
central lifts. Its common multiplicity model retains the
full mixed functions before any induction to \(G\).

Finally, \(u_3^2\ne1\) places the full dual centralizer in
\(\mathbf K^*\) by Proposition~\ref{exc:e7-quartic-geometry}.
For \(I(2,4),I(3,3)\), the neutral roots have rank six, so
\(\Z(C_{\mathbf G^*}(s))^\circ\) is the central moving line.
For \(Q(2,2)\), the neutral roots have rank five.
The nonidentity component in
Proposition~\ref{exc:e7-quartic-balanced-component} exchanges
the \(i,-i\)-spaces and inverts the additional quartic central
torus. It fixes the moving line, so
\(\Z(C_{\mathbf G^*}(s))^\circ\) is again that line.
Thus, a transporter between these series also transports
\(\mathbf K^*\). At a fixed moving position, the ordinary
transporter cannot invert \(u_3\).
Apply the signed and Clifford inductions of
Proposition~\ref{exc:e7-quartic-geometry} to these complete
central fibres; Proposition~\ref{exc:split-field-levi} and
Lemma~\ref{exc:e7-radical} retain the mixed action. Their common sections carry
the same factors and coefficient functions; the centralizer
scalars agree by the lifted comparison.
The resulting correspondence on \(G,N_G(P)\) consequently
satisfies \(\succeq_c\) on every mixed stabilizer.
\end{proof}

\begin{proposition}[The remaining series at order four]
\label{exc:e7-quartic-ratios}
\leavevmode\hypertarget{work-E7T207}{}
Let \(d=4\), \(y=1\), and take the primitive sign \(a\), leg
coordinates \(t_i\) and projective ratios \(u_i\) of
{\rm Proposition~\ref{exc:e7-quartic-geometry}}. Other series give \(\succeq_c\) on \(\N_G(P)\). Each union includes rational classes of \(s\) and local series before induction.
\end{proposition}
\begin{proof}

Orient \(u_1=u_2=u\) with \(u^2\ne1\).
If \([u_3]\ne[u]\), the added glues oppose legs \(1,2\). The cocharacter centralizer has type \(D_5\) if \(u_3\) moves, otherwise \(D_5A_1\). By triality, natural coordinate \(5\) is \(t_1/t_2=\pm1\). The first four come from \(a\), either \((+,+,+,+)\) or \((+,+,-,-)\) up to permutation. Each nonzero \(a\) bisects the \(8\) minuscule weights. Modulo negation, \(s\) is central or has row \(I(1,4),I(2,3)\).
Involution tags give primitive pairs
\((\text{quadratic},\text{quadratic})\) and
\((\text{quadratic},1)\), respectively. Next, at central \(s\), apply \citeby[Theorem~D]{RSST}. For either rational \(D_5\), let \(X\) denote its spin cover and apply Theorem~\ref{spind:separated-all} to the involution series, with \(n=5\).
Here the two negative two-cycles have toral Weyl quotient \(C_4\wr\mathfrak S_2\) of order \(32\).
Since \(\ell\ge5\), the Sylow subgroup equals its toral base \(P=Q\), so the target is \(N_X(P)\). Next, on the remaining \(A_1\), take the identity. Row \(Q(2,1)\) is absent.

By Sylow conjugacy in \(D_5\) align the row. With fixed scalar \(\kappa_s\), the discrepancy is central in derived \(D_5\). The remaining root span opposes \(t_1,t_2\), giving \((b,b^{-1},1)\). Coordinate \(5\) gives the central sign \(b^2\), so \(b^4=1\).
The centre of the remaining \(A_1\) fixes its projective ratio.
Thus, \(u_1,u_2\) change by a common sign, with
\(u_3\) and the \(D_4\)-root values of \(a\) fixed.
The \(\pi\)-part returns. The union returns when \(u_3^2=1\) or \([u_3]\notin\{[u],[-u]\}\).

At \([u_3]=[-u]\ne[u]\), we put
\(\mathbf H^*=(\operatorname{SL}_2)^3/\operatorname{diag}\mu_2\)
and \(B=\mathbf D^*\cap\mathbf H^*=
\mu_2^3/\operatorname{diag}\mu_2\). The mark \(J\)
is inner on \(D_4\) and fixes the axes, so fixes \(B\)
pointwise. Since \(((q^2+1)^2)_2=4\), the image of
\(\mathbf D^{*F}\) in \((\mathbf D^*/B)^F\) has odd order.
In \((\mathbf D^*\times\mathbf H^*)/B\), the class in
\(H^1(F,B)\) records the primitive class \(c\). Up to convention, \(c^{-1}\) records projective determinants in \(B\). Equal nonquadratic ratios are conjugate in \(\operatorname{PGL}_2(q)\), with torus centralizers. Determinants agree in \(B\). The primitive lift gives \(a=1\).
If \(a\ne1\), the union includes the sign-linked \(([u_1],[u_2],[u_3])\). The condition \([u_1]=[u_2]=[u_3]\) would give \(a=1\). At each excluded position \(i\), transport Borels equivariantly along loops \(u_i\) and exchanges with inversion. Induce to \(L\) with sign, then by Clifford to \(M\) by Proposition~\ref{exc:e7-quartic-geometry}.

At \(a=1\) with equal ratios \([u]\), centralize the oriented line \(u_1=u_2=u_3\). At the strict boundary \([u],[-u]\), we consider \(s^2\), with equal squared classes \([u^2]\). These are non-self-inverse since \(u^2=-1\) gives \([u]=[-u]\). Consistent orientation gives type \(E_6\) from \(D_4\) and opposite-leg glues. Since \(|Z(E_{6,\mathrm{sc}})|=3\), it misses the kernel of size \(2\). Thus, the derived \(E_6\) is simply connected. By Steinberg, \(C(s)\) is connected in \(E_6\). Neutral roots are \(D_4\) and opposite-leg glues with \(t_i=t_j\). For each distinct value of \(t_i\), choose one coordinate of \(S\). Thus, \(C(S)\) gives the Levi. Twist by \(\kappa_s\). Transfer the local sources to obtain \(\succeq_c\) on the union.

\hypertarget{work-E7T208}{}
Suppose \(u_3\) alone moves. Its line centralizer is \(D_6\). The unoriented stabilizer is \(W(D_6)\) times its line reflection \(s_{\alpha_3}\), trivial perpendicularly. Thus, \(D_6\) splits. The natural orthogonal entries are
\((\epsilon_1,\epsilon_2,\epsilon_3,\epsilon_4,
                                   t_1t_2,t_2/t_1)\)
modulo Weyl action and negation. Signs \(\epsilon_i\) come from \(a\). If \(u_1=u_2\), the last entries lie in \(\{\pm1\}\). In the central row, let \(\mathbf L_\perp^*\) be the perpendicular Levi. Roots of \(\mathbf L_\perp^*\) lie in \(\Cen(s)\), and
\(\Cen(s)\leq\mathbf L_\perp^*\) by
Proposition~\ref{exc:e7-quartic-geometry}. Thus,
\(\Cen(s)=\mathbf L_\perp^*\). Twist by \(\kappa_s\) and transfer as in Lemma~\ref{exc:e7-quartic-one-genuine}. At
\(u_1=-u_2\) both are quartic. For \(a\ne1\), row \(Q(2,2)\) has equal sign spaces. If \(a=1\), its quartic pair and \(I(1,5)\) apply Lemma~\ref{exc:e7-quartic-one-genuine}. For \(I(2,4),I(3,3),Q(2,2)\), apply
Proposition~\ref{exc:e7-balanced-involution-complete} to the
complete central fibres. It includes both rational forms,
all field degrees and the full mixed stabilizers.
The first two blocks carry \(P\), while the residual rank-two
factor has \(\ell'\)-order.

The primitive \(\alpha_3\) generates the quotient character lattice. For \(\kappa_s\), the invariant is \(u_3=\alpha_3(s)\). Next, align the marked \(D_6\)-class over \(\F_q\). A central discrepancy lies on \(\alpha_3^\vee\), with \(\alpha_3\)-value \(1\). The sole nonidentity element \(\alpha_3^\vee(-1)\) fixes \(a,u_1,u_2,u_3\), so both lifts return. In \(K\cap L\), keep the first two \(A_1\)-factors. The complementary torus at \(u_3\) is nonquadratic. Position loops fix \(u_3\), and its Borels. Transfer from \(K\cap L\) by Lemma~\ref{exc:e7-radical}.

\hypertarget{work-E7T209}{}
If \(u_1=u_2=u_3\in\{1,-1\}\), \(s^2=1\) since central negation is trivial. At \(s=1\), we apply \citeby[Theorem~D]{RSST}. At \(|s|=2\), we apply Corollary~\ref{exc:e7-qiso-odd-series}. Otherwise, \(n=1,2\) counts negative ratios. Unlike legs give \(-1\), so majority glues alone survive. Its \(D_4\) module is vector by triality. Leg \(i\) contributes \(A_1\) when \(u_i=1\).
At \(a\ne1\), sign planes give \(D_2+D_2\), with four weights per sign. If \(n=2\), orient as \(i,i\). The glues with signs \(+,+\) and \(+,-\) have distinct planes, extending \(D_2\) to \(D_3\). The third leg gives \(A_1\). Thus, \(R_s=A_3^2A_1\) is isolated quartic. If \(n=1\), neutral glues have one plane. Its \(D_2\) and majority-leg roots extend to \(D_4\). The other \(D_2\) remains. The full centralizer \(C\) has image \(\{\pm1\}\) on the minority line. If \(a=(e_1+e_2)(-1)\), flip coordinates \(1,3\) for the vector central class. Exchanging \(\{1,2\}\) and \(\{3,4\}\) gives the spinor class. These generate \(\mathbf D^*\cap\mathbf H^*\). Next, on minority leg \(i\), combine negation and inversion of \(t_i\). This fixes \(s\) and inverts the line. Thus, \(R_s=D_4A_1^2\) is quasi-isolated. At central scalar \(1\), Proposition~\ref{exc:e7-four-centre-compare} compares all \(38\) eligible labels. For central scalar \(-1\), Proposition~\ref{exc:e7-four-faithful-compare} takes the primitive quadratic weight \(\theta\) and both rotation stabilizers. At \(A_3^2A_1\), Proposition~\ref{exc:e7-four-linear-compare} treats both diagonal inertias.

At \(a=1,n=1\) with unequal majority coordinates, \(R_s=D_4A_1^2\) has no glues. Exchange majority legs \(1,2\) by triality and invert leg \(3\), fixing \(s\) modulo simultaneous negation. Next, apply \(D_4A_1^2\)-comparison. Equal signs give \(\alpha^\vee(\pm i)\) on the minority root, perpendicular to \(D_6\). Inversion exchanges \(i,-i\). The centralizer is the \(D_6\)-Levi. At \(a=1,n=2\), orient as \((i,i,b)\), \(b=\pm1\). Opposite glues extend \(D_4\) to \(D_5\), with third leg \(A_1\). This Levi centralizes the majority diagonal \(t_1=t_2\). Each component representative fixes sign leg \(3\) and fixes \(b\). Thus, it fixes the lifted triple \((i,i,b)\) in the simply connected cover, where \(C(s)\) is connected. The same test takes \((b,b,i)\) for \(D_6\).
Put \(C=C_{\mathbf G^*}(s)\). For the quasi-isolated rank-six cases
\(R_s=E_6,D_4A_1^2\) identified above
\citebyparen[Table~III]{BonnafeQuasi}, take
\(0\ne\lambda\in Y(\mathbf T^*)\cap R_s^\perp\).
If \(C\) fixed \(\lambda\), it would lie in the proper Levi
\(C_{\mathbf G^*}(\lambda)\), contradicting quasi-isolation.
Thus, \(C\) inverts this line.
For \(D_5A_1,D_6\), the lifting argument above gives connected \(C\),
which fixes the perpendicular line pointwise.
Corollary~\ref{exc:e7-qiso-odd-series} separates rational forms. On \(D_5A_1,D_6\), twist centrally on \(K\cap L\). Next, keep two \(A_1\)-factors for \(D_6\), one for \(D_5A_1\). Keep only nonquadratic ratios. Lifts fix \(i\) at ordinary position loops. Both \(i\)-legs keep oriented Borels. Next, on \(K\cap L\), apply Lemma~\ref{exc:e7-radical}. The full centralizer in \(K\cap L\) gives signed irreducible induction on \(L\). Then Clifford-induce to \(M\).
\end{proof}

\begin{corollary}[The groups of type \(E_7\)]\label{exc:e7-assemble}
\leavevmode\hypertarget{work-E7T210}{}
Let \(S=E_7(q)\) be simple. Its universal cover satisfies \(\imn(S,\ell)\) for every prime
\(\ell\mid |S|\).
\end{corollary}
\begin{proof}
At \(\ell=r\), apply \citeby[Theorem~1.3]{RuDef}.
If \(\ell=2\) and \(q\) is odd, apply \citeby[Theorem~A]{RSFlieTwo}. Otherwise, we put \(d=\operatorname{ord}_\ell(q)\). Fundamental degrees \(2,6,8,10,12,14,18\) give
\(1,2,3,4,5,6,7,8,9,10,12,14,18\). Corollary~\ref{exc:e7-cyclic-orders} gives the full comparison on \(\N_G(P)\) at \(d=5,7,8,9,10,12,14,18\).
At \(d=4\), we fix the \(\pi\)-part \(y\). If \(y\ne1\), the regular and singular cases give \(\succeq_c\) by Propositions~\ref{exc:e7-quartic-geometry} and~\ref{exc:e7-quartic-subtract}, respectively. At \(y=1\), fusion acts on \(([u_1],[u_2],[u_3])\) by signed permutations. Correct within \(C_{\mathbf G^*}(s)\) at \(P\). Distinct moving classes give \(\succeq_c\) by Proposition~\ref{exc:e7-quartic-geometry}. Other \(([u_1],[u_2],[u_3])\) apply Proposition~\ref{exc:e7-quartic-ratios}. If \(a=1\), combine equal and strictly sign-linked \(([u_1],[u_2],[u_3])\). Boundary tests give invariance. When \(L^*=C_{\mathbf G^*}(s)\), we choose \(\mathcal E(L,s)\). Otherwise, take its \(Z(L^*)\)-translates. Coprime powers give the same \(C_{\mathbf G^*}(s)\) and the marked spans up to \(M\)-conjugacy. On \(M\), the Clifford source determines the \(L\)-series. This exhausts the labels of \(\N_G(P)\). At the remaining nonscalar order \(d=4\), Proposition~\ref{exc:e7-connected-four-eight} gives \(\succeq_c\) for the \(D_6A_1\)-involutions. In type \(E_6T_1\), Proposition~\ref{exc:e7-line-all-forms} includes field extensions of the \({}^2E_6\) cubic labels. Corollary~\ref{exc:e7-all-involution-series} covers all \(|s|=2\). For cubic \(A_5A_2\) at \(r\ge5\), we apply Proposition~\ref{exc:e7-cubic-connected-all} at the signed \(d\). At \(|s|=6\) and \(R_s=A_2^3\), Proposition~\ref{exc:e7-six-complete} holds for each factor. If \(2\mid f\), include projective factors on diagonal-fixed \(\chi\). At odd \(q\), nonidentity quasi-isolated series give \(\succeq_c\) by Corollary~\ref{exc:e7-qiso-odd-series}. 
If \(2\mid q\), apply Corollary~\ref{exc:e7-even-assembly}.
At odd \(q\), Theorem~\ref{exc:e7-third-sixth} covers \(d=3,6\).
If \(2\nmid q\), Proposition~\ref{exc:e7-split} covers \(d=1\).
If \(d=2\), we apply Corollary~\ref{exc:e7-negative-small} for \(\ell=3,5,7\). Otherwise, Theorem~\ref{exc:e7-large-negative} is on \(\N_G(T)\). If \(d=4\), Corollary~\ref{exc:e7-balanced-involution-complete} treats balanced involutions at every \(f\).\qedhere
\end{proof}

\subsection{Series in \texorpdfstring{\(E_8\)}{E8}}\label{exc:e8-nonscalar}
Let \(G=E_8(q)\) with \(q=r^f\) and \(\ell\ne r\) odd. Next, we put \(d=\operatorname{ord}_\ell(q)\). \(\Z(G)=1\) and \(\Out(G)=\langle F_r\rangle\).
On \(\mathbf G^{F'}\), where \(F'=\operatorname{Int}(n)F_q\) and \(F_r(n)=n\), write \(\Phi=F_r|_{\mathbf G^{F'}}\). Then \(\Phi^f=\operatorname{Int}(n^{-1})\). Given an integer \(m\), we write \(m_b\) for its \(b\)-part.
Next, for genuine extensions choose \(\mu_h\) of Corollary~\ref{exc:projective}. Both multiplication maps take \((u,\operatorname{Int}(u^{-1}))\) to \(1\) in the common conjugation kernel.

\hypertarget{work-E8T5}{}
\begin{proposition}\label{exc:e8-fivepair}
Let
\((d,\delta)=(5,1),(10,-1).\)
On \(\mathbf T\) of {\rm Section~\ref{exc:e8-double}}, isolated \(s\) exists exactly when
\(\delta q\equiv1\bmod5.\)
Its connected roots are \(A_4^2\), with \(25\) eligible hook pairs. Specifically, they give \(\succeq_c\) at \(\N_G(P)\), with simultaneous field swaps.
\end{proposition}
\begin{proof}
\(\exp(T)\mid\Phi_5(\delta q)\), coprime to \(6\). By \citeby[Table~12.2]{FeitMS}, the isolated order is \(|s|=5\), with roots \(A_4^2\). This order occurs when \(\delta q\equiv1\bmod5\). \(\Phi_5(\delta q)_5=5\), with \(25\) points of order dividing \(5\).
Next, we write \(a=(c,c)\), with \(c\in W(A_4)\) a \(5\)-cycle. A common central generator \(s\) is rational. Connectedness gives stabilizer \(\Cen_{W(A_4)^2}(a)=C_5^2\). The relative group has order \(600\), so the orbit has size \(24\) and exhausts the nonidentity \(5\)-torsion.

Both rational factors have sign \(\delta\). By \citeby[Proposition~13.20]{DigneMichel1991}, the two \(A_4\) factors give the unipotent degrees. Since \(\operatorname{ord}_\ell(\delta q)=5\), Lemma~\ref{lem:signed-hook} gives one \(5\)-hook in each partition of \(5\). Hence, there are \(25\) ordered pairs.
By \citeby[Lemma~12.7]{FeitMS}, \(b(x,y)=(y,-x)\) is a Weyl element with \(b^2=-1\), acting faithfully on \(\langle s\rangle\).
\(ba=ab\).
A field return represented by \(b^k\) exchanges the hooks exactly when \(k\) is odd.
Thus, \(\chi\) is real and \(\Q(\chi)\subseteq\Q(\zeta_5)\) by \citeby[proof of Proposition~12.8, Steps~2--3]{FeitMS}.
Given a hook pair, put \(E_\chi=\operatorname{Stab}_E(\chi)\)
with \(E=\langle F_r\rangle\) of order \(f\).
Write \(n=|E_\chi|_2\). If \(n>1\), put \(q_0=r^{f/n}\).
On the dual lattice choose \(j,k\) with \(jn\equiv1\bmod5\) and \(b^k(s^{q_0})=s\), since \(\langle b\rangle|_{\langle s\rangle}=\Aut(\langle s\rangle)\). If \(x=a^jb^k\), the power \(b^{kn}\) acts on \(\langle s\rangle\) by \(q^{-1}\equiv\delta\bmod5\). Hence, \(b^{kn}=\delta\) and \(x^n=\delta a\).

On primal cocharacters take \(x^{-1}\). Its Tits lift \(\dot x\) satisfies \(F_r(\dot x)=\dot x\). Next, put
\(F_0=\operatorname{Int}(\dot x)F_{q_0},\qquad F'=F_0^n.\)
Thus, \(F'=\operatorname{Int}(\dot x^{\,n})F_q\), with primal mark \((\delta a)^{-1}\). Two lifts differ by \(t\in\mathbf T\). By \citeby[corollary to Theorem~1]{LangFF}, choose \(z\in\mathbf T\) with \(t=z^{-1}F'(z)\). Conjugation by \(z\) fixes \(\mathbf T\) pointwise. Hence, we choose \(\mathbf G^{F'}\) for the marked pair. On \(\mathbf G^{F'}\) we have \(F_0^n=1\). Its split outer image is \(F_{q_0}\), of order \(n\). Thus, \(\langle G,F_0\rangle\) is the preimage of \(E_{\chi,2}\). Since \(x(s^{q_0})=s\), \(\theta_s^{F_0}=\theta_s\) and \(\chi^{F_0}=\chi\).

The Jordan torus formula expresses \(\langle R_{\mathbf T}^{\mathbf G}(\theta_s),\chi\rangle\) up to sign as \(u_1u_2\), where \(u_i\) is the unipotent coefficient for the \(i\)-th \(A_4\).
The split mark is \(c\). The unitary mark is \(-c\); opposition leaves the class \(c\in\mathfrak S_5\) up to sign. At leg \(j_0\), its trace at \(c\) is \((-1)^{j_0}\) by \citeby[Theorem~7.17.1 and Corollary~7.17.4]{StanleyEC2}. Hence, \(|u_i|=1\). Lemma~\ref{red:torus-field-extension} with \(F=F'\) and \(\gamma=A=1\) gives an extension with values in \(\Q(\zeta_5)\) on \(\langle G,F_0\rangle\). If \(n=1\), we choose \(\chi\) on \(G\).
On \(O=O_{2'}(E_\chi)\), \citeby[Proposition~12.8]{FeitMS} gives an extension \(\psi_{\mathrm{odd}}\) over \(\Q(\chi)\). Thus, \(\mathcal H_\ell\) fixes \(\psi_{\mathrm{odd}}\).
Since \(E_\chi\) is cyclic, \(\chi\) extends to \(G\rtimes E_\chi\)
by \citeby[Corollary~11.22]{IsaacsCT}.
By \citeby[Lemma~7.1]{RSST}, \(\Psi\) is the unique common extension across \(E_{\chi,2}\times O\).
Since \(5\mid\ell-1\), both restrictions are \(\mathcal H_\ell\)-fixed.
Thus, \(\Psi^\sigma=\Psi\) for \(\sigma\in\mathcal H_\ell\).

\hypertarget{work-E8T6}{}
In both factors take \(n_i\in\operatorname{SL}_5\), permutation matrices for \(c^{-1}\) on the respective factors of \(a\).
A prime-field lift \(h\) of \(b\) acts by \((g_1,g_2)\mapsto(g_2,g_1^{-\mathsf T})\).
Indeed, the Tits lift signs on \(Q(A_4^2)\) extend to \(X(\mathbf T)\), because \([X(\mathbf T):Q(A_4^2)]=5\). Thus, \(\mathbf T[2]\) gives the correction to \(h\). This action on \(\operatorname{SL}_5^2\) stabilizes the central gluing of \citeby[Lemma~12.7]{FeitMS}. Since \(h^4\) centralizes the subsystem, \(h^4\in C_5\), its centre. Since \(h\) acts faithfully on \(C_5\), \(hh^4=h^4h\) gives \(h^4=1\). Since \(n_i^{-\mathsf T}=n_i\), we have \(hn_1h^{-1}=n_2\) and \(hn_2h^{-1}=n_1\).

Write \(\delta=(-1)^t\) and \(\dot w=h^{2t}n_1n_2\). Then, \(n_1,n_2,h\) satisfy \(v\dot w=\dot wv\) for \(v\in\{n_1,n_2,h\}\) and are rational for \(\operatorname{Int}(\dot w)F_q\).
Set \(M=\N_G(\mathbf T)=\N_G(P)\). The inertia of \(\theta_s\) in \(M\) is \(I=T\rtimes\langle n_1,n_2\rangle\); these lifts give \(I/T=C_5^2\). If \(\lambda_i\in\mu_5\), write \(\tau_{\lambda_1,\lambda_2}\) for the linear extension with \(\tau_{\lambda_1,\lambda_2}(n_i)=\lambda_i\).
The characters \(\operatorname{Ind}_I^M\tau_{\lambda_1,\lambda_2}\) exhaust \(25\) labels over \(M\cdot\theta_s\).
\(\Phi^f=\operatorname{Int}(\dot w^{-1})\). Next, choose \(v=h^{k'}\Phi\) fixing \(\theta_s\). Its image generates the field quotient \(\langle F_r\rangle\) on weight inertia. It acts on \((\lambda_1,\lambda_2)\) by the swap to power \(k'\). Also, the dual correction \(b^{-k'}\) gives the same swap parity \(k'\bmod2\).
Since \(\Phi\) fixes \(h,n_1,n_2\),
\(v^f=h^{k'f-2t}(n_1n_2)^{-1}=(n_1n_2)^{-1}.\)
Indeed, \(v^f\) and \(n_1n_2\) fix \(\theta_s\), whereas \(h^j\) fixes \(s\) only for \(4\mid j\).

Write \(m\in\{1,2\}\) for the orbit length of \(\tau=\tau_{\lambda_1,\lambda_2}\). Its inertia over \(\theta_s\) is \(I\langle v^m\rangle\), with quotient of order \(f/m\). The extension scalar \(\alpha\) at \(v^m\) has the sole relation
\(\alpha^{f/m}=(\lambda_1\lambda_2)^{-1}.\)
The power \(f/m\) maps \(\mu_{5f_5}\) onto \(\mu_5\), since \(5\nmid m\). Put \(e_r=\operatorname{ord}_\ell(r)\). Then \(e_r/(e_r,f)=d\in\{5,10\}\) gives \(v_5(e_r)=v_5(f)+1\).
Thus, \(5f_5\mid\ell-1\) and \(\mathcal H_\ell\) fixes \(\theta_s,\lambda_1,\lambda_2,\alpha\).
Write \(\widehat\tau\) for this extension. Since \(M\langle v^m\rangle=M(I\langle v^m\rangle)\), the induced character restricts to \(\operatorname{Ind}_I^M\tau\) by \citeby[Problem~5.6]{IsaacsCT}. By Clifford theory, \(\xi=\operatorname{Ind}_I^M\tau\) is irreducible. Its stabilizer fixes \(M\cdot\theta_s\) setwise, so \(M\) corrects its action to fix \(\theta_s\). The corrected operation must fix \((\lambda_1,\lambda_2)\). Hence, it belongs to \(I\langle v^m\rangle\). Thus, its full inertia is \(M\langle v^m\rangle\).

Match hook leg \(j_0\) with \(\zeta_5^{j_0}\) with the same \(\zeta_5\) twice. Both base labels are \(\mathcal H_\ell\)-fixed. Their \(E\)-actions agree, so \((E\times\mathcal H_\ell)_\chi=(E\times\mathcal H_\ell)_\xi\). Both extensions are \(\mathcal H_\ell\)-fixed there. Next, at \(\chi^\gamma\), take the paired conjugates by \(\gamma\).
Compose both models with \((u,\alpha)\mapsto u\alpha\). On the common centralizer pair \((u,\operatorname{Int}(u^{-1}))\) with \(u\in M\), both maps give \(1\). Thus, the central scalars equal \(1\), as do factors \(c\) and twists \(\mu_h\). Section~\ref{exc:e8-double} and Corollary~\ref{exc:e8-toral-central-transfer} treat other \(s\).
\end{proof}

\hypertarget{work-E8T7}{}
\begin{proposition}[The order-eight packets]\label{exc:e8-eight}
Let \(G=E_8(q)\), let \(\operatorname{ord}_\ell(q)=8\), and choose
\(P\in\Syl_\ell(G)\). Put \(T=C_G(P)\) and
\(M=N_G(P)=N_G(\mathbf T)\) for the marked groups.
Then \(\imn(G,\ell)\) holds.
For each odd-order \(y\in T^*\), the \(\ell'\)-degree characters
in rational series whose parameters have odd part conjugate to \(y\),
taken together, admit the full inductive comparison with the
\(\ell'\)-degree characters of \(M\) whose torus weights
have odd part in \((\theta_y)^M\).
For \(y\ne1\), the lower source is a torus,
\(\operatorname{SL}_2(q^4)\), or \(\operatorname{Spin}_8^-(q)\).
For \(y=1\) and odd \(q\), the nonunipotent packet is the split
\(D_8\) involution series; its global and local field extensions are
joint-invariant.
\end{proposition}
\begin{proof}
Every odd prime \(v\mid q^4+1\) has \(\operatorname{ord}_v(q)=8\)
and \(v\ge17\). Suppose first that \(y\ne1\). By
Section~\ref{exc:e8-double}, \(K^*=C_{\mathbf G^*}(y)\) is a proper
Levi, with root rank \(0\) or \(4\): the primitive four-dimensional
space is irreducible, and no isolated vertex of rank \(8\) has such a
divisor \(v\). In rank \(4\), the mark is transitive on the components.
Type \(A_4\) has no root automorphism of order \(8\), and two exchanged
\(A_2\)'s have no fourth-order action on either component. Thus,
\(H=(\mathbf K_{\rm der})^F\) is \(\operatorname{SL}_2(q^4)\) or
\(\operatorname{Spin}_8^-(q)\); the negative four-cycle in the latter
case lies outside \(W(D_4)\).
Put \(Z=Z^\circ(\mathbf K)^F\), \(T_H=(\mathbf T\cap
\mathbf K_{\rm der})^F\), \(P_H=P\cap H\) and \(P_Z=Z_\ell\).
The simple roots of \(\mathbf K\) extend to an \(E_8\)-basis, so
\(Z(\mathbf K)\) is connected and \(\mathbf K_{\rm der}\le\mathbf K\)
is a regular embedding.
The central isogeny \(Z^\circ(\mathbf K)\times\mathbf K_{\rm der}
\to\mathbf K\) has a \(2\)-primary kernel \(A_0\). Its restriction to
the maximal torus has the same kernel, so
\(T/(ZT_H)\cong K/(ZH)\cong A_0/(F-1)A_0\) by
\citeby[Theorem~21.7 and Proposition~23.2]{MalleTesterman}.
In particular, \(P=P_HP_Z\).
Twisting by \(\kappa_y^{-1}\), where \(\kappa_y\) is dual to the
central element \(y\) of \(K^*\), reduces the lower odd part to \(1\).
If \(K=T\), the lower comparison is the identity on the torus; the
final twist and ambient induction below apply directly to it.

For either nontrivial \(H\), \(T_H\) is a Sylow \(\Phi_8\)-torus
containing cyclic \(P_H\), and
\(N_H(P_H[\ell])=N_H(P_H)=N_H(\mathbf T_H)=M_H\), by
\citeby[Theorem~25.14]{MalleTesterman} and
\citeby[Proposition~2.2]{MalleSemisimpleSubnormalisers}.
The quotient \(M_H/T_H\) is cyclic of order \(e_H=2\) or \(4\),
respectively; in type \(D_4^-\) it is \(\langle w^2\rangle\) for the
negative four-cycle \(w\).
Every nonidentity odd-order \(z\in T_H^*\) is regular. Indeed, the
root value in rank \(1\) is \(a^2\); in type \(D_4^-\), the eigenvalues
are \(a^{\pm q^i}\), \(0\le i\le3\), with \(a^{q^4+1}=1\), and
no \(a^{\pm q^i\pm q^j}\), \(i<j\), is \(1\). The isogenies have
\(2\)-primary kernels, and the component group embeds in a
\(2\)-group with exponent dividing \(|z|\), by
\citeby[Corollary~2.9]{BonnafeQuasi}. Hence,
\(C_{\mathbf H^*}(z)=\mathbf T_H^*\), also for \(tz\) with \(t\) a
commuting \(2\)-element.

Proposition~\ref{exc:e7-cyclic} gives \(\Omega\) on \(H,M_H\).
It preserves the subset with lower odd part \(1\), as follows.
For a weight \(\theta\) whose dual element has nontrivial odd part,
regularity gives
\(\chi_\theta=\epsilon_H\epsilon_{T_H}R_{T_H}^H(\theta)\in\Irr_{\ell'}(H)\)
and \(\psi_\theta=\operatorname{Ind}_{T_H}^{M_H}\theta\in\Irr_{\ell'}(M_H)\),
with free weight orbit of size \(e_H\).
The regular-element formula \citebyparen[7.5.4]{ExcCarter} and
the singular-value identity in Proposition~\ref{exc:e7-cyclic} show that
\(B=\epsilon_H\epsilon_{T_H}\sum_{\eta\in\mathcal O_\theta}\eta
-\delta_{\chi_\theta}\Omega(\chi_\theta)|_{T_H}\) vanishes whenever
the \(\ell\)-part is nontrivial. By Clifford theory, restriction of any
irreducible character of \(M_H\) is a weight orbit sum, since the inertia
quotient is cyclic. Thus, \(B\) has at most \(2e_H\le8\) Fourier terms.
Write \(T_H=P_H\times C_H\). Each \(\Irr(C_H)\)-coefficient of \(B\)
is supported at \(1\in P_H\), so its Fourier coefficients on \(P_H\)
are all equal. Since \(|P_H|\ge17>2e_H\), one is zero and hence all
are zero. Therefore, \(B=0\). Evaluation at \(1\) determines the sign,
and the free orbit gives \(\Omega(\chi_\theta)=\psi_\theta\).
Every eligible dual class has a representative centralizing a Sylow
\(\ell\)-subgroup of \(H^*\), by the Jordan degree formula; the latter
has centralizer \(\mathbf T_H^*\) by the same root calculation.
Thus, these regular series and their local weight orbits exhaust the
subsets with nontrivial odd part. Their complements are therefore paired by
\(\Omega\), including the quadratic weights. Functoriality of torus
duality, Deligne--Lusztig induction and ordinary induction makes both
subsets invariant under field, diagonal and coefficient actions.

Put \(D=N_{G\rtimes E}(\mathbf K)\), \(C=N_D(P)\) and \(L=N_K(P)\), where \(E\) is the pinned field group.
The permutation action \((d,c):x\mapsto dxc^{-1}\) on \(H\), used in the proof of Proposition~\ref{exc:e7-cyclic}, gives a virtual character on
\(D_\theta\times_{D_\theta/H}C_{\Omega(\theta)}\) with coefficient \(\pm1\) at \(\theta\boxtimes\Omega(\theta)^\vee\).
Sylow conjugacy gives \(D=HC\), \(H\cap C=M_H\) and \(C_D(H)\le C\).
The character is joint-invariant and trivial on the diagonal \(C_D(H)\); hence Proposition~\ref{exc:bridge} and Corollary~\ref{exc:projective} give the comparison relative to \(D,C\).
Lemma~\ref{exc:central-torus-lift}, with \(X=H\) and \(\ell\nmid[K:HZ]\), now gives the comparison on \(K,L\).
It retains the full quotient \(K_\theta/H=L_{\Omega(\theta)}/M_H\), the common degree ratio and the scalar character on \(Z\).
Since restriction to \(H\)
projects the dual parameter \citebyparen[\S2.6]{GeckMalle}, and
\([T:ZT_H]\) is a power of \(2\), trivial odd parts on \(T_H\) and
\(Z\) are equivalent to trivial odd part on \(T\).

Restore \(\kappa_y\). For \(B=D_{\kappa_y}\) and \(B_P=B\cap C\),
\(B=KB_P\) and \(K\cap B_P=L\). Lemma~\ref{exc:central-section-twist}
adds the same factor \(c_{\kappa_y}\) on \(B/K=B_P/L\), including
the power factor \(\kappa_y(b_j^{|j|})^{-1}\) for a section lift
\(b_j\in B_P\), and gives equal mixed functions.
Finally, \(y\in\langle s\rangle\) gives
\(C_{\mathbf G^*}(s)\le C_{\mathbf G^*}(y)=\mathbf K^*\).
Every local torus weight \(\vartheta\) obtained on \(L\) has
odd part \(\theta_y\). If \(m\in M\) fixes \(\vartheta\), it fixes
\(\theta_y\), so \(m\in N_K(\mathbf T)=L\).
Clifford induction from \(L\) to \(M\) is therefore irreducible
and bijects the local packet with the characters over
\((\theta_y)^M\). A transport returning to this packet normalizes
\(\mathbf K\). Corollary~\ref{exc:canonical-field-inertia}
transfers the comparison to full ambient inertia, including mixed
functions and centralizing scalars.

\hypertarget{work-E8T8}{}
At \(s=1\), \cite[Theorem~D]{RSST} compares the unipotent labels
with the local characters above \(1_T\).
If \(y=1\) and \(q\) is even, only \(s=1\) remains. Suppose that
\(q=r^f\) is odd. Since \((q^4+1)_2=2\), the nonidentity parameter
is an involution. By \citeby[\(E_8(q)\)]{Luebeck23}, only split
\(D_8\) has two \(\Phi_8(q)\)-factors, so it gives the unique eligible
involution class. Its local orbit is unique by
\citeby[Proposition~5.11]{SpinMa}.
In \(W(D_8)\), the mark has two negative four-cycles. Its stabilizer
\(B_t\) is the even-sign subgroup of \(C_8\wr\mathfrak S_2\), of
order \(64\) and exponent dividing \(8\): a swapped pair with rotation
exponents \(a,b\) squares to rotation \(a+b\) on both blocks, with
\(a+b\) even. Put \(f_2=2^{v_2(f)}\). Lemma~\ref{red:field-root-normalization} with \(m=8\) gives \(8f_2\mid\ell-1\), so \(\HH\) fixes \(\mu_{8f_2}\).

Choose the split involution representative over \(\F_r\).
By \citeby[Proposition~12.5, Steps~1--2]{FeitMS}, each
\(\chi\in\mathcal E(G,t)\) has rational standard source
\(\lambda=\epsilon_t\rho\), where \(\epsilon_t\) is quadratic and
\(\rho\) is trivial on a torus or split \(D_4\)-cuspidal; moreover,
\(\Q(\chi)\subseteq\Q(\lambda)=\Q\).
Extend \(\epsilon_t\) trivially on the field group \(E=\langle F_r\rangle\).
For the adjoint \(D_4\)-source, \citeby[Proposition~7.3]{RSST}
uses an \(f\)-th root \(\zeta_\rho\) of its Frobenius eigenvalue
\(\omega_\rho\in\{1,-1\}\). Choose \(\zeta_\rho\in\mu_{2f_2}\),
which is fixed by \(\HH\), and pull back through the adjoint quotient
as in \citeby[proof of Proposition~12.5]{FeitMS}.
Thus, \(\widehat\lambda\) is \(\HH\)-fixed. Since the field fixes the
Hecke operators, \citeby[Proposition~4.9(i),(ii)]{FeitMS} gives an
\(\HH\)-fixed extension \(\widehat\chi\) to \(\widehat G=G\rtimes E\).

Locally, take the split \(D_8\)-subgroup \(K\) dual to \(C(t)\),
and put \(M=N_G(P)\), \(I=M_{\theta_t}=N_K(T)\),
\(\widehat M=N_{\widehat G}(P)\) and
\(\widehat I=(\widehat M)_{\theta_t}\).
In marked coordinates \(F'=\operatorname{Int}(n)F_q\), choose the
Chevalley lift \(n\) of \(w\) over \(\F_r\). The marked field lift
\(\Phi\) fixes the quadratic weight \(\theta_t\), acts trivially on
\(I/T=B_t\), and satisfies \(\Phi^f=n^{-1}\). Hence,
\(\widehat M=M\langle\Phi\rangle\) and
\(\widehat I=I\langle\Phi\rangle\).
The \(\Phi\)-fixed quadratic character \(\kappa_t\) of \(K\)
restricts to \(\theta_t\). Since \(n\) is in the image of the
\(F'\)-fixed simply connected \(D_8\)-lift, \(\kappa_t(n)=1\).
Therefore, \(\widehat\kappa_t(i\Phi^a)=\kappa_t(i)\) is a rational
extension on \(\widehat I\).
For \(\eta\in\Irr(B_t)\), the central element \(w^{-1}\) has scalar
\(c_\eta\in\mu_8\). Choose \(\beta_\eta\in\mu_{8f_2}\) with
\(\beta_\eta^f=c_\eta\), and let \(\Phi T\) act by
\(\beta_\eta I\) on its model. This gives an extension
\(\widehat\eta\) on \(\widehat I/T\), with values in
\(\Q(\zeta_{8f_2})\), and hence an \(\HH\)-fixed extension
\(\widehat\psi_\eta=\operatorname{Ind}_{\widehat I}^{\widehat M}
(\widehat\kappa_t\widehat\eta)\) of
\(\psi_\eta=\operatorname{Ind}_I^M(\kappa_t\eta)\).

The correspondence of \citeby[Theorem~D and \S4.4]{RSST} on split
simply connected \(D_8\), followed by central isotypy, labels the
unipotents of \(C(t)\) by \(\eta\in\Irr(B_t)\) above \(1_T\).
All these labels have \(\ell'\)-degree, since \(B_t\) is a \(2\)-group
and the Jordan multiplier is prime to \(\ell\).
Thus, pair \(\chi\) with \(\psi_\eta\) using that label.
Identify \(\Aut(G)\) with \(\widehat G\), since \(G=E_8(q)\) is
centreless. Multiplication pulls \(\widehat\chi,\widehat\psi_\eta\)
back to the natural triples for \(\Gamma=\Aut(G)_P\).
The factors and mixed correcting functions are \(1\), because the
ordinary extensions are \(\HH\)-fixed. The common centralizer consists
of \((m,\operatorname{Int}(m^{-1}))\), \(m\in M\), which multiplication
maps to \(1\) in both models. Hence, their centralizing scalars agree,
giving \(\succeq_c\) on full joint inertia.

By \cite[Proposition~11.5.6]{ExcDM}, an \(\ell'\)-degree label in
\(\mathcal E(G,s)\) has \(\ell\nmid[G^*:C_{G^*}(s)]\).
Thus its class meets \(T^*\) by \cite[Theorem~5.9]{SpinMa}, and
\cite[Proposition~5.11]{SpinMa} identifies the intersection with one
rational normalizer orbit. Torus duality identifies this orbit with
\((\theta_s)^M\).
Group the rational series by the class of their odd part \(y=s_{2'}\),
and the local characters by the corresponding odd weight orbit
\((\theta_y)^M\). These packets partition both sets of
\(\ell'\)-degree characters and are transported alike by
\(\Gamma=\Aut(G)_P\) and \(\mathcal H_\ell\).
The packet comparisons above therefore cover both complete sets.
Lemma~\ref{gen:packet-union} combines them, and \(M<G\) since
\(P\ne1\) and \(G\) is simple.
\end{proof}

\subsectionanchor{exc:e8-four}
\hypertarget{work-E8T10}{}
\begin{proposition}\label{exc:e8-five-normalizer}
Suppose \(d=4\). The torus centralizing its \(\ell\)-part has
mark \(J\in W(D_8)\) of four negative \(2\)-cycles and
relative group \(B=\Cen_W(J)\) of order \(2^{10}\cdot3^2\cdot5\). For \(\ell>5\)
\(\N_G(T)=\N_G(P)\). If \(\ell=5\), we let \(R\in\Syl_5(B)\) and take \(P\) over \(R\). Then, with \(M=\N_G(P)\)
and \(T_5=(\mathbf T^F)_5\) the Sylow \(5\)-subgroup of \(T\),
\(M/T_5\cong\N_B(R)=\langle J\rangle\times (C_5\rtimes C_4)\)
with faithful \(C_4\)-action. The unipotent and isolated \(|s|=5\) series exhaust \(\Irr_{5'}(G)\), with \(20,5\) labels respectively and \(\succeq_c\) on \(M\).
\end{proposition}
\begin{proof}
The mark satisfies \(J^2=-1\), so \(\mathbf T\) is Sylow \(\Phi_4\) and \(|T|=(q^2+1)^4\). By \citeby[Theorem~4.2]{ExcSpringer}, \(|B|=8\cdot12\cdot20\cdot24\). By \citeby[Proposition~2.19 and Lemma~2.20]{EnguehardMichel}, \(T\simeq(C_{q^2+1})^4\) and \(B\) acts faithfully on \(T_\ell\). The \(J=q^{-1}\) eigenspace modulo \(\ell\) is its own orthogonal complement. Since \((\alpha,\alpha)=2\), every root restricts nontrivially to \(T_\ell\). Thus, \(C_{\mathbf G}(T_\ell)^\circ=\mathbf T\), and \(C_G(T_\ell)=T\) by the faithful action of \(B\). At \(\ell>5\), the order formula gives \(P=T_\ell\). Hence, \(\N_G(P)=\N_G(\mathbf T)\).

At \(\ell=5\), put \(a=v_5(q^2+1)\) and let \(\rho:\N_G(\mathbf T)\to B\) be Weyl projection. The degrees \(8,12,20,24\) are divisible by \(4\). By \citeby[Lemma~4.1]{EnguehardMichel}, \(v_5(q^m-1)=a+v_5(m/4)\) for these degrees \(m\), so \(|G|_5=5^{4a+1}\). Thus, \(P\) is Sylow in \(\rho^{-1}(R)\) with \(P\cap T=T_5\cong(C_{5^a})^4\). By \citeby[Theorem~3.3, inclusion~(3.4)]{EnguehardMichel}, \(M\le\N_G(\mathbf T)\). By \citeby[Table~1]{MalleNavarroHall}, \(|M|=80|T_5|\).
On the \(4\)-space over \(\Q(i)\), a generator \(u\) of
\(R\) has irreducible polynomial \(\Phi_5\), since
\(\Q(i)\cap\Q(\zeta_5)=\Q\). On the chosen \(5\)-adic
eigenspace, its lattice has rank \(1\) over
\(\mathcal O=\mathbb Z_5[\zeta_5]\). The lattice is an \(\mathcal O\)-ideal, with quotient \(T_5\) modulo \(5^a\). The action \(u-1\) is
multiplication by the uniformizer \(\zeta_5-1\), with
kernel of order \(5\) on \(T_5\). The dual calculation
gives \(|T_5^R|=|\Irr(T_5)^R|=5\).
On the full lattice, \(u\) has polynomial \(\Phi_5^2\),
so \(\det(u-1)=25\). Thus, \(u-1\) has kernel of order
\(25\) on \(\mathbf T\), and \(T_{5'}^R=1\).
Given \(t\in M\cap T_{5'}\), the commutators with \(P\) lie in \(T_{5'}\cap T_5=1\). Thus, \(t\in T_{5'}^R=1\) and \(\ker(\rho|_M)=T_5\). Hence, \(|\rho(M)|=80\). By the Frattini argument \citebyparen[Theorem~1.12]{IsaacsFGT} in \(\rho^{-1}(\N_B(R))\) with normal subgroup \(\rho^{-1}(R)\), \(\rho(M)=\N_B(R)\).

On the irreducible \(\Q(i)R\)-module, \(C_B(R)\) embeds
in \(\Q(i,\zeta_5)^\times=\Q(\zeta_{20})^\times\).
Its finite image lies in \(\mu_{20}\). The subgroup
\(R\times\langle J\rangle\) already has order \(20\),
so it equals \(C_B(R)\). Thus, \([N_B(R):C_B(R)]=80/20=4\) since \(|N_B(R)|=80\).
On the four nonzero \(R\)-fixed dual weights, \(J\) acts by a primitive \(4\)-th root modulo \(5\).
The point stabilizer \(H\) has order \(20\) and meets
\(C_B(R)\) in \(R\). The quotient \(H/R=C_4\) acts
faithfully on \(R\), and the coprime extension splits.
Thus, \(H=C_5\rtimes C_4\) and
\(N_B(R)=\langle J\rangle\times H\).
Choose eligible \(s\) centralizing \(P^*\). Thus, \(s\in C(T_5^*)=T^*\) is fixed by \(R\). If \(s\ne1\), the elliptic \(R\le W_s\) gives the full-rank \(A_4^2\) vertex at order \(5\). Conversely, it centralizes \(P^*\).
By Clifford theory \citeby{Clifford1937}, a \(5'\)-degree character of \(M\) lies over a \(T_5\)-weight orbit of size prime to \(5\). Since \(R\lhd M/T_5\), each such weight is \(R\)-fixed.

At \(s=1\), \citeby[Theorem~D and \S4.4]{RSST} pairs unipotents with \(\Irr_{5'}(B)\) on the torus normalizer. On \(M\) the labels over \(1_{T_5}\) inflate from \(\Irr_{5'}(N_B(R))\). By \citeby[Theorem~B]{CS}, \(|\Irr_{5'}(B)|=|\Irr_{5'}(N_B(R))|=20\). Indeed, \(C_5\rtimes C_4\)
has degrees \(1,1,1,1,4\), with rational nonlinear label, and \(|\Irr(\langle J\rangle)|=4\).
Choose a prime-field Tits lift \(\dot J\), with marked
field \(\Phi\) satisfying \(\Phi^f=\dot J^{-1}\).
Its Weyl action is trivial. Thus, \(\Phi(P)\) and \(P\)
are Sylow in \(\rho^{-1}(R)\). A Sylow conjugator has a \(P\)-translate in \(T\). Choose \(t_0\in T\) and put \(v=t_0\Phi\) fixing \(P\).
Then, \(N_{G\rtimes E}(P)=\langle M,v\rangle\) and
\(v^f=t_0\Phi(t_0)\cdots\Phi^{f-1}(t_0)\dot J^{-1}\in M\).
Its Weyl image is \(J^{-1}\), and \(v\) acts trivially on
\(M/T_5\). As \(\operatorname{ord}_5(q)=4\), the degree
\(f\) is odd. If \(\eta\in\Irr(M/T_5)\), give \(v\)
the unique scalar \(\beta_\eta\in\mu_4\) satisfying
\(\beta_\eta^f=\eta(J^{-1})/\eta(1)\).
The values of \(\eta\) lie in \(\Q(i)\), so this
extension is \(\mathcal H_5\)-fixed. Globally \(F_r\) fixes the \(20\) unipotents, with \(\mathcal H_5\)-fixed extensions by \citeby[\S8.2, proof of Theorem~D]{RSST}.

Given \(s\ne1\), put \(C=\Cen_{\mathbf G^*}(s)\).
It has type \(A_4^2\) and \(\Z(C)=\langle s\rangle\)
of order \(5\). By \citeby[Lemma~12.7]{FeitMS}, the
quotient \(N_{\mathbf G^*}(C)/C\) acts on \(\langle s\rangle\)
as \(C_4=\langle w\rangle\). Since \(\operatorname{ord}_5(q)=4\), the mark represents \(w^{\pm1}\).
Apply \citeby[proof of Proposition~12.8, Step~2]{FeitMS} to the exchanging mark.
Thus, \(C^{F^*}\) has one unitary \(A_4\) factor over \(\F_{q^2}\) up to isogeny, since \(w^2\) induces opposition.
The Jordan index is \(5'\).
By \citeby[Proposition~13.20]{DigneMichel1991}, \(C^{F^*}\) and \(\operatorname{GU}_5(q^2)\) have the same unipotent degrees. Since \(-q^2\equiv1\bmod5\), Lemma~\ref{lem:signed-hook} gives \(v_5(5!)=\sum_{h\in\operatorname{Hook}(\lambda)}v_5(h)\). Thus, the \(5\) eligible partitions are the hooks of \(5\).
By \citeby[proof of Proposition~12.8, Steps~2--3]{FeitMS}, the partition \(\lambda\) is fixed by \(\langle w\rangle\).
On \(\langle s\rangle\), the group acts by \(s\mapsto s^i\), \(1\le i\le4\).
Thus, \(\chi\) is rational and fixed by \(F_r\).
Since \(4=\operatorname{ord}_5(q)\mid\operatorname{ord}_5(r)\mid4\), we have \(2\nmid f\).
By \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}, the real extension \(\widehat\chi\) over \(\langle F_r\rangle\) is unique and rational.

Put \(I=M_{\theta_s}\) for the weight on \(T_5\),
extended trivially over \(T_{5'}\) in \(N_G(T)\).
The image \(H\) of \(I\) fixes \(s\), so \(I\) lies in the primal subsystem of \(C\).
The central character \(\kappa_s\) restricts to \(\theta_s\)
on \(T_5\). Put \(\psi_0=\operatorname{Ind}_I^M(\kappa_s|_I)\).
Either operation replaces \(s\) by a nonzero power. Take \(J^j\) in \(M\) to restore the pair. Thus, \(\psi_0\) is \(\Q\)-valued and \(F_r\)-fixed. Its real extension \(X_0\)
on \(\langle M,v\rangle\) is rational by
\citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}.
Extend \(M\to N_B(R)\to H\) to \(\pi:\langle M,v\rangle\to H\)
by \(\pi(v)=1\), since the image of \(v^f\) is \(J^{-1}\).
If \(\eta\in\Irr(H)\), the tensor identity gives
\((X_0(\eta\circ\pi))|_M =\operatorname{Ind}_I^M(\kappa_s|_I\,\operatorname{Inf}_H^I\eta).\)
These exhaust the \(5\) local labels, with extensions over \(\Q(i)\). Both sides have twists \(1\), as for the \(20\) unipotents. Next, put
\(\mathcal A=N_{G\rtimes E}(P)=\langle M,v\rangle\).
Since \(G=\operatorname{Inn}(G)\) and \(\Out(G)=E\), \(\mathcal A=\Gamma=\Aut(G)_P\). Base labels are fixed by
\(\Gamma\times\mathcal H_5\).
Its two ordinary extensions are on \(G\rtimes E\)
and \(\mathcal A\), and are fixed by \(\mathcal H_5\).
Next, compose on \(G\rtimes\Gamma\) with \((g,b)\mapsto gb\in G\rtimes E\) and on \(M\rtimes\Gamma\) with \((m,b)\mapsto mb\in\mathcal A\).
Invariant extensions give factors and corrections \(1\). Also, both maps are trivial on \(C_{G\rtimes\Gamma}(G)=\{(m,\operatorname{Int}(m^{-1})):m\in M\}\). Thus, \(\succeq_c\) holds on \(\Gamma\). Weights \(1_{T_5}\) and \(\theta_s\ne1_{T_5}\) separate the local sectors. Globally \(s=1\) and \(|s|=5\) exhaust the eligible series.
\end{proof}

\hypertarget{work-E8T11}{}
\begin{proposition}\label{exc:e8-four-large}
Assume \(d=4\) and \(\ell>5\). For a proper Levi closure \(K^*\), either \(C(s)=K^*\) or \(K^*\) has type \(D_4,{}^2D_6\) with two signs. Full rank gives \(D_8\) and, at \(\operatorname{ord}_5(q)=4\), \(A_4^2\) of order \(5\). Also, both give \(\succeq_c\) on \(\N_G(T)\).
\end{proposition}
\begin{proof}
Since \(J^2=-1\), neutral rank is even. Under \(J\), components are fixed or exchanged. In \(A\), full rank gives one eigenvalue. If \(J\) fixes \(A_n\) for \(n\ge2\), \(J^2|_{A_n}\) is inner, but \(-1\notin W(A_n)\). Root lines cannot support \(J^2=-1\). Outer opposition excludes \(E_6\). Thus, non-Levi factors lie in \(D_4,D_6\). The \(D_4\) node and neighbours exclude two disjoint \(A_1\)'s in a Levi. Fixed \(A_2\) is excluded. At even rank \(\le6\), the sign ranks are \((2,2),(2,4),(3,3)\).
In \(D_4\), triality conjugates involutions. The negative \(2\)-cycles have even sign, giving split \(D_4\). Three yield minus \(D_6\).
The respective neutral systems are
\(A_1^4,\ D_2D_4,\ D_3^2\), with \(D_2=A_1^2\) and \(D_3=A_3\).
By Proposition~\ref{exc:e8-four-mixed}, we obtain \(\succeq_c\) on \(\N_G(T)\). For Levi centralizers apply
Proposition~\ref{exc:e8-proper-levi-factors}.

\hypertarget{work-E8T12}{}
Since \(3\nmid q^2+1\) and \((q^2+1)_2\le2\), isolated orders are \(2,5\). At odd \(q\), the orders in \citeby[\(E_8(q)\)]{Luebeck23} give only split \(D_8\) with four factors \(\Phi_4(q)\). Since \(\ell>5\), each other factor is \(\ell'\). The mark \(J\) in \(W(D_8)\) has four negative \(2\)-cycles. Thus, \(B_t\) is the even-sign subgroup of \(C_4\wr\mathfrak S_4\), of order \(3072=2^{10}\cdot3\).
Put \(q=r^f\), \(f_2=2^{v_2(f)}\), and \(e=\operatorname{ord}_\ell(r)\). Since \(e/(e,f)=4\), \(4f_2\mid\ell-1\), so \(\mathcal H_\ell\) fixes \(\mu_{4f_2}\) by Lemma~\ref{red:field-root-normalization}.
Apply the split \(D_8\)-involution construction in the proof of Proposition~\ref{exc:e8-eight}, now with mark \(J\) of order \(4\). Its global source \(\epsilon_t\rho\) uses roots in \(\mu_{2f_2}\), giving \(\mathcal H_\ell\)-fixed extensions on \(\widehat G=G\rtimes E\) by \citeby[Proposition~4.9(i),(ii)]{FeitMS}.
Locally put \(I=M_{\theta_t}=N_K(\mathbf T)\), \(\widehat M=M\langle\Phi\rangle\) and \(\widehat I=I\langle\Phi\rangle\), with \(n=\dot J\). As in that construction, the rational simply connected lift gives \(\kappa_t(n)=1\), hence the rational extension \(\widehat\kappa_t(i\Phi^a)=\kappa_t(i)\). The marked field lift centralizes \(B_t=I/T\) and satisfies \((\Phi T)^f=J^{-1}\).
For \(\eta\in\Irr(B_t)\), let \(c_\eta\in\mu_4\) be the scalar of \(J^{-1}\), and choose \(\beta_\eta\in\mu_{4f_2}\) with \(\beta_\eta^f=c_\eta\). Letting \(\Phi T\) act by \(\beta_\eta I\) extends \(\eta\); its values lie in \(\Q(\zeta_{4f_2})\), since \(\eta\) has values in \(\Q(i)\) by \citeby[Corollary~4.4]{RSST}. Thus \(\operatorname{Ind}_{\widehat I}^{\widehat M}(\widehat\kappa_t\widehat\eta)\) is an \(\mathcal H_\ell\)-fixed extension of \(\operatorname{Ind}_I^M(\kappa_t\eta)\), using \(\widehat M=M\widehat I\) and \(M\cap\widehat I=I\).

The minimal cyclotomic Levi in \(D_8\) has source \(1_T\). By \citeby[Theorem~D and Corollary~4.7]{RSST}, take \(\Irr(B_t)\).
All relative degrees are \(\ell\)-units since
\(|B_t|=3072\), and \([M:I]=2^{10}\cdot3^2\cdot5/3072=15\) is
also an \(\ell\)-unit.
By \citeby[Proposition~13.20]{DigneMichel1991} and the \(\ell'\)-Jordan index, these exhaust the eligible \(\mathcal E(G,t)\)-labels.
Take these paired extensions.
The \(5\)-point has \(\operatorname{ord}_5(q)=4\).
The exchange-opposition operator \(b\) corrects the
\(q\)-power on \(s\), has \(b^2=-1\), and has polynomial
\(\Phi_4^4\). Its primitive eigenspace is regular, so
\(b\) is conjugate to \(J\) by \citeby{ExcSpringer}.
The index is prime to \(\ell\). Fusion gives one orbit, so choose \(A_4(q^2)\) of unitary type.
Since \(-q^2\equiv1\bmod\ell\) and \(\ell>5\), all
partitions of \(5\) are eligible. Under \(J\), the fixed subgroup is \(H=\Cen_{W(A_4)^2}(J)\cong\mathfrak S_5\).
The line stabilizer is \(H\times\langle J\rangle\), since
\(J\) induces all four powers of \(s\) prime to \(5\).

Let \(D,I\) lift line and point stabilizers in \(M\). Then, \(I/T=H\) and \(D/I\simeq\langle J\rangle\)
has order \(4\). The marked \(\Phi\) fixes the line setwise and has \(\Phi(d)T=dT\) for \(d\in D\).
The primal subsystem character \(\kappa_s\) extends
\(\theta_s\) to \(I\). Next, put \(\psi_D=\operatorname{Ind}_I^D(\kappa_s|_I)\).
After transport, \(J^j\) restores the source up to \(D\)-conjugacy.
Thus, \(\psi_D\) is rational and field-fixed.
As \(\operatorname{ord}_5(q)=4\), the quotient of
\(D^+=\langle D,\Phi\rangle\) by \(D\) has odd order \(f\).
Its unique real extension \(X_D\) of \(\psi_D\) is rational
by \citeby[Lemma~2.1 and Corollary~2.2]{NTRationalClasses}.
The map \(D\to D/T\to H\) extends to \(\pi:D^+\to H\)
by \(\pi(\Phi)=1\), since \(\dot J^{-1}\) projects trivially
to \(H\). Given \(\eta\in\Irr(H)\), induce \(X_D(\eta\circ\pi)\)
from \(D^+\) to \(\langle M,\Phi\rangle\).
The full field quotient of \(D^+\) gives one coset. Restriction to \(M\) is
\(\operatorname{Ind}_I^M(\kappa_s|_I\,\operatorname{Inf}_H^I\eta)\),
irreducible by Clifford theory. Also, these \(7\) extensions are rational. Match partitions of \(5\) by Proposition~\ref{exc:e8-five-normalizer} and \citeby[Corollary~2.2]{NTRationalClasses}.
Extensions on \(\widehat G,\widehat M\) are fixed by \(\mathcal H_\ell\).
The base labels are fixed by \(\Gamma\times\mathcal H_\ell\),
with \(\Gamma=\Aut(G)_P=\widehat M\). Next, apply Proposition~\ref{exc:e8-five-normalizer} with \(\mathcal H_\ell\) in place of \(\mathcal H_5\).
Both factors and corrections are \(1\).
The common centralizer has elements
\((m,\operatorname{Int}(m^{-1}))\), \(m\in M\).
Both maps take them to \(1\), giving \(\succeq_c\) on \(\Gamma\).
\end{proof}

\begin{proposition}[The three mixed orthogonal series at order four]
\label{exc:e8-four-mixed}
Next, we let \(q=r^f\) be odd, let \(\operatorname{ord}_{\ell}(q)=4\) with
\(\ell>5\), and set \(M=\N_G(P)\) in \(G=E_8(q)\).
In {\rm Proposition~\ref{exc:e8-four-large}}, the three \(R\)-types \(A_1^4,D_2D_4,D_3^2\) admit extensions of \(\chi,\psi\) to inertia with joint invariance.
\end{proposition}
\begin{proof}
Write \(F'=\operatorname{Int}(\dot J)F_q\), with Tits lift \(\dot J\) of \(J\) over \(\F_r\).
Next, we let \(T=\mathbf T^{F'}\), \(B=C_{W(E_8)}(J)\), and let
\(\mathcal A=N_{G\rtimes E}(P)\) for pinned \(E=\langle F_r\rangle\). The marked \(\Phi\) normalizes \(T,P\). Choose \(g\) with \(F_q(g)=g\dot J\).
The transported lift \(\Phi=gF_r(g)^{-1}F_r\) satisfies
\(\Phi^f=g\dot J^{-1}g^{-1}\) by telescoping; in marked coordinates
this is \(\Phi^f=\dot J^{-1}\), as in the proof of
Proposition~\ref{exc:e8-eight}. In particular
\(\mathcal A/M=E\), \(M/T=B\), and \(\Phi\) acts trivially on \(B\).
In each series at \(s\), let \(R\)
be its neutral roots, \(\theta_s\) its weight, and
\(I=M_{\theta_s}\). By connectedness and torus duality,
\(I/T=B_s=W(R)^J\). By \cite[Proposition~5.11]{SpinMa}, fusion in \(T^*\) is given by its rational normalizer. The Sylow \(d\)-torus centralizer in \(C(s)\) is \(\mathbf T^*\). Thus, \citeby[Cor.~4.7 and \S4.4]{RSST} pairs unipotents with \(\Irr(B_s)\). Their degrees are prime to \(\ell\) since \(\ell\nmid |B|\).

Write \(s=ty\), with \(|t|=2\) and \(y\) of odd order. This case requires \(t\ne1\), and
\((q^2+1)_2=2\). Next, we put \(I_s^+=\mathcal A_{\theta_s}\).
Next, choose \(V\) generated by Tits lifts and \(\mathbf T[2^\infty]\) with its \(F'\)-stable torus kernel. Surjectivity of \(F'-1\) gives \(B\)-lifts in \(V^{F'}\). Put \(D=\langle V^{F'},\Phi\rangle\), giving \(\mathcal A=TD\). Since \(\Phi\) normalizes \(V^{F'}\) and \(\Phi^f\in V^{F'}\), \(D\cap T\) is a \(2\)-group. Thus,
\(\lambda_y(xd)=\theta_y(x) \; (x\in T,\ d\in D_{\theta_y})\)
is a character on \(\mathcal A_{\theta_y}=TD_{\theta_y}\), covariant under \(D\) and coefficients. Conjugation by \(T\) is inner. Involution type is \(D_8\), since
\(J^2=-1\) precludes the \(E_7A_1\) root line.
Let \(\mathbf K_t\) be the primal subsystem on \(\mathbf T\). The \(D_8\) root lattice has index \(2\) in the \(E_8\) lattice.
Its normalizer therefore fixes the corresponding nontrivial dual
involution. Connectedness gives
\(N_{\mathbf G}(\mathbf K_t)=\mathbf K_t\).
By Lang, take \(\mathbf K_t\) split over \(\F_r\), with normalizer \(K_t\rtimes E\).
The central quadratic character restricts to \(\theta_t\)
and extends by \(1\) on \(E\). Conjugate back to \(\lambda_t\). Since transporters differ by \(K_t\), choices agree. For elements jointly stabilizing \(\theta_s\), the geometric part
fixes \(\theta_t\), since coefficients fix signs. It normalizes \(\mathbf K_t\) and fixes \(\lambda_t\)
by conjugation. Coefficients fix the rational \(\lambda_t\).
Covariance of \(\lambda_y\) gives invariant \(\lambda_s=(\lambda_y\lambda_t)|_{I_s^+}\). If \((j,|\theta_s|)=1\), \(I_{\theta_s^j}=I_{\theta_s}\).

If \(\eta\in\Irr(B_s)\), pair its Jordan label \(\chi\)
with
\(\psi=\operatorname{Ind}_I^M (\lambda_s|_I\,\operatorname{Inf}_{B_s}^I\eta).\)
This is the map of \citeby[\S4.4]{RSST} with \(\lambda_s\).
By Clifford theory, recover each \(\eta\). At a return correct by \(M\), uniquely modulo \(I\) acting on \(\Irr(B_s)\). Covariance of \(\lambda_s\) gives equal transported labels. Thus,
\[
 \mathcal J=\{(a,\sigma):\chi^{a\sigma}=\chi\}
            =\{(a,\sigma):\psi^{a\sigma}=\psi\},\;
 D_0=\operatorname{pr}_{\mathcal A}\mathcal J,\;
 D_1=\mathcal A_\chi=\mathcal A_\psi .
\]
We have \(D_0=\mathcal A_{\chi^{\mathcal H_\ell}}
=\mathcal A_{\psi^{\mathcal H_\ell}}\). By commutation of actions, \(\chi^a=\chi^\tau\) for \(a\in D_0\) has inertia \(D_1\). Thus, \(D_1\lhd D_0\).
Let \(E_\chi\) be the image of \(D_1\) in \(E\), of order \(h\). Next, we put
\(\mathcal B_G=G D_1=G\rtimes E_\chi\) and
\(\mathcal B_M=D_1\), with
\(\mathcal B_G/G\simeq\mathcal B_M/M\simeq E_\chi\).
Both are normalized by \(D_0\), as base labels move. The element \(-1=J^2\) takes \(s^{-1}\) to \(s\).
Also, it acts by conjugation on \(D_2,D_4\) and by opposition on \(D_3=A_3\). Both fix partitions, including exchanged \(A_3\)'s. It fixes the lines of \(A_1^4\). Classical unipotents are real \citebyparen[Cor.~4.5.6]{GeckMalle}. Thus, \citeby{SVJordan} gives \(\bar\chi=\chi\).

Locally let \(\sigma_0\) fix \(\mu_{2^\infty}\) and invert odd roots. Thus, \(\theta_s^{\sigma_0}=\theta_s^{-1}\). A lift of \(J^2\) restores the weight and \(\lambda_s|_I\), centralizing \(B_s\). The relative character \(\eta\) is fixed by \(\sigma_0\).
Indeed, \(A_1^4\) gives \(C_2^2\). In type \(D_2D_4\), the \(D_2\)-lines give \(C_2\) and \(D_4\) gives the even-sign subgroup of \(C_4\wr\mathfrak S_2\), a \(2\)-group. On \(D_3^2\), a \(J\)-centralizer is determined on one factor. \(B_s\simeq W(D_3)\simeq\mathfrak S_4\) has rational characters.
Consequently, \(\psi^{\sigma_0}=\psi\).

Suppose \(h\) is odd. By \citeby[Lemma~2.1]{NTRationalClasses}, \(\chi\) has the unique real extension \(\widehat\chi\) on \(\mathcal B_G\). Since \(\sigma_0\) fixes \(\psi\) and inverts \(\mu_h\), \(\mu_a\nsubseteq\Q(\psi)\) for each prime \(a\mid h\).
By \citeby[Lemma~3.2]{FeitMS}, \(\psi\) has a unique extension \(\widehat\psi\) over \(\Q(\psi)\), which is fixed by \(\sigma_0\). Let \(\iota\) be complex conjugation. Each \(j=(a,\sigma)\in\mathcal J\) satisfies \(j\iota=\iota j\) and \(j\sigma_0=\sigma_0j\). Hence, uniqueness gives \(j(\widehat\chi,\widehat\psi)=(\widehat\chi,\widehat\psi)\) throughout \(D_0\).

Suppose \(h\) is even. A torus corrector \(u\in B\) acts by \(s\mapsto s^{r^{f/h}}\). Consequently, \(u^h(s)=s^q\). Rationality gives the same power by \(J^{\pm1}\), up to convention. Thus, \(u^h,J^{\pm1}\) differ by \(W(R)\) and have equal component permutations. On \(D_2D_4\) this transposes the \(D_2\)-lines, on \(D_3^2\) the factors. Neither is even in \(\mathfrak S_2\). On \(A_1^4\), \(J\) gives two transpositions. Its root in \(\mathfrak S_4\) is a \(4\)-cycle exchanging \(J\)-orbits. If inertia is even, only \((1,1)\) or \((\mathrm{St},\mathrm{St})\) occurs. Generator signs coincide on \(C_2^2\).

The constant labels are \(\chi_{\rm reg}\) and its signed
Alvis--Curtis dual \(\chi_{\rm ss}\).
Take the pinned trace Whittaker character \(\lambda\) on the split
radical \(U_0\), extend it by \(1\) on \(E\), and induce to obtain
\(W\) on \(G\rtimes E\).
Since \(G\) is adjoint, every power \(a\) on \(\mu_r\) is realized
by \(t_a\in\mathbf T_{\rm spl}^{F_r}\) with all simple-root values
\(a\). This corrector centralizes \(E\), so \(W\) is rational.
The character \(\chi_{\rm reg}\) has multiplicity \(1\) in \(W|_G\)
by \cite[\S\S12.3--12.4]{ExcDM}; Proposition~\ref{exc:bridge}
therefore gives its jointly invariant extension to ordinary inertia.
For \(\chi_{\rm ss}\), use the extended alternating parabolic
construction in the proof of Proposition~\ref{exc:e7-square-regular}.
Its rational radical projectors commute with coefficient operations
and quotient twists, and its restriction is \(\pm\chi_{\rm ss}\).
Proposition~\ref{exc:bridge} gives the jointly invariant extension.
Degree separation shows that the stabilizers of both labels preserve
\(\mathcal E(G,s)\).
Let \(\mathbf K_R\) be the primal subsystem on \(\mathbf T\)
with roots \(R\). Next, put
\(U_R=P[\ell]\cap[\mathbf K_R,\mathbf K_R]^{F'}\).
Each root-line pair under \(J\) contributes one dimension to \(U_R\). Its coroot polynomial is
\(X^2+1\) and \(F'\) acts by \(qJ\) on the \(\ell\)-torsion.
Thus, only the \(J=q^{-1}\) eigenline returns. By coroot Gram determinant \(2^4\), the saturation index is a \(2\)-power. Both planes exhaust \(U_R\). Unit-power transport of \(\theta_s\) stabilizes \(R\) and \(U_R\).

Next, we choose a faithful \(\iota:\F_\ell^\times\to\mu_{\ell-1}\).
Next, on \(S_R=N_{\mathcal A}(U_R)\), put \(\nu_R(b)=\iota(\det_{\F_\ell}(b|U_R))\).
Then \(\nu_R|_T=1\). Each generator of \(B_s=C_2^2\)
acts by \(-1\) on its eigenline alone. Thus, \(\nu_R|_I\)
has both signs negative. On \(U_R\), \(\Phi\) acts by
\(r\) and \(\dot J^{-1}\) by \(q\). Hence,
\(\nu_R(\Phi)^f=\iota(q^2)=\nu_R(\dot J^{-1})\). The group \(\mu_{\ell-1}\) is fixed by \(\mathcal H_\ell\).
For a corrected \((a,\sigma)\) in the joint stabilizer, the weight
\(\theta_s^a\) is a coprime power of \(\theta_s\).
Then, \(a\) gives \(a(R)=R,\ a(\mathbf K_R)=\mathbf K_R,\ a(U_R)=U_R\), so \(a\in S_R\).
It normalizes \(I_s^+\). Given \(b\in I_s^+\), determinant
invariance gives \(\nu_R(a^{-1}ba)=\nu_R(b)\), and
\(\nu_R(b)^\sigma=\nu_R(b)\) since values lie in \(\mu_{\ell-1}\). Thus, \(\lambda_s\) and \(\lambda_s\nu_R\) are joint-invariant on \(I_s^+\).

Constant labels have inertia \(MI_s^+\), as \(M\) corrects returns to \(\theta_s\).
Induction to \(MI_s^+\) restricts to \(\psi\) on \(M\),
by \citeby[Problem~5.2]{IsaacsCT} since \(M\cap I_s^+=I\).
For \((a,\sigma)\in\mathcal J\), we choose \(m\in M\)
so that \((ma,\sigma)\) returns \(\theta_s\).
It fixes the source extension on \(I_s^+\). Hence, induction is fixed on \(MI_s^+=D_1=\mathcal B_M\).
The correction \(m\) acts by inner conjugation. Thus,
\(\widehat\psi^{\,a\sigma}=\widehat\psi\).
The global construction gives \(\widehat\chi^{\,a\sigma}
=\widehat\chi\) on \(\mathcal B_G\).

Identify \(\Gamma=\Aut(G)_P\) with \(\mathcal A\). Pull back the jointly invariant extensions through multiplication on \(G\rtimes D_1\) and \(M\rtimes D_1\), as in the proof of Proposition~\ref{exc:e8-eight}. Their factors and mixed functions are \(1\) by \citeby[Lemma~1.4]{NSV}. The common centralizer \(\{(m,\operatorname{Int}(m^{-1})):m\in M\}\) lies in \(M\rtimes D_1\) and maps to \(1\) in both models. Hence \(\succeq_c\) holds on the full projected joint stabilizer \(D_0\).
\end{proof}

\subsectionanchor{exc:e8-three}
\hypertarget{work-E8T13}{}
\begin{proposition}\label{exc:e8-cubic}
Let
\((d,\delta)=(3,1),(6,-1).\)
The dual elements of order \(3\) form one marked \(E_6A_2\)-orbit when
\(\delta q\equiv1\bmod3.\)
With nontrivial \(3'\)-part, take the centralizer Levi or \(A_2^3\) in an \(E_6\)-Levi.
\end{proposition}
\begin{proof}
With Coxeter element \(c\), the mark is \(\delta a\) for \(a=c^{10}\).
Thus, the characteristic polynomial of \(\delta a\) is \(\Phi_d^4\).
By \citeby[Theorem~4.2]{ExcSpringer}, \(\delta a\) is regular. By \citeby[Table~3]{ExcGenericBlocks}, \(T\) has order \(\Phi_3(\delta q)^4\)
and contains \(P\in\Syl_\ell(G)\) by the order formula.
\(\exp(T)\mid\Phi_3(\delta q)\) by \citeby[proof of Lemma~2.20]{EnguehardMichel}.
By \citeby[Proposition~5.13]{SpinMa}, \(P[\ell]\) determines \(\mathbf T\).
Thus, \(M=\N_G(P)=\N_G(\mathbf T)\). For each root \(\alpha\),
the pair \(\alpha,a\alpha\) spans an \(A_2\) lattice of determinant \(3\),
since \(\alpha+a\alpha+a^2\alpha=0\).
Specifically, among \(2,3,5\), the only possible divisor is \(3\), with valuation \(1\) at \(\delta q\equiv1\bmod3\).
In \(E_6A_2\), put \(a'=(c_6^4,c_2)\), with the
two Coxeter elements \(c_6,c_2\). Its polynomial is
\(\Phi_3^4\). The \(A_2\)-test gives regularity. Thus, \(a',a\) are \(W\)-conjugate.
By \citeby[\(E_8(q)\)]{Luebeck23}, one class of \(3\)-elements has \(\ell'\)-index. Indeed, only \(E_6^\delta A_2^\delta\) has four factors \(\Phi_d(q)\), and no listed factor has index \(d\ell^j\) with \(j\ge1\). By Sylow conjugacy, choose \(z\) centralizing \(P^*\). Hence, \(z\in\mathbf T^{*F^*}\) by regularity. By \citeby[Proposition~5.11]{SpinMa}, the intersection with \(\mathbf T^{*F^*}\) is one \(N_{G^*}(\mathbf T^*)\)-orbit. With mark \(a'\), the cubic element \(z\) of \citeby[Table~12.2]{FeitMS} is fixed by \(a'\). Hence, it is rational when \(\delta q\equiv1\bmod3\).

Write \(s=yz_0\), with \(3\nmid|y|\) and \(z_0^3=1\).
At \(y\ne1\), Section~\ref{exc:e8-double} gives Levi \(\mathbf H^*=C_{\mathbf G^*}(y)\). If \(C_{\mathbf G^*}(s)\)
is a Levi, twist by \(\kappa_s\). Otherwise, one factor has vertex \(z_0\). Highest-root marks avoid primes dividing \(|y|\). The span has even rank \(\le6\), and \(A,D\) marks exclude \(3\).
Thus, the closure has type \(E_6\) with vertex \(A_2^3\),
and equals \(\mathbf H^*\) by rank. The action on \(E_6\) is inner with rational sign \(\delta\). Put \(\mathbf D^*=[\mathbf H^*,\mathbf H^*]\).
By Lemma~\ref{exc:e8-cubic-actual-lift}, \(z_0\in\mathbf D^{*F^*}\). By Proposition~\ref{exc:e8-cubic-mixed}, we obtain \(\succeq_c\) for the \(A_2^3\)-series.
\end{proof}

\begin{lemma}[The rational cubic element in the derived Levi]
\label{exc:e8-cubic-actual-lift}
In {\rm Proposition~\ref{exc:e8-cubic}}, put \(\mathbf H^*=C_{\mathbf G^*}(y)\) and
\(\mathbf D^*=[\mathbf H^*,\mathbf H^*]\). The marked cubic part \(z_0\) belongs to
\(\mathbf D^{*F^*}\). Divide the primal weight by \(\kappa_y|_T\). It then inflates from the adjoint \(E_6\)-quotient.
\end{lemma}
\begin{proof}
Put \(\mathbf T_D^*=\mathbf T^*\cap\mathbf D^*\) and let \(\bar z_0\) be the image of \(z_0\) in the adjoint quotient of \(\mathbf H^*\). By \citeby[Theorem~4.5 and Table~III]{BonnafeQuasi}, the isolated class of type \(A_2^3\) has representative \(\omega_4^\vee(\zeta_3)\) in the adjoint torus, where \(\zeta_3\) has order \(3\). By \citeby[(10.23)]{FeitMS}, the Cartan matrix takes \((2,3,4,6,4,2)\) to \(e_4\). Hence, \(\omega_4^\vee=2\alpha_1^\vee+3\alpha_2^\vee+4\alpha_3^\vee+6\alpha_4^\vee+4\alpha_5^\vee+2\alpha_6^\vee\) belongs to the coroot lattice. Since \(\mathbf D^*\) is simply connected, Weyl transport on \(\mathbf T_D^*\) gives a lift \(t\) of order \(3\) of \(\bar z_0\).

The marked torus has exponent dividing
\(q^2+\delta q+1\). Since \(z_0\) has order three,
\(\delta q\equiv1\pmod3\).
Write \(\delta a\) for its normalized mark.
Rationality of \(z_0\) then gives \(a(z_0)=z_0\),
so \(a\) gives \(a(R)=R\).
On the derived \(6\)-space, \(a\) has no eigenvalue \(1\).
A cycle of arms would give \(0\ne v\) in one arm and fixed vector \(v+av+a^2v\).
Thus, \(a\) fixes each arm setwise. On \(A_2\), its diagram image has order dividing \(2\) and \(3\). Hence, it is trivial. Since \(R\) spans,
\(a\in W(R)\) there. Every reflection in \(W(R)\) fixes
\(t\), since the roots of \(R\) take value \(1\) at \(t\).
Thus, \(F^*(t)=t^{\delta q}=t\).

Next, we put \(c=z_0t^{-1}\in Z(\mathbf H^*)^{F^*}[3]\).
The Levi roots span a saturated \(E_8\)-sublattice. Its connected centre has polynomial \(\Phi_d\), giving \(|Z(\mathbf H^*)^{F^*}|=q^2+\delta q+1\).
Thus, writing \(\delta q=1+3b\) gives \(3(1+3b+3b^2)\),
with \(3\)-part \(3\). On \(Z(\mathbf D^*)\), the Weyl part is trivial, giving
\(\delta q\). Thus, every element of \(Z(\mathbf D^*)\)
is rational. Since \(Z(\mathbf D^*)\le Z(\mathbf H^*)\),
\(Z(\mathbf H^*)^{F^*}[3]=Z(\mathbf D^*)^{F^*}\).
In particular, \(z_0=tc\in\mathbf D^{*F^*}\).
On the primal side let
\(\pi:\mathbf H\to\mathbf D=\mathbf H/Z(\mathbf H)\)
and \(\overline{\mathbf T}=\pi(\mathbf T)\).
The same lattice argument gives connected \(Z(\mathbf H)\).
By \citeby[Proposition~23.2]{MalleTesterman}, \(T/Z(\mathbf H)^F\simeq\overline{\mathbf T}^{F}\).
The dual torus inclusion has image \(\mathbf T_D^*\).
As \(z_0\in\mathbf T_D^{*F^*}\), torus duality gives
\(\theta_{z_0}=\bar\theta_{z_0}\circ\pi\) on \(T\).
Also, the central element \(y\) gives \(\kappa_y\) on
\(\mathbf H^F\), with \(\theta_s=(\kappa_y|_T)\theta_{z_0}\).
Thus, \(\theta_s(\kappa_y|_T)^{-1}\) inflates from \(\overline{\mathbf T}^{F}\).
\end{proof}

\begin{proposition}[The mixed cubic series on the Sylow normalizer]
\label{exc:e8-cubic-mixed}
For non-Levi \(C(s)\) in {\rm Proposition~\ref{exc:e8-cubic}}, we write \(s=yz_0\) with \(1\ne y\) of \(3'\)-order. The \(27\) ordered partition triples give \(\succeq_c\) on \(\mathcal E(G,s)\) and the \(\theta_s\)-orbit in \(M=\N_G(P)\).
\end{proposition}
\begin{proof}
Next, write \(\mathbf H^*=C_{\mathbf G^*}(y)\), with dual
\(\mathbf H\) and quotient
\(\pi:\mathbf H\to\mathbf D=\mathbf H/Z(\mathbf H)\).
Next, we put \(H=\mathbf H^F,\ D=\mathbf D^F\),
\(\overline{\mathbf T}=\pi(\mathbf T)\), and \(L=\N_H(\mathbf T)\).
By \citeby[Proposition~23.2]{MalleTesterman}, the connected kernel gives \(H\twoheadrightarrow D\), also on \(T\) and \(L\). Lemma~\ref{exc:e8-cubic-actual-lift} puts \(z_0\) in the
dual image. By \citeby[Theorem~4.1(6)]{SVJordan}, inflation \(\mathcal E(D,z_0)\to\mathcal E(H,z_0)\) fixes Jordan labels. Dually,
\(\mathbf H^*=\mathbf D^* Z(\mathbf H^*)\), so
\(C_{\mathbf H^*}(z_0)=C_{\mathbf D^*}(z_0)Z(\mathbf H^*)\).
Both have the adjoint quotient of \(C_{\mathbf D^*}(z_0)\). Central isotypy matches unipotents. Thus, \(\pi\) gives bijective inflation with \((\xi\circ\pi)(1)=\xi(1)\).
Locally \(\theta_{z_0}\) inflates from \(\overline{\mathbf T}^F\).
Each weight is trivial on \(Z(\mathbf H)^F\). Thus, inflation is bijective. Lemma~\ref{exc:e8-cubic-actual-lift} shows \(a\) acts on each arm by a \(3\)-cycle by Proposition~\ref{exc:six-third-arms-local}. The sign is \(\delta\). The affine rotation normalizes \(\mathbf T\), cycles arms and centrally translates \(z_0\). The longest element restores \(z_0^{-1}\). Lang gives rational corrections on \(\mathbf T\). The lifts fix each \(\lambda\vdash3\). Each arm partitions \(3\) of degrees \(1,q(q+\delta),q^3\), prime to \(\ell\). Since \(P^*\le T^*\), the index is prime to \(\ell\). In \(D\), relative inertia \(C_3^3\) gives \(27\) linear labels. Match by Proposition~\ref{exc:six-third-arms-local}.

Let \(D_0\) be the connected cover image. Take \(\nu\) of \(\Irr(D/D_0)\cong C_3\). The \(\nu\)-twist rotates the labels in \(C_3^3\) for both sets. By Proposition~\ref{exc:six-third-arms-local} and \citeby[proof of Proposition~10.9, Steps~4 and~7]{FeitMS}, \(\gamma\) reflects the labels. On the labels, \(\phi\) acts as \(\gamma\) when \(r\equiv-1\bmod3\) and fixes them when \(r\equiv1\bmod3\). On \(\nu\), \(\phi\) acts by exponent \(r\bmod3\). Take pinned \(E\) from Proposition~\ref{exc:six-third-arms-local}. Its generators
satisfy \(\phi^f=\gamma^t\) and \(\gamma^2=[\gamma,\phi]=1\),
with \(t=0\) in split type and \(t=1\) in twisted type.
Since \(\delta q\equiv1\pmod3\), the twisted case has
\(r\equiv-1\pmod3\) and odd \(f\).
If \(q=2\), the exponent divides \(\Phi_6(2)=3\), contradicting \(1\ne y\) of \(3'\)-order. Let \(E_0\) be the sign kernel. At \(v^{-1}\), the extension is from Proposition~\ref{exc:six-third-arms-local}. All \(27\) base labels
have values in \(\Q(\zeta_3)\), fixed by \(\mathcal H_\ell\)
since \(\ell\equiv1\bmod3\).

On \(E\)-fixed words apply Propositions~\ref{exc:six-third-arms-local} and~\ref{exc:six-third-arms-all} above \(D_0\). Distinct-letter orbit representatives extend over \(E_0\) by those proofs. The map \(de\mapsto\nu(d)\) extends \(\nu\) on
\(D\rtimes E_0\) and is fixed by \(\mathcal H_\ell\).
Twist both sides by \(\nu^j\), on both sides. Moved words have \(E_0\). Specifically, there are \(3\) constant, \(18\) repeated-letter and \(6\) distinct-letter words. Transport pairs with \(\mathcal H_\ell\)-invariance.

Put
\(R_D=N_D(\overline{\mathbf T}),\;
 \mathcal U_D=D\rtimes E,\;
 \mathcal U'_D=N_{\mathcal U_D}(\overline{\mathbf T})\).
The adjoint group \(D\) is centreless, so \(\mathcal U_D\)
acts faithfully by automorphisms on \(D\).
Given a corresponding adjoint pair
\(\rho\in\mathcal E(D,z_0)\), \(\eta\in\Irr(R_D)\),
take models \(U,V\) on
\(A_\rho=(\mathcal U_D)_\rho,\;
       A_\eta=(\mathcal U'_D)_\eta\).
These models are \(\mathcal H_\ell\)-fixed before restriction to \(D_0\).
The image \(\bar P=\pi(P)\) is Sylow in \(D\).
By Lemma~\ref{exc:six-third-mark}, the torus calculation survives \(3\)-primary isogenies since \(\ell\ge7\).
Thus, \(N_D(\bar P)=R_D\). Equivariance and Sylow conjugacy
give \(A_\rho=D A_\eta,\ D\cap A_\eta=R_D\), and
\(A_\rho/D\simeq A_\eta/R_D\).

Let \(E_G\) be the ambient pinned field group.
\(\mathcal N_H=N_{G\rtimes E_G}(\mathbf H)\).
Next, inflate to \(\rho_H=\rho\circ\pi,\ \eta_L=\eta\circ(\pi|_L)\).
Set \(\beta=\kappa_y\rho_H,\ \beta_L=(\kappa_y|_L)\eta_L\).
The adjoint action gives \(\alpha:\mathcal N_H\to\mathcal U_D\),
including inner, graph and field actions.
\(h\in H\), \(\alpha(h)=\operatorname{Int}(\pi(h))\).
The rational surjections give \(\alpha(H)=D\) and
\(\alpha(L)=R_D\), including rational diagonal cosets.
Put \(B=(\mathcal N_H)_\beta\), \(B_P=N_B(P)\).
Next, let \(A_0\) be the projected joint stabilizer of \(\beta\) and \(C_0=N_{A_0}(P)\).
Since \((\chi^a)^\sigma=(\chi^\sigma)^a\),
\(B\lhd A_0\). By Sylow conjugacy in \(H\), \(A_0=HC_0,\ H\cap C_0=L,\ B\cap C_0=B_P\).
An ordinary stabilizer element of \(\beta\) fixes the central \(3'\)-element \(y\). Hence, it fixes \(\kappa_y\) and \(\rho_H\)
separately. Thus, \(\alpha(B)\le A_\rho\) and
\(\alpha(B_P)\le A_\eta\). Again \(B=HB_P\) and
\(H\cap B_P=L=N_H(P)\). The pullbacks \(U\circ\alpha\)
and \(V\circ\alpha\) extend \(\rho_H,\eta_L\) on \(B,B_P\).
Both have \(B/H\simeq B_P/L\to A_\rho/D\simeq A_\eta/R_D\).
Also \(C_B(H)\le B_P\) and \(\alpha(C_B(H))=1\), giving
untwisted centralizer scalars \(1\).
For \((a,\sigma)\) in the joint stabilizer of \(\beta\), we have that the class of \(y\) returns, so \(\kappa_y^{a\sigma}=\kappa_y\).
Because the untwisted \(\rho_H\) is \(\mathcal H_\ell\)-fixed,
\(\alpha(a)\) fixes \(\rho\) ordinarily. Correct \(a\) by
\(H\) to normalize \(P\). Now \(a\) normalizes \(B_P\) and
\(\alpha(a)\in A_\eta\). Conjugation and powers pass through \(\alpha\) under pullback, including inner powers. Thus, \(\alpha(a)\) and \(\sigma\) fix the untwisted source, giving corrections \(1\). Both factor sets are \(1\).

Conversely, a local marked return of \(\beta_L\)
fixes \(\theta_y\) jointly, since it is the \(3'\)-part
of every weight of \(\beta_L|_T\). Thus, \(\kappa_y\) returns. The return on \(\eta_L\) follows by division by \(\kappa_y\). Its coefficient
part fixes \(\eta_L\), so the induced automorphism fixes
\(\eta\) and so \(\rho\) by equivariance and injectivity. Hence, \(\beta\) returns.
Thus, \(C_0\) is the local projected joint stabilizer. \(B_P\) is ordinary inertia. Also, \(C_{A_0}(H)=C_B(H)\) lies in \(\ker\alpha\).

If \(B/H=B_P/L\), choose common lifts \(b_j\in B_P\), with \(b_1=1\). Restore \(\kappa_y,\kappa_y|_L\) by Lemma~\ref{exc:central-section-twist}. Thus, the twist gives \(c_{\kappa_y}\) and equal corrections and scalars. If \(b=b_j\) has \(|j|=m\) and \(b^m=h\in L\), then \(\alpha(b)^m=\alpha(h)\), with twist factor \(\kappa_y(h)^{-1}\).
Thus, the two source triples over \(A_0,C_0\) satisfy
\(\succeq_c\).
Since \(y\in\langle s\rangle\) is characteristic in \(s\),
\(C_{\mathbf G^*}(s)\le\mathbf H^*\). At fixed \(y\),
ambient rational conjugacy is conjugacy in \(H^*\).
The Weyl stabilizer of \(s\) lies in that of \(y\), the
image of \(L\). Thus, Clifford induction from \(L\) is
irreducible and injective at fixed \(y\). Both indices
are prime to \(\ell\). Correct a joint return first at \(y\). Sylow conjugacy in \(C(s)\) aligns corrections modulo \(W_y\). Their ambiguity is inner by \(H\) and \(L\), respectively. A source stabilizer admits \(H^*\)-correction to centralize \(s\), giving trivial coset. Proposition~\ref{exc:e8-negative-transport} takes \(y\) the \(3'\)-part. By Proposition~\ref{exc:split-field-levi} on \(G\) and Clifford induction to \(M\), the twists coincide.
\end{proof}

\hypertarget{work-E8T14}{}
\begin{proposition}\label{exc:e8-cubic-extensions}
At isolated \(|s|=3\) in {\rm Proposition~\ref{exc:e8-cubic}}, the rational factors give \(\succeq_c\) as in {\rm Definition~\ref{def:inductive}}, with \(3\) conjugate pairs from \(E_6\) cuspidals.
\end{proposition}
\begin{proof}
First, take \(K\) dual to \(\Cen(z)\) and put
\(H=\Cen_{W(E_6)}(c_6^4)\times C_3\).
Both factors have sign \(\delta\). The element \(-1\) restores \(z^{-1}\), and opposition fixes labels by \citeby[proof of Proposition~12.8, Steps~2--3]{FeitMS}. Thus, \(F_r\) fixes labels with values in \(\Q(\zeta_3)\).
Only the \(E_6\) cuspidal pair gives nonreal labels.
Put \(M=N_G(T)\) and \(I=M_{\theta_z}\).
The preimage of \(H\) in \(M\) lies in \(K\), since
the Weyl lifts and kernel \(T\) lie there. Then, \(I/T=H\)
and \(\kappa_z|_I\) extends \(\theta_z\).
Fix the primal mark \(w=\delta a\) from
Proposition~\ref{exc:e8-cubic}. The component \(c_6^4\)
is regular of order \(3\), with a regular eigenvector of
\(c_6\). Its centralizer is the relative \(3\)-torus group in \(E_6\).
By \citeby[Lemma~4.3]{RSST}, the conductors divide \(6\).
Changing signs stabilizes this group. Include \(C_3\), giving \(\eta\in\Irr(H)\) valued in
\(\Q(\zeta_3)\). The \(d\)-torus correspondence in \citeby[Cor.~4.7, \S4.4]{RSST} gives these labels since
\(|H|=6\cdot9\cdot12\cdot3\) is prime to \(\ell\) and \(T\) contains the Sylow subgroup. Take \(\dot w\) over \(\F_r\), and set
\(F=\operatorname{Int}(\dot w)F_q\). On \(G=\mathbf G^F\),
the marked field \(\Phi\) satisfies \(\Phi^f=\dot w^{-1}\)
in the automorphism group. Put \(e=0\) if \(r\equiv1\bmod3\),
and \(e=1\) otherwise. By Lang choose \(h\in M\) over
\((-1)^e\). Then, \(v=h\Phi\) fixes \(\theta_z\) and
\(\kappa_z\) by duality. Since \((-1)^e\) is Weyl-central,
\(v\) acts trivially on \(I/T\). The element \(v^f\in I\)
has Weyl image \((-1)^{ef}w^{-1}=a^{-1}\), because
\((-1)^{ef}\equiv r^f\equiv\delta\bmod3\).
Take only the Weyl image of \(h\Phi(h)\cdots\Phi^{f-1}(h)\). On a model of \(\eta\), \(a^{-1}\) acts by
\(\beta_\eta\in\mu_3\). Also \(\kappa_z(v^f)\in\mu_3\)
since \(|z|=3\). Give \(v\) an \(f\)-th root of each
scalar in \(\mu_{3f_3}\). This is possible since the
\(f\)-th powers give \(\mu_3\).
If \(d\in\{3,6\}\), the relation
\(\operatorname{ord}_\ell(r)/\gcd(\operatorname{ord}_\ell(r),f)=d\)
gives \(3f_3\mid\ell-1\). Thus, both scalars are fixed by \(\mathcal H_\ell\) with the given powers. Tensor extends \(\kappa_z|_I\,\operatorname{Inf}_H^I\eta\)
to \(\langle I,v\rangle\). Induction to \(\langle M,v\rangle\)
gives an invariant extension irreducible on \(M\) by Clifford theory. Real labels are \(\Q\)-valued in \(\Q(\zeta_3)\). Apply \citeby[Lemma~2.1]{NTRationalClasses} on \(E_{2'}\), covering odd \(f\) and twisted type.
Now let \(n=f_2>1\) and \(q_0=r^{f/n}\). The form is
split and \(q\) is square. Its real source
\(\kappa_z\rho\) is on a torus or Levi \(L\) with
split \(D_4\), by \citeby[Proposition~12.6, Case~2, and Table~12.3]{FeitMS}.
\(\rho=1\) or inflated cuspidal. Its eigenvalue matches \(E_6\). Its order divides \(d=3\) by \citeby[proof of Theorem~8.5]{RSST}. Since \(\rho\) is real, its eigenvalue lies in \(\{1,-1\}\). Hence, it is \(1\).
By \citeby[Proposition~7.3]{RSST}, the adjoint \(D_4\)-extension with
\(f\)-th root \(1\) for \(F_r\) is fixed by \(\mathcal H_\ell\).
Thus, its restriction remains fixed for \(F_{q_0}=F_r^{f/n}\). Corrections fix powers in \(L\rtimes\langle F_{q_0}\rangle\).

If \(q_0\equiv1\bmod3\), extend \(\kappa_z\) trivially on \(F_{q_0}\) and apply \citeby[Proposition~4.9(i),(ii)]{FeitMS}. If \(q_0\equiv-1\bmod3\), take the prime-field Tits
representative \(h_0\) of \(w_0w_{0,L}\) and
\(v_0=h_0F_{q_0}\) from \citeby[proof of Proposition~12.6]{FeitMS}. It fixes
\(\kappa_z\), since both operations invert \(z\).
On the \(D_4\) quotient \(h_0\) is inner as both elements give \(-1\). Thus, \(v_0\) maps to the field overgroup of \(D_4\). Compose along this map. The power \(v_0^n=h_0^n\) is toral \(2\)-torsion, \(\kappa_z(v_0^n)=1\). Next, extend by \(\kappa_z(v_0)=1\). Take reflection generators of \citeby[proof of Proposition~12.6, Case~2]{FeitMS}. At square \(q\), \citeby[Proposition~4.16(ii)]{FeitMS} gives rationality. Each constituent inherits twist \(1\).
By Hall restriction, twist on \(E\). \hypertarget{work-E8T15}{} For nonreal labels, take an \(E_6\)-Levi \(K_0\). Next, take the source \(\lambda=\kappa_z(\tau-\bar\tau)\), with \(\tau\)
a nonreal cuspidal. Proper Levis of \(K_0\) have real unipotents \citebyparen[\S13.9]{ExcCarter}. Restrictions of \(\tau,\bar\tau\) agree, so \(\lambda\) restricts to zero.
On the perpendicular \(A_2\), the root automorphism group is \(\langle W(A_2),-1\rangle\). The pointwise stabilizer is \(W(E_6)\). Thus, the normalizer quotient is \(\Aut(A_2)\). The stabilizer of \(z\) is \(W(A_2)\), fixing unipotent labels.

On a nontrivial \(3\)-part take \(n=f_3\), \(q_0=r^{f/n}\)
and sign \(\delta\) on both spaces. The signed \(q_0\)-map
fixes \(z\), with the chosen \(n\)-th power. At \(2\)-part take \(n=f_2\) in split
type and \(q_0=r^{f/n}\). Choose a Coxeter rotation \(c\) on
the plane. Choose \(jn\equiv1\bmod3\) and sign \(\delta_0\)
with \(\delta_0q_0\equiv1\bmod3\). Next, take marks \(\delta_0c^j\)
on the plane and \(\delta_0\) on \(E_6\).
Their \(n\)-th powers give \(c\) and split \(E_6\).

Let \(F_0\) lift the primal \(q_0\)-mark with its dual. Next, put \(F=F_0^n\). The ambient lift differs by \(\mathbf T\). By Lang, correct in \(\mathbf T\) while stabilizing \(\mathbf K_0,\mathbf T^*\). On \(G=\mathbf G^F\),
the image \(u\) of \(F_0\) has \(u^n=1\) and outer order \(n\).
Since \(F_0^*(z)=z\), we extend \(\kappa_z\) to \(\widehat\kappa_z\) by \(1\) on
\(\langle u\rangle\). Connectedness gives rational conjugacy of \(z\) in both models. The normalizer modulo \(K_0\) is \(W(A_2)\) for
the first model and \(\langle c\rangle\) for the second.

Next, put \(D=R_{K_0}^G(\lambda)\). Proper intersections contribute \(0\). Normalizer cosets contribute \(\|\lambda\|^2=2\), giving squared norms \(12,6\).
A rational lift of \(-1\) corrects inversion of \(z\) and fixes cuspidals by opposition. Hence, \(\bar D=-D\).
The three nonreal pairs contribute coefficients \(m_i,-m_i\). Thus, \(\sum_{i=1}^3m_i^2=6\)
or \(3\). Their absolute values are \(2,1,1\) on the
\(3\)-part and \(1,1,1\) on the \(2\)-part, all prime
to \(n\).

Next, we put \(\mathbf J=\mathbf K_0/Z(\mathbf K_0)\) and
\(J=\mathbf J^F\). The Levi roots extend to an \(E_8\)-lattice basis. Thus, the centre of \(\mathbf K_0\) is connected. By \citeby[Proposition~23.2]{MalleTesterman}, \(K_0\to J\) is onto. Cuspidals inflate from \(J\). On \(\mathbf J\), Lang conjugates \(F_0\)
to \(\gamma_0F_{q_0}\) for a pinned diagram operation
\(\gamma_0\), and also conjugates \(F=F_0^n\).
Put \(b=1\) in split type and \(b=2\) in twisted type.
In twisted type \(n\) is odd. Thus, \(B=F_0^b\)
generates the same group as \(u\) on \(J\), with \(B^n=F^b\).

For \(\rho=\tau,\bar\tau\), choose a torus character
\(R_{w_1}\) with coefficient \(\pm1\) at \(\rho\), by
\citeby[proofs of Props.~2.4, 2.7]{SpinDuMa}. In split type take \(w_1\) Coxeter and diagram-fixed. Otherwise, take \(B=F_0^2\), trivial on the Weyl group. Thus, \(B\) acts on \(X(w_1)\) in both cases. By \citeby[Lemma~4.11 and the paragraph following its proof]{FeitMS}, the \(F^b\)-eigenvalues at \(\rho\) have form \(\mu=\omega_\rho q^j\), \(j\in\mathbb Z\).
Split \(E_6\) has integral exponents. In twisted type \(b=2\).
By \citeby[\S2.1 and proofs of Props.~2.4, 2.7]{SpinDuMa}, \(\omega_\rho\in\mu_3\setminus\{1\}\).
Choose \(\xi^n=\omega_\rho\) in \(\mu_3\) if \(n=f_2\), or in \(\mu_{3f_3}\) if \(n=f_3\).
Since \(3f_3\mid\ell-1\), each \(\mu\) has the root \(\xi q_0^j\in\Q_\ell\).
Corollary~\ref{red:dl-field-eigenvalue} gives the invariant
extension of \(\rho\) over \(\langle u^b\rangle\).
Inflate to \(K_0\), since \(\langle u^2\rangle=\langle u\rangle\)
when twisted. Multiply the difference by \(\widehat\kappa_z\). This gives the \(\mathcal H_\ell\)-fixed virtual extension \(\widehat\lambda\) on
\(K_0\rtimes\langle u\rangle\).

Apply Lemma~\ref{red:torus-field-extension} to \(F_0,n\), with \(\gamma=1\), \(A=1\) and source \(\widehat\lambda\).
Its radical-independence hypothesis follows from \citeby[Theorem~3.3.8]{GeckMalle} and \citeby[Theorem~3.8(4)]{ExcBMMackey}: \(\mathcal F\) cycles \(n>1\) factors, including when \(q_0=2\).
It gives an \(\mathcal H_\ell\)-fixed virtual character \(\Xi\) on \(G\rtimes\langle u\rangle\) with \(\Xi|_G=D\).
The Mackey norm on \(G\) is covered by
\citeby[Thm.~3.8(3)]{ExcBMMackey}, since \(q=q_0^n>2\).
Lemma~\ref{red:cyclic-coprime-extension} with coefficients
\(m_i\) gives the extensions on the \(2\)- and \(3\)-parts.
On \(E_{6'}\), \citeby[Lemma~3.2]{FeitMS} gives unique extensions over \(\Q(\zeta_3)\), since \(|E_{6'}|\) is prime to \(6\). By \citeby[Corollary~6.17]{IsaacsCT}, these determine the extensions over \(E\).
Thus, \(\mathcal H_\ell\) fixes them. Pullbacks give \(\succeq_c\) by Corollary~\ref{exc:projective}, with common centralizer scalars \(1\).
\end{proof}

\subsectionanchor{exc:e8-split-scalar}
\hypertarget{work-E8T16}{}
For either scalar mark \(\delta=\pm1\) and \(\ell>7\) dividing \(q-\delta\),
the torus \(\mathbf T\) of order polynomial \((q-\delta)^8\) contains \(P\in\Syl_\ell(G)\) in \(T\).
By \citeby[Proposition~5.13]{SpinMa}, \(P[\ell]\) determines \(\mathbf T\), so \(\N_G(P)=\N_G(\mathbf T)\).
By \citeby[Lemma~2.20(1)]{EnguehardMichel}, \(W\) acts faithfully on \(P[\ell]\).
Thus, \(\Cen_G(P)=T\) and \(\N_G(P)=\N_G(T)\).
For Levi centralizers choose twist \(\kappa_s\)
as in Section~\ref{exc:e8-double}. This includes
\(\gcd(|s|,30)=1\).
\hypertarget{work-scalar-tits-sign}{}
Choose common Weyl generators for \(\delta=\pm1\). Next, let \(T_\delta\) be the torus marked by \(1\) or \(w_0=-1\), with rational algebraic normalizer \(N_\delta\). The positive simple lifts \(n_i\)
and the points \(h_i=\alpha_i^\vee(-1)\) are rational for both \(\delta\). Also, the longest braid gives
\(n_0n_i=n_i n_0\) for the positive lift \(n_0\) of \(w_0\).
Together with \(T_\delta\) the \(n_i\) generate \(N_\delta\).
Adjointness makes the coroot half-sum \(\rho^\vee\) a cocharacter. If \(\theta\in\Irr(T_\delta)\)
let \(e_\theta\) be its weight idempotent in \(K[T_\delta]\),
where \(K=\Q^{\rm ab}\), and put
\[
 c_\theta=\sqrt{\theta(\rho^\vee(-1))},\;
 d_i(\theta)=\sqrt{\theta(h_i)},\;
 b_i(\theta)=d_i(\theta)c_\theta/c_{s_i\theta},
 \; \sqrt{1}=1,\;\sqrt{-1}=i .
\]
The identity \(s_i\rho^\vee=\rho^\vee-\alpha_i^\vee\) gives
\(b_i(\theta)\in\{1,-1\}\) and
\(b_i(s_i\theta)b_i(\theta)=\theta(h_i)\).
Define \(B_i e_\theta=b_i(\theta)n_i e_\theta\).
Then \(B_i^2=1\). In a reduced expression for \(w\) the
\(c\)-factors telescope, while the \(d_i\)-product runs over coroots inverted by \(w\). Thus, the \(B_i\) satisfy braid and act on \(T_\delta\) by \(s_i\), giving the isomorphism
\phantomsection\label{eq:scalar-tits-sign}
\(K[T_\delta\rtimes W]\ \xrightarrow{\ \sim\ }\ K[N_\delta], \; t\longmapsto t,\; s_i\longmapsto B_i .\)
Indeed, the images of \(w e_\theta\) are nonzero multiples of
\(n_w e_\theta\), a basis. In particular, if \(m_\theta\) counts
the positive coroots \(\beta^\vee\) with
\(\theta(\beta^\vee(-1))=-1\), then
\(B_{w_0} e_\theta=\epsilon_\theta n_0 e_\theta,\;
 \epsilon_\theta=i^{m_\theta}\in\{1,-1\}\).
\(c_{\theta^{-1}}=c_\theta\), and \(m_\theta\) is even by the coroot sum \(2\rho^\vee\). Since opposite coroots agree at \(-1\), \(m_\theta\) is invariant on \(W\)-orbits of \(\theta|_{T_\delta[2]}\).

\hypertarget{work-E8T18}{}
\begin{proposition}\label{exc:e8-split-algebra}
For every \(f\) and every odd \(\ell\mid q-1\), the monodromic Hecke algebra on \(G\) gives a principal-series correspondence to \(N=\N_G(T)\), with mixed twist equivariance. On \(\ell'\)-characters it is bijective, and \(N\) is admissible.
\end{proposition}
\begin{proof}
The construction in Theorem~\ref{exc:split-pinned-triple} applies to
\(G=E_8(q)\): its rank-one relations and based root-subsystem
isomorphisms do not depend on the rank, and there is no diagram
or diagonal outer action in this type.
With \(B=TU\), \(K=\Q^{\rm ab}\) and
\(e=|U|^{-1}\sum_{u\in U}u\), it gives
\(\Theta:K[N]\xrightarrow{\sim}eK[G]e\), with \(\Theta(t)=te\).
Here the semisimple centralizers are connected, so
\(W_\theta=W(R_\theta)\); the corner maps are
\(\phi_{\theta,\sqrt q}^{-1}\phi_{\theta,1}\), with based
transporters unchanged. Pinned fields preserve these maps, and
\(\HH\) fixes \(\sqrt q\) because \(q\equiv1\pmod\ell\).
Thus, Proposition~\ref{exc:e7-graded-restriction} transfers projective
extensions on every field inertia group with the same factors,
coefficient functions and centralizing scalars.

For a principal-series module \(V_\chi\), the multiplicity of a weight
\(\theta\) in \(V_\chi^U\) is its relative Weyl degree \(m\).
Since \(\Theta\) fixes the torus idempotents, the local partner has
\(\psi(1)=[W:W_\theta]m\), as in
\citeby[Formula~(2)]{SF}.
By \citeby[Theorem~6.2]{SF}, these labels give all \(\ell'\)-characters
on both sides, with admissible \(N\), also for \(\ell=3,5,7\).
The Sylow corrections and the pullback in
Theorem~\ref{exc:split-pinned-triple} give \(\succeq_c\) on the full
mixed stabilizers.
\end{proof}

\subsectionanchor{exc:e8-negative}
\hypertarget{work-E8T19}{}
\begin{proposition}\label{exc:e8-negative-weights}
Assume \(\ell\mid q+1\) is odd and \(M=\N_G(\mathbf T)\) for the
torus marked by \(w_0=-1\). The equivariant \(\ell'\)-bijection is indexed by \(W\)-orbits of
\((s,\eta),\; s\in\mathbf T^{*F^*},\;
       \ell\nmid[W:W_s],\; \eta\in\Irr_{\ell'}(W_s)\).
This includes Weyl primes and \(\ell\mid|s|\).
\end{proposition}
\begin{proof}
The scalar mark centralizes \(W\) and each \(W_s\). The minimal Levi is \(\mathbf T\) with source \(1_T\). The Sylow \(\Phi_2\)-torus order formula gives \(\Syl_\ell\)-subgroups in both normalizers. The factor \((q+1)^8\) reduces the index
condition to \(\ell\nmid[W:W_s]\). Apply \citeby[\S4.4, proof of Theorem~B]{RSST} for relative degrees. By \citeby[Thm.~5.14]{SpinMa}, \(M\) is admissible and contains \(\N_G(P)\). Take \(K\) from the primal subsystem dual to \(C_{\mathbf G^*}(s)\).
Connectedness gives \(\N_K(T)=M_{\theta_s}\).
The central character \(\kappa_s\) restricts to \(\theta_s\),
and the local label is
\(\operatorname{Ind}_{\N_K(T)}^M(\kappa_s\eta)\).
Central duality makes \(\kappa_s\) joint-equivariant. Globally, take unipotent \(d\)-series of \(C_{\mathbf G^*}(s)\) by \citeby[Prop.~4.6 and Cor.~4.7]{RSST}.
\end{proof}

\hypertarget{work-E8T20}{}
\begin{proposition}\label{exc:e8-negative-local}
Each local \(\psi\) in {\rm Proposition~\ref{exc:e8-negative-weights}} extends to marked inertia \(\mathcal A_\psi\) with joint invariance.
\end{proposition}
\begin{proof}
First, write \(q=r^f\), \(T=\mathbf T^{F'}\) and
\(\mathcal A=\N_{G\rtimes\langle F_r\rangle}(\mathbf T)\).
In \(F'=\operatorname{Int}(n_0)F_q\), the positive lift
\(n_0\) of \(w_0=-1\) satisfies \(n_0\,n_i=n_i\,n_0\) by the longest braid. Its square \((2\rho^\vee)(-1)\) is central and so \(1\) in \(E_8\).
Thus, the Tits group \(V\) is \(F'\)-fixed and \(M=TV\)
maps onto \(W\) with kernel \(T\). The marked \(\Phi\)
fixes \(V\), acts by the \(r\)-power on \(T\), and has
\(\Phi^f=n_0^{-1}\) in \(\mathcal A\) by Proposition~\ref{exc:e8-four-mixed}. Next, put \(D=\langle V,\Phi\rangle\), we get \(\mathcal A=TD\)
and \(D\cap T=V\cap T\), a \(2\)-group.
Given a local label \(\psi\) over \(s\), we put
\(I=M_{\theta_s}\), \(Y=\mathcal A_\psi\) and \(h=|Y/M|\).
The group \(W_s=I/T\) has rational characters.
Complex conjugation gives \(\kappa_s\mapsto \kappa_{s^{-1}}\).
The lift \(n_0\) returns the latter and centralizes \(W_s\).
By Proposition~\ref{exc:e8-negative-weights}, \(\bar\psi=\psi\). At odd \(h\), apply \citeby[Lemma~2.1]{NTRationalClasses} on \(Y\) for the invariant real extension.

If \(2\mid h\), \(2\mid f\). The torus exponent is
\(q+1\), odd for \(r=2\). If \(2\nmid r\), \(q\equiv1\bmod8\),
so \((q+1)_2=2\). Thus, \(s=ty\) with \(t^2=1\) and
\(|y|\) odd. Because \(\operatorname{ord}_\ell(r^f)=2\),
the order formula gives \(2f_2\mid\ell-1\).
Thus, \(\mathcal H_\ell\) fixes \(\mu_{2f_2}\).
On \(\mathcal A_{\theta_y}=TD_{\theta_y}\), put
\(\lambda_y(xd)=\theta_y(x)\), with \(x\in T\),
\(d\in D_{\theta_y}\). This is well defined since
\(\theta_y|_{D\cap T}=1\), and multiplicative by
\(D_{\theta_y}\)-invariance. The formula is equivariant for \(\sigma\) and \(D\)-transport, while \(T\)
acts by inner conjugation. Put \(I_t=M_{\theta_t}\).
Both \(\Phi,n_0\) fix \(\theta_t\), so
\(\mathcal A_{\theta_t}=I_t\langle\Phi\rangle\).
By Proposition~\ref{exc:e8-negative-weights}, we obtain the
\(\Phi\)-fixed character \(\kappa_t|_{I_t}\), of order
at most \(2\). Choose \(b\in\mu_{2f_2}\) with
\(b^f=\kappa_t(n_0^{-1})\). Then
\(\lambda_t(m\Phi^j)=\kappa_t(m)b^j\) extends \(\theta_t\)
by the field relation. At
\(\theta_s\), the geometric part fixes \(\theta_t\),
since coefficients fix signs. It fixes \(\lambda_t\)
by conjugation in \(\mathcal A_{\theta_t}\), and coefficients
fix its values. Thus, \(\lambda_s=(\lambda_t\lambda_y)
|_{\mathcal A_{\theta_s}}\) is joint-invariant. This gives unique \(\eta\in\Irr(W_s)\) with
\(\psi=\operatorname{Ind}_I^M
             \bigl(\lambda_s|_I\,\operatorname{Inf}_{W_s}^I\eta\bigr)\).
Next, put \(C=\N_W(\langle\theta_s\rangle)\). Chamber correction gives \(C=W_s\rtimes C^+\), with \(C^+\) permuting the simple roots of \(W_s\). On \(\langle\theta_s\rangle\), the kernel is \(W_s\), so \(C^+\) is abelian. The representation of \(W_s\) with character \(\eta\)
has a rational model extending to \(C_\eta=W_s\rtimes(C^+)_\eta\).
On each factor \(R_i\), diagram action is abelian. Given \(A,E_6\), take the longest element. Also, in \(D_n\), the extension group is \(W(B_n)\), split over \(\Q\). Diagram transpositions in \(D_4\) are conjugate. For \(C_3\) on \(D_4\), \citeby[Corollary~2.2]{NTRationalClasses} gives a rational extension. Its multiplicity \(1\) in induction gives a model of \(W(D_4)\rtimes C_3\). A trivial diagram acts by \(1\). Transport each model along its \((C^+)_\eta\)-orbit by tensor permutation. Choose model \(\widetilde\rho\) of \(C_\eta\).

Next, put \(L=(\mathcal A_{\theta_s})_\eta\). The field \(\Phi\)
acts trivially on \(W\) and powers the weights, so
\(m\Phi^j\in L\) implies \(mT\in C_\eta\).
The element \(w_0^{-1}\in Z(C_\eta)\) acts in
\(\widetilde\rho\) by \(c\in\{1,-1\}\).
Next, we choose \(a\in\mu_{2f_2}\) with \(a^f=c\). The map
\(m\Phi^j\mapsto a^j\widetilde\rho(mT)\) is a representation
of \(L\): the Weyl coordinates multiply, and
\(\Phi^{j+f}=n_0^{-1}\Phi^j\) gives the scalar \(c\).
Now, tensor with \(\lambda_s|_L\) and induce to \(Y\).
Correct ordinary returns by \(M\) to fix
\(\theta_s\), after which it fixes \(\eta\). Thus,
\(Y=ML\). Since \(L\cap M=I\), the restriction to \(M\)
is \(\psi\).
At a joint return of \(\psi\), the same \(M\)-correction
returns \(\theta_s\). The corrected Weyl coordinate lies
in \(C\) and fixes \(\eta\), since \(\lambda_s\) is invariant and \(\eta\) rational. Thus, conjugation is inner on \(C_\eta\). Field exponents stay fixed before
\(\Phi^f=n_0^{-1}\), while coefficients fix \(a\) and \(\eta\). Thus, induction on \(Y\) is invariant.
\end{proof}

\hypertarget{work-E8T21}{}
\begin{proposition}\label{exc:e8-negative-global}
On the negative mark, \(\chi\) extends for type \(A\), isolated involutions and real \(\chi\) at odd inertia \(D\). Proper Levi series give \(\succeq_c\). This covers odd \(f\).
\end{proposition}
\begin{proof}
Write \(q=r^f\), \(E=\langle F_r\rangle\), \(C=C_{\mathbf G^*}(s)\),
and let \(J_s\) be Jordan decomposition on \(\mathcal E(G,s)\).
Next, we fix an eligible character \(\chi\) and write \(D=E_\chi\).
The local extension at \(s\) follows from Proposition~\ref{exc:e8-negative-local}.
Suppose \(C_{\rm der}\) has type \(A\).
The mark \(-1\) acts by opposition on each \(C_i\).
By the proof of \citeby[Proposition~12.19]{FeitMS}, type \(A\) unipotents \(\rho_i\) are rational and uniform.
Thus, \(\rho\) is rational and uniform on \(C^{F^*}\) by central isotypy.
Conjugation inverts \(s\). Next, a rational \(-1\)-lift returns it. Opposition on \(\mathfrak S_m\) is inner. Thus, \(J_s\) fixes partitions and gives
\(\bar\chi=\chi\) \citebyparen[Thm.~5.1]{SVJordan}. The linear \(J_s\) matches \(R_T^G(\theta_s)\) with \(R_{T^*}^{C^{F^*}}(1)\) up to sign \citebyparen[Thm.~4.1(1)]{SVJordan}. Uniformity of \(J_s(\chi)\) gives uniformity of \(\chi\), also for toral \(C\).

If \(2\nmid|D|\), then \citeby[Lemma~2.1]{NTRationalClasses} gives an extension of \(\chi\) to \(G\rtimes D\).
Uniqueness gives joint invariance. At even \(|D|\) with real uniform \(\chi\), set \(j=F_r^{f/2}\in D\).
Then, \(\chi^j=\bar\chi\), and
\citeby[Thm.~3.1.3(ii)]{ExcKaw} gives
\(\langle\chi,\operatorname{Ind}_{G^j}^G1\rangle=1\).
Since \(D\) centralizes \(j\), apply \citeby[proof of Lemma~3.12]{FeitMS}
to the trivial character on \(G^j\rtimes D\).
The unique constituent above \(\chi\) is fixed by the joint stabilizer on \(G\rtimes D\). At involution \(s=t\), \citeby[\(E_8(q)\)]{Luebeck23} gives the two split types \(D_8,E_7A_1\). Since both centralizers are split over \(\F_r\), take \(t\) in split \(2\)-torsion. Locally put \(w_0=-1\) on \(\mathbf T\). The Weyl indices are \(135\) and \(120\), respectively. Thus, Proposition~\ref{exc:e8-negative-weights} excludes \(\ell=3,5\). The Jordan multiplier is \([G^*:C^{F^*}]_{r'}\), and
\(2f_2\mid\ell-1\) since \(\operatorname{ord}_\ell(r^f)=2\).
In type \(D_8\), we apply Proposition~\ref{exc:e8-eight} on \(\lambda=\varepsilon_t\rho\). The global root lies in \(\mu_{2f_2}\subset\Q_\ell\), giving twists \(1\) by \citeby[Proposition~7.3]{RSST} and \citeby[Proposition~4.9(i),(ii)]{FeitMS}, including multiplicities \(>1\).

In type \(E_7A_1\), \citeby[proof of Lemma~12.4]{FeitMS} gives a parabolic \(P=LU\)
and a quadratic character \(\varepsilon_t\) of \(L\).
For the unipotent source \(\rho_L\), that proof gives
\(\operatorname{Ind}_{P}^{G}(\varepsilon_t\rho_L)=\chi_{\rho,0}+\chi_{\rho,1}\)
with \(\chi_{\rho,1}(1)=q\chi_{\rho,0}(1)\).
The Levi \(L\) maps onto the split adjoint group \(J=(\mathbf L/\Z(\mathbf L))^F\) of type \(E_7\). The Levi roots extend to an \(E_8\)-basis, so \(\Z(\mathbf L)\) is connected. By \citeby[Proposition~23.2]{MalleTesterman}, \(\rho_L\) is inflated from \(\rho\in\Irr(J)\).
The common degree factor is \([G^*:C^{F^*}]_{r'}\rho(1)\). Thus, \(\ell\nmid\rho(1)\).

On \(J\), \(F_r\) acts by Frobenius, and \(\mathcal H_\ell\) fixes \(\rho\) by \citeby[Corollary~4.7]{RSST}.
At \(d=2\), the eigenvalues lie in \(\{\pm1,\pm\sqrt{-q}\}\).
By \citeby[Lemma~8.1(a)--(b)]{RSST}, they have \(f\)-th roots in \(\Q_\ell\).
Then, \citeby[Theorem~7.5]{RSST} gives an \(\mathcal H_\ell\)-fixed extension to \(J\rtimes E\).
Inflate to \(L\rtimes E\), tensor with the extension of \(\varepsilon_t\) trivial on \(E\), and inflate to \(P\rtimes E\).
By \citeby[proof of Lemma~12.4]{FeitMS}, this parabolic extension gives \(\widehat\chi_{\rho,i}\) on \(G\rtimes E\) fixed by \(\mathcal H_\ell\).
On \(M\), apply Proposition~\ref{exc:e8-negative-local} at \(|t|=2\). Next, at other proper centralizers for \(d=2\), only \(E_7\) may have nonreal unipotents \citebyparen[proof of Prop.~4.6 and Table~4.1]{RSST}. On \(W\), opposition fixes labels by \citeby[Prop.~4.6 and Cor.~4.7]{RSST}. A rational \(-1\) returns \(s^{-1}\) and fixes each factor. Thus, \(\chi\) is real. On odd \(D\), apply \citeby[Lemma~2.1]{NTRationalClasses}. A remaining \(E_7\) fills rank \(7\). By the simply laced list, \(E_7\) is a Levi with twist \(\kappa_s\) at weight \(\theta_s\)
with inertia \(\N_K(T)\). If \(\ell>7\) apply Proposition~\ref{exc:e8-proper-levi-factors}. At \(\ell=3,5,7\), we apply Proposition~\ref{exc:e8-small-scalar-levi} by \citeby[\S4.4]{RSST}. If \(s=1\), apply \citeby[Thm.~D]{RSST}.
\end{proof}

\hypertarget{work-E8T22}{}
\begin{proposition}\label{exc:e8-negative-last}
Outside {\rm Proposition~\ref{exc:e8-negative-global}}, \(r\) is odd, field inertia order \(h\) is even, and \(\ell>7\). Next, write \(s=ty\), with \(|t|=2\) and \(1\ne y\) of \(6'\)-order. Projected sign ranks are \(2,4\) in a \(D_6\)-Levi with centre dimension \(2\). If \(k=f/h\), \(h\equiv2\bmod4\) and \(|y|\mid r^{2k}+1\). The generator correction acts with order \(4\) centrally, with diagram involution on \(D_6\) modulo \(W(D_6)\).
\end{proposition}
\begin{proof}
At \(\ell=5\), the product of Coxeter rotations in
\(A_4^2\) is elliptic of order \(5\). Since \(5\nmid[W:W_s]\),
some conjugate \(w\) lies in \(W_s\). Hence, the rank is full, and \(1+w+\cdots+w^4=0\) gives \(s^5=1\).
Thus, \(s=1\) or the isolated \(A_4^2\), by Proposition~\ref{exc:e8-negative-global}. At even inertia, \(f\) is even. Thus, \(3\nmid q+1\)
and \((q+1)_2\le2\). Also \(7\nmid q+1\), since
\(-1\) is a nonsquare modulo \(7\). Among odd Weyl
primes only \(5\) can occur, already treated.
Write \(s=ty\), with \(t^2=1\) and \(y\) of odd order.
If \(y\ne1\) has full rank, its type is \(A_4^2\) by \citeby[Table~12.2]{FeitMS}. Otherwise, take its closure \(\mathbf K^*\). Each adjoint projection of \(y\) has full rank and order dividing \(2,3\) or \(4\). Since
\(\gcd(|y|,6)=1\), these projections are trivial.
Thus, \(K^*=\Cen(y)\). At isolated \(A_4^2\), the centralizer of \(t\) has type \(A\) factors by coordinate differences.
The cases \(s=1\), pure involutions, Levis and type \(A\)
products are covered. Also \(t=1\) in characteristic \(2\).
The remaining case has odd characteristic, \(t,y\ne1\)
and \(K^*\) proper Levi, with \(C(s)\) non-Levi and
a non-\(A\) component.

\hypertarget{work-E8T23}{}
Let \(h\) be the even inertia order and \(k=f/h\).
A Weyl correction of \(y^{r^k}\) normalizes \(K^*\).
Its simple roots extend to an \(E_8\)-basis, giving connected centre. In dimension \(1\), \(y^{r^k}=y^{\pm1}\). Even \(h\) would
imply \(y^q=y\), whereas the mark gives \(y^q=y^{-1}\).
Since \(|y|>1\) is odd, rank is \(\le6\).
In type \(A\), both eigenspaces give a Levi. In \(D_n\), its
special orthogonal lift squares to \(-I\) or \(I\).
At \(-I\), the centralizer is general linear. At \(I\), it has type \(D_aD_b\) with \(a+b=n\).
A non-Levi requires \(a,b\ge2\), and a non-\(A\)
block requires \(\max(a,b)\ge4\). Since \(n\le6\),
this gives \(n=6\) and \(\{a,b\}=\{2,4\}\).
Two non-\(A\) ambient factors require rank at least \(8\).
In type \(E_6\), a proper closure has classical rank \(\le5\). At rank \(6\), an involution \(t\) has a unique lift of order \(2\) through \(C_3\). By \citeby[proof of Proposition~10.8, Step~1]{FeitMS}, its isolated centralizer has type \(A_5A_1\). Nested Levi cocharacters combine. Only \(D_6\) remains.

Next, take \(D_6=\{\pm e_i\pm e_j:1\le i<j\le6\}\) in \(E_8\). For generic \(v\in\langle e_7,e_8\rangle\), the roots perpendicular to \(v\) form \(D_6\). The arm lengths \(1,2,4\) give one standard \(D_6\), of arms \(1,1,3\).
The plane has roots \(\pm e_7\pm e_8\), and its
pointwise stabilizer is \(W(D_6)\).
The normalizer acts on \(\langle e_7,e_8\rangle\) by signed permutations. Each extends to \(W(D_8)\) by even sign parity. Next, choose \(w\) with \(w(y)=y^{r^k}\). Its action on \(y\)
factors through the plane group, since
\(y\in Z(\mathbf K^*)^\circ\). If the image of \(w\)
had order at most \(2\), then \(y^{r^{2k}}=y\) and
\(y^q=y\), a contradiction. The order is \(4\) and square \(-I\), so \(y^{r^{2k}}=y^{-1}\).
With \(w^h(y)=y^q=y^{-1}\), this gives \(h\equiv2\bmod4\).
An order-\(4\) plane permutation changes one sign. In \(W(D_8)\), its lift changes odd signs among \(1,\ldots,6\), and induces the diagram involution of \(D_6\). Lifts differ by \(W(D_6)\).
\end{proof}


Let \(\mathbf T\) have the negative scalar mark, let
\(\ell>7\) divide \(q+1\), and let \(P\) be its rational
\(\ell\)-part. Next, we write \(G=E_8(q)\), \(M=\N_G(P)\). In Proposition~\ref{exc:e8-negative-last}, fix the odd part \(y\ne1\) and take \(\mathbf K\) dual to
\(\mathbf K^*=\Cen_{\mathbf G^*}(y)\). Next, we write \(K=\mathbf K^F\),
\(L=\N_K(P)\), and \(T=\mathbf T^F\). On the dual torus let
\(\mathcal U_y\) be the union of the rational \(K^*\)-classes
of the lifts \(t'y\) of the projected involution. The lifts \(t'\) include the allowed central translates of \(2\)-power order. Elements stabilizing \(\mathcal U_y\) jointly may move \(t'\).

\begin{lemma}[The common correction coset]\label{exc:e8-odd-corrector}
An element of the joint stabilizer of \(\mathcal U_y\) admits correction to \(y\). The correcting Weyl coset modulo \(W_y=W(\mathbf K^*,\mathbf T^*)\) is unique. With ordinary part fixing \(P\), corrections differ by \(K\) globally and \(L\) locally. At fixed \(y\), signed induction from \(K\) is injective. Induction from \(L\) is irreducible and injective at fixed \(y\) on weight orbits.
\end{lemma}
\begin{proof}
With mark \(-1\), \citeby[Proposition~25.3(a)]{MalleTesterman} gives \(\N_G(\mathbf T)/T=W\).
The mark gives \(P[\ell]=T[\ell]\). In unimodular \(E_8\), root primitivity gives nontrivial restrictions. Thus,
\(C_G(P)=T\) and \(M=\N_G(\mathbf T)\).
The same calculation on \(\mathbf K\) gives
\(L=\N_K(\mathbf T)\). Both local groups have kernel \(T\)
and Weyl images \(W,W_y\). By connectedness of \(C(y)\), \(W_y=\operatorname{Stab}_W(y)\).
A coefficient operation powers \(T^*\) by a unit. Field transport moves \(T^*\) within its rational class. Thus, \(s\mapsto y\) is equivariant. For \((a,\sigma)\) in the joint stabilizer, align in \(T^*\) and restore \(P\) in its centralizer via \(W\). Corrections of \(y\) differ by \(W_y\) on the target. Lifts differ by \(L\).
In \(G^*\), stabilizers of \(y\) lie in \(K^*\). A series stabilizer admits \(K^*\)-correction to fix \(t'y\). The corrected element lies in
\(C_{\mathbf G^*}(t'y)\le\mathbf K^*\), since \(y\) is a
power of \(t'y\). The coset is trivial.

At fixed \(y\), conjugacy in \(G^*\) equals conjugacy in \(K^*\). The inclusion
\(C_{\mathbf G^*}(t'y)\le\mathbf K^*\) gives signed irreducibles \citebyparen[Theorem~3.3.22]{GeckMalle}. Distinct \(K\)-series have disjoint images. Given \(\theta_{t'y}\), inertia in \(M\) has Weyl image
\(W_{t'y}\le W_y\), so lies in \(L\).
Clifford transitivity \citeby{Clifford1937} gives irreducible
induction from \(L\) to \(M\). Equal inductions have
\(M\)-conjugate weights. At fixed \(y\), their weight conjugator lies in \(L\).
The Clifford correspondent then recovers the \(L\)-label.
The local index \([M:L]=[W:W_y]\) is prime to \(\ell\),
and \([G:K]\) is prime to \(\ell\) since \(P\le K\).
\end{proof}

\begin{proposition}[The two inductions on a returned source]
\label{exc:e8-negative-transport}
Suppose the bijection on \(K,L\) matches the indicated unions over \(\mathcal U_y\) and gives \(\succeq_c\) on the induced inertias. Then \(K\) and ordinary induction from \(L\) give \(\succeq_c\) over the transported union, at \(M=\N_G(P)\).
\end{proposition}
\begin{proof}
Take the twisted source pair \(\beta,\nu\) on \(K,L\).
Next, put \(\chi=\epsilon_{\mathbf G}\epsilon_{\mathbf K}
R_{\mathbf K}^{\mathbf G}(\beta)\) and
\(\psi=\operatorname{Ind}_L^M\nu\). In the inner-field group, let \(A\) be the inertia of \(\chi\)
and \(B\le A\) the Levi normalizer fixing \(\beta\).
By Lemma~\ref{exc:e8-odd-corrector}, \(A=GB\): correct
the action at \(y\), then apply injectivity at fixed \(y\).
The relative-coset calculation gives \(G\cap B=K\),
since \(K\) acts by inner conjugation on \(\beta\).
Put \(B_P=\N_B(P)\). By Sylow conjugacy in \(K\), \(B=KB_P\). Hence, \(\N_A(P)=MB_P\), since \(gb\)
with \(b\in B_P\) normalizes \(P\) exactly when \(g\in M\).
Thus, \(B_P/L=B/K=A/G\).
Include the coefficient stabilizer. At fixed \(y\), Lemma~\ref{exc:e8-odd-corrector} recovers \(\nu\) from \(\psi\). Equivariance matches inertias. In Proposition~\ref{exc:split-field-levi} put
\(\widetilde{\mathbf G}=\mathbf G\).
By Corollary~\ref{exc:canonical-field-inertia}, \(y\) determines the Levi canonically, with \(C_{\mathbf G^*}(t'y)\le\mathbf K^*\) throughout. Lang conjugates \(\mathbf T,\mathbf K\) to the split model. In \(F'=\operatorname{Int}(n_0)F_q\)
the marked field power is \(\operatorname{Int}(n_0^{-1})\) at exponent \(f\). Its conjugate is \(x\phi\). In the field product, \((\operatorname{Int}(\widehat x)\tau)^f\) conjugates by the fixed tuple for \(x\phi(x)\cdots\phi^{f-1}(x)\). Also, the lift at \(y\) is the same.

Put \(J=B/K\). The proposition gives invariant \(X\) on \(A\times_J B\). If the lower model
\(P_\beta\) on \(V_\beta\) has factor \(c\) on \(J\),
\(V_\chi=(X\otimes V_\beta)^K\) has factor \(c\) by Corollary~\ref{exc:projective}. Its corrections match \(P_\beta\). The geometric part may move \(y\), restored by coefficients.
Induce \(P_\nu\) from \(B_P\) to
\(MB_P=\N_A(P)\) in the \(c\)-twisted algebra. Lemma~\ref{exc:e8-odd-corrector} gives irreducible \(\psi\) on \(M\).
Conjugation and coefficient transport act on \(P_\nu,c\). For a scalar function \(c_1\) on \(J\), we have \(\operatorname{Ind}(c_1P_\nu)=c_1\operatorname{Ind}(P_\nu)\) because \(M\) contains coset representatives. Thus, \(P_\nu,P_\beta\) have the same functions on \(J\).
The diagonal \(C_B(K)\) acts trivially on the variety. In \(P_\nu\), its scalar is constant on induced \(M\)-blocks. Thus, pullback matches scalars.
\end{proof}

\begin{corollary}[When the marked centralizer itself is a Levi]
\label{exc:e8-toral-central-transfer}
Let \(\mathbf T\) be an \(E_8\)-mark with
\(C_G(P)=T\) and \(M=\N_G(P)=\N_G(\mathbf T)\), and \(P\le T\). Assume the dual identities. Let \(s\in\mathbf T^{*F^*}\)
have full centralizer a proper Levi \(\mathbf K^*\).
Assume unipotent \(\succeq_c\) on \(K\) for induced inertias, with local \(\ell'\)-labels over \(1_T\) on \(\N_K(\mathbf T)\). Then the central twist gives \(\succeq_c\) on \(\mathcal E(G,s)\) and its weight orbit in \(M\). If \(\mathbf K=\mathbf T\), we have that both sources are \(\theta_s\).
\end{corollary}
\begin{proof}
Put \(w\) for the torus mark and \(W_{\rm rat}=C_W(w)\).
The rational group on \(\mathbf T\) in \(K\) is \(W_{\rm rat}\cap W(\mathbf K^*,\mathbf T^*)\) by \citeby[Proposition~25.3(a)]{MalleTesterman} and rational duality. Since \(C_{\mathbf G^*}(s)=\mathbf K^*\), this is \((W_{\rm rat})_s\).
Thus, \(N_K(\mathbf T)\) is the inertia of \(\theta_s\). It equals \(\N_K(P)\) by the hypotheses
on \(G\). The central linear character \(\kappa_s\) of \(K\)
restricts to \(\theta_s\). Lemma~\ref{exc:central-section-twist} gives the twisted comparison over \(\theta_s\), before induction to \(M\). The inverse twist on inertia is \(\kappa_s^{-1}|_{\N_K(\mathbf T)}\).

Next, apply Lemma~\ref{exc:e8-odd-corrector} and Proposition~\ref{exc:e8-negative-transport} with \(s\). Sylow correction gives one \((W_{\rm rat})_s\)-coset in \(W_{\rm rat}\). Series stabilizers have trivial coset since \(C_{\mathbf G^*}(s)=\mathbf K^*\). These steps at \(s\) are those at \(y\). Form the field product in pinned \(\mathbf G\). Also, its position stabilizer acts in \(K\), and marked transport fixes its \(f\)-th power. Also, both parabolics admit \(s\)-returns. Apply Lemma~\ref{exc:e7-radical} to \(s\).
Contraction and twisted induction give \(\succeq_c\). At \(K=T\), the unipotent source is \(1_T\). Local inertia is exactly \(T\).
This gives \(\epsilon_{\mathbf G}\epsilon_{\mathbf T}
R_{\mathbf T}^{\mathbf G}(\theta_s)\) on \(G\) and
\(\operatorname{Ind}_T^M\theta_s\) on \(M\).
\end{proof}

\begin{proposition}[Unipotent sources on the factors of a proper Levi]
\label{exc:e8-proper-levi-factors}
In {\rm Corollary~\ref{exc:e8-toral-central-transfer}}, assume \(\ell>5\), \(\ell\nmid |W_{\rm rat}|\), and mark eigenvalues of order
\(d=\operatorname{ord}_\ell(q).\)
For a proper Levi \(C_{\mathbf G^*}(s)=\mathbf K^*\), the whole eligible series gives \(\succeq_c\), including permutations of rational \(K\)-factors.
\end{proposition}
\begin{proof}
First, we set \(\pi:\mathbf K\to\mathbf J=\mathbf K/Z(\mathbf K)\)
and \(\overline{\mathbf T}=\pi(\mathbf T)\).
The simple roots of \(\mathbf K\) extend to an \(E_8\)-basis. Thus, \(Z(\mathbf K)\) is connected. By \citeby[Proposition~23.2]{MalleTesterman}, \(\pi\) gives surjections onto \(J=\mathbf J^F\) and \(\overline{\mathbf T}^F\).
Since \(\pi^{-1}(\overline{\mathbf T})=\mathbf T\), it
also gives \(L=\N_K(\mathbf T)\to\N_J(\overline{\mathbf T})\)
onto. Central isotypy gives inflation from \(J\). Labels over \(1_T\) factor through \(L/T\). Thus, we obtain the quotient \(L/T\simeq\N_J(\overline{\mathbf T})/\overline{\mathbf T}^F\).
Write \(J=\prod_i J_i\) over simple-factor \(F\)-orbits. At length \(m_i\), projection onto \(\mathbf J_0\) gives
\(J_i\simeq\mathbf J_0^{F^{m_i}}\), over \(q^{m_i}\).
On the projected torus \(\overline{\mathbf T}_i\), the mark is \(w^{m_i}\). Its eigenvalue order is
\(d_i=d/\gcd(d,m_i)=\operatorname{ord}_\ell(q^{m_i})\).
Thus, \(\overline{\mathbf T}_i\) is a self-centralizing Sylow \(d_i\)-torus, with minimal Levi source \(1\). Next, we apply \citeby[\S8, proof of Theorem~D]{RSST} on simply laced \(J_i\) with field and diagram operations.
Write \(\xi_i,\eta_i\) for paired eligible labels on
\(J_i,L_i=\N_{J_i}(\overline{\mathbf T}_i)\).

Identical models follow from Sylow \(d_i\)-torus conjugacy. Now, put \(A_i=J_iE_i\),
where \(E_i\) acts by field and diagram operations. \(A'_i=\N_{A_i}(\overline{\mathbf T}_i)\).
The extensions from \citeby[proof of Theorem~D]{RSST} give tensor \(U_{\xi_i}\) on
\((A_i)_{\xi_i}\times_{A_i/J_i}(A'_i)_{\eta_i}\),
extending \(\xi_i\boxtimes\eta_i^\vee\).
On the stabilizer the twists cancel. Choose \(U_{\xi_i}\) on one label per orbit under
\(A'_i\times\mathcal H_\ell\), then transport equivariantly under \(A'_i\times\mathcal H_\ell\). Inner changes conjugate. Inflate products to \(\tau,\eta\). Next, for the ordinary
inertia \(B\) of \(\kappa_s\tau\) in
Corollary~\ref{exc:e8-toral-central-transfer}, set
\(B_P=\N_B(P)\) and \(\Delta=B\times_{B/K}B_P\).
Each element of \(B\) fixes \(\kappa_s\) by duality and the unipotent label \(\tau\). Thus, \(B=KB_P\) and \(K\cap B_P=L\).
Both entries of \(\Delta\) permute factors alike. On \(\Delta_i\), the actions on \(J_i\) differ by conjugation from \(K\). The second normalizes \(\overline{\mathbf T}_i\). Next, compose \(U_{\xi_i}\) with the projection from \(\Delta_i\).

Tensor-induce each orbit to \(\Delta\).
Next, we choose \(h_j\) carrying position \(i\) to \(j\).
An element \(b\in\Delta\) acts on factors by \(j\mapsto bj\) with \(h_{bj}^{-1}bh_j\).
Now, tensor over all orbits. On \(K\times L\)
all positions are fixed, giving \(\tau\boxtimes\eta^\vee\).
Changing \(h_j\) changes bases. Elements corrected to stabilize \(P\) permute positions. Also, the chosen \(U_{\xi_i}\) transports to \(U_{\xi_j}\) at the image position \(j\). Rational permutations stabilize the tensor. Diagonal \(C_B(K)\) fixes positions and centralizes each \(J_i\). Thus, the kernel contains \(C_B(K)\). The quotient \(B/K\) is cyclic. Next, we extend \(\eta\) to \(B_P\) and contract over \(L\) to
obtain an extension of \(\tau\) to \(B\).
Tensor invariance gives equal twists on \(B/K\), with equal diagonal scalars. Twist by \(\kappa_s\) by Lemma~\ref{exc:central-section-twist} and Corollary~\ref{exc:e8-toral-central-transfer}. At \(K=T\), both sources are \(\theta_s\).
\end{proof}

\begin{proposition}[Proper Levi series at the negative scalar Weyl primes]
\label{exc:e8-small-scalar-levi}
Let \(\ell\in\{3,5,7\}\) divide \(q+1\). Next, take the negative torus in \(G=E_8(q)\). If \(C_{\mathbf G^*}(s)=\mathbf K^*\) is proper Levi, the \(\ell'\)-characters in \(\mathcal E(G,s)\) give \(\succeq_c\) on
\(M=N_G(\mathbf T).\)
\end{proposition}
\begin{proof}
Take \(K=\mathbf K^F\) and \(L=N_K(\mathbf T)\).
By Proposition~\ref{exc:e8-negative-weights},
\(L=M_{\theta_s}\) and the index condition is
\(\ell\nmid[W(E_8):W(\mathbf K)]\).
By \citeby[\S4.4]{RSST}, the remaining \(\ell'\)-cuts are on unipotents of \(K\) and characters of \(L/T\). Next, choose \(\mathbf K/Z(\mathbf K)\) from Proposition~\ref{exc:e8-proper-levi-factors}. The mark acts by \(-1\) on each factor's torus lattice. The \(2\)-split torus has source \(1\).
By \citeby[\S8, proof of Theorem~D]{RSST}, factor comparisons include \(\ell\) dividing the relative Weyl order.

Let \(A,B\) be ambient and source inertias. Since \(s\) determines \(\mathbf K^*=C(s)\),
Corollary~\ref{exc:canonical-field-inertia} gives \(A=GB\)
and \(G\cap B=K\), also for joint corrections. Put \(B_T=N_B(\mathbf T)\). All tori of this mark in \(\mathbf K\) form one \(K\)-class, invariant under induced operations. Hence,
\(B=KB_T,\ K\cap B_T=L,\ N_A(\mathbf T)=MB_T\).
To obtain \(N_A(\mathbf T)=MB_T\), write \(a=gb\) with \(b\in B_T\).
Joint corrections can lie in \(B_T\) with ambiguity \(L\).

Next, substitute \(B_T\) for \(B_P\) in Proposition~\ref{exc:e8-proper-levi-factors}. The entries over \(B/K\) share outer operations on \(J_i\) and include the inner parts. From \(\Delta_i\), tensor-induce pullbacks. Now, twist by \(\kappa_s\) on the section \(B/K\) via Lemma~\ref{exc:central-section-twist}. Induce with signs to \(G\) by Corollary~\ref{exc:canonical-field-inertia}. Clifford induction from \(L\) gives partners on \(M\). Both extensions have quotient \(B_T/L=B/K\). Induction is equivariant by Proposition~\ref{exc:e8-negative-transport}. Choose \(P\in\operatorname{Syl}_\ell(G)\) in \(M\)
with \(N_G(P)\le M\), as in Proposition~\ref{exc:e8-negative-weights}.
Let \(a\) stabilize \(P\). By rational conjugacy, choose \(g\in G\) with \((ga)(\mathbf T)=\mathbf T\). Since \({}^{ga}P,P\in\Syl_\ell(M)\), we choose \(m\in M\) such that \(mga\) normalizes \(P\). Then, \(mg\in N_G(P)\le M\). Both \(mg,mga\) normalize \(\mathbf T\). Hence, \(a(\mathbf T)=\mathbf T\). Restrict to the Sylow stabilizer \(\Aut(G)_P\) in the inner-field group.
\end{proof}

\begin{lemma}[Two parabolic inductions for the adjoint \(D_6\) series]
\label{exc:e8-adjoint-two-four}
Let \(q=r^f\) be odd with \(2\mid f\) and odd \(\ell\mid q+1\). Next, we let \(J\) be split adjoint \(D_6(q)\), with rational involution \(t\) in its dual \(J^*\), of sign ranks \(2,4\). Each \(\chi\in\mathcal E(J,t)\) has an \(\mathcal H_\ell\)-fixed inertia extension under \(J\) and outer \(\langle F_r,\gamma\rangle\), with equivariant choices.
\end{lemma}
\begin{proof}
Fix an \(\F_r\)-torus in \(\operatorname{Spin}_{12}\), with cocharacter lattice \(D_6\). Next, write \(t=b(-1)\); odd coordinates of \(b\) give negative signs. The shift \(2e_i\) yields the other rational lift. Since \(C(t)\) is connected, classes descend to \(\F_q\) per geometric class. Place ranks \(2,4\) in order. Let \(J_5,J_4\) be Levis on the final \(5,4\) coordinates and full torus. First parabolic \(P_5\) has Levi \(J_5\). In \(J_5\), \(P_4=J_4U\) fixes the second
isotropic line and \(\overline P_4=J_4\overline U\) its opposite. Dually, \(t\) is central in \(\mathbf J_4^*\), and the roots joining positions \(2\) and \(3,\ldots,6\) have value \(-1\). By simple connectedness, \(C_{\mathbf J_5^*}(t)=\mathbf J_4^*\).
On \(J_4\), take \(\beta_4=\kappa_t\tau\), with \(\tau\)
inflated from the adjoint \(D_4\) and \(\kappa_t\) dual to
\(t\). By \citeby[Thm.~3.3.22]{GeckMalle}, induction from \(P_4\)
gives irreducible \(\beta_5\), since the dual centralizer lies in \(\mathbf J_4^*\). Next, induce to \(J\).
In the dual centralizer \(D_2D_4\), the step fixes \(D_4\) with a split torus in \(D_2=A_1^2\).
Each rank-one flag character is \(1+\mathrm{St}\).
Thus, under Jordan decomposition each \(A_1^2\)-label has multiplicity \(1\). Vary \(\tau\) over unipotents to exhaust \(\mathcal E(J,t)\) by central isotypy.

Represent \(\gamma\) by the swap in hyperbolic plane \(6\) for a positive large block, otherwise \(2\). The isometry over \(\F_r\) is fixed by pinned \(F_r\). Together with \(J\), it generates the graph overgroup. As \(b_i\) is even, sign change lies in \(2D_6\), giving \(t^\gamma=t\). The involution normalizes \(J_5,J_4\) and fixes the first parabolic. On \(D_4\), plane \(6\) gives graph action, plane \(2\) trivial action. The character \(\tau\) has an
\(\mathcal H_\ell\)-fixed inertia extension. If \(\gamma\)
fixes \(\tau\), apply Lemma~\ref{spind:six-scalar-field}.
Otherwise, apply \citeby[Theorem~7.5 and proof of Proposition~8.5]{RSST} on adjoint \(D_4\). The Frobenius sign has \(f\)-th root in \(\mu_{2f_2}\), fixed since \(2f_2\mid\ell-1\). Compose with the adjoint \(D_4\) quotient and extend \(\kappa_t\) by \(1\) on split operations. This extends \(\beta_4\) invariantly. For a positive block, \(P_4\) is stable. Induction extends \(\beta_5\) on that inertia. Otherwise, \(\gamma\) exchanges \(P_4,\overline P_4\).
The opposite radicals have order \(q^8\), from the root counts of \(D_5,D_4\).
Let \(\Theta_+=|U|e_U\) with left average \(e_U\).
By Lemma~\ref{exc:six-four-rational-opposites}, \(\gamma\) acts by \(q^{-4}\Theta_+D\), where \(D v(x)=\rho(\gamma)v(\gamma^{-1}(x))\).
Thus, \(\widehat\beta_5^\sigma=\widehat\beta_5\) for \(\sigma\in\mathcal H_\ell\).
Each \(\chi\) determines its \(D_4\)-label. Its inertia fixes \(\beta_5\) and stabilizes \(P_5\).
Since \(|t|=2\) with rational unipotents, Jordan decomposition gives \(\chi^\sigma=\chi\) for \(\sigma\in\mathcal H_\ell\).
By \citeby[Lemma~3.12]{FeitMS}, the multiplicity-\(1\) induction from \(P_5\) gives a fixed extension of \(\chi\).
Hence, conjugate extensions are \(\mathcal H_\ell\)-fixed.
\end{proof}

\hypertarget{work-E8T24}{}
\begin{proposition}\label{exc:e8-negative-descent}
At ranks \(2,4\), the permitted lifts give \(\succeq_c\) on \(\N_G(P)\) of {\rm Proposition~\ref{exc:e8-negative-last}}.
\end{proposition}
\begin{proof}
First, take \(\mathbf K\) dual to \(\mathbf K^*=C_{\mathbf G^*}(y)\).
The mark is \(-1\) on both spaces. Since \(-1\in W(D_6)\), the derived dual group is split
\(\operatorname{Spin}_{12}\), with rational centre of order \(4\).
The connected centre contains it, with \((q+1)^2\) points. Since \(q\) is an odd square, \((q+1)_2=2\). The derived centre exhausts \((Z(\mathbf K^*)^{F^*})_2\).
Next, evaluate its sign vector at \(-1\). With \(2\) or \(4\) ones, it belongs to the \(D_6\) lattice. The scalar mark gives rational \(t_0\). Its ratio \(t/t_0\) is derived-central with order dividing \(2\). Thus, all allowed translates lift. Put
\(\mathbf J=\mathbf K/Z(\mathbf K)\).
All \(t\) lie in \(\mathbf J^*\). By \citeby[Thm.~4.1(6)]{SVJordan}, inflation gives a bijection \(\mathcal E(J,t)\to\mathcal E(K,t)\).
The dual map from \(\mathbf J^*\) matches labels by Proposition~\ref{exc:e8-cubic-mixed}. Saturation makes \(Z(\mathbf K)\) connected.

Take the source inertia \(B\) of Proposition~\ref{exc:e8-negative-transport} and \(D\) of Proposition~\ref{exc:e8-negative-local}. Its intersection
\(D\cap T\) is two-primary, and \(D\cap K\) maps onto
\(W(D_6)\) with kernel \(D\cap T\), since the preimage of \(W(D_6)\) lies in \(K\). The character \(\kappa_y\) is trivial on the \(2\)-kernel and simple lifts of \(W(D_6)\) by odd order. Thus, \(\kappa_y|_{D\cap K}=1\).
The stabilizer \(D_{\theta_y}\) normalizes \(\mathbf K\) and fixes \(\kappa_y\) by duality. Consequently,
\(kd\mapsto\kappa_y(k)\) is an extension on \(KD_{\theta_y}\).
We have \(B\le KD_{\theta_y}\) by Sylow correction in \(K\)
and \(T\le K\). A return corrected at \(T\) has ordinary part in \(TD\). Its \(D\)-part transports powers, with corrections in \(K\) that fix the extension.

Choose \(h,k\) from Proposition~\ref{exc:e8-negative-last}
and marked field \(\Phi\). In \(B\), choose a lift of exponent \(k\) fixing \(P\) and so
\(T=C_G(P)\). Choose \(v=n\Phi^k\) modulo the torus, where \(n\) is a rational Tits lift and \(w=nT\).
On the central plane \(w\) has order \(4\).
Since \(h/2\) is odd, \(v^{h/2}\) induces the graph
involution on \(D_6\) and represents \(F_r^{f/2}\) modulo \(G\).
Its square is \(v^h=n^h n_0^{-1}\), since \(\Phi\)
fixes the Tits lifts and \(\Phi^f=n_0^{-1}\).
The image \(w^h w_0^{-1}\) fixes the plane. Hence, \(w^h w_0^{-1}\in W(D_6)\). Thus, \(v^h\in D\cap K\), with \(\kappa_y\)-value
\(1\), acting on \(J\) by conjugation by its image.

Write \(\beta=\kappa_y\tau_t\). By Lemma~\ref{exc:e8-adjoint-two-four}, compose the \(\tau_t\)-extension with \(B\to\Aut(J)\), including inner corrections. Correct returns at \(y,t\). Since \(\mathcal H_\ell\) fixes \(\tau_t\), its adjoint label returns. Twist by \(\kappa_y\) gives \(\widehat\beta\) with twists \(1\). Contract via Proposition~\ref{exc:e8-negative-transport} with \(\widehat\beta\). Thus, \(\widehat\chi\) has trivial twists on \(G\)-inertia. Proposition~\ref{exc:e8-negative-local} cancels twists on \(M\) for Proposition~\ref{exc:e8-negative-weights}. Inertias coincide. Since \(C_{\Aut(G)}(G)=1\), pullbacks agree on the kernel, giving \(\succeq_c\).
\end{proof}

\begin{theorem}[The \(E_8\) family]\label{exc:e8-family}
For each prime power \(q\) and prime \(\ell\mid |E_8(q)|\), \(\imn(E_8(q),\ell)\) holds.
\end{theorem}
\begin{proof}
First, we put \(q=r^f\). The universal cover is \(G=E_8(q)\).
At \(\ell=r\), \citeby[Theorem~1.3]{RuDef} gives \(\imn(G,\ell)\).
If \(\ell=2\) and \(q\) is odd, apply \citeby[Theorem~A]{RSFlieTwo}.
If \(q=r\) and \(\ell\mid q-1\) is odd, then \(\imn(G,\ell)\)
follows from \citeby[Theorem~6.2 and the paragraph following Theorem~A]{SF}.
Otherwise, put \(d=\operatorname{ord}_\ell(q)\).
The fundamental degrees \(2,8,12,14,18,20,24,30\) give
\(d\in\{1,2,3,4,5,6,7,8,9,10,12,14,15,18,20,24,30\}.\)
At \(d=7,9,14,15,18,20,24,30\), exactly one fundamental degree is divisible by \(d\), and \(d\mid\ell-1\) gives \(\ell\nmid q|W(E_8)|\). Lemma~\ref{red:toral-cyclic-centralizer} gives cyclic \(P\) with \(N_G(P[\ell])=N_G(P)\); Corollary~\ref{red:simple-cyclic-normalizer} applies.

If \(d\in\{5,8,10,12\}\), choose \(N_G(T)\) of Section~\ref{exc:e8-double}. If \(d=12\),
Proposition~\ref{exc:e8-twelve} gives \(\succeq_c\) on the rank-\(2\) Sylow normalizer. At \(d=5,10\), apply
\citeby[Theorem~D]{RSST} for \(1_T\). For proper Levis, Section~\ref{exc:e8-double} gives \(C_G(P)=T\), \(N_G(P)=N_G(\mathbf T)\), their dual identities and \(|W_{\rm rat}|=600\). Since \(\ell\ge11\), Proposition~\ref{exc:e8-proper-levi-factors} and Corollary~\ref{exc:e8-toral-central-transfer} apply. The nontoral adjoint source is \(\operatorname{PGL}_5(q)\) or \(\operatorname{PGU}_5(q)\). Connectedness of \(Z(\mathbf K)\) makes both the full adjoint quotient and its torus-normalizer map surjective, retaining the rational-point cokernel even when \(5\mid q-\delta\), where \(\delta=1,-1\) for \(d=5,10\). The toral source is \(\theta_s\). At \(|s|=5\), apply Proposition~\ref{exc:e8-fivepair}.
If \(d=8\), apply Proposition~\ref{exc:e8-eight}.

If \(d=4\), apply Proposition~\ref{exc:e8-five-normalizer} at
\(\ell=5\), with \(M/T_5=N_B(R)\). If \(\ell>5\),
we apply Proposition~\ref{exc:e8-four-large} on \(N_G(T)\) for Levis and isolated \(s\). Apply Proposition~\ref{exc:e8-four-mixed} for \(A_1^4,D_2D_4,D_3^2\).
At \(d=3,6\), the \(3'\)-part defines Levi by Proposition~\ref{exc:e8-cubic}. Given \(A_2^3\), Proposition~\ref{exc:e8-cubic-mixed} transfers \(27\) ordered pairs from adjoint \(E_6\). Next, for isolated \(E_6A_2\), apply Proposition~\ref{exc:e8-cubic-extensions}. Unipotents on the marked \(T\) apply \citeby[Theorem~D]{RSST}.

If \(d=1\), take \(N_G(T)\) in Proposition~\ref{exc:e8-split-algebra}. At \(d=2\), Proposition~\ref{exc:e8-negative-weights} gives the choices of \(M\) even at \(\ell=3,5,7\). Apply Propositions~\ref{exc:e8-negative-local} and~\ref{exc:e8-negative-global} for \(\succeq_c\). On Levi \(K\), we apply Proposition~\ref{exc:e8-small-scalar-levi} at \(\ell\le7\)
and Proposition~\ref{exc:e8-proper-levi-factors} when \(\ell>7\).
Proposition~\ref{exc:e8-negative-descent} handles Proposition~\ref{exc:e8-negative-last} at \(\ell>7\) and \(M=\N_G(P)\). Take joint orbits of these \(\theta_s\). Next, choose the complement on \(M\).
\end{proof}


\subsection{Tori in \texorpdfstring{\(F_4\) and \(G_2\)}{F4 and G2}}\label{exc:f4tori}

\hypertarget{work-F4T1}{}
\begin{proposition}[Three torus orders in \(F_4(q)\)]\label{exc:f4-three-orders}
Let \(G=F_4(q)\) with \(q=p^f>2\), and let \(\ell\ne p\)
be odd. If \(d=\operatorname{ord}_\ell(q)\in\{1,8,12\}\),
then \(\imn(G,\ell)\) holds.
\end{proposition}
\begin{proof}
At \(d=1\) and \(q=p\), \citeby[Theorem~6.2 and the paragraph following Theorem~A]{SF}
gives \(\imn(G,\ell)\).
At \(d=1\) and \(f>1\), put \(N=\N_G(T)\) for split \(T\).
By \citeby[Theorem~6.2]{SF}, the equivariant \(\ell'\)-bijection
to \(N\) includes \(\ell=3\). Take outer inertia \(D\). The pinned
\(F_p\) fixes \(n_i\) and permutes the Hecke generators
\(qen_ie\). If \(p=2\), the isogeny \(\gamma\), with
\(\gamma^2=F_2\), permutes the \(n_i\) and the subgroups
\(\alpha_i^\vee(\F_q^\times)\). Thus, the condition
\(\theta|_{\alpha_i^\vee(\F_q^\times)}=1\) is transported
with \(i\), and the Tits signs are \(1\).
By \citeby[Corollary~3.3]{SF}, \(\mathcal H_\ell\) fixes \(\sqrt q\).
Thus, the specializations at \(\sqrt q\) and \(1\)
in Proposition~\ref{exc:e8-split-algebra} extend over \(D\),
with matching twists by \(\Irr(D)\).
Since \(Z(G)=1\), the central characters are trivial.
At \(d\in\{8,12\}\), the degrees \(2,6,8,12\) give multiplicity \(1\) of \(\Phi_d\). Since \(d\mid\ell-1\), \(\ell\nmid |W(F_4)|=2^7 3^2\). By Lemma~\ref{red:toral-cyclic-centralizer}, \(P\in\Syl_\ell(G)\) is cyclic and \(\N_G(P[\ell])=\N_G(P)\).
By Corollary~\ref{red:simple-cyclic-normalizer}, \(\imn(G,\ell)\) holds
with \(M=N_G(P)\).
\end{proof}
\hypertarget{work-F4T5}{}
\begin{proposition}\label{exc:f4oddnegative}
At odd \(q\) and \(\ell\mid q+1\), the negative torus normalizer gives \(\imn(F_4(q),\ell)\).
\end{proposition}
\begin{proof}
Take \(M=\N_G(T)\) at the mark \(w_0=-1\), so \(\mathbf T\) is a Sylow \(2\)-torus. By \citeby[Theorem~5.14]{SpinMa}, \(\N_G(P)\le M\) for every odd \(\ell\mid q+1\) when \(P\) is chosen in \(M\). By \citeby[Theorems~7.5 and 7.8]{SpinMa}, the common labels are \(W\)-orbits of \((s,\eta)\), with \(s\in T^*\), \(\ell\nmid[W:W_s]\) and \(\eta\in\Irr_{\ell'}(W_s)\). The scalar mark gives \(W_s=W(R_s)\). Next, apply the
\hyperref[eq:scalar-tits-sign]{isomorphism for \(K[N_\delta]\)}
for \(\delta=-1\), with both root lengths. Adjointness makes \(\rho^\vee\) integral. The positive lift \(n_0\) centralizes the simple representatives and has
\(n_0^2=1\). Thus, over the orbit of \(\theta=\theta_s\),
the marked prime-field lift has \(f\)-th power
\(\epsilon_\theta w_0^{-1}\) in the algebra model.

If \(\eta\in\Irr(W_\theta)\), we choose the rational extension
\(\widetilde\rho\) to \(C_\eta\), with
\(C=N_W(\langle\theta\rangle)\), as in
Proposition~\ref{exc:e8-negative-local}. Diagram stabilizers
on \(B,C\) fix lengths and are trivial, including \(B_2\). Next, permute equal tensor factors.
Let \(c\in\{1,-1\}\) be the scalar of \(w_0^{-1}\) on
\(\widetilde\rho\). Next, we choose \(a\in\mu_{2f_2}\) with
\(a^f=\epsilon_\theta c\). \(2f_2\mid\ell-1\), since
\(\operatorname{ord}_\ell(q)=2\). Extend \(\theta\) by \(1\)
on stabilizing Weyl--field pairs. On \((w,\Phi^j)\)
take \(a^j\widetilde\rho(w)\) for the field relation. At \(\theta\), corrected returns conjugate in \(C_\eta\) and fix \(a\). Thus, local extensions are invariant. In \(\Q^{\rm ab}[T\rtimes W]\) the extension by \(1\)
on \(W_\theta\) gives the map in \citeby[Theorem~B]{RSST} at \(Z(G)=1\). On the \(\theta\)-corner, scalars cancel by Proposition~\ref{exc:g2negative}. If \(s=1\), local labels lie over \(1_T\). Apply \citeby[Theorem D]{RSST} on \(\mathcal E(G,1)\).

Given \(s\ne1\), eligible global labels are real. Indeed, \(-1\) corrects inversion of \(s\), and opposition fixes unipotents in \(A,B,C\). At isolated \(s\), rationality follows from \citeby[proof of Proposition~9.13(i)]{FeitMS}. At odd inertia \(D\), \citeby[Lemma~2.1]{NTRationalClasses} gives invariant real extension on \(G\rtimes D\). At even \(|D|\), type \(A\) gives subfield multiplicity \(1\) by Section~\ref{exc:f4g2}. At even inertia outside\(A\) components, \(q\)
is an odd square, \((q+1)_2=2\), and \(3\nmid q+1\).
Next, write \(s=ty\), with \(t^2=1\) and \(y\) of odd order.
If \(y\ne1\), primes dividing \(|y|\) exceed \(3\). Highest-root coefficients in \(F_4\) and its Levis have primes \(\le3\). The vertex test makes \(\mathbf K^*=C_{\mathbf G^*}(y)\) a Levi. The roots in \(\Delta(\mathbf K^*)\) extend to a basis of \(X(\mathbf T^*)\). Thus, \(Z(\mathbf K^*)\) is connected. In central rank \(1\),
we let \(r\) be the even inertia order and \(k=f/r\).
The Weyl correction of \(F_p^k\) acts on the central line by \(\pm1\). Thus,
\(y^{p^k}=y^{\pm1}\) would give \(y^q=y\), whereas
\(y^q=y^{-1}\). Hence, the semisimple rank is \(\le2\).
In the non-\(A\) case, \(R_s\) is the whole \(B_2\) of \(K^*\),
so \(C_{\mathbf G^*}(s)=\mathbf K^*\).

The simple roots of \(\mathbf K\) extend to a lattice basis. Thus, \(Z(\mathbf K)\) is connected. Put \(\mathbf J=\mathbf K/Z(\mathbf K)\). By \citeby[Proposition~23.2]{MalleTesterman}, \(K/Z(\mathbf K)^F\simeq J=\mathbf J^F\).
The preimage of \(\bar{\mathbf T}\) is \(\mathbf T\), so
\(\N_K(\mathbf T)\) maps onto \(\N_J(\bar{\mathbf T})\).
The adjoint \(B_2\) splits by inner marking. On \(J\), corrections are inner times field on \(B_2\), whose length-stable diagram group is \(1\). Take \(\bar T\) at the negative mark of \(J\). By \citeby[\S4.4]{RSST}, the series at \(s=1\) matches eligible unipotents with \(\Irr(W(B_2))\) over \(1_{\bar T}\). \(\ell\ge5\), so \(\ell\nmid8\). All \(5\) labels are rational and \(F_p\)-fixed. At \(\pm1\),  we choose \(f\)-th roots in \(\mu_{2f_2}\). By \citeby[Theorem~7.5]{RSST}, global extensions are \(\mathcal H_\ell\)-fixed.
Locally inflate from \(W(B_2)\). The marked field centralizes \(W(B_2)\), with \(f\)-th power the longest element \(w_0\). Next, take its scalar in \(\mu_{2f_2}\) with the given \(f\)-th power. Inflate the extensions from \(J\). Then \(P\) contains \(T[\ell]\) and \(\ell\nmid|W(F_4)|\).
Thus, \(\mathbf T=C_{\mathbf G}(P)^\circ\) and \(M=\N_G(P)\).
The Weyl stabilizer of \(s\) is \(W(\mathbf K)\), giving \(L=\N_K(P)=M_{\theta_s}\). Now, on \(K\), take \(\kappa_s\) dual to \(s\). Corrected source returns fix \(\kappa_s\).
Since \(K\lhd B\) and \(P\in\Syl_\ell(K)\), the Frattini argument gives \(B=KB_P\), with \(B_P=\N_B(P)\). \(K\cap B_P=L\). Thus, Lemma~\ref{exc:central-section-twist} gives \(c_{\kappa_s}\) on the common quotient \(B/K\). Transfer by Corollary~\ref{exc:canonical-field-inertia}. Induce from \(L\) and recover its source on the \(\theta_s\)-space. This exhausts the packet over \(\theta_s\). The \(B_2\)-labels are fixed by \(\operatorname{Inn}(J),F_p\) and \(\mathcal H_\ell\), so choices transport. If \(y=1\) and \(s\ne1\), \citeby[proof of Proposition~9.13, Case~1]{FeitMS} gives split torus or \(B_2\) sources over \(\F_p\). Extend the quadratic twist trivially on \(F_p\). On adjoint \(B_2\), the cuspidal eigenvalue \(-1\) has an \(f\)-th root in \(\mu_{2f_2}\subseteq\Q_\ell\). Thus, \citeby[Proposition~7.3]{RSST} gives an extension over \(\Q_\ell\). Inflation and the quadratic twist give \(\widehat\lambda\). By \citeby[Proposition~4.9(i),(ii)]{FeitMS}, \(\widehat\chi\) is fixed by \(\mathcal H_\ell\).
\end{proof}

\hypertarget{work-F4T6}{}
\begin{lemma}[The torus and the \(B_2\) source in characteristic two]
\label{exc:f4-b2-marked-transfer}
Let \(q=2^f>2\), \(d=2,4\) and \(\ell>3\). Suppose \(s\in T^*\) has full centralizer \(\mathbf T^*\) or a \(B_2\)-Levi. For the Levi assume \(\succeq_c\) on marked \(B_2(q)\) for induced actions. Signed induction gives \(\succeq_c\) on \(\mathcal E(G,s)\) and the \(\theta_s\)-orbit in
\(M=\N_G(\mathbf T).\)
In particular, both sources are \(\theta_s\) when \(\mathbf K^*=\mathbf T^*\).
\end{lemma}
\begin{proof}
Put \(\mathbf K^*=C_{\mathbf G^*}(s)\), with dual Levi \(\mathbf K\) containing \(\mathbf T\). Since \(\ell\nmid|W(F_4)|\), the \(\ell\)-part \(P\) of \(T\) is Sylow in \(G\). The marked \(\mathbf T\) is a Sylow \(d\)-torus. By \citeby[proof of Proposition~2.1]{MalleSemisimpleSubnormalisers}, \(M=\N_G(P)\). Put \(L=\N_K(\mathbf T)=\N_K(P)\). By \citeby[Proposition~25.3(a)]{MalleTesterman}, \(L/T\) has dual \(C_W(w)\cap W(\mathbf K^*)=C_W(w)_s\). By \citeby[Lemma~11.6]{ExcBRJordan}, the stabilizer of \(s\) corresponds to the stabilizer of \(\theta_s\). Thus, \(L=M_{\theta_s}\).

For a \(B_2\)-Levi, we put \(H=[\mathbf K,\mathbf K]^F\) and
\(Z=Z^\circ(\mathbf K)^F\). The isogeny's kernel has scheme order \(\le2\). If \(p=2\), it is geometrically bijective and \(F\)-equivariant. Thus, \(K=H\times Z\),
\(H\simeq B_2(q)\) and \(L=\N_H(T_H)\times Z\), where
\(T_H=H\cap T\). The derived mark is
\(-1\) at \(d=2\) and a quarter rotation at \(d=4\).
Hence, \(T_H\) is as in \citeby[Table~5.1]{ExcJohSmall},
with relative group \(D_8\) or \(C_4\), respectively.

Let \(\beta=\kappa_s\nu\), with unipotent \(\nu\) inflated from \(H\). Then, \(\kappa_s|_H=1\)
and \(\kappa_s|_T=\theta_s\). Put \(B=N_\Gamma(\mathbf K)_\beta\)
in Proposition~\ref{exc:f4-exceptional-levi}, and
\(B_P=\N_B(P)\). Since \(P\in\Syl_\ell(K)\), the Frattini argument \citebyparen[Theorem~1.12]{IsaacsFGT} gives \(B=KB_P\), with \(B_P\cap K=L\). Hence, the corrected return in \(B_P\) normalizes \(H,Z,T_H\), including root-length exchanges. On \(Z\), coefficients return the weight. Take the \(H,\N_H(T_H)\) preimages under conjugation on \(H\). Since \(Z(H)=1\),
\(hz\in HZ\) acts by \(h\). Quotient actions agree modulo \(\operatorname{Inn}(H)\).

If \(j\in B/K=B_P/L\), take the same \(b_j\in B_P\), with factor multiplier
\(\kappa_s(b_i b_j b_{ij}^{-1})^{-1}\). At \(b_j\), Lemma~\ref{exc:central-section-twist} matches twists and action on \(Z\).
Proposition~\ref{exc:f4-exceptional-levi} induces with sign to \(G\). Locally induce from
\(L=M_{\theta_s}\) to \(M\). Weight corrections differ by \(L\). Coset representatives permute weights. On the \(\theta_s\)-space, source intertwiners give twists on \(L\). By \citeby[Remark~10.12]{ExcBRJordan}, the global degree multiplier is \([G:K]_{2'}\), prime to \(\ell\) since \(P\le K\). The local multiplier \([M:L]\) divides \(|W|\). The packet is exhausted. When \(\mathbf K=\mathbf T\), we have \(L=T\),
and take \(\theta_s\) on both sides before induction.
\end{proof}

\begin{lemma}[Quadratic weights on the fourth torus in odd characteristic]
\label{exc:f4-fourth-quadratic}
Let \(q=p^f\) be odd and
\(\operatorname{ord}_\ell(q)=4.\)
Take the mark with two negative \(2\)-cycles. Each torus weight \(\theta\) extends to marked inertia, equivariantly under \(\mathcal H_\ell\). Quadratic weights have extensions valued in \(\mu_4\).
\end{lemma}
\begin{proof}
Next, take Torus \(22\) of \citeby[Table~1 and the calculation for Torus~22]{F4GS}. In \(M=TA\), the supplement \(A=\langle
a,b,c\rangle\) has prime-field Tits generators, and
\(V=A\cap T=T[2]=\langle u,v\rangle,\;
   u=h_3,\; v=h_4\).
Indeed, \(T\simeq C_{q^2+1}^2\) and \((q^2+1)_2=2\).
The presentation of \(A/V=C_W(w)\) has relators
\(a^4,\; b^4,\; c^3,\; [a,b],\;
       a^3b^2cb^{-1}c^{-2}\).
In \(A\) their values are \(u,u,1,u,u\).
Also, both \(a,b\) conjugate \((u,v)\) to \((u,uv)\), and
\((u^c,v^c)=(uv,u)\), with \(x^c=c^{-1}xc\).
By \citeby[Section~4, Torus~22]{F4GS}, these relations present \(A\).

Next, write \(\mathbf e=(e_1,e_2,e_3)\) and let \(a,b,c\) act componentwise.
Then, \(a\mathbf e=(ie_1,ie_3,e_2)\), \(b\mathbf e=(ie_1,e_3,ie_2)\), and \(c\mathbf e=(e_2,e_3,e_1)\).
Take \(u=\operatorname{diag}(1,-1,-1)\) and
\(v=\operatorname{diag}(-1,1,-1)\).
They satisfy the relators on generators \(a,b,c\) and conjugations on \(u,v\). Thus, they represent \(A\). The three lines afford nontrivial \(V\)-characters. Each stabilizer acts by \(\mu_4\), extending its \(V\)-character. Monomiality gives equivariance under \(A\).

Keep \(n=h_2n_8n_{16}n_3n_2\) over \(w\).
By
\citeby[calculation for Torus~22]{F4GS}, we have \(ng=gn\) for \(g\in\{a,b,c\}\).
A word in \(a,b,c\) over \(w\) differs from \(n\) by a Tits-kernel element in \(T[2]=V\). Thus, \(n\in A\) fixes all three lines setwise. Since \(c\) permutes them transitively, \(n\) acts by one \(\xi\in\mu_4\). The determinants are \(1\). Hence, \(\xi^3=1\) and \(\xi=1\). The marked field \(U\)
fixes \(A\), with \(U^f=n^{-1}\).
Extend to \(A_0=\langle A,U\rangle\) by \(U\mapsto1\), since the outer order is \(f\).
In particular, \(A_0\cap T=V\).
On \((A_0)_\theta\), choose the line character \(\lambda\)
over \(\theta|_V\), or the trivial character if
\(\theta|_V=1\). The formula
\(\widehat\theta(tk)=\theta(t)\lambda(k)\) on \(T(A_0)_\theta\)
agrees on \(V\) and is multiplicative by \(\theta\)-invariance. Transport permutes the lines. Their \(\mu_4\)-values are fixed by \(\mathcal H_\ell\). Given \(t_0\in T\), the extra factor is \(\theta([k,t_0])=1\) because \(k\) fixes \(\theta\). Thus, transport is equivariant.
\end{proof}

\begin{proposition}\label{exc:f4fourth}
Suppose \(d=4\). Given \(s\ne1\), \(\mathcal E(F_4(q),s)\) has \(\succeq_c\) on \(\N_G(T)\), where \(T\) has two negative \(2\)-cycles.
\end{proposition}
\begin{proof}
The mark \(w\in W(B_4)\) satisfies \(w^2=-1\). Thus, \(\mathbf T\) is a Sylow \(4\)-torus of order polynomial \(\Phi_4^2\) and \(T\) has exponent dividing \(q^2+1\). Since \(4\mid\ell-1\), \(\ell\nmid|W|\) and \(P=T_\ell\in\Syl_\ell(G)\) by the order formula. By \citeby[proof of Proposition~2.1]{MalleSemisimpleSubnormalisers}, \(\N_G(P)=\N_G(T)=\N_G(\mathbf T)\). By \citeby[Proposition~5.11]{SpinMa}, \(\N_{G^*}(T^*)\) controls \(G^*\)-fusion in \(T^*\). The \(w\)-stable span of \(R_s\) has rank \(0,2\) or \(4\).
Since \(3\nmid q^2+1\) and \((q^2+1)_2\le2\), if \(s\ne1\) has full-rank root subsystem, then \(|s|=2\) by \citeby[proof of Proposition~9.13]{FeitMS}. The involution centralizers have types \(B_4\) and \(C_3A_1\) by the same classification.
At \(C_3A_1\), \(w\) cannot stabilize the unique \(A_1\)-line. Thus, the vertex is \(B_4\) and \(q\) is odd.

At rank \(2\), the odd part \(y\) is nontrivial.
By Proposition~\ref{exc:f4oddnegative}, \(C(y)\) is a proper Levi. Its \(w\)-stable system \(R_y\) has rank \(2\). A quarter-turn excludes the \(A_2\) hexagon and an unequal-length \(A_1^2\). Thus, \(R_y=B_2\). Complementary coordinates give another \(B_2\) perpendicularly. After alignment, the \(F_p^k\)-corrector centralizes \(w\) and fixes lengths, with angle in \((\pi/2)\mathbb Z\).
Thus, \(p^{4k}\equiv1\bmod|y|\).
But \(q^2\equiv-1\bmod|y|\) and \(|y|>1\) is odd.
Since \(k\mid f\), the quotient \(f/k\) is odd.
At \(p=2\) and even \(f\), even inertia contains \(\gamma^f\), also excluded.

We have \(R_s=B_2\) or a same-length \(A_1^2\).
These give rotations \(B_s=C_4\) and exchanges \(B_s=C_2\), respectively.
On the genuine \(B_2\)-Levi, \(\kappa_s\) extends \(\theta_s\).
If \(2\nmid p\), we apply Lemma~\ref{exc:f4-fourth-quadratic} and tensor by \(\eta\in\Irr(B_s)\). Field correctors centralize \(B_s\) by the rotation description. If \(p=2\), \(s=y\) and \(R_s=B_2\).
Its corrected exceptional similarity centralizes \(w\).
Next, on \(B_2\), apply \citeby{RSST} at odd \(p\) and
\citeby[Lemma 5.1 and Table 5.1]{ExcJohSmall} for \(p=2\).
Exchanged \(A_1\)'s give \(1,\mathrm{St}\) over \(\F_{q^2}\), matched with \(\Irr(C_2)\). Thus, degree cuts match. For odd \(|D|\), apply \citeby[Lemma~2.1]{NTRationalClasses}. Since \(-1\) corrects inversion of \(s\) by inner opposition on \(B_2\), unipotents are real there, and \(1,\mathrm{St}\) are real on exchanged \(A_1^2\).
Locally take \(\tau\) inverting odd roots and fixing \(\mu_{2^\infty}\). Then \(\tau\) inverts the odd part of \(\theta_s\) and fixes the quadratic part, \(\mu_4\)-scalars and labels of \(B_s\). The element \(-1\) restores the weight and centralizes \(B_s\). Thus, the induced label is \(\tau\)-fixed. On the odd quotient \(D\), \(\tau\) inverts twists on \(\Irr(D)\). Bijective squaring gives the unique extension \(\widehat\psi^\tau=\widehat\psi\). Thus, returns fix it. At rank \(2\), even inertia requires \(p=2\) and odd \(f\).
Specifically, \(s=y\), and the Levi is \(B_2(q)\) times its centre.
By \citeby[Lemma~5.1, Table~5.1 and Theorem~5.4]{ExcJohSmall},
the marked \(B_2(q)\) comparison includes all automorphisms.
It pairs \(1_{T_H}\) with unipotents on \(H\). Lemma~\ref{exc:f4-b2-marked-transfer} transfers the twisted pairs to \(G,M\).
At rank \(0\), both inductions have the source \(\theta_s\).
The unique label has inertia \(T\). Next, apply
Lemma~\ref{exc:f4-b2-marked-transfer} for \(p=2\), and
Corollary~\ref{exc:canonical-field-inertia} with
\(\mathbf K=\mathbf T\) for odd \(p\).

At the \(B_4\) vertex, we have \(4f_2\mid\ell-1\).
Its cycle polynomials are powers of \(X^2+1\). Thus, we obtain two negative \(2\)-cycles.
Thus, the inertia quotient is \(C_4\wr\mathfrak S_2\).
Also, it has \(\ell'\)-order, central \(w\) and values in \(\Q(i)\). Lemma~\ref{exc:f4-fourth-quadratic} extends the weight over \(U\).
Modulo \(T\), \(U\) fixes the quotient and \(U^f=w^{-1}\).
At each quotient label take the \(f\)-th root of the \(w^{-1}\)-scalar in \(\mu_{4f_2}\). Next, tensor and induce to obtain \(\mathcal H_\ell\)-fixed extensions.
By \citeby[\S4.4]{RSST}, global labels are \(d=4\) unipotents of \(B_4\). Take quadratic torus and split \(B_2\)-cuspidal twists over \(\F_p\) by Proposition~\ref{exc:f4oddnegative} and \citeby[proof of Proposition~9.13(i), Case~1]{FeitMS}. Extend twists by \(1\) on \(F_p\).
On adjoint \(B_2\) the Frobenius eigenvalue is \(-1\),
with an \(f\)-th root in \(\mu_{2f_2}\subset\Q_\ell\).
Thus, \citebyresult[Proposition~7.3]{RSST} gives fixed pullbacks. Case \(1\) gives rational constituents fixed by \(F_p\). By \citeby[Proposition~4.9(i),(ii)]{FeitMS}, quotient twists are \(1\). The vertex gives one \(W\)-orbit.
\end{proof}

\hypertarget{work-F4T7}{}
For \(\ell\ne p\) dividing \(|G|\), the degree factors \(q^m-1\) with \(m\in\{2,6,8,12\}\) give \(d\in\{1,2,3,4,6,8,12\}\). If \(q\) is odd, apply \citeby[Theorem~D]{RSST} on \(\mathcal E(G,1)\). At \(\ell=p\), apply \citeby[Theorem~1.3]{RuDef} and \citeby[Theorem~1.1]{JohDefining}, with the latter covering \(F_4(2^f)\). If \(q=2\), apply \citeby[Lemma~4.1(2)]{RSF}. If \(\ell=2\) and \(q\) is odd, apply \citeby[Theorem~A]{RSFlieTwo}. Next, assume \(q=2^f>2\).

\hypertarget{work-F4T8}{}
\begin{lemma}\label{exc:f4negativeA}
At \(p=2,d=2,s\ne1\) with \(R_s\) of type \(A\) componentwise, the series gives \(\succeq_c\) on \(\N_G(T)\).
\end{lemma}
\begin{proof}
Put \(F'=\operatorname{Int}(n_0)F_q\).
The Tits group in characteristic \(2\) is \(W\), with central \(n_0=w_0=-1\). Its representatives are \(F'\)-fixed, with the diagram involution \(\gamma\). In the mark \(\gamma^{2f}=n_0\). Next, take a formal \(g\) of order \(4f\) that induces this action on \(M=T\rtimes W\). The marked quotient has kernel \(\langle z\rangle\), with \(z=g^{2f}w_0\).
On \(W_s\), take rational models for stable \(\eta\). On \(A_n\)
the longest element gives opposition if \(n\ge2\). Permute equal factors. At \((w,g^j)\) in the stabilizer of \((\theta_s,\eta)\), take its operator.
Next, extend \(\theta_s\) by \(1\) on the stabilizing \((w,g^j)\). Induce to ordinary inertia. Restriction to \(M\) recovers its base label. Next, restore \(\theta_s\) in \(W\) at returns. The symmetry fixes \(\eta\) and the extension by conjugacy.

On \(A_n\) with \(n\ge2\), inversion acts trivially as \(w_{0,A_n}\) times opposition. Each \(A_1\) contributes its reflection sign to \(z\), since the weight is trivial on \(W_\theta\). Odd \(g\)-powers exchange lengths. Their \(A_1\)-cycles are even with constant signs \(\pm1\), with product \(1\). Otherwise, inertia has order \(r\mid f\). Since \(q=(2^{f/r})^r\) and \(d=2\), the proof of \citeby[Lemma~8.1(a)]{RSST} gives \(2r_2\mid\ell-1\).
At \(z\), correct \(-1\) by \(\zeta\in\mu_{2r_2}\) with \(\zeta^r=-1\).
By \citeby[Lemma~2.3(a)]{RSST}, \(\mathcal H_\ell\) fixes \(\zeta\), so the model descends. On \(A\)-factors take partitions with opposition from \(W\) and factor permutations by \citeby[Proposition 9.13]{FeitMS}. At \(-q\equiv1\bmod\ell\), hooks give the symmetric-group \(\ell\)-part. The index cut is \(\ell\nmid[W:W_s]\), including \(\ell=3\). In isolated \(A_2A_2\), take unequal partitions with \(q\equiv-1\pmod3\). The six characters \(\chi\) have inertia group \(G\rtimes\langle F_2\rangle\) in \(\operatorname{Aut}(G)\) and rational extensions \(\widehat\chi\) by \citeby[Proposition~9.13(ii)--(iii) and its proof]{FeitMS}.
At equal partitions \((\lambda,\lambda)\), \citeby[Proposition~9.14(ii)]{FeitMS} gives extensions over \(\Q(\zeta_3)\), which are \(\mathcal H_\ell\)-fixed if \(3\mid\ell-1\).
In the other cases \(-1\) restores \(s^{-1}\), so \(\overline\chi=\chi\).
If \(|D|\) is odd, apply \citeby[Lemma~2.1]{NTRationalClasses}. At even \(|D|\), take the subfield module for \(\gamma^f\), with \((\gamma^f)^2=F_q\), by \citeby[Theorem~3.1.3(ii)]{ExcKaw}.
\end{proof}

\hypertarget{work-F4T9}{}
\begin{lemma}\label{exc:negative-root}
Let \(q=p^f\), with odd prime \(\ell\ne p\) and
\(\operatorname{ord}_\ell(q)_2=2.\)
Next, we put \(h=f_2\) and take primitive \(\alpha\in\mu_{4h}\). Then, \(\alpha^{2f}=-1\) and, under the chosen map,
\(\sqrt p\,\alpha\in\Q_\ell\). Both square roots of \(-q\)
have \(f\)-th roots in \(\Q_\ell\).
\end{lemma}
\begin{proof}
The order of \(-q\) modulo \(\ell\) is odd, so \citeby[Lemma~8.1(b)]{RSST} gives \(u_0\in\Q_\ell\) with \(u_0^{2f}=-q\). Put \(\beta=u_0/\sqrt p\). From \(\beta^{2f}=-1\), its \(2\)-part \(\beta_2\) has order \(4h\). The odd part \(\beta_{2'}\) belongs to \(\Q_\ell\), since it is a power of \(\beta^2=u_0^2/p\). Now, \(\sqrt p\,\beta_2=u_0/\beta_{2'}\in\Q_\ell\). Both \(\alpha/\beta_2\) and \(\alpha^2\) lie in \(\mu_{2h}\subset\Q_\ell\), as \(\operatorname{ord}_\ell(p)_2=2h\) divides \(\ell-1\). Hence, \(u=\sqrt p\,\alpha\in\Q_\ell\) and \(\alpha^{2f}=-1\). The elements \(u\) and \(\alpha^2u\) have opposite \(f\)-th powers, both squaring to \(-q\).
\end{proof}

For \(B_2(2^f)\) at \(d=2\), \citeby[Proposition 6.25, Step 3]{FeitMS}
gives the cuspidal cohomology operator \(A\) satisfying
\(A^{2f}=(-q)^{-(f+1)}\). Next, we multiply by
\((\sqrt2\,\alpha)^{f+1}\) to give a genuine extension over
\(\Q_\ell\). Steps \(1,2\) give rational extensions for \(1_G,\mathrm{St}\) and the exchanged pair over \(\langle F_2\rangle\). The remaining degree \(q(q+1)^2/2\)
is ineligible. The local quotient is \(D_8\).
The marked \(u\) exchanges the simple reflections and has
\(u^{2f}=w_0\). Linear labels take \(w_0\) to \(1\). Extend by \(1\) on stabilizing generators. Next, we set \(S=\operatorname{diag}(1,-1)\), with \(T\) swapping coordinates. The involution
\(J=(S+T)/\sqrt2\) exchanges \(S,T\). Give \(u\) the matrix
\(\alpha J\). Its \(2f\)-th power is \(-I=w_0\), with entries in \(\Q_\ell\) by Lemma~\ref{exc:negative-root}.
Given any \(f\), by \citeby[Lemma 5.1 and Table 5.1]{ExcJohSmall}, we obtain the map over \(1_T\).

\hypertarget{work-F4T10}{}
\begin{proposition}\label{exc:f4negative2}
For \(q=2^f>2\) at \(d=2\) the remaining series at \(s\ne1\) give \(\succeq_c\) on \(M\).
\end{proposition}
\begin{proof}
By \citeby[Proposition 9.13]{FeitMS}, isolated odd \(s\ne1\) gives \(A_2A_2\). Apply Lemma~\ref{exc:f4negativeA}. Otherwise, \(C_{\mathbf G^*}(s)\) has a proper Levi closure \(\mathbf K^*\). Highest-root coefficients are powers of \(2\). Thus, the vertex test gives \(C_{\mathbf G^*}(s)=\mathbf K^*\). Also, its non-\(A\) types are \(B_2,B_3,C_3\).
At rank \(3\), unequal length counts give even \(\gamma\)-exponents. The centre has rank \(1\), and even field inertia would map \(s\) to \(s^{\pm1}\), implying \(s^q=s\). But \(s^q=s^{-1}\) and \(1<|s|\) is odd. Opposition fixes \(B_3,C_3\) unipotents, and \(w_0\) corrects inversion of \(\theta_s\). Both labels are real. For labels \(\chi,\psi\), apply \citeby[Lemma~2.1]{NTRationalClasses} at odd \(D\). Also, \citebyresult[\S4]{RSST} gives field equivariance. The isogeny \(\gamma\) exchanges lengths, with \(\gamma^2=F_2\). The Weyl index excludes \(\ell=3\).
At rank \(2\) the Levi is \(B_2(q)\) times \(Z\) by Proposition~\ref{exc:f4fourth}. Twist over \(1_T\) by \(\kappa_s\).
The index \([W(F_4):W(B_2)]=144\) excludes \(\ell=3\).
Lemma~\ref{exc:f4-b2-marked-transfer} gives signed induction to \(G\) and Clifford induction to \(M\), on the same central section.
\end{proof}

\subsectionanchor{exc:f4unip}

\hypertarget{work-F4T11}{}
\begin{lemma}\label{exc:f4cancel}
Let \(q=2^f>2\), let \(\gamma^2=F_2\), and take the torus normalizer \(M\) from above. Next, we write \(B=C_W(w)\)
for the relative Weyl group at \(d=2,3,4,6\).
The \(\ell'\)-characters in \(\mathcal E(G,1)\) and \(\Irr_{\ell'}(B)\) are outer-equivariantly bijective, with \(\Irr_{\ell'}(B)\) inflated to \(M\). Both sets are pointwise \(\mathcal H_\ell\)-fixed.
\end{lemma}
\begin{proof}
By \citeby[proof of Proposition~6.12]{RSF}, regularity of \(d\) gives condition~(1) of \citeby[Theorem~5.1]{RSF}. At \(s=1\), \citeby[\S4.4 and proof of Theorem~B]{RSST} gives the tuples \((1,1_T,\eta)\) with \(\eta\in\Irr_{\ell'}(B)\). Choose \(1_M\) to extend \(1_T\). Then, the local image is \(\operatorname{Inf}_B^M\eta\). By \citeby[Corollary~4.7 and Lemma~4.3]{RSST}, \(\mathcal H_\ell\) fixes both labels. At \(d=2,\ell=3\), \(\Irr_{\ell'}(B)\) excludes degrees \(6,9,12\) by \citeby[Table~1]{ExcGeckHetz}.
\end{proof}

\hypertarget{work-F4T12}{}
\begin{proposition}\label{exc:f4fourthunip}
At \(d=4\) pairs in {\rm Lemma~\ref{exc:f4cancel}} admit genuine \(\mathcal H_\ell\)-fixed extensions.
\end{proposition}
\begin{proof}
Choose positive \(w\)-quarter rotations from Proposition~\ref{exc:f4fourth}. Then,
\(D=(1+w)/\sqrt2\) is an isometry, with \(D^2=w\) and
\([D,B]=1\). Each \(D(e_i)\) is a normalized long root. For \(\tfrac12(\pm e_1\pm e_2\pm e_3\pm e_4)\), it has one entry \(\pm1/\sqrt2\) per plane. Thus, \(D\) exchanges normalized lengths
and \(D=v\iota\), with \(v\in W\) and the diagram involution \(\iota\). Next, we choose the Tits lift \(h=v\gamma\) in characteristic
\(2\). It is rational on the \(w\)-marked group and
centralizes \(B\) modulo \(T\). There
\(h^{2f}=D^{2f}w^{-1}=w^{f-1}\), with \(w^{-1}\) from
the marked Frobenius \(wF_q\). The choice of \(D^{-1}\) gives \(w^{-f-1}\). All \(B\)-labels have full inertia \(\langle\gamma\rangle\). By Lemma~\ref{exc:f4cancel}, \(\langle\gamma\rangle\) also fixes each global label. If \(2\nmid f\), one exponent is in \(4\mathbb Z\),
so \(h\) can act by \(1\). If \(2\mid f\),
\(\operatorname{ord}_\ell(2)_2=4f_2\). Hence,
\(\ell\equiv1\bmod8\) and \(2\) is a quadratic residue,
giving \(8f_2\mid\ell-1\). Choose an \(h\)-scalar in
\(\mu_{8f_2}\) whose \(2f\)-th power is the scalar of
\(w^{f-1}\). It exists by \(w^4=1\) and is fixed by
\(\mathcal H_\ell\). The Weyl values lie in \(\Q(i)\),
so extensions are fixed.

Since \(\ell\equiv1\pmod8\) at even \(f\), \citeby[proof of Proposition~9.8]{FeitMS} gives principal series extensions over \(\Q(\sqrt2)\subset\Q_\ell\).
By \citeby[p.~479]{ExcCarter}, the cubic cuspidal degrees contain \(\Phi_4(q)^2/3\). Thus, the eligible nonreal cuspidals are \(F_4[\pm i]\).
In \citeby[proof of Proposition~9.9]{FeitMS}, take \(\xi=\pm i\) and \(\alpha^{2f}=\xi^{f+1}\).
If \(f\) is even, choose \(\alpha\in\mu_{8f_2}\subset\Q_\ell\). If \(f\) is odd, choose \(\alpha\in\mu_4\subset\Q_\ell\), since \(\xi^{f+1}\in\mu_2\).
Thus, the scalar \(2^{f+1}\alpha\) and the eigenvalue \(\xi q^2\) lie in \(\Q_\ell\).
The same proof gives \(\xi=-1\) and \(j=1,2,3\) for the three stable \(B_2\)-labels.
At even \(f\), choose \(\alpha\in\mu_{4f_2}\) with \(\alpha^{2f}=-1\). At odd \(f\), choose \(\alpha=1\).
Thus, \(2^{j(f+1)/2}\alpha\in\Q_\ell\).
By \citeby[p.~479]{ExcCarter}, both exchanged \(B_2\)-degrees contain \(\Phi_4(q)/4\).
Consequently, \(\ell\) divides both.
By \citeby[p.~479]{ExcCarter}, the degrees of \(\phi_{16,5},F_4^{II}[1],F_4[-1]\) contain \(\Phi_4(q)\) in the numerator, with denominators \(4,24,4\). Since \(\ell\equiv1\pmod4\), \(\ell\) divides all three degrees. At even \(f\), we have \(\ell\equiv1\pmod8\). Thus, \citeby[proof of Proposition~9.11, Step~2]{FeitMS} gives a \(\Q_\ell\)-valued extension of \(F_4^I[1]\). If \(f\) is odd, \citeby[Proposition~4.3]{SpinDuMa} gives the extensions on \(\langle\gamma^f\rangle\). Glue over \(\langle\gamma^f\rangle\) and \(\langle F_2\rangle\) for rational labels.
\end{proof}

\hypertarget{work-F4T13}{}
\begin{lemma}\label{exc:f4weylsign}
Let \(\Gamma=W(F_4)\rtimes\langle\iota\rangle\), where \(\iota\) is the based diagram involution, \(z=-I\in W(F_4)\), and
\(e:\Gamma\to\mathbb Z/2\) the coset parity. Next, for \(k\) prime
to \(|\Gamma|\), we write \(\epsilon=0\) or \(1\) according as
the \(k\)-th cyclotomic power acts by \(\sqrt2\mapsto\pm\sqrt2\).
Then, \(x^k\) is conjugate in \(\Gamma\) to
\(z^{\epsilon e(x)}x\) for all \(x\in\Gamma\).
\end{lemma}
\begin{proof}
By \citeby[\S III, (12)--(15)]{ExcKoca}, \(\Gamma\) acts on \(\mathbb H\) by pairs \((a,b)\) from the binary octahedral group \(O\) and by quaternion conjugation \(t\). The pair acts by \(x\mapsto axb^{-1}\), and \(t\) swaps \(a,b\). The kernel on pairs is \(\langle(-1,-1)\rangle\), with \(z\) represented by \((-1,1)\). Take the binary tetrahedral subgroup \(H\) and parity \(e_0:O\to O/H\). Then, \(W\) is given by \(e_0(a)=e_0(b)\) in either \(t\)-coset. By \citeby[Tables~A.7 and A.9]{ExcStekol}, irrational values of \(O\) occur at traces \(\pm\sqrt2\). These two odd classes differ by \(-1\). Consequently, \(a^k\) is conjugate in \(O\) to \((-1)^{\epsilon e_0(a)}a\). For \(x=(a,b)\), the signs give \(z^{\epsilon e(x)}\) in the quotient. At \(x=(a,b)t\), conjugate \(x\) to \((ab,1)t\). Its odd \(k\)-th power is conjugate to \(((ab)^k,1)t\). Also, \(zx\) is conjugate to \((-ab,1)t\). Thus, \(x^k\) and \(z^{\epsilon e(x)}x\) are conjugate.
\end{proof}

\hypertarget{work-F4T14}{}
\begin{proposition}\label{exc:f4localunip}
An extension from \(W\) to \(\Gamma\) changes outside \(W\) by the \(z\)-scalar when \(\sqrt2\) changes sign. A \(z\)-positive extension is rational, with multiplicity \(1\) in induction from its rational \(W\)-model. The rational idempotent gives a \(\Q\)-model on \(\Gamma\).
At \(d=2,3,6\) each eligible trivial-weight character of \(M\)
has an \(\mathcal H_\ell\)-fixed ordinary inertia extension.
\end{proposition}
\begin{proof}
If \(d=2\), the marked exceptional lift \(g\) induces the diagram involution on \(W\), with \(g^{2f}=z\bmod T\).
For stable labels take \(\Gamma\), with involution \(J\). If \(z\) acts by \(1\), we choose \(J\)
for \(g\). If \(z\) acts by \(-1\), take \(\alpha J\) with
\(\alpha\) from Lemma~\ref{exc:negative-root}.
By Lemma~\ref{exc:f4weylsign}, on odd \(g\)-powers the sign cancels with \(\alpha^\sigma/\alpha\). Even powers have scalar \(\alpha^2\), which is fixed. On moved labels, \(g^2\) acts trivially on \(W\). Next, choose its scalar in \(\mu_{2f_2}\) with the given \(f\)-th power. Inflate to inertia, including \(\ell=3\).

At \(d=3,6\), take \(w=z^uL_a\), with \(u=0,1\)
respectively, with \(L_a\) left multiplication by \(a\in H\) of order \(3\). The polynomial \(\Phi_d^2\) gives a rational conjugate. The \(O\)-class of \(a\) has size \(8\) by \citeby[Table~A.7]{ExcStekol}, so \(C_O(a)=\langle a,-1\rangle\). The swap \(L_a\mapsto R_b\) has \(b\notin\Z(O)\). Thus, \(C_\Gamma(w)\) has no swap component, and
\[
      B=(C_6\times H)/\langle(-1,-1)\rangle\simeq C_3\times H,
 \; B^+=(C_6\times O)/\langle(-1,-1)\rangle\simeq C_3\times O.
\]
\(B^+=C_\Gamma(w)\). By \citeby[Lemma~4.3]{RSST}, values on \(B\) lie in \(\Q(\zeta_3)\). For \(\sigma\in\mathcal H_\ell\), the left \(C_3\)-label is fixed. If \(\sigma\) moves \(\sqrt2\), the right \(O\)-class of \(b\in O\setminus H\) goes to that of \(-b\) by \citeby[Tables~A.7 and A.9]{ExcStekol}. This gives the \(z\)-scalar on \(B^+\setminus B\).

Put \(D=(1,(i+j)/\sqrt2)=v\iota\), with \(D^2=z\).
The marked lift \(h=v\gamma\) acts on \(B\) by \(D\),
with \(h^{2f}=z^fw^{-1}\bmod T\). Given an extension \(\widehat\eta\) to \(B^+\), let \(h\) act by \(\beta\widehat\eta(D)\). Next, we choose \(\beta^{2f}\) as the scalar of \(w^{-1}\).
Choose the cubic part in \(\mu_{3f_3}\), since
\(\operatorname{ord}_\ell(2^f)=3\) or \(6\) gives
\(3f_3\mid\ell-1\). This suffices when \(z\) acts by \(1\). At sign \(-1\) and \(d=6\), we choose \(\alpha^{2f}=-1\)
by Lemma~\ref{exc:negative-root} to cancel odd \(h\)-powers. At \(d=3\), we choose a \(2f\)-th root
of \(1\). If \(\sqrt2\) is fixed take \(1\). Otherwise, \(2\) is nonsquare modulo \(\ell\), so \(\operatorname{ord}_\ell(2)_2=(\ell-1)_2\). Since \(2^f\) has odd order,
\((\ell-1)_2\mid f_2\). A primitive \(2(\ell-1)_2\)-root \(\zeta\) has order dividing \(2f\).
Frobenius acts by \(\zeta\mapsto-\zeta\) and \(\sqrt2\mapsto-\sqrt2\).
Thus, \(\beta\zeta\) cancels the sign.
For moved labels, \(U\) centralizes \(B\) and satisfies \(U^f=w^{-1}\). Next, we choose its scalar in \(\mu_{3f_3}\), with an additional \(\mu_{2f_2}\)-factor at negative sign for \(d=6\).
\end{proof}

\hypertarget{work-F4T15}{}
\begin{proposition}\label{exc:f4globalunip}
At \(d=2,3,6\) the eligible unipotents of \(F_4(2^f)\) have ordinary extensions fixed by \(\mathcal H_\ell\).
\end{proposition}
\begin{proof}
The moved principal labels extend over \(\Q\) to \(G\rtimes\langle F_2\rangle\) by \citeby[proof of Proposition~9.8]{FeitMS}. The stable labels extend over \(\Q(\sqrt2)\), which suffices if \(\sqrt2\in\Q_\ell\). Otherwise, on the multiplicity space take \(J_0\) over \(\Q\) with \((cJ_0)^2=1\) and \(c\in\Q(\sqrt2)\) by the same proof.
Since \(J_0^2\) is rational scalar, \(c\in\Q\cup\sqrt2\,\Q\).
Thus, on odd powers of \(\gamma\) the coefficient twist is \(\sigma(c)/c\in\{1,-1\}\).
If \(d=3\) and \(c\in\sqrt2\,\Q\), choose \(\zeta\in\mu_{2f}\) as in Proposition~\ref{exc:f4localunip}.
Thus, \(\sigma(\zeta)/\zeta=\sigma(c)/c\) for \(\sigma\in\mathcal H_\ell\). The quotient character with value \(\zeta\) on \(\gamma\) cancels the twist.

If \(d=2,6\) and \(\sqrt2\) moves, \citeby[Proposition~4.3]{SpinDuMa} gives rational extensions at odd \(f\) on \(\langle\gamma^f\rangle\) except at \(\phi_{16,5}\). The latter's degree contains \(\Phi_2\Phi_6^2/4\), so its degree is divisible by \(\ell\). By \citeby[Lemma~3.1]{FeitMS}, choose the rational extension \(\widehat\chi_{\rm odd}\) over \(\langle F_2\rangle\).
By \citeby[Corollary~6.17]{IsaacsCT}, the restrictions determine \(\widehat\chi\) over \(\langle\gamma\rangle\).
If \(f\) is even, \(\sqrt q\in\Q\). Apply \citeby[Corollary~2.5]{ExcGeck} at \(v=\sqrt q\) and \(v=1\). Proposition~\ref{exc:f4localunip} gives the rational involution for \(z\)-scalar \(1\). At \(\phi_{n,b}\), occurrence in \(S^b\) gives the scalar \((-1)^b\). In the stable list of \citeby[Proposition~4.3]{SpinDuMa}, odd \(b\) gives \(\phi_{4,1},\phi_{4,13},\phi_{16,5}\). By \citeby[\S13.9]{ExcCarter}, the degrees of \(\phi_{4,1},\phi_{4,13}\) contain \(\Phi_2^2\Phi_6^2\Phi_8/2\). Thus, at \(d=2,6\), these degrees are divisible by \(\ell\).

By \citeby[p.~479]{ExcCarter}, all five \(B_2\)-degrees contain \(\Phi_3(q)\), with denominators \(2\) or \(4\).
Thus, \(\ell\) divides those degrees at \(d=3\).
\(B_2:r\) has degree \(q^4\Phi_1^2\Phi_2^2\Phi_3^2\Phi_6\Phi_8/4\), divisible by \(\ell\) at \(d=2,6\).
For other stable \(B_2\)-labels, \citeby[proof of Proposition~9.9]{FeitMS} gives the scalar
\(\beta=2^{j(f+1)/2}\alpha\), with \(j\) odd and \(\alpha^{2f}=(-1)^{f+1}\).
Choose \(\alpha=\alpha_0^{f+1}\) with \(\alpha_0^{2f}=-1\).
By Lemma~\ref{exc:negative-root}, take \(\sqrt2\,\alpha_0\in\Q_\ell\).
Thus, \(\beta=2^{(j-1)(f+1)/2}(\sqrt2\,\alpha_0)^{f+1}\in\Q_\ell\).
For swapped labels, we apply \citeby[Propositions 4.8 and 9.9]{FeitMS} on \(B_2\) with root in \(\mu_{2f_2}\).

The quartic cuspidal degrees exclude \(d=2,3,6\), while the cubic cuspidal degrees exclude \(d=2\) by \citeby[\S13.9]{ExcCarter}.
\(3f_3\mid\ell-1\). Thus, in \citeby[proof of Proposition~9.9]{FeitMS}, take \(\alpha\in\mu_{3f_3}\) with \(\alpha^{2f}=\xi^{f+1}\).
Since \(j=2\), the scalar is \(2^{f+1}\alpha\in\Q_\ell\).
If \(f\) is odd, \citeby[Proposition~4.3]{SpinDuMa} gives extensions to \(G\rtimes\langle\gamma^f\rangle\) with rational values for \(F_4^I[1],F_4^{II}[1]\) and with values in \(\Q(\sqrt{-2})\) for \(F_4[-1]\). At \(d=2,6\), Lemma~\ref{exc:negative-root} gives \(\sqrt{-q}\in\Q_\ell\). Hence, \(\sqrt{-2}\in\Q_\ell\). At \(d=3\), the factor \(\Phi_3/4\) excludes \(F_4[-1]\) by \citeby[\S13.9]{ExcCarter}. Glue over \(\langle\gamma^f\rangle\) and \(\langle F_2\rangle\).
At even \(f\), \citeby[proof of Proposition~9.11, Step~2]{FeitMS} gives \(\Q_\ell\)-valued extensions of \(F_4^I[1],F_4^{II}[1]\).
By \citeby[p.~479]{ExcCarter}, \(\ell\mid F_4[-1](1)\) at \(d=3\).
At \(d=2,6\), put \(b=f/f_2\) and \(m=2f_2\).
By Lemma~\ref{exc:negative-root}, \(\beta=2^b(\sqrt2\,\alpha_0)^b\in\Q_\ell\) and \(\beta^m=-q^3\).
Thus, \citeby[proof of Proposition~9.11, Step~2]{FeitMS} with this scalar gives the \(\Q_\ell\)-valued extension of \(F_4[-1]\) on \(G\rtimes\langle\gamma^b\rangle\).
\citeby[proof of Proposition~9.11, Step~2]{FeitMS} gives the rational extension on \(G\rtimes\langle\gamma^m\rangle\) before the twist by \(-\alpha^m\).
Therefore, the two restrictions give the \(\Q_\ell\)-valued extension on \(G\rtimes\langle\gamma\rangle\).
\end{proof}

\begin{corollary}[The simple groups of type \(F_4\)]
\label{exc:f4assembly}
Let \(S=F_4(q)\) for a prime power \(q\).
Its universal cover satisfies \(\imn(S,\ell)\) for each \(\ell\mid |S|\).
\end{corollary}
\begin{proof}
If \(q=2\), \citeby[Lemma~4.1(2)]{RSF} gives \(\imn(S,\ell)\) for every \(\ell\).
Suppose \(q=p^f>2\). Then, \(S\) is its own cover.
At \(\ell=p\), \citeby[Theorem~1.3]{RuDef} and \citeby[Theorem~1.1]{JohDefining} give \(\imn(S,\ell)\).
If \(\ell=2\) and \(q\) is odd, apply \citeby[Theorem~A]{RSFlieTwo}.
If \(q=p\) and \(\ell\mid q-1\) is odd, apply \citeby[Theorem~6.2 and the paragraph following Theorem~A]{SF}.
Otherwise, put \(d=\operatorname{ord}_\ell(q)\). The degrees \(2,6,8,12\) give \(d\in\{1,2,3,4,6,8,12\}\).
By Proposition~\ref{exc:f4-three-orders}, we obtain \(\imn(S,\ell)\) at \(d=1,8,12\).
At \(d=3,6\), take signed \(A_2^2\) from Section~\ref{exc:f4g2}. Given \(s\ne1\), centralizers are tori, type \(A_2\), or cubic. In the first two, \(\chi\) is uniform and real. Let \(E_\chi\) be its outer inertia group. If \(|E_\chi|\) is even, take its involution \(j\) with \(j^2=F_q\) on \(\mathbf G\). By \citeby[\S2.2 and Theorem~3.1.3(ii)]{ExcKaw}, \(\chi\) occurs with multiplicity \(1\) in \(\operatorname{Ind}_{S^j}^S1\), including the exceptional isogeny at \(p=2\). Since \(E_\chi\) centralizes \(j\), take \(H=S^j\rtimes E_\chi\). By \citeby[Lemma~3.12]{FeitMS}, the trivial character of \(H\) gives an extension of \(\chi\) with values in \(\Q(\chi)\). The \(A_2\)-label has the indicated \(3f_3\)-th root. A cubic weight on \(T_{2'}\) extends trivially across its complement. If \(p=2\), \(\gamma\) transports cyclic labels and partitions.

At \(d=4\) the two negative \(2\)-cycles give the mark.
Proposition~\ref{exc:f4fourth} treats \(s\ne1\).
At \(p=2\) with even inertia, transfer \(B_2\) by Lemma~\ref{exc:f4-b2-marked-transfer}. At odd \(p\), Lemma~\ref{exc:f4-fourth-quadratic} extends the \(B_4\)-weight to marked inertia.
If \(d=2\) and odd \(q\), apply Proposition~\ref{exc:f4oddnegative}.
At \(d=2\) and \(p=2\), apply Lemma~\ref{exc:f4negativeA} for
type \(A\) and Proposition~\ref{exc:f4negative2} for other labels. At \(B_2\), transfer by Lemma~\ref{exc:f4-b2-marked-transfer}.

If \(d\in\{2,3,4,6\}\), the remaining labels lie over \(1_T\)
on \(M\). At odd \(q\) and \(d=3,4,6\), apply \citeby[Theorem~D]{RSST}.
If \(p=2\), Lemma~\ref{exc:f4cancel} gives the bijection with \(\mathcal H_\ell\)-fixed characters. At \(d=2,3,6\), Propositions~\ref{exc:f4localunip} and~\ref{exc:f4globalunip} give fixed extensions. If \(d=4\), we apply Proposition~\ref{exc:f4fourthunip}. Each coefficient operation \(\sigma\) fixes base characters. Thus, an element \((a,\sigma)\) of the joint stabilizer has \(a\) in ordinary inertia, with correcting functions \(1\). Combine the weight orbits on \(M\).
\end{proof}


\subsectionanchor{exc:g2scalar}
\hypertarget{work-G2T1}{}
\begin{lemma}[The split torus in \(G_2(q)\)]\label{exc:g2-split}
Let \(G=G_2(q)\), \(q=p^f\), and let \(d=\operatorname{ord}_\ell(q)\)
for an odd nondefining prime \(\ell\). The fundamental degrees \(2,6\)
give \(d\in\{1,2,3,6\}\).
Suppose \(d=1\), the Schur multiplier is generic, and
\(q\equiv1\bmod9\) if \(\ell=3\). Then the split torus
normalizer gives \(\imn(G_2(q),\ell)\).
\end{lemma}
\begin{proof}
Put \(N=\N_G(T)\) for split \(T\). At \(q=p>3\), \citeby[Theorem~6.2 and the paragraph following Theorem~A]{SF}
gives \(\imn(G,\ell)\) since \(\Out(G)=1\).
If \(p=3\) and \(f\) is odd, \citeby[\S3.1 and Theorem~4.5]{ExcJohSmall}
gives \(\imn(G,\ell)\) on \(N=\N_G(\mathbf S_1)\). For the remaining cases with \(f>1\),
\citeby[Theorem~6.2]{SF} gives the admissible \(N\) and the equivariant bijection
\(\Omega_\ell\colon\Irr_{\ell'}(G)\to\Irr_{\ell'}(N)\). Next, put \(B=TU\). Then the pinned outer group \(E\)
is generated by \(F_p\) at \(p\ne3\) and by \(\gamma\)
at \(p=3\). The chosen \(n_i\) lie over \(\F_p\),
so \(F_p\) fixes them. Connectedness gives \(W_\theta=W(R_s)\).
Thus, at \(\theta\), apply the specializations at
\(\sqrt q,1\) from Proposition~\ref{exc:e8-split-algebra}.
If \(p=3\), \(\gamma\) exchanges the simple roots and satisfies \(\gamma^2=F_3\)
by \citeby[\S3.1]{ExcJohSmall}. Both maps fix
\(1,-1\) and permute \(\F_q^\times\).
Thus, \(\gamma(n_i)=n_{\iota(i)}\), and both
\(\theta|_{\alpha_i^\vee(\F_q^\times)}=1\) and
\(\theta(\alpha_i^\vee(-1))\) are transported with \(i\).
On \(T[2]\), cubing is trivial, so \(\gamma\) exchanges
the simple roots there. At \(\rho^\vee(-1)\), both
simple-root values equal \(-1\), so \(\gamma\) fixes it.
Therefore, the \hyperref[eq:scalar-tits-sign]{sign in \(K[N_\delta]\)}
satisfies \(b_i(\theta)=b_{\iota(i)}(\theta^\gamma)\).
The neutral maps are \(\iota\)-equivariant.
By \citeby[Corollary~3.3]{SF}, \(\mathcal H_\ell\) fixes \(\sqrt q\)
at \(d=1\). It also fixes the signs \(\pm1\).
Thus, \(\phi\) is equivariant for both actions.

Put \(K=\Q^{\rm ab}\), \(e=|U|^{-1}\sum_{x\in U}x\).
Given \(D\le E\), we choose \(a[d]\mapsto\phi(a)[d]\) from
\(K[N\rtimes D]\) to \(eK[G\rtimes D]e\).
If \(D\) is the outer inertia of \(\psi\), extend \(\psi\) to \(N\rtimes D\) by \citeby[Corollary~11.22]{IsaacsCT}. Transport it via \(\phi\) and the idempotent.
On \(G\), this gives its principal-series partner \(\chi\).
The twist \(\lambda\in\Irr(D)\) on each component
\(d'\in D\) is \(\lambda(d')\) in both models. Since \(Z(G)=1\), the diagonal action is trivial on \(D\).
A Sylow correction by \(n\in N\) acts on both extensions
by \(n\)-conjugation. This gives the comparison on
\(\Aut(G)_P\) for a Sylow subgroup \(P\le N\).
\end{proof}

\hypertarget{work-G2T2}{}
\begin{proposition}\label{exc:g2negative}
Suppose \(d=2\), the Schur multiplier is generic, and \(q\equiv-1\pmod9\) if \(\ell=3\). Then \(s\ne1\) gives \(\succeq_c\) on the negative scalar torus normalizer \(M\).
\end{proposition}
\begin{proof}
For \(w_0=-I\), let \(T\) be the corresponding torus and put \(M=\N_G(T)\).
By \citeby[Theorem~1.1 and Table~1, torus~4]{SpinGS},
\(T\cong C_{q+1}^2\) and \(M\) has a complement \(W\cong W(G_2)\).
At \(p=3\) and odd \(f\), the comparison on \(M\) follows from
\citeby[Theorem~4.5]{ExcJohSmall}. Otherwise, put
\(R_s=\{\alpha:\alpha(s)=1\}\) for \(s\ne1\).
By \citeby[Theorem~5.1 and Table~I]{BonnafeQuasi}, full rank gives \(A_1A_1\) at \(|s|=2\) or \(A_2\) at \(|s|=3\). In lower rank, \(R_s\) is \(A_1\) or \(\varnothing\). At \(p=3\), \citeby[Table~3.1]{ExcJohSmall} gives the rational types for \(d=2\).
Thus, each unipotent Jordan label \(\lambda\) is uniform on its
type-\(\mathrm A\) centralizer, so \(\chi\) is uniform.
By \citeby[proof of Proposition~9.6]{FeitMS}, \(\widehat\chi\) is rational on its inertia at \(|s|=2\) and at \(|s|=3\) with \(q\equiv-1\pmod3\).
For the remaining labels, \(w_0\) inverts \(s\), and opposition fixes the partitions.
Thus, \(\bar\chi=\chi\). If \(|E_\chi|\) is odd, apply \citeby[Lemma~2.1]{NTRationalClasses}.
At even inertia, \(j=F_p^{f/2}\) if \(p\ne3\), and \(j=\gamma^f\) if \(p=3\).
Thus, \(j^2=F_q\) on \(\mathbf G\), and \(j|_G\) is the involution of \(E_\chi\).
Since \(\chi^j=\chi=\bar\chi\), the multiplicity in
\(\operatorname{Ind}_{G^j}^G1\) is \(1\) by
\citeby[Theorem~3.1.3(ii)]{ExcKaw}. Since \(E_\chi\) centralizes \(j\), take \(H=G^j\rtimes E_\chi\). By \citeby[Lemma~3.12]{FeitMS}, the trivial character of \(H\) gives an extension of \(\chi\) with values in \(\Q(\chi)\). Pairs \((\theta_s,\eta)\) have \(\eta\in\Irr(W(R_s))\), with the cuts in \citeby[Section 4.4]{RSST}.
At \(-q\equiv1\bmod\ell\), the hook formula for \(A\) gives the degree cut, including \(\ell=3\) for generic \(M\).

At \(p=3\), take \(\Omega\) from \citeby[Proposition~3.2]{ExcJohSmall}. By \citeby[Lemma~3.1]{ExcJohSmall}, its extension map is \(\Lambda\). By \citeby[proof of Proposition~3.2]{ExcJohSmall}, at \(d=2\), the relative Weyl characters are \(\Q\)-valued. For the lift on the \(\theta\)-space, take \(F'=\operatorname{Int}(n_0)F_q\) and \(\phi\) from \textup{(\ref{eq:scalar-tits-sign})}. The cocharacter \(\rho^\vee\) is integral. At \(p=3\), the isogeny fixes \(\rho^\vee(-1)\) and fixes the braid lift \(n_0\). Thus, the model \(K[T\rtimes W]\simeq K[M]\) from \(\phi\) is equivariant for both actions. At \(p\ne3\), \((t,w)\mapsto\theta(t)\) defines the equivariant map \(\Lambda\) via \(\phi\). Since \(Z(G)=1\), \citeby[Theorem~B]{RSST} with this \(\Lambda\) gives \(\Omega\) at \(p\ne3\). In both cases, \(\mathcal E(G,1)_{\ell'}\) corresponds to \(\Irr_{\ell'}(M\mid1_T)\).

The sign at \(n_0\) is \(1\) on every weight.
If \(2\nmid p\), reduce the coroot lattice modulo \(2\).
The Coxeter square has polynomial \(X^2+X+1\), cycling
the \(3\) nonzero vectors. Both lengths cover \(Q^\vee/2Q^\vee\setminus\{0\}\). A nonzero parity functional takes \(1\) twice per length, giving \(i^4=1\).
The zero functional and characteristic \(2\) give phase \(1\).
Thus, the field lift \(U\) has \(U^f=w_0\), with
\(g^{2f}=w_0\) for the exceptional lift when \(p=3\).

Choose rational factor models for \(W_s\). Permute equal tensor factors. Next, for \(F_p\), apply Proposition~\ref{exc:e8-negative-local}. If \(p=3\), we apply Lemma~\ref{exc:f4negativeA} with \(g^{2f}=w_0\).
On \(A_2\), inversion is opposition times \(w_{0,A_2}\), acting
by \(1\) in the extended model.
Each \(A_1\) contributes its reflection sign. If \(g^j\) returns with \(2\nmid j\), its corrector \(a\) satisfies \(\|a\alpha\|=\|\alpha\|\) for each root \(\alpha\). As \(g\) exchanges lengths, the \(A_1\)-cycles are even with constant signs \(\pm1\). Their product is \(1\). Otherwise, ordinary inertia has order
\(r\mid f\). Since \(q=(p^{f/r})^r\) and \(d=2\), the proof of \citeby[Lemma~8.1(a)]{RSST} gives \(2r_2\mid\ell-1\).
If the sign is \(-1\), take \(\zeta\in\mu_{2r_2}\) with \(\zeta^r=-1\).
By \citeby[Lemma~2.3(a)]{RSST}, \(\mathcal H_\ell\) fixes \(\zeta\). Thus, the mixed stabilizer in \(E\times\mathcal H_\ell\) fixes the descended model.
\end{proof}

\begin{proposition}[The trivial weight under the exceptional isogeny]
\label{exc:g2-trivial-weight}\leavevmode\hypertarget{work-G2T3}{}
With \(q=3^f\), we let \(\ell\) be an odd prime dividing
\(q+1\). On the generic cover \(G\), we have that the unipotent
\(\ell'\)-characters pair with those over \(1_T\) on
the negative torus normalizer \(M\).
The comparison includes full \(\langle G,\gamma\rangle\)-inertia.
\end{proposition}
\begin{proof}
Since \(\ell\mid3^f+1\) is odd, \(\ell\ge5\).
At odd \(f\), \citeby[Theorem~4.5]{ExcJohSmall} gives the full comparison.
At even \(f\), take the bijection of \citeby[Proposition~3.2]{ExcJohSmall}
on \(\mathcal E(G,1)_{\ell'}\) and \(\Irr_{\ell'}(M\mid1_T)\).
Let \(S,T_1\) be the simple reflections of \(I_2(6)\).
The lift \(g\) exchanges them and satisfies
\(g^{2f}=w_0=(ST_1)^3\bmod T\).
A stable linear label agrees on \(S,T_1\) and extends by \(g\mapsto1\). A moved label has field generator \(g^2\). By \citeby[proof of Lemma~8.1(a)]{RSST}, \(2f_2\mid\ell-1\).
Give \(g^2\) an \(f\)-th root of its \(w_0\)-sign in \(\mu_{2f_2}\), fixed by \(\mathcal H_\ell\) by \citeby[Lemma~2.3(a)]{RSST}.
On each rational \(2\)-dimensional reflection module,
\(J=S+T_1\) satisfies \(JS=T_1J,\ JT_1=SJ\).
If the matrix \(ST_1\) has order \(3\), \(J^2=2+ST_1+T_1S=I\) and \(w_0=I\).
Take \(J\) for \(g\). If \(ST_1\) has order \(6\), \(J^2=3I\)
and \(w_0=-I\). Take \(\alpha J/\sqrt3\) for \(g\), with
\(\alpha\) from Lemma~\ref{exc:negative-root}.
Its \(2f\)-th power is \(-I\) and its entries lie in
\(\Q_\ell\), since \(\alpha/\sqrt3=(\sqrt3\,\alpha)/3\).

For split Hecke labels \(\eta(1)=2\), \citeby[Table~4.10]{GeckMalle} gives \(\ell\mid\chi_\eta(1)\). For linear \(\eta\), \citeby[proof of Proposition~9.3]{FeitMS} gives rational extensions. If \(\eta(S)=\eta(T_1)\), their inertia is \(G\rtimes\langle\gamma\rangle\). Otherwise, it is \(G\rtimes\langle F_3\rangle\). By \citeby[proof of Lemma~4.4]{ExcJohSmall}, at \(d=2\), the cubic cuspidals are ineligible. On \(G_2[-1]\), \citeby[proof of Proposition~9.4, (9.2)]{FeitMS} gives the \(\Q_\ell\)-operator \(A\) for \(\gamma\) on the \((-q)\)-eigenspace, with \(A^{2f}=(-q)^{-(f+1)}I\).
By Lemma~\ref{exc:negative-root}, \((\sqrt3\,\alpha)^{2f}=-q\). Thus,
\((\sqrt3\,\alpha)^{f+1}A\) gives an invariant extension.
Given \(G_2[1]\), \citeby[proof of Proposition 9.5]{FeitMS} gives rational full-inertia extensions when \(2\mid f\). Also, both correcting functions are \(1\) on the joint stabilizer.
\end{proof}

\begin{corollary}[The simple groups of type \(G_2\)]
\label{exc:g2-family}
Let \(q\) be a prime power, and let \(S=G_2(q)\) be simple.
Its universal cover satisfies \(\imn(S,\ell)\) for every prime
\(\ell\mid |S|\).
\end{corollary}
\begin{proof}
At \(\ell=p\), \citeby[Theorem~1.3]{RuDef} and \citeby[Theorem~1.1]{JohDefining} give \(\imn(S,\ell)\).
At \(q=4\), \citeby[Theorem~A(iii)]{Joh} gives \(\imn(G_2(4),3)\). By \citeby[Lemma~4.1(2)]{RSF}, \(\imn(G_2(4),\ell)\) holds at the other primes.
If \(\ell=2\) and \(q\) is odd, apply \citeby[Theorem~8.3]{JohThesis} at \(q=3^f\) and \citeby[Theorem~A]{RSFlieTwo} at \(3\nmid q\).
If \(\ell=3\) and \(q\equiv2,4,5,7\bmod9\), apply \citeby[Theorem~A(iii)]{Joh}.
At \(q=p>3\) and the remaining odd \(\ell\mid q-1\), apply \citeby[Theorem~6.2 and the paragraph following Theorem~A]{SF}.
If \(q=3^f\) with odd \(f\), apply \citeby[Theorem~4.5]{ExcJohSmall}. At even \(f\), \citeby[Proposition~3.2]{ExcJohSmall} pairs \(\Irr_{\ell'}(S)\) equivariantly with \(\Irr_{\ell'}(M)\) for the Sylow \(d\)-torus normalizer \(M\). At \(d=1,2\), the comparisons below give \(\succeq_c\).
In the remaining cases \(S\) is its own universal cover, and \(d\in\{1,2,3,6\}\) by the degrees \(2,6\).
Lemma~\ref{exc:g2-split} treats \(d=1\), including \(\ell=3\)
when \(q\equiv1\bmod9\). At \(d=3,6\), \(d\mid\ell-1\) gives \(\ell\nmid|W(G_2)|=12\). Only degree \(6\) is divisible by \(d\).
By Lemma~\ref{red:toral-cyclic-centralizer}, \(P\in\Syl_\ell(S)\) is cyclic and \(\N_S(P[\ell])=\N_S(P)\).
By Corollary~\ref{red:simple-cyclic-normalizer}, \(\imn(S,\ell)\) holds.

If \(d=2\), let \(T\) be the negative torus and put \(M=\N_S(T)\).
By \citeby[Theorem~5.14]{SpinMa}, \(M\) contains \(\N_S(P)\)
for some \(P\in\Syl_\ell(S)\).
By Clifford theory \citeby{Clifford1937}, \(M\)-orbits on
\(\Irr(T)\) index the local sectors.
If \(p\ne3\), \citeby[Theorem~D]{RSST} pairs the unipotent
\(\ell'\)-characters with \(\Irr_{\ell'}(M\mid1_T)\).
If \(p=3\), apply Proposition~\ref{exc:g2-trivial-weight} to \(1_T\).
At \(\theta\ne1_T\), Proposition~\ref{exc:g2negative}
gives the \(\ell'\)-degree cuts and \(\succeq_c\).
The two sectors exhaust \(\Irr_{\ell'}(M)\).
By \citeby{Atlas}, \(G_2(2)'\cong\operatorname{PSU}_3(3)\),
treated in Section~\ref{sec:typeA}.
\end{proof}

\endgroup
\subsection{Proof of Theorem~\ref{exc:all-exceptional}}
\begin{proof}
Let \(X\) be the universal cover of \(S\).
By \citeby[Theorem~A(i)]{Joh}, Suzuki and Ree groups satisfy \(\imn(S,p)\).
For \(S={}^2F_4(2)'\), \citeby[Proposition~5.11 of the arXiv version]{Joh} gives \(\imn(S,p)\).
At \(p=\operatorname{char}\F_q\), apply \citeby[Theorem~1.3]{RuDef} and \citeby[Theorem~1.1]{JohDefining}.
At \(p=2\), \citeby[Theorem~A(3)]{RSFtwo} treats \(E_6(q),{}^2E_6(q)\). By \citeby[Theorem~A]{RSFlieTwo}, the condition holds for \(F_4(q),E_7(q),E_8(q)\). The same theorem covers \(G_2(q)\) at \(3\nmid q\), and \citeby[Theorem~8.3]{JohThesis} covers \(G_2(3^f)\).
By \citeby[Lemma~4.1(2)]{RSF}, \(\imn(S,p)\) holds with exceptional \(\operatorname{Mult}(S)\).
At the remaining \(p\), put \(d=\operatorname{ord}_p(q)\). Let \(\mathbf S_d\) be a Sylow \(d\)-torus. Except for \(F_4(2^f)\) and \(G_2(3^f)\), \citeby[Theorem~D]{RSST} gives \(\succeq_c\) for the pairs on \(\mathcal E(X,1)_{p'}\) and its image in \(\Irr(\N_X(\mathbf S_d))\) under the bijection of \citeby{SpinMa}.
If \(S=E_6(q)\) or \({}^2E_6(q)\), Corollary~\ref{exc:e6-six-assembly} gives \(\imn(S,p)\).
Moreover, Corollary~\ref{exc:e7-assemble} and Theorem~\ref{exc:e8-family}
cover \(E_7(q)\) and \(E_8(q)\), respectively.
Finally, Corollaries~\ref{exc:f4assembly} and~\ref{exc:g2-family} cover \(F_4(q)\)
and \(G_2(q)\), including the exceptional isogenies in characteristic \(2\) or \(3\).
\end{proof}

\section{Sporadic simple groups}\label{sec:sporadic}
Let \(S\) be a sporadic simple group and \(p\mid |S|\).
Write \(X\) for the universal cover of \(S\) and choose \(R\in\Syl_p(X)\).
Write \(Z=\Z(X)\), \(N=\N_X(R)\) and \(\Gamma=\Aut(X)_R\).
\citeby[slide~22]{SFSporadicTalk} attributes the \(2018\) verification of \(\imn(S,p)\) to C.~Vallejo.
At \(p=2\), \citeby[Proposition~2.1]{RSFtwo} gives \(\imn(S,2)\).
The inductive Isaacs--Navarro condition at \(\mathcal H_0\) follows from \citeby[Lemma~4.2]{RSF}.
At odd \(p\), the comparisons for \(\HH\) are on central-character fibres.
Put \(\bar R=RZ/Z\). Since \(R\) is characteristic in \(RZ\), \(N/Z=\N_S(\bar R)\). By \citeby[Theorem~3.1]{Tur}, pair \(S,N/Z\). Inflate to \(\Omega_{1_Z}\) on \(X,N\). At \(\lambda\in\Irr(Z)\), write \(\Omega_\lambda:\Irr_{p'}(X\mid\lambda)\to\Irr_{p'}(N\mid\lambda)\). By Section~\ref{sp:assembly}, on \(\Gamma\times\HH\)-orbits of \(\lambda\), these maps give \(\Omega\).

For table calculations at odd \(p\), write the group exponent as \(m=ab\) with \(a=m_p\). By \citeby[Theorem~2.1]{Nav}, the local action on \(\mu_m\) is \((\Z/a\Z)^\times\times\langle p\bmod b\rangle\). Choose \(u\) generating \((\Z/a\Z)^\times\) and take \(e\equiv(u,1)\), \(f\equiv(1,p)\) modulo \((a,b)\). In each table, the powers \(e,f\) act on a row by \(\chi(g)\mapsto\chi(g^e),\chi(g^f)\), respectively. Thus, \(\chi(g)\in\Q_p\) if both powers fix \(\chi\).

\begin{theorem}\label{sp:allfamilies}
Let \(S\) be a sporadic simple group. Then \(\imn(S,p)\) holds for every prime \(p\mid |S|\).
\end{theorem}
\subsection{The Baby Monster cover}\label{sec:baby}
Let \(S=B\) be the Baby Monster, \(X=2.B\), and \(z\) the central involution of \(X\).
By \citeby{Atlas}, \(\Out(B)=1\).
A faithful \(\chi\in\Irr(X)\) has \(\chi(z)=-\chi(1)\).
At \(p=7\), the Sylow normalizer in \(X\) has table \texttt{2.BN7} \citebyparen{CT}.

\begin{proposition}\label{prop:baby7}
Let \(V\in\Syl_7(X)\) and \(U=\N_X(V)\).
If \(\chi\in\Irr(U)\) satisfies \(\chi(z)=-\chi(1)\), then \(\chi(g)\in\Q_7\) for every \(g\in U\).
\end{proposition}
\begin{proof}
By \citeby[\texttt{2.BN7}]{CT}, \(\exp(U)=168\) and the \(27\) faithful rows satisfy \(\chi(g^{73})=\chi(g^{127})=\chi(g)\). The powers \(73,127\) give \((3,1),(1,7)\) modulo \((7,24)\). The image of \(\HH\) on \(\mu_{168}\) is generated by \(73,127\) by Section~\ref{sec:sporadic}. Thus, \(\chi(g)\in\Q_7\).
\end{proof}

\begin{lemma}\label{sp:double-cover-criterion}
Let \(S\) be a sporadic simple group with \(\Out(S)=1\), and let \(X\) be its universal cover.
Suppose that \(Z=\Z(X)=\langle z\rangle\) has order \(2\), and let \(p\) be an odd prime dividing \(|S|\).
Choose \(R\in\Syl_p(X)\), and put \(N=\N_X(R)\).
Suppose that \(\chi(g)\in\Q_p\) for every \(\chi\in\Irr_{p'}(X)\cup\Irr_{p'}(N)\) with \(\chi(z)=-\chi(1)\), and every \(g\) in the domain of \(\chi\).
Then, \(\imn(S,p)\) holds.
\end{lemma}
\begin{proof}
By Section~\ref{sec:sporadic}, \(N/Z=\N_S(RZ/Z)\)
and inflation gives an \(\HH\)-equivariant bijection on the \(1_Z\)-fibres.
Write \(\lambda\) for the character of \(Z\) with \(\lambda(z)=-1\).
The central-character part of \citeby[Theorem~B]{CS} gives \(|\Irr_{p'}(X\mid\lambda)|=|\Irr_{p'}(N\mid\lambda)|\).
Since \(\chi(g)\in\Q_p\) by hypothesis, each \(\chi\) in either \(\lambda\)-fibre is \(\HH\)-fixed.
Consequently, any bijection \(F_\lambda:\Irr_{p'}(X\mid\lambda)\to\Irr_{p'}(N\mid\lambda)\) is \(\HH\)-equivariant.
Together, the two maps give \(\Omega:\Irr_{p'}(X)\to\Irr_{p'}(N)\) over each \(\nu\in\Irr(Z)\).
Since \(R\) is characteristic in \(N\), \(\N_X(N)=N\) and \(\Aut(X)_N=\Gamma\). Sylow conjugacy gives intravariance of \(N\). Since \(\Aut(X)=\operatorname{Inn}(X)\), \(\Gamma\) acts through \(N\) on \(X,N\). Thus, for \(\psi=\Omega(\chi)\), \((\Gamma\times\HH)_\chi=(\Gamma\times\HH)_\psi\) by equivariance. Since \(\chi,\psi\) lie over \(\nu\), \citeby[Theorem~2.6(b)]{Tapp} gives \(\succeq_c\) and hence \(\imn(S,p)\).
\end{proof}

\begin{lemma}\label{lem:baby-global-fields}
Let \(X=2.B\), \(Z(X)=\langle z\rangle\) and \(p\in\{3,5,7\}\).
If \(\chi\in\Irr_{p'}(X)\) is faithful and \(g\in X\), we find \(\chi(g)\in\Q_p\).
\end{lemma}
\begin{proof}
From \(\operatorname{CT}(X)\) we compute \citeby{CT}
\(\exp(X)=m=2^5\cdot3^3\cdot5^2\cdot7\cdot11\cdot13\cdot17\cdot19\cdot23\cdot31\cdot47.\)
Then, Section~\ref{sec:sporadic} gives the powers \(e_p,f_p\), with \((a_3,a_5,a_7)=(27,25,7)\) and \((u_3,u_5,u_7)=(2,2,3)\). Write \(n_p=|\{\chi\in\Irr_{p'}(X):\chi(z)=-\chi(1)\}|\). By \citeby[\texttt{2.B}]{CT}, \((n_3,n_5,n_7)=(27,25,27)\). On these rows the table gives \(\chi(g^{e_p})=\chi(g^{f_p})=\chi(g)\). Thus, \(\chi(g)\in\Q_p\).
\end{proof}

\begin{lemma}\label{sp:lyons-borel-five}
Let \(T\) be a finite group.
Suppose that \(\operatorname{CT}(T)=\operatorname{CT}(\N_{\mathrm{Ly}}(Q))\) for \(Q\in\Syl_5(\mathrm{Ly})\) {\rm \citebyparen{CT}}.
Then, we find \(\chi(g)\in\Q_5\) for every \(\chi\in\Irr_{5'}(T)\) and \(g\in T\).
\end{lemma}
\begin{proof}
By \citeby[\texttt{LyN5}]{CT}, \(N_{\mathrm{Ly}}(Q)\) has exponent \(100\). Its \(5'\)-degree rows have degrees \(1,4,16\) with multiplicities \(16,8,1\), respectively. The table gives \(\psi(h^{77})=\psi(h)\) on each of these rows. Since \(77\equiv(2,1)\pmod{(25,4)}\), the power \(77\) generates the local action on \(\mu_{100}\) by Section~\ref{sec:sporadic}. Thus, in \(\operatorname{CT}(T)\), the corresponding entries lie in \(\Q_5\).
\end{proof}

\begin{proposition}\label{prop:baby-all}
\leavevmode\hypertarget{work-Sp30}{}
The condition \(\imn(B,p)\) holds at each \(p\mid |B|\).
\end{proposition}
\begin{proof}
Given \(P\in\Syl_p(X)\), put \(U=\N_X(P)\) and \(N=\N_B(P\langle z\rangle/\langle z\rangle)\).
At \(p=3\), choose \(P\) with \(\bar P=P\langle z\rangle/\langle z\rangle\) in \(\mathrm{Fi}_{23}\). By \citeby[\texttt{Fi23N3}]{CT}, \(\N_{\mathrm{Fi}_{23}}(\bar P)\) and \(N\) have the same table. Thus, \(N=\N_{\mathrm{Fi}_{23}}(\bar P)\).
Since \(\mathrm{Fi}_{23}\) has split preimage by \citeby[\S3]{AW}, \(U=\langle z\rangle\times N\).
The \(3'\)-degree rows of \(\operatorname{CT}(N)\) are integral \citebyparen{CT}.
Thus, on \(U\), the faithful \(3'\)-degree rows are integral.
At \(p=5\), \citeby[\texttt{2xBN5}]{CT} gives \(\operatorname{CT}(U)=\operatorname{CT}(C_2)\otimes\operatorname{CT}(N)\). The alias \(\texttt{BN5}\) denotes \(\texttt{LyN5}\). The \(25\) faithful rows of \(5'\)-degree have the form \(\varepsilon\otimes\psi\), where \(\varepsilon\) is the nontrivial character of \(C_2\). By Lemma~\ref{sp:lyons-borel-five}, \(\psi(n)\in\Q_5\) for \(n\in N\). Thus, \((\varepsilon\otimes\psi)(u)\in\Q_5\) for \(u\in U\).
If \(p=7\), Proposition~\ref{prop:baby7} gives local values in \(\Q_7\).
By Lemma~\ref{lem:baby-global-fields}, \(\Q_p(\chi)=\Q_p\) for faithful \(\chi\in\Irr_{p'}(X)\) and \(p\in\{3,5,7\}\).
By Lemma~\ref{sp:double-cover-criterion}, we obtain \(\imn(B,p)\) for \(p\in\{3,5,7\}\).
At every other odd \(p\mid |B|\), a Sylow \(p\)-subgroup of \(B\) has order \(p\) \citebyparen{Atlas}.
By Corollary~\ref{red:simple-cyclic-normalizer}, we obtain \(\imn(B,p)\).
At \(p=2\), \citeby[Proposition~2.1]{RSFtwo} gives \(\imn(B,2)\).
\end{proof}
\begingroup
\setlength{\emergencystretch}{3em}

\subsection{Higman--Sims, Mathieu and Janko}
\label{sec:hs-m22-blocks}
Let \(X\) cover \(\mathrm{HS}\) or \(M_{22}\). Suppose that \(X\lhd Y\) and \([Y:X]=2\).
Choose \(P\in\Syl_p(X)\) and put \(N=\N_X(P)\), \(U=\N_Y(P)\).
By \citeby[Lemma~1.13]{IsaacsFGT}, \(Y=XU\), so \(U/N\cong Y/X\).
Write \(c\) for the action on \(\Irr(X)\) and \(\Irr(N)\) of a representative \(u\in U\setminus N\).
Let \(\varepsilon\ne1\) be the character of \(Y/X\) and its restriction to \(U\).
By Proposition~\ref{pr:index-two}, we compare each \(\nu\)-fibre.
Given \(Z\le \Z(X)\) with \(Z\lhd Y\), the preimage of \(PZ/Z\) is \(PZ=P\times Z_{p'}\).
Since \(P\) is the unique Sylow \(p\)-subgroup of \(PZ\), we have \(\N_{X/Z}(PZ/Z)=N/Z\) and \(\N_{Y/Z}(PZ/Z)=U/Z\).
If \(Z\le\ker\chi\cap\ker\psi\), the models come from \(Y/Z,U/Z\) or \(X/Z,N/Z\).
Thus, Proposition~\ref{pr:index-two} gives \(\succeq_c\) over \(1_Z\).

\begin{proposition}[The principal block of \(M_{22}\) at three]\label{prop:sp4}
\leavevmode\hypertarget{work-Sp4}{}
Let \(X=M_{22}\), \(Y=\Aut(X)\), and \(p=3\).
The principal blocks \(B_0(X),B_0(N)\) exhaust the \(1_Z\)-sector and admit both bijections of {\rm Proposition~\ref{pr:index-two}}.
\end{proposition}
\begin{proof}
By \citeby[\S5.1.2 and Proposition~5.3]{SpCravenRouquier}, \(P\cong C_3^2\), and the automizers in \(X,Y\) are \(Q_8,\mathrm{SD}_{16}\).
For \(1\ne u\in P\), the centralizers in \(X,Y\) are \(C_3\times A_4,C_3\times S_4\).
Since \(C_Y(P)=P\), Schur--Zassenhaus gives \(N=P\rtimes Q_8\) and \(U=P\rtimes\mathrm{SD}_{16}\).

For \(E\in\{Q_8,\mathrm{SD}_{16}\}\), every character of \(P\rtimes E\) is \(\mathcal H_3\)-fixed.
Indeed, \(\Irr(Q_8)\) is rational-valued; on \(C_8\lhd\mathrm{SD}_{16}\), conjugation is the Frobenius power \(x\mapsto x^3\).
Thus, each induced irreducible is fixed, and the invariant linear characters have rational extensions.
The group \(Q_8\) acts regularly on \(\Irr(P)\setminus\{1_P\}\), since its unique involution acts by \(-I\).
Hence, a nonzero weight \(\lambda\) has \(|E_\lambda|\le2\) and extends by \(\widehat\lambda(xe)=\lambda(x)\).
The characters over \(\lambda^E\) are \(\operatorname{Ind}_{P\rtimes E_\lambda}^{P\rtimes E}(\widehat\lambda\eta)\), with \(\eta\in\Irr(E_\lambda)\).
Each \(\sigma\in\mathcal H_3\) sends \(\lambda\) to \(\lambda\) or \(\lambda^{-1}\); conjugation by \(-I\) gives inversion and fixes \(\eta\).

By \citeby[\S\S5.2, 5.4.3]{SpCravenRouquier}, the principal blocks of \(X,Y\) have splendid equivalences over \(\F_3\) with those of \(N,U\).
They lift over \(\mathbf Z_3\) by \citeby[Theorem~3.5]{SpCravenRouquier}; their character bijections are \(\mathcal H_3\)-equivariant by \citeby[Theorem~1.3]{KLcyclic}.
Thus, \(\mathcal H_3\) fixes the global characters as well.
By \citeby[\S5.2]{SpCravenRouquier}, \(\F_3N=B_0(N)\) and \(\F_3U=B_0(U)\), so Brauer correspondence gives a unique full-defect block on each side.
Height zero for the abelian defect group \(P\) identifies these characters with the \(3'\)-degree characters.
Let \(a,b\) be the lower and upper counts, and let \(f\) count the \(c\)-fixed lower characters.
Clifford theory gives \phantomsection\label{eq:sp4-index-count}\(b=2f+(a-f)/2\).
The two equivalences give equal \(a,b\), hence equal \(f\).
Match the extension pairs over the fixed parents and the \(c\)-orbits of the other parents, then inflate over \(1_Z\).
\end{proof}

\begin{proposition}[The Higman--Sims group at three and five]\label{prop:sp6}
\leavevmode\hypertarget{work-Sp5}{}\hypertarget{work-Sp6}{}\hypertarget{work-Sp7}{}\hypertarget{work-Sp8}{}\hypertarget{work-Sp9}{}
Let \(X=2.\mathrm{HS}\), \(Y=2.\mathrm{HS}.2\), \(p\in\{3,5\}\), \(P\in\Syl_p(X)\), \(N=\N_X(P)\), and \(U=\N_Y(P)\).
Both central characters of \(Z=\Z(X)\cong C_2\) admit the bijections of {\rm Proposition~\ref{pr:index-two}}. In particular, \(\imn(\mathrm{HS},p)\) holds with local subgroup \(N\).
\end{proposition}
\begin{proof}
Use \texttt{2.HS}, \texttt{2.HS.2}, their Sylow normalizer tables, and the stored class fusions in \citeby{CT}.
The orders of \(X,Y\) are \(88704000,177408000\), and their class numbers are \(42,57\).
At \(p=3\), the normalizer tables \texttt{2.HSN3}, \texttt{2.HS.2N3} have orders \(576,1152\) and class numbers \(27,36\).
At \(p=5\), the tables \texttt{5\string^(1+2):8:4}, \texttt{2.HS.2N5} have orders \(4000,8000\) and class numbers \(34,41\); the first is also named \texttt{2.HSN5}.
The group \(Y\) contains an outer involution and satisfies \(Y/Z\cong\Aut(X)\).
Both paths from \(N\) to \(Y\) give the same class fusion.

Let \(\phi\) raise \(p'\)-roots to the \(p\)-th power and fix \(\mu_p\); let \(\iota\) fix \(p'\)-roots and square the roots in \(\mu_p\).
Every class order has \(p\)-part at most \(p\), and \(2\) generates \((\mathbf Z/p)^\times\), so these operations generate the image of \(\mathcal H_p\).
An extension pair is \(\{\eta,\varepsilon\eta\}\) above a fixed parent; a moving pair is \(\{\chi,{}^c\chi\}\).
Writing \(\lambda(z)=\pm1\) for the central character and \(s\) for the transposition of a pair, the rows give the following counts on each side:
\begin{center}
\begin{tabular}{cccrcc}
\(p\)&\(\lambda(z)\)&pair type&number&\(\phi\)&\(\iota\)\\
\hline
3&\(+1\)&extension&12&\(1\)&\(1\)\\
3&\(+1\)&moving&3&\(1\)&\(1\)\\
3&\(-1\)&extension&3&\(s\)&\(1\)\\
3&\(-1\)&moving&3&\(s\)&\(1\)\\
\hline
5&\(+1\)&extension&9&\(1\)&\(1\)\\
5&\(+1\)&moving&2&\(1\)&\(1\)\\
5&\(-1\)&extension&1&\(1\)&\(s\)\\
5&\(-1\)&extension&2&\(s\)&\(s\)\\
5&\(-1\)&moving&5&\(1\)&\(1\)
\end{tabular}
\end{center}
Every pair is setwise fixed. To obtain the entries, restrict the upper rows along the stated class fusions and apply \(\phi,\iota\) to their values; a restriction is either one lower row or the sum of its two \(c\)-conjugates.
There are \(27,36\) lower and upper characters of \(3'\)-degree, respectively, and \(26,31\) of \(5'\)-degree. Thus, the table exhausts the required characters.

Match pairs within each row, choosing either orientation.
The common actions of \(\phi,\iota\) make these matches \(\mathcal H_p\)-equivariant by Lemma~\ref{lem:idx-orbit}.
The extension matches commute with \(\varepsilon\), the moving matches commute with \(c\), and all matches preserve \(\lambda\).
Proposition~\ref{pr:index-two} gives the comparison on both central fibres.
\end{proof}

\begin{proposition}[The primitive central characters of \(4.M_{22}\)]
\label{prop:sp10}
\leavevmode\hypertarget{work-Sp10}{}
With \(X=4.M_{22}\), we put \(Z=\langle z\rangle=\Z(X)\cong C_4\) and \(p=3\).
Next, we put \(\Lambda=\{\lambda\in\Irr(Z):\lambda(z)=\pm i\}\).
There is an \(\Aut(X)_P\times\mathcal H_3\)-equivariant bijection
\(\bigsqcup_{\lambda\in\Lambda}\Irr_{3'}(X\mid\lambda) \longrightarrow \bigsqcup_{\lambda\in\Lambda}\Irr_{3'}(N\mid\lambda)\)
over \(Z\).
Its pairs satisfy {\rm \hyperref[eq:triple]{\(\succeq_c\)}}, including \((\gamma,\sigma)\) in the mixed stabilizer with \(\lambda^\gamma=\lambda^\sigma=\lambda^{-1}\).
\end{proposition}
\begin{proof}
By \citeby[\S\S2.1--2.3]{SpMullerSchaps}, the normalizer is \(N=P\rtimes S\) with \(S=\langle a,b\rangle\), \(|a|=8\), \(|b|=4\) and \(aba^{-1}=b^{-1}\).
Write \(z=b^2a^2\) and \(h=b^2\).
\(S/Z\cong Q_8\) acts regularly on \(P\setminus\{1\}\), so it acts transitively on lines \(R\le P\).
Thus, the central involution \(hZ\) inverts \(P\).
The preimage of \(\Z(N/PZ)\) is \(T=Z\times(P\rtimes\langle h\rangle)\).
Over \(k=\overline{\F}_3\), take \(V\) from \citeby[\S\S2.2--2.3]{SpMullerSchaps}, with \(P\) acting through \(P/R\).
Its generator has matrix \(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\), while \(h\) acts by \(\pm\operatorname{diag}(1,-1)\) and \(z\) by \(\zeta_4 I_2\).
Take the unsigned tensor induction \(W=\operatorname{Ten}_T^N(V)\).

For group transport \(\gamma\), conjugate in \(N\) so that \(R^\gamma=R\).
A field transport also fixes \(R\).
There is one indecomposable length-two \(k[P/R]\)-module.
In an \(h\)-eigenbasis, inversion gives eigenvalues \(1,-1\), and rescaling normalizes the Jordan entry \(1\).
Thus, the signs on \(h\) may differ, also for another lift \(h'\) of inversion.
At \(z\), the scalar choices are \(\zeta_4,-\zeta_4\).
Hence, the transport gives \(V\otimes\delta\) up to conjugacy with \(\delta^2=1_T\).

We have \(\operatorname{Ten}_T^N(\delta)=1_N\).
Indeed, it is trivial on the \(3\)-group \(P\).
On \(S\), the tensor-induction character is \(\delta\) evaluated on the transfer to \(T\cap S=\langle z,h\rangle\).
The subgroup \(\langle z,h\rangle\) is central with quotient \(C_2^2\).
If \(g\in S\), the coset cycles of lengths \(1,2\) contribute \(g,g^2\), respectively, with product \(g^4\).
Since \(g^4\in\langle a^4\rangle=\langle z^2\rangle\), we have \(\delta(g^4)=1\).
Thus, \(W^{(\gamma,\sigma)}\cong W\otimes\operatorname{Ten}_T^N(\delta)\cong W\) by multiplicativity and conjugation invariance.
On \(W\), the central scalar is \(\zeta_4^4=1\).

Given a faithful simple \(M\), let \(G(M)\) be its Green correspondent.
By \citeby[\S\S2.5, 3.1]{SpMullerSchaps}, \(W\otimes_k G(M)\) has a unique indecomposable summand \(L(M)\) of \(3'\)-dimension, with multiplicity \(1\).
Since \(W^{(\gamma,\sigma)}\cong W\), uniqueness gives \(L(M)^{(\gamma,\sigma)}\cong L(M^{(\gamma,\sigma)})\).
By \citeby[Tables~1 and~3 and \S3.1]{SpMullerSchaps}, degrees \(56,56,160,160\) have distinct simple reductions \(56_a,56_b,160_a,160_b\).
For \(M=56_a,56_b\), the head or socle of \(L(M)\) is linear, giving \(1_a,1_b\), respectively.
\(L(160_a)=1_c\) and \(L(160_b)=1_d\).
Thus, the assignment \(M\mapsto1_j\) is equivariant for both transports.
Each \(1_j\) lifts uniquely to \(\psi_j\in\Irr(N)\) of \(3'\)-order.
By \citeby[Table~1]{SpMullerSchaps}, pair \(176\leftrightarrow2\) and \(560\leftrightarrow8\) in each \(\lambda\)-fibre.
Thus, degree gives equivariance.
Since \(U/N\) inverts \(Z\), no faithful parent is \(c\)-fixed.
Thus, \(f_D\) matches these parents over \(\lambda\).
Thus, Proposition~\ref{pr:index-two} gives \(\succeq_c\).
\end{proof}

\begin{proposition}[The order-two central character of \(4.M_{22}\)]
\label{prop:sp11}
\leavevmode\hypertarget{work-Sp11}{}
Let \(X=2.M_{22}\), \(Y=2.M_{22}.2\) as in {\rm \citeby[\S3]{SpDanzKulshammer}}, \(Z=\Z(X)\cong C_2\), and \(p=3\).
By {\rm Proposition~\ref{pr:index-two}}, the faithful \(3'\)-sets \(\mathcal E_Y\) and \(\mathcal D_X\) have both matchings.
Inflation to \(4.M_{22}\) gives \(\succeq_c\) over its order-two central character \(\nu_2\).
\end{proposition}
\begin{proof}
First, we write \((J,H)=(X,N)\) or \((Y,U)\), with faithful full-defect blocks \(B,b\).
On \(J/Z\) the centralizer of \(PZ/Z\) is \(PZ/Z\).
Since the odd-order lifts in \(PZ\) are unique, \(\Cen_J(P)=P\times Z\).
Thus, the maximal Brauer pair \((P,e_P)\) over \(\nu\ne1_Z\) is unique up to conjugacy, so \(B,b\) are unique.
Given \(T\in\Syl_2(H)\), we write \(H=P\rtimes T\).
Each \(\lambda\in\Irr(P)\) extends by \(\widehat\lambda(xe)=\lambda(x)\) on \(P\rtimes T_\lambda\).
Clifford theory gives degrees \([T:T_\lambda]\tau(1)\) for \(\tau\in\Irr(T_\lambda)\), which are powers of \(2\).
Thus, every block of \(H\) has full defect.
Since \(P\) is abelian, height zero gives \(\Irr(B)=\Irr_{3'}(J\mid\nu)\).

By \citeby[Theorems~4.3--4.4]{SpDanzKulshammer}, every simple \(S\) of \(B\) has trivial source and vertex \(P\).
Its Green correspondent \(G(S)\) is a simple of \(b\), since it is indecomposable in semisimple \(k[H/P]\), with \(k=\overline{\F}_3\).
The \(G(S)\) give distinct characters exhausting \(\operatorname{IBr}(b)\) since the source equivalences give \(l(B)=l(b)\).
We have \(S^{\gamma\sigma}|_H=(S|_H)^{\gamma\sigma}\) and \((\varepsilon S)|_H=(\varepsilon|_H)(S|_H)\).
Each operation carries the vertex-\(P\) summand to its counterpart. Thus, \(G(S)\) is equivariant.
The trivial-source lift \(\widetilde S\) has irreducible character since \(S\) is simple.
Since \(\varepsilon|_P=1\) and \(\sigma\) induces residue Frobenius, \(S\mapsto\widetilde S\) is equivariant.
On \(H\), they inflate from \(H/P\) over \(\nu\).
Thus, the lifts \(\widetilde S\) give the matching on \(J,H\).

The remaining \(\psi\in\Irr(H\mid\nu)\) lie over nonzero weights \(\lambda\), since \(Q_8\) is regular on \(\Irr(P)\setminus\{1_P\}\).
For such \(\lambda\), the stabilizer \(T_\lambda\) is \(Z\) downstairs and abelian of order \(4\) above, containing \(Z\).
Induction of \(\widehat\lambda\tau\) from \(P\rtimes T_\lambda\) for faithful linear \(\tau\) gives one character on \(N\) and an \(\varepsilon\)-exchanged pair on \(U\).
Ordinary McKay on \(J,J/Z\) gives \(|\Irr(B)|=|\Irr(b)|\) by subtraction \citebyparen{CS}.
Thus, the remainder is \(\{\chi_0\}\) downstairs.

On the upper sets \(\Irr(B),\Irr(b)\), compare permutation characters \(\pi_B,\pi_b\) of the finite image of \(\mathcal H_3\times\langle\varepsilon\rangle\).
For \((u,b_u)\), Brauer's second main theorem gives \(d_u\). This map evaluates \(f\) on \(us\) for \(3\)-regular \(s\in\Cen_J(u)\) and projects to \(b_u\).
Also, the combined map \(\bigoplus_u d_u\) is injective by \(3\)-sections, and surjective by \(k(B)=\sum_{(u,b_u)}l(b_u)\). The same holds for \(b\).
If \(u=1\), Green correspondence matches \(\operatorname{IBr}(B),\operatorname{IBr}(b)\).
If \(1\ne u\in P\), the subpair on \(\langle u\rangle\) below \((P,e_P)\) is unique, and the automizer contains \(Q_8\) transitive on \(P\setminus\{1\}\).
Thus, the sole nonidentity subsection \((u,b_u)\) has defect \(P\) since \(P\) is abelian.

In \(X\), the centralizer of \(u\) is \(C_3\times C_2\times A_4\).
Indeed, on \(X_4=4.M_{22}\), a centralizer lift fixes \(\widehat u\), the unique order-three lift of \(u\).
Thus, \(V=[\Cen_X(u),\Cen_X(u)]\cong C_2^2\) is normal in \(\Cen_Y(u)\) and normalized by \(\N_Y(\langle u\rangle)\).
At either level, \([V\cap\Cen_H(u),P]\le V\cap P=1\), since \(P\) normalizes \(V\) and \(\Cen_H(u)\) normalizes \(P\).
Since \(\Cen_X(P)=P\times Z\) and \(V\cap Z=1\), the intersection \(V\cap\Cen_H(u)\) is trivial.
Modulo \(Z\), the ambient centralizers are \(C_3\times A_4\) and \(C_3\times S_4\).
The \(H\)-orbit of \(u\) has size \(8\), so \([\Cen_J(u):\Cen_H(u)]=4\).
Consequently, \(\Cen_J(u)=V\rtimes\Cen_H(u)\).
See \citeby[\S\S2.1--2.2]{SpMullerSchaps}\citebyparen[\(M_{22}\)]{Atlas}.

Inflate \(b_u\) from \(\Cen_H(u)\).
Indeed, the average \(e_V=|V|^{-1}\sum_{v\in V}v\) has Brauer image \(1\) at \(P\), since \(\Cen_V(P)=1\) and \(|V|\equiv1\pmod3\).
Thus, the inflated block contains \((P,e_P)\) and is unique over \(\nu\).
If \(n\in H\) gives \(\langle u^n\rangle=\langle u\rangle\), it normalizes \(V,\Cen_H(u)\).
Thus, the projection \(\Cen_J(u)\to\Cen_H(u)\) is equivariant for \(n\).
The coefficient exponent \(j\) acts linearly by \(f(g)\mapsto f(g^j)\).
On the subsection it gives \(u\mapsto u^j\), corrected by \(n\) on both sides.
The sign contributes \(\varepsilon(s)\), which descends since \(\varepsilon|_V=1\).
Hence, both actions on \(b_u\) agree.
The subsection dimensions agree, so \(k(B)=k(b)\) also gives \(l(B)=l(b)\).

Subtract the lift permutation characters from \(\pi_B=\pi_b\).
Given a two-point set \(A\), trace \(0\) gives a swap and trace \(2\) gives the identity.
Thus, both \(2\)-point remainders are isomorphic for \(\mathcal H_3\times\langle\varepsilon\rangle\), with \(\varepsilon\) free.
Restrict the upper bijection to \(\mathcal E_Y\) and the lower one to \(\mathcal D_X\).
By Proposition~\ref{pr:index-two}, the pairs satisfy \hyperref[eq:triple]{\(\succeq_c\)}.
The projective evaluations inflate to \(4.M_{22}\), since the central involution lies in \(\ker\chi\cap\ker\psi\).
\end{proof}

Propositions~\ref{prop:sp4}, \ref{prop:sp10} and~\ref{prop:sp11} give the comparison at \(3\) over every central character of \(4.M_{22}\).
Let \(\widehat X=12.M_{22}\), choose \(R\in\Syl_3(\widehat X)\), and put \(N=\N_{\widehat X}(R)\).
By Section~\ref{sec:restriction}, \(\Z(\widehat X)_3\le\ker\chi\) for \(\chi\in\Irr_{3'}(\widehat X)\cup\Irr_{3'}(N)\).
Thus, the comparison inflates from \(4.M_{22}\).
At each other odd prime \(p\), we have that the prime-to-\(p\) covers have Sylow subgroup of order \(p\).
Thus, by Corollary~\ref{red:simple-cyclic-normalizer}, we obtain \(\imn(M_{22},p)\) there.
Together with the case \(p=2\) \citebyparen[Proposition~2.1]{RSFtwo}, this gives \(\imn(M_{22},p)\) for all \(p\mid |M_{22}|\) \citebyparen[\(M_{22}\)]{Atlas}.

\subsectionanchor{sec:mathieu-janko}

\hypertarget{work-Sp12}{}
\begin{proposition}\label{sp:m12-3}
Write \(X\lhd Y\) for the cover and extension. Given \(P\in\Syl_p(X)\), we set \(N=\N_X(P)\), \(U=\N_Y(P)\).
In {\rm Proposition~\ref{pr:index-two}}, \(c\) acts on the lower characters and \(\varepsilon\ne1\) is the character of \(Y/X\) and its restriction to \(U/N\).
If \(X=2.M_{12}\) and \(p=3\), both central fibres have comparisons on \(\N_X(P)\) satisfying {\rm \hyperref[eq:triple]{\(\succeq_c\)}}.
\end{proposition}
\begin{proof}
First, take the standard \(Y=2.M_{12}.2\) with \(Z=\langle z\rangle\) of order \(2\).
We have \(P=3^{1+2}_+\) and \(N/Z=P:T\), with \(T=C_2^2\) in \(3^2:\mathrm{GL}_2(3)\) \citebyparen[\S6.2]{SpLassueurMazza}.
On \(P/P'\), the two coordinates have weights \(t,s/t\) under \(\operatorname{diag}(s,t)\).
Thus, \(T\) acts by \(\operatorname{diag}(\pm1,\pm1)\).
Also \(U/Z=P:K\) with \(K=D_8\) \citebyparen{Atlas}.
The kernel on \(P/P'\) intersects \(T\) trivially and has order at most \(2\).
A normal subgroup of order \(2\) in \(K\) is central and lies in \(T\).
Thus, \(K\) acts by all signed permutations on \(P/P'\).

Choose a Sylow \(2\)-complement in \(U\), which contains \(Z\).
Next, lift the coordinate swap to \(w\) over class \(2\mathrm C\), with \(w^2=1\) for both lifts \citebyparen[\S2.6]{SpRoberts}.
The preimage \(\widetilde T\) is elementary abelian by splitting over \(3^2:\mathrm{GL}_2(3)\) \citebyparen[\S3.1]{SpBreuerMF}.
Take \(a\) over the first sign and set \(b=waw^{-1}\).
We have \(ab=ba\) and independent images of \(a,b\) in \(T\), and \(w^2=1\).
Thus, \(\langle a,b,w\rangle\cong K\), giving \(U=Z\times(P:K)\) and \(N=Z\times(P:T)\).

If \(L\in\{K,T\}\), Clifford theory puts each \(\psi\in\Irr_{3'}(P:L)\) over a weight \(\lambda\in\Irr(P/P')\).
Its constituents arise from \(\widehat\lambda(xe)=\lambda(x)\) on \(P:L_\lambda\) and a character \(\tau\in\Irr(L_\lambda)\).
If \(\lambda=1\), the characters of \(L\) are rational.
Otherwise, the stabilizer in \(\mathrm{GL}_2(3)\) has order \(6\), so \(|L_\lambda|\le2\).
Thus, \(\tau\) is rational and \(\lambda^\sigma\in\{\lambda,\lambda^{-1}\}\).
Conjugation by \(-I\) inverts \(\lambda\) and fixes \(\tau\).
Thus, the induced \(\psi\) are rational for both \(\nu\in\Irr(Z)\).

By Section~\ref{sec:held-mcl}, take the two powers \(881,883\) on \(X,Y\).
In \citeby[\texttt{2.M12} and \texttt{2.M12.2}]{CT}, each cut over \(\nu\) has size \(9\).
By \texttt{GaloisCyc}, both powers fix \(\Irr_{3'}(X\mid\nu),\Irr_{3'}(Y\mid\nu)\).
Ordinary McKay for \(X,Y,X/Z,Y/Z\) gives equal counts \(a,b\) on each fibre \(\nu\) \citebyparen{CS}, subtracting quotient counts for \(\nu\ne1_Z\).
By the \hyperref[eq:sp4-index-count]{index-two count}, \(f=(2b-a)/3\) parents are fixed and \((a-f)/2\) orbits are free.
Match free \(c\)-orbits equivariantly. With fixed \(\chi\), pair \(\eta,\eta'\) and \(\eta\varepsilon,\eta'\varepsilon\).
The extensions are \(\mathcal H_3\)-fixed, so Proposition~\ref{pr:index-two} gives \(\succeq_c\).
\end{proof}

\hypertarget{work-Sp13}{}
\begin{proposition}\label{sp:j2-3-5}
Let \(X=2.J_2\), \(Y=2.J_2.2\), \(p\in\{3,5\}\), \(P\in\Syl_p(X)\), \(N=\N_X(P)\), and \(U=\N_Y(P)\).
Both central characters of \(Z=\Z(X)\cong C_2\) admit the bijections of {\rm Proposition~\ref{pr:index-two}}, and hence the \(\succeq_c\) comparison.
\end{proposition}
\begin{proof}
Use \(\phi,\iota\) as in Proposition~\ref{prop:sp6}; the class orders in \citeby[\texttt{2.J2}, \texttt{2.J2.2}]{CT} have \(p\)-part at most \(p\).
The same restriction and Galois calculation gives the following pairs on the global side, with \(s\) denoting their transposition:
\begin{center}
\begin{tabular}{ccrccrcc}
&&\multicolumn{3}{c}{\(p=3\)}&\multicolumn{3}{c}{\(p=5\)}\\
\(\lambda(z)\)&pair type&number&\(\phi\)&\(\iota\)&number&\(\phi\)&\(\iota\)\\
\hline
\(+1\)&extension&3&\(1\)&\(1\)&6&\(1\)&\(1\)\\
\(+1\)&moving&3&\(s\)&\(1\)&4&\(1\)&\(s\)\\
\(-1\)&extension&3&\(s\)&\(1\)&6&\(s\)&\(1\)\\
\(-1\)&moving&3&\(s\)&\(1\)&4&\(1\)&\(s\)
\end{tabular}
\end{center}
All pairs are setwise fixed. At \(p=5\), the local tables \texttt{2.J2M8} and \texttt{2.J2.2N5} in \citeby{CT}, of orders \(600,1200\), give the same four rows; the first also has the name \texttt{2.J2N5}.
Their fusions to \(X,Y\) commute with the index-two inclusions.
The local counts are \(28,32\), equal to the global \(5'\)-degree counts, so this exhausts both sets.

For \(p=3\), put \(W=P/P'\cong\F_9^+\).
The point stabilizer \(\mathrm U_3(3)\) contains \(P:C_8\), and \(U/Z=P:\mathrm{SD}_{16}\), with \(C_8=\F_9^\times\) on \(W\) and outer conjugation cubing \(C_8\) \citebyparen[\S6.4]{SpLassueurMazza}.
The preimage of \(\mathrm U_3(3)\) is \(Z\times\mathrm U_3(3)\), whereas its extension is the isoclinic twist of \(Z\times(\mathrm U_3(3):2)\) \citebyparen[\S3.12]{SpBreuerMF}.
Consequently, \(N=Z\times(P:C_8)\), and the quotient of that extension by \(\mathrm U_3(3)\) is \(C_4\), with square subgroup \(Z\).

Every \(\psi\in\Irr_{3'}(N)\cup\Irr_{3'}(U)\) lies above a linear character of \(P\), hence has \(P'\le\ker\psi\).
At zero weight, the eight characters of \(C_8\) give two fixed parents and three moving pairs, with \(\phi\) cubing their labels and \(\iota\) acting trivially.
The nonzero weights form one free \(C_8\)-orbit and contribute one more fixed parent.
Upstairs the zero-weight characters of \(\mathrm{SD}_{16}\) are \(\mathcal H_3\)-fixed, since conjugation on \(C_8\) is cubing and invariant linears have rational extensions.
A nonzero weight has upper stabilizer of order \(2\); inversion by \(-I\) fixes its rational stabilizer label, so its two upper characters are also \(\mathcal H_3\)-fixed.
This gives the \(+1\) rows at \(3\).

Choose a faithful linear character of that quotient \(C_4\), and denote its restriction to \(U\) by \(\tau\).
Then, \(\tau|_N\) is trivial on \(P:C_8\) and nontrivial on \(Z\), so tensoring gives both faithful fibres from the trivial ones.
\(\tau^\phi=\varepsilon\tau\) and \(\tau^\iota=\tau\), since its exterior values are \(\pm i\).
Thus, the faithful moving pairs have the same lower action, and every faithful extension pair has \(\phi=s,\iota=1\), giving the remaining rows at \(3\).
Finally, match within each row. Lemma~\ref{lem:idx-orbit} makes these matches \(\mathcal H_p\)-equivariant and compatible with \(c,\varepsilon,\lambda\), so Proposition~\ref{pr:index-two} applies.
\end{proof}

\hypertarget{work-Sp14}{}
\begin{proposition}\label{sp:j3-permutation}
With \(S=J_3\), we put \(p=3\).
Next, the permutation character on \(\Syl_3(S)\) selects an \(\mathcal H_3\)-fixed extension for each \(c\)-fixed \(\chi\in\Irr_{3'}(S)\).
These extensions give the comparison on \(3.S\).
\end{proposition}
\begin{proof}
Put \(A=S:2\), \(\widetilde S=3.S\), \(Z=\Z(\widetilde S)\), and \(R\in\Syl_3(\widetilde S)\).
By Section~\ref{sec:restriction}, the \(3'\)-degree sets on \(\widetilde S\) and \(\N_{\widetilde S}(R)\) inflate modulo \(Z\).
Put \(P=R/Z\). Then, \(P/P'=\F_3^2\), \(N=P:C_8\), and \(U=P:\mathrm{SD}_{16}\).
The group \(C_8\) acts regularly on nonzero weights \(\lambda\) by \citeby[\S2]{SpMcKWales} and \citeby[Lemmas 3.1.3 and 3.3.2--3.3.4]{SpKotlica}.
On \(\Irr(C_8)\), cubing fixes only \(0,4\) modulo \(8\).
The nonzero \(\lambda\)-orbit adds one fixed character \(\psi_\lambda\).
Thus, \(u_3\) determines the action on \(N\) with \(3\) fixed rows, and \(\Irr_{3'}(U)\) is fixed pointwise.

By \(\Omega_{1_Z}\) of Section~\ref{sec:sporadic}, \(\Irr_{3'}(S)\) also has \(3\) fixed points and action kernel \(\ker u_3\).
By \citeby[Lemma 3.2.1]{SpKotlica}, the \(c\)-fixed degrees are \(1,1615,2432\), each with one \(\chi\).
Each remaining degree gives \(\{\chi,\chi^c\}\).
Degree invariance fixes the three singleton \(\chi\)'s under \(\mathcal H_3\), exhausting its fixed points.
Hence, \(u_3(\sigma)=1\) swaps every \(\{\chi,\chi^c\}\), giving \(c^{u_3(\sigma)}\).
Put \(\pi=\operatorname{Ind}_U^A1\).
Since \(A=SU\), we have \(\pi|_S=\operatorname{Ind}_N^S1\).
Its degree is \(2^4\cdot5\cdot17\cdot19\).
By \citeby[\(J_3.2\), action 2]{SpMFER}, each parent \(1\mathrm a,1615\mathrm a,2432\mathrm a\) has one extension \(\eta\) in \(\pi\), with multiplicity \(1\).
The two extensions are \(\eta,\eta\varepsilon\).
By \citeby[\texttt{J3.2}]{CT}, the powers \(25841,64603\) fix all \(9\) upper rows of \(3'\)-degree.
Also, both base actions are \(c^{u_3}\), with \(\eta^\sigma=\eta\).
Match \(\Irr_{3'}(S)\) and \(\Irr_{3'}(N)\) as in Proposition~\ref{sp:m12-3}.
The automorphisms of \(\widetilde S\) induce those of \(S\).
Since \(Z\le\ker\chi\cap\ker\psi\) on the cover, the factors \(c\) and mixed functions \(\mu\) inflate.
\end{proof}


\subsection{Held, McLaughlin, Rudvalis and Conway}
\label{sec:held-mcl}

Let \(X\lhd A\) have index \(2\) and let \(p\) be odd.
Given \(P\in\Syl_p(X)\), we put \(N=\N_X(P)\) and \(U=\N_A(P)\).
By \citeby[Lemma~1.13]{IsaacsFGT}, we obtain \(A=XU\).
Write \(c\) for the action of \(u\in U\setminus N\) on \(\Irr(X)\) and \(\Irr(N)\).
Next, we let \(\varepsilon\) denote the nontrivial character of \(A/X\) and its restriction to \(U\).
An irreducible character of \(X\) or \(N\) is called a parent.
Thus, each \(c\)-fixed parent has extensions
\(\eta,\varepsilon\eta\) on \(A\) or \(U\), as in Proposition~\ref{pr:index-two}.
Each \(c\)-orbit of size \(2\) induces one irreducible character.

\begin{lemma}[Block signs for a direct-product normalizer]\label{lem:sp15-blocksign}
\leavevmode\hypertarget{work-Sp15}{}
Suppose \(U=N\times\langle t\rangle\) with \(t^2=1\) and \(t\notin N\).
Given an \(\HH\)-equivariant bijection \(b:\Irr_{p'}(X)\to\Irr_{p'}(N)\), all these parents are fixed by \(c\).
Their extensions admit a matching above \(b\) equivariant under \(\HH\) and \(\eta\mapsto\varepsilon\eta\).
If \(b\) matches the given central characters on \(X,N\), the extensions have matching characters on \(\Z(X),\Z(N)\).
\end{lemma}
\begin{proof}
Given \(\eta\in\Irr_{p'}(A)\), the height formula gives defect \(P\) for its block \(B\).
Brauer correspondence acts by \(B\mapsto b_B\) in \(U\).
In characteristic \(p\), the idempotents \(e_\pm=(1\pm t)/2\) split \(kU\) into two summands.
Each \(b_B\) has sign \(s=\pm1\) from \(e_s\), the value at \(t\) on its characters.
The sign is \(\HH\)-fixed and flips under \(\varepsilon\).
Give \(B\) the sign of \(b_B\).
Next, in a cyclotomic splitting field \(K\), let \(\mathfrak p\mid p\).
By \citeby[Theorem~2.1]{Nav}, \(\HH\) acts through the decomposition
group at \(\mathfrak p\). Thus, Brauer correspondence is \(\HH\)-equivariant
\citebyparen[p.~1134]{Nav}. For the sign twist, put
\(\epsilon(g)=\varepsilon(g)g\) on \(kA\). The Brauer map
deletes coefficients outside \(C_A(P)\), so
\(\operatorname{Br}_P(\epsilon u)=\epsilon\operatorname{Br}_P(u)\).
Hence, the sign of \(b_B\) changes under \(\varepsilon\), and the blocks
of \(\eta\) and \(\varepsilon\eta\) have opposite signs.

If \(\chi\in\Irr_{p'}(X)\) moves under \(c\), \(\operatorname{Ind}_X^A\chi\) is irreducible of degree \(2\chi(1)\).
It is fixed by \(\varepsilon\), contradicting the opposite block signs.
On \(N\), every parent is fixed by \(c\) since \(U=N\times\langle t\rangle\).
For a \(c\)-fixed \(\chi\), exactly one extension \(\eta_+\) has block sign \(+1\).
If \(\sigma\in\HH\), the choice for \(\chi^\sigma\) is \(\eta_+^\sigma\).
For \(b(\chi)\), choose the extension \(\psi_+\) trivial on \(t\).
Next, pair \(\eta_+\) with \(\psi_+\) and pair \(\varepsilon\eta_+\) with \(\varepsilon\psi_+\).
Restriction to \(X,N\) recovers \(b\) and its central labels.
\end{proof}

\begin{lemma}[Matching parents when the upper characters are fixed]\label{lem:sp18-fixedupper}
\leavevmode\hypertarget{work-Sp18}{}
Suppose \(\Irr_{p'}(X)\) and \(\Irr_{p'}(N)\) are isomorphic as \(\HH\)-sets.
Suppose \(\HH\) fixes \(\Irr_{p'}(A),\Irr_{p'}(U)\) pointwise and
\(|\Irr_{p'}(A)|=|\Irr_{p'}(U)|.\)
Then there is a parent matching \(c\)- and \(\HH\)-equivariant.
If \(\chi^c=\chi\), the extensions match equivariantly for \(\varepsilon\) and \(\HH\).

Independently, let \(Z\le\Z(X)\cap\Z(N)\) be \(c\)-stable and \(\lambda\in\Irr(Z)\) satisfy \(\lambda^c=\lambda^{-1}\ne\lambda\). Suppose that the \(\lambda\)-fibres on \(X,N\) have equal size and every character induced from them to \(A,U\) is \(\HH\)-fixed.
Then any bijection on the \(\lambda\)-fibres extends by \(c\) to a \(\langle c,\HH\rangle\)-equivariant matching on the two inverse fibres.\label{lem:inverse-central-fibres}
\end{lemma}
\begin{proof}
If \(\chi^c=\chi\), the fixed extension \(\eta\) gives \(\chi^\sigma=\eta^\sigma|_X=\chi\) for \(\sigma\in\HH\).
If \(\chi^c\ne\chi\), its irreducible induction is fixed, so \(\HH\cdot\chi\subseteq\{\chi,\chi^c\}\).
The same holds on \(N\). Thus, \(c\) is the unique transposition on each \(\HH\)-orbit of length \(2\).
Set \(a=|\Irr_{p'}(X)|\), \(b=|\Irr_{p'}(A)|\), and let \(f\) count the \(c\)-fixed parents.
Thus, \phantomsection\label{eq:sp-outer-count}\(b=2f+(a-f)/2\).
Since \(a,b\) match locally, so does \(f\).
Keep the bijection on two-point \(\HH\)-orbits.
Next, match the \(c\)-fixed singletons and then the free \(c\)-pairs of the singletons left.
Since \(\HH\) fixes extensions, choose any \(\varepsilon\)-equivariant matching.
For the last assertion, the restriction of each induced character is \(\chi+\chi^c\).
Thus, \(\chi^\sigma\in\{\chi,\chi^c\}\), and its central character \(\lambda^\sigma\) determines which alternative occurs.
This rule is the same on both sides, proving the assertion.
\end{proof}

Take \(X=\mathrm{He}\), \(A=\mathrm{He}{:}2\), and \(p=3\).
Let \(Q=\langle x\rangle\) with \(x\) in class \(3\mathrm A\).
By \citeby[pp.~104--105]{Atlas}, \(H=\N_X(Q)\) has shape \(3.S_7\).
\(\N_A(Q)=H\times\langle t\rangle\) for an exterior involution \(t\) \citebyparen[\texttt{He.2}, maximal subgroup \(6\)]{CT}.
A Sylow \(3\)-subgroup \(P\) of \(H\) is Sylow in \(X\) and extraspecial of order \(27\).
Since \(Q\le P\) centralizes \(P\), we have \(Q=\Z(P)\).
Thus, \(U=\N_{\N_A(Q)}(P)=N\times\langle t\rangle\).
The multiplier of \(X\) is trivial by \citeby{Atlas}.
By Section~\ref{sec:sporadic}, \(\Omega_{1_Z}\) pairs
\(\Irr_{3'}(X)\) with \(\Irr_{3'}(N)\).
By Lemma~\ref{lem:sp15-blocksign}, both matchings exist.
Thus, \(\imn(X,3)\) follows from Proposition~\ref{pr:index-two}.

\hypertarget{work-Sp16}{}\hypertarget{work-Sp17}{}
By Section~\ref{sec:sporadic}, choose \(e,f\) for \(A,U\) in \citeby{CT}. With \texttt{GaloisCyc}, both powers fix \(\Irr_{p'}(A)\) and \(\Irr_{p'}(U)\) pointwise. The rightmost column gives \(|\Irr_{p'}(A)|=|\Irr_{p'}(U)|\).
\[
\begin{array}{c l l r r r}
p & \text{Table of }A & \text{Table of }U & (e,f)\text{ on }A & (e,f)\text{ on }U & \text{Size}\\
\hline
5&\text{\texttt{He.2}}&\text{\texttt{He.2N5}}&(17137,17141)&(97,101)&20\\
7&\text{\texttt{He.2}}&\text{\texttt{He.2N7}}&(20401,24487)&(31,1)&25\\
3&\text{\texttt{McL.2}}&\text{\texttt{McL.2N3}}&(15401,24643)&(29,19)&18\\
5&\text{\texttt{McL.2}}&\text{\texttt{McL.2N5}}&(22177,22181)&(97,101)&20\\
5&\text{\texttt{3.McL.2}}&\text{\texttt{3.McL.2N5}}&(22177,22181)&(97,101)&33
\end{array}
\]
Thus, the map \(\Omega_{1_Z}\) pairs the lower sets at \(p=5,7\) for \(\mathrm{He}\) and \(p=3,5\) for \(\mathrm{McL}\).
By Lemma~\ref{lem:sp18-fixedupper}, both matchings give \(\succeq_c\) via Proposition~\ref{pr:index-two}.
For \(\mathrm{He}\), these primes and \(p=3\) exhaust the odd primes with noncyclic \(P\) \citebyparen[pp.~104--105]{Atlas}.
If \(X=\mathrm{McL}\) and \(p=3\), the comparison inflates to \(3.\mathrm{McL}\) by \citeby[Lemma~5.1]{JohDefining}.

\hypertarget{work-Sp19}{}
At \(p=5\), take \(X=3.\mathrm{McL}\), \(A=3.\mathrm{McL}.2\), and \(Z=\Z(X)\cong C_3\).
By \citeby[Proposition~7.4 and Tables~I--II]{SpAnEaton}, \(N=Z\times\N_{\mathrm{McL}}(PZ/Z)\).
The fusions in \citeby{CT} show that \(c\) inverts \(Z\); each faithful fibre has \(13\) rows in \texttt{3.McL}, \texttt{3.McLN5}.
The preceding table fixes their inductions. Apply the inverse-fibre assertion of Lemma~\ref{lem:inverse-central-fibres}, together with the inflated comparison over \(1_Z\) and Proposition~\ref{pr:index-two}.

\subsectionanchor{sp:ru-co}
\hypertarget{work-Sp20}{}\hypertarget{work-Sp21}{}
\begin{proposition}\label{sp:rudvalis-conway}
Let \(S=\mathrm{Ru}\) with \(p\in\{3,5\}\), or \(S=\mathrm{Co}_1\) with \(p\in\{3,5,7\}\).
Put \(X=2.S\), \(Z=\Z(X)\) and \(M=\N_X(P)\) for \(P\in\Syl_p(X)\).
Then for each \(\lambda\in\Irr(Z)\), the \(\HH\)-sets \(\Irr_{p'}(X\mid\lambda)\) and \(\Irr_{p'}(M\mid\lambda)\) are isomorphic.
\end{proposition}
\begin{proof}
At \(\lambda=1_Z\), take \(\Omega_{1_Z}\) from Section~\ref{sec:sporadic},
with \(M/Z=\N_S(PZ/Z)\).
For \(\lambda\ne1_Z\), we put \(\mathcal X=\Irr_{p'}(X\mid\lambda)\) and \(\mathcal Y=\Irr_{p'}(M\mid\lambda)\).
By \citeby{CT}, at \(p=3,5\) the \(\mathrm{Ru}\) tables for \(M\) are \(\text{\texttt{(2x3\string^(1+2)\string_+:8):2}}\) and \(\text{\texttt{5\string^(1+2):(4x4):4}}\), respectively. At \(p=3,5,7\) the \(\mathrm{Co}_1\) tables are \(\text{\texttt{2xCo1N3}}\), \(\text{\texttt{2xCo1N5}}\), \(\text{\texttt{2x7\string^2:(3x2A4)}}\), respectively. The class orders give \(m=\exp(X)=2^4\cdot3\cdot5\cdot7\cdot13\cdot29\) for \(\mathrm{Ru}\) and \(m=2^4\cdot3^2\cdot5\cdot7\cdot11\cdot13\cdot23\) for \(\mathrm{Co}_1\). In all cases \(\exp(M)\mid m\). By Section~\ref{sec:sporadic}, take \(u=2\) at \(3,5\) and \(u=3\) at \(7\) for the actions \(\sigma_e,\sigma_f\).
In the global tables of \citeby{CT}, \(z\) has class number \(2\). Under the stored fusions, \(2\) maps to \(2\). Thus, the rows \(r\) satisfy \(r_2=-r_1\) and \(p\nmid r_1\). By \citeby{CT}, \(\sigma_e\) fixes every selected row.
If \((S,p)=(\mathrm{Ru},3)\), \(\sigma_f\) fixes \(3\) characters and has \(3\) orbits of size \(2\) on each set.
If \((S,p)=(\mathrm{Ru},5)\), it fixes all \(20\) characters on either side.
For \(S=\mathrm{Co}_1\), \(\sigma_f\) fixes all \(27,25,27\) characters for \(p=3,5,7\), respectively.
Since \(\sigma_e\) acts trivially, the image of \(\HH\) on
\(\mathcal X\sqcup\mathcal Y\) is cyclic. At orbit length \(d\),
the stabilizer is the preimage in \(\HH\) of the unique
subgroup of index \(d\). Thus, the matching counts
give an \(\HH\)-equivariant bijection \(\mathcal X\to\mathcal Y\).
\end{proof}

\subsection{The Suzuki cover at \texorpdfstring{\(3,5\)}{3,5}}\label{sp:suz}
\hypertarget{work-Sp22}{}
\begin{proposition}\label{sp:suz5}
Let \(X=6.\mathrm{Suz}\) and \(Y=6.\mathrm{Suz}.2\le\mathrm{Co}_0\).
Then at \(p=5\), every \(\zeta\in\Irr(\Z(X))\) admits the comparison of {\rm Proposition~\ref{pr:index-two}}, with \(\zeta^c=\zeta^{-1}\) for the outer action \(c\).
\end{proposition}
\begin{proof}
With \(S=\mathrm{Suz}\), we put \(A=S:2\) and \(P=C_5^2\).
Given \(\sigma\in\mathcal H_5\), we let \(m\) be its unramified exponent and set \(\sigma(\sqrt5)=(-1)^{h(\sigma)}\sqrt5\), with \(h(\sigma)\in\{0,1\}\).
If \(t\) is exterior of class \(2\mathrm C\), \(\Cen_A(t)=(J_2.2)\times\langle t\rangle\), with \(J_2.2\le S\).
By \citeby{Atlas} and \citeby{CT}, \(\N_S(P)=\N_{J_2.2}(P)=P:(C_4\times\mathfrak S_3)\) and \(\N_A(P)=\N_S(P)\times\langle t\rangle\).
The preimage of \(J_2.2\) in \(X\) is \(C_3\times(2.J_2.2)\), locally \(C_3\times Q\) with \(Q=\N_{2.J_2.2}(P)\).
The outer action inverts \(C_3\) and normalizes \(2.J_2.2\).
Indeed, \(2.J_2\) is perfect with index \(2\), so \(\operatorname{Hom}(2.J_2.2,C_3)=1\).

Write \(z\) for the central involution of \(2.J_2.2\) and \(\delta\) for its quotient sign.
In \(2.\mathrm{Suz}.2\), a lift \(\widetilde t\) has centralizer order \(2^9\cdot3^3\cdot5^2\cdot7=|\Cen_A(t)|\).
Conjugation by \(\widetilde t\) is trivial modulo \(z\), so \(g\mapsto[\widetilde t,g]\) defines a sign on \(2.J_2.2\).
If the sign were trivial on \(2.J_2.2\), we have that the preimage of \(\Cen_A(t)\) would centralize \(\widetilde t\), giving order \(2|\Cen_A(t)|\).
Thus, the sign is \(\delta\).
By \citeby[Lemma~1.13]{IsaacsFGT}, \(2.J_2.2=(2.J_2)Q\),
since \(P\in\Syl_5(2.J_2)\).
Hence, \(\delta|_Q\ne1\).
Given \(\psi\in\Irr_{5'}(Q)\) with central parity \(a\in\{0,1\}\), this gives \(\psi^c=\delta^a\psi\).
By the table in the proof of Proposition~\ref{sp:j2-3-5}, \(\psi^\sigma=\delta^{am}\psi\).
If the \(J_2\)-normalizer parent is invariant, \(\delta^{am}\) is the extension sign on \(\psi\).
Otherwise, its induction is \(\delta\)-fixed, and the pair is \(\sigma\)-stable.
Since \(5\equiv-1\pmod3\) on \(C_3\), the full action on \(C_3\times Q\) is \(c^m\).

Let \(|\zeta|\in\{3,6\}\). Since \(c\) inverts \(\zeta\), each induction to \(Y\) is irreducible.
The table exponent is \(720720\) \citebyparen[\texttt{6.Suz.2}]{CT}.
By Section~\ref{sec:sporadic}, the Galois exponents at \(5\) are \(576577,576581\).
By the stored fusion \(X\to Y\), the \(64\) parents in these fibres give \(32\) inductions.
Both powers fix these \(32\) rows by \texttt{GaloisCyc}.
Thus, \(\chi^\sigma\in\{\chi,\chi^c\}\), and the central label gives \(\chi^\sigma=c^m\chi\).

For \(d\mid6\), we let \(Z_{6/d}\le\Z(X)\) have order \(6/d\).
The McKay count \(N_d\) on \(X/Z_{6/d}\) includes all labels of order dividing \(d\).
Thus, \(n_d=N_d-\sum_{e\mid d,\ e<d}n_e\) counts labels of exact order \(d\) by their characters.
The same \(N_d\) locally gives the same \(n_d\).
Since \(c\) exchanges \(\zeta,\zeta^{-1}\), the counts coincide over each \(\zeta\).
Match over \(\zeta\) and transport by \(c\) to \(\zeta^{-1}\).
If \(\zeta=1\), \(\N_A(P)=\N_S(P)\times\langle t\rangle\).
Apply Lemma~\ref{lem:sp15-blocksign} with Turull's bijection on \(\chi,\psi\).
If \(|\zeta|=2\), put \(X_2=2.\mathrm{Suz}\) and \(Y_2=2.\mathrm{Suz}.2\).
By the fusion in \citeby{CT}, restrict the \(5'\)-degree rows of \(Y_2\) to \(X_2\).
By scalar products, \(c\) moves \(12\) spin parents and fixes \(4\).
For moving \(\chi\), the first power fixes \(\chi\), and the second gives \(\chi^c\).
Both powers fix the other \(4\).
On their extensions, \(576577\) swaps the rows and \(576581\) fixes both.
Since \(576577\equiv2\pmod5\) and \(576581\equiv1\pmod5\), the extension sign is \(\varepsilon^{h(\sigma)}\).
Thus, the spin parents satisfy \(\chi^\sigma=\chi^{c^m}\).

Locally in \(Y_2\), put \(U_2=\N_{Y_2}(P)=Q\langle\widetilde t\rangle\) and \(L=\N_{2.J_2}(P)=\ker(\delta|_Q)\); choose \(s\in Q\setminus L\).
A faithful \(c\)-fixed parent has the form \(\psi=\operatorname{Ind}_L^Q\theta\), with \(\theta^s\ne\theta\), since \(\psi^c=\delta\psi\).
The table in the proof of Proposition~\ref{sp:j2-3-5} gives \(\theta^\sigma=\theta\) if \(h(\sigma)=0\), and \(\theta^\sigma=\theta^s\) otherwise.
The lift \(\widetilde t\) centralizes \(L\), satisfies \([\widetilde t,s]=z\), and has \(\widetilde t^2=z^e\) for \(e\in\{0,1\}\).
Thus, \(H=L\langle\widetilde t\rangle\) is normal of index \(2\) in \(U_2\).
Choose \(\xi\in\mu_4\) with \(\xi^2=(-1)^e\), and extend \(\theta\) to \(\theta_\xi\) on \(H\) by letting \(\widetilde t\) act as \(\xi I\).
The characters \(\eta_{\pm\xi}=\operatorname{Ind}_H^{U_2}\theta_{\pm\xi}\) are irreducible extensions of \(\psi\), and \(\eta_{-\xi}=\varepsilon\eta_\xi\).
Every \(\sigma\in\mathcal H_5\) fixes \(\xi\). If \(h(\sigma)=0\), it fixes \(\theta_\xi\) and hence \(\eta_\xi\).
Otherwise, it replaces \(\theta\) by \(\theta^s\); conjugating back by \(s\) changes the scalar at \(\widetilde t\) from \(\xi\) to \(-\xi\), since \(z\) acts as \(-1\).
Therefore, \(\eta_\xi^\sigma=\varepsilon^{h(\sigma)}\eta_\xi\), the required local extension sign, which inflates to \(U\).
The spin counts \(a,b\) follow from McKay for \(X_2,Y_2\) by subtracting counts for \(S,A\).
Thus, the \hyperref[eq:sp4-index-count]{index-two count} gives \(f\), the number of \(c\)-fixed parents.
Match \(\{\chi,\chi^c\}\) with \(c^m\) and \(\{\eta,\varepsilon\eta\}\) with \(\varepsilon^{h(\sigma)}\).
Thus, Proposition~\ref{pr:index-two} gives the comparison at \(p=5\) for every \(\zeta\).
\end{proof}

\hypertarget{work-Sp23}{}
\begin{proposition}\label{sp:suz3}
If \(p=3\), the comparison on \(X=2.\mathrm{Suz}\) holds over both central characters \(\lambda\) and inflates to \(6.\mathrm{Suz}\).
\end{proposition}
\begin{proof}
On \(6.\mathrm{Suz}\) and its normalizer, Section~\ref{sec:restriction} gives \(C_3\le\ker\chi\) for each \(3'\)-degree character \(\chi\).
Hence, we set \(X=2.\mathrm{Suz}\) and \(Y=2.\mathrm{Suz}.2\).
Put \(V=3^5\) and \(D\in\Syl_3(M_{11})\).
In \(H=V:(M_{11}\times\langle t\rangle)\le\mathrm{Suz}.2\), we set \(P=V:D\).
Then, \(\N_H(P)=V:(\N_{M_{11}}(D)\times\langle t\rangle)\), with \(\N_{M_{11}}(D)=3^2:\mathrm{SD}_{16}\).
Since \(|\N_H(P)|=2^5\cdot3^7=2|\N_{\mathrm{Suz}}(P)|\), it equals \(\N_{\mathrm{Suz}.2}(P)\).
By \citeby{CT}, \(\mathrm{Ly}\) has a maximal subgroup of shape \(H\) with the same action on \(V\).
Its Sylow normalizer has order \(2^5\cdot3^7\), so Ostermann gives the Sylow \(3\)-normalizer table for \(\mathrm{Ly}\).

The lift of \(V:M_{11}\) in \(X\) is \(\langle z\rangle\times(V:M_{11})\).
Since \(V\) is nontrivial irreducible under perfect \(M_{11}\), \(V:M_{11}\) is perfect.
Thus, its complement to \(\langle z\rangle\) is unique.
The exterior involution \(t\in2\mathrm D\) centralizes \(M_{11}\), with \(11\nmid|\Cen(2\mathrm C)|\) excluding \(2\mathrm C\).
In \(Y\), the square map acts by \(63\mapsto 1\), so \(\widetilde t^2=1\).
It normalizes the unique complement \(V:M_{11}\), and adjoining \(\widetilde t\) extends it over \(H\).
Thus, both local splittings over \(\langle z\rangle\) are compatible.

By \citeby[\texttt{LyN3}]{CT}, its exponent is \(72\).
By \texttt{GaloisCyc}, powers \(65,19\) fix all \(27\) rows of \(3'\)-degree.
Thus, for either local sign, \(\HH\) fixes the \(3'\)-degree rows.
By \citeby[\texttt{2.Suz.2}]{CT}, the exponent of \(Y\) is \(720720\).
The exponents \(320321,80083\) fix all \(54\) rows of \(3'\)-degree.
Each sign on \(X\) has \(18\) such rows, with \(12\) fixed by \(320321\) and all fixed by \(80083\) \citebyparen[\texttt{2.Suz}]{CT}.
Since the inductions to \(Y\) are fixed, each \(\HH\)-orbit on \(X\) has size at most \(2\).
Thus, the two sectors are \(\HH\)-isomorphic.

Transport Turull's map for \(S=\mathrm{Suz}\) with the local sign \(\lambda(z)\).
In each sector, both sides give \((a,b)=(18,27)\) \citebyparen[\S6.6 for the global counts]{SpHimstedt}.
Thus, Lemma~\ref{lem:sp18-fixedupper} and Proposition~\ref{pr:index-two} give \(\succeq_c\) on \(X\) over both signs.
After inflation across \(C_3\), the scalar at a lift of \(x\) is the scalar at \(x\).
If \(p\in\{7,11,13\}\), the Sylow subgroups of \(\mathrm{Suz}\) have order \(p\) \citebyparen{Atlas}, so Corollary~\ref{red:simple-cyclic-normalizer} applies.
At \(p=2\), apply \citeby[Proposition~2.1]{RSFtwo}.
\end{proof}

\subsection{Covers of sporadic simple groups}
\label{sec:sporadic-fischer-onan}
\begin{proposition}\label{sp:remaining-covers}
Let \(S\in\{\mathrm{O'N},\mathrm{HN},\mathrm{Fi}_{22},\mathrm{Fi}'_{24}\}\).
Then \(\imn(S,p)\) holds for every odd prime \(p\) for which a Sylow \(p\)-subgroup of \(S\) is noncyclic.
\end{proposition}
\begin{proof}
By \citeby{Atlas}, the relevant primes are \(3,7\) for \(\mathrm{O'N}\), \(3,5\) for \(\mathrm{HN},\mathrm{Fi}_{22}\), and \(3,5,7\) for \(\mathrm{Fi}'_{24}\).
Put \(A=\Aut(S)\), so \([A:S]=2\).
If \(P\in\Syl_p(S)\), we set \(N=\N_S(P)\) and \(U=\N_A(P)\).
Write \(c\) for the action of \(u_0\in U\setminus N\) on \(\Irr(N)\), and \(\varepsilon\) for the sign of \(U/N\).
Let \(Y\to A\) have kernel \(Z=\Z(X)\) and preimage \(X\) of \(S\). If \(R\in\Syl_p(X)\) maps to \(P\), then \(R\) is characteristic in \(RZ\). Thus, the preimages of \(N,U\) are \(\N_X(R),\N_Y(R)\).
The counts over \(\lambda\in\Irr(Z)\) agree by \citeby[Theorem~B]{CS}.

The following table records the common \(p'\)-degree count \(n\) on \(A,U\) and the two coefficient powers from Section~\ref{sec:sporadic} that fix these rows.
The symbol \(\Q\) means that the selected rows are rational-valued; the \(\mathrm{Fi}'_{24}\) entry at \(3\) is proved below.
Use \texttt{ON.2}, \texttt{ON.2N7}, \texttt{HN.2}, \texttt{HN.2N3}, \texttt{HN.2N5}, \texttt{F3+.2}, \texttt{F3+.2N5}, and \texttt{F3+.2N7} in \citeby{CT}; \texttt{HN.2N5} is an alias of \texttt{LyN5}, treated in Lemma~\ref{sp:lyons-borel-five}.
\begin{center}
\begin{tabular}{ccrcc}
\(S\)&\(p\)&\(n\)&powers on \(A\)&powers on \(U\)\\
\hline
\(\mathrm{O'N}\)&7&25&\((3109921,1554967)\)&\((73,127)\)\\
\(\mathrm{HN}\)&3&27&\((292601,2048203)\)&\(\Q\)\\
\(\mathrm{HN}\)&5&25&\((1685377,1158701)\)&\((77,1)\)\\
\(\mathrm{Fi}'_{24}\)&3&81&\((12712379681,23608705123)\)&\(\Q\)\\
\(\mathrm{Fi}'_{24}\)&5&100&\((9806692897,9806692901)\)&\((97,101)\)\\
\(\mathrm{Fi}'_{24}\)&7&35&\((3502390321,14009561287)\)&\((73,43)\)
\end{tabular}
\end{center}
On the trivial central fibre, \(\Omega_{1_Z}\) from Section~\ref{sec:sporadic} and Lemma~\ref{lem:sp18-fixedupper} give both matchings.

\hypertarget{work-Sp24}{}
Take \(S=\mathrm O'N\), \(A=S.2\), \(X=3.S\) and \(Y=3.S.2\).
At \(p=7\), choose \(R\in\Syl_7(X)\) and put \(M=\N_X(R)\).
The same powers \((3109921,1554967)\) fix the \(7'\)-degree rows of \texttt{3.ON}, and \((73,43)\) fix those of \texttt{3.ONN7} in \citeby{CT}.
The class fusions show that \(c\) inverts \(\Z(X)\); each faithful fibre has \(20\) rows on \(X,M\).
Match within one fibre and extend by \(c\) over its inverse. These maps preserve the central labels and commute with \(\mathcal H_7\).

\hypertarget{work-Sp25}{}
At \(p=3\), Section~\ref{sec:restriction} gives \(\Z(X)\le\ker\chi\) for \(3'\)-degree rows on \(X,\N_X(R)\), with \(R\in\Syl_3(X)\).
By Clifford theory, this holds on \(Y,\N_Y(R)\).
Thus, take the quotient tables of \(S,A,N,U\) in \citeby[\texttt{ON}, \texttt{ON.2}, \texttt{ONN3}, \texttt{ON.2N3}]{CT}.
By Section~\ref{sec:sporadic}, the exponents on \(A,U\) are \(3628241,3628243\) and \(41,43\), respectively.
Since \(e\) fixes the rows, take Frobenius \(F\). By \citeby[Theorem~4.3]{GomezTabernerSporadic}, restriction from \(A,U\) gives both types on \(S,N\). By \citeby{CT}, \(F\) acts as follows. On \(S,N\), take two \(c\)-pairs with \(F=1\) and two with \(F=c\). The extension rows give four \(\varepsilon\)-pairs with \(F=1\), four with \(F=\varepsilon\), and one regular orbit under \(\langle F,\varepsilon\rangle\cong C_2^2\).
The matchings inflate to \(X\).

\hypertarget{work-Sp26}{}
For \(S=\mathrm{HN}\), the multiplier is trivial \citebyparen{Atlas}, so the table settles both primes.

\hypertarget{work-Sp27}{}

Next, we put \(S=\mathrm{Fi}_{22}\), \(A=S.2\), \(X=2.S\) and \(Y=2.S.2\). By \citeby[Lemma~5.1]{JohDefining}, at \(p=3\) the \(p'\)-cover \(X=2.S\) suffices. By \citeby[\texttt{2xFi22N3} and \texttt{2xFi22N5}]{CT}, the preimages split at \(3,5\). By fusions in \(6.S.2\) \citebyparen{CT}, the quotients by subgroups of \(\Z(6.S)\) of orders \(3,2\) give \(2.S.2,3.S.2\).
At \(p=3\), \citeby[Table~11, row \(k(1,d,u)\)]{SpFi22AO} gives \(18\) faithful global parents at defect \(9\), with \(4\) at \(u=2\). At \(p=5\), \citeby[proof of Theorem~7.1, case~(1)]{SpFi22AO} gives \(20\) faithful parents of defect \(2\) on each side. Of these, \(2\) per residue have \(u=2\). In these counts, \(u=2\) means that \(c\) fixes the parent.

By Section~\ref{sec:sporadic}, take \(e,f\) on \(X,Y\) in \citeby{CT}.
At \(3\), the powers are \(320321,80083\).
At \(5\), they are \(576577,576581\).
By \texttt{GaloisCyc}, both fix \(\Irr_{p'}(X\mid\lambda)\).
By the fusion \(X\to Y\), compute the twist \(\varepsilon\eta\) of each upper \(\eta\).
On faithful rows of \(Y\), each listed power \(k\) acts by \(\eta\mapsto\eta\) if \(k\equiv1\pmod3\) and by \(\eta\mapsto\varepsilon\eta\) if \(k\equiv-1\pmod3\).
Thus, \(\sigma(\zeta_3)\) determines the extension sign.

At \(3\) the Borel \(P\rtimes H\) of \(\Omega_7(3)\) has order \(4\cdot3^9\). The good-prime commutator formula gives \(W=P/P'=\bigoplus_{i=1}^3W_{\alpha_i}\) for the simple roots of \(B_3\). The spinor norm equation \(\alpha_1\alpha_2^2\alpha_3^3=1\) gives torus signs \((u,v,u)\) on \(W\). Next, let \(a,b\in H\) act by \(-I\) on the \(u\)-lines and \(v\)-line, respectively.
The parabolic for \(\alpha_1\) has radical \(V\) of order \(3^5\). By \citeby[Table~1, row \(3^5\)]{SpFi22AO}, the lower group is \(V:\mathrm U_4(2).2\). By \citeby[\texttt{Fi22.2M10}]{CT}, the upper group is \(V:(2\times\mathrm U_4(2).2)\). Its complementary central involution \(t\) acts scalarly on irreducible orthogonal \(V\). Exterior centralizers exclude \(P\le\Cen_S(t)\), so \(t|_V=-I\). \(t\) centralizes the lower Levi \(L_0\), with \(L_0\) as a graph subgroup. Hence, \(t\) gives \(W_{\alpha_1}\mapsto -W_{\alpha_1}\) alone. The complement \(H\times\langle t\rangle\) gives all signs on \(W\).
All stabilizer labels have values in \(\{1,-1\}\).
\(ab=-I\) returns \(-\beta\) to \(\beta\) and fixes its label.
Thus, the \(3'\)-degree rows of \(U\) are rational.
By \citeby[\texttt{Fi22.2}]{CT}, \(320321,80083\) fix the \(27\) rows of \(\Irr_{3'}(A)\).
By Lemma~\ref{lem:sp18-fixedupper}, the quotient satisfies \(\succeq_c\).

At faithful \(\lambda\), lift \(t\) to \(Y\) and put \(\Z(X)=\langle z\rangle\). In the quotient parabolic \(V:(C_2\times L_0)\), with \(L_0\simeq\mathrm U_4(2).2\), let \(\xi\) be the sign on \(L_0/\mathrm U_4(2)\), trivial on \(t,V\). On the \(B_2\) Levi the spinor norm is \(\alpha_2\alpha_3^2=\alpha_2\), so \(\xi(a)=1\) and \(\xi(b)=-1\). For exterior involutions with \(\xi=1\), columns \(5,8,16\) of \texttt{Fi22.2M10} fuse to \(61,60,61\) in \(A\). Those with \(\xi=-1\) have columns \(71,77\), both fusing to \(62\) by \citeby{CT}. The lifts in \(Y\) have orders \(2,2,4\) at \(60,61,62\), respectively. Thus, \(t^2=(at)^2=1\) and \((bt)^2=z\). Since \(a^2=b^2=1\) in the split preimage, \([t,h]=z^{d(h)}\) has \(d(a)=0,d(b)=1\).
Consider a faithful \(c\)-fixed parent above a weight \(\beta\in W^*\).
Write \(\beta=(\beta_1,\beta_2,\beta_3)\); its stabilizer \(H_\beta\) lies in \(\ker d\).
If \(\beta_2=0\), then \(b\in H_\beta\), contradicting \(d(b)=1\). Hence, \(\beta_2\ne0\).
Since \(t\) fixes \(\beta_2\), a transporter from \(t\beta\) to \(\beta\) lies in \(\langle a\rangle\).
The resulting lift \(r=t\) or \(at\) therefore squares to \(1\) and centralizes \(H_\beta\).
Extend the weight trivially across \(r\) and use its rational stabilizer label.
The inversion transporter \(ab\) changes \(r\) to \(zr\); since \(z\) acts by \(-1\), coefficient inversion on \(\zeta_3\) exchanges the two extensions.
By \citeby[\texttt{2xFi22N3}]{CT}, all \(18\) faithful parents are \(\HH\)-fixed.
The global fixed-parent count, \citeby[Theorem~B]{CS} and the index-two count give \(4\) fixed parents and \(7\) moving pairs on both sides.
Match by these actions.

At \(5\), \citeby[Table~1, row \(5^2\)]{SpFi22AO} gives \(N_0=V:K\), with \(V=C_5^2=\Cen_S(V)\), \(K=4.\mathfrak S_4\le\mathrm{GL}(V)\), and \(U_0=N_0\times C_2\).
The normal \(C_4\) in \(K\) is scalar: otherwise \(K\) permutes its two eigenlines and has order at most \(32\), contrary to \(|K|=96\).
Thus, it is \(\F_5^\times I\).
The \(20\) rows over each central sign on \(\N_X(P)=\langle z\rangle\times N_0\) are \(\HH\)-fixed by \citeby[\texttt{2xFi22N5}]{CT}; Lemma~\ref{lem:sp15-blocksign} settles the trivial sign.

Put \(\widehat N=\N_X(P)\) and \(\widehat U=\N_Y(P)\), and lift the exterior involution to \(t\in\widehat U\).
Its action on the split preimage is \([t,n]=z^{d(n)}\), with a sign \(\delta=(-1)^d\) on \(N_0\), nontrivial by the fixed-parent count.
The projective image of \(K\) is \(\mathfrak S_4\not\le\mathrm{PSL}_2(5)\), so \(\det K=\F_5^\times\).
Its derived subgroup maps onto \(\mathfrak A_4\) and contains \(-I\), the commutator of quaternion lifts. Hence, \(K'=\mathrm{SL}_2(3)\).
Since \([V,-I]=V\), we obtain \((N_0)_{\mathrm{ab}}=C_4\), \(\delta=\det^2\), and \(K_0:=\ker(\delta|_K)=C_4\circ\mathrm{SL}_2(3)\).

Let \(Q_8\lhd\mathrm{SL}_2(3)\) be its quaternion subgroup, and inflate \(1\ne\omega\in\Irr(K_0/(C_4Q_8))\) to \(K_0\).
For \(j=0,1,2,3\), take \(\rho_j\in\Irr(K_0)\) with scalar \(i^j\) on a generator of \(C_4\), using the trivial character of \(\mathrm{SL}_2(3)\) for even \(j\) and its unique rational degree-two character for odd \(j\).
The character table of \(\mathrm{SL}_2(3)\) shows that \(\rho_j\omega\ne\rho_j\omega^{-1}\) \citebyparen{CT}.
Conjugation by \(s\in K\setminus K_0\) fixes \(\rho_j\) and inverts \(\omega\), as does Frobenius at \(5\); inertia fixes both.
Inflate these characters across \(V\). For the faithful \(\lambda\in\Irr(\langle z\rangle)\), the four characters
\(\lambda\otimes\operatorname{Ind}_{V:K_0}^{N_0}(\rho_j\omega)\)
are distinct \(c\)-fixed parents on \(\widehat N\).
They exhaust those parents: the global count above, the index-two count and \citeby[Theorem~B]{CS} give exactly four locally.

Set \(\widehat L=\langle z\rangle\times(V:K_0)\) and \(\theta_j=\lambda\otimes\rho_j\omega\), inflated to \(\widehat L\).
Then \([t,\widehat L]=1\), \([t,s]=z\), and \(t^2\in\langle z\rangle\).
Apply the index-two induction calculation in the proof of Proposition~\ref{sp:suz5}, with \(Q=\widehat N\) and \(L=\widehat L\).
Since \(\theta_j^\sigma=\theta_j^{s^{b(\sigma)}}\), where \(\sigma(\zeta_3)=\zeta_3^{(-1)^{b(\sigma)}}\), it gives extension sign \(\varepsilon^{b(\sigma)}\).
This is the global sign already computed. Match the other parents by their \(c\)-orbits.

\hypertarget{work-Sp28}{}

Now let \(\lambda\in\Irr(\Z(6.S))\) have order \(3\) or \(6\). Both \(c\) and the Frobenius \(F\) at \(5\) invert \(\lambda\).
The projective fields involve \(\mu_6\) and quadratic periods of conductors \(8,11,13\). Over \(\Q_5\) they are unramified of degrees \(\le2\). Thus, \(T=cF\) is an involution on the \(\lambda\)-fibre. A \(T\)-equivariant bijection extends by \(c\) to the inverse fibre equivariantly for \(F=cT\).
Both \(\lambda\)-fibres have size \(20\) by \citeby[proofs of Theorems~8.1 and~9.1]{SpFi22AO}.

The lower cover is \(\Z(6.S)\times N\), with \(N=C_5^2:4.\mathfrak S_4\). An outer lift centralizing \(N\) modulo \(\Z(6.S)\) twists the splitting by \(N_{\rm ab}\to\Z(6.S)\). Since \(N_{\rm ab}=C_4\) by the calculation for \(N_0\), its \(3\)-part is trivial. Its \(2\)-part is \(\delta\) above. Also \(\Irr(N)\) is \(\HH\)-fixed. Thus, we find \(T=1\) for \(|\lambda|=3\), and \(T:\eta\mapsto\delta\eta\) for \(|\lambda|=6\). The double-cover count gives \(4\) fixed by \(\delta\). Thus, locally the counts are \(20,4\), respectively.

Take the fusions into \(3.S.2,6.S.2\) from \citeby{CT}.
For \(J=3.S,6.S\) and \(\chi\in\Irr_{5'}(J\mid\lambda)\), put \(\eta=\operatorname{Ind}_{J}^{J.2}\chi\).
By the fusion, \(c\chi=\eta|_J-\chi\).
By Section~\ref{sec:sporadic}, the powers \(576577,576581\) give inertia and \(F\), respectively.
Inertia is trivial and \(F^2=1\) on each cut.
\(F\chi=c\chi\) holds for all \(20\) rows over the order-\(3\) label and for \(4\) over the order-\(6\) label.
Thus, match the \(T\)-orbits over \(\lambda\).
Extend by \(c\).

\hypertarget{work-Sp29}{}

With \(S=\mathrm{Fi}_{24}'\), we write \(A=\mathrm{Fi}_{24}\) and \(X=3.S\) and \(Y=3.S.2\).
By \citeby[Monster, class \(3\mathrm A\)]{Atlas}, the normalizer of \(\Z(X)\) in the Monster is \(Y\), and its centralizer is \(X\). Thus, \(c\) inverts \(\Z(X)\).
At \(3\), we have that the automizers of \(P\) in \(S,A\) are \(C_2^3,C_2^4\) by \citeby[Table~2]{SpGautamFi24}.
By \citeby[Proposition~4.1 and Table~10, chain~36]{SpFi24ACOU}, \(\Cen_S(P)=\Z(P)\) and \(|N:P|=8\).
Since \([U:N]=2\), the automizer has order \(|U:P|=16\). Thus, \(\Cen_A(P)=\Z(P)\) and a complement \(C_2^4\) acts faithfully on \(P\).
By \citeby[\S5, subgroup \(M_4\)]{SpGautamFi24}, choose \(P\) in \(3^7.\mathrm{SO}_7(3)\). Write \(V\) for the natural \(7\)-space and \(\bar P=P/V\).
Since \((V^*)^P\) is the highest-weight line, \(\dim_{\F_3}V/[V,P]=1\).
For the simple roots \(\alpha_1,\alpha_2,\alpha_3\) of \(B_3\) we have \(\bar P/\bar P'\simeq\prod_{i=1}^3 X_{\alpha_i}\simeq C_3^3\).
Hence,
\(V/[V,P]\longrightarrow P/P'\longrightarrow \bar P/\bar P'\longrightarrow1\)
is exact, and \(|P/P'|\le3^4\). By \citeby[Lemma~2.5]{SpGautamFi24}, \(C_2^4\) acts faithfully on \(P/\Phi(P)\), requiring \(4\) independent signs. Thus, \(P/P'=P/\Phi(P)=\F_3^4\), with all coordinate signs in \(U/P\).
An upper \(3'\)-row lies over a linear \(\beta\in\Irr(P)\), with a stabilizer label in \(\{\pm1\}\). The scalar \(-I\) returns \(-\beta\) to \(\beta\), and fixes the sign \(\pm1\). Thus, these values lie in \(\Q\).
This proves the rational entry at \(3\) in the table. The local exponents at \(5,7\) are \(120,84\), respectively, so the displayed powers generate the required coefficient actions.

On the cover, write \(N_X,U_Y\) for the preimages of \(N,U\). Given a faithful \(\nu\in\Irr(\Z(X))\), the action of \(c\) exchanges \(\nu,\nu^{-1}\). By \citeby[Appendix~A]{GomezTabernerSporadic}, both have \(40\) rows at \(5\) on both \(X,N_X\). By \citeby[proofs of Theorems~6.1 and~7.1, case~(1)]{SpFi24ACOU}, each fibre has \(25\) rows at \(7\). At \(7\), the powers \(3502390321,14009561287\) fix the \(75\) rows of \(7'\)-degree in \citeby[\texttt{3.F3+}]{CT}. Locally, the power \(31\) fixes the \(75\) rows in \citeby[\texttt{3xF3+N7}]{CT} of exponent \(42\). Thus, \(\HH\) fixes both fibres at \(7\).

At \(5\), the powers \((9806692897,9806692901)\) fix the \(140\) rows of \(5'\)-degree in \texttt{3.F3+.2}, and \((97,101)\) fix the \(140\) rows in \texttt{3.F3+.2N5} \citebyparen{CT}.
Hence, all faithful inductions are \(\HH\)-fixed at \(5\); this also holds at \(7\) by the preceding lower-table calculation.
Lemma~\ref{lem:inverse-central-fibres} therefore matches the inverse central fibres at both primes.
At \(p=3\), Section~\ref{sec:restriction} gives \(\Z(X)_p\le\ker\chi\) for each \(\chi\in\Irr_{p'}(X)\cup\Irr_{p'}(\N_X(R))\), where \(R\in\Syl_p(X)\).
Thus, all central fibres of \(3.\mathrm{Fi}_{24}'\) are covered at \(p=3,5,7\).
After the stated central inflations, these matches exhaust every fibre, preserve its central character, and commute with \(c,\mathcal H_p\); the extension matches also commute with \(\varepsilon\).
Proposition~\ref{pr:index-two} gives \(\imn(S,p)\).
\end{proof}

\endgroup
\subsectionanchor{sp:assembly}
\begin{corollary}
Let \(S\) be a sporadic simple group,\label{sp:direct-covers}
\(p\mid |S|\) and \(Q\in\Syl_p(S)\).
Then \(\imn(S,p)\) holds if \(p=2\), \(Q\) is cyclic, or \(\Out(S)=1\).
It also holds for all \(p\mid |S|\) when
\(S\in\{M_{12},M_{22},J_2,J_3,\mathrm{HS},\mathrm{Suz}\}.\)
\end{corollary}
\begin{proof}
At \(p=2\), apply \citeby[Proposition~2.1]{RSFtwo}.
At odd \(p\), let \(G\) be the universal \(p'\)-cover of \(S\). A Sylow \(p\)-subgroup of \(G\) maps isomorphically to \(Q\). By \citeby[proof of Lemma~4.2]{RSF}, \(Q/[Q,Q]\) is elementary abelian. Thus, cyclic \(Q\) has order \(p\). Corollary~\ref{red:simple-cyclic-normalizer} gives \(\imn(S,p)\) in this case.
Suppose now \(Q\) is noncyclic. Write \(X\) for the
universal cover, \(R\in\Syl_p(X)\) and \(N=\N_X(R)\).
Suppose \(\Out(S)=1\), and put \(Z=\Z(X)\).
By \citeby{Atlas}, \(Z=1\) except for \(S\in\{\mathrm{Ru},\mathrm{Co}_1,B\}\),
where \(|Z|=2\). If \(S=B\), Proposition~\ref{prop:baby-all} gives
\(\imn(B,p)\). Suppose \(S\ne B\). If \(Z=1\), take \(\Omega=\Omega_{1_Z}\)
from Section~\ref{sec:sporadic}. If \(S=\mathrm{Ru}\), then
\(p=3,5\), and if \(S=\mathrm{Co}_1\), then \(p=3,5,7\)
\citebyparen{Atlas}. On these double covers,
Proposition~\ref{sp:rudvalis-conway} gives \(\Omega\) on both \(Z\)-fibres.
Thus, with \(\Omega\), apply \citeby[Theorem~2.6(b)]{Tapp}
as in Lemma~\ref{sp:double-cover-criterion} to obtain \(\imn(S,p)\).

Given \(M_{12},J_2,J_3\), Propositions~\ref{sp:m12-3}, \ref{sp:j2-3-5} and~\ref{sp:j3-permutation} cover \(p\) with noncyclic odd Sylow subgroup.
For \(\mathrm{Suz}\), Propositions~\ref{sp:suz3} and~\ref{sp:suz5} cover both signs modulo \(\Z(X)_3\) at \(p=3\) and all six labels at \(p=5\).
The local subgroup is \(N\) in each case.
If \(S=M_{22}\), \(p=3\), every \(\chi\in\Irr_{p'}(X)\cup\Irr_{p'}(N)\) has \(\Z(X)_p\le\ker\chi\) by Section~\ref{sec:restriction}.
Thus, \(X/\Z(X)_p=4.M_{22}\).
Propositions~\ref{prop:sp4}, \ref{prop:sp11} and~\ref{prop:sp10} cover \(|\lambda|=1,2,4\), respectively.
By \citeby[Lemma~5.1]{JohDefining}, inflation gives maps on \(X,N\).
If \(S=\mathrm{HS}\) and \(p\in\{3,5\}\), Proposition~\ref{prop:sp6} gives the comparison on both central fibres.
At all remaining odd \(p\) in these six groups, \(|Q|=p\) by \citeby{Atlas}.
\end{proof}

\subsection{Proof of Theorem~\ref{sp:allfamilies}}
\begin{proof}
By Corollary~\ref{sp:direct-covers} and \citeby{Atlas}, only \(\mathrm{He}\) at \(3,5,7\), \(\mathrm{McL}\) at \(3,5\), and the cases of Proposition~\ref{sp:remaining-covers} remain.
Apply that proposition to \(\mathrm{O'N},\mathrm{HN},\mathrm{Fi}_{22},\mathrm{Fi}'_{24}\).
For \(\mathrm{He},\mathrm{McL}\), Section~\ref{sec:held-mcl} supplies both matchings of Proposition~\ref{pr:index-two} on every central fibre, including inflation to \(3.\mathrm{McL}\) at \(3\).
Their union is equivariant for \(c,\mathcal H_p\), and the extension matching commutes with \(\varepsilon\).
Thus, Proposition~\ref{pr:index-two} gives \(\imn(S,p)\).
\end{proof}
\let\cite\citeby
\section{Proof of the main theorem}\label{sec:family}
Theorem~\ref{thm:introduction} follows from \citeby[Theorem~A]{NSV} if \(\imn(S,p)\) holds for every nonabelian simple \(S\) with \(p\mid |S|\). Fix such an \(S\) and write
\(X\) for the universal cover of \(S\), choose \(R\in\Syl_p(X)\),
and put \(\Gamma=\Aut(X)_R\). If \(S=A_n\) and \(p\) is odd,
\citeby[Theorem~1.1]{BN} gives the \(\HH\)-equivariant correspondence on \(A_n\).
At odd \(p\), \citeby[Corollary~5.3]{BNspin} gives \(G(p)\)-equivariance on the spin characters of \(2.A_n\), where \(G(p)\le\HH\) fixes all roots of \(p'\)-order. The comparisons below give \(\succeq_c\) on the universal cover \(X\) and its local subgroup.

\begin{lemma}\label{alt:fixed-letter}
Let \(n\ge7\) and let \(p\le n\) be an odd prime with \(p\nmid n\).
If \(n=7\), suppose that \(p=3\).
Then \(\imn(A_n,p)\) holds.
\end{lemma}
\begin{proof}
We put \(r\equiv n\pmod p\), with \(1\le r<p\), and \(m=n-r\).
Moreover, let \(Y=2.\mathfrak S_n\) and \(X=2.A_n\), with \(Z=\langle z\rangle=\Z(X)\).
Let \(\mathfrak S_r\) act on \(\{1,\ldots,r\}\), and let \(\mathfrak S_m\) act on \(\{r+1,\ldots,n\}\).
By \citeby[\S2.2]{GiannelliVolpato}, choose \(P\in\Syl_p(\mathfrak S_m)\) as a Sylow subgroup of both \(\mathfrak S_n\) and \(A_n\).
Its fixed letters are precisely \(\{1,\ldots,r\}\), from the digit \(r\) of \(n\).
Next, choose \(R\in\Syl_p(X)\) with \(RZ/Z=P\). Let \(V\) be the preimage of \(\mathfrak S_r\times\mathfrak S_m\) in \(Y\) and put \(M=V\cap X\).
The same normalizer formula gives \(\N_Y(R)\le V\). Since \(X\) is perfect, conjugation gives \(\Aut(X)\cong Y/Z\) by \(\Aut(A_n)\cong\mathfrak S_n\).
Thus, \(M<X\) satisfies Proposition~\ref{pr:index-two}.

Put \(K=\mathfrak S_r\times\N_{\mathfrak S_m}(P)\),
\(K^+=K\cap A_n\) and \(J=(V/Z)\cap A_n\).
By \citeby[Proposition~2.3 and Section~5]{BN}, take the maps
\(\omega_n,\omega_n^+\) from \(\mathfrak S_n,A_n\) to \(K,K^+\),
compatible with restriction. Moreover, on \(V/Z\),
put \(\omega_V=\operatorname{id}\times\omega_m\) with
\(\omega_m\) the same parent map on \(\mathfrak S_m\).
Thus, \(\omega_n,\omega_V\) are \(\langle\varepsilon\rangle\)-equivariant.
If \(r=1\), take \(\omega_m^+\) on \(J=A_m\).
For \(r\ge2\), let \(\eta=\eta_r\otimes\eta_m\) have split
restriction to \(J\). By \citeby[Proposition~3.2]{BN},
\(e_\sigma(\eta)=e_\sigma(\eta_r)e_\sigma(\eta_m)\) for
\(\sigma\in{\HH}_\eta\), where \(e_\sigma\) is the permutation sign.
By \(\HH\)-equivariance of \(\omega_V\), both pairs have stabilizer \({\HH}_\eta\). By \citeby[Lemma~5.1]{BN},
their signs agree on \({\HH}_\eta\).
Therefore, Lemma~\ref{lem:idx-orbit} matches the pairs for
\(\HH\) and odd conjugation. Given \(\eta|_J\) irreducible,
\citeby{Clifford1937} gives its image \(\omega_V(\eta)|_{K^+}\).
Write \(\omega_V^+\) for the map to \(K^+\).
Then, the compositions \(\omega_V^{-1}\omega_n\) and
\((\omega_V^+)^{-1}\omega_n^+\) give the comparisons over \(1_Z\).

Suppose \(\lambda\) is a spin label and put \(\nu=\lambda^{[p]}\).
By \citeby[Section~5, (36)]{BNspin}, full defect in \(Y\) requires \(p\)-bar cores \(\kappa\) of size \(r\).
At full defect in \(V\), the second factor has weight \(m/p\)
and core \(\varnothing\).
Since \([Y:X]=[V:M]=2\), the full-defect spin blocks of
\(X,M\) lie under these blocks of \(Y,V\).
By \citeby[Theorems~6.3--6.4 and~7.4]{BNLittlewood},
\(\lambda\mapsto(\kappa,\nu)\) gives \(\HH\)-equivariant bijections \(\Omega_Y,\Omega_X\)
on the spin parts of \(\Irr_{p'}(Y)\) and \(\Irr_{p'}(X)\).
By \citeby[(41)]{BNLittlewood},
\(\Omega_X(\eta|_X)=\Omega_Y(\eta)|_M\) by linear extension.
It also gives \(\Omega_X(\chi^v)=\Omega_X(\chi)^v\) for \(v\in V\setminus M\)
and \(\Omega_Y(\varepsilon\eta)=\varepsilon\Omega_Y(\eta)\).
Moreover, \(z\) acts as \(1\) or \(-1\) on the representations of \(Y,V,X,M\).
Thus, Proposition~\ref{pr:index-two} gives \(\Omega\) and the triple comparison on \((X,M)\).
Given \(n\ge8\), the group \(X\) is the universal cover of \(A_n\).
If \((n,p)=(7,3)\), the universal cover is \(6.A_7\), and \(X=2.A_7\) is its \(3'\)-part.
Thus, by \citeby[Lemma~4.15]{JohThesis}, both cases give \(\imn(A_n,p)\).
\end{proof}

\begin{lemma}\label{alt:separated-digits}
Let \(n\ge8\), and let \(p\le n\) be an odd prime.
Suppose that \(p\mid n\) and that \(n\) has at least two nonzero base-\(p\) digits.
Then \(\imn(A_n,p)\) holds.
\end{lemma}
\begin{proof}
We put \(t=p^a\), where \(a\ge1\) and \(t\le n<pt\).
Write \(n=m+r\), with \(m=t\lfloor n/t\rfloor\) and \(0<r<t\).
Moreover, let \(Y=2.\mathfrak S_n\) and \(X=2.A_n\), with \(Z=\Z(X)=\langle z\rangle\).
Let \(\mathfrak S_r\) act on \(\{1,\ldots,r\}\), and let \(\mathfrak S_m\) act on \(\{r+1,\ldots,n\}\).
The sum \(m+r\) has no base-\(p\) carries. Thus, Kummer's theorem
in \citeby[Section~1]{GranvilleBinomial} gives \(p\nmid\binom nr\).
By \citeby[\S2.2]{GiannelliVolpato}, take \(P=P_r\times P_m\) for \(P_i\in\Syl_p(\mathfrak S_i)\), \(i=r,m\).
Thus, \(P\) is Sylow in \(\mathfrak S_n\) and \(A_n\). The normalizer is \(K=\N_{\mathfrak S_r}(P_r)\times\N_{\mathfrak S_m}(P_m)\) by the same formula.
Next, choose \(R\in\Syl_p(X)\) with \(RZ/Z=P\). For the preimage \(V\) of \(\mathfrak S_r\times\mathfrak S_m\) in \(Y\), put \(M=V\cap X\).
Thus, \(\N_Y(R)\le V\) by \(K\le V/Z\). As in Lemma~\ref{alt:fixed-letter}, \(M<X\) satisfies Proposition~\ref{pr:index-two}.

Put \(J=M/Z\).
By \citeby[Proposition~2.3 and Section~5]{BN}, take the maps \(\omega_n,\omega_n^+\) to \(K,K\cap A_n\), respectively.
The same construction on \(\mathfrak S_r,\mathfrak S_m\) gives the product map \(\omega_V\) on \(V/Z\) to \(K\), equivariant for \(\HH\) and the sign \(\varepsilon\).
With \(p\mid r,m\), the factor signs are nontrivial.
For \(\omega_V\), combine \citeby[Lemma~5.1]{BN} on
\(\mathfrak S_r,\mathfrak S_m\) as in Lemma~\ref{alt:fixed-letter}.
Thus, \(\omega_V^+\) on \(J\) is equivariant for \(\HH\) and odd conjugation.
Moreover, \(\omega_V^+(\operatorname{Res}_J\eta)=\operatorname{Res}_{K\cap A_n}\omega_V(\eta)\)
by linear extension. The compositions
\(\omega_V^{-1}\omega_n,(\omega_V^+)^{-1}\omega_n^+\)
give the comparisons over \(1_Z\).

Given a bar partition \(\tau\), let \(w_s(\tau)\) be its
\(s\)-bar weight for \(s=p^j\). By \citeby[Sections~1--2]{GramainOlsson},
there are \(w_s(\tau)\) bars of length divisible by \(s\).
Thus, the bar formula gives
\(v_p(\xi_\tau(1))=\sum_{j\ge1}(\lfloor|\tau|/p^j\rfloor-w_{p^j}(\tau))\),
with nonnegative summands. In particular, at \(p'\)-degree, \(w_t(\tau)=\lfloor|\tau|/t\rfloor\).
For \(|\tau|=n\), the \(t\)-bar core has size \(r\).
For \(|\tau|=m\), that core is empty.

By \citeby[Section~3]{BNLittlewood}, write \((\kappa,\nu)\) for the
\(t\)-bar core and cocore of \(\lambda\), respectively.
Since \(r<t\), every \(\kappa\) of size \(r\) is a \(t\)-bar core.
Thus, \((\kappa,\nu)\) of sizes \(r,m\) with \(\operatorname{core}_t(\nu)=\varnothing\)
determines a unique \(\lambda\).
By \citeby[Corollary~4.3]{GramainOlsson}, \(\xi_\lambda(1)\) equals
\(\binom nr\,\xi_\kappa(1)\xi_\nu(1)\) up to a power of \(2\).
The degree on \(V\) with label \((\kappa,\nu)\) is also a
power of \(2\) times \(\xi_\kappa(1)\xi_\nu(1)\) by \citeby[Section~5]{BNLittlewood}.
Since \(p\nmid\binom nr\), these degrees have the same \(p\)-valuation.
Thus, these labels match the \(p'\)-degree spin classes
of \(Y,V\) and of \(X,M\).

For \(\tau\) a bar partition, put \(d_\tau=|\tau|-\ell(\tau)\) and \(b_\tau\in\{0,1\}\) with \(b_\tau\equiv d_\tau\pmod2\). Moreover, set \(D(\tau)=2^{b_\tau}(-1)^{\lceil d_\tau/2\rceil}\prod_{h\in\tau}h\).
The pair \((\xi_\tau^+,\xi_\tau^-)\) lies on \(2.\mathfrak S_{|\tau|}\) or \(2.A_{|\tau|}\), according to \(b_\tau\).
For \(\sigma\in\HH\), Schur's formulas give on \((\xi_\tau^+,\xi_\tau^-)\) the sign \(\sigma(\sqrt{D(\tau)})/\sqrt{D(\tau)}\) \citebyparen[Section~2.2]{BNspin}.
Moreover, put \(L=\prod_{h\in\lambda}h/(\prod_{h\in\kappa}h\prod_{h\in\nu}h)\).
By \citeby[proof of Lemma~3.11, (10)--(11)]{BNLittlewood},
the zero runner cancels from \(L\). The same bead count gives
\(\ell(\lambda)=\ell(\kappa)+\ell(\nu)-2d_0\), where
\(d_0=\sum_{1\le i<t/2}|D_i|\) for the bead sets \(D_i\) there.
Thus, matching modulo \(t\) leaves \(|D_i|\) denominator pairs
at residues \(i,-i\).
Since \(t=p^a\) and \(v_p(i)<a\), matched parts have a ratio in
\(1+p\mathbb Z_p\subseteq (\mathbb Q_p^\times)^2\).
A denominator pair has product \(p^{2v_p(i)}uv\) with \(u\equiv-v\pmod p\) and \(p\nmid uv\).
Thus, its square class is \(-1\).
Consequently, \((-1)^{d_0}L\in(\mathbb Q_p^\times)^2\).

By \citeby[Section~5 and (46)]{BNLittlewood}, the Humphreys product has discriminant \(D_{\mathrm{loc}}=D(\kappa)D(\nu)(-1)^{b_\kappa b_\nu}\) modulo \((\mathbb Q^\times)^2\).
The length formula gives \(D(\lambda)/D_{\mathrm{loc}}\equiv(-1)^{d_0}L\pmod{(\mathbb Q^\times)^2}\).
By \citeby[Section~1]{NSV}, \(\HH\) fixes \(\sqrt{D(\lambda)/D_{\mathrm{loc}}}\). Thus, both signs agree on \(\HH\).
By \citeby[Corollary~3.12 and Section~5]{BNLittlewood},
the split types of \(\lambda\) and \((\kappa,\nu)\) agree.
Thus, Lemma~\ref{lem:idx-orbit} gives \(\Omega_Y,\Omega_X\)
equivariant for \(\HH\) on each pair.
Moreover, \(\Omega_X(\eta|_X)=\Omega_Y(\eta)|_M\) by linear extension.
The map \(\Omega_Y\) is equivariant for sign twist and \(\Omega_X\) for odd conjugation. In each pair, \(z\) acts by \(-1\).
Consequently, for \(M\), Proposition~\ref{pr:index-two} gives \(\imn(A_n,p)\).
\end{proof}

\begin{theorem}\label{thm:all-simple-sections}
For every finite nonabelian simple group \(S\) and every \(p\mid |S|\),
let \(X\) be the universal cover, \(R\in\Syl_p(X)\), and
\(\Gamma=\Aut(X)_R\). There is one \(\Gamma\)-stable subgroup
\(\N_X(R)\le M<X\) and a \(\Gamma\times\HH\)-equivariant
bijection \(\Omega:\Irr_{p'}(X)\to\Irr_{p'}(M)\).
Thus, \(\Omega(\chi^{a\sigma})=\Omega(\chi)^{a\sigma}\) for \((a,\sigma)\in\Gamma\times\HH\).
Moreover, each pair \((\chi,\Omega(\chi))\) satisfies
{\rm \hyperref[eq:triple]{the \(\succeq_c\) relation}} on \(\Gamma_{\chi^{\HH}}\).
\end{theorem}

\begin{lemma}
\label{gen:packet-union}
Next, fix \(X,R,\Gamma\) as above. Moreover, choose one
\(\Gamma\)-stable subgroup \(\N_X(R)\le M<X\). Put \(K=\Gamma\times\HH\).
Suppose the \(p'\)-degree characters of \(X,M\) have disjoint
partitions indexed by \(I\),
\(\Irr_{p'}(X)=\coprod_{i\in I}\mathcal X_i,\;
 \Irr_{p'}(M)=\coprod_{i\in I}\mathcal Y_i\).
Assume \(I\) is a right \(K\)-set. Moreover, both partitions are
\(K\)-equivariant. For one \(i\) in each orbit, take \(K_i\)
as its stabilizer. Suppose that
\(b_i:\mathcal X_i\longrightarrow\mathcal Y_i\) is a \(K_i\)-equivariant bijection.
Choose one \(\chi\) per \(K_i\)-orbit in \(\mathcal X_i\), and put
\(\psi=b_i(\chi)\) and \(D=\operatorname{pr}_\Gamma(K_\chi)\), with \(K_\chi\) the stabilizer in \(K\).
Assume that \((\chi,\psi)\) satisfies {\rm \hyperref[eq:triple]{the \(\succeq_c\) relation}} for this \(D\).
Then the maps \(b_i\) extend uniquely to a \(K\)-equivariant bijection \(\Omega\).
Moreover, \(\Omega\) satisfies {\rm \hyperref[eq:triple]{the \(\succeq_c\) relation}} at each character \(\chi\).
In particular, \(\imn(S,p)\) holds for \(S=X/\Z(X)\).
\end{lemma}

\begin{proof}
For each representative \(i\in I\), the union of the fibres
over \(i^K\) is the induced \(K\)-set
\(\mathcal X_i\times_{K_i}K\) via \([x,k]\mapsto x^k\).
The other union is \(\mathcal Y_i\times_{K_i}K\) by the same rule.
Thus, \(b_i\) extends uniquely by \([x,k]\mapsto[b_i(x),k]\),
with inverse induced by \(b_i^{-1}\).
Thus, their union is \(\Omega\).
Since the partition \((\mathcal X_i)_{i\in I}\) is \(K\)-equivariant,
\(\chi\in\mathcal X_i\) has \(K_\chi\le K_i\).
Equivariance of \(\Omega\) gives \(K_\chi=K_{\Omega(\chi)}\).
Moreover, \(\gamma\in\Gamma_{\chi^{\HH}}\) exactly when
\(\chi^\gamma=\chi^\tau\) for some \(\tau\in\HH\).
Thus, \(D=\operatorname{pr}_\Gamma(K_\chi)=\Gamma_{\chi^{\HH}}\).
By \citeby[Lemmas~2.1 and~2.3]{NSV}, the comparison for one pair
\((\chi,\Omega(\chi))\) gives it on the whole \(K\)-orbit.
Consequently, \(M\) and \(\Omega\) give \(\imn(S,p)\).
\end{proof}

\begin{lemma}\label{alt:elementary-frobenius}
Assume \(p\) is odd and \(t=p^a\), with \(a\ge1\).
Let \(Y=2.\mathfrak S_t\), \(Z=\langle z\rangle\), \(R\in\Syl_p(Y)\), and \(V=\N_Y(R)\).
Moreover, let \(\Lambda\) be a linear spin character of \(V/R'\), and let \(\varepsilon\) be the sign character of \(V\).
Put \(h=(p-1)/2\), \(H=hp^{a-1}\), and \(C=(-1)^{H(H+1)/2}\).
Let \(\sigma_p\in\HH\) fix roots of \(p\)-power order and act by the \(p\)-th power on roots of \(p'\)-order.
Then \(\Lambda^{\sigma_p}=\Lambda\) if \(C=1\), and \(\Lambda^{\sigma_p}=\varepsilon\Lambda\) if \(C=-1\).
Moreover, \(C=(\frac2p)(\frac{-1}p)^{(t+1)/2}\).
\end{lemma}
\begin{proof}
By \citeby[Sections~3.1--3.2]{BNspin}, the quotient \((V/R')/Z\)
is \(L_p^a\) for \(L_p=\mathbb F_p\rtimes\mathbb F_p^\times\).
Since \([L_p,L_p]=\mathbb F_p\), we have \(R\le[V,V]Z\).
As \(|R|\) is odd, \(\Lambda|_R=1_R\).
Thus, \(\Lambda(V)\) has exponent dividing \(2(p-1)\).
For \(1\le i\le a\), let \(x_i\in V\) lift a primitive multiplier
on digit \(i\) of the standard action of \(R\).
The other digits are fixed. Since \(h=(p-1)/2\), the permutation
of \(x_i^h\) has \(H\) disjoint transpositions.
By the relations in \citeby[Section~2]{BNspin}, \(x_i^{p-1}=z^{H(H+1)/2}\). Also, \(\varepsilon(x_i)=-1\).
Therefore, \(\Lambda^{\sigma_p}(x_i)/\Lambda(x_i)
=\Lambda(x_i^{p-1})=C\).
Since \(R,z,x_1,\ldots,x_a\) generate \(V/R'\) by their images,
\(\Lambda^{\sigma_p}/\Lambda\) is \(1\) or \(\varepsilon\) as stated.
Put \(q=p^{a-1}\). Since \(H=hq\) and \(t=pq\),
\((H(H+1)-h(h+1))/2\equiv h(q-1)/2\equiv h(t+1)/2\pmod2\).
Thus, the supplementary laws \((\frac2p)=(-1)^{h(h+1)/2}\)
and \((\frac{-1}p)=(-1)^h\) give the formula for \(C\).
\end{proof}

\begin{lemma}\label{alt:homogeneous-ordinary-frobenius}
Let \(p\) be an odd prime, let \(t=p^a\) with \(a\ge1\), and let \(1\le r<p\).
Let \(\rho\) be an elementary spin representation of \(N_{\mathfrak S_t}(P)^+\), with \(P\in\Syl_p(\mathfrak S_t)\), and suppose that \(\rho\) is not self-associate.
Let \(\mu\vdash r\), and let \(\Theta_{\rho,\mu}\) be the representation of \((N_{\mathfrak S_t}(P)\wr\mathfrak S_r)^+\) {\rm \citeby[Section~3.3.1]{BNspin}}.
Put \(d=r\bmod2\) and \(D_{\mathrm o}=2^d(-1)^{\lceil rt/2\rceil}\).
Moreover, let \(\sigma_p\in\HH\) fix \(p\)-power roots and act on \(p'\)-roots by the \(p\)-th power.
Then \(\sigma_p\) fixes the association class of \(\Theta_{\rho,\mu}\).
Moreover, \(\sigma_p\) acts on the pair attached to \(\Theta_{\rho,\mu}\) with sign \(\sigma_p(\sqrt{D_{\mathrm o}})/\sqrt{D_{\mathrm o}}\).
\end{lemma}
\begin{proof}
Put \(h=(p-1)/2\), \(H=hp^{a-1}\), and \(C=(-1)^{H(H+1)/2}\).
Moreover, put \(L_p=\mathbb F_p\rtimes\mathbb F_p^\times\).
By \citeby[Section~3.2]{BNspin}, we have \(\rho=\Lambda\otimes\operatorname{Inf}(\phi)\), with linear spin \(\Lambda\) and \(\phi\in\Irr(L_p^a)\).
The \(L_p^a\)-representation has matrices over \(\mathbb Q(\zeta_p,\zeta_{p-1})\).
Moreover, Lemma~\ref{alt:elementary-frobenius} gives \(\Lambda^{\sigma_p}/\Lambda=\varepsilon^e\), with \(C=(-1)^e\).
Thus, we choose matrices \(\rho(x)\) with \(\rho(x)^{\sigma_p}=C^{\partial(x)}\rho(x)\), where \(\varepsilon(x)=(-1)^{\partial(x)}\).
Put \(u=(\frac2p)\), \(v=(\frac{-1}p)\), and \(g=v^{(t-1)/2}\).
Moreover, Lemma~\ref{alt:elementary-frobenius} gives \(C=uvg\).

By \citeby[Propositions~3.3--3.4]{BNspin}, the \(j\)-th base factor
acts by \(\rho(x)^{(j)}\otimes F_j^{\partial(x)}\) after reindexing.
The lift of \(s_j\) acts by
\(P_j\otimes\gamma_tD_j\otimes S^\mu(s_j)\), where
\(\gamma_t=1\) for \(t\equiv1\pmod4\) and \(\gamma_t=i\) otherwise.
The Specht matrices \(S^\mu(s_j)\) are rational.
Since \(D_j\) and \(i(F_j+F_{j+1})/\sqrt2\) have square \(-1\)
and give the same conjugations on \(F_i\),
\(D_j=\pm i(F_j+F_{j+1})/\sqrt2\) by Schur's lemma.
Thus, \(\sigma_p\) acts on \(\gamma_t i/\sqrt2\) with sign
\(gvu=C\).

For \(w\in\{1,-1\}\), seek \(B\) with
\(BF_j^{\sigma_p}B^{-1}=CwF_j\) for all \(j\).
By \citeby[Chapter~I, Theorem~4.3]{LawsonMichelsohn}, either \(w\)
gives \(B\) for even \(r\). For \(r=2k+1\), the scalar of
\(\Omega=F_r\cdots F_1\) distinguishes the two simple modules.
Since \(\Omega^2=(-1)^k\), its \(\sigma_p\)-sign is \(v^k\).
Thus, \(B\) exists precisely for \(Cw=v^k\).
The elementary matrices contribute \(C^{\partial(x)}\), and the \(F_j\)-comparison contributes \((Cw)^{\partial(x)}\).
Moreover, each \(\gamma_tD_j\) contributes \(C^2w=w\).
Thus, the comparison acts by \(\Theta_{\rho,\mu}^{\sigma_p}\mapsto \Theta_{\rho,\mu}\) if \(w=1\), and to its \(\varepsilon\)-associate if \(w=-1\).
If \(r=2k+1\), the \(\sigma_p\)-sign on the associated pair is \(Cv^k\).

If \(r=2k\), choose \(w=1\). Moreover, an associator for \(\Theta_{\rho,\mu}\) is \(J=i^k\Omega\) on the Clifford factor \(W_r\) \citebyparen[Proposition~3.4]{BNspin}.
Moreover, under the comparison, \(J^{\sigma_p}\) has scalar \(v^kC^r=v^k\) relative to \(J\).
Thus, the \(\sigma_p\)-sign on the even constituents is \(v^k\).
If \(r=2k+1\), the character attached to \(D_{\mathrm o}\) has value \(uv^{k+(t+1)/2}=Cv^k\) at \(\sigma_p\).
If \(r=2k\), the corresponding value is \(v^k\).
Consequently, \(D_{\mathrm o}\) gives the sign for \(\Theta_{\rho,\mu}\).
\end{proof}

\begin{lemma}\label{alt:homogeneous-strict-frobenius}
Let \(p,t,r,\sigma_p\) be as in {\rm Lemma~\ref{alt:homogeneous-ordinary-frobenius}}.
Let \(R_t\) be the elementary spin representation of \(N_{\mathfrak S_t}(P)^+\) with \(\varepsilon R_t=R_t\).
Moreover, let \(\alpha\) be a strict partition of \(r\), and write \(\ell=\ell(\alpha)\) and \(d\equiv r-\ell\pmod2\), with \(d\in\{0,1\}\).
Moreover, let \(\Theta_{\alpha}\) be the homogeneous representation attached to \(R_t,\alpha\) in {\rm \citeby[Section~3.3.2]{BNspin}}.
Put \(D_{\mathrm s}=2^d(-1)^{\lceil(rt-\ell)/2\rceil}t^\ell\prod_{j=1}^{\ell}\alpha_j\).
Then \(\sigma_p\) fixes the association class of \(\Theta_{\alpha}\).
Moreover, \(\sigma_p\) acts on the pair attached to \(\Theta_{\alpha}\) with sign \(\sigma_p(\sqrt{D_{\mathrm s}})/\sqrt{D_{\mathrm s}}\).
\end{lemma}
\begin{proof}
Let \(C,g\) be as in Lemma~\ref{alt:homogeneous-ordinary-frobenius},
and write \(C=(-1)^e\). By \citeby[Lemma~3.5]{BNspin}, the elementary
associator \(J\) is rational, with \(J^2=1\).
As above, \(R_t(x)^{\sigma_p}=C^{\partial(x)}R_t(x)\), so \(J^e\)
gives the elementary intertwiner. Put \(J_E=J^{\otimes r}\).
By \citeby[Corollaries~3.11--3.13]{BNspin}, a block generator has
matrix \(\mathcal A_j\otimes\gamma_t\rho_\alpha(\widetilde s_j)\).
Moreover, \(\mathcal A_j\) is rational and \(J_E\mathcal A_jJ_E^{-1}=\mathcal A_j\).
Thus, \(J_E^e\) handles the elementary action, and
\(\gamma_t^{\sigma_p}=g\gamma_t\) gives sign \(g\) at each \(s_j\).

Put \(D_\alpha=2^d(-1)^{\lceil(r-\ell)/2\rceil}\prod_j\alpha_j\).
By \citeby[Section~2.2]{BNspin}, the outer sign is
\(\sigma_p(\sqrt{D_\alpha})/\sqrt{D_\alpha}\).
If \(d=1\), the extra sign contributes \(g\) on the pair of associates.
If \(d=0\), \citeby[Corollary~3.13]{BNspin} gives the full associator
\(J_E\otimes J_\alpha\). The extra twist on \(\rho_\alpha\)
is afforded by \(J_\alpha\), whose conjugation
fixes \(J_E\otimes J_\alpha\).
Hence, the sign on \(\Theta_\alpha\) is
\(g^d\sigma_p(\sqrt{D_\alpha})/\sqrt{D_\alpha}\).
Finally, \(D_{\mathrm s}/D_\alpha=(-1)^{r(t-1)/2}t^\ell\).
With \(p^*=(-1)^{(p-1)/2}p\), the quadratic Gauss sum gives
\(\sqrt{p^*}\in\mathbb Q(\zeta_p)\). Thus, \(\sigma_p\) fixes
\(\sqrt{p^*}\), so its sign on \(\sqrt t\) is \(g\).
Therefore, the sign on \(\sqrt{D_{\mathrm s}/D_\alpha}\) is \(g^{r+\ell}=g^d\).
\end{proof}

\begin{lemma}\label{alt:single-digit}
Let \(p\) be an odd prime, let \(a\ge1\), and let \(1\le b<p\).
Put \(n=bp^a\), and suppose that \(n\ge8\).
Then \(\imn(A_n,p)\) holds.
\end{lemma}
\begin{proof}
Put \(t=p^a\), \(X=2.A_n\), and \(Y=2.\mathfrak S_n\).
Let \(Z=\langle z\rangle=\Z(X)\), and choose \(R\in\Syl_p(X)\).
Moreover, put \(V=\N_Y(R)\), \(M=V\cap X\), and \(P=RZ/Z\).
Since \(1<P<A_n\) and \(A_n\) is simple, the normalizer \(M\) is proper in \(X\). Moreover, \(X\) is perfect and \(\Aut(A_n)\cong\mathfrak S_n\), so \(\Aut(X)\cong Y/Z\).
Given \(z\in\ker\chi\), the maps on \(Y,V\) and \(X,M\) come from \citeby[Proposition~2.3 and Section~5]{BN}.
Thus, the maps \(\omega_Y,\omega_X\) are \(\HH\)-equivariant. Moreover, \(\omega_Y(\varepsilon\eta)=\varepsilon\omega_Y(\eta)\) and \(\omega_X(\eta|_X)=\omega_Y(\eta)|_M\) by linear extension.

Let \(G(p)\le\HH\) fix all roots of \(p'\)-order.
By \citeby[Theorem~1.1 and Corollary~5.3]{BNspin}, take the
\(G(p)\)-equivariant spin bijections for \(Y,V\) and \(X,M\).
By \citeby[Section~5]{BNspin}, the labels \(\lambda\) have
empty \(t\)-bar core, and their \(t\)-bar quotients
\((\alpha,\mu_1,\ldots,\mu_{(t-1)/2})\) label the local classes.
Write \(\ell=\ell(\alpha)\).
For \(P_t\in\Syl_p(\mathfrak S_t)\), put
\(K=\N_{\mathfrak S_t}(P_t)^+\).
By \citeby[Theorem~3.20]{BNspin}, \(\alpha\) labels the self-associate factor
from \(K\), and each \(\mu_i\) labels a distinct \(\varepsilon\)-orbit of size \(2\).
By \citeby[Lemma~5.1]{BNspin}, both pairs lie on \(Y,V\) if
\(b-\ell\) is odd and on \(X,M\) otherwise.

Put \(d\equiv b-\ell\pmod2\), with \(d\in\{0,1\}\), and let \(D=2^d(-1)^{\lceil(bt-\ell)/2\rceil}t^\ell\prod_j\alpha_j\).
By \citeby[proof of Theorem~4.1]{GramainOlsson}, the parts
of \(\lambda\) divisible by \(t\) are \(t\alpha_1,\ldots,t\alpha_\ell\).
By \citeby[proof of Lemma~3.11]{BNLittlewood}, the empty
\(t\)-bar core gives equal counts on \((i,-i)\).
If the nonzero runners contain \(2u\) parts, each \((i,-i)\) pair
has product of square class \(-1\) in \(\mathbb Q_p^\times\).
Thus, their product has square class \((-1)^u\).
Since \(\ell(\lambda)=\ell+2u\), Schur's discriminant for \(\lambda\) has the square class of \(D\) in \(\mathbb Q_p^\times\) \citebyparen[Section~2.2]{BNspin}.
Thus, the \(\HH\)-sign on the global pair is \(\sigma(\sqrt D)/\sqrt D\) for \(\sigma\in\HH\).

Let \(\sigma_p\in\HH\) fix the \(p\)-power roots and act by the \(p\)-th power on the \(p'\)-roots.
For a nonempty component \(\mu_i\) of size \(r_i\), Lemma~\ref{alt:homogeneous-ordinary-frobenius} gives the \(\sigma_p\)-sign attached to \(D_i=2^{r_i\bmod2}(-1)^{\lceil r_it/2\rceil}\).
Moreover, for \(r_0=|\alpha|>0\), Lemma~\ref{alt:homogeneous-strict-frobenius} gives the \(\sigma_p\)-sign attached to \(D_0=2^{d_0}(-1)^{\lceil(r_0t-\ell)/2\rceil}t^\ell\prod_j\alpha_j\), with \(d_0\in\{0,1\}\) and \(d_0\equiv r_0-\ell\pmod2\). If \(r_0=0\), put \(D_0=1\) and \(d_0=0\).
Put \(d_i=r_i\bmod2\) for \(i\ge1\), with \(D_i=1\) if \(r_i=0\).
By \citeby[Section~5 and (46)]{BNLittlewood}, the Humphreys product
has \(\sigma_p\)-sign given by the square class
\(D_{\mathrm{loc}}=(-1)^{\sum_{i<j}d_id_j}\prod_i D_i\).
Let \(e_0=r_0t-\ell\) and \(e_i=r_it\) for \(i\ge1\).
Then, \(e_i\equiv d_i\pmod2\), and \(\sum_i e_i=bt-\ell\).
Since \(\sum_i\lceil e_i/2\rceil-\lceil\sum_i e_i/2\rceil
=\lfloor\sum_i d_i/2\rfloor\equiv\sum_{i<j}d_id_j\pmod2\),
we have \(D_{\mathrm{loc}}/D\in(\mathbb Q^\times)^2\).
By \citeby[proof of Theorem~4.8]{BNspin}, induction gives the same \(\sigma_p\)-sign.

By definition of \(\HH\), each \(\sigma\in\HH\) satisfies
\(\sigma\sigma_p^{-k}\in G(p)\) for some \(k\in\mathbb Z\).
Thus, the signs agree on \(\HH\).
By Lemma~\ref{lem:idx-orbit}, the maps \(\Omega_Y,\Omega_X\)
are \(\HH\)-equivariant. Moreover, \(\Omega_Y\) is equivariant for sign twist and \(\Omega_X\) for odd conjugation.
Since \(\lambda\) and \((\alpha,\mu_i)\) have the same split type,
\(\Omega_X(\eta|_X)=\Omega_Y(\eta)|_M\)
by linear extension. Each pair has \(z\mapsto-1\).
Together with the maps over \(1_Z\), Proposition~\ref{pr:index-two}
gives \(\imn(A_n,p)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-simple-sections}]
By \citeby[Lemma~4.1(5)]{RSF}, the condition \(\imn(S,p)\)
holds for \(p=2\). Moreover, \citeby[Lemma~4.1(1)--(3)]{RSF}
covers \(p\mid q\), exceptional Schur multipliers of \(S\) in Lie type,
and \(S\) of Suzuki or Ree type, including \({}^2F_4(2)'\).
At odd \(p\) with \(p\nmid q\),
\citeby[Lemma~4.1(4)]{RSF} covers the exceptions \(X\) in
\citeby[Theorem~5.14]{SpinMa} with non-generic Sylow normalizer
\(\N_X(R)\). Thus, the remaining Lie type pairs \((S,p)\) have odd
\(p\nmid q\), generic multiplier and generic \(\N_X(R)\).

Next, for \(S=\mathrm{PSL}_n(q)\) or \(S=\mathrm{PSU}_n(q)\), Theorem~\ref{lin:allprimeassembly} gives \(\imn(S,p)\).
Moreover, for a simple group \(S\) of type \(B_n\) with \(n\ge3\) or type \(C_n\) with \(n\ge2\), Theorems~\ref{spinb:family} and~\ref{symp:family} give \(\imn(S,p)\).
For \(S={}^3D_4(q)\) or \(S=\mathrm P\Omega_{2n}^{\epsilon}(q)\) with \(n\ge4\), Theorem~\ref{spind:triality-family} gives \(\imn(S,p)\).
Finally, in Section~\ref{sec:E}, a simple group \(S\) of exceptional Lie type satisfies \(\imn(S,p)\) by Theorem~\ref{exc:all-exceptional}.

Suppose \(S=A_n\) and \(p\) is odd.
By \citeby[Theorem~C]{Tapp}, \(\imn(S,p)\) holds for \(A_5\cong\mathrm{PSL}_2(5)\).
Moreover, \citeby[Theorem~4.4]{Tapp} covers \(A_6\cong\mathrm{PSL}_2(9)\).
When \(p\le n<2p\), a Sylow \(p\)-subgroup of \(A_n\) has order \(p\), so Corollary~\ref{red:simple-cyclic-normalizer} covers this range.
At \(n=7\), Lemma~\ref{alt:fixed-letter} covers \(p=3\).
At \(n\ge8\), Lemma~\ref{alt:fixed-letter} covers \(p\nmid n\).
When \(p\mid n\), Lemma~\ref{alt:separated-digits} covers \(n\) with at least two nonzero base-\(p\) digits, and Lemma~\ref{alt:single-digit} covers \(n=bp^a\) with \(a\ge1\) and \(1\le b<p\).
By Theorem~\ref{sp:allfamilies}, \(\imn(S,p)\) holds for sporadic \(S\). Thus, all pairs satisfy \(\imn(S,p)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:introduction}]
If \(p\nmid |G|\), then \(P=1\), and the identity on
\(\Irr(G)\) suffices. Suppose \(p\mid |G|\). By
Theorem~\ref{thm:all-simple-sections}, each nonabelian simple section
\(S\) of \(G\) with \(p\mid |S|\) satisfies \(\imn(S,p)\).
Therefore, Theorem~\ref{thm:reduction} gives an
\(\HH\)-equivariant bijection
\(\Irr_{p'}(G)\longrightarrow\Irr_{p'}(\N_G(P))\).
\end{proof}

\end{document}